\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathrsfs}
\usepackage{booktabs,longtable,array,calc,enumitem}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\providecommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}

\allowdisplaybreaks
\definecolor{okblue}{HTML}{0072B2}
\definecolor{okorange}{HTML}{D55E00}
\definecolor{okgreen}{HTML}{009E73}

\title{Gradient flow from a random start learns any number of\\ orthonormal neurons exactly at polynomial width}
\author{Sebastian Senge\\Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A two-layer student network is trained on a teacher with $k$ orthonormal neurons in $\R^d$, $1\le k\le d$, with Gaussian inputs and the squared loss. Training is gradient flow or gradient descent in all parameters, without regularization or separate stages. Results at polynomial width hold with probability $1-o(1)$ as $d\to\infty$. Statements on exact fits are for the gradient flow of the population loss.
\begin{itemize}[nosep]
\item For teacher neurons of equal weight and every $1\le k\le d$, the flow from random Gaussian rows converges to an exact fit at a width polynomial in $d$, with an exponent that does not depend on $k$. This holds for absolute-value units with independent rows, and for ReLU units with a trained linear term whose rows start in independent opposite pairs.
\item In the same setting, full-batch gradient descent with a constant step size on polynomially many noiseless samples reaches population loss $d^{-A}$ in polynomially many steps, for every fixed $A$. The width does not depend on $A$.
\item For initial scales between two multiples of $1/d$ and $d$, both statements hold for weights between two positive bounds and every $k\le d$, if any two weights are equal or differ by a fixed amount. For $k\le3$ and for $(\log d)(\log\log d)^{110}\le k\le d$ no such gap is needed. For fixed $k$, with an exponent that depends on $k$, it can be dropped unless three or more weights lie within $C/\log d$ of one another. For covered fixed-$k$ lists at infinite width, a neuron of weight $a$ is learned at the rescaled time $\log d/(2a)+O(1)$.
\item For ReLU units with independent initial rows and equal weights, polynomial width is enough for an exact fit if $k\le(\log d)^2$.
\item At infinite width, with equal weights and a uniform spherical start, the loss tends to zero for every $k\le d$ and every scale.
\item For equal weights there is one loss threshold, the same for every $k$, $d$ and student width, below which the flow converges to an exact fit. The loss is then $O(k^3/t^2)$.
\end{itemize}
\end{abstract}

\section{Introduction}

A wide two-layer network that is trained by gradient descent can learn a smaller network of the same kind. Local convergence near a fit is well understood \cite{local,rate}. How a single run gets from a random start to that neighbourhood is harder to describe, since the student neurons interact during the whole run and the teacher neurons are learned at different times. For teachers with orthonormal neurons we follow the run from the start to the fit and prove convergence in the cases below.

\paragraph{Model.} Let $e_1,\dots,e_k$ be orthonormal in $\R^d$, $1\le k\le d$, and let $X$ be standard Gaussian in $\R^d$. The student has rows $z_1,\dots,z_m\in\R^d$. For absolute-value units the loss is
\begin{equation}\label{eq:loss}
 L(Z)=\tfrac12\,\E\Bigl(\sum_{i=1}^m|z_i|\,|z_i^TX|-\sum_{j=1}^k|e_j^TX|\Bigr)^2 .
\end{equation}
The factor $|z_i|$ is the output weight. This is the parametrization of \cite{many,local,incremental}, up to a normalization by the width in \cite{incremental}. We train by the gradient flow $z_i'=-\nabla_{z_i}L$ and start with independent rows of law $N(0,S_0I_d/(md))$. The number $S_0$ is the expected total squared length at the start. We assume $d^{-B}\le S_0\le Bd$ for a fixed $B\ge1$, so the start can be small or large.

For ReLU units, $x_+=\max(x,0)$, the student and the teacher are
\begin{equation}\label{eq:relu}
 b^TX+\sum_i|z_i|\,(z_i^TX)_+,\qquad b_*^TX+\sum_{j=1}^k(e_j^TX)_+ ,
\end{equation}
with an arbitrary $b_*\in\R^d$. The linear term $b$ is trained together with the rows and starts at the best linear fit of the teacher, $b(0)=b_*+\frac12\sum_je_j$.

\paragraph{Results.} Our main theorem covers all numbers of teacher neurons. Put
\[ \epsilon_0=2^{-584}k^{-110}. \]

\begin{theorem}[polynomial width]\label{thm:main}
For every $B\ge1$ there are constants $P,C$ depending only on $B$ such that the following holds for all integers $1\le k\le d$, all orthonormal $e_1,\dots,e_k$ and all $d^{-B}\le S_0\le Bd$. Let $m=\lceil d^P\rceil$. With probability $1-o(1)$ as $d\to\infty$, uniformly in $k$, $S_0$ and the $e_j$, the gradient flow of \eqref{eq:loss} reaches a loss of at most $\epsilon_0$ by time $d^C$, and the rows converge to an exact fit.

The same holds for the ReLU model \eqref{eq:relu} if the student has $2m$ rows that start at $\pm y_i/\sqrt2$, $1\le i\le m$, with $y_1,\dots,y_m$ independent of law $N(0,S_0I_d/(md))$.
\end{theorem}

Training on data uses a finite sample and discrete steps. Let $X_1,X_2,\dots$ be independent copies of $X$, independent of the start, and let $\mathcal L_n$ be half the mean squared error on $X_1,\dots,X_n$ with the noiseless labels of the teacher. Where a unit has a kink at a data point, any slope between the two one-sided slopes is allowed, separately for each row and each data point, and the derivative in a zero row is zero. Gradient flow on $\mathcal L_n$ is an absolutely continuous solution of the resulting differential inclusion. Solutions exist for all times, and the theorem covers each of them. Write $\mathcal L$ for the population loss of either model, as a function of all student parameters $\Theta$.

\begin{theorem}[finite samples and discrete steps]\label{thm:data}
For every $B\ge1$ there is a constant $P$ depending only on $B$ such that for every $A>0$ there are constants $T,H,C>0$ depending only on $A,B$ with the following properties. Let $k$, $S_0$, the $e_j$, $m=\lceil d^P\rceil$ and the start of either model be as in Theorem~\ref{thm:main}, with ReLU rows in opposite pairs at the start.
\begin{enumerate}[label=(\roman*),nosep]
\item With probability $1-o(1)$ over the start, every absolutely continuous solution of $\Theta'=-\nabla\mathcal L(\Theta)+e$ from this start on $[0,d^T]$ with $|e_i|\le d^{-H}|z_i|$ for each row and $|e_b|\le d^{-H}$ for the linear term, almost everywhere in time, has $\mathcal L\le d^{-A}$ on the whole interval $[d^T-1,d^T]$. The errors may depend on the start and on the trajectory.
\item With probability $1-o(1)$ over the start and the data, simultaneously for all $n\ge d^C$, every run of gradient descent on $\mathcal L_n$ with the constant step size $d^{-C}$ has $\mathcal L\le d^{-A}$ at step $\lfloor d^{C+T}\rfloor$, and every gradient flow on $\mathcal L_n$ has $\mathcal L\le d^{-A}$ at time $d^T$.
\end{enumerate}
The $o(1)$ terms are uniform in $k$, $S_0$, the $e_j$ and $b_*$.
\end{theorem}

The ReLU pairs are opposite only at the start. Data and steps can move the two rows of a pair apart, and they are trained freely. The proof of Theorem~\ref{thm:data} is in Appendix~\ref{app:F}.

\begin{theorem}[independent ReLU rows]\label{thm:indep}
For every $B\ge1$ there are constants $P,C,A$ depending only on $B$ such that the following holds for the ReLU model \eqref{eq:relu} with independent rows of law $N(0,S_0I_d/(md))$, $d^{-B}\le S_0\le Bd$. Let $k\log(2k)\le(\log d)^3$, $m\ge d^P$ and
\[
 \log m\ge\sqrt{3(\pi-3)k}+A\,k^{1/4}\sqrt{\log(2k)} .
\]
With probability $1-o(1)$ as $d\to\infty$, uniformly over these data, the loss is at most $\epsilon_0$ by time $d^C$ and all parameters converge to an exact fit. In particular, for one $P$ the width $\lceil d^P\rceil$ is enough for every $k\le(\log d)^2$.
\end{theorem}

\begin{theorem}[infinite width, and larger finite width]\label{thm:inf}
Let $1\le k\le d$. The statements hold for both models.
\begin{enumerate}[label=(\roman*),nosep]
\item Start the flow at infinite width from the uniform distribution on the sphere of radius $\sqrt{S_0}$, for any $S_0>0$. The loss tends to zero. If $d^{-B}\le S_0\le Bd$, it is below $\epsilon\in(0,1)$ after a time of at most $C_B\log(2d)+C_B(k/\epsilon)^{C_B}$.
\item Let $d^{-B}\le S_0\le Bd$ and $0<\xi<1$, with independent initial rows, either Gaussian as above or uniform on the sphere of radius $\sqrt{S_0/m}$. If $m\ge\xi^{-1}(2d)^{C_B}\exp(C_Bk^{C_B})$, then all parameters converge to an exact fit with probability at least $1-\xi$.
\end{enumerate}
\end{theorem}

The finite-width proofs end with a local estimate: from a loss of at most $\epsilon_0$ the flow converges. For orthonormal teachers we also prove a threshold that does not depend on the size of the problem. It exceeds $\epsilon_0$ for all large $k$.

\begin{theorem}[absolute threshold]\label{thm:local}
There are absolute constants $c,c',C>0$ such that the following holds for equal weights, all $1\le k\le d$ and every finite number of student rows. Put $\alpha=\frac14$ for absolute-value units and $\alpha=\frac34$ for ReLU units with the trained linear term. At all parameters with $\mathcal L\le c$,
\begin{equation}\label{eq:grad}
 \|\nabla\mathcal L\|\ge c'k^{-\alpha}\mathcal L^{3/4}.
\end{equation}
From any time $t_0$ with $\mathcal L(t_0)\le c$ the parameters converge to an exact fit. If $\mathcal L(t_0)=0$ they stay fixed. Otherwise, for $t\ge t_0$,
\begin{equation}\label{eq:rate}
 \mathcal L(t)\le\bigl(\mathcal L(t_0)^{-1/2}+\tfrac12(c')^2k^{-2\alpha}(t-t_0)\bigr)^{-2}.
\end{equation}
In both cases the loss is at most $\epsilon_0$ from time $t_0+Ck^{113/2}$ on.
\end{theorem}

No assumption is made on how the parameters with $\mathcal L\le c$ were reached. In particular, for ReLU units the masses at the two poles $\pm e_j$ of a teacher line can be unbalanced, and $b$ is arbitrary up to the loss bound. The proof is in Appendix~\ref{app:E}. Previous best bound: a threshold polynomial in the teacher data, for general teachers and every $m\ge k$, with a loss of order $1/t$ for gradient descent with a fixed small step size \cite{local}. The bound $\|\nabla\mathcal L\|\ge c\,\mathcal L^{3/4}$ for general teachers, with explicit polynomial thresholds, is in \cite{rate}, where it is also shown that $1/t^2$ is optimal as a guarantee for $m\ge k+1$ and $d\ge2$. The proofs of Theorems~\ref{thm:main}, \ref{thm:indep} and \ref{thm:inf}(ii) use the local estimate at $\epsilon_0$ with explicit constants from Appendix~\ref{app:A}. These three theorems do not depend on Theorem~\ref{thm:local}. The last phase of Theorem~\ref{thm:data} uses \eqref{eq:grad}.

\paragraph{Unequal weights.} The remaining theorems treat orthonormal teachers whose neurons have positive weights $a_1,\dots,a_k$, for both activations. The teachers are
\begin{equation}\label{eq:weights}
 \sum_{j=1}^k a_j|e_j^TX|\qquad\text{and}\qquad b_*^TX+\sum_{j=1}^k a_j(e_j^TX)_+ ,
\end{equation}
the students are as above, and the linear term of the ReLU model starts at the best linear fit $b(0)=b_*+\frac12\sum_ja_je_j$. The ReLU rows start in opposite pairs as in Theorem~\ref{thm:main}. We say that \emph{training on data reaches every power} at a width exponent $P$ if for every $A>0$ there are constants $T,C>0$, depending only on $A$, $P$ and the constants that are fixed in the theorem in question, with the following property at the width $m=\lceil d^P\rceil$. With probability $1-o(1)$ over the start and the data, simultaneously for all $n\ge d^C$, every run of gradient descent on $\mathcal L_n$ with the constant step size $d^{-C}$ has $\mathcal L\le d^{-A}$ at step $\lfloor d^{C+T}\rfloor$, and every gradient flow on $\mathcal L_n$ has $\mathcal L\le d^{-A}$ at time $d^T$. Here $P$ does not depend on $A$.

\begin{theorem}[unequal weights, large $k$]\label{thm:lists}
Consider orthonormal teachers and the activations $|x|$ and $x_+$. Let $B\ge1$ and $0<c_-\le c_+$. For every sufficiently large fixed $P$, depending only on $B,c_-,c_+$, the following holds at the width $m=\lceil d^P\rceil$ for all $(\log d)(\log\log d)^{110}\le k\le d$, all $d^{-B}\le S_0\le Bd$ and every list of weights in $[c_-,c_+]$. With probability $1-o(1)$ as $d\to\infty$, uniformly over these data, the gradient flow of the population loss converges to an exact fit. Training on data reaches every power at $P$.
\end{theorem}

The proof distinguishes $k\ge(\log m)^{2.99}$, $(\log m)^2\le k<(\log m)^{2.99}$ and $k\le(\log m)^2$. It is in Appendices~\ref{app:I}, \ref{app:J} and \ref{app:O} for the population loss and in Appendices~\ref{app:K}, \ref{app:L} and \ref{app:P} for finite samples, in this order. Appendices~\ref{app:I} to \ref{app:L} use estimates from Appendix~\ref{app:H}, which treats lists with many weights close to the smallest one.

\begin{theorem}[one or two teacher neurons with any weights]\label{thm:two}
Consider orthonormal teachers and the activations $|x|$ and $x_+$. Let $k\le2$, let the weights lie in $[1/\kappa,\kappa]$ and let $d^{-B}\le S_0\le Bd$. There is a $P$ depending only on $B$ and $\kappa$ such that, at the width $m=\lceil d^P\rceil$ and with probability $1-o(1)$ as $d\to\infty$, the gradient flow of the population loss converges to an exact fit. Training on data reaches every power at $P$. At infinite width, started from the uniform distribution on the sphere of radius $\sqrt{S_0}$, the loss tends to zero for every $S_0>0$ in the following cases: $k=1$; $k=2$ and $d=2$, with arbitrary positive weights; $k=2$ and $d\ge d_0(\kappa)$.
\end{theorem}

\begin{theorem}[every fixed number of teacher neurons with unequal weights]\label{thm:fixed}
Consider orthonormal teachers and the activations $|x|$ and $x_+$. Fix $k\ge1$, $\kappa\ge1$ and $c_1,c_2>0$. There are $0<\rho<G$ and $P$ depending only on $k$ and $\kappa$ with the following property. Let the weights lie in $[1/\kappa,\kappa]$, where they may depend on $d$, and let $c_1/d\le S_0\le c_2d$. Order the numbers $\log d/(2a_j)$ and split them at all gaps larger than $G$. Assume that each part has at most two members or that its largest and smallest members differ by at most $\rho$.
\begin{enumerate}[label=(\roman*),nosep]
\item For $m\ge\lceil d^P\rceil$ the gradient flow of the population loss converges to an exact fit with probability $1-o(1)$ as $d\to\infty$.
\item Training on data reaches every power at $P$.
\item At infinite width, let the flow start from the uniform distribution on the sphere of radius $\sqrt{S_0}$, and let $q\in(\frac12,1)$ and $\theta\in(0,1)$ be fixed. Let the rescaled time be $2t/\pi$ for absolute-value units and $t/(2\pi)$ for ReLU units, where $t$ is the time of the gradient flow. The first rescaled time at which the rows with squared cosine at least $q$ to the line of $e_j$ have total squared length at least $\theta a_j$ is $\log d/(2a_j)+O(1)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[separated weights, every number of teacher neurons]\label{thm:sep}
Consider orthonormal teachers and the activations $|x|$ and $x_+$. Fix $\kappa\ge1$ and $\Delta,c_1,c_2>0$. Let $1\le k\le d$, let the weights lie in $[1/\kappa,\kappa]$, where they may depend on $d$, and let any two of them be equal or differ by at least $\Delta$. Let $c_1/d\le S_0\le c_2d$. There is a $P_0$ depending only on $\kappa,c_1,c_2$, and so neither on $k$ nor on $\Delta$, such that, for every fixed $P\ge P_0$, at the width $m=\lceil d^P\rceil$ and with probability $1-o(1)$ as $d\to\infty$, the gradient flow of the population loss converges to an exact fit. Training on data reaches every power at $P$.
\end{theorem}

\begin{theorem}[growing $k$, many weights near the smallest]\label{thm:dense}
In Theorem~\ref{thm:sep} let $k\to\infty$ with $k<(\log d)(\log\log d)^{110}$, and replace the condition on $\Delta$ by the following one, with a fixed $C$. At least $(\log\log d)^{202}$ of the weights are at most $1+C(\log\log d)/\log d$ times the smallest one. Then the same conclusions hold.
\end{theorem}

\begin{theorem}[growing $k$, a group followed by a few late neurons]\label{thm:late}
Fix $A\ge1$ and $W\ge0$ and put $Z=(\log k)^A$. There are $N,B$ depending only on $W$ and $\kappa$ such that the conclusions of Theorem~\ref{thm:dense} also hold if its condition on the weights is replaced by the following one. With $a_*$ the smallest weight, the times $a_*\log d/(2a_j)$ span at most $e^Z$, and at least $Z^{1210}$ of them lie in $[T-Z^{606},T]$ for some $T$. At most $Z$ are larger than $T$, all by at least $k/Z$. These form parts of span at most $W$, at least $Z^B$ apart, and a part has at most six members if it and all later parts have at most $N$ together.
\end{theorem}

\begin{theorem}[fixed $k$, groups of three to six close weights]\label{thm:close}
The conclusions of Theorem~\ref{thm:fixed} also hold, with suitable $\rho,G,P$ depending only on $k$ and $\kappa$, if some parts instead have $3\le n\le6$ members and at least $K(1+s)^2$ teacher neurons with larger weights come before them. Here $s=(a_+-a_-)\log d/(2a_-)$ for the largest and smallest weights $a_+,a_-$ of the part, and $K$ depends only on $n$ and the number of teacher neurons after the part.
\end{theorem}

\begin{theorem}[any three weights, and close groups with few lighter neurons]\label{thm:exc}
For $k=3$ the conclusions of Theorem~\ref{thm:fixed} hold for all weights in $[1/\kappa,\kappa]$, with $P$ depending only on $\kappa$. For all fixed $k$ and $C_0$ there are $\eta,b_*,G>0$, with $\eta,b_*$ depending only on $k$ and $\kappa$ and $G$ also on $C_0$, such that the conclusions of Theorem~\ref{thm:close} also hold if some parts instead are followed by total weight at most $b_*$ times their smallest weight, and have three members, or four with the two largest $\log d/(2a_j)$ within $C_0$, or any number with all but one of these within $\eta$. In particular they hold if $k=4$ and the weights differ by at most $C/\log d$ for a fixed $C$, or if some $k-1$ weights differ by at most $\eta'/\log d$, where $\eta'>0$ depends only on $k$ and $\kappa$.
\end{theorem}

The condition of Theorem~\ref{thm:fixed} holds for every fixed list of positive weights if $d$ is large, and for every list if $k\le2$. For $k\ge4$ it fails only if three or more weights lie within $C/\log d$ of one another. The proofs are in Appendices~\ref{app:M}, \ref{app:N} and \ref{app:Q} to \ref{app:Z}, and use the loss threshold for unequal weights in Appendix~\ref{app:G}.

\paragraph{Covered cases.} Table~\ref{tab:cases} lists the theorems for the two models of Theorem~\ref{thm:main} at a width polynomial in $d$.

\begin{table}[ht]
\centering\small
\caption{Numbers of teacher neurons and weights covered at polynomial width, for absolute-value units and for ReLU units in opposite pairs. Unequal weights lie between two fixed positive bounds, and $S_0$ is as in each theorem.}
\label{tab:cases}
\smallskip\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Range of $k$ & Equal weights & Unequal weights\\
\midrule
$k\le2$ & Theorems~\ref{thm:main}, \ref{thm:data} & Theorem~\ref{thm:two}\\
$k=3$ & Theorems~\ref{thm:main}, \ref{thm:data} & Theorem~\ref{thm:exc}\\
fixed $k\ge4$ & Theorems~\ref{thm:main}, \ref{thm:data} & Theorems~\ref{thm:fixed}, \ref{thm:close}, \ref{thm:exc}, under their conditions\\
$k\to\infty$, $k<(\log d)(\log\log d)^{110}$ & Theorems~\ref{thm:main}, \ref{thm:data} & Theorems~\ref{thm:sep}, \ref{thm:dense}, \ref{thm:late}, under their conditions\\
$(\log d)(\log\log d)^{110}\le k\le d$ & Theorems~\ref{thm:main}, \ref{thm:data} & Theorem~\ref{thm:lists}\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{The linear term.} The linear term matters for Theorem~\ref{thm:local}. For ReLU students and teachers without it, orthonormal teacher neurons and $k=m=d$, there are spurious local minima with loss $(\frac12-\frac2{\pi^2})k^{-1}+O(k^{-3/2})$ \cite{symmetry}. No absolute threshold is possible in that model, since these losses tend to zero.

\begin{table}[tp]
\centering\small
\caption{Convergence from the stated start to loss zero, or to the loss in the second column. The teachers have $k$ orthonormal neurons unless stated otherwise. The weights of the teacher neurons are equal in Theorems~\ref{thm:main} to \ref{thm:inf} and lie between two fixed positive bounds in Theorems~\ref{thm:lists} to \ref{thm:exc}.}
\label{tab:prior}
\smallskip
\begin{tabular}{@{}>{\raggedright}p{2.3cm}>{\raggedright}p{2.0cm}>{\raggedright}p{5.6cm}>{\raggedright}p{2.0cm}>{\raggedright\arraybackslash}p{2.3cm}@{}}
\toprule
 & Loss & Start and training & Width & Range of $k$\\
\midrule
Previous best bound \cite{single} & $0$ & random; gradient descent, population loss, ReLU & every $m\ge2$ & $k=1$\\
Previous best bound \cite{two} & $0$ & almost every start; gradient flow, population loss, ReLU, teacher angle at most $\pi/2$ & $m=2$ & $k=2$\\
Previous best bound \cite{features} & any $\epsilon>0$ & random; one gradient step, a convex fit of the norms, then gradient descent with decreasing weight decay. Teacher neurons need not be orthogonal & independent of $d$, $\epsilon$ & bounded\\
Previous best bound \cite{balance} & $0$ & small Gaussian start, assuming that each student neuron has a constant correlation with exactly one teacher neuron; gradient descent, population loss, ReLU & constant & constant\\
Previous best bound \cite{incremental} & small & random; gradient flow with weight decay and a modified step size in one stage, polynomially many samples & $\mathrm{poly}(d)$ & $\log^2d<\frac{k}{\log^2k}$, $k\log^2k<\log^3d$\\
Previous best bound \cite{many} & $O(d^{-1-Q})$, small $Q>0$ & random; truncated gradient descent in two stages, polynomially many samples, teacher weights of order $1/d$ & $\mathrm{poly}(d)$ & $k=d$\\
Previous best bound \cite{ortho} & any $\epsilon>0$ & random; spherical gradient steps on the correlation loss, then ridge regression, finitely many samples; other link functions, see text & $k$ up to log factors & $(\log d)^C\le k\le d$\\
\midrule
Theorem~\ref{thm:main} & $0$ & random; gradient flow, population loss, absolute value or ReLU in opposite pairs & $\mathrm{poly}(d)$ & all $k\le d$\\
Theorem~\ref{thm:data} & $d^{-A}$, any fixed $A$ & random; gradient descent with constant step size, polynomially many samples, absolute value or ReLU in opposite pairs & $\mathrm{poly}(d)$ & all $k\le d$\\
Theorem~\ref{thm:indep} & $0$ & random; gradient flow, population loss, ReLU with independent rows & $\mathrm{poly}(d)$ & $k\le(\log d)^2$\\
Theorem~\ref{thm:inf}(ii) & $0$ & as in Theorems~\ref{thm:main} and \ref{thm:indep}, without pairs & $d^{O(1)}e^{k^{O(1)}}$ & all $k\le d$\\
Theorem~\ref{thm:lists} & $0$, or $d^{-A}$ on data & as in Theorems~\ref{thm:main} and \ref{thm:data} & $\mathrm{poly}(d)$ & $k\ge\log d\,\cdot$ $(\log\log d)^{110}$, $k\le d$\\
Theorems~\ref{thm:two} to \ref{thm:exc} & $0$, or $d^{-A}$ on data & as in the previous row, under the conditions stated in each theorem & $\mathrm{poly}(d)$ & see Table~\ref{tab:cases}\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Earlier results.} Table~\ref{tab:prior} lists the closest results. Convergence of unmodified training was known for $k=1$ \cite{single}, with the exact rate $T^{-3}$, and for $k=2$ with two student neurons \cite{two}. For $k$ orthonormal ReLU neurons that form a basis and a student of equal width, the population gradient flow converges from starts with a special symmetry \cite{tian}. For constant $k$, the convergence at rate $T^{-3}$ in \cite{balance} assumes a start in which each student neuron already prefers one teacher neuron. Independent Gaussian rows in high dimension are nearly orthogonal to all teacher neurons. For bounded $k$, the procedure in \cite{features} reaches every $\epsilon>0$ at a width that does not depend on $d$, for teachers whose neurons are only separated by an angle.

For many teacher neurons, truncated gradient descent on polynomially many samples was analysed in \cite{many} for $k=d$ and absolute values. It runs in two stages and reaches a loss of order $d^{-1-Q}$. The teacher weights there may differ by a constant factor, as in Theorem~\ref{thm:lists}. In \cite{ortho} the student neurons are trained on the correlation loss, in which they do not interact, and the output weights are fitted afterwards. The link functions there have positive Hermite coefficients of degree $2$ and some degree $\ell\ge3$ and none in between, while $|x|$ has a positive coefficient of degree $2$ and a negative one of degree $4$. Under the correlation loss, about $k\log k$ separate unit rows find all $k$ orthogonal directions, also for $|x|$ \cite{directions}.

For teacher neurons with unequal weights, online stochastic gradient descent is analysed in \cite{scaling}, also when the ratio of the weights grows, and the time at which each neuron is learned is given there. The Hermite expansions of the activations there start above degree $2$, unlike those of $|x|$ and $x_+$.

The work closest to ours in the choice of the loss is \cite{incremental}. It treats $|x|$ and a class of smooth activations with finitely many samples, for $k$ in a window around powers of $\log d$, and describes the order in which parts of the teacher are learned. The training is modified in one short stage, and whether this modification can be removed is named there as the most immediate open question. Theorems~\ref{thm:main} and \ref{thm:data} treat unmodified training, without weight decay, for $|x|$ and for ReLU units in opposite pairs and every $k\le d$. ReLU teachers have also been learned with a specific regularization \cite{reg} and by noisy gradient descent followed by gradient descent \cite{noisy}. Positive combinations of arbitrary ReLU units can be learned in polynomial time by an algorithm that is not gradient training \cite{positive}.

To our knowledge, Theorem~\ref{thm:main} is, for such teachers, the first proof that a single run of unmodified gradient flow on the squared loss goes from a random start to an exact fit at polynomial width for growing $k$. For fixed $k$ this is new for $k\ge3$, and for $k=2$ beyond two student neurons. Theorem~\ref{thm:data} is, to our knowledge, the first such statement for plain gradient descent on polynomially many samples that covers every $k\le d$ and every loss $d^{-A}$.

\section{Ideas of the proofs}\label{sec:ideas}

We describe the absolute-value model. Write $r=|z|^2$ for the mass of a row, $u=z/|z|$ for its direction, $S=\sum_ir_i$, and $E$ for the loss divided by $2/\pi$. In a rescaled time the flow is
\[
 u'=-\nabla h(u),\qquad (\log r)'=-4h(u),
\]
where $h(u)$ is the inner product of the residual with the unit $|u^TX|$, both divided by $\sqrt{2/\pi}$, and $\nabla$ is the spherical gradient. A row gains mass where $h<0$ and moves towards smaller $h$.

\paragraph{Why there is no other limit.} Suppose the rows have the symmetry of the teacher, as at infinite width. Then $h$ has the same value $h_0$ at all teacher directions, and
\begin{equation}\label{eq:central}
 -h_0=\frac{2E}{k}+\frac{S'}{4k}.
\end{equation}
Rows close to a teacher direction stay close, and by \eqref{eq:central} their mass grows by a factor of $\exp(\frac8k\int E\,dt)$, up to a bounded factor. The total mass is bounded. So $E$ has a finite integral, and the loss tends to zero. This proves Theorem~\ref{thm:inf}(i). Part (ii) compares the finite network with this limit over a time of order $\log d+k^{O(1)}$. The error grows exponentially in time, which gives the factor $\exp(k^{O(1)})$ in the width.

\paragraph{Polynomial width.} To avoid this factor, the finite network has to be followed through the breaking of the symmetry. With $\delta=\pi-3$, a coordinate $z_j=\sqrt r\,u_j$ of a row in the teacher span grows at the relative rate
\begin{equation}\label{eq:rates}
 2(k-S)+1-X_j+\tfrac16u_j^2(1-a_j)+\text{smaller terms},
\end{equation}
where $a_j$ is the mass that already sits on the $j$th teacher line and $X_j$ is $a_j$ plus the second moment of all other rows in that direction. After a time of order $\log d$ the network has fitted the second moment of the teacher, $S\approx k$ and $X_j\approx1$. The first terms of \eqref{eq:rates} then nearly vanish, and the slow last term decides which rows approach which line. A row with a large initial coordinate in direction $j$ arrives first. Once it is close to the line, its mass first grows by a factor of about $e^{2\delta t}$. The growth stops when $a_j\approx1$.

\paragraph{A comparison with separate masses.} Rows that are far from all lines are compared with a symmetric distribution, the background. When a row enters a small neighbourhood of a line, its real mass is added to a separate mass on that line in the comparison. Between two such events the comparison error grows only by polynomial factors, because the curvature of $h$ along the comparison is integrable up to logarithms. A width $d^P$ absorbs these factors.

\paragraph{The order of learning.} For many teacher neurons the lines are learned at clearly different times, and the error estimates need the set of lines that are still waiting. If $x$ is a coordinate measured in units of the typical size, the last term of \eqref{eq:rates} gives
\[
 \frac{d}{dt}\,\frac1{x^2}\approx-\frac1{3B(t)},
\]
where $B(t)$ is the sum of the background moments over the teacher directions. The right-hand side is the same for all rows and all lines. Hence $\int dt/(3B)$ is a common clock, and the first row reaches line $j$ at about the time when the clock equals $1/x^2$ for the largest initial coordinate $x$ in direction $j$. The mass on the line grows after that. These maxima are independent Gaussian maxima, and the set of waiting lines is almost a prefix in their order.

This prediction holds for all rows up to a small number of exceptions. The waiting set therefore differs from a prefix by a narrow band and a few arbitrary lines, and Gaussian concentration, uniform over such sets, controls every row, including those with an inaccurate clock. The proof separates three ranges of $k$, namely $k\log(2k)\le(\log d)^3$ in Appendix~\ref{app:B}, and an intermediate and a large range in Appendix~\ref{app:C}.

\paragraph{Unequal weights.} With weights, the time at which a row reaches a line depends on the weight of the line as well as on the initial coordinate. For large $k$ many lines can be learned at nearly the same time, and the total mass need not stay near its final value. The proof of Theorem~\ref{thm:lists} bounds the time integral of the shortfall, the amount by which the total mass is below its final value, and counts the lines that are being learned at the same time. For the last lines, which may be learned at widely separated times, it predicts which lines are still waiting at each time. For $k$ below $(\log m)^2$ the proof first follows the infinite-width flow, in which a bound backwards in time keeps enough mass spread over the lines and every line has a deadline by which it is learned, and then compares the finite network with this flow.

For fixed $k$ there are distributions of rows at which the flow would rest although a teacher line is missing, so stationarity alone does not give a fit. Around the time $\log d/(2a)$ the infinite-width flow approaches, as $d$ grows, a limiting flow for the lines of weight $a$, in which the initial coordinates have a Gaussian law. If the loss stayed positive in this limit, most rows could spend only a short time between zero and a line, and the Gaussian law leaves too few rows to keep the required mass there. This proves Theorem~\ref{thm:fixed}(iii) one weight after another, and a comparison at a single time of order $\log d$ gives the other two parts. For two weights at a distance of order $1/\log d$ the limiting flow is not symmetric in the two lines, and an equation for the potential on a circle excludes other rest states. The proof of Theorem~\ref{thm:two} compares rows along selected initial directions.

For Theorem~\ref{thm:sep} the weights form a bounded number of groups of equal weights, which are learned at times that differ by a constant times $\log d$. A large group is learned as in Theorem~\ref{thm:lists}. If small groups follow, the proof compares the parts of the rows outside the learned directions from one group to the next, and bounds the contribution of the few rows for which this fails. The condition of Theorem~\ref{thm:dense} guarantees that the mass outside the learned lines stays large until the last line is learned. In Theorem~\ref{thm:late} the $Z^{1210}$ close times do this. For Theorem~\ref{thm:close} the gains of the lines of a part are compared with the largest lead of one line over another, and the earlier lines keep the total mass up. For Theorem~\ref{thm:exc} the symmetry of the close lines in the limit, or for three and four lines an inequality at all rest states, shows that these gains cannot stop. Some bounds there use exact computer calculations \cite{repo}.

\paragraph{The absolute threshold.} Let $g$ be the even part of the residual and $\delta$ its norm. We construct a direction in the parameters whose first-order effect on the output equals $g$ up to an error of at most $0.8\delta$. This gives \eqref{eq:grad} for absolute values. The second and fourth moments of the row directions, weighted by mass, differ from those of the teacher by $O(\delta)$ over all teacher lines together, so most of the mass is close to the lines. Up to sign and scale, a row near line $j$ has the output $|(e_j+v)^TX|$ with $v\perp e_j$. Subtracting the terms of order zero and one in $v$ leaves a triangle $q(v)$, supported where $e_j^TX$ and $(e_j+v)^TX$ have different signs. With $D$ for the derivative in $v$, subtracting $\frac12Dq(v)v$ about halves the norm of the weighted sum of the triangles on a line. The interactions between lines are bounded by matrix norms, so the threshold does not depend on $k$. For ReLU units the gradient in $b$ controls the linear part of the residual.

\paragraph{ReLU.} Since $x_+=(|x|+x)/2$, the ReLU model splits into an even part, which is the absolute-value model, and a linear part. For opposite pairs the linear part of the residual vanishes along the whole flow, and the even part of the ReLU flow is the absolute-value flow at a quarter of the speed. For independent rows the width condition in Theorem~\ref{thm:indep} makes the masses at the two poles $\pm e_j$ of a line nearly equal.

\paragraph{Finite samples and discrete steps.} The derivative of the output in a row $z_i$ is homogeneous of degree one in that row, and the loss gradient is the average of its product with the residual. For $n\ge d^C$ samples the empirical and the population gradients in row $i$ therefore differ by at most $d^{-H}|z_i|$, for all networks of polynomial norm at once, and a gradient step of length $d^{-C}$ differs from the flow by an error of the same kind. Theorem~\ref{thm:data}(ii) thus follows from part (i). For part (i), the comparison behind Theorem~\ref{thm:main} is repeated with the additional error. It amplifies errors only by powers of $d$, and $H$ is chosen after these powers. Below the absolute threshold, \eqref{eq:grad} dominates the error until the loss is $d^{-A}$. For ReLU units a new quantity appears, the odd part of the residual, which is zero for exact pairs. It is driven by the errors and by the difference between the two rows of a pair. Each teacher line contributes a bounded amount to it.

\section{Numerical illustration}\label{sec:num}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[name=a,width=0.47\textwidth,height=4.1cm,xlabel={time $t$},ylabel={mass near a teacher line},xmin=0,xmax=40,ymin=0,ymax=1.3,tick label style={font=\footnotesize},label style={font=\footnotesize},axis lines=left,title={\textbf{a}},title style={at={(-0.12,1.0)},anchor=south west}]
\foreach \i in {0,...,11}{\addplot[okblue,line width=0.6pt,opacity=.75] table[x=t,y=a\i,col sep=comma,row sep=\\]{t,a0,a1,a2,a3,a4,a5,a6,a7,a8,a9,a10,a11\\0,0,0,0,0,0,0,0,0,0,0,0,0\\0.10833,0,0,0,0,0,0,0,0,0,0,0,0\\0.20833,0,0,0,0,0,0,0,0,0,0,0,0\\0.30833,0,0,0,0,0,0,0,0,0,0,0,0\\0.40833,0,0,0,0,0,0,0,0,0,0,0,0\\0.50833,0,0,0,0,0,0,0,0,0,0,0,0\\0.61667,0,0,0,0,0,0,0,0,0,0,0,0\\0.725,0,0,0,0,0,0,0,0,0,0,0,0\\0.83333,0,0,0,0,0,0,0,0,0,0,0,0\\0.94167,0,0,0,0,0,0,0,0,0,0,0,0\\1.05,0,0,0,0,0,0,0,0,0,0,0,0\\1.1583,0,0,0,0,0,0,0,0,0,0,0,0\\1.2667,0,0,0,0,0,0,0,0,0,0,0,0\\1.375,0,0,0,0,0,0,0,0,0,0,0,0\\1.4833,0,0,0,0,0,0,0,0,0,0,0,0\\1.5917,0,0,0,0,0,0,0,0,0,0,0,0\\1.7,0,0,0,0,0,0,0,0,0,0,0,0\\1.8083,0,0,0,0,0,0,0,0,0,0,0,0\\1.9167,0,0,0,0,0,0,0,0,0,0,0,0\\2.0167,0,0.028241,0,0,0,0,0,0,0,0,0,0\\2.125,0,0.0287,0,0,0,0,0,0,0,0,0,0\\2.2333,0,0.029174,0,0,0,0,0,0,0,0,0,0\\2.3417,0,0.029663,0,0,0,0,0,0,0,0,0,0\\2.45,0,0.030167,0,0,0,0,0,0,0,0,0,0\\2.5583,0,0.030686,0,0,0,0,0,0,0,0,0,0\\2.6667,0,0.031219,0,0,0,0,0,0,0,0,0,0\\2.775,0,0.031768,0,0,0,0,0,0,0,0,0,0\\2.8833,0,0.032332,0,0,0,0,0,0,0,0,0,0\\2.9917,0,0.032911,0,0,0,0,0,0.031603,0,0,0,0\\3.1,0,0.033504,0,0,0,0,0,0.032089,0,0,0,0\\3.2083,0,0.034111,0,0,0,0,0,0.08578,0,0,0,0\\3.3167,0,0.034733,0,0,0,0,0,0.087083,0,0,0,0\\3.425,0,0.035369,0,0,0,0,0,0.088423,0,0,0,0\\3.5333,0,0.036019,0,0,0,0,0,0.089799,0,0,0,0\\3.6417,0,0.036683,0,0,0,0,0,0.09121,0,0,0,0\\3.75,0,0.03736,0,0,0,0,0,0.092658,0,0,0,0\\3.8583,0,0.03805,0,0,0,0,0,0.094141,0,0,0,0\\3.9667,0,0.038753,0,0,0,0,0,0.09566,0,0,0,0\\4.0667,0,0.039412,0,0,0,0,0,0.097092,0,0,0,0\\4.1667,0,0.040082,0,0,0,0.028573,0,0.098553,0,0,0,0\\4.2667,0,0.040762,0,0,0,0.02898,0,0.10004,0,0,0.063971,0\\4.3667,0,0.041451,0,0,0,0.029398,0,0.10156,0,0,0.06477,0\\4.4667,0,0.042149,0,0,0,0.029826,0,0.10311,0,0,0.065587,0\\4.5667,0,0.042855,0,0,0,0.030263,0,0.10468,0,0,0.066423,0\\4.6667,0,0.043571,0,0,0.043536,0.030711,0,0.10628,0,0,0.067278,0\\4.7667,0,0.044294,0,0,0.044103,0.031168,0,0.1079,0,0,0.06815,0\\4.8667,0,0.045024,0,0.023031,0.044685,0.031635,0.023831,0.10955,0,0,0.069041,0\\4.9667,0,0.045761,0,0.023329,0.045281,0.10734,0.024139,0.11122,0,0,0.06995,0\\5.0667,0,0.046505,0,0.023634,0.04589,0.10876,0.024455,0.11291,0,0,0.070875,0\\5.1667,0,0.047256,0,0.023946,0.046513,0.1102,0.080989,0.11463,0,0.032904,0.071818,0\\5.2667,0,0.048011,0,0.024264,0.04715,0.11167,0.082018,0.11636,0,0.033267,0.072777,0\\5.3667,0,0.048772,0,0.024589,0.0478,0.11318,0.083073,0.11812,0,0.033637,0.073753,0\\5.4667,0,0.049538,0,0.024921,0.048464,0.11472,0.084151,0.17306,0,0.034014,0.074744,0\\5.5667,0,0.050308,0,0.046566,0.04914,0.11628,0.085254,0.17539,0,0.057678,0.12457,0\\5.6667,0,0.051082,0,0.047165,0.049829,0.11788,0.08638,0.17774,0,0.058316,0.1261,0\\5.7667,0,0.051859,0,0.047774,0.050531,0.1195,0.08753,0.18011,0,0.058963,0.12765,0.041397\\5.8667,0,0.052638,0,0.048394,0.051244,0.12115,0.088704,0.18251,0,0.059621,0.12922,0.041883\\5.9667,0,0.05342,0,0.049025,0.05197,0.12283,0.089899,0.18493,0,0.060288,0.13081,0.066599\\6.0667,0,0.054204,0,0.049666,0.052706,0.12453,0.091117,0.18737,0,0.060965,0.13243,0.06739\\6.1667,0,0.054989,0,0.10822,0.053454,0.12626,0.092356,0.18983,0,0.06165,0.13406,0.068197\\6.2667,0,0.055775,0,0.10948,0.054212,0.12801,0.093617,0.21665,0,0.062345,0.17924,0.069018\\6.3667,0,0.056562,0,0.11076,0.05498,0.12979,0.094897,0.21937,0,0.063047,0.18132,0.069853\\6.4667,0,0.057348,0,0.11206,0.055758,0.13159,0.096197,0.2221,0,0.063756,0.18343,0.070702\\6.5667,0,0.058134,0,0.11338,0.056545,0.13342,0.097516,0.22485,0,0.064473,0.18556,0.071565\\6.6667,0.027083,0.058919,0,0.11472,0.05734,0.13526,0.098853,0.22762,0,0.11763,0.1877,0.07244\\6.7667,0.027377,0.059703,0,0.11607,0.058144,0.13712,0.10021,0.2304,0,0.13987,0.18987,0.073328\\6.8667,0.027676,0.060484,0,0.11744,0.13057,0.139,0.10158,0.23319,0,0.14125,0.19205,0.074227\\6.9667,0.027981,0.061264,0,0.15877,0.13201,0.1409,0.10296,0.23599,0,0.14264,0.19425,0.11777\\7.0667,0.028291,0.062041,0,0.16055,0.13347,0.14281,0.10436,0.2388,0,0.14405,0.19646,0.11911\\7.1667,0.028605,0.062815,0,0.16234,0.13494,0.14474,0.10578,0.24161,0,0.14546,0.19869,0.12048\\7.2667,0.028925,0.063585,0,0.16415,0.13642,0.19633,0.1072,0.24443,0,0.14688,0.20093,0.12186\\7.3667,0.029249,0.064352,0.058607,0.16597,0.13793,0.19871,0.10864,0.24726,0,0.23388,0.20318,0.12325\\7.4667,0.029577,0.084535,0.059078,0.16781,0.13944,0.20111,0.11009,0.25009,0,0.2359,0.24265,0.12465\\7.5667,0.029909,0.12778,0.059554,0.16967,0.14097,0.20353,0.11155,0.25292,0.033757,0.23794,0.24519,0.12607\\7.6667,0.030246,0.16787,0.060037,0.17153,0.14251,0.20597,0.11302,0.25575,0.034078,0.24,0.24775,0.1275\\7.7667,0.030585,0.22309,0.080084,0.17341,0.14407,0.20842,0.11449,0.27903,0.034405,0.24206,0.25031,0.12894\\7.8667,0.030929,0.22477,0.080732,0.1753,0.14563,0.21088,0.11597,0.28199,0.034736,0.24413,0.25288,0.13039\\7.9667,0.082296,0.2506,0.081386,0.1772,0.1472,0.21335,0.11746,0.28495,0.035072,0.24622,0.25545,0.15369\\8.075,0.083145,0.25256,0.11309,0.17927,0.14891,0.21604,0.11908,0.28815,0.035442,0.24848,0.25824,0.20461\\8.1833,0.084002,0.25451,0.11405,0.18134,0.15064,0.21874,0.17312,0.29134,0.1139,0.25075,0.26103,0.2068\\8.2917,0.084867,0.27996,0.11502,0.18342,0.15237,0.25579,0.17516,0.29452,0.16421,0.25303,0.26382,0.20901\\8.4,0.085738,0.28202,0.11599,0.1855,0.1541,0.25878,0.17721,0.2977,0.16576,0.25531,0.26661,0.21123\\8.5083,0.086615,0.30895,0.11697,0.18759,0.15584,0.26177,0.17927,0.30086,0.16734,0.2576,0.26939,0.21346\\8.6167,0.087498,0.31112,0.14733,0.22093,0.15759,0.26477,0.18133,0.304,0.20317,0.28571,0.27218,0.25056\\8.725,0.088385,0.31329,0.14853,0.22323,0.15933,0.26777,0.18339,0.30714,0.20507,0.28814,0.27495,0.25305\\8.8333,0.089276,0.38277,0.14973,0.22553,0.16108,0.27078,0.18546,0.31026,0.207,0.29057,0.27772,0.25555\\8.9417,0.09017,0.38521,0.15094,0.22783,0.16283,0.27379,0.18753,0.31336,0.20895,0.293,0.28048,0.25806\\9.05,0.13249,0.38764,0.15215,0.23013,0.16457,0.2768,0.18959,0.31644,0.21092,0.29542,0.28322,0.26057\\9.1583,0.16605,0.39007,0.15337,0.23242,0.2025,0.27981,0.19166,0.3195,0.2129,0.29783,0.28596,0.30561\\9.2667,0.16745,0.39248,0.15459,0.2347,0.20444,0.28281,0.19372,0.32255,0.21489,0.30024,0.28868,0.30839\\9.375,0.16886,0.39488,0.15581,0.25656,0.20637,0.28581,0.19578,0.32557,0.2169,0.30264,0.29138,0.31117\\9.4833,0.17027,0.39726,0.15704,0.25894,0.20831,0.2888,0.19784,0.32857,0.21892,0.34226,0.29407,0.31394\\9.5917,0.23113,0.39964,0.15826,0.26131,0.21024,0.29178,0.24665,0.33154,0.22095,0.3448,0.29674,0.31672\\9.7,0.23288,0.402,0.15948,0.26367,0.21216,0.29475,0.24895,0.33449,0.22299,0.34732,0.2994,0.31949\\9.8083,0.27933,0.40434,0.16071,0.30797,0.21408,0.29771,0.25125,0.33742,0.22504,0.34984,0.30203,0.32225\\9.9167,0.28133,0.42141,0.16193,0.3105,0.21598,0.30066,0.25353,0.34032,0.22709,0.35234,0.30465,0.32501\\10.025,0.28333,0.42377,0.20911,0.31302,0.21788,0.3036,0.25581,0.34319,0.22914,0.35483,0.30724,0.32776\\10.133,0.28534,0.42611,0.32224,0.31552,0.21977,0.30652,0.25808,0.34604,0.23119,0.35731,0.30981,0.3305\\10.242,0.28734,0.42844,0.36401,0.31801,0.22165,0.30942,0.30274,0.34886,0.23325,0.35976,0.31236,0.33323\\10.35,0.28934,0.43075,0.36598,0.34938,0.22351,0.31231,0.30518,0.35165,0.23531,0.3622,0.34006,0.33595\\10.458,0.29134,0.46979,0.36796,0.35195,0.22536,0.31518,0.30762,0.35441,0.23736,0.36463,0.34264,0.33865\\10.567,0.29333,0.52206,0.36993,0.3545,0.2272,0.31803,0.31004,0.35714,0.23941,0.42284,0.3452,0.36292\\10.675,0.29532,0.52451,0.37191,0.35703,0.22903,0.32086,0.31245,0.39795,0.24145,0.42539,0.34774,0.36569\\10.783,0.29729,0.52693,0.40648,0.35955,0.23084,0.32367,0.31484,0.45272,0.24349,0.42792,0.35025,0.36844\\10.892,0.34774,0.52933,0.40855,0.36204,0.23263,0.32645,0.31723,0.47367,0.24552,0.43043,0.35274,0.37117\\11,0.34988,0.53172,0.44247,0.36452,0.23441,0.32922,0.31959,0.4766,0.24754,0.45864,0.3552,0.37388\\11.108,0.352,0.53408,0.44463,0.36697,0.26663,0.33196,0.32194,0.47949,0.24955,0.46118,0.35763,0.37657\\11.217,0.35412,0.53642,0.44677,0.3694,0.26846,0.33468,0.32428,0.48236,0.25155,0.51832,0.36004,0.40365\\11.325,0.35623,0.53874,0.44892,0.37181,0.27028,0.33737,0.32659,0.48519,0.28304,0.52093,0.36242,0.40637\\11.433,0.41762,0.57095,0.45105,0.37419,0.27208,0.34004,0.32889,0.488,0.28513,0.52353,0.38782,0.40908\\11.542,0.41987,0.57328,0.45318,0.37655,0.27387,0.34268,0.33117,0.49077,0.28721,0.54422,0.39019,0.41176\\11.65,0.4221,0.57559,0.45529,0.37889,0.32878,0.3453,0.33343,0.49352,0.28927,0.54682,0.39254,0.41442\\11.758,0.42431,0.57788,0.4574,0.3812,0.33065,0.34789,0.3565,0.49623,0.29132,0.54939,0.39486,0.41705\\11.867,0.42652,0.58015,0.4595,0.4624,0.33251,0.35046,0.39517,0.49891,0.29335,0.55194,0.39715,0.41966\\11.975,0.44835,0.58239,0.46158,0.46485,0.33435,0.38701,0.39753,0.52882,0.32314,0.55447,0.39942,0.42224\\12.083,0.45057,0.58462,0.46366,0.46727,0.33616,0.38961,0.39986,0.53149,0.32523,0.55698,0.40166,0.4248\\12.192,0.45278,0.58682,0.46572,0.46967,0.4127,0.39219,0.40217,0.53414,0.32729,0.58993,0.46015,0.42734\\12.3,0.45497,0.589,0.46776,0.48509,0.41464,0.39473,0.40446,0.53676,0.32933,0.59243,0.46243,0.42984\\12.408,0.45715,0.59116,0.4698,0.48746,0.41656,0.39725,0.40673,0.53934,0.33136,0.59492,0.46469,0.43232\\12.517,0.45931,0.60847,0.47182,0.48981,0.41846,0.39974,0.43085,0.54189,0.33337,0.59738,0.46692,0.43477\\12.625,0.46145,0.61059,0.47382,0.49214,0.42034,0.40221,0.43312,0.54442,0.33536,0.59981,0.46912,0.4372\\12.733,0.46357,0.6127,0.47581,0.49444,0.4222,0.40464,0.43538,0.54691,0.33732,0.60223,0.4713,0.4396\\12.842,0.46568,0.61478,0.47778,0.49671,0.42405,0.42166,0.43761,0.54937,0.33927,0.60462,0.47345,0.44197\\12.95,0.46776,0.61683,0.47974,0.49896,0.42587,0.42407,0.43982,0.5518,0.3797,0.64427,0.47557,0.44431\\13.058,0.46983,0.61887,0.48168,0.50118,0.42768,0.42645,0.442,0.5542,0.38168,0.64666,0.509,0.44663\\13.167,0.47187,0.62088,0.48361,0.50338,0.50903,0.4288,0.44417,0.55657,0.38364,0.64902,0.5111,0.44892\\13.275,0.4739,0.62287,0.48551,0.50555,0.51089,0.46496,0.44631,0.5589,0.38557,0.65136,0.51317,0.45118\\13.383,0.4759,0.62484,0.48741,0.5077,0.51274,0.46731,0.48725,0.56121,0.38749,0.65368,0.51521,0.48364\\13.492,0.49533,0.62679,0.48928,0.50982,0.51456,0.46964,0.4894,0.56349,0.38938,0.65597,0.51723,0.48589\\13.6,0.49731,0.62871,0.49113,0.51191,0.51637,0.49443,0.49152,0.56574,0.39125,0.65824,0.51922,0.48811\\13.708,0.49928,0.63062,0.49297,0.51398,0.51816,0.49673,0.49363,0.56795,0.41794,0.66049,0.52119,0.4903\\13.817,0.50122,0.6325,0.51022,0.51602,0.51994,0.49901,0.49571,0.57014,0.4198,0.66271,0.52314,0.49246\\13.925,0.5243,0.63436,0.51204,0.51804,0.52169,0.50126,0.49776,0.5723,0.42163,0.66491,0.56651,0.4946\\14.033,0.52622,0.6362,0.51384,0.52003,0.52343,0.50348,0.4998,0.57443,0.42345,0.66709,0.56843,0.49671\\14.142,0.52812,0.63802,0.51562,0.522,0.52514,0.58628,0.50182,0.57653,0.42524,0.66924,0.57033,0.49879\\14.25,0.53,0.63982,0.51738,0.52394,0.52684,0.58853,0.50381,0.59848,0.42701,0.67137,0.5722,0.50085\\14.358,0.53186,0.64159,0.51912,0.52585,0.52852,0.59076,0.50578,0.60054,0.42876,0.67348,0.57405,0.52844\\14.467,0.5337,0.64335,0.52085,0.52775,0.53019,0.59296,0.50773,0.63476,0.43049,0.67557,0.57588,0.53047\\14.575,0.53552,0.64508,0.52256,0.58139,0.53183,0.59514,0.50965,0.63677,0.43219,0.67763,0.57768,0.53248\\14.683,0.53732,0.64679,0.52425,0.58326,0.53346,0.5973,0.51156,0.63876,0.48322,0.67967,0.57946,0.53446\\14.792,0.5391,0.64849,0.52592,0.62313,0.53506,0.59944,0.51344,0.64072,0.52034,0.68169,0.58122,0.53641\\14.9,0.54086,0.65016,0.52757,0.62497,0.58589,0.60155,0.5153,0.64266,0.52205,0.68368,0.58296,0.53834\\15.008,0.56242,0.65182,0.52921,0.62678,0.58747,0.60364,0.51714,0.64457,0.52373,0.68566,0.58467,0.54024\\15.117,0.56415,0.65345,0.55816,0.62858,0.58903,0.60571,0.51896,0.64646,0.5254,0.68761,0.58636,0.54212\\15.225,0.56585,0.65506,0.55976,0.63035,0.59057,0.60775,0.54471,0.64832,0.52705,0.68954,0.58803,0.54397\\15.333,0.56754,0.65666,0.56135,0.63211,0.5921,0.60977,0.54649,0.65015,0.52867,0.69145,0.58968,0.5458\\15.442,0.5692,0.65823,0.56292,0.63384,0.59362,0.61177,0.54826,0.65196,0.53028,0.69334,0.60042,0.59093\\15.55,0.57085,0.65979,0.56447,0.63555,0.59511,0.61375,0.55001,0.65375,0.53187,0.69521,0.60202,0.62639\\15.658,0.57247,0.66133,0.566,0.63724,0.59659,0.6157,0.55173,0.65551,0.53344,0.69705,0.60361,0.62816\\15.767,0.57407,0.66285,0.56751,0.6389,0.59805,0.63979,0.55344,0.65725,0.53499,0.69888,0.60518,0.6299\\15.875,0.57566,0.66435,0.56901,0.64055,0.5995,0.64171,0.55512,0.65897,0.53653,0.70068,0.60672,0.63163\\15.983,0.57722,0.66583,0.59441,0.64218,0.60093,0.64361,0.55679,0.66066,0.55463,0.70247,0.60825,0.63333\\16.092,0.57877,0.66729,0.59587,0.67252,0.60235,0.64549,0.55843,0.66233,0.55612,0.70423,0.62325,0.63502\\16.2,0.5803,0.66874,0.59731,0.67411,0.60375,0.64735,0.56006,0.66398,0.60919,0.70598,0.62474,0.63668\\16.308,0.5818,0.70599,0.59874,0.71628,0.60513,0.64919,0.56167,0.6656,0.61065,0.7077,0.6262,0.63832\\16.417,0.58329,0.70739,0.60015,0.71782,0.6065,0.65101,0.56325,0.66721,0.61209,0.70941,0.62765,0.63994\\16.525,0.58476,0.70877,0.60154,0.71934,0.60785,0.65281,0.56482,0.66879,0.61352,0.71109,0.62908,0.67244\\16.633,0.58621,0.71014,0.60292,0.72085,0.60919,0.65459,0.56637,0.67035,0.61493,0.71276,0.63049,0.67402\\16.742,0.58765,0.71149,0.60428,0.72234,0.61051,0.65635,0.5679,0.67189,0.61633,0.71441,0.63188,0.67557\\16.85,0.58906,0.71282,0.60563,0.72382,0.61182,0.65809,0.56942,0.68703,0.61771,0.71604,0.63326,0.67711\\16.958,0.59046,0.71414,0.60696,0.72527,0.61311,0.65981,0.57091,0.68853,0.61907,0.71765,0.663,0.67863\\17.067,0.59184,0.71544,0.60828,0.72671,0.64771,0.66151,0.57239,0.69,0.62042,0.71924,0.66432,0.68013\\17.175,0.5932,0.71673,0.60958,0.72814,0.64896,0.6632,0.57385,0.69146,0.62176,0.72082,0.66564,0.68162\\17.283,0.59454,0.718,0.61087,0.72955,0.6502,0.66486,0.57529,0.69289,0.62307,0.72237,0.66693,0.68308\\17.392,0.59587,0.71926,0.61214,0.73094,0.65142,0.66651,0.57671,0.69431,0.62438,0.72391,0.66821,0.68453\\17.5,0.62704,0.7205,0.61339,0.73231,0.65263,0.66814,0.57812,0.69571,0.62567,0.72544,0.66947,0.68596\\17.608,0.62832,0.72173,0.61463,0.73367,0.65383,0.66975,0.57951,0.69709,0.66673,0.72694,0.67072,0.68737\\17.717,0.62959,0.72294,0.61586,0.73501,0.65501,0.67134,0.59782,0.73408,0.66797,0.72843,0.67196,0.68877\\17.825,0.63083,0.72414,0.61707,0.73634,0.65618,0.67291,0.59918,0.73542,0.6692,0.7299,0.67317,0.69015\\17.933,0.63207,0.72532,0.61827,0.73765,0.65734,0.67447,0.60051,0.73674,0.67041,0.73135,0.67438,0.69151\\18.042,0.65664,0.72649,0.61945,0.73895,0.65848,0.67601,0.60184,0.73803,0.67161,0.73279,0.67557,0.69286\\18.15,0.65784,0.72765,0.62062,0.74023,0.65961,0.67753,0.60314,0.73932,0.6728,0.75987,0.67674,0.69419\\18.258,0.65902,0.72879,0.62178,0.7415,0.66073,0.67904,0.60443,0.74059,0.67398,0.76127,0.6779,0.69551\\18.367,0.66018,0.72992,0.62292,0.74275,0.66184,0.68053,0.6057,0.75509,0.67514,0.76266,0.67905,0.69681\\18.475,0.66133,0.73104,0.62405,0.74399,0.66293,0.682,0.60696,0.75632,0.67629,0.76403,0.68018,0.69809\\18.583,0.66247,0.73214,0.62517,0.74522,0.66401,0.68346,0.63587,0.75754,0.67743,0.76538,0.6813,0.69936\\18.692,0.66359,0.73323,0.62627,0.74643,0.66508,0.6849,0.63709,0.75874,0.67856,0.76672,0.68241,0.70061\\18.8,0.6647,0.73431,0.62736,0.74763,0.66614,0.68633,0.63829,0.75993,0.67967,0.76805,0.6835,0.70185\\18.908,0.6801,0.73537,0.62844,0.74881,0.68473,0.68774,0.66039,0.7611,0.68078,0.76936,0.71612,0.70308\\19.017,0.70884,0.73642,0.6295,0.74998,0.68575,0.68913,0.66155,0.76226,0.68187,0.77066,0.71717,0.70429\\19.125,0.70989,0.73746,0.63055,0.75114,0.68676,0.69051,0.6627,0.7634,0.68295,0.77194,0.71821,0.70548\\19.233,0.71092,0.73849,0.63159,0.75228,0.68776,0.69188,0.67728,0.76453,0.68401,0.77321,0.71923,0.70666\\19.342,0.71194,0.73951,0.67439,0.75341,0.68875,0.69323,0.6784,0.76564,0.68507,0.77447,0.72025,0.70783\\19.45,0.71295,0.74051,0.67536,0.75453,0.68973,0.69456,0.67951,0.76675,0.68612,0.77571,0.72125,0.70899\\19.558,0.71395,0.74151,0.68983,0.75564,0.69069,0.69588,0.6806,0.76783,0.68715,0.77694,0.72224,0.71013\\19.667,0.71494,0.74249,0.69078,0.75673,0.69165,0.69719,0.68169,0.76891,0.68817,0.77815,0.72322,0.71125\\19.775,0.71591,0.74346,0.69172,0.75781,0.69259,0.69848,0.68276,0.76997,0.68918,0.77936,0.72419,0.71237\\19.883,0.71688,0.74441,0.69264,0.75888,0.69353,0.69976,0.68382,0.77102,0.70532,0.78055,0.72515,0.71347\\19.992,0.71783,0.74536,0.69356,0.75994,0.69445,0.70102,0.68486,0.77206,0.7063,0.78172,0.72609,0.71456\\20.1,0.71877,0.7463,0.69447,0.76098,0.69537,0.70227,0.6859,0.77308,0.70728,0.78289,0.72703,0.71564\\20.208,0.7197,0.74723,0.73027,0.76201,0.71409,0.70351,0.68693,0.7741,0.70824,0.78404,0.72796,0.7167\\20.317,0.72062,0.74814,0.73113,0.76304,0.71497,0.70473,0.68794,0.7751,0.70919,0.78518,0.72887,0.71775\\20.425,0.72153,0.74905,0.73198,0.76405,0.71584,0.70594,0.68894,0.77609,0.71951,0.78631,0.72978,0.71879\\20.533,0.72243,0.74994,0.73282,0.76505,0.71671,0.70714,0.68993,0.77706,0.72044,0.78743,0.73068,0.71982\\20.642,0.72332,0.75083,0.73366,0.76604,0.71756,0.70832,0.72802,0.77803,0.72135,0.78853,0.73156,0.72084\\20.75,0.7242,0.7517,0.73448,0.76702,0.7184,0.7095,0.72896,0.77898,0.72226,0.78963,0.73244,0.72184\\20.858,0.72507,0.75257,0.7353,0.76798,0.71924,0.71066,0.7299,0.77993,0.72316,0.79071,0.75077,0.72283\\20.967,0.72593,0.75342,0.73611,0.76894,0.72007,0.7118,0.73082,0.78086,0.72405,0.79178,0.75162,0.72382\\21.075,0.72678,0.75427,0.73691,0.76989,0.72088,0.71294,0.73174,0.78178,0.72493,0.79284,0.77126,0.72479\\21.183,0.72762,0.7551,0.73771,0.77082,0.72169,0.71406,0.73264,0.78269,0.7258,0.79389,0.77207,0.72575\\21.292,0.72845,0.75593,0.73849,0.77175,0.72249,0.71517,0.73354,0.78359,0.72666,0.79493,0.77288,0.7267\\21.4,0.74801,0.75675,0.73927,0.77267,0.72329,0.71627,0.73443,0.78448,0.72751,0.79595,0.77367,0.72764\\21.508,0.7488,0.75756,0.74004,0.77357,0.72407,0.71736,0.73531,0.78536,0.72836,0.79697,0.77446,0.72857\\21.617,0.74959,0.75836,0.7408,0.77447,0.72484,0.71843,0.73618,0.78623,0.72919,0.79798,0.77524,0.72948\\21.725,0.76646,0.75915,0.74155,0.77536,0.72561,0.7195,0.73704,0.78709,0.73002,0.79897,0.77601,0.73039\\21.833,0.76722,0.75993,0.75294,0.77623,0.72637,0.73599,0.73789,0.78794,0.73084,0.79996,0.77677,0.74752\\21.942,0.76797,0.7607,0.75367,0.7771,0.72712,0.73703,0.73874,0.78878,0.73165,0.80094,0.77752,0.7484\\22.05,0.76872,0.76147,0.75439,0.77796,0.72787,0.73805,0.73957,0.78961,0.73245,0.8019,0.77827,0.74926\\22.158,0.76945,0.77665,0.75511,0.77881,0.7286,0.73906,0.7404,0.79044,0.73325,0.80286,0.77901,0.75012\\22.267,0.77018,0.77738,0.75582,0.77965,0.72933,0.74006,0.74122,0.79125,0.73403,0.80381,0.78979,0.75097\\22.375,0.7709,0.80154,0.75653,0.78049,0.73005,0.74106,0.74203,0.79205,0.73481,0.80475,0.7905,0.75181\\22.483,0.77162,0.80224,0.75722,0.78131,0.73076,0.74204,0.74284,0.79285,0.73559,0.80567,0.79122,0.75264\\22.592,0.79438,0.80293,0.75791,0.78213,0.73147,0.74301,0.74363,0.79364,0.73635,0.80659,0.79192,0.75346\\22.7,0.79506,0.80362,0.7586,0.78293,0.73217,0.74397,0.74442,0.79441,0.73711,0.8075,0.79262,0.75428\\22.808,0.79573,0.8043,0.75927,0.78373,0.73286,0.74492,0.7452,0.79518,0.73786,0.82392,0.79331,0.75508\\22.917,0.7964,0.80498,0.75994,0.78452,0.73354,0.74587,0.74597,0.79595,0.7386,0.8248,0.79399,0.75588\\23.025,0.79706,0.80564,0.76061,0.7853,0.73422,0.7468,0.74674,0.7967,0.73933,0.82568,0.79467,0.75666\\23.133,0.79772,0.8063,0.76127,0.78608,0.73489,0.74772,0.74749,0.79744,0.74006,0.82654,0.79534,0.75744\\23.242,0.79837,0.80696,0.76192,0.78685,0.73555,0.74864,0.74824,0.79818,0.74078,0.8274,0.796,0.75821\\23.35,0.79901,0.8076,0.76256,0.7876,0.73621,0.74954,0.76731,0.79891,0.74149,0.82825,0.79666,0.75898\\23.458,0.79964,0.80824,0.7632,0.78836,0.73686,0.75044,0.76803,0.79963,0.7422,0.82909,0.79731,0.75973\\23.567,0.80027,0.80888,0.76383,0.7891,0.7375,0.75133,0.76875,0.80034,0.7429,0.82992,0.79795,0.76048\\23.675,0.80089,0.80951,0.76446,0.78983,0.73814,0.75221,0.76946,0.80105,0.74359,0.83075,0.79859,0.76122\\23.783,0.80151,0.81013,0.76508,0.79056,0.73877,0.75308,0.77016,0.80175,0.74428,0.83157,0.79923,0.76195\\23.892,0.80212,0.81074,0.7657,0.79128,0.7394,0.75394,0.77085,0.80244,0.74496,0.83238,0.79985,0.76268\\24,0.80272,0.81135,0.76631,0.792,0.74001,0.75479,0.77154,0.80312,0.74563,0.83318,0.80048,0.76339\\24.108,0.80332,0.81195,0.76691,0.79271,0.74062,0.75564,0.77223,0.8038,0.7463,0.83397,0.80109,0.7641\\24.217,0.80391,0.81255,0.76751,0.79341,0.74123,0.75647,0.7729,0.80447,0.74696,0.83476,0.8017,0.7648\\24.325,0.8045,0.81314,0.7681,0.7941,0.74183,0.7573,0.77357,0.80513,0.74761,0.83554,0.80231,0.7655\\24.433,0.82984,0.81373,0.76869,0.79478,0.74242,0.75812,0.77424,0.80579,0.74826,0.83631,0.8029,0.76619\\24.542,0.8304,0.81431,0.76927,0.79546,0.74301,0.75893,0.7749,0.80644,0.7489,0.83708,0.8035,0.76687\\24.65,0.83094,0.81488,0.76985,0.79614,0.74359,0.75974,0.77555,0.80708,0.74954,0.83784,0.80409,0.76754\\24.758,0.83149,0.81545,0.77042,0.7968,0.74417,0.76053,0.77619,0.80772,0.75017,0.83859,0.82177,0.76821\\24.867,0.83202,0.81601,0.77099,0.79746,0.74474,0.76132,0.77683,0.80835,0.75079,0.83933,0.82234,0.76887\\24.975,0.83256,0.81657,0.77155,0.79812,0.76026,0.7621,0.77747,0.80897,0.75141,0.84007,0.8229,0.76953\\25.083,0.83309,0.81712,0.7721,0.79876,0.7608,0.76288,0.7781,0.80959,0.77062,0.8408,0.82346,0.77017\\25.192,0.83361,0.81767,0.77265,0.79941,0.76135,0.76364,0.77872,0.8102,0.79034,0.84153,0.82401,0.77081\\25.3,0.83413,0.81821,0.7732,0.80004,0.76188,0.7644,0.77934,0.81081,0.79091,0.84224,0.82455,0.77145\\25.408,0.83464,0.84316,0.77374,0.80067,0.76241,0.76515,0.77995,0.81141,0.79147,0.84295,0.82509,0.77208\\25.517,0.83515,0.84367,0.77428,0.80129,0.76294,0.7659,0.78055,0.812,0.79203,0.84366,0.82563,0.7727\\25.625,0.83566,0.84418,0.77481,0.80191,0.76346,0.76663,0.78116,0.81259,0.79259,0.84436,0.82616,0.77332\\25.733,0.83616,0.84468,0.77533,0.80252,0.76398,0.76736,0.78175,0.81317,0.79314,0.84505,0.82669,0.77393\\25.842,0.83665,0.84518,0.77585,0.80313,0.76449,0.76809,0.78234,0.81374,0.79368,0.84574,0.82721,0.77453\\25.95,0.83715,0.84567,0.78844,0.80372,0.77935,0.7688,0.78293,0.81432,0.79422,0.84642,0.82773,0.77513\\26.058,0.83763,0.84616,0.78894,0.80432,0.77984,0.76951,0.78351,0.81488,0.79476,0.84709,0.82824,0.77572\\26.167,0.83812,0.84664,0.78944,0.80491,0.78032,0.77022,0.78408,0.81544,0.79529,0.84776,0.82875,0.77631\\26.275,0.8386,0.84712,0.78993,0.80549,0.7808,0.77091,0.78465,0.81599,0.81389,0.84842,0.82926,0.77689\\26.383,0.83907,0.8476,0.79042,0.81892,0.78128,0.7716,0.78521,0.81654,0.81439,0.84908,0.82976,0.77747\\26.492,0.83954,0.84807,0.79091,0.81948,0.78175,0.77229,0.78577,0.81709,0.8149,0.84973,0.83025,0.77804\\26.6,0.84001,0.84854,0.79139,0.82004,0.78222,0.77297,0.78633,0.81762,0.8154,0.85038,0.83075,0.7786\\26.708,0.84047,0.849,0.79186,0.8206,0.80578,0.77364,0.78688,0.81816,0.81589,0.85102,0.83123,0.77916\\26.817,0.84093,0.84946,0.79234,0.82114,0.80621,0.7743,0.78742,0.81869,0.81638,0.85165,0.83172,0.77971\\26.925,0.86446,0.84991,0.79281,0.8392,0.80664,0.77496,0.78796,0.81921,0.81687,0.85228,0.8322,0.78026\\27.033,0.8649,0.85037,0.79327,0.83972,0.80707,0.77561,0.7885,0.81973,0.81735,0.8529,0.83267,0.78081\\27.142,0.86532,0.85081,0.79373,0.86072,0.8075,0.77626,0.78903,0.82024,0.81783,0.85352,0.83315,0.78134\\27.25,0.86575,0.85126,0.79419,0.86122,0.80792,0.7769,0.78955,0.82075,0.81831,0.85413,0.83361,0.78188\\27.358,0.86617,0.8517,0.79464,0.86171,0.80834,0.77754,0.79008,0.82125,0.81878,0.85474,0.83408,0.79744\\27.467,0.86659,0.85213,0.79509,0.86221,0.80875,0.77816,0.79059,0.82175,0.81924,0.85534,0.83454,0.79795\\27.575,0.867,0.85256,0.80452,0.86269,0.80916,0.77879,0.79111,0.82225,0.81971,0.85594,0.835,0.79845\\27.683,0.86742,0.85299,0.80495,0.86318,0.80957,0.77941,0.79162,0.82274,0.82017,0.85653,0.83545,0.79895\\27.792,0.86782,0.85342,0.80538,0.86366,0.80998,0.78002,0.79212,0.82322,0.82062,0.85712,0.8359,0.79945\\27.9,0.86823,0.85384,0.80581,0.86413,0.81038,0.78063,0.79262,0.82371,0.82108,0.8577,0.83634,0.79994\\28.008,0.86863,0.85425,0.80623,0.86461,0.81077,0.78123,0.79311,0.82418,0.82153,0.85828,0.83679,0.80043\\28.117,0.86903,0.85467,0.80665,0.86507,0.81117,0.78182,0.79361,0.82466,0.82197,0.85885,0.83723,0.80091\\28.225,0.86943,0.85508,0.80707,0.86554,0.81156,0.78241,0.79409,0.82512,0.82241,0.85942,0.83766,0.80139\\28.333,0.86982,0.85548,0.80748,0.866,0.81194,0.783,0.79458,0.82559,0.82285,0.85998,0.83809,0.80186\\28.442,0.87021,0.85589,0.80789,0.86645,0.81233,0.78358,0.79506,0.82605,0.82329,0.86054,0.83852,0.80233\\28.55,0.87059,0.85629,0.8083,0.86691,0.81271,0.78415,0.79553,0.8265,0.82372,0.8611,0.83895,0.8028\\28.658,0.87098,0.85668,0.8087,0.86736,0.81309,0.78472,0.796,0.82696,0.82415,0.86164,0.83937,0.80326\\28.767,0.87136,0.85708,0.8091,0.8678,0.81346,0.78821,0.79647,0.8274,0.82457,0.86219,0.83979,0.80372\\28.875,0.87174,0.85747,0.80949,0.86824,0.81383,0.78877,0.79693,0.82785,0.82499,0.86273,0.8402,0.80417\\28.983,0.87211,0.85785,0.80989,0.86868,0.8142,0.78932,0.79739,0.82829,0.82541,0.86327,0.84061,0.80462\\29.092,0.87248,0.85824,0.81028,0.86912,0.81456,0.78987,0.79785,0.82873,0.82582,0.8638,0.84102,0.80507\\29.2,0.87285,0.85862,0.81066,0.86955,0.83596,0.79041,0.7983,0.82916,0.82623,0.86433,0.84143,0.80551\\29.308,0.87322,0.859,0.81105,0.86997,0.8363,0.79095,0.79875,0.82959,0.82664,0.86485,0.84183,0.80595\\29.417,0.87358,0.85937,0.81143,0.8704,0.83664,0.79149,0.79919,0.83001,0.82705,0.86537,0.84223,0.80638\\29.525,0.87394,0.85974,0.8118,0.87082,0.83697,0.79202,0.79963,0.83043,0.82745,0.86588,0.84262,0.80681\\29.633,0.8743,0.86011,0.81218,0.87124,0.83731,0.79254,0.80007,0.83085,0.82785,0.86639,0.84301,0.80724\\29.742,0.87466,0.86048,0.81255,0.87165,0.83764,0.79306,0.80051,0.83127,0.82824,0.8669,0.8434,0.80766\\29.85,0.87501,0.86084,0.81292,0.87206,0.83796,0.79358,0.80094,0.83168,0.82864,0.8674,0.84379,0.80808\\29.958,0.87536,0.8612,0.81328,0.87247,0.83829,0.79409,0.80136,0.83208,0.82903,0.8679,0.84418,0.80849\\30.067,0.87571,0.86155,0.827,0.87288,0.83861,0.7946,0.80179,0.83249,0.82941,0.8684,0.84456,0.8089\\30.175,0.87605,0.86191,0.82735,0.87328,0.83893,0.7951,0.80221,0.84571,0.8298,0.86889,0.84493,0.80931\\30.283,0.87639,0.86226,0.82769,0.87368,0.83925,0.7956,0.80262,0.8461,0.83018,0.86937,0.84531,0.80972\\30.392,0.87673,0.86261,0.82804,0.87407,0.83956,0.79609,0.80304,0.84648,0.83056,0.86986,0.84568,0.81012\\30.5,0.87707,0.86295,0.82838,0.87447,0.83988,0.79658,0.80345,0.84686,0.83093,0.87034,0.84605,0.82025\\30.608,0.87741,0.86329,0.82871,0.87486,0.84019,0.79707,0.80385,0.84724,0.8313,0.87081,0.84642,0.82063\\30.717,0.87774,0.86363,0.82905,0.87524,0.8405,0.79755,0.80426,0.84762,0.83167,0.87128,0.84678,0.82102\\30.825,0.87807,0.86397,0.82938,0.87563,0.8408,0.79803,0.80466,0.84799,0.83204,0.87175,0.84714,0.8214\\30.933,0.8784,0.86431,0.82971,0.87601,0.8411,0.7985,0.80506,0.84836,0.8324,0.87222,0.8475,0.82177\\31.042,0.87872,0.86464,0.83004,0.87639,0.84141,0.79897,0.80545,0.84873,0.83276,0.87268,0.84786,0.82215\\31.15,0.87904,0.86497,0.83036,0.87676,0.8417,0.79944,0.80584,0.86137,0.83312,0.87313,0.84821,0.82252\\31.258,0.87937,0.8653,0.83069,0.87713,0.842,0.7999,0.80623,0.86172,0.83348,0.87359,0.84856,0.82288\\31.367,0.87968,0.86562,0.83101,0.8775,0.8423,0.80036,0.80661,0.86206,0.83383,0.87404,0.84891,0.82325\\31.475,0.88,0.86594,0.83132,0.87787,0.84259,0.80082,0.807,0.86241,0.83418,0.87449,0.84926,0.82361\\31.583,0.88031,0.86626,0.83164,0.87823,0.84288,0.80127,0.80737,0.86275,0.83453,0.87493,0.8496,0.82397\\31.692,0.88063,0.86658,0.83195,0.87859,0.84317,0.80171,0.80775,0.86309,0.83488,0.87537,0.84994,0.82433\\31.8,0.88094,0.86689,0.83226,0.87895,0.84345,0.80216,0.80812,0.86343,0.83522,0.87581,0.85028,0.82468\\31.908,0.88124,0.86721,0.83257,0.87931,0.84373,0.81415,0.80849,0.86376,0.83556,0.87624,0.85061,0.82503\\32.008,0.88152,0.86749,0.83285,0.87964,0.84399,0.81455,0.80883,0.86407,0.83587,0.87664,0.85092,0.82535\\32.117,0.88183,0.8678,0.83316,0.87999,0.84427,0.81497,0.8092,0.8644,0.83621,0.87707,0.85125,0.82569\\32.225,0.88213,0.86811,0.83346,0.88034,0.84455,0.8154,0.80956,0.86473,0.83654,0.87749,0.85158,0.82604\\32.333,0.88243,0.86841,0.83376,0.88068,0.84483,0.81581,0.80992,0.86505,0.83687,0.87791,0.85191,0.82637\\32.442,0.88273,0.86871,0.83406,0.88103,0.8451,0.81623,0.81028,0.86537,0.8372,0.87833,0.85223,0.82671\\32.55,0.88302,0.86901,0.83435,0.88137,0.84537,0.81664,0.81063,0.86569,0.83752,0.87874,0.85255,0.82704\\32.658,0.88331,0.86931,0.83465,0.88171,0.84564,0.81705,0.81098,0.89073,0.83785,0.87916,0.85287,0.82738\\32.767,0.8836,0.8696,0.83494,0.88204,0.84591,0.81746,0.81133,0.89102,0.83817,0.87956,0.85319,0.8277\\32.875,0.88389,0.86989,0.83523,0.88238,0.84618,0.81786,0.81167,0.89132,0.83849,0.87997,0.8535,0.82803\\32.983,0.88418,0.87018,0.83551,0.88271,0.84644,0.81826,0.81202,0.89161,0.83881,0.88037,0.85382,0.82835\\33.092,0.88447,0.87047,0.8358,0.88304,0.8467,0.81866,0.81236,0.8919,0.83912,0.88077,0.85413,0.82867\\33.2,0.88475,0.87076,0.83608,0.88336,0.84696,0.81905,0.8127,0.89219,0.83943,0.88117,0.85444,0.82899\\33.308,0.88503,0.87104,0.83636,0.88369,0.84722,0.81944,0.81303,0.89247,0.83974,0.88156,0.86195,0.82931\\33.417,0.88531,0.87132,0.83664,0.88401,0.84748,0.81983,0.81336,0.89276,0.84005,0.88196,0.86225,0.82962\\33.525,0.88559,0.8716,0.83692,0.88433,0.84773,0.82021,0.8137,0.89304,0.84036,0.88234,0.86255,0.84185\\33.633,0.88586,0.87188,0.83719,0.88465,0.84798,0.82059,0.81402,0.89332,0.84066,0.88273,0.86284,0.84215\\33.742,0.88614,0.87215,0.83747,0.88496,0.84823,0.82097,0.81435,0.89359,0.84096,0.88311,0.86314,0.84245\\33.85,0.88641,0.87243,0.83774,0.88528,0.84848,0.82134,0.81467,0.89387,0.84126,0.88349,0.86343,0.84274\\33.958,0.88668,0.8727,0.83801,0.88559,0.84873,0.82172,0.81499,0.89414,0.84156,0.88387,0.86372,0.84303\\34.067,0.88695,0.87297,0.83828,0.8859,0.84898,0.82209,0.83163,0.89442,0.84185,0.88424,0.864,0.84332\\34.175,0.88721,0.87324,0.83854,0.8862,0.84922,0.82245,0.83193,0.89469,0.84215,0.88462,0.86429,0.84361\\34.283,0.88748,0.8735,0.83881,0.88651,0.84946,0.82282,0.83223,0.89495,0.84244,0.88499,0.87441,0.8439\\34.392,0.88774,0.87377,0.83907,0.88681,0.8497,0.82318,0.83253,0.89522,0.84273,0.88535,0.87468,0.84418\\34.5,0.888,0.87403,0.83933,0.88711,0.84994,0.82354,0.83283,0.89548,0.84301,0.88572,0.87495,0.84854\\34.608,0.88826,0.87429,0.83959,0.88741,0.85018,0.82389,0.83312,0.89575,0.8433,0.88608,0.87522,0.84882\\34.717,0.88852,0.87455,0.83984,0.88771,0.85042,0.82425,0.83342,0.89601,0.84358,0.88644,0.87549,0.84909\\34.825,0.88878,0.87481,0.8401,0.888,0.85065,0.8246,0.83371,0.89627,0.84386,0.88679,0.87576,0.84937\\34.933,0.88903,0.87506,0.84035,0.88829,0.85088,0.82494,0.834,0.89652,0.84414,0.88715,0.87602,0.84964\\35.042,0.88928,0.87532,0.8406,0.88858,0.86078,0.82529,0.83428,0.89678,0.84442,0.8875,0.87629,0.8499\\35.15,0.88954,0.87557,0.84085,0.88887,0.861,0.82563,0.83457,0.89703,0.84469,0.88785,0.87655,0.85017\\35.258,0.88979,0.87582,0.8411,0.88916,0.86122,0.82597,0.84452,0.89729,0.84497,0.8882,0.87681,0.85043\\35.367,0.89003,0.87606,0.84134,0.88945,0.8699,0.82631,0.84479,0.89754,0.84524,0.88854,0.87707,0.8507\\35.475,0.89028,0.87631,0.84159,0.88973,0.87011,0.82664,0.84507,0.89779,0.84551,0.88888,0.87732,0.85096\\35.583,0.89788,0.87656,0.84183,0.89001,0.87032,0.82698,0.84534,0.89803,0.84578,0.88922,0.87758,0.85121\\35.692,0.89812,0.8768,0.84207,0.89029,0.87053,0.82731,0.8456,0.89828,0.84604,0.88956,0.87783,0.85147\\35.8,0.89836,0.87704,0.84231,0.89057,0.87074,0.82763,0.87042,0.89852,0.84631,0.8899,0.87808,0.85173\\35.908,0.89859,0.87728,0.84255,0.89084,0.87095,0.82796,0.87067,0.89877,0.84657,0.89023,0.87833,0.85198\\36.017,0.89883,0.87752,0.84279,0.89112,0.87115,0.82828,0.87091,0.89901,0.84683,0.89056,0.87858,0.85223\\36.125,0.89906,0.87775,0.84302,0.89139,0.87136,0.8286,0.87115,0.89925,0.84709,0.89089,0.87882,0.85248\\36.233,0.89929,0.87799,0.84325,0.89166,0.87156,0.82892,0.87139,0.89948,0.84735,0.89121,0.87907,0.86884\\36.342,0.89952,0.87822,0.84349,0.89193,0.87176,0.82924,0.87163,0.89972,0.8476,0.89154,0.87931,0.86907\\36.45,0.89975,0.87845,0.84372,0.89219,0.87196,0.82955,0.87187,0.89995,0.84786,0.89186,0.87956,0.8693\\36.558,0.89998,0.87869,0.84394,0.89246,0.87216,0.82986,0.8721,0.90019,0.84811,0.89218,0.8798,0.86953\\36.667,0.9002,0.87891,0.84417,0.89272,0.87235,0.83017,0.87234,0.90042,0.84836,0.8925,0.88003,0.86976\\36.775,0.90043,0.87914,0.8444,0.89298,0.87255,0.83048,0.87257,0.90065,0.84861,0.89281,0.88027,0.86999\\36.883,0.90065,0.87937,0.84462,0.89324,0.87275,0.83078,0.8728,0.90088,0.84886,0.89312,0.88051,0.87022\\36.992,0.90087,0.87959,0.84484,0.8935,0.87294,0.83109,0.87303,0.90111,0.84911,0.89344,0.88074,0.87044\\37.1,0.90109,0.87981,0.84507,0.89376,0.87313,0.83139,0.87326,0.90133,0.84935,0.89374,0.88098,0.87066\\37.208,0.90131,0.88004,0.84528,0.89401,0.87332,0.83168,0.87349,0.90156,0.84959,0.89405,0.88121,0.87088\\37.317,0.90153,0.88026,0.8455,0.89427,0.87351,0.84992,0.87371,0.90178,0.84983,0.89436,0.88144,0.8711\\37.425,0.90174,0.88047,0.84572,0.89452,0.8737,0.8502,0.87394,0.902,0.85007,0.89466,0.88167,0.87132\\37.533,0.90196,0.88069,0.84594,0.89477,0.87389,0.85048,0.87416,0.90222,0.85031,0.89496,0.88189,0.87154\\37.642,0.90217,0.88091,0.84615,0.89502,0.87407,0.85075,0.87438,0.90244,0.85055,0.89526,0.88212,0.87176\\37.75,0.90238,0.88112,0.84636,0.89527,0.87426,0.85103,0.8746,0.90266,0.85078,0.89556,0.88234,0.87197\\37.858,0.90259,0.88133,0.84657,0.89551,0.87444,0.8513,0.87482,0.90287,0.85102,0.89585,0.88257,0.87218\\37.967,0.9028,0.88154,0.84678,0.89575,0.87463,0.85157,0.87504,0.90309,0.85125,0.89614,0.88279,0.87239\\38.075,0.90301,0.88175,0.84699,0.896,0.87481,0.85184,0.87526,0.9033,0.85148,0.89644,0.88301,0.8726\\38.183,0.90322,0.88196,0.8472,0.89624,0.87499,0.85211,0.87547,0.90351,0.85171,0.89673,0.88323,0.87281\\38.292,0.90343,0.88217,0.85761,0.89648,0.87517,0.85237,0.87568,0.90373,0.85194,0.89701,0.88344,0.87302\\38.4,0.90363,0.88238,0.85781,0.89672,0.87535,0.85264,0.8759,0.90393,0.85216,0.8973,0.88366,0.87322\\38.508,0.90384,0.88258,0.85801,0.89695,0.87553,0.8529,0.87611,0.90414,0.85239,0.89758,0.88388,0.88094\\38.617,0.90404,0.88279,0.8582,0.89719,0.8757,0.85316,0.87632,0.90435,0.85261,0.89786,0.88409,0.88114\\38.725,0.90424,0.88299,0.85839,0.89742,0.87588,0.85342,0.87653,0.90456,0.85283,0.89814,0.8843,0.88134\\38.833,0.90444,0.88319,0.85859,0.89765,0.87605,0.85368,0.87673,0.90476,0.85305,0.89842,0.88451,0.88153\\38.942,0.90464,0.88339,0.85878,0.89789,0.87623,0.85393,0.87694,0.90496,0.85327,0.8987,0.88472,0.88173\\39.05,0.91968,0.89787,0.85897,0.89811,0.8764,0.85418,0.87714,0.90517,0.86694,0.89898,0.88493,0.88192\\39.158,0.91987,0.89805,0.85916,0.89834,0.87657,0.87977,0.87735,0.90537,0.86715,0.89925,0.88514,0.88211\\39.267,0.92006,0.89824,0.85934,0.89857,0.87674,0.88,0.87755,0.90557,0.86735,0.89952,0.88535,0.8823\\39.375,0.92024,0.89843,0.85953,0.8988,0.87691,0.88023,0.87775,0.90577,0.86756,0.89979,0.88555,0.88249\\39.483,0.92043,0.89861,0.85971,0.89902,0.87708,0.88046,0.87795,0.90596,0.86776,0.90006,0.88575,0.88268\\39.592,0.92061,0.8988,0.8599,0.89924,0.87725,0.88069,0.87815,0.90616,0.86796,0.90032,0.88596,0.88287\\39.7,0.92079,0.89898,0.86008,0.89946,0.87741,0.88091,0.87834,0.90635,0.86816,0.90059,0.88616,0.88305\\39.808,0.92097,0.89916,0.86026,0.89968,0.87758,0.88114,0.87854,0.90655,0.86836,0.90085,0.88636,0.88324\\39.917,0.92115,0.89934,0.86044,0.8999,0.87774,0.88136,0.87874,0.90674,0.86856,0.90111,0.88656,0.88342\\};}
\addplot[black,dashed,line width=0.5pt,domain=0:40]{1};
\end{axis}
\begin{axis}[at={(a.outer south east)},anchor=outer south west,xshift=4mm,width=0.47\textwidth,height=4.1cm,xmode=log,ymode=log,xlabel={time $t$},ylabel={normalized loss divided by $k$},xmin=0.05,xmax=70,ymin=1e-5,ymax=2,tick label style={font=\footnotesize},label style={font=\footnotesize},axis lines=left,title={\textbf{b}},title style={at={(-0.12,1.0)},anchor=south west},legend style={font=\footnotesize,draw=none,at={(0.05,0.05)},anchor=south west}]
\addplot[okblue,line width=0.9pt] table[x=t,y=L,col sep=comma,row sep=\\]{t,L\\0.06,0.25616\\0.08,0.25423\\0.1,0.25225\\0.12,0.25021\\0.14,0.24812\\0.16,0.24597\\0.18,0.24377\\0.2,0.24151\\0.22,0.23919\\0.24,0.23683\\0.26,0.2344\\0.28,0.23193\\0.3,0.2294\\0.32,0.22682\\0.34,0.22419\\0.36,0.22151\\0.38,0.21878\\0.4,0.21601\\0.42,0.21319\\0.44,0.21033\\0.46,0.20743\\0.48,0.2045\\0.5,0.20153\\0.52,0.19852\\0.56,0.19243\\0.6,0.18624\\0.64,0.17998\\0.68,0.17367\\0.72,0.16734\\0.76,0.16103\\0.8,0.15474\\0.84,0.14852\\0.88,0.14238\\0.92,0.13635\\0.96,0.13045\\1,0.12469\\1.04,0.1191\\1.1,0.11103\\1.16,0.1034\\1.22,0.096209\\1.28,0.089475\\1.34,0.083196\\1.4,0.077362\\1.46,0.071958\\1.52,0.066965\\1.6,0.060905\\1.68,0.055476\\1.76,0.050617\\1.84,0.04627\\1.92,0.04238\\2,0.038897\\2.08,0.035774\\2.18,0.032314\\2.28,0.029283\\2.38,0.026619\\2.48,0.024271\\2.58,0.022196\\2.7,0.020012\\2.82,0.018113\\2.94,0.016454\\3.06,0.014998\\3.2,0.013518\\3.34,0.012234\\3.48,0.011115\\3.62,0.010135\\3.78,0.0091577\\3.94,0.008309\\4.1,0.0075679\\4.28,0.0068417\\4.46,0.0062109\\4.64,0.00566\\4.84,0.0051264\\5.04,0.0046621\\5.26,0.004218\\5.48,0.0038322\\5.7,0.0034952\\5.94,0.0031742\\6.18,0.0028941\\6.44,0.0026291\\6.7,0.0023978\\6.98,0.0021803\\7.26,0.0019901\\7.56,0.001812\\7.88,0.0016463\\8.2,0.0015018\\8.54,0.0013675\\8.9,0.0012436\\9.26,0.0011353\\9.64,0.0010353\\10.04,0.00094332\\10.46,0.000859\\10.88,0.00078523\\11.32,0.00071746\\11.78,0.00065537\\12.26,0.00059861\\12.76,0.00054681\\13.28,0.00049961\\13.82,0.00045665\\14.38,0.00041758\\14.96,0.00038207\\15.56,0.00034982\\16.2,0.00031963\\16.86,0.00029234\\17.54,0.00026767\\18.26,0.00024474\\19,0.00022407\\19.78,0.00020495\\20.58,0.00018773\\21.42,0.00017186\\22.28,0.00015758\\23.18,0.00014443\\24.12,0.00013236\\25.1,0.0001213\\26.12,0.00011118\\27.18,0.00010193\\28.28,9.3494e-05\\29.42,8.5796e-05\\30.6,7.8779e-05\\31.84,7.2285e-05\\33.12,6.6381e-05\\34.46,6.0937e-05\\35.84,5.5997e-05\\37.28,5.1451e-05\\38.78,4.7275e-05\\40.34,4.3446e-05\\41.96,3.9939e-05\\43.64,3.673e-05\\45.4,3.3763e-05\\47.22,3.1056e-05\\49.12,2.8561e-05\\51.1,2.6266e-05\\53.16,2.4159e-05\\55.3,2.2226e-05\\57.52,2.0455e-05\\59.84,1.8821e-05\\};\addlegendentry{$k=1$}
\addplot[okorange,dashed,line width=0.9pt] table[x=t,y=L,col sep=comma,row sep=\\]{t,L\\0.05,1.2385\\0.066667,0.87682\\0.083333,0.58113\\0.1,0.37336\\0.11667,0.24803\\0.13333,0.18191\\0.15,0.15004\\0.16667,0.13491\\0.18333,0.12705\\0.2,0.12212\\0.21667,0.11837\\0.23333,0.11512\\0.25,0.11211\\0.26667,0.10927\\0.28333,0.10655\\0.3,0.10393\\0.31667,0.10141\\0.33333,0.098993\\0.35,0.096663\\0.36667,0.094419\\0.38333,0.092259\\0.4,0.09018\\0.41667,0.088177\\0.43333,0.086248\\0.46667,0.082602\\0.5,0.079218\\0.53333,0.076075\\0.56667,0.073155\\0.6,0.070441\\0.63333,0.067915\\0.66667,0.065562\\0.7,0.063369\\0.73333,0.061323\\0.76667,0.059412\\0.8,0.057626\\0.83333,0.055955\\0.86667,0.054389\\0.91667,0.052221\\0.96667,0.050248\\1.0167,0.048447\\1.0667,0.0468\\1.1167,0.04529\\1.1667,0.043901\\1.2167,0.042622\\1.2667,0.04144\\1.3333,0.039997\\1.4,0.03869\\1.4667,0.037499\\1.5333,0.036409\\1.6,0.035409\\1.6667,0.034486\\1.75,0.033428\\1.8333,0.03246\\1.9167,0.031572\\2,0.03075\\2.0833,0.029987\\2.1833,0.029137\\2.2833,0.028348\\2.3833,0.027612\\2.4833,0.026921\\2.5833,0.026269\\2.7,0.025549\\2.8167,0.024868\\2.9333,0.024221\\3.0667,0.023515\\3.2,0.022841\\3.3333,0.022194\\3.4833,0.021495\\3.6333,0.020822\\3.7833,0.020172\\3.95,0.019473\\4.1167,0.018798\\4.2833,0.018144\\4.4667,0.017447\\4.65,0.016773\\4.85,0.016062\\5.05,0.015376\\5.2667,0.014661\\5.4833,0.013973\\5.7167,0.013264\\5.95,0.012586\\6.2,0.011895\\6.45,0.011238\\6.7167,0.010576\\7,0.0099137\\7.2833,0.0092933\\7.5833,0.0086798\\7.9,0.0080784\\8.2167,0.0075218\\8.55,0.0069814\\8.9,0.0064606\\9.2667,0.0059624\\9.65,0.005489\\10.05,0.0050419\\10.467,0.0046222\\10.9,0.0042303\\11.35,0.003866\\11.817,0.0035289\\12.3,0.0032181\\12.8,0.0029326\\13.317,0.0026712\\13.85,0.0024323\\14.417,0.0022083\\15,0.0020055\\15.6,0.001822\\16.233,0.001652\\16.883,0.0014991\\17.567,0.0013585\\18.283,0.0012297\\19.017,0.0011148\\19.783,0.0010099\\20.583,0.00091463\\21.417,0.00082826\\22.283,0.00075016\\23.183,0.00067966\\24.117,0.00061611\\25.083,0.00055889\\26.1,0.0005066\\27.15,0.00045969\\28.25,0.00041701\\29.383,0.0003788\\30.567,0.00034411\\31.8,0.00031269\\33.083,0.00028426\\34.417,0.00025857\\35.8,0.00023537\\37.233,0.00021443\\38.733,0.00019533\\40.283,0.00017812\\41.9,0.00016246\\43.583,0.00014822\\45.333,0.00013529\\47.15,0.00012356\\49.05,0.00011284\\51.017,0.00010312\\53.067,9.4261e-05\\55.2,8.6184e-05\\57.417,7.883e-05\\59.717,7.214e-05\\};\addlegendentry{$k=6$}
\addplot[okgreen,dash dot,line width=0.9pt] table[x=t,y=L,col sep=comma,row sep=\\]{t,L\\0.058333,0.9474\\0.066667,0.52552\\0.075,0.27108\\0.083333,0.13896\\0.091667,0.078568\\0.1,0.053494\\0.10833,0.043712\\0.11667,0.039985\\0.125,0.038521\\0.13333,0.037876\\0.14167,0.037522\\0.15,0.037274\\0.15833,0.037067\\0.16667,0.036877\\0.175,0.036697\\0.18333,0.036524\\0.19167,0.036356\\0.2,0.036194\\0.20833,0.036037\\0.21667,0.035885\\0.23333,0.035595\\0.25,0.035323\\0.26667,0.035067\\0.28333,0.034827\\0.3,0.034601\\0.31667,0.034389\\0.33333,0.034189\\0.35,0.034002\\0.36667,0.033825\\0.38333,0.033659\\0.4,0.033502\\0.41667,0.033355\\0.43333,0.033216\\0.45833,0.033022\\0.48333,0.032845\\0.50833,0.032682\\0.53333,0.032533\\0.55833,0.032396\\0.58333,0.032269\\0.60833,0.032153\\0.63333,0.032045\\0.66667,0.031914\\0.7,0.031796\\0.73333,0.031688\\0.76667,0.03159\\0.8,0.0315\\0.83333,0.031417\\0.875,0.031322\\0.91667,0.031235\\0.95833,0.031155\\1,0.031081\\1.0417,0.031012\\1.0917,0.030933\\1.1417,0.03086\\1.1917,0.03079\\1.2417,0.030722\\1.2917,0.030657\\1.35,0.030582\\1.4083,0.03051\\1.4667,0.030438\\1.5333,0.030356\\1.6,0.030275\\1.6667,0.030194\\1.7417,0.030101\\1.8167,0.030008\\1.8917,0.029914\\1.975,0.029808\\2.0583,0.0297\\2.1417,0.02959\\2.2333,0.029467\\2.325,0.029341\\2.425,0.029201\\2.525,0.029057\\2.6333,0.028897\\2.7417,0.028734\\2.8583,0.028553\\2.975,0.028367\\3.1,0.028163\\3.225,0.027952\\3.3583,0.027721\\3.5,0.027468\\3.6417,0.027208\\3.7917,0.026924\\3.95,0.026614\\4.1083,0.026295\\4.275,0.025949\\4.45,0.025574\\4.6333,0.025169\\4.825,0.024732\\5.025,0.024263\\5.2333,0.023761\\5.45,0.023224\\5.675,0.022652\\5.9083,0.022046\\6.15,0.021405\\6.4,0.020732\\6.6583,0.020026\\6.925,0.019292\\7.2083,0.018508\\7.5,0.017703\\7.8,0.016879\\8.1167,0.016022\\8.4417,0.015158\\8.7833,0.014274\\9.1417,0.013379\\9.5083,0.012501\\9.8917,0.011628\\10.292,0.010768\\10.708,0.0099314\\11.142,0.0091241\\11.592,0.0083526\\12.058,0.0076221\\12.542,0.006936\\13.05,0.0062866\\13.575,0.005687\\14.125,0.0051289\\14.692,0.0046208\\15.283,0.0041543\\15.9,0.0037289\\16.542,0.0033433\\17.208,0.0029954\\17.9,0.0026829\\18.617,0.0024032\\19.367,0.0021508\\20.142,0.0019264\\20.95,0.0017251\\21.792,0.0015451\\22.667,0.0013845\\23.575,0.0012414\\24.525,0.001113\\25.508,0.00099897\\26.533,0.00089694\\27.6,0.00080577\\28.708,0.00072439\\29.858,0.00065178\\31.058,0.0005866\\32.308,0.00052816\\33.608,0.00047583\\34.958,0.00042899\\36.358,0.00038709\\37.817,0.0003494\\39.333,0.00031555\\40.908,0.00028516\\42.55,0.00025777\\44.258,0.00023311\\46.033,0.00021093\\47.875,0.000191\\49.792,0.00017302\\51.792,0.00015675\\53.867,0.00014212\\56.025,0.00012892\\58.267,0.00011701\\};\addlegendentry{$k=12$}
\end{axis}
\end{tikzpicture}
\caption{One run each of absolute-value students with $m=400$ rows in dimension $d=12$, from a Gaussian start with $S_0=1$. Time is the rescaled time of Section~\ref{sec:ideas}, and the flow is discretized by small gradient steps. \textbf{a}: $k=12$. Each curve is the total squared length of the rows with squared cosine above $0.9$ to one teacher line. The dashed line is the value of an exact fit. \textbf{b}: normalized loss $E/k$ for three values of $k$.}
\label{fig:runs}
\end{figure}

Figure~\ref{fig:runs} shows small runs. The teacher lines are learned at different times, and afterwards the loss decreases by a power law. These sizes are far too small to test the exponents of Theorem~\ref{thm:main}.

\section{Scope}\label{sec:scope}

Convergence to an exact fit is proved for the gradient flow of the population loss. For gradient descent on finitely many samples, Theorem~\ref{thm:data} and, for unequal weights, Theorems~\ref{thm:lists} to \ref{thm:exc} give a loss of $d^{-A}$, with noiseless labels and a constant step size. The teacher neurons are orthonormal, and ReLU students with independent initial rows are covered only for the population flow. For unequal weights and $k\ge4$, the theorems do not cover numbers $k$ that grow with $d$ but stay below $(\log d)(\log\log d)^{110}$ with weights that satisfy none of the conditions of Theorems~\ref{thm:sep}, \ref{thm:dense} and \ref{thm:late}, or lists at fixed $k$ that satisfy none of the conditions of Theorems~\ref{thm:fixed}, \ref{thm:close} and \ref{thm:exc}. They also do not cover ratios of weights that grow with $d$, or $S_0=o(1/d)$ for $3\le k<(\log d)(\log\log d)^{110}$, and Theorems~\ref{thm:lists} to \ref{thm:exc} assume opposite ReLU pairs. Except in Theorem~\ref{thm:local}, the linear term starts at the best linear fit. Smooth activations as in \cite{incremental} are not covered. Most constants, among them the powers of $d$, are not explicit. For ReLU students with independent rows, equal weights and $k$ beyond the range of Theorem~\ref{thm:indep}, an exact fit is proved only at the width of Theorem~\ref{thm:inf}(ii). The proofs are written out in full in the appendices and are not formalized.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\appendix
\clearpage\section*{Overview of the appendices}
The appendices contain the complete proofs.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Appendix & Content & Page\\
\midrule
\ref{app:A} to \ref{app:C} & Theorems~\ref{thm:main} and \ref{thm:inf} & \pageref{app:A}\\
\ref{app:D} & Theorem~\ref{thm:indep} & \pageref{app:D}\\
\ref{app:E} & Theorem~\ref{thm:local} & \pageref{app:E}\\
\ref{app:F} & Theorem~\ref{thm:data} & \pageref{app:F}\\
\ref{app:G} & loss threshold for unequal weights & \pageref{app:G}\\
\ref{app:H} to \ref{app:L}, \ref{app:O}, \ref{app:P} & Theorem~\ref{thm:lists} & \pageref{app:H}, \pageref{app:O}\\
\ref{app:M} & Theorem~\ref{thm:two} & \pageref{app:M}\\
\ref{app:N}, \ref{app:Q}, \ref{app:R} & Theorem~\ref{thm:fixed} & \pageref{app:N}, \pageref{app:Q}\\
\ref{app:S}, \ref{app:T} & Theorem~\ref{thm:sep} & \pageref{app:S}\\
\ref{app:U} & Theorem~\ref{thm:dense} & \pageref{app:U}\\
\ref{app:V} & Theorem~\ref{thm:close} & \pageref{app:V}\\
\ref{app:W} & Theorem~\ref{thm:late} & \pageref{app:W}\\
\ref{app:X}, \ref{app:Y}, \ref{app:Z} & Theorem~\ref{thm:exc} & \pageref{app:X}, \pageref{app:Y}, \pageref{app:Z}\\
\bottomrule
\end{tabular}
\end{center}
\noindent Each appendix fixes its own notation and constants. The letters $C$, $c$ and $\kappa$ can change between inequalities.
\section{Infinite width, finite width and local decay}\label{app:A}
Let \(1\le k\le d\) be integers, \(e_1,\ldots,e_k\) orthonormal in
\(\mathbb R^d\), and \(X\) standard Gaussian in \(\mathbb R^d\). Use the
half mean squared error \(\mathcal L\) and Euclidean gradient flow in
the displayed student parameters. We consider the following two pairs of
student and teacher functions.

\[
\begin{array}{c|c|c}
 &\text{student}&\text{teacher}\\ \hline
\text{absolute value}&\sum_i |z_i|\,|z_i^TX|&\sum_a |e_a^TX|\\
\text{ReLU}&b^TX+\sum_i |z_i|(z_i^TX)_+&
 b_*^TX+\sum_a(e_a^TX)_+
\end{array}
\]

Here \(|z|\) is Euclidean length. In the second model \(b_*\) is
arbitrary, \(V=\sum_a e_a\), and we initialize \(b(0)=b_*+V/2\). We
train \(b\) and all the rows together at the same rate.

Use the standard Euclidean norms and the Frobenius norm on arrays of
rows. For the continuum replace sums over rows by integrals over labels
\(\omega\) with uniform probability on the unit sphere, use the gradient
for the corresponding \(L^2\) metric on rows, and start with
\(z(0,\omega)=\sqrt{S_0}\,\omega\). For the linear coefficient the
metric is still Euclidean. Write \[
 \epsilon_0=2^{-584}k^{-110},\qquad
 c_{\rm loc}=2^{-152}k^{-28}/\sqrt{1+k}.
\]

\textbf{Theorem I.} For every \(S_0>0\) the continuum loss tends to
zero. For \(0<\epsilon<1\) the first time with \(\mathcal L\le\epsilon\)
is at most \[
 C k d\,\epsilon^{-1}\{\log(Ck/\epsilon)+|\log(S_0/k)|\}.
 \tag{A.A}
\] For each real \(B\ge1\), if \(d^{-B}\le S_0\le Bd\), it is also at
most \[
 C_B\log(2d)+C_B(k/\epsilon)^{C_B}.
\]

\textbf{Theorem II.} Fix \(B\ge1\), \(d^{-B}\le S_0\le Bd\) and
\(0<\xi<1\). Initialize the \(m\) rows independently, either all centred
Gaussian with covariance \(S_0 I_d/(md)\) or all uniform on the sphere
of radius \(\sqrt{S_0/m}\). If \[
 m\ge \xi^{-1}(2d)^{C_B}\exp(C_B k^{C_B}),
 \tag{A.B}
\] the parameters converge to an exact fit with probability at least
\(1-\xi\).

In both theorems, from any time \(t_0\) with
\(\mathcal L(t_0)\le\epsilon_0\), \[
 \mathcal L(t)\le
 [\mathcal L(t_0)^{-1/2}+c_{\rm loc}^2(t-t_0)/2]^{-2}
 \quad(t\ge t_0),
 \tag{A.C}
\] with right hand side zero for zero initial loss. All times in these
statements use the original gradient flow clock. There is an absolute
\(C\ge2\) and for each \(B\ge1\) there is a \(C_B\ge2\) such that the
statements hold simultaneously for both models and all the other data,
including all integer widths satisfying (A.B). In the proof these
letters and their positive lower bound counterparts \(c,c_B\) can vary
between inequalities. All logarithms are natural and
\(\log_+ x=\max(0,\log x)\), with \(\log_+0=0\).

\subsection{Normalization and equations}

Put \(\mu=\sqrt{2/\pi}\), \(\lambda=1\) for absolute values and
\(\lambda=1/2\) for ReLU. Use time \(\tau=\lambda^2\mu^2 t\) and primes
for this time. In the estimates below time arguments and durations use
this normalized clock unless specified otherwise. For a row put
\(r=|z|^2\), \(u=z/|z|\) if \(r>0\), and \(w=|z|z\). Use \(\int_i\) for
the sum or the label integral. Define \[
 \psi_u=|u^TX|/\mu,\qquad
 \mathcal F(Z)=\int_i r_i\psi_{u_i},\quad F_*=\sum_a\psi_{e_a},
 \qquad S=\int_i r_i .
\] A zero row contributes zero. The normalized residual is \[
 \mathcal R=(\mathcal F(Z)-F_*,\,(\int_i w_i+2(b-b_*)-V)/\mu),
\] where the second component is omitted for absolute values. Indeed
\(x_+=(|x|+x)/2\) and odd and even functions are orthogonal. Thus the
normalized loss \(\mathcal L/(\lambda^2\mu^2)\) is
\(\|\mathcal R\|^2/2\) in \(L^2\) or \(L^2\oplus\mathbb R^d\), and
generates the flow in \(\tau\).

For \(q=u^Tv\), polar integration gives \[
 K(q)=\langle\psi_u,\psi_v\rangle=\sqrt{1-q^2}+q\arcsin q=1+J(q),
 \qquad \beta=J(1)=\pi/2-1 .
\] Indeed the planar squared radius has mean two, and splitting the
angular integral of \(|\cos x\cos(x-\theta)|\) at its zeros gives
\(2(\sin\theta+(\pi/2-\theta)\cos\theta)\) over a full period for
\(\theta=\arccos q\). Collinear vectors give the endpoint values
directly. Integrate the positive power series for \(\arcsin q\) on
\([0,1]\) and use parity to get \[
 q^2/2+q^4/24\le J(q)\le q^2/2+(\beta-1/2)q^4,\qquad
 |\arcsin q-q|\le\beta |q|^3 .
 \tag{A.1}
\] The upper bounds use the sums of the remaining coefficients at one.

Let \(M\) denote the measure of directions weighted by \(r_i\), and
\(\nu=M/S\) for \(S>0\). Write \(F=\int\psi_v\,dM(v)\),
\(E=\|F-F_*\|_2^2/2\) and \[\begin{gathered}
 h(u)=\langle F-F_*,\psi_u\rangle=S-k+Q(u)-T(u),\\
 Q(u)=S\int J(u^Tv)d\nu(v),\quad T(u)=\sum_a J(u_a),\quad u_a=e_a^Tu .\end{gathered}\] For the even loss \(E\), the row gradient is
\(\sqrt r(2hu+\nabla_s h)\), where \(\nabla_s\) denotes spherical
gradient. This follows by varying radius and direction separately. Hence
the even flow satisfies \[\begin{gathered}
 u'=-\nabla_s h,\qquad r'=-4rh,\qquad
 S'=-4\int h\,dM,\quad 2E=\int h\,dM-\sum_a h(e_a),
 \\
E'=-\int(4h^2+|\nabla_s h|^2)\,dM .\end{gathered}\tag{A.2}\] The fourth identity pairs the residual with itself. Since
\(0\le Q\le\beta S\) and \(0\le T\le\beta\), \[
 4S(k-(1+\beta)S)\le S'\le4S(k+\beta-S).
 \tag{A.3}
\]

We give details about the flows. With \(v\) fixed and \(w_0=v-qu\), the
spherical gradient and Hessian of \(J(u^Tv)\) are \[
 (\arcsin q)w_0,\qquad
 w_0w_0^T/\sqrt{1-q^2}-q(\arcsin q)I_{\rm tan}.
 \tag{A.4}
\] Differentiate using \(\nabla_s^2 q=-q I_{\rm tan}\). The first
Hessian term extends by zero at a pole since its norm is \(|w_0|\).
Integration along geodesics gives the same derivatives there. The map
\(w_0\mapsto w_0w_0^T/|w_0|\) is Lipschitz by its bounded derivative off
zero and continuity at zero. Also
\(\arcsin q=\pi/2-\operatorname{dist}(u,v)\) in spherical distance. Thus
the gradient is jointly Lipschitz and the Hessian is uniformly Lipschitz
under parallel transport, since a parallel unit vector varies in ambient
norm at speed at most one along a unit speed geodesic.

These bounds give a locally Lipschitz row field on bounded sets,
including zero rows. Indeed each angular factor in the gradient is
bounded and Lipschitz, and multiplying by the radius gives a Lipschitz
function at and across zero by \(|\widehat z-\widehat y|\le 2|z-y|/|y|\)
for nonzero vectors, where hats denote normalization. The source rows in
the kernel carry a squared radius. The odd part uses the derivative
\(|z|(I+uu^T)\) of \(w\), extended by zero, also locally Lipschitz. The
same arguments apply in the supremum norm on continuous label functions.
Picard iteration gives uniqueness and local existence. The
differentiations of the loss follow also by dominated convergence, since
the derivative of \(|u^TX|\) is \(\operatorname{sign}(u^TX)X\) off a
null hyperplane and the row output is quadratic in size at zero. Zero
rows stay zero. Positive lengths remain positive on finite intervals
with bounded residual and mass by the linear bound on speed in the
length. The even flow is global by (A.3) and (A.2). For the full finite
flow the mean of the even residual gives \(|S-k|\le\|\mathcal R\|\), and
loss decreases. This bounds rows and then \(b\) through the odd
residual, proving global existence. In dimension one all angular
equations have zero velocity.

The continuum even flow is equivariant under signed teacher permutations
and the orthogonal group on the complement, by uniqueness and the
uniform start. In particular opposite labels stay opposite with equal
mass, so \(\int_i w_i=0\). With \(b=b_*+V/2\) the odd residual then
vanishes throughout. This gives the full continuum solution also for
ReLU by uniqueness. We work with this deterministic even flow until the
finite comparison.

\subsection{A neighbourhood of a teacher}

Let \(P\) project onto the teacher span and
\(\alpha=\int |Pv|^2d\nu(v)\). Reflections kill all off-diagonal entries
of the second moment in an adapted orthonormal basis. Permutations
within each block equalize its diagonal entries. The eigenvalues are
\(\alpha/k\) and \((1-\alpha)/(d-k)\), omitting empty blocks throughout.
Put \(R=S/k\), \(x=\int T\,d\nu\le\beta\). The common value at the
teachers satisfies \[
 h_0=R(k+x)-(k+\beta),\qquad -h_0=2E/k+S'/(4k)
 \tag{A.5}
\] by \(Q(e_a)=Rx\) and (A.2).

The stabilizer of \(e_a\) contains independent sign changes and
permutations of the other teachers and orthogonal transformations on the
complement. Thus the gradient vanishes and the tangent Hessian is scalar
on each of these two blocks with no mixed terms. Write its eigenvalues
as \(\lambda_j\). Then \[
 \lambda_{\rm in}\ge\beta-Rx\ge-\gamma_{\rm in}h_0,\qquad
 \lambda_{\rm out}\ge1+\beta-R(x+\alpha)\ge-\gamma_{\rm out}h_0,
 \quad
 (\gamma_{\rm in},\gamma_{\rm out})=\frac{(\beta,1+\beta)}{k+\beta}.
 \tag{A.6}
\] Indeed \(-T\) contributes \(1+\beta\) minus one on the other teacher
directions and \(1+\beta\) on the complement. In (A.4) the positive term
from \(Q\) contributes at least \(R\alpha\) inside and zero or more
outside. The negative term costs at most \(R(x+\alpha)\) since
\(q\arcsin q=J(q)+1-\sqrt{1-q^2}\le J(q)+q^2\). After multiplying by
\(k+\beta\), the margins in the second inequalities are \(Rk(\beta-x)\)
and \(R[(k-1)(\beta-x)+(k+\beta)(1-\alpha)]\).

Fix \(0<\epsilon<1\) as a threshold for \(E\). Suppose \(S(s)\le4k\),
hence \(S\le4k\) thereafter by (A.3). For a sufficiently small absolute
\(c_0>0\) put \(\rho=c_0\epsilon/k^3\). While \(E\ge\epsilon\) from
\(s\) onwards, any label within chord distance \(\rho\) of \(e_a\) at
\(s\) stays within \(C\rho\) and satisfies \[
 \log(r(s+t)/r(s))\ge4\epsilon t/k-4 .
 \tag{A.7}
\] To see this use the tangent projection \(y\) of \(u\) in the chart
\(u=e_a\sqrt{1-|y|^2}+y\), \(|y|\le1/4\). The projected field has
derivative \(-\nabla_s^2h(e_a)\) at zero and its derivative has
Lipschitz constant \(Ck\) by (A.4), since the chart has uniformly
bounded first three derivatives there. The \(j\)th block vanishes when
\(y_j=0\) by reflection. Integrating its derivative in that variable
gives \[
 (\log |y_j|)'\le-\gamma_j(2E/k+S'/(4k))+Ck|y|
\] for nonzero blocks, and zero blocks stay zero. Thus
\(|y_j|\exp(\gamma_j S/(4k))\) decreases for \(|y|\le c\epsilon/k^3\),
since \(\gamma_j\ge c/k\). Each multiplier lies between \(1\) and \(e\),
so choosing \(c_0\) small precludes exit. This argument allows either
sign of \(S'\). Chord distance is at most \(2|y|\). Now
\(|h(u)-h_0|\le Ck|y|^2\) by (A.4), and integrating \(-4h\) with (A.5)
gives (A.7).

If one such cap has mass \(M_0>0\) at \(s\), entry into \(E\le\epsilon\)
takes at most a further \[
 \frac{k}{4\epsilon}\{5+\log(4k/M_0)\}.
 \tag{A.8}
\] Otherwise (A.7) would give more than \(4k\) mass from those labels
alone.

\subsection{Arbitrary initial mass}

Take the first \(s\) with \(k/4\le S(s)\le4k\). Below this interval
\(S'\ge2kS\) and above it \(S'\le-2S^2\). Integration gives \[
 s\le C(1+\log_+(k/S_0))/k,\qquad
 \int_0^s(S+k)\,d\tau\le C(1+|\log(S_0/k)|)=:D_0 .
\] For the upper range use \(S\le-(\log S)'/2\). By (A.4) the angular
field has Lipschitz constant \(C(S+k)\) and fixes the axis. Also
\(|(\log r)'|\le C(S+k)\). Thus labels initially in the cap of radius
\(c\rho e^{-CD_0}\) land in the required cap with weights at least
\(S_0e^{-CD_0}\). A uniform cap of chord radius \(0<r<1\) has
probability at least \((cr)^d\). For \(d\ge2\) integrate
\(\sin^{d-2}\theta\) from \(r/2\) to \(r\), using
\(\sin\theta\ge2\theta/\pi\) there and denominator at most \(\pi\). For
\(d=1\) use probability \(1/2\). Substitution in (A.8) proves (A.A) in
normalized variables.

\subsection{A faster bound from a uniform start}

Assume \(d^{-B}\le S_0\le Bd\). Whenever \(d\le C_B(k/\epsilon)^{C_B}\)
for any fixed such polynomial, (A.A) already gives the asserted bound.
We may therefore impose finitely many polynomial lower bounds on \(d\),
starting with \(d\ge2k\). We shall obtain enough relative mass in the
cap at \[
 s=\log(\sqrt d/H)\ge1,\qquad H=L_B\sqrt k,
\] where \(L_B\ge2\) will be fixed below.

Set \(p=|Pu|\), \(p_0=|P\omega|\), \(a=|u_1|\). Use ambient first
derivatives, with endpoint values by continuity. The coordinate
derivatives of \(Q\) have the signs of the corresponding coordinates,
allowing zero, by convexity of \(J\) and invariance under each
coordinate reflection. One can extend \(J\) linearly past the endpoints
to see this in the ambient space. Coordinate hyperplanes are invariant
by uniqueness. The second moment formula and (A.1) give \[
 0\le Q\le u^T\nabla Q\le CS(\alpha p^2/k+1/d),\qquad
 |Q_1|\le CS(\alpha p/k+\sqrt{\alpha/(kd)}).
 \tag{A.9}
\] Indeed \(q\arcsin q\le(1+\beta)q^2\) and for the last bound apply the
Cauchy-Schwarz inequality to \(v_1\) and \(u^Tv\). Since
\(u'=(I-uu^T)\nabla(T-Q)\) and \(\arcsin u_j/u_j\le1+\beta p^2\) for a
nonzero teacher coordinate, \[
 (\log |u_j|)'\le1+C f,\qquad |T-Q|\le C f,\qquad
 f=(1+S/k)p^2+S/d .
 \tag{A.10}
\] The first bound holds for \(\log p\) when defined, by averaging. Put
\(w(t)=\exp(4\int_0^t(T-Q)\,d\tau)\) along a label. The normalized
measure \(\nu\) is the image of the label probability weighted by
\(w/\mathbb E_\omega w\), since the other factor in \(r\) is common.

By (A.3), \(S\le4k\) after time one and
\(\int_0^1 S\le C_B(k+\log(2d))\). For \(p_0\le d^{-1/4}\) we claim that
throughout \(0\le t\le s\), \[
 p(t)\le Cp_0e^t,\qquad \int_0^t f\le C_B(1+\log_+(p_0e^t)).
 \tag{A.11}
\] On the first unit interval temporarily impose \(p\le4e p_0\). Then
\(\int f\) is at most \(C_B[d^{-1/2}(1+\log(2d)/k)+(k+\log(2d))/d]\), as
small as desired. Integration of (A.10) precludes first equality and
yields \(p(1)\le2e p_0\). Zero projections stay zero. From time one
until \(p_0e^t=c\) impose \(p\le4p_0 e^t\). The integral of \(f\) on
this part is at most \(40c^2+4ks/d\). Fix \(c\) small and \(d\)
sufficiently large to make the error in the logarithm less than
\(\log 2\). This again closes the estimate, with \(ep_0<c\) initially.
Subsequently use \(p\le1\) and the remaining duration at most
\(\log_+(p_0e^t/c)\). This proves (A.11). It follows that \[
 w^{\pm1}\le C_B(1+p_0e^t)^{C_B},\qquad
 |u_j(t)|\le C_B|\omega_j|e^t(1+p_0e^t)^{C_B}\quad(j\le k).
 \tag{A.12}
\]

For other labels \(w\le e^{4\beta t}\le d^{2\beta}\). Separating a
Gaussian into radius and direction gives, for positive integers \(l\),
\[
 \mathbb E p_0^{2l}=\prod_{j=0}^{l-1}\frac{k+2j}{d+2j},
\] since the radial moments in dimension \(n\) are
\(\prod_{j=0}^{l-1}(n+2j)\) by integration by parts. The exceptional
weighted expectation is at most
\(C_l d^{2\beta} k^l d^{-l/2}\le d^{-2}\) for \(l=20\), \(d\ge C k^8\).
On the set \(p_0\le2\sqrt{k/d}\), of probability at least \(3/4\),
(A.12) gives \(w\ge c_B\). Since \(e^t\sqrt{k/d}\le1\), the moment
formula bounds every fixed moment of \(p_0e^t\) by a constant times the
corresponding power of \(e^t\sqrt{k/d}\), using higher even moments if
needed. Apply (A.11) and (A.12) to obtain \[
 c_B\le\mathbb E w\le C_B,\qquad
 \alpha(t)=\mathbb E(wp^2)/\mathbb E w\le C_B k e^{2t}/d .
 \tag{A.13}
\] All constants so far are uniform for \(H\ge2\sqrt k\) with \(s\ge1\).

Consider the labels \[
 Y/\sqrt d\le\omega_1\le2Y/\sqrt d,\qquad
 |(\omega_2,\ldots,\omega_k)|\le\eta/\sqrt d
\] with \(Y\ge H\), \(0<\eta\le1\), \(3Y/\sqrt d\le d^{-1/4}\) and
\(2Y/\sqrt d<1/2\). Here \(a=u_1>0\). Put \(D^2=p^2-a^2\) and
\(A=a/\sqrt{1-a^2}\). The axis is fixed, so these labels cannot reach it
in finite time by backwards uniqueness. Equation (A.9) gives \[
 (\log a)'\ge1-Cp^2-C(S/k)(\alpha p/a+\sqrt{\alpha k/d}/a).
 \tag{A.14}
\] For a sharper estimate the teacher contributes
\((1-a^2)\arcsin a-a\sum_{j=2}^k u_j\arcsin u_j\) to \(a'\). The student
contributes at least \(-(1-a^2)Q_1\) by the coordinate signs. Dividing
by \(a(1-a^2)\) gives \[
 (\log A)'\ge1-CD^2/(1-a^2)-C(S/k)(\alpha p/a+\sqrt{\alpha k/d}/a).
 \tag{A.15}
\]

Fix the constants in (A.12) and (A.13) first. Write
\(D\le K_B\eta e^t(1+3Y/H)^N/\sqrt d\) by (A.12), with \(N\) depending
only on \(B\). We choose \(L_B\) sufficiently large, then \[
 Y=100H/\rho,\quad A_*=10/\rho,\qquad
 \eta=c_B\rho^2(1+3Y/H)^{-N-2}
\] with \(c_B\) sufficiently small, and finally increase the dimension
threshold. To justify this order consider the interval from zero while
\(Y e^t/(2\sqrt d)\le A\le A_*\). On it \[
 D/a\le2K_B\eta(1+3Y/H)^N(1+A_*)/Y\le1,\qquad
 \sqrt{\alpha k/d}/a\le C_B k(1+A_*)/(Y\sqrt d).
\] Hence \(p/a\le2\). The three integrated errors in (A.15) are bounded
respectively by \[
 C_B(1+A_*^2)\eta^2(1+3Y/H)^{2N}/H^2,\quad
 C_B[(k+\log(2d))/d+k/H^2],\quad
 C_B k(1+A_*)(1+\log(2d))/(Y\sqrt d).
\] The middle estimate integrates (A.13) separately before and after
time one. The last uses \(\int_0^s S/k\le C_B(1+\log(2d))\). The term
\(C_B k/H^2\) is made small by \(L_B\) independently of \(Y,\eta\). The
first error is made small by \(c_B\) and the remaining terms by \(d\).
Make the sum strictly less than \(\log 2\). The lower barrier cannot be
crossed, and \(Y e^s/(2\sqrt d)=50/\rho>A_*\), so \(A\) reaches \(A_*\)
by \(s\).

On any subsequent interval with \(A_*/2\le A\le A_*\) we have
\(a\ge1/2\), \(p/a\le2\) and may replace the last integrated bound by
\(C_B\sqrt{k/d}(1+\log(2d))\). Again the sum is less than \(\log 2\),
ruling out a descent across this interval. Thus \(A(s)\ge A_*/2\),
giving chord distance \(\sqrt{2(1-a)}\le1/A(s)\le\rho\).

The probability of these labels is at least \[
 c\exp(-CY^2)(c\eta/\sqrt k)^{k-1}.
\] Indeed before normalizing a standard Gaussian restrict the first
coordinate to \([1.3Y,1.5Y]\), the remaining teacher coordinates in
absolute value to \(\eta/(2\sqrt k)\), and the complementary norm to
\([0.9,1.1]\sqrt d\). The last event has probability at least \(1/2\) by
the mean \(d-k\) and variance \(2(d-k)\) of its square. The total norm
lies between \(0.9\sqrt d\) and \(1.3\sqrt d\) for sufficiently large
\(d\), and integration of the independent densities gives the bound. The
empty set of other teacher coordinates costs a factor one. By (A.12) the
chosen weights \(w(s)\) are at least \(c_B(1+3Y/H)^{-C_B}\). Thus by
(A.13) the relative cap mass is at least
\(\exp(-C_B(k/\epsilon)^{C_B})\).

If \(S(s)<k/4\), wait for it to reach \(k/4\). By (A.3) the wait costs
at most \(C_B\log(2d)/k\), since the lower boundary cannot be crossed
downwards and \(S_0\ge d^{-B}\). During the wait \(h_0\le-k/2\), so
(A.6) and the chart estimate give \((\log|y_j|)'\le-c\) for every
nonzero block. The chord distance decreases with \(|y|\). Also \[
 (\log(r/S))'=4\left(\int h\,d\nu-h(u)\right)\ge-CS-Ck|y|^2
\] by \(T\le\beta\), \(Q\ge0\) and the quadratic bound at the axis. Here
\(\int S\le1/8\) during the wait by \(S'\ge2kS\), and
\(\int k|y|^2\le Ck\rho^2\). The relative mass therefore loses at most a
constant factor. Now (A.8) gives the faster time bound. Every dimension
restriction is polynomial in \(k/\epsilon\), since
\(\rho^{-1},H,Y,\eta^{-1}\) are polynomially bounded and
\(\log(2d)\le C d^{1/4}\). Finally \(\mathcal L=\lambda^2\mu^2 E\) on
the continuum and \(t=\tau/(\lambda^2\mu^2)\), proving both time bounds
in Theorem I.

\subsection{Comparison at finite width}

Write \(\Theta\) for all finite parameters and \(\mathcal A\) for the
student map with components \(\mathcal F(Z)\) and, in the ReLU case,
\((\sum_i w_i+2b)/\mu\). The second target is \((V+2b_*)/\mu\). Write
\(\overline{\mathcal A}\) for the deterministic continuum student and
\(G\) for its normalized residual, with zero odd part. Let \(\Upsilon\)
start at the actual initialization and evolve by \[
 \Upsilon'=-D\mathcal A(\Upsilon)^*G .
\] Its linear coefficient is constant when present. Its rows \(Y_i\) are
independent since the forcing is deterministic. Each follows the
continuum direction for its initial label, with squared length
\(r(\tau,\omega_i)U_i/m\) where \(U_i\) is independent of the label and
is one or a chi-square variable with \(d\) degrees of freedom divided by
\(d\). Thus \(\mathbb E U_i=1\), \(\mathbb E U_i^2\le3\) and
\(\mathbb E\mathcal A(\Upsilon)=\overline{\mathcal A}\), including the
odd component by antipodal symmetry.

For deterministic horizon \(t\) in normalized time define \[
 n=\begin{cases}k&d=k\ \text{or}\ d\ge2k,\\1&k<d<2k,\end{cases}
 \quad A_0=1+|S-k|+S/n,\qquad I=\int_0^t A_0\,d\tau ,
\] where \(S\) always refers to the continuum. We need an upper bound on
the Hessian of \(-|z|^2h(\widehat z)\). The second moment has norm at
most \(1/n\). Consequently \(|h|\le CA_0\) by (A.1), and
\(|\nabla_s h|\le C(1+S/n)\) by testing the ambient gradients on unit
vectors, using \(|\arcsin q|\le(1+\beta)|q|\) and the Cauchy-Schwarz
inequality. In the Hessian of \(-Q\) discard the negative projected
terms of (A.4), leaving at most \(CS/n\) times the identity. For \(T\)
the positive terms with \(|u_a|\le1/2\) sum to at most twice the
identity by orthogonality on tangent vectors. At most four remaining
terms each have norm at most one. Differentiating in the radial and
tangential frame gives the Hessian of \(|z|^2h(\widehat z)\) as \[
 \begin{pmatrix}2h&(\nabla_s h)^T\\ \nabla_s h&2hI+\nabla_s^2h\end{pmatrix}.
\] Thus the largest eigenvalue of the negative of this matrix is at most
\(CA_0\). Segment integration, splitting at zero where the gradient is
continuous, gives the corresponding one-sided difference inequality for
\(-D\mathcal A(\cdot)^*G\). The odd component adds zero to this field.

Put \(\Delta=\Theta-\Upsilon\), \(D=\|\Delta\|\) and
\(N=\|\mathcal A(\Upsilon)-\overline{\mathcal A}\|\). We have \[
 \|\mathcal A(\Theta)-\mathcal A(\Upsilon)-D\mathcal A(\Theta)\Delta\|
 \le C(\|Z\|^{1/2}D^{3/2}+D^2),\qquad
 \|D\mathcal A(\Theta)\|\le C(1+\|Z\|).
 \tag{A.16}
\] Here and below matrix norms on row arrays are Frobenius norms. For
the even component the row derivative on \(v\) is
\(|z|\operatorname{sign}(z^TX)X^T(I+uu^T)v/\mu\). For directions at
angle \(\theta\) the difference of the signs times \(X^Tv\) has norm at
most \(C\sqrt\theta |v|\). The discrepancy occupies planar wedges of
probability \(\theta/\pi\), independent of planar radius and orthogonal
coordinates. The collinear cases follow directly. For a displacement
\(l\) of length at most \(|z|/2\), the angle is at most \(C|l|/|z|\), so
the derivative changes by at most \(C\sqrt{|z||l|}\). For larger
displacements use \(C|l|\) by the derivative size bound. The odd row
derivative changes by at most \(C|l|\) by normalization, and the linear
coefficient contributes no remainder. Integrate along segments and use
Hölder's inequality
\(\sum_i |z_i|^{1/2}|l_i|^{3/2}\le\|Z\|^{1/2}\|l\|^{3/2}\). This proves
(A.16), including at zero.

Subtracting the two flows gives \[
 \begin{aligned}
 (D^2)'/2&\le CA_0D^2-
 \langle D\mathcal A(\Theta)\Delta,\mathcal A(\Theta)-\overline{\mathcal A}\rangle\\
 &\le CA_0D^2+C(N^2+\|Z\|D^3+D^4).
 \end{aligned}
 \tag{A.17}
\] Indeed the derivative in the pairing equals the output difference
there up to an error of norm at most \(N\) plus the remainder in (A.16).
Complete the negative square. In particular this estimate retains the
coupling through the trained linear coefficient.

As \(r(\tau,\omega)\le S_0 e^{CI}\) for \(\tau\le t\) by (A.2),
independence and the row output norm bound \(CrU_i/m\) give \[
 \mathbb E\left[N(t)^2+\int_0^t N^2\,d\tau\right]
 \le C(1+t)S_0^2 e^{CI}/m.
 \tag{A.18}
\] The centred cross terms vanish and the bounded second moments justify
integration. Except on a set of probability at most \(2/m\),
\(\sum_i U_i/m\le2\) by Chebyshev's inequality. On this event the
initial normalized residual has norm at most \(C(S_0+k)\), since the
initial linear term cancels the odd target. Loss monotonicity and the
even mean give \(\sup_{\tau\le t}\|Z\|\le M=C\sqrt{S_0+k}\) for an
absolute choice of \(C\).

Until \(D=1/(1+M)\) the last two powers in (A.17) are bounded by
\(CA_0 D^2\). Since \(D(0)=0\), Gronwall's inequality gives
\(\sup D^2\le C e^{CI}\int_0^t N^2\) up to this stop. Hence for
\(0<\delta,\xi<1\), \[
 m\ge C\xi^{-1}\delta^{-2}(1+M)^2(1+t)(1+S_0)^2e^{CI}
 \ \Longrightarrow\
 \mathbb P\{\|\mathcal A(\Theta(t))-\overline{\mathcal A}(t)\|>\delta\}\le\xi .
 \tag{A.19}
\] Indeed by (A.18) and Markov's inequality we can require
\(N(t)\le\delta/2\) and \(Ce^{CI}\int_0^t N^2\le c^2\delta^2/(1+M)^2\)
outside probability \(\xi/2\), reserving the other half for the mass
event. Choose \(c<1\) sufficiently small. Continuity excludes the stop
and integrating the derivative bound on the final segment gives output
difference from \(\Upsilon\) at most \(\delta/2\).

For \(n=k\) the covariance estimate and (A.2) give
\(|(\log S)'-4(k-S)|\le C(1+S/k)\). Thus almost everywhere \[
 (|\log(S/k)|)'\le-4|S-k|+C(1+S/k).
\] Also \(\int_0^t S\le4kt+C\log_+(S_0/k)\) by (A.3), integrating
separately above \(4k\). It follows that \(I\le C(t+|\log(S_0/k)|)\)
when \(d=k\) or \(d\ge2k\). When \(k<d<2k\) use
\(I\le C(1+k)t+C\log_+(S_0/k)\).

Choose \(t\) to be the deterministic first time \(E\le\epsilon_0/8\).
The faster bound and the initialization range give \[
 I+t\le C_B\log(2d)+C_B k^{C_B},
\] since in the middle range \(\log(2d)\le\log(4k)\). Take
\(\delta=\sqrt{\epsilon_0}/2\). Increasing \(C_B\) in (A.B) covers
(A.19), including its polynomial factors. With probability at least
\(1-\xi\) the full normalized finite residual has norm at most
\(\sqrt{2\epsilon_0/8}+\delta=\sqrt{\epsilon_0}\). Its original loss is
at most \(\lambda^2\mu^2\epsilon_0/2\). We finish by proving the
required local result.

\subsection{Local decay and convergence}

In this section use original time. We give the local argument for
orthonormal teachers. Write \(\phi_v=|v^TX|\),
\(g=\sum_i\phi_{w_i}-\sum_a\phi_{e_a}\), \(\delta=\|g\|_2\) and
\(L=\delta^2/2\). For the even calculation orient each nonzero row
towards a nearest teacher line, breaking ties arbitrarily. Denote the
resulting raw vector still by \(w_i=r_i u_i\), its teacher index by
\(a(i)\), and put \(c_i=u_i^Te_{a(i)}\ge0\), \(s_i=\sqrt{1-c_i^2}\).
Reversing a row changes the sign of its even gradient and preserves its
norm. Omit zero rows.

First, \[
 M_2=\sum_i r_i s_i^2\le10 k\delta .
 \tag{A.20}
\] Indeed \(H_4(x)=x^4-6x^2+3\) satisfies \(\mathbb E H_4(X_1)^2=24\)
and \(\mathbb E H_4(X_1)|X_1|=-\mu\) by Gaussian moments. Conditional
expectation given \(u^TX\) sends \(H_4(e_a^TX)\) to \(u_a^4H_4(u^TX)\)
by expanding the fourth power with independent Gaussian noise. Thus
pairing \(g\) with \((1+\sum_a H_4(e_a^TX))/\mu\) gives
\(\sum_i r_i(1-\sum_a u_{ia}^4)\), since each teacher pairs to zero.
This dominates \(M_2\) by \(\sum_a u_{ia}^4\le c_i^2\), and the test
norm is at most \(10k\).

For \(0<h\le1/2\) we also have \[
 \sum_{s_i\le h} r_i s_i^2\le 2^{22} k\sqrt h\,\delta .
 \tag{A.21}
\] Fix \(a\), write \(X=xe_a+Y\) with independent components and average
\(g\) over \(Y\). The resulting function of \(x\) has Gaussian norm at
most \(\delta\). For \(0<t\le h\) pair it in Lebesgue measure with
\(t^{-2}\chi''(x/t)\), where \(\chi(y)=16(y-1)^2(2-y)^2\) on \([1,2]\)
and zero elsewhere. The pairing is bounded in absolute value by
\(80\delta t^{-3/2}\) by the Cauchy-Schwarz inequality, since
\(|\chi''|\le32\) almost everywhere and the Gaussian density on
\([0,1]\) exceeds \(1/5\). All teachers are affine on this interval of
integration for fixed \(Y\) by orthogonality. The bump and its
derivative vanish at both ends. Two integrations by parts across each
student kink give nonnegative contributions \[
 2r_i|c|\,\mathbb E_Y\chi(-u_i^TY/(tc)),\qquad c=u_i^Te_a\ne0,
\] and zero for \(c=0\). Finite first moments justify averaging. For
\(a(i)=a\), \(t/2<s_i\le t\), one has \(c\ge\sqrt3/2\) and the argument
has standard deviation in \([1/2,2]\). It lies in \([5/4,7/4]\) with
probability at least \(\exp(-49/8)/(4\sqrt{2\pi})>1/5000\) by the
density bound. There \(\chi\ge9/16\). The shell mass in this group is
therefore at most \(10^6\delta t^{-3/2}\). Multiply by \(t^2\) and sum
over \(t=h2^{-j}\) for \(j\ge0\) and all groups, using
\(\sum_j2^{-j/2}<4\). This proves (A.21).

Put \(B_a=\sum_{a(i)=a}w_i-e_a\) and
\(f=\sum_a\operatorname{sign}(e_a^TX)B_a^TX\). Then \(g-f\ge0\) and its
mean is \(\mu\sum_i r_i(1-c_i)\le\mu M_2\) by Gaussian conditioning.
Consequently \(\|f\|_1\le\delta+\mu M_2\). To recover a row write
\(B_a=l e_a+v\), \(v\perp e_a\). For fixed \(Y\) as above, \[
 f=C(Y)+xD(Y)+l|x|+\operatorname{sign}(x)v^TY
\] almost everywhere, since other teacher signs are independent of
\(x\). Pair on \([-1,1]\) in Lebesgue measure with
\(\operatorname{sign}(x)-3x/2\) and \(|x|-1/2\). Both are bounded by one
and annihilate \(1,x\). The pairings are \(v^TY/2\) and \(l/6\) by
direct integration. Take absolute values before averaging and use the
density lower bound \(1/5\). Thus \(\|f\|_1\ge\mu|v|/10\) and
\(\|f\|_1\ge|l|/30\). In particular \[
 \|B\|\le2^{10}k^{3/2}\delta,\qquad
 g(X)\ge-\sum_a|B_a^TX| .
 \tag{A.22}
\]

Take \(h=2^{-72}k^{-6}\) and assume \(\delta\le2^{-152}k^{-13}\). Keep
the rows with \(s_i\le h\) in each group and write \(R_a\) for their
mass. The other rows have total mass at most \(M_2/h^2\). Projecting
\(B_a\) on \(e_a\) gives \[
 |R_a-1|\le |B_a|+M_2+M_2/h^2\le D_0\delta,\qquad D_0=2^{150}k^{13}.
\] Hence \(R_a\ge1/2\). Put \(w_i'=r_i e_a/R_a\) on the retained rows in
group \(a\) and zero elsewhere. These raw rows give a fit. Splitting the
difference at \(r_i e_a\) and using \(|u_i-e_a|^2\le2s_i^2\) gives \[
 \sum_i |w_i-w_i'|^2/r_i
 \le (h^{-2}+4)M_2+2\sum_a(R_a-1)^2/R_a
 \le 2^{153} k^{14}\delta ,
 \tag{A.23}
\] since \(|R_a-1|\le R_a\).

The derivative of the even student in the raw directions \(w_i-w_i'\) is
\(g+Q_0\), where \[
 Q_0=\sum_{\rm kept}(r_i/R_{a(i)})q_i,\qquad
 q_i=\phi_{e_{a(i)}}-\operatorname{sign}(u_i^TX)e_{a(i)}^TX\ge0 .
\] Conditioning on \(u_i^TX\) gives \(\mathbb E q_i=\mu(1-c_i)\). Thus
\(\mathbb E Q_0\le 2^{23}k\sqrt h\,\delta\) by (A.21). For each \(q_i\),
\(\mathbb E[|v^TX|q_i]\le3|v|\mathbb E q_i\). Indeed its dependence is
on a projection of dimension one or two. The independent perpendicular
part costs at most \(\mu|v|\mathbb E q_i\). In the projection,
homogeneity and independence of radius and direction give the ratio of
the second radial moment to the first, \(1/\mu\) or \(2\mu\), both at
most two. It follows from (A.22) that \[
 \mathbb E[g Q_0]\ge-3\sqrt k\|B\|\mathbb E Q_0\ge-\delta^2/2 .
\] Write \(d_i\) for the raw gradient of \(L\). Since the row derivative
of \(w\) has least singular value at least \(\sqrt{r_i}\), \[
 \|\nabla_Z L\|(2^{153}k^{14}\delta)^{1/2}
 \ge \sum_i\langle d_i,w_i-w_i'\rangle
 =\delta^2+\mathbb E[gQ_0]\ge\delta^2/2
\] by the weighted Cauchy-Schwarz inequality and (A.23). This yields
\(\|\nabla_Z L\|\ge 2^{-78} k^{-7}L^{3/4}\), also at zero.

For ReLU restore the actual row signs and put
\(\zeta=b-b_*+(\sum_i w_i-V)/2\). Then \(\mathcal L=L/4+|\zeta|^2/2\).
In either model \(\mathcal L\le\epsilon_0\) implies
\(\delta\le\sqrt{8\epsilon_0}\le2^{-152}k^{-13}\) and the mean gives
\(S\le k+\delta/\mu\le k+1\). In the ReLU case the linear gradient is
\(\zeta\), and the odd row gradient is
\(\sqrt{r_i}(I+u_i u_i^T)\zeta/2\). Thus \[
 |\zeta|\le\|\nabla\mathcal L\|,\qquad
 \|\nabla_Z L\|/4\le(1+\sqrt S)\|\nabla\mathcal L\|.
\] Since \(|\zeta|\le1\), we have
\(\mathcal L^{3/4}\le L^{3/4}+|\zeta|\). Combining the estimates gives,
in both models, \[
 \|\nabla\mathcal L\|\ge c_{\rm loc}\mathcal L^{3/4}.
\] The derivative of the loss is the negative squared gradient norm, so
integration gives (A.C). Integrating the derivative of
\(\mathcal L^{1/4}\) bounds the remaining path length by
\(4\mathcal L^{1/4}/c_{\rm loc}\) until zero loss or infinite time. A
zero loss is stationary. Completeness and continuity now give
convergence to a fit, proving Theorem II.

For the continuum fix any \(S_0>0\). At each fixed finite time (A.19)
gives convergence in probability of finite losses to the continuum value
as \(m\to\infty\). This holds jointly at any two fixed times by a union
bound. If the continuum starts the comparison strictly below
\(\epsilon_0\), the finite inequality (A.C) therefore passes to the
limit by continuity, including at zero. At equality the continuum loss
decreases strictly. Indeed the time dependent angular field is Lipschitz
on each bounded time interval, so solving backwards gives a surjective
characteristic map. Positive continuous weights give full support.
Vanishing dissipation in (A.2) would imply \(h=0\) everywhere, hence
\(E=0\) by (A.2). Apply the strict sublevel result at times decreasing
to the equality time. This proves (A.C) and completes Theorem I.

\section{Polynomial width for $k\log(2k)\le(\log d)^3$}\label{app:B}
\subsection{Theorem}

Let \(B\ge1\) be fixed. There are constants \(P,C\) depending only on
\(B\) with the following property. Let \(1\le k\le d\), let
\(e_1,\ldots,e_k\) be orthonormal, and suppose \[
 k\log(2k)\le(\log d)^3,\qquad m\ge d^P,\qquad d^{-B}\le S_0\le Bd .
\] Start the rows independently with law \(N(0,S_0 I_d/(md))\). Run
Euclidean gradient flow in the rows \(z_i\) for \[
 L=\tfrac12\mathbb E\left(\sum_{i=1}^m |z_i|\,|z_i^TX|
                         -\sum_{j=1}^k |e_j^TX|\right)^2,\qquad X\sim N(0,I_d).
\] With probability \(1-o(1)\) as \(d\to\infty\), the loss reaches
\(2^{-584}k^{-110}\) or less by time \(d^C\), and the rows converge to
an exact fit. The probability bound is uniform over the displayed data.
All logarithms are natural.

We compare the network first with a symmetric distribution of directions
and then with a distribution having a separate mass on each teacher
line. The second comparison allows for random differences in the times
at which the lines acquire appreciable mass. The key estimate is a lower
bound on the background second moments in many teacher directions during
this interval.

\subsection{Preliminaries and scales}

We use the absolute value model of Appendix A. Its section
``Normalization and equations'', in particular (A.1) to (A.4) there,
gives the kernel, the flow equations and the regularity used below. We
use its Theorem II for bounded \(k\), and the finite parameter
conclusion of ``Local decay and convergence'' for arbitrary \(k\). We
give the other references at the points of use. Equation numbers without
a source refer to the present proof.

Use time \(\tau=(2/\pi)t_{\rm original}\), writing primes for
differentiation in this clock. For \(r=|z|^2\) and \(u=z/|z|\) the
normalized row output is \(r\psi_u\) where
\(\psi_u=|u^TX|/\sqrt{2/\pi}\). Integrate against the mass measure
\(\mu\) of directions, with total mass \(S\). Write
\(G=\int\psi_u\,d\mu-\sum_j\psi_{e_j}\), \(E=\|G\|_2^2/2=(\pi/2)L\) and
\(h(u)=\langle G,\psi_u\rangle\). Then \[
 \langle\psi_u,\psi_w\rangle=1+J(u\cdot w),\qquad
 J(x)=\sqrt{1-x^2}+x\arcsin x-1,
\] \[
 u'=-\nabla_s h,\qquad (\log r)'=-4h,\qquad
 4S(k-(\pi/2)S)\le S'\le 4S(k+\pi/2-1-S).
 \tag{B.1}
\] Here \(\nabla_s\) denotes spherical gradient. On a continuous label
space \(r\) is density per original probability label. Restrictions of
the initial law retain the original integration weights. All our
deterministic comparisons have compact label sets, taking closures where
needed, and possibly finitely many atoms. The gradient of the kernel is
jointly Lipschitz on the two spheres. The sup norm Picard argument
applies to directions and densities, since the total mass bound bounds
the logarithmic speeds on finite intervals. This gives existence,
uniqueness and preservation of the stated symmetries. We represent a
mass on a line by equal masses at its two poles whenever we want
reflection symmetry. Only the sum of those masses enters the field.

For \(k\) in any fixed finite range, Theorem II, (A.B) of Appendix A,
with failure probability \(d^{-1}\) suffices for all sufficiently large
\(d\) with the same \(P\) larger than its dimension exponent plus two.
Indeed \(\exp(C_B k^{C_B})\) is bounded in that range. The final time
estimate in ``Comparison at finite width'' in Appendix A gives entry
into the stated loss sublevel in time \(O_B(\log(2d)+k^{C_B})\). We
henceforth work along arbitrary sequences with \(k\to\infty\). This
suffices for uniformity by subsequence extraction. Dimension exceeds
every fixed power of \(k\) eventually. In particular \(d\ge 2k\)
eventually. Use \[
 D=\min(\sqrt k,\log m),\quad q=D/k,\quad
 W_0=(1+k/D^2)\log k,\qquad J_1=\log k+(k/D^2)\log\log k .
\] We shall use \[
 \log k=o(D),\quad W_0/D\le P^{-3}+o(1),\quad
 qW_0=o(1),\quad J_1=o(D),\quad J_1^3\log k/k=o(1).
 \tag{B.2}
\] For \(D=\sqrt k\) these follow by substitution. Otherwise
\(D^3\ge P^3 k\log(2k)\), \(qW_0\le2\log k/D\), and the last bound
follows from
\(k^2(\log\log k)^3\log k/D^6\le(\log\log k)^3/(P^6\log k)\). Thus
\(W_0/D\) can be required to be smaller than any fixed positive constant
by increasing \(P\). Constants below may depend on \(B\) and fixed
choices in the proof, independently of \(P\) once its indicated lower
bounds hold. In particular, no limit of zero for \(W_0/D\) is assumed.

\subsection{Fields and comparison estimates}

Put \(H(x)=J(x)-x^2/2\), \(\beta=H(1)=\pi/2-3/2\), \(\delta=2\beta\),
\(g=1+\delta\), \(\theta=\delta/g\). In particular \(.141<\delta<.142\).
Let \(p\) be the length of the projection of \(u\) on the teacher span,
\(v\) its normalized projection when defined, \(x=\max_j v_j^2\), and
\(U=\sum_j H(u_j)\), with \(u_j=u\cdot e_j\). The series for \(\arcsin\)
gives \(0\le H(y)\le\beta y^4\) and
\(y^2/6\le H'(y)/y\le (\pi/2-1)y^2\). We use continuous limits of these
scalar quotients at zero.

Let the reference consist of masses \(a_j\) on teacher lines and a
background invariant under teacher sign changes and all orthogonal maps
on the complement. Write \[
 b_j=\int w_j^2\,d\mu_{\rm bg},\quad kn=\int(1-p(w)^2)\,d\mu_{\rm bg},
 \quad c_o=kn/(d-k),\quad X_j=a_j+b_j,\quad l=2(k-S).
\] Its covariance is diagonal and its axes are stationary in angle. With
\(V(u)=\int H(u\cdot w)\,d\mu_{\rm bg}\), \[
 h=-l/2+\tfrac12\sum_j(X_j-1)u_j^2+\tfrac12 c_o(1-p^2)
      -\sum_j(1-a_j)H(u_j)+V .
 \tag{B.3}
\] Writing \(V_j\) for an ambient partial derivative gives \[\begin{gathered}
 (\log|z_j|)'=l+1-X_j+R_j,\\
 R_j=(1-a_j)H'(u_j)/u_j-V_j/u_j+
 \sum_i(1-a_i)(2H(u_i)-u_iH'(u_i))-2V+u\cdot\nabla V .\end{gathered}\tag{B.4}\] Indeed the projection adds \(u\cdot\nabla h\) to
\(-2h-\partial_jh/u_j\), cancelling the quadratic terms common to
coordinates. For a complement coordinate replace \(1-X_j\) by \(-c_o\)
and omit the first term of \(R_j\). Reflections preserve coordinate
zeros. For a zero coordinate, use the corresponding multiplicative
bounds on its derivative without division. On an axis
\((\log a_j)'=2[l+g(1-a_j)-b_j-2V(e_j)]\).

Suppose \(S\le2k\), \(\max b_j=O(1)\) and the background teacher squares
are at most \(Q\), with \(1/k\le Q\le k^{-c}\) for fixed \(c>0\).
Uniformly for all test directions and coordinates, \[
 |V_j/u_j|+|V|+|u\cdot\nabla V|\le C Q(\max b_i+c_o)+O(k^{-500}).
 \tag{B.5}
\] To prove this, fix a complement basis. Outside mass \(O(k^{-1000})\)
its coordinates have squares at most \(d^{-1/2}\) by the normalized
Gaussian representation and the exponential lower tail of the squared
radius. In fact the mass lost is at most \(Ckd e^{-c\sqrt d}\), by
taking a union bound in a basis of the complement of dimension at least
\(d/2\). Condition on magnitudes and average independent signs. Pair the
two signs at \(j\), with \(s\) the signed sum of the other products and
\(t=|u_jw_j|\). For \(|s|+t\le1/2\) the paired quotient is bounded by
\(Cw_j^2(s^2+t^2)\) by \(H''(y)\le Cy^2\) there. Everywhere it is
bounded by a constant since \(\arcsin(u\cdot w)\) is \(\pi/2\) minus
spherical distance and reflection of the test coordinate moves \(u\)
through \(2\arcsin |u_j|\). Since \(t\le\sqrt Q\) and the sum of squared
coefficients in \(s\) is at most \(Q\), the exceptional sign probability
is at most \(2e^{-c/Q}\) by \(\cosh y\le e^{y^2/2}\). The conditional
second moment of \(s\) is at most \(Q\). Integration proves the
derivative estimate and summing with weights \(u_j^2\) and using
convexity gives \(0\le V\le u\cdot\nabla V\). A sign and rotation
invariant discarded mass \(M\) adds at most \(CM\) to this estimate. For
test teacher squares at most \(Q\), (B.4), its complement error
including \(-c_o\), and \(2V(e_j)\) thus have error bound \[
 C Q(\max|1-a_i|+\max b_i)+O(k^{-500})+CM .
 \tag{B.6}
\] Here \(c_o=O(k/d)\) and the errors in (B.4) refer to \(R_j\).

Let \(Y\) be rows driven by the reference field, \(Z\) the corresponding
real rows, \(J_0=\|Z-Y\|_F\), \(N\) the output norm discrepancy of \(Y\)
from the reference, and \(M\) the mass of additional real rows omitted
from \(Z\). With masses \(O(k)\), if \(\mathcal A_i\) is the smallest
nonnegative upper bound for the largest eigenvalue of the Hessian of
\(-|z|^2 h(\widehat z)\) on the nonzero part of the corresponding
segment and \(A=\max \mathcal A_i\), then \[
 \tfrac12(J_0^2)'\le A J_0^2+C(N^2+M^2+\sqrt k J_0^3+J_0^4),
 \quad
 \Delta_i'\le(\mathcal A_i+2h(\widehat Y_i))\Delta_i+C(1+\Delta_i)(N+M+\sqrt k J_0)
 \tag{B.7}
\] for \(\Delta_i=|Z_i-Y_i|/|Y_i|\). Indeed, writing \(\mathcal F\) for
the row output map, the extra term in the first inequality before
estimation is
\(-\langle D\mathcal F(Z)(Z-Y),\mathcal F(Z)-\mathcal F(Y)+B_1\rangle\),
where \(\|B_1\|_2\le N+CM\). Completing the square and using the
remainder in (A.16) of Appendix A gives the bound. More explicitly, put
\(D_1=D\mathcal F(Z)(Z-Y)\). The pairing is at most \[
 -\|D_1\|_2^2+\|D_1\|_2\{C(k^{1/4}J_0^{3/2}+J_0^2)+N+CM\}.
\] The field of the reference is held fixed in the segment estimate.
Split a segment at zero if necessary, using continuity of the row
gradient there. The field error in value and spherical gradient is at
most \(C(N+M+\sqrt k J_0)\) by the row derivative bound and the bounded
feature derivative on the sphere. Division by \(|Y_i|\) gives the second
inequality, also in upper derivative form at zero error. These are
pathwise estimates. The relative estimate uses
\(|Z_i|\le(1+\Delta_i)|Y_i|\) and \((\log|Y_i|)'=-2h(\widehat Y_i)\).

A global upper bound for \(\mathcal A_i\) and \(|h|\) is \[
 C(|l|+\max|1-a_j|+\max b_j+c_o).
 \tag{B.8}
\] Indeed the radial and tangential blocks for \(|z|^2 h\) are
\(2h,\nabla_s h,2hI+\nabla_s^2 h\). Discard the nonpositive projected
ambient Hessian of \(-V\) and bound its scalar and first derivative
terms by covariance using \(|H'(y)|\le C|y|\). For the teacher terms, on
a unit tangent vector \(\xi\) one has \(\xi_j^2\le1-u_j^2\), cancelling
the singularity of \(J''\) at a pole. There are at most four coordinates
above \(1/2\) in modulus and the others have bounded second derivative.
For segments whose normalized directions and the background both have
teacher squares at most \(Q\) and \(0\le a_j\le1\), (B.5) with no
discarded mass improves the bound to \[
 C(|l|+\max|1-X_j|+c_o+Q).
 \tag{B.9}
\] If \(|l|+\max|1-X_j|+\max a_j+Q=o(1)\), within \(o(1)\) of a signed
axis we have \(\mathcal A_i\le 2\beta+o(1)\). In fact \(h=-\beta+o(1)\)
and the spherical gradient is \(o(1)\). The spherical Hessian of \(-U\)
there is \((\pi/2-1)I+o(1)\) by the pole estimate and \(H''(y)=O(y^2)\)
on the remaining small coordinates. The discarded ambient term still has
the favourable sign. The radial block for the flow thus contributes
\(2\beta+o(1)\) to the upper bound, and the tangential block contributes
at most \(2\beta-(\pi/2-1)+o(1)\).

\subsection{The uniform start}

Run the deterministic uniform continuum of total initial mass \(S_0\) up
to \[
 t_b=\log(\sqrt d/(C_B\sqrt k))
\] for a sufficiently large fixed \(C_B\). A sample of the reference
uses independent uniform initial directions and independent multipliers
\(\chi_d^2/d\) on the masses divided by \(m\). With probability tending
to one the relative errors of all real rows from this sample at \(t_b\)
are at most \(m^{-1/5}\). Indeed \(d\ge2k\) and the integral \(I\)
defined in ``Comparison at finite width'' in Appendix A is
\(O_B(\log d)\) by the bound following (A.19) there. By (A.18) there and
Markov's inequality, \(\int N^2\le d^{C(B)}m^{-9/10}\) except with
probability \(O(m^{-1/10})\). With probability \(1-O(1/m)\) the initial
real mass is at most \(2S_0\). Stop the Frobenius distance at
\(1/(1+\sqrt{2S_0+4k})\). Equation (A.17) there gives
\(\sup J_0\le d^{C(B)}m^{-9/20}\), excluding the stop. In the individual
estimate (B.7) use \(C\sqrt{S_0+k}\) in place of \(C\sqrt k\) by this
distance bound and (B.1), and the global curvature and value bound
\(C A_0\) of that section whose integral is \(CI\). The Cauchy-Schwarz
inequality and integration give the asserted relative precision for
large \(P\). To make the choice of width explicit in terms of these
estimates, choose \(H_B\) so that both error bounds before imposing the
target precision are at most \(d^{H_B}m^{-9/20}\). Such an exponent
absorbs \(e^{CI}\), all factors of \(1+S_0+k\) and \(1+t_b\), and both
integrations. It suffices that \(P>4(H_B+2)\), which also excludes the
distance stop.

Write \(p_0,v^0\) for the original projection length and normalized
teacher part. Call \(p_0\in[1/2,2]\sqrt{k/d}\) ordinary, and set
\(s=k\max_j(v_j^0)^2/2\). For ordinary labels with \(s\le A_1D\), for
any fixed \(A_1\), at \(t_b\) we have \[
 c\le p\le1-c,\qquad v_j=(1+O_{A_1}(q))v_j^0,\qquad ck\le r\le Ck .
 \tag{B.10}
\] Here and below the continuum density excludes the sample multiplier.
We give the details to control the effect on arrival times.

Equations (A.9) to (A.13) in ``A faster bound from a uniform start'' in
Appendix A apply since \(d\) exceeds any required polynomial in \(k\).
Here \(H=C_B\sqrt k\ge2\sqrt k\) and \(t_b\ge1\). They give
\(p(t)\le Cp_0e^t\) for \(p_0\le d^{-1/4}\), and the mass average
\(\alpha\) of \(p^2\) is at most \(C_B'ke^{2t}/d\), with constants
uniform in the large coefficient defining \(t_b\). Choose it so
\(p\le1/4\) on ordinary labels. The teacher contribution to
\((\log p)'\) is at least \(1-p^2\). The student contribution is bounded
below by \(-CS(\alpha/k+\sqrt{\alpha/(kd)}/p)\) by testing the ambient
gradient in direction \(v\) and using the two covariance blocks. Until
\(p=p_0 e^t/2\) the integrals of \(p^2\) and \(S\alpha/k\) are
\(O(C_B^{-2})+o(1)\) using \(\int_0^1 S\le C(B)(k+\log d)\) and
\(S\le4k\) subsequently. The cross term costs
\(O((k+1)\log d/\sqrt{kd})\). These exclude that contact for
sufficiently large \(C_B\). For the integral of \(S\alpha/k\) after time
one use \(Ck\int_1^{t_b} e^{2t}/d\,dt\le C/C_B^2\). The loss from the
cross term uses \(\sqrt{\alpha/(kd)}/p\le C/\sqrt{kd}\) up to contact.

The scalar parts and the quadratic cancel in teacher log ratios. By
(A.12) of Appendix A the test teacher squares are at most
\(Cqke^{2t}/d\). Repeat the sign pairing for (B.5) with variance bound
\(Q_t=Cqke^{2t}/d+d^{-1/2}\) from these test coordinates and the
complement of the integration direction. The teacher derivative
quotients of the high order student part are bounded by
\(C Q_t S\alpha/k+CS Q_t^{10}+O(d^{-3})\) using
\(e^{-c/Q_t}\le C Q_t^{10}\). Their integral is \(O(q)\), since after
time one the growing exponential terms cost \(O(q+kq^{10})\), and all
terms with a free negative power of \(d\) absorb polynomial factors in
\(k,\log d\). The teacher terms integrate to \(O(q)\) as well.
Normalizing proves the ratio estimate.

By (B.1) \(S\asymp k\) on the last unit interval, since below \(k/4\)
the log growth rate is at least \(2k\) and
\((B\log d+\log k)/(2k)< t_b-1\) eventually, and the uniform continuum
estimate \(|(\log S)'-4(k-S)|\le C(1+S/k)\) from ``Comparison at finite
width'' in Appendix A gives \(S(t_b)=k+O(1)\) by damping at rate at
least \(ck\) on that interval. The relative weight \(w\) in (A.12) of
Appendix A is bounded above and below by constant multiples of one on
ordinary labels, and its mean is comparable to one. For
\(p_0\le d^{-1/4}\) we have \(w\le C(1+p_0e^{t_b})^C\), with
\(\mathbb E p_0^{2h}=\prod_{i=0}^{h-1}(k+2i)/(d+2i)\), and otherwise
\(w\le d^{2(\pi/2-1)}\) on a set of probability at most
\(C_h k^h d^{-h/2}\). Taking \(h\) large proves \(\mathbb E w^2=O(1)\).
This proves (B.10) and \(\mathbb E r^2=O(k^2)\).

\subsection{The background and the sample}

Restart the clock at \(t_b\). Retain as background ordinary labels with
\(s\le\eta D\), requiring also that every set of at least \(k/2\)
teacher indices carries at least \(c_5\) of the squared norm of \(v^0\).
Here \(\eta,c_5>0\) are sufficiently small constants. The projection and
subset exclusions cost \(Ce^{-ck}\) in probability. Indeed a sum of
\(h\) independent squared standard normals has exponential moment
\((1-2t)^{-h/2}\), giving exponential tails for fixed relative
deviations by Markov's inequality. Except with probability \(e^{-ck}\)
fewer than \(k/4\) teacher normals have absolute value below a
sufficiently small fixed constant by a union bound over subsets, and the
full squared norm of all \(k\) teacher normals is at most \(2k\).

For a fixed teacher coordinate \(s_j=k(v_j^0)^2/2\) the density is
proportional to \(y^{-1/2}(1-2y/k)^{(k-3)/2}\) on \((0,k/2)\) by polar
integration. The normalizing integral is bounded above and below by
constants by integrating on \([0,1]\) and using the exponential upper
bound. The density is at most \(Cy^{-1/2}e^{-y}\) for \(0<y<k/2\) and at
least \(c(A_1)y^{-1/2}e^{-y}\) for \(1\le y\le A_1 D+2\), by expanding
the logarithm and using \(D^2\le k\). Thus the deterministic removed
mass is exponentially small in \(D\) by the second moment bound. Call
failures of the projection or subset cuts, or labels with \(s>A_1D\),
exceptional. If \(D=\log m\) none occur with high probability by a union
bound for large \(A_1\). Otherwise their sampled restart mass is at most
\(e^{-A_2D}\) with high probability for any prescribed fixed \(A_2\) by
choosing \(A_1\) sufficiently large and using the second moment estimate
and Markov's inequality. Indeed the removed probability is at most
\(Ce^{-ck}+Ck e^{-\eta D}\) and for the exceptional probability replace
\(\eta\) by \(A_1\). For the latter the expected sampled mass is bounded
by \(Ck\) times the square root of the probability. One may take
\(A_1>2A_2+4\) and \(A_1>2\). Here and in the bin estimates the sampled
masses are those driven by the uniform continuum. The actual restart
masses differ by factors \(1+O(m^{-1/5})\) on the coupling event.

Run the retained continuum alone, without changing its weights.
Throughout \(0\le t\le100k/D\), \[
 x\le4\eta q,\qquad p\ge c,\qquad
 1-p^2+|l|+|1-b|\le C((1+t)^{-1}+q),\qquad b=b_j=S/k-n .
 \tag{B.11}
\] Indeed permutation symmetry gives the last identity. By (B.1)
\(S\le2k\), and while \(x\le4\eta q\) the log ratios of teacher
coordinates have speeds at most \(C(\eta q+1/k)\) by (B.4) and (B.5).
Integration from (B.10) strictly improves the bound on \(x\) since
\(x(0)\le(2+o(1))\eta q\) and the ratio of any two nonzero coordinate
growth factors is at most \(\exp(C(\eta+1/D))\). Choosing \(\eta\) small
keeps \(|v_j|\) comparable to \(|v_j^0|\). Write \(y=1-p^2\). The radial
equation gives \[
 (\log S)'=-4(S-k)+2(1-b)\mathbb E_{\mu/S}p^2+O(q).
\] Hence \(|S-k|\le C\) by the signs at the two boundaries. The log odds
\(\log(p/\sqrt y)\) have derivative \(n+O(q)\) by (B.4). Since
\(qt\le100\), \(p\) stays bounded below and the odds on all labels
remain comparable. Thus \(n\asymp y\), and \(y'\le-cy^2+Cqy\) gives the
asserted decay above the level \(2Cq/c\). Integrating the damped
equation for \(S-k\) at rate at least \(ck\) proves (B.11). Indeed
\((\log(p/\sqrt y))'=-y'/(2y(1-y))\) and the error in the integrated log
odds is uniformly bounded. For the last damping estimate the source in
\((S-k)'\) is bounded by \(Ck((1+t)^{-1}+q)\), using \(1-b=n+O(1/k)\).
Split the convolution at \(t/2\).

In fact all densities stay comparable to \(k\). Two values of \(h\) on
the support differ by \(O(q+(n+1/k)\max y)\) with bounded integral by
(B.11). Use (B.10), the mass bound and the fact that the retained
probability tends to one to recover the absolute density bounds.
Consequently \(\int w_j^4\,d\mu_{\rm bg}\le C/k\) by the sphere fourth
moment \(3/(k(k+2))\). In the pairing for (B.5), integrate
\(w_j^2(s_{\rm pair}^2+t_{\rm pair}^2)\) after sign averaging. Every
teacher pair has \(\int w_j^2 w_i^2\le C/k\) by the Cauchy-Schwarz
inequality and a mixed pair costs at most \(c_o\). This improves
\(|V_j/u_j|\) to \(C/k\) for all test directions on teacher coordinates.

Set \[
 h_c=\min(\sqrt{6\beta k},\log m),\quad T_c=3k/(2h_c)+h_c/(4\beta),
 \qquad t_s=T_c-\lambda D/(4\beta).
\] Here \(\sqrt{6\beta}D\le h_c\le D\) and \(t_s\) lies between fixed
positive multiples of \(k/D\) below \(100k/D\) for small \(\lambda>0\).
With probability tending to one the following assertions hold together.

\begin{itemize}
\tightlist
\item
  In each integer unit bin \([y,y+1)\) meeting \([\eta D,A_1D]\) the
  nonexceptional sample has restart mass at most \(k^C e^{-y}\) and no
  label has \(s>\log m+C\log k\) among these bins. This follows by the
  density bound, (B.10), Markov's inequality and a union bound. There
  are \(O(D+1)\) bins with expected masses bounded by \(Ck^2e^{-y}\). A
  factor \(k^3\) above the expectation bound suffices. The probability
  of exceeding the upper endpoint for \(s\) is at most
  \(Cmk\exp(-\log m-C'\log k)\) for endpoint coefficient \(C'>2\).
\item
  For every \(j\) the unit interval starting at \(h_c-C_1\log k\)
  contains labels in \(s_j\) of total restart mass at least
  \(e^{-h_c-C\log k}\) with ordinary projection, the subset condition,
  multiplier in \([1/2,2]\), other teacher squares of \(v^0\) at most
  \(C\log k/k\) and their fourth powers summing to at most \(C/k\). Call
  labels with these properties selected for that interval. Given
  \(s_j\), the remaining normalized direction is uniform. The last two
  tests succeed jointly with probability at least \(1/2\) by the density
  estimate and sphere fourth moments. Projection and multiplier are
  independent of \(v^0\), and the absolute subset exclusion is
  negligible. The probability of selection is at least
  \(c D^{-1/2} e^{-h_c} k^{C_1}\), since \(e^{-ck}\) is negligible even
  compared with this probability. The expected count exceeds \(k^5\) for
  large fixed \(C_1\) since \(m\ge e^{h_c}\). Chebyshev's inequality for
  independent rows and a union bound give at least half the expectation
  on every axis. Each such row contributes at least \(ck/m\).
\item
  If \(k/D^2>10\), then \(h_c=D=\log m\). Put
  \(s_\pm=D-\frac12\log D\pm10\log\log k\). For every axis there is a
  selected row in the unit interval starting at \(s_-\). The expected
  count per axis is at least \(c(\log k)^{10}\), using the factor
  \(y^{-1/2}\), so independence bounds the probability of zero by the
  exponential of minus this expectation. Across all axes the expected
  number of pairs of rows and coordinates above \(s_+\) is at most
  \(Ck/(\log k)^{10}\). Hence with high probability fewer than
  \(k/\log^2 k\) rows have \(s>s_+\). The bounds use
  \(m D^{-1/2}e^{-s_\pm}=(\log k)^{\mp10}\). Markov's inequality bounds
  the last failure probability by \(C/(\log k)^8\).
\end{itemize}

We record the concentration estimate used for the background. Include
its deterministic evolution to \(t_s\) and all continuations formed by
adding any admissible vector in \([0,1]^k\) of exact axis masses at
\(t_s\). The admissible bounds will be deterministic. Suppose on a
common interval of length at most a fixed power of \(k\) all background
densities are bounded by \(\exp(o(D))\) uniformly and total masses by
\(2k\). Then simultaneously the sampled background alone has output
discrepancy \[
 N\le e^{-D/5}
 \tag{B.12}
\] with probability tending to one. Sample all original rows, assigning
zero to excluded labels. Truncate multipliers at two. The expected
excess is \(O(e^{-cd})\) by Gaussian exponential moments, so its
empirical average and deterministic contribution are negligible
uniformly by Markov's inequality. At fixed parameters and time the mean
norm error about the truncated expectation is at most
\(\exp(o(D))/\sqrt m\) by independence in the Hilbert space. Changing
one row changes the norm by at most \(\exp(o(D))/m\). Exposing rows
successively, each centred martingale increment with conditional range
length \(b\) has exponential moment at most \(e^{\lambda^2 b^2/8}\),
since the second derivative of the log moment is a tilted variance at
most \(b^2/4\). Optimization gives a tail at \(e^{-D/5}/4\) at most
\(2\exp(-\exp((3/5-o(1))D))\).

The sup norm Lipschitz coefficient of the system of directions,
densities and axis masses is at most \(\exp(o(D))\) by the bounded
kernel and its Lipschitz spherical gradient. Thus the logarithm of the
sensitivity factor over polynomial time is at most \(\exp(o(D))\) by
Gronwall's inequality. The same bound applies to the log Lipschitz
constants of truncated outputs and their means, and speeds are at most
\(\exp(o(D))\). Use cubes in the axis parameters and time with side
\(e^{-H_0}\) where \(H_0=\exp(o(D))\) dominates these logarithms plus
\(2D\). One deterministic representative per occupied cube suffices,
with at most \(\exp(\exp(o(D)))\) representatives since \(\log k=o(D)\).
This proves (B.12) even for a subsequent sample dependent choice. For
the evolution before \(t_s\) alone the density hypothesis already
follows from (B.11). In detail, for density bound \(R_0\ge1\) the vector
field has Lipschitz constant \(C(k+R_0)\) in the maximum norm, by
integrating against the original probability and summing \(k\) atoms.
Between two solutions one can use this estimate directly, regardless of
the admissibility of intervening parameters. The logarithm of the number
of cubes is at most \((k+1)(H_0+C\log k)\), negligible against
\(\exp((3/5-o(1))D)\). A time mesh for the interval preceding the
addition of the atoms can be used separately.

\subsection{The first arrivals}

We next show that at \(t_s\) one can group real rows by signed teacher
line with angle at most \(e^{-.8\lambda D}\), total mass \(a_j^s\) on
each line and remaining nonbackground mass \(M\) satisfying \[
 |\log a_j^s+\lambda D|\le C W_0,\qquad M\le e^{-(\lambda+\kappa)D}.
 \tag{B.13}
\] Here \(\kappa>4\lambda\) can be secured by taking \(\lambda\) small
enough. The background Frobenius and individual relative errors are at
most \(e^{-.9\lambda D}\). In addition there is a set \(I\) missing at
most \(k/\log^2 k\) indices such that \[
 \max_{i\in I}\log a_i^s-\min_j\log a_j^s\le C J_1 .
 \tag{B.14}
\]

First stop at total real nonbackground mass \(e^{-.95\lambda D}\),
background \(J_0=k^{-10}\) or a background relative error \(k^{-2}\).
These tests start strictly by (B.10), the sample bounds, the early
coupling and the bin sum. At the restart \(J_0\le C\sqrt k\,m^{-1/5}\),
by summing the squared relative bounds and using (B.1) for the real mass
at \(t_b\). Until contact the connecting segments have normalized
teacher squares at most \(Cq\). By (B.9), (B.11) and (B.12) the
integrated linear coefficients in (B.7) are \(O(\log k)\), with the
nonlinear terms absorbed at additional cost \(O(k^{-2})\) per unit time.
Integration first for \(J_0\) and then for each row gives errors at most
\(k^C e^{-.95\lambda D}\), excluding both background stops. Indeed,
writing \(H=e^{-.95\lambda D}\), the squared distance is at most \[
 k^C(km^{-2/5}+t_s(e^{-2D/5}+H^2)),
\] and each relative error is at most
\(k^C(m^{-1/5}+t_s(e^{-D/5}+H+\sqrt k\sup J_0))\). Here \(m\ge e^D\) and
\(t_s=O(k)\), so either estimate leaves room for any fixed power of
\(k\) when weakening \(.95\) to \(.9\). Every other real row therefore
sees the deterministic field with additive value and angular velocity
errors at most \(e^{-.9\lambda D}\). When exceptional rows can be
present \(D=\sqrt k\) and \(t_s=O(D)\). Their log mass speed is bounded
by an absolute constant from (B.3), (B.5) and (B.11), so choose \(A_2\)
large enough to keep their mass below \(e^{-2D}\). This choice precedes
that of \(A_1\). For example, take \(A_2>3+100C\) if \(C\) bounds the
log mass speed.

Consider a nonexceptional tail label, \(\eta D<s\le A_1D\). For
\(\varphi=\arcsin p\) its angular speed is bounded below by
\((n-Cq)\sin\varphi\cos\varphi-e^{-.9\lambda D}\) by (B.4), (B.5) and
positivity of \(H'(y)/y\). The scalar equation without the additive
error has odds comparable to the background by (B.10) and (B.11), and
its Lipschitz coefficient has integral \(O(\log k)\). A lower comparison
thus gives \[
 p\ge c,\qquad 1-p^2\le C((1+t)^{-1}+q).
 \tag{B.15}
\] The inequality need only be used below the comparison angle, avoiding
the pole. On the interval in question the deterministic contribution to
the log odds is the difference of the mean teacher and complement log
speeds, with the mean weighted by \(v_j^2\). The common terms cancel,
leaving \(1-b+c_o\) plus a nonnegative teacher term and \(O(q)\). The
angular comparison costs at most \(e^{C\log k}t_s e^{-.9\lambda D}\).

Up to \(x=x_0\) for a small fixed \(x_0\), the normalized teacher
coordinate velocity is \(v_j\) times \[
 H'(pv_j)/(pv_j)-\sum_i v_i^2 H'(pv_i)/(pv_i)+O(1/k)
\] plus an exponentially small additive error, by the improved
derivative estimate after (B.11). Using \(H'(y)/y=y^2/6+O(y^4)\) we
obtain almost everywhere \[
 x'\le x^2/3+C x^3+C x/k ,
\] absorbing the exponential error since \(x\ge1/k\). Start the
increasing scalar solution at the actual \(x(0)=(2s/k)(1+O(q))\) from
(B.10) and the relative coupling. Its time \(t_*\) to \(x_0\) satisfies
\[
 |t_*-3k/(2s)|\le C(\log k+k/D^2) = B_0 .
 \tag{B.16}
\] Indeed the difference between \(3/x^2\) and the reciprocal speed is
bounded by \(C(1/x+1/(kx^3))\). The initial relative error costs
\(O(qk/s)=O(1)\). The integral of the scalar solution up to \(t_*\) is
\(O(\log k)\). Since \(U\le\beta x\) before that time and \(U\le\beta\)
afterwards, and \(|h+U|\) has integral \(O(\log k)\) by (B.11), each
such row satisfies \[
 \log(r(t)/r(0))\le4\beta(t-3k/(2s))_++C B_0 .
 \tag{B.17}
\] For each unit of time after \(t_*\) with \(\max u_i^2\le.99\) one
saves \(.04\beta\) on the right, since \(\sum u_i^4\le.99\) there. More
precisely the upper bound before using (B.16) is
\(4\beta(t-t_*)_++C\log k\) less the stated saving. This distinction
will allow summation even when \(k/D^2\) exceeds \(\log k\).

For a selected label the designated coordinate attains raw square
\(.99\) by \(3k/(2s)+C B_0\) provided the comparison lasts that long. In
fact all other normalized coordinates stay bounded by twice their
initial moduli plus an exponentially small error until the designated
coordinate reaches normalized square \(x_0\). This follows by
integrating the upper relative speed \(C v_i^2+C/k\) with additive
forcing, since \((\log k/k)t_s=o(1)\). For example, stop the other
moduli at \(2|v_i(0)|+e^{-.85\lambda D}\), with time zero at the
restart. The integrated coefficient is \(O(\log k/D)=o(1)\) and the
integrated forcing is \(O(k e^{-.9\lambda D})\), so the bound is strict.
Their fourth powers sum to \(O(1/k)\). Hence \(z=v_j^2\) satisfies \[
 z'\ge p^2 z^2/3-Cz^3-Cz/k-e^{-.8\lambda D}\ge c z^2
\] for small enough \(x_0\), by (B.15) and \(kz(0)\to\infty\). Integrate
the inequality for \((1/z)'\). The integrals of \(z\) and \(1-p^2\) are
\(O(\log k)\) by the lower speed and (B.15), and that of \(1/(kz)\) is
\(O(k/s^2)\). This proves the reverse travel bound. From \(x_0\) to
\(.995\) the leading speed is \(2z(1-z)H'(p\sqrt z)/(p\sqrt z)\) with
\(O(1/k)\) error, bounded below by a positive constant for large \(k\).
The small coordinate bounds persist over this bounded extra time.
Equation (B.16) gives \(t\ge c(A_1)k/D\) at capture, so (B.15) gives the
raw square bound. For the inverse estimate explicitly, \[
 1/z(t)\le 1/z(0)-t/3+
 C\int_0^t(1-p^2+z+1/(kz)+e^{-.8\lambda D}/z^2).
\] Here \(z\ge z(0)\asymp D/k\), and the integral of \(z\) is bounded by
\(C\log(z(t)/z(0))\). The lower bound on \(z'\) follows first while
\(z\ge z(0)/2\) and then excludes exit there.

Any nonexceptional tail row entering the cap has already passed \(x_0\),
so (B.16) gives the same lower time bound. From then on
\(|l|+|1-b|=O(q)\). Once the raw square is at least \(.99\), every
transverse coordinate has unperturbed log speed relative to the leader
bounded above by a negative constant, by (B.4), (B.5) and the bounds on
\(H'(y)/y\). The leader gains at least \(.99/6\) in the nonlinear
teacher term, while every other teacher gains at most \(.01(\pi/2-1)\).
Taking the norm of the transverse component divided by the leader gives
exponential contraction up to additive \(C e^{-.9\lambda D}\), including
at a transverse zero by upper derivatives. The cap is invariant until
the stop. After capture \(\beta-U\) has bounded integral by Lipschitz
continuity and contraction. Thus at \(t_s\) selected labels have the
reverse bound \[
 \log(r(t_s)/r(0))\ge4\beta(t_s-3k/(2s))-C B_0
 \tag{B.18}
\] whenever capture has occurred by then.

To exclude the mass stop, minimize \(f(s)=s+6\beta k/s\) on
\((0,\log m]\). Its minimum is \(f(h_c)=4\beta T_c\) by differentiation.
Extending the endpoint by \(C\log k\), rounding bins and moving the
selected interval by \(C_1\log k\) cost \(O(W_0)\) since
\(|f'|\le C(1+k/D^2)\) in the relevant range. For \(t\le t_*\) use the
more precise estimate after (B.17), giving \(O(\log k)\) for log growth.
For \(t>t_*\) use (B.16) to bound log growth by
\(4\beta t-6\beta k/s+C B_0\), even if the first two terms sum to a
negative number. Each bin of the latter rows costs at most
\(\exp(4\beta t-f(h_c)+CW_0)\) including its restart mass. Summing the
\(O(D+1)\) bins of both types gives total nonexceptional tail mass at
most \[
 e^{-\lambda D+C W_0}+e^{-\eta D+C\log k}
\] through \(t_s\). Take \(\lambda\ll\eta\) and require
\(CW_0\le\lambda D/1000\) by (B.2). This strictly excludes the stop, so
the lower comparisons are available for the full interval.

Rows with \(t_s-t_*<\eta D/(16\beta)\) contribute at most
\(e^{-\eta D/2}\) in total by the scalar integral estimate and the bin
sum. Here we used \(4\beta\eta D/(16\beta)=\eta D/4\) and the polynomial
growth factor before \(t_*\). Of the others, rows failing to enter the
cap by \(t_s-\eta D/(32\beta)\) save at least
\(.04\beta\,\eta D/(32\beta)\) in (B.17). The saving is \(\eta D/800\).
Group the early entrants by line, retaining the sign of each pole.
Taking \(\lambda\) sufficiently small compared with these fixed savings
and the fixed contraction over \(\eta D/(32\beta)\) gives the angle
bound and the bound on \(M\) in (B.13) with \(\kappa>4\lambda\). For
selected labels, \[
 t_s-3k/(2s)=(h_c-\lambda D)/(4\beta)+O(W_0)
\] also for the interval at \(s_-\) when used. Thus they enter early for
sufficiently small \(\eta\), and (B.18) and the first selected mass
bound give the lower half of (B.13).

If \(k/D^2\le10\) then \(W_0=O(J_1)\) and (B.14) follows. Otherwise omit
from \(I\) any group receiving a row with \(s>s_+\). The preceding count
controls the number omitted, regardless of which axis received a row.
The function \(f\) decreases up to \(s_++1\) since \(6\beta k/D^2>4\).
For each remaining group the bin sum gives \[
 \log a_i^s\le4\beta t_s-f(s_+)+O(B_0).
\] Rounding costs \(O(1+k/D^2)\) and the zero positive part terms are
negligible by (B.2) and \(\eta>\lambda\), taking the fixed bound on
\(W_0/D\) small. Every group has the lower bound
\(4\beta t_s-f(s_-)-O(B_0)\) in logarithms by (B.18) and one selected
row of mass at least \(ck/m\), since \(D-s_-=O(\log k)\). The difference
of the two costs is \(O((1+k/D^2)\log\log k)\), proving (B.14). All
sample estimates were made on the original rows. Group membership and
the set \(I\) can depend on the whole sample.

\subsection{A reference with separate masses}

At \(t_s\) add arbitrary axis masses satisfying (B.13) and (B.14) to the
deterministic background of (B.11). Only the inequalities on masses
define the admissible set here. The exact moment equations are \[
 \begin{split}
 a_j'&=2a_j(l+g(1-a_j)-b_j+\xi_j),\\
 b_j'&=2b_j(l+1-X_j+f_j),\qquad n'=2n(l+f_o),\\
 S&=\sum_j X_j+kn .
 \end{split}
 \tag{B.19}
\] Here \(\xi_j=-2V(e_j)\) and \(f_j,f_o\) are the errors of (B.4) and
its complement version averaged with the corresponding squared
coordinate weights. In particular \[
 l'=-4\left[Sl+\sum_j X_j(1-X_j)+\delta\sum_j a_j(1-a_j)
             +\sum_j(a_j\xi_j+b_j f_j)+kn f_o\right].
 \tag{B.20}
\]

At the addition of the axes the jump in \(S\) is at most
\(k e^{-\lambda D+C W_0}=o(q)\), and \(b_j,n\) are unchanged. First wait
for the largest \(a_j\) to reach \(k^{-10}\). Until that hit or time
\(\lambda D/(2\beta)\) the teacher squares stay \(O(q)\) and
\(n+|l|+\max|X_j-1|=O(q)\). To see this, stop also at four times the
initial upper bound \(Cq\) for squares, twice the upper bound \(Cq\) for
\(n\), \(b_j\) leaving \([1/2,2]\), or \(|l|\) reaching a small fixed
constant. By (B.6), the spread of \(\log b_j\) stays \(O(q)\) since its
derivative at extrema is at most \(-2(b_{\max}-b_{\min})+Cq\). Now \[
 \sum(X_j-1)=-kn-l/2,\qquad \sum X_j(1-X_j)=kn+l/2-\sum(X_j-1)^2 .
\] Thus the mean and spread and (B.20) give \(|l|\le C(q+\sup n)\) by
the inward derivative at that level, and \(b_j=1+O(q)\). The spread
inequality uses \(b_{\max}-b_{\min}\ge\frac12\log(b_{\max}/b_{\min})\)
on the proposed interval. The log speeds of \(n\) and all individual
coordinate ratios are \(O(q)\), so the integrated bounds are at most
\(C\lambda/(2\beta)\) since \(qD\le1\). Make this less than
\((\log 2)/2\), also allowing a factor two for squares. A uniform bound
on ratios of coordinate growth factors bounds the growth of any
normalized coordinate by the same factor. This closes both remaining
tests. These constants depend only on (B.11) and the fixed upper bounds
at the start. Densities change by bounded factors by (B.3). Since
\((\log a_j)'=4\beta+O(q)\), the hit occurs at \[
 T_p=\lambda D/(4\beta)+O(W_0)
\] within the proposed interval by (B.2). Reset time to zero there. We
have \[
 e^{-C W_0}\le a_j(0)\le k^{-10},\qquad b_j(0)=1+O(q),\qquad
 n(0)+|l(0)|=O(q).
 \tag{B.21}
\] The bound (B.14) persists with a changed constant since log growth
differences cost \(O(qD)\). Also \(n(0)\ge k^{-C}\) since the log odds
in (B.11) change by \(O(\log k)\) and here by \(O(1)\). Each background
teacher coordinate in modulus is comparable to \(|v_j^0|\) by (B.10),
(B.11) and the ratio estimates. More explicitly the largest initial log
mass at \(t_s\) is \(-\lambda D+O(W_0)\), and all log increments up to
the hit are \(4\beta T_p+O(qD)\). The target log mass is \(-10\log k\).
At the proposed upper time the leading increment would be
\(2\lambda D\), so the hit must occur first.

\subsection{Control of the moments}

Let \(t_0\) be the first time an axis in \(I\) has \(a_j=.1\). Put
\(J_2=C_4 J_1\), \(W=t_0+J_2\), \(T=k^{100}\), and \(\varepsilon=.001\).
Use the following envelope for the absolute errors in (B.19), \[
 F(t)=
 \begin{cases}
 K_0 q,&t<t_0,\\
 K_0 q e^{-\varepsilon(t-t_0)}
 +K_1 J_2^2\log k/[k(1+\varepsilon(t-W)_+)],&t\ge t_0 .
 \end{cases}
 \tag{B.22}
\] Before the hit impose a time limit \(C_* W_0\). If the time limit is
reached before the hit use just the first branch up to that limit. For
every endpoint \(t\le T\) respecting the time limit we have
\(\sup_{[0,t]} F+\int_0^t F=o(1)\) by (B.2), since \(J_2\gtrsim\log k\)
and the integral after the hit costs \(O(q+J_2^3\log k/k)\) for fixed
constants. The jump at \(t_0\) is upwards and elsewhere
\(|F'|\le\varepsilon F\) almost everywhere. We first derive bounds
conditional on the moment errors staying below \(F\), valid up to every
stopped endpoint. All constants in these bounds can be taken
independently of fixed large \(K_0,K_1\) for sufficiently large \(k\).

We claim \[
 -.05\le l\le10F,\qquad .9\le X_j\le1+\delta a_j+16F,\qquad b_j+ga_j\le g+16F.
 \tag{B.23}
\] Initially these are strict for large \(K_0\) by (B.21). Until contact
\(n\le Cq\) since \((\log n)'\le22F\). The upper bounds imply
\(a_j\le1+16F/g\) and \(X_j-1\le\delta\min(a_j,1-a_j)+16F\le.08\). At
\(X_j=.9\) both growth rates are positive. At \(b_j+ga_j=g+16F\) the two
drifts before adding \(l\) and errors are at most
\(-16F+\delta(16F/g)\). This beats \(11F\) and the downward barrier
speed \(16\varepsilon F\). At \(X_j-\delta a_j=1+16F\) half its
derivative is \[
 (X_j-\delta a_j)(l+1-X_j)+(1-\delta)\delta a_j(1-a_j)
       +(1-\delta)a_j \xi_j+b_j f_j .
\] Substituting \(1-X_j=-\delta a_j-16F\) gives at most \(-5F(1+16F)\),
also sufficient. At \(l=-.05\) the bracket in (B.20) is negative by
\(n=o(1)\) and \(\delta/4<.036\). For the other face put
\(P_+=\sum(X_j-1)_+\), \(A_*=\sum a_j(1-a_j)\). Then \[
 \sum(X_j-1)^2\le .18P_+ +.1(kn+l/2),\qquad
 P_+\le2\delta A_*+22kF,\qquad A_*\ge-15kF .
\] The first estimate uses the positive and negative bounds \(.08,.1\).
For the second use \(\min(a,1-a)\le2a(1-a)\) on \([0,1]\). Above one the
excess is \((a-1)(2a-1)\) and \(a-1\le16F/g\). These bounds also give
the third estimate. At \(l=10F\) the bracket is therefore at least \[
 9SF+.9(kn+l/2)+.64\delta A_*-3.96kF\ge3kF ,
\] which beats the barrier speed. This proves (B.23). At the upper face
for \(l\), \(S=k-5F\) and \(9-3.96-.64\cdot .142\cdot15>3\). At the
lower face use \(\sum X_j(1-X_j)\le kn+l/2\) and \(S=k+.025\). The
moving bounds are continuous except at the upward jump of \(F\), which
relaxes all affected constraints. At \(W\) the estimate using the speed
\(16\varepsilon F\) covers either one-sided derivative of the moving
upper bounds on the moments.

For \(a_j\le.1\) half its log derivative is at least
\(-.05+\delta(1-2a_j)-17F\), uniformly positive. Thus \(t_0<C_*W_0\) by
(B.21) for sufficiently large \(C_*\). Until any axis first reaches
\(.1\) it has \(\int a_j\le C\) and \(.8\le b_j\le2\). Subtraction in
(B.19) gives on this interval \[
 \log(a_j(t)/b_j(t))=\log(a_j(0)/b_j(0))+2\delta t+O(1).
\] Comparing with the first hit in \(I\) using (B.14) at time zero shows
that all axes reach \(.1\) by \(W\) for sufficiently large fixed
\(C_4\). The same lower growth rate prevents a return below \(.1\). In
detail, the difference of the two log derivatives is
\(2\delta(1-a_j)+O(F)\). Until a first hit of \(.1\) the log growth rate
of \(a_j\) is at least \(.1\) for large \(k\), whence \(\int a_j\le1\).
At \(t_0\) all indices still below \(.1\) therefore have
\(\log a_j\ge-CJ_1\), using \(b_j\ge.8\) and (B.14). A further
\(C_4J_1\) suffices. These arguments apply only up to the current
endpoint. They rule out missing the indicated hits if the endpoint
reaches the respective time limits.

Define \[
 B_g=(\prod b_j)^{1/k},\quad R(t)=\exp(2\theta\int_0^t l),\qquad Y_j=b_j/a_j^{1/g}.
\] Two cancellations in (B.19) give \[
 (\log Y_j)'=2\theta(l-b_j)+O(F),\qquad
 (\log B_g)'=2[(1+1/(2k))l+n]+O(F).
 \tag{B.24}
\] In the first, the terms in \(1-a_j\) cancel. In the second use the
sum of \(1-X_j\). Subtracting the second divided by \(1+1/(2k)\) from
\((\log n)'\) leaves \(-2n/(1+1/(2k))+O(F)\), whence \[
 n\le Cq B_g^{1/(1+1/(2k))}.
 \tag{B.25}
\] For \(t\ge W\) put \(\rho(t)=R(t)/R(W)\) and
\(u_*(t)=\int_W^t\rho(v)\,dv\). Then \[
 b_j(t)\asymp\frac{\rho(t)}{1/b_j(W)+u_*(t)} .
 \tag{B.26}
\] Indeed, if \(\zeta_j\) denotes the error in the first equation of
(B.24), putting \(P_j=\rho\exp(\int_W^t\zeta_j)\) gives
\((P_j/Y_j)^\prime=2\theta a_j^{1/g}P_j\). Use \(.1\le a_j\le2\) and
\(\int F=o(1)\). Since \(\rho(t)\le2\rho(s)\) for \(W\le s\le t\) by
(B.23), we obtain \(\max b_j\le C/(1+t-W)\) and hence
\(n\le Cq/(1+t-W)\) by (B.25) and \(T=k^{100}\). Indeed
\(u_*(t)\ge(t-W)\rho(t)/2\). The fractional power in (B.25) costs at
most \((1+T)^{1/(2k+1)}\) in the decay bound.

In particular \[
 |l|+\max |1-a_j|+\max b_j+n\le C/(1+(t-W)_+).
 \tag{B.27}
\] For the remaining bounds put \(D_a=\max(1-a_j)_+\). Equation (B.20)
implies \[
 l'\ge-4(S+1/2)l-4k(n+\delta D_a+2F).
\] For \(t\ge W\) use \(D_a\le H_0(t)\) and \(l\ge-H_0(t)/2\) with
\(H_0(t)=C_3/(1+\varepsilon(t-W))\). At the latter contact the preceding
lower bound is at least \(ckH_0\) for large \(C_3\) by \(\delta<.142\)
and the estimates on \(n,F\). At the former,
\(a_j'\ge2a_j((g-1/2)H_0-b_j-F)\) dominates \(\varepsilon H_0\) since
\(a_j\ge.1\). The upper excess is bounded by (B.23), giving (B.27). Here
\((1+\varepsilon(t-W))F(t)=o(1)\) uniformly after \(W\), so \(C_3\) can
be fixed independently of the envelope coefficients. At \(W\) both new
inequalities hold strictly by (B.23) for large \(C_3\).

\subsection{Preventing concentration of the background}

Whenever individual errors in (B.4), including the complement error, are
bounded by \(F\) for a label up to \(t\), integration and (B.19) give \[
 z_j(t)^2=z_j(0)^2\frac{b_j(t)}{b_j(0)}e^{O(\int_0^t F)},\qquad
 |P_T^\perp z(t)|^2=|P_T^\perp z(0)|^2\frac{n(t)}{n(0)}e^{O(\int_0^t F)} ,
 \tag{B.28}
\] where \(P_T^\perp\) projects off the teacher span. Until \(t_0\) stop
at a normalized teacher square \(C_0 q\) or equality in a moment error
test. Under the moment tests, (B.23) gives \(b_j\ge.8\) on \(I\) through
\(t_0\). Provided the individual errors are at most \(F\), the subset
cut, (B.21) and (B.28) then give a constant lower bound for the teacher
squared norm relative to the starting mass. Every numerator in (B.28)
relative to that mass is at most \(Cq\), so the normalized teacher
squares are at most \(C'q\). Here \(C'\) is independent of \(C_0,K_0\),
since we may use \(\int F\le1\) for sufficiently large \(k\). Take
\(C_0>2C'\) also large enough for strict initial bounds by (B.21) and
the coordinate comparison following it. Choose \(K_0\) to dominate (B.6)
at \(Q=C_0q\) with a strict margin, using the boundedness in (B.23) and
allowing also for the initial errors in (B.21). On the stopped interval
(B.6) therefore gives the required individual bounds and strictly
improves the moment tests. Equation (B.28) now strictly improves the
square test. Zero components remain zero by reflection, so we used only
continuous square and moment tests. Continuity on the compact support
proves the bounds up to \(t_0\), including the left limit. Also the mass
per label stays polynomial by (B.28), (B.23) and
\(n(t)/n(0)\le e^{22\int F}\).

At \(t_0\) all \(b_j,n\) are at least \(k^{-C}\). Indeed the integrating
factor in (B.24) from time zero gives \(Y_j(t)\ge c R(t)/(1+t)\) since
\(Y_j(0)\ge c\), \(R\le2\) and \(a_j\le2\). For \(a_j\ge.1\) this gives
\(b_j\ge cR/(1+t)\) and otherwise \(b_j\ge.8\). By (B.24) and
\(qW_0=o(1)\), \[
 B_g(t)\asymp R(t)^{(1+1/(2k))/\theta}
 \ \ge\ c(cR(t)/(1+t))^{1/\log^2 k}
\] up to a constant in the inequality, using the bound on \(I\). The
exponent \((1+1/(2k))/\theta-1/\log^2 k\) is bounded below by one and
\(1+t\) is polynomial. Thus \(R\ge k^{-C}\) and integration of the \(n\)
equation from (B.21) gives the claim. After \(t_0\), under just the
moment tests, (B.8), (B.19) and (B.27) imply \[
 \min(n,\min b_j)\ge k^{-C}e^{-CJ_2},\qquad
 \sup_{\rm labels} r_{\rm bg}\le k^C e^{CJ_2}.
 \tag{B.29}
\] In fact the integrals of the absolute log speeds from \(t_0\) are
\(O(J_2+\log k)\) since \(W-t_0=J_2\).

We prove that at each \(t\in[t_0,W]\) at least \(\gamma k/\log k\)
indices have \[
 b_j(t)\ge c/J_2,\qquad \gamma=1/10 .
 \tag{B.30}
\] Fix such an endpoint under the moment tests. For \(t_0\le s\le t\)
put \(r_s=R(s)/R(t)\ge1/2\) and \(u_s=\int_s^t r_v\,dv\). The same
integrating factor as in (B.26), now using just \(a_j\le2\), gives \[
 1/Y_j(t)\le C(r_s/Y_j(s)+u_s).
\] If \(a_j(t)\ge.1\) then \(Y_j(t)\le Cb_j(t)\), so
\(u_s b_j(t)\le c_4\) for small \(c_4\) implies
\(b_j(s)\le C r_s b_j(t)\). For \(a_j(t)<.1\) this holds unconditionally
by \(b_j(t)\ge.8\). Indeed multiply the inverse inequality by
\(Y_j(t)\), absorb \(Cu_s Y_j(t)\le1/2\), and use
\(b_j(s)\le C Y_j(s)\). In all cases \(b_j(s)/b_j(t)\le C(r_s+u_s)\)
since \(b_j(s)\le2\).

Suppose (B.30) fails with \(c=c_4/(2M_0)\) for a large fixed \(M_0\).
Work backwards while \(r_s\le M_0\), so \(u_s\le M_0 J_2\). Except on
fewer than \(\gamma k/\log k\) indices the stronger ratio bound applies.
Taking geometric means yields \[
 B_g(s)/B_g(t)\le C r_s(1+2M_0J_2)^{\gamma/\log k}\le C' r_s .
\] The final constant is independent of fixed \(M_0\) for sufficiently
large \(k\), since \(J_2\le k\). By (B.24) the ratio is comparable to
\(r_s^{(1+1/(2k))/\theta}\) because \(\int_s^t(n+F)=o(1)\). This bounds
\(r_s\) independently of \(M_0\). The comparison constants here can be
taken uniform because \(qJ_2=o(1)\) and the fixed factor
\((1+2M_0J_2)^{\gamma/\log k}\) is eventually at most \(e^{2\gamma}\).
Choosing \(M_0\) larger extends the interval back to \(t_0\). Some
below-threshold index belongs to \(I\), so \(b_j(t_0)\le CM_0 c/J_2\)
contradicts \(b_j(t_0)\ge.8\). This proves (B.30).

To close the tests after \(t_0\), set \(Q_*=K_2 J_2^2\log k/k\). By
\(J_2^3\log k/k=o(1)\), \(1/k\le Q_*\le k^{-c}\) for some fixed \(c>0\).
Integrate against background mass the continuous function of the maximum
teacher square which is zero through \(Q_*/2\), one from \(Q_*\) onwards
and linear between. Stop at integral \(e^{-C_6 J_2}\) or equality in a
moment error test. Choose \(C_6\) so large in terms of (B.29) that
division of this mass by any \(b_j\) or \(n\) still leaves at most
\(k^{-600}\). The constants of (B.29) are independent of \(K_1,K_2\).
The new moment envelope jumps upwards at \(t_0\), so the previous strict
moment bounds suffice there.

On a stopped interval, split off the mass with maximum square above
\(Q_*\). This split preserves all sign and complement symmetries.
Estimate (B.5) with this extra mass gives (B.6) for the other labels.
For test directions on the split part use (B.5) for the retained source
and the uniform paired quotient bound times the split mass for the rest.
All individual errors are bounded by a constant using also bounded
\(H'(y)/y\). Their effect on the weighted averages in (B.19) is
negligible by (B.29). Therefore (B.27) and (B.6) give errors strictly
below (B.22) for the moments and for each label with squares at most
\(Q_*\), once \(K_1\) is sufficiently large relative to \(K_2\). The
\(O(k^{-500})\) terms are negligible through \(T\). In particular the
error bound is \[
 C Q_* /(1+(t-W)_+)+O(k^{-500})+O(k^{-600}).
\] The second term of the branch for \(t\ge t_0\) in (B.22) dominates
this bound strictly for \(K_1\) large relative to \(K_2\), even at
\(T=k^{100}\).

It remains to justify the mass test, including its initial instant. For
any fixed deterministic reference and stopped endpoint, remove from the
original background labels probability at most \[
 Ck e^{-c A_3 J_2}+Ck^{101} e^{-ck/\log k}
 \tag{B.31}
\] so that the remaining labels satisfy both of the following
properties.

\begin{itemize}
\tightlist
\item
  \(\max_j(v_j^0)^2\le A_3 J_2/k\).
\item
  From \(t_0\) through the earlier of the endpoint and \(W\), some set
  of indices with \(b_j\ge c'/J_2\) carries at least \(c'/\log k\)
  squared norm of \(v^0\) at each time.
\end{itemize}

The first follows from the coordinate tail. For the second take a grid
of unit steps and a possible shorter last step, including endpoints,
with at most \(2+k^{100}\) points, and choose a deterministic set of
\(\lceil\gamma k/\log k\rceil\) indices from (B.30) at each grid point.
A fixed set fails the required mass bound with probability at most
\(Ce^{-ck/\log k}\) by the Gaussian squared norm estimates. Use
\(|(\log b_j)'|\le C\) between grid points. These are absolute
probabilities under the original uniform law, so restrictions of that
law can only reduce the mass of failures in probability. The grid
argument concerns one deterministic continuum at a time.

Apply the first probability bound in (B.31) separately at \(t_0\),
before using any estimate on split mass. At \(t_0\) the first cut alone
and (B.28) with \(I\) give maximum teacher square at most
\(C A_3 J_2/k<Q_*/2\). The mass of failures is below the stopping
threshold by the polynomial density bound there for large \(A_3\). This
initializes the test. For a stopped endpoint use both cuts and integrate
(B.28) until any square first reaches \(Q_*/2\) on the given label. Up
to \(W\) the teacher norm squared relative to starting mass is at least
\(c/(J_2\log k)\), while each numerator is at most \(C A_3 J_2/k\).
After \(W\), use the indices at \(W\) in (B.26). The lower bound becomes
\(c\rho(t)/[(J_2+u_*(t))\log k]\) and each numerator is at most
\(C A_3 J_2\rho(t)/[k(1+u_*(t))]\). The ratio after \(W\) is at most
\(C A_3 J_2^2\log k/k\) since \((J_2+u_*)/(1+u_*)\le J_2\). Thus \(K_2\)
sufficiently large relative to \(A_3\) excludes the individual exit.
Multiplication of (B.31) by the density bound (B.29) gives strictly less
than \(e^{-C_6J_2}\) for sufficiently large \(A_3\), since
\(J_2\gtrsim\log k\) and \(k/\log k\gg J_2\). The choices after fixing
the time constants and \(K_0\) are \(C_6,A_3,K_2,K_1\) in this order.
This excludes both stops and proves (B.27) and (B.29) to time \(T\). For
example, if the upper bound in (B.29) is \(k^H e^{HJ_2}\) and
\(J_2\ge c_0\log k\), it is enough for the first term of (B.31) that
\(c A_3>C_6+H+(H+2)/c_0\). The density bound and the grid are used
separately for each deterministic reference, before invoking (B.12).

\subsection{Transfer and choice of constants}

Use the common endpoint \(t_s+k^{100}/2\) measured from the uniform
restart. The preceding deterministic bounds cover this interval for
every admissible axis vector. Before the hit of \(k^{-10}\) the
background densities are polynomial, and (B.29) is \(\exp(o(D))\) by
(B.2). Thus (B.12) applies. At \(t_s\) choose the actual group masses of
(B.13) and put each grouped comparison row on its nearer signed axis
with its actual mass. The reference contribution of the group is exact
at all subsequent times by the common log speed. Use the original
sampled background with the chosen reference, and omit only the
remaining real rows. The sampled background mass is bounded by taking
the Gaussian mean in (B.12). The real mass remains \(O(k)\) throughout
by (B.1) from the restart coupling. For the new reference the time of
the hit of \(k^{-10}\) is a deterministic function of the added vector.
The actual choice is covered by the simultaneous event (B.12), including
at that hit.

At this change \(J_0\le e^{-.89\lambda D}\) by the background estimate
and the product of the angle bound with the square root of the total
grouped mass. Indeed the group contribution to the distance is at most
\(e^{-.8\lambda D}\sqrt{k e^{-\lambda D+C W_0}}\). The change does not
modify any real row. All retained relative errors are at most
\(2e^{-.8\lambda D}\). Until the largest reference axis mass reaches
\(k^{-10}\) we have \(h\ge-\beta-O(q)\) everywhere by (B.3),
\(h=-\beta+O(q)\) on the axes, and \(|h|=O(q)\) on background
directions. Stop at \(J_0=k^{-10}\), any relative error \(k^{-2}\) or
\(M=k^{-10}\). By the field error bound after (B.7) the omitted mass has
log growth at most \(4\beta+o(1)\), so \[
 M\le\exp(-\kappa D+C W_0+o(D))\le e^{-\kappa D/2}.
\] On connecting segments (B.9) gives \(O(q)\) on the background and the
pole estimate gives \(2\beta+o(1)\) on the axes. Equation (B.7) implies
\[
 J_0\le e^{(2\beta+o(1))T_p}
 \left[e^{-.89\lambda D}+C\sqrt{T_p}(e^{-D/5}+e^{-\kappa D/2})\right]
 \le e^{-.3\lambda D}.
\] Here \(2\beta T_p=\lambda D/2+O(W_0)\). In the relative equation the
added \(2h\) cancels the leading axis exponent, so the integrated linear
coefficient is at most \(o(D)\) and the forcing is exponentially small.
This excludes the remaining stop. More explicitly the bound for a
relative error is \[
 e^{o(D)}\left(2e^{-.8\lambda D}
 +C T_p(e^{-D/5}+e^{-\kappa D/2}+\sqrt k\,e^{-.3\lambda D})\right)
 \le e^{-.25\lambda D}.
\] The estimates are uniform up to the first contact, since the
nonnegative upper bounds on growth may be integrated for the entire
proposed duration.

From this hit onwards use (B.8) globally. By (B.27) its integral is at
most \(C(W_0+\log k)\) since \(W\le C W_0\). Stop at \(J_0=k^{-300}\) or
\(M=k^{-300}\). The cubic and quartic in (B.7) cost \(o(1)\) in the
integrated coefficient, and the field error contributes \(o(1)\) to
integrated log growth of \(M\) by the stop and (B.12). Integration first
for \(M\) and then for \(J_0\) gives \(M+J_0\le e^{-c\lambda D}\),
strictly improving the stops. In detail, let \(G_1\) bound the
integrated upper rate for \(\log M\) from the reference alone and
\(G_2\) bound the integral of (B.8) for the distance. Use zero omitted
mass directly if necessary. With \(G_1+G_2\le\lambda D/100\), the bounds
up to a stop are \[
 \sup M\le e^{G_1+o(1)-\kappa D/2},\qquad
 \sup J_0\le e^{G_2+o(1)}
 \left(e^{-.3\lambda D}+C k^{50}(e^{-D/5}+\sup M)\right).
\] Indeed \(k^{100}\sqrt k\, k^{-300}=o(1)\) controls both additional
integrated rates. Since \(\log k=o(D)\) the sum is at most
\(e^{-.25\lambda D}\) for large \(k\).

First fix the uniform restart coefficient and a cutoff \(\eta\) small
enough for (B.11) and the positive capture margin from
\(h_c/D\ge\sqrt{6\beta}\). Then fix the exceptional mass exponent,
\(A_1\), and the constants in the selection and travel estimates. The
savings from the cap and the contraction over \(\eta D/(32\beta)\) are
fixed independently of small \(\lambda\). Fix \(\kappa\) below half of
the smaller mass saving and take \(\lambda\) small enough for the angle
estimate, \(\lambda<\min(\eta/10,\kappa/4,1/100)\) and the estimates
before (B.21). All constants multiplying \(W_0\) in (B.13) and (B.16) to
(B.21) can now be fixed independently of \(P\). Choose the bounds in
(B.21), then \(C_*\) and \(C_4\) using the lower growth rate and the log
ratio estimate following (B.23). This fixes the upper bound for \(W\) in
multiples of \(W_0\). These choices only need the eventual smallness of
\(F\) and its integral for any fixed choices. Fix \(C_0,K_0\) for the
interval through \(t_0\). Use (B.23) to (B.27) to fix \(C_3\), the
constants of (B.29), and then \(c_4,M_0,c\) for (B.30). Take
\(C_6,A_3,K_2,K_1\) in this order as above. The threshold for
sufficiently large \(k\) may depend on all these choices. Require the
total \(O(W_0)\) allowances in arrival log masses and times converted by
\(4\beta\), including the uncertainty of \(T_p\), to be at most
\(\lambda D/1000\), decreasing this fraction further if necessary for
the fixed cap time margin. Require the sum of the growth exponents
bounded by \(C(W_0+\log k)\) in the last transfer to be at most
\(\lambda D/100\). These are finitely many requirements
\(C_i W_0/D\le c_i\) with fixed positive constants, since
\(\log k\le W_0\). Taking \(P^3>2\max_i C_i/c_i\) in addition to the
uniform start and bounded \(k\) requirements suffices by (B.2). This
choice covers all larger widths directly.

At the common endpoint (B.27) gives reference output error at most \[
 \sqrt{\pi/2}\left(\sum_j |1-a_j|+\sum_j b_j+kn\right)\le C k^{-99}.
\] The additional output error is at most
\(C(\sqrt k J_0+M+N)=o(k^{-100})\). Since \(L=\|G\|_2^2/\pi\), the real
loss is at most \(C^\prime k^{-198}\), which for
\(k^{88}>2^{584}C^\prime\) is less than \(2^{-584}k^{-110}\). The
teachers have lengths one and separation one and \(m\ge k\). The finite
parameter argument in ``Local decay and convergence'' of Appendix A,
with its threshold \(\epsilon_0\) and rate (A.C), therefore gives
convergence of the actual Euclidean rows to an exact fit. The elapsed
time is \(O_B(\log d+k^{100})\) up to the fixed clock conversion, as
required.

\subsection{ReLU rows in opposite pairs}

\textbf{Corollary.} Let \(e_1,\ldots,e_k\) be orthonormal as in the
theorem, \(x_+=\max(x,0)\), \(V=\sum_{j\le k}e_j\) and let
\(b_*\in\mathbb R^d\) be arbitrary. Consider the student
\(b^TX+\sum_{i=1}^{2m}|z_i|(z_i^TX)_+\), the teacher
\(b_*^TX+\sum_{j=1}^k(e_j^TX)_+\), and Euclidean gradient flow of half
the mean squared error in \(b\) and all the rows jointly. Start with
\(b(0)=b_*+V/2\), with independent rows \(z_1,\ldots,z_m\) of law
\(N(0,S_0I_d/(2md))\), and with \(z_{m+i}=-z_i\). Under the hypotheses
of the theorem on \(k,m,d,S_0\) its conclusions hold for this flow, with
the loss sublevel divided by four and the time multiplied by four. Here
\(m\ge d^P\) is the number of independent draws, and the student has
\(2m\) rows.

Proof. We first check that the joint gradient is locally Lipschitz,
including at zero rows. The derivative of \(|u|(u^Tx)_+\) in \(u\) is
\(J_u(x)=(u^Tx)_+u/|u|+|u|1_{u^Tx>0}x\) for almost every \(x\), with
\(J_0=0\), since the function is at most \(|u|^2|x|\). On bounded
parameter sets the residual and its difference quotients are at most
\(C|x|\), so the gradient in a row is the mean of the residual times
\(J_u(X)\) by dominated convergence. For \(|u|\ge|v|>0\) with angle
\(\theta\) between \(u\) and \(v\) we have
\(|v|\,|u/|u|-v/|v||\le|u-v|\) and hence \[
 |J_u(x)-J_v(x)|\le|x|\,(3|u-v|+|v|\,1_{(u^Tx)(v^Tx)<0})
\] almost surely. The signs disagree with probability \(\theta/\pi\)
independently of \(|X|\), and
\(|v|\theta/\pi\le|v|\,|u/|u|-v/|v||/2\le|u-v|/2\). For \(v=0\) use
\(|J_u(x)|\le2|u||x|\). Thus the gradient is locally Lipschitz and the
flow is unique. It exists for all times, since the integrated squared
speed is at most the initial loss.

For rows in opposite pairs, \(x_+=(|x|+x)/2\) gives the residual \[
 (b-b_*-V/2)^TX+\tfrac12 G_1,\qquad
 G_1=\sum_{i\le m}|y_i|\,|y_i^TX|-\sum_{j\le k}|e_j^TX|,\qquad y_i=\sqrt2\,z_i .
\] At \(b=b_*+V/2\) the residual is the even function \(G_1/2\). The
gradient in \(b\) is the mean of the residual times \(X\) and vanishes.
Write \(\sigma\) for the sign function. The gradient in a single row
\(z\), with its partner held fixed, is the mean of \(\tfrac12G_1\) times
\[
 (z^TX)_+\,z/|z|+|z|\,1_{z^TX>0}X ,
\] and only the even part \(\tfrac12(|z^TX|\,z/|z|+|z|\sigma(z^TX)X)\)
of the second factor contributes. This part is odd in \(z\), so opposite
rows have opposite velocities. The gradient field is therefore tangent
to the affine space of paired rows with \(b=b_*+V/2\), and by uniqueness
the flow stays in it. A row that is nonzero initially stays nonzero,
again by uniqueness. With \(L\) the loss of the theorem for the rows
\(y_1,\ldots,y_m\), the gradient in \(z_i\) is \[
 \tfrac14\,\mathbb E\,G_1(|z_i^TX|\,z_i/|z_i|+|z_i|\sigma(z_i^TX)X)=\nabla_{y_i}L/(4\sqrt2).
\] Hence \(y_i'=-\nabla_{y_i}L/4\) in the original time, and the loss of
the ReLU model is \(L/4\). The rows \(y_i\) start independently with law
\(N(0,S_0I_d/(md))\), so the theorem applies to them. \(\square\)

\section{Proof of Theorem~\ref{thm:main}: all numbers of teacher neurons}\label{app:C}
\subsection{Theorem}

For every fixed \(B\ge1\) there are constants \(P,C>0\) depending only
on \(B\) with the following property. For each integer \(d\ge1\) take
any integer \(1\le k\le d\), any orthonormal system \(e_1,\ldots,e_k\)
in \(\mathbb R^d\) and any \(d^{-B}\le S_0\le Bd\). Set
\(m=\lceil d^P\rceil\). Initialize the rows independently with law
\(N(0,S_0 I_d/(md))\) and run ordinary Euclidean gradient flow in all
the rows for \[
 L=\tfrac12\mathbb E
 \left(\sum_{i=1}^m |z_i|\,|z_i^TX|-\sum_{j=1}^k|e_j^TX|\right)^2,
 \qquad X\sim N(0,I_d).
\] With probability \(1-o(1)\) as \(d\to\infty\), the loss reaches
\(2^{-584}k^{-110}\) or less by time \(d^{C}\), and the rows converge as
time tends to infinity to a limit of loss zero. The error probability is
uniform in \(k,S_0\) and the orthonormal system.

\subsection{Overview}

In the proof denote the theorem parameters \(B,C\) by
\(B_0,C_{\rm time}\) to reserve \(B\) for a sum of moments and \(C\) for
estimates. All logarithms are natural. Put \(D=\log m\). For
\(k\log(2k)\le(\log d)^3\) we use the theorem of Appendix B. Outside
this range \(h=\log k\to\infty\) and \[
 \frac{kh^2}{D^3}>\frac{(\log d)^3}{D^3}\frac{h^2}{h+\log2}\longrightarrow\infty
\] for every fixed \(P\). We call \(h\le(\log D)^{40}\) the intermediate
range and \(h>(\log D)^{40}\) the large range in the remaining proof. In
both we may assume \(k\ge D^3/h^2\). In the intermediate range \(d\)
exceeds every fixed power of \(k\) and \(D\) exceeds every fixed power
of \(h\). In the large range \(k\) exceeds every fixed power of \(D\),
but the complement of the teacher span may even be empty.

Write mass for squared row length. Most directions stay spread over many
coordinates while a few rows approach teacher lines. We transport a
continuous distribution of the first group, called the background. We
follow the other sampled rows, called the tail, in the real flow. When a
tail row comes sufficiently close to a line we put its current mass on
that line in the comparison, continuing to use its real mass. No change
is made to the flow. A line learns when the sum of its assigned masses
reaches \(.1\). Before learning, its background second moment stays of
order one. Afterwards that moment is at most a constant divided by one
plus the time since learning.

To predict the order of learning we divide the coordinates of a
direction by the square roots of the corresponding background moments
and choose a common scale to remove the projection onto the sphere. The
leading nonlinear velocity is cubic. The reciprocal square of a large
coordinate therefore decreases at a rate determined mainly by the sum of
the background moments in the teacher span. Integrating this rate gives
a common clock. We time the first entry into a cap, where the squared
projection on a line reaches \(.9\). In the large range we remove a
common early drift to get sufficient accuracy. In the intermediate range
we start the comparison later, calculate the correction to the initial
reciprocal and observe the clock one mass growth time earlier. The
uncertainty in this delay is much smaller than the delay itself.

We prove small integrated timing errors for most rows by estimates
uniform in the moment weights. An exceptional row can affect only one
relevant column. Thus the waiting set differs from a prefix in the order
of increasing Gaussian column maxima by a narrow band of ranks and a few
arbitrary columns. Every sampled row has controlled square sums on these
prefixes, even after deleting a small fraction of a prefix. We can
afford the full maximum square on each arbitrary extra column. Summing
over the ages of learned lines now controls weighted sums for every row,
including those with inaccurate clocks.

We stop using the order while many lines are still waiting. In the large
range an earlier, more accurate estimate bounds the remaining reciprocal
even for an exceptional winner. In both ranges we keep the moments of a
whole set of recently waiting lines to control the last arrivals. In the
intermediate range the remaining mass growth interval is long enough for
several coordinates of one row to become large. We bound its growth by
comparing each such coordinate with many rows that started slightly
further ahead in that column. Once all lines have learned, the
comparison evolves autonomously until the loss is small enough for local
convergence.

\subsection{Scales and order of choices}

Use \(J_*=\log k\) for the logarithm in both ranges. In particular
\(J_*=h\) in the intermediate range. We use \(B\) for the sum of the
background teacher moments. In inequalities \(C\) and \(\kappa\) denote
positive constants that may respectively increase and decrease. Write
\(\lesssim\) for an upper bound up to a constant and \(\asymp\) for
bounds in both directions. All \(o(1)\) estimates are for fixed
constants. Polynomial bounds in \(d\) or \(k\) have exponents
independent of sufficiently large fixed \(P\). Put \(M=d\) in the large
range and \(M=k\) in the intermediate range. The latter convention
applies after the initial uniform transport. Use the following scales.

\begin{itemize}
\tightlist
\item
  In the large range let \[
   N=\lceil D^3 J_*^{1.5}\rceil,\quad N_1=\lceil D^{12}\rceil,\quad
   T_+=D J_*^{.65},\qquad A=\alpha D .
  \]
\item
  In the intermediate range let \[
   s_0=D/h^{30},\quad A=s_0/h^4,\quad \rho=h^{-40},\quad
   N=\lceil D^3/h^8\rceil,\quad W_0=k h/D^2+D.
  \] Then \(W_0\le2kh^2/D^2\), \(N/k=o(1)\) and \(A/h\to\infty\).
\end{itemize}

The global constants can be fixed in the following order. The bounds
used to make these choices are proved below.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Fix the constants for the uniform start in Appendix B, the Gaussian
  concentration constants, a small prefix fraction \(\varepsilon\) and a
  fixed \(\gamma\in(0,1/10)\) for the intermediate subset estimate. Fix
  an integral tolerance \(\iota>0\) with \(\exp(50\theta\iota)<2\),
  where \(\theta=(\pi-3)/(\pi-2)\).
\item
  Take \(C_E,C_0\) large for the early count and the clock limit in the
  large range, and \(C_*\) large for the initial comparison in the
  intermediate range. Take \(c_3>0\) small using the waiting moment
  lower bound and the upper bounds for \(B\) from the age sums in Lemmas
  10 and 15. These bounds use only the fixed tolerance and absolute
  moment bounds.
\item
  Choose the intermediate clock limit coefficient \(C_{15}\) by Lemma
  15, then the duration bound \(C_{17}\), candidate thresholds
  \(C_{18},C_{13},C_{14}\) in that order and the backward comparison
  constant \(M_b\) in Lemma 5. The candidate probability estimates hold
  for any such fixed thresholds.
\item
  Take the initial error coefficients \(K,K_2,K_3\) sufficiently large.
  Choose \(\eta>0\) small for the large range background cut and
  integral estimate. Increase the coefficients at switches, using \(K'\)
  and finally \(K_+\) for the continuation. Fix the decay barrier
  coefficient \(C_{12}\) using the absolute moment bounds. The bounds
  determining these coefficients use the fixed integral tolerance.
\item
  Choose the lift cutoff exponent \(L_{\rm cut}\) after the polynomial
  moment bounds. Fix the cap delay coefficient \(C_4\) large enough to
  exceed the time needed at the pole growth rate, allowing the
  polynomial losses of Lemma 8, and fix \(C_5\) for the waiting set
  inclusions. Choose \(\alpha>0\) small compared with \(\eta\) using the
  cap contraction and mass estimates. Fix all polynomial exponents in
  the comparison and interpolation estimates.
\item
  Take a single fixed \(P\) large enough for the small range theorem,
  the uniform start, Gaussian events, sampling estimates and exponential
  error bounds. Finally take \(C_{\rm time}\) large enough for the three
  time bounds.
\end{enumerate}

\subsection{Equations and comparison tools}

Use the time \(2t_{\rm original}/\pi\), denoting differentiation in this
time by a prime. In a teacher adapted orthonormal basis put \(r=|z|^2\),
\(u=z/|z|\) for a nonzero row and \(\psi_u=|u^TX|/\sqrt{2/\pi}\). The
normalized output is the sum of \(r\psi_u\), or its integral over the
original probability labels for a continuum. We keep the original
weights when restricting a continuum. Write \(\mathcal H(u)\) for the
inner product in Gaussian \(L^2\) of the normalized residual with
\(\psi_u\), and \(S\) for total student mass. By Appendix A,
``Normalization and equations'', (A.1) to (A.4), \[
 \langle\psi_u,\psi_w\rangle=1+J(u\cdot w),\quad
 J(x)=\sqrt{1-x^2}+x\arcsin x-1,\qquad
 u'=-\nabla_s\mathcal H,\quad (\log r)'=-4\mathcal H ,
\] \[
 4S(k-(\pi/2)S)\le S'\le4S(k+\pi/2-1-S)
\] for autonomous flow, where \(\nabla_s\) is spherical gradient. That
section gives existence, uniqueness, joint Lipschitz continuity of the
kernel gradient and Lipschitz continuity of its spherical Hessian under
parallel transport. Its supremum norm argument on compact label sets
also works for continuous bounded forcing by finitely many line masses.
Indeed these add a bounded Lipschitz angular field and can only reduce
the upper mass growth bound for the transported part. We concatenate at
finitely many jumps.

Set \(H(x)=J(x)-x^2/2\), \(G(x)=H'(x)/x\) with its continuous value at
zero, \(\beta=H(1)\), \(b_*=\pi/2-1\), \(\delta=2\beta=\pi-3\),
\(g=1+\delta\). The positive series gives \[
 0\le H(x)\le\beta x^4,\qquad x^2/6\le G(x)\le b_* x^2,\qquad G(x)=x^2/6+O(x^4).
\] Let the background mass measure \(\mu_{\rm bg}\) on directions be
invariant under all coordinate sign changes and permutations in the
complement \(o\) of dimension \(p=d-k\). Use \[
 b_j=\int w_j^2\,d\mu_{\rm bg}\quad(j\le k),\quad
 B=\sum_{j\le k}b_j,\quad c=\int w_i^2\,d\mu_{\rm bg}\quad(i>k),\quad kn=pc .
\] For \(p=0\) set \(n=c=0\) and omit complement equations. With
additional masses \(a_j\) on teacher lines put \(X_j=a_j+b_j\),
\(S=\sum_j X_j+kn\), \(l=2(k-S)\). The poles of each line give identical
outputs. Reflection symmetry diagonalizes the covariance and makes the
lines stationary in angle. Thus by Appendix B (B.3) and (B.4) \[
 \mathcal H=-l/2+\tfrac12\sum_j(X_j-1)u_j^2+\tfrac c2|u_o|^2
             -\sum_j(1-a_j)H(u_j)+V,\qquad V(u)=\int H(u\cdot w)\,d\mu_{\rm bg}(w).
\] Unqualified coordinate sums in the field are over teachers. We use
the row and output estimates of Appendix A (A.16) and Appendix B (B.7)
to (B.9). In particular a field discrepancy in value and spherical
gradient is bounded by a constant times the output discrepancy, by the
bounded feature derivative. For a fixed deterministic transport with
independent sampled output contributions of norm at most \(U_0\) before
division by \(m\), the expected norm of the centred mean is at most
\(U_0/\sqrt m\) by variance. Changing one input costs at most
\(2U_0/m\), so bounded differences gives failure at most
\(\exp(-\kappa m\epsilon^2/U_0^2)\) at tolerance
\(\epsilon\ge2U_0/\sqrt m\).

\subsection{Simultaneous Gaussian estimates}

Write \(q_{ij}\) for independent standard normals generating the initial
rows, and suppress the row index on a single label \(q\). Put
\(M_j=\max_i q_{ij}^2/2\), \(\xi(q_j)=3D^2/q_j^2\) and
\(\xi_j=3D^2/(2M_j)\). Let \(I_z\) be the first \(z\) columns in
increasing order of \(M_j\) over teacher columns. In the next lemma use
\(s=q^2/2\) coordinatewise in both ranges. A winner in a column is the
row attaining its maximum, unique almost surely. Put
\(\xi_{\max}=\max_j\xi_j\).

\textbf{Lemma 1 (Gaussian estimates).} With probability \(1-o(1)\) the
following statements hold simultaneously for the sample in either range,
with the indicated choices of parameters.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  All \(q_{ij}^2\) are at most \(4D\), teacher sums of squares equal
  \(k(1+O(\sqrt{D/k}))\), and each row has at most one teacher
  \(s>.9D\). Also any row with a teacher score \(s>.95D\) has all other
  teacher \(s<.1D\). These assertions follow from chi-square tails and
  union bounds (\(\log d\le D/P\)). Here and below the chi-square bounds
  follow by optimizing the exponential moment \((1-2t)^{-j/2}\) in
  dimension \(j\). The latter pair bound uses the \(\chi_2^2\) tail. All
  \(M_j\) lie in \([D-4\log D,1.01D]\). The upper bound follows by a
  union bound, the lower by independence and
  \(\Pr(s>x)\asymp e^{-x}/\sqrt x\) for \(x\ge1\), obtained by
  integrating the density.
\item
  Put \(H_*(x)=\#\{j:\xi_j\ge x\}\). In an interval of length
  \(v\le c_*/J_*\) starting at \(x\), the drop of \(H_*\) is at most \[
   C J_*(v+D^{-6})H_*(x)+C D^{1.1}. \tag{C.1}
  \] This holds also with closed endpoints for the drop. Indeed the
  survival probability is \(\Pr(s\le 3D^2/(2x))^m\). On the relevant
  range where it is at least \(k^{-2}\) its absolute log derivative is
  \(O(J_*)\) by the density to tail ratio and
  \(m\Pr(s>3D^2/(2x))\le2\log k\). Truncate at probability \(k^{-2}\)
  (with high probability no observations beyond this), and use a mesh
  \(D^{-6}\) over \([D,2D]\). On each mesh interval or union of
  consecutive intervals the count is at most twice its expectation plus
  \(C D^{1.1}\) and each survival count bounds half its expectation
  minus \(C D^{1.1}\) by binomial exponential moments. Include the
  truncation endpoint in the mesh. The rounded starting count exceeds
  the true starting count by at most the band count, so for small
  \(c_*\) we can absorb this difference on the right. Rounding out gives
  (C.1), including endpoints outside this range by constancy.
\end{enumerate}

In the large range all ranks through \(3N_1\) have \(\xi\) within
\(C\log D/J_*\) of \(\xi_{\max}\). Indeed writing
\(\lambda=-m\log\Pr(s\le y)\), with high probability the first \(3N_1\)
maxima in ascending order have \(\lambda\) between \(\log k-16\log D\)
and \(\log k+3\log D\) since the expected counts beyond these two levels
are \(D^{16}\) and \(D^{-3}\), respectively. Use binomial concentration
for the former and Markov's inequality for the latter. Here
\(|d\log\lambda/dy|\asymp1\) and the transformation to \(\xi\) has
bounded derivative. 3. For each row and all prefix sizes \(j_0\ge N/2\),
the sum of \(q_j^2\) over \(I_{j_0}\) is \(j_0+O(\sqrt{Dj_0}+D)\). On
any subset of this prefix of size \(z\ge1\) it is at most
\(C[z\log(ej_0/z)+D]\). The same centred full prefix bound holds for \[
 \phi_x(q)=\frac{q^2}{1-q^2 x/(3D^2)}\,{\bf1}_{q^2\le .2D},
 \quad 0\le x\le 2D
\] with centring by its normal expectation \(\mu(x)=1+O(1/D)\). Indeed
the denominator on the truncation is at least \(1-.4/3\), so the
correction is bounded by \(Cq^4/D\) there and \(|\mu'|\le C/D^2\). For
the subset upper bound one also needs sets of size \(z\)
\textbf{outside} the prefix. For these use \(C[z\log(ek/z)+D]\) over all
columns. To prove the prefix assertions, order by maxima omitting the
tested row. This is independent of it and changes each prefix in at most
one exchange since a row can win only one column by item 1. Apply
Gaussian exponential moments, also valid uniformly for
\(\phi_x\le 2q^2\), and the subset union bound
\(\binom{j_0}z\le(ej_0/z)^z\). Use a mesh \(d^{-10}\) in \(x\) and the
polynomial derivative bound on the truncation. All failure exponents can
exceed \(3D\) before the row union. 4. For arbitrary \(0\le w_j\le2\)
with \(W=\sum w_j\ge n_*/2\), and any \(r_*\) distinct rows, the average
over these rows of the absolute deviations \[
 \left| W^{-1}\sum_j w_j(f(q_j)-\mathbb E f)\right|
 \quad\text{is at most}\quad C(\sqrt{D/n_*}+\sqrt{D/r_*}) . \tag{C.2}
\] In the large range use \((n_*,r_*)=(N_1,\lceil D^{8}\rceil)\) or
\((N,\lceil D^2 J_*^{1.35}\rceil)\), and
\(f=\phi_x,q^2,q^4{\bf1}_{q^2\le4D}/D\) or \(q^2{\bf1}_{q^2>.2D}\). In
the intermediate range use \((N,\lceil D^2/h^{12}\rceil)\) for \(q^2\)
only, with \(h=J_*\). For a fixed column subset of size \(z\) and row
subset, sum the centred variables with arbitrary signs constant on each
row. The log moment generating function is bounded by
\(C z r_*\lambda^2\) for small \(|\lambda|\) since all functions are
bounded by \(4q^2\). Union over signs, subsets, sizes and the above mesh
gives an absolute sum bound \(C(\sqrt{zr_*D(z+r_*)}+D(z+r_*))\).
Integrate the column sets \(\{w_j>v\}\) for \(0<v<2\), using
Cauchy-Schwarz on \(\int\sqrt{z(v)}\,dv\le\sqrt{2W}\) where \(z(v)\) is
the set size. Divide by \(Wr_*\) and absorb \(D/W+D/r_*\) in the square
root bounds. This proves (C.2). In particular the rows can be chosen
after integrating such errors against any common positive time measure.
The bound is then multiplied by the measure's total mass.

The distinction between two kinds of ordering error will be important.
We use the prefix subset estimate for a narrow band of ranks. Only the
arbitrary extra columns outside the band need the full \(4D\) bound on
each square.

\subsection{Coordinate estimates}

Here and subsequently the exact background log coordinate rates are \[\begin{gathered}
 (\log|z_j|)'=l+1-X_j+R_j,\\
 R_j=(1-a_j)G(u_j)-V_j/u_j+
 \sum_i(1-a_i)(2H(u_i)-u_iH'(u_i))-2V+u\cdot\nabla V,\end{gathered}\tag{C.3}\] where \(V_j=\partial_j V\). For complement coordinates replace
\(1-X_j\) by \(-c\) and omit the first term of \(R_j\). This is Appendix
B (B.4). Use multiplicative equations also at zeros by continuity or
reflection. Denote the \(z_j^2\)-weighted mean of \(R_j\) by \(f_j\) and
the corresponding mean for any one complement coordinate by \(f_o\). If
all background direction squares are \(\le Q\), the sign pairing proof
of Appendix B (B.5) gives on arbitrary tests \[
 |V_j/u_j|\le C Q b_j+C S e^{-c_1/Q} \tag{C.4}
\] with \(c\) replacing \(b_j\) off the span. In fact there is also a
bound with \(Qb_j\) replaced by
\(\max_i\int w_i^2w_j^2\,d\mu_{\rm bg}\).

Conditional on absolute coordinates pair sign \(i\), with
\(s=\sum_{h\ne i}u_hw_h\) signed and \(t=|u_iw_i|\). The quotient is
\(|w_i|(H'(s+t)-H'(s-t))/(2|u_i|)\). If \(|s|+t\le1/2\) it is bounded by
\(Cw_i^2(s^2+t^2)\), since \(H''=(1-x^2)^{-1/2}-1\). Everywhere
reflection of \(u_i\) moves the direction by angle \(2\arcsin|u_i|\),
bounding the arcsine difference by that amount and the quotient by a
constant. For small \(Q\), \(t\le\sqrt Q\) and
\(\mathbb E e^{\lambda s}\le e^{\lambda^2Q/2}\) by the product bound
\(\cosh x\le e^{x^2/2}\), so exceptions cost \(CS e^{-c_1/Q}\).
Integrating the second moment \(\sum_{h\ne i}u_h^2w_h^2\) gives the
mixed-fourth-moment bound, then \(Q b_i\), or \(Qc\). Convexity at zero
gives \(0\le V\le u\cdot\nabla V\). At a zero test coordinate, the
paired derivative vanishes and the bounds are understood in the
multiplicative equation.

In the intermediate range the background is rotation invariant off the
span. There we need only a teacher square bound \(Q\ge1/k\). For a fixed
complement basis the mass with any complement square above \(d^{-1/2}\)
is at most \(CSd e^{-\kappa \sqrt d}\) by the normalized Gaussian
representation in \(p\ge d/2\) dimensions. Discard this part for the
sign estimate and add its mass times a constant by the uniform paired
bound. The complement derivative is parallel to \(u_o\). These estimates
apply even for \(Q\) tending to zero more slowly than a power of \(k\).

\subsection{Starting the comparison in the large range}

In the large range put \(s_j=q_j^2/2\). Use continuum labels \(q\) of
Gaussian probability measure, initially \(z=\sqrt{S_0/d}\,q\) (sample
rows have an additional \(1/\sqrt m\)). First restrict to the coordinate
and teacher norm bounds of Lemma 1, item 1 (only the single coordinate
bound \(4D\) on squares and the teacher norm tolerance \(k^{-1/4}\) in
relative square) and \(s_j\le\eta D\) on all teachers, without
renormalizing. This is the background. The sample outside it is called
the tail. The removed probability and initial mass divided by \(S_0\)
are \(\le e^{-.8\eta D}\) since the probability cost is at most
\(2e^{-\kappa\sqrt k}+Cd e^{-2D}+Ck e^{-\eta D}\). For mass, weight by
\(|q|^2/d\). Cauchy-Schwarz suffices on the norm exclusion and
integrating the one dimensional Gaussian tail on each coordinate
exclusion costs at most an extra \(C(1+D)\). These bounds suffice for
large \(P\). The number of tail rows is at most \(m e^{-.7\eta D}\) by
Markov. Use only this deterministic background until time
\(t_b=k^{1/4}\). It has permutation symmetry in each block and
independent sign symmetry. No rotation symmetry is needed.

\textbf{Lemma 2 (large range start).} On the event of Lemma 1, except
for additional probability \(o(1)\), the background at \(t_b\) has
\(b_j=b=1+O(k^{-1/4})\), \(n+c=O(k^{-1/4})\), \(-.01<l\le CD/k\), and
\(b,c\) when present are at least \(d^{-C}\). The deterministic test and
background coordinates obey (C.5) below. Every actual row follows the
corresponding deterministic test to relative error at most
\(e^{-.4\eta D}\) through \(t_b\), and the background Frobenius error
obeys the same bound.

\textbf{Proof.} With \(a=0\), \(b_j=b\), the exact equations are \[
 b'=2b(l+1-b+f_j),\qquad c'=2c(l-c+f_o).
\] On \([0,t_b]\) each squared coordinate of the continuum row is \[
 z_j^2=b q_j^2(1+O(k^{-1/2})),\qquad z_h^2=c q_h^2(1+O(k^{-1/2}))\quad(h>k), \tag{C.5}
\] also for test rows with the item 1 bounds evolved in this field. To
see it stop at factor two in these comparisons, which start with
exponentially small errors because the initial moments are \(S_0/d\)
times \(1+O(e^{-\kappa\eta D})\) by the coordinate cut estimate. Then
\(c/b\le2\) by its log equation once \(|f_j|+|f_o|\ll1\) or, during
large \(S\), by the integrated error bound below (start also with this
ratio stop). Hence \(Q\le CD/k\) by the teacher norm,
\(\max(b,c)\le2S/k\), and (C.3),(C.4) bound errors by \(C(D/k)(1+S/k)\).
By the autonomous mass inequalities the integral of \(S\) is
\(O(k t_b+\log d)\), using \(S'\le-2S^2\) above \(4k\). Integrated
errors are \(o(k^{-1/2})\). When the complement is present the log ratio
drift without errors is \(2(b-c-1)\), negative above ratio one. This
closes both tests by subtraction of the moment log equations. Below
\(k/4\) the log growth is at least \(2k\), for duration at most
\(O(\log d/k)=o(1)\). Above \(4k\) the reciprocal grows at speed at
least two. Thus \(S\) is between these bounds after one unit.

If \(p=0\) simply use \(b=S/k\) and omit ratio calculations. Write
\(w=S/k=b+n\). The exact equations give \[
 (\log S)'=4(k-S)+2[kb(1-b)-pc^2]/S+O((D/k)(1+S/k)).
\] The terms after \(4(k-S)\) are \(O(1+S/k)\). After one unit the upper
derivative of \(|S-k|\) is at most \(-k|S-k|+Ck\), giving \(|S-k|\le C\)
after two. While \(b\le1/2\) thereafter, \(c/b\) decreases at a fixed
exponential rate, so \(b=w/(1+(p/k)c/b)\) reaches \(1/2\) in
\(O(1+\log d)\) time and stays above \(.49\) since the ratio decreases
on a downcrossing interval and \(w=1+O(1/k)\). Now \[
 (\log(c/b))'=-2(n+c)+O(D/k).
\] When \(p>0\), since \(n+c=(1+p/k)b(c/b)\) this gives
\(n+c\le C/(1+v)+CD/k\) at elapsed time \(v\) from there, by integrating
the reciprocal of \((1+p/k)c/b\) above a sufficiently large multiple of
\(D/k\). Moreover \(\int_0^{t_b}|S-k|\le C\log d\). Indeed up to the
last phase integrate \((|\log(S/k)|)'\le-4|S-k|+O(1+S/k)\) with
integrated forcing \(O(\log d)\), and in the last phase the forcing is
\(\le C(|S-k|/k+n+c+D/k)\) by (C.3). These phases also give
\(\int (|1-b|+c)=O(\log d)\), so the log equations give \(b\ge d^{-C}\)
and \(c\ge d^{-C}\) when present. At \(t_b\) we have
\(n+c=O(k^{-1/4})\), \(b=1+O(k^{-1/4})\) and \(-.01<l\le C D/k\). For
the last assertion the exact scalar equation on the last unit of
\([0,t_b]\), where \(S=O(k)\), is \[
 l'=-4[Sl+k b(1-b)-pc^2+O(SD/k)].
\] Use \(1-b=n+l/(2k)\) and \(b>c\) on the last unit and integrate with
damping \(\ge k\).

The actual sample follows this comparison to individual relative
precision \(e^{-.4\eta D}\) up to \(t_b\). The background sampling
discrepancy is \(\le e^{-D/4}\) uniformly by the bounded differences
estimate above, using a time mesh \(e^{-D}\), polynomial mass and speed
bounds from (C.5), and zero contributions for excluded labels. The real
initial tail mass is \(\le d^C e^{-.7\eta D}\). On background segments
of small relative error (stop at \(d^{-10}\)), the upper Hessian bound
for \(-|z|^2\mathcal H(\widehat z)\) and absolute potential bound are \[
 C[|l|+|1-b|+c+(D/k)(1+S/k)] .
\] Indeed use the exact quadratic in \(z\), (C.4), and discard the
nonpositive projected ambient Hessian of \(-V\) as in Appendix B (B.8)
to (B.9). This bound has integral \(O(\log d)\) by the preceding
estimates. The potential bound holds on test rows as well and the
\textbf{same upper Hessian bound} holds near them by (C.5). Compare all
sampled labels with their deterministic paths. For the background use
Appendix B (B.7), with \(\sqrt{k}\) replaced by \(O(\sqrt{S_0+k})\) and
omitted mass the actual tail. Stop all relative errors at \(d^{-10}\)
and the background Frobenius error at \(d^{-10}\). The omitted mass is
then \(\le d^C e^{-.7\eta D}\) by (C.5). Integration first of the
squared Frobenius inequality, then of the individual inequalities (for
tail tests just subtract row equations with the same field error), gives
\(d^C e^{-.7\eta D}\), excluding both stops. These arguments use
Appendix A (A.16) for the row remainder, also used below.

For the total mass bound used here, the sample mean of each coordinate
square is at most two except with probability \(d e^{-\kappa m}\) by the
Gaussian exponential moment. Apply (C.5) with the relative stops. The
nonlinear coefficient in the squared distance estimate then integrates
to \(O(t_b(\sqrt{S_0+k}\,d^{-10}+d^{-20}))=o(1)\). For an omitted test
the relative inequality follows by holding the reference field fixed on
the segment and adding the field discrepancy times one plus the relative
error, just as in the derivation of Appendix B (B.7).

\subsection{Starting the comparison in the intermediate range}

Use \(q_T\) for the teacher block, \(v^0=q_T/|q_T|\),
\(s_i=k(v_i^0)^2/2\) and \(q_0=D/k\). In this range the scores \(s_i\)
are normalized, but the order \(I_j\) and \(\xi_j\) always use the
original normals. Use \(p_T=|u_T|\), \(v=u_T/p_T\), and
\(U_0^{\rm rad}=|q|^2/d\). Transport the uniform continuum of total mass
\(S_0\) up to \(t_b=\log(\sqrt d/(C_B\sqrt k))\) with the fixed constant
of Appendix B, ``The uniform start''. Independence of Gaussian direction
and length gives the sample multiplier \(U_0^{\rm rad}/m\) on continuum
masses. At \(t_b\) retain ordinary labels, those with initial projection
length in \([1/2,2]\sqrt{k/d}\), subject also to \[
 \max_i s_i<s_0,\qquad
 \sum_{i\in I}(v_i^0)^2\ge c_{\rm sub}/h^3\quad
 \text{whenever } |I|\ge\gamma k/h
\] for a sufficiently small fixed \(c_{\rm sub}>0\). Take closures on
null boundaries. These retained labels form the background. The sample
outside it is the tail. Run the restricted continuum for a further time
\[
 t_* = 3k/(2D)-C_* k h/D^2 ,
\]

\textbf{Lemma 3 (intermediate start).} With probability \(1-o(1)\) all
sampled labels are ordinary and satisfy the subset condition. At the end
of the further interval the background has \(b_i=b=1+O(q_0)\),
\(|l|+n=O(q_0)\), \(n\ge k^{-C}\). Its sampled rows have relative and
Frobenius errors at most \(e^{-.6s_0}\), and all actual masses are
\(k^{\pm C}/m\). Write \(w=u(t_*)\) in the clock started at \(t_b\).
Then \(|w_o|^2=O(q_0)\) and \[
 |w_i|\ge(1-o(1))|v_i^0|,\quad
 |w_i|\le C|v_i^0|\ (s_i\le.95D),\quad
 |w_i|\le(1+o(1))|v_i^0|\ (s_i<s_0)
\] allowing additive \(e^{-.5s_0}\), with no additive error on
deterministic background labels. For \(s_0-1\le s_i\le.97D\) we have \[
 3/w_i^2=3k/(2s_i)-t_*+o(k/s_i). \tag{C.6}
\] For \(s_j>.95D\), \[
 3/w_j^2\ge 3k/(2s_j)-t_*-C(h+k/D^2). \tag{C.7}
\] For every fixed \(C_{13}\) all pairs with \(s_j\ge D-C_{13}h\)
satisfy \[
 \frac{D^2}k\frac3{w_j^2}=\xi(q_j)-\frac{D^2}k t_*+\frac98+o(h^{-10}).
                                                                         \tag{C.8}
\] Their other teacher coordinates satisfy
\(\sqrt{k}|w_i|=|q_i|(1+o(h^{-10}))+O(e^{-.4s_0})\). The same
conclusions of precision hold for column winners. The sample also
satisfies the simultaneous bin and comparison row counts proved below.

\textbf{Proof.} The estimates through (B.10) of Appendix B in ``The
uniform start'', including the second moment bound at the end of that
section, give relative errors at most \(m^{-1/5}\), total continuum mass
\(k+O(1)\), and \(\mathbb E r^2\le Ck^2\) at \(t_b\). For ordinary
labels with \(\max s_i\le2D\) they give \(p_T\) bounded away from zero
and one, \(v_i=(1+O(q_0))v_i^0\) and \(r\asymp k\). To check the range
of this application, the integrated curvature bound following Appendix A
(A.19) used there needs \(d\ge2k\). The projection estimates use \(d\)
larger than fixed powers of \(k\), \(\log d=o(k)\) and the displayed
bounds on \(S_0\). The integrated log ratio error there is
\(O(q_0+kq_0^{10})\) plus terms with a free negative power of \(d\)
times polynomials in \(k,\log d\). This is \(O(q_0)\) since
\(D\le\sqrt k\). Thus the minimum defining \(D\) there is \(\log m\) and
no estimate on the later learning interval of that theorem is needed.

\paragraph{Counts and exclusions}

A fixed relative chi-square deviation has probability
\(\le 2e^{-\kappa n}\) in dimension \(n\) by the moment generating
function \((1-2t)^{-n/2}\). Applied to \(|q_T|^2\) and \(|q|^2\) this
gives the projection cut and \(U_0^{\rm rad}\in[1/2,2]\) simultaneously
by a union bound, since \(k\gg D\). For \(j=\lceil\gamma k/h\rceil\),
the chance of \(j/2\) or more teacher normals below \(\kappa j/k\) in
modulus is \(\le (C \kappa )^{\lfloor j/2\rfloor}\) by the subset union
bound. Otherwise each \(j\)-set carries \(\gtrsim(j/k)^3\) of the
normalized square when the full squared norm is at most \(2k\). This
gives the stated \(c_{\rm sub}/h^3\) with failure \(Ce^{-\kappa k/h}\),
negligible over \(m\) labels.

Integrating the remaining Gaussian squares, or normalizing independent
gamma variables of shape \(1/2\), gives for \(1\le j\le k-2\) designated
scores (only \(j\le\lceil2D/s_0\rceil\) is used, which is at most
\(k-2\) for all sufficiently large \(d\), uniformly in the intermediate
range) the density \[
 \frac{\Gamma(k/2)(2/k)^{j/2}}{\Gamma((k-j)/2)\pi^{j/2}}
 \prod y_i^{-1/2}(1-2\sum y_i/k)^{(k-j-2)/2}
\] on the positive simplex \(\sum y_i<k/2\). Gamma recursion and log
convexity bound the prefactor by \(C^j\). The last factor is bounded by
\(\exp(-\sum y_i+(j+2)/2)\) by \(\log(1-x)\le-x\). For \(j=1\),
\(1\le y\le2D+2\), expansion gives matching bounds
\(\kappa y^{-1/2}e^{-y},C y^{-1/2}e^{-y}\) since \(D^2/k=o(1)\). A union
gives \(\max s_i\le D+C h\) with failure \(O(e^{-(C-1)h})\). For the
continuum, the omitted ordinary mass from the score cut through \(2D\)
is at most \(Ck^2 e^{-s_0}\), the rest at most
\(Ck(ke^{-2D}+e^{-\kappa k/h})^{1/2}\) by the second moment. Their sum
is below \(e^{-.9s_0}\).

For \(j\le\lceil2D/s_0\rceil\) the log number of choices of coordinates
and integer bins through \(2D\) is \(O(h^{31})=o(\sqrt A)\). Integrating
the density over bins above \(s_0-1\) gives expected counts
\(\le\exp(D-\sum n_i+Cj)\). Markov with factor \(\exp(\sqrt A)\) and
union give at most \(\exp(D-\sum n_i+O(j)+\sqrt A)\) rows for every such
specification, where \(n_i=\lfloor s_i\rfloor\). At
\(j=\lceil2D/s_0\rceil\) this bound is below one for any qualifying
subset. For smaller \(j\) add at most \(j\) to pass from floors to
scores. Hence \(|{\mathcal J}|\le2D/s_0\),
\(\sum_{\mathcal J} s_i\le D+o(s_0)\) for
\({\mathcal J}=\{i:s_i\ge s_0\}\), and by summing the one coordinate
bounds the tail count \(\le m e^{-.9s_0}\). For the fourth moment, the
chance that \(j\) Gaussian squares exceed \(C(\log(ek/j)+D/j)\) is at
most \(\binom kj(2e^{-C(\log(ek/j)+D/j)/4})^j\). Sum over \(j\) and rows
with large \(C\), divide by the squared norm \(\ge k/2\) and square the
order-statistic bounds. Their sum is \(O((k+D^2)/k^2)=O(1/k)\) for
\(\sum(v_i^0)^4\).

Given one score, the remaining direction renormalized is uniform. The
one-coordinate tail and a union make the remaining maximum \(\le C h\)
with probability at least \(1/2\). The unit interval starting at
\(1.01n\) therefore has expected qualifying count
\(\gtrsim e^{D-1.01n}/\sqrt D\) for \(s_0-1\le n\le.95D\). The minimum
grows exponentially since \(1-.95(1.01)=.0405\). Chebyshev at half the
expectation, summed over \(O(kD)\) choices, gives at least
\(\exp(D-1.01n-O(h))\) such rows in each column for every indicated
integer \(n\).

\paragraph{Transport of the restricted background}

Restart at \(t_b\) with the deterministic exclusions just proved,
retaining permutation symmetry. Set \(x_i=v_i^2\), \(y=1-p_T^2\). For
the sign estimate take \(Q=4s_0/k\), so \(k e^{-c_1/Q}=o(k^{-500})\).
While \(\max x_i\le4s_0/k\), the log ratios of teacher coordinates have
speeds \(O(s_0/k+1/k)\) by the paired bound and \(b_i=b\le2\). The total
mass bound follows from the autonomous mass bounds. Over \(100k/D\) the
integrated speeds are \(O(h^{-30}+1/D)\), so normalization strictly
improves the stop from the initial \((2+o(1))s_0/k\). In particular
\(|v_i|\asymp |v_i^0|\). With \(a=0\), \(b=S/k-n\), \[
 (\log S)'=4(k-S)+2(1-b)\mathbb E_{\mu_{\rm bg}/S}p_T^2+O(q_0).
\] The boundaries \(S=k\pm C\) point inwards. The log odds
\(\log(p_T/\sqrt y)\) have derivative \(1-b+c+O(q_0)=n+O(q_0)\), so odds
across support stay comparable and bounded below since \(q_0t\le100\).
Thus \(y\asymp n\) and \(y'\le-\kappa y^2+Cq_0 y\). Above
\(2Cq_0/\kappa\) integrate \(1/y\), giving \(y\lesssim(1+t)^{-1}+q_0\).
Convolution of the \(S-k\) equation with damping \(\ge \kappa k\) gives
the same bound on \(|l|+|1-b|\). Odds also grow by at most
\(\exp(O(h))\), proving \(n\ge k^{-C}\).

Density log rates integrate in absolute value to \(O(h)\). More sharply
their pairwise differences are \(O(q_0+(n+1/k)\max y)\) with bounded
integral, giving densities \(\asymp k\) from total mass and the initial
comparability of densities. Here the variation of the quadratic term is
bounded by \(C(|1-b|+c)\max y\), and \(\int (q_0+(n+1/k)\max y)=O(1)\)
by the preceding decay. The teacher fourth moment is then
\(\le C k\cdot 3/(k(k+2))\) for each coordinate. Cauchy-Schwarz bounds
the mixed teacher fourth moments by \(C/k\), and a complement pair costs
at most \(c=O(k/d)\) when paired with a teacher. The retained-variance
version of the sign estimate gives \(|V_i/u_i|\le C/k\) on arbitrary
tests for teacher indices.

For this fixed transport the independent output summands before division
by \(m\) have norms and speeds \(\le k^C\) after truncating
\(U_0^{\rm rad}\) at 2, using zero on exclusions. The bias is
\(\le k^C e^{-\kappa d}\) by Cauchy-Schwarz. Expected centred norm is
\(\le k^C/\sqrt m\) by variance. Changing one label changes the
empirical norm by \(\le k^C/m\), hence the bounded differences tail at
\(e^{-D/5}/4\) is at most \(\exp(-e^{.6D}/k^C)\) after adjusting
constants. A time mesh \(e^{-D}\) and the speed bound suffice. Stop at
omitted real mass \(e^{-.8s_0}\), background distance \(k^{-10}\) or
relative error \(k^{-2}\). Appendix B (B.7) and (B.9) apply on the
segments since their teacher squares are \(O(q_0)\) and the linear
coefficient integrates to \(O(h)\). The extra coefficient
\(\sqrt k\, k^{-10}+k^{-20}\) integrates to \(o(1)\) over \(O(k/D)\).
Thus squared distance is at most \[
 k^C\{k m^{-2/5}+(k/D)(e^{-2D/5}+e^{-1.6s_0})\}.
\] The individual relative inequality with forcing
\(C(e^{-D/5}+e^{-.8s_0}+\sqrt k\,J_{\rm start})\) with background
distance \(J_{\rm start}\) gives both errors \(\le e^{-.6s_0}\) and in
fact field error \(\le e^{-.7s_0}\) using the stronger bound before
weakening. These bounds are conditional only on the current stops.

For any actual row the angle \(\varphi=\arcsin p_T\) satisfies
\(\varphi'\ge(n-Cq_0)\sin\varphi\cos\varphi-e^{-.7s_0}\) below the
comparison angle. Indeed the teacher mean of \(G\) is nonnegative, the
remaining log-odds errors are \(O(q_0)\), and the spherical angle has
unit gradient away from the endpoints. The unperturbed lower solution
has odds comparable to the support odds. Perturbation costs
\(k^Ce^{-.7s_0}\) since \(\int(n+Cq_0)=O(h)\). This proves
\(p_T\ge \kappa\) and \(1-p_T^2\lesssim(1+t)^{-1}+q_0\) up to \(t_*\).

The normalized teacher log rates are \(G(p_T v_i)-V_i/u_i\) minus their
\(x\)-weighted mean, with additive error in \(v_i'\) bounded by
\(Ce^{-.7s_0}\). Thus the maximum square \(x=\max_i x_i\), at least
\(1/k\), satisfies \(x'\le f(x)=x^2/3+C x^3+C x/k\) while small. From
\(x(0)\le2(D+C h)(1+O(q_0))/k\) the scalar solution needs time at least
\[
 3k/(2D)-O(kh/D^2+h+k/D^2)
\] to reach a fixed small square, by integrating
\(0\le 3/x^2-1/f(x)\le C(1/x+1/(kx^3))\). Choose \(C_*\) larger than the
fixed losses. The remaining travel time at \(t_*\) is at most
\(3/x_{\rm sc}(t_*)\) and at least a constant times \(kh/D^2\) for the
scalar solution \(x_{\rm sc}\), giving maximum \(O(D^2/(kh))\).
Integration using \(dt\le3\,dx/x^2\) along that solution gives
\(\int x=O(h)\) and \(\int x^2=O(D^2/(kh))\). The tail log mass change
is \(O(h)\) since \(\sum H(u_i)\le\beta x\) and the other terms are
bounded in integral by the diffuse estimates. The initial tail count
therefore gives total mass \(\le k^C e^{-.9s_0}\), closing the stop.
Each actual mass at \(t_*\) is \(k^{\pm C}/m\).

For an individual modulus, add \(e^{-.55s_0}\) to absorb the additive
force. Its upper log rate is at most \((1+o(1))x_i/6+C/k\) with the
enlarged square. Removing the linear term changes the cubic coefficient
by \(1+O(1/D)\). The inverse-square denominator relative to the initial
value stays at least \(1-(1+o(1))s_i/D-e^{-.5s_0}\), giving a bounded
factor through \(.95D\) (also \(.97D\)) and \(1+o(1)\) below \(s_0\).
There is at most one larger coordinate by the score sum. Hence
\(\sum x_i^2\le C/k+C x_{\rm sc}^2\) with integral \(o(1)\). The lower
log rate is \(\ge-C/k-C\sum x_i^2\) apart from the additive force. For
deterministic retained labels, \(\int\max x_i=O(s_0/D)=o(1)\) already
bounds both sides of the integrated log rates with no additive term. At
\(t_*\) the projection loss is \(O(q_0)\), giving the bounds for \(w\)
with the stated additive slack. For \(s_i\ge s_0-1\), differentiating
\(3/x_i\) gives \[
 -p_T^2+O(x_i)+O((1/k+\sum x_j^2)/x_i)+O(e^{-.5s_0}).
\] The error from \(-1\) integrates to
\(O(h+(k/s_i)(1/D+D^2/(kh)))=o(k/s_i)\). Initial normalization and final
projection each cost \(O(q_0 k/s_i)\). This proves (C.6). For
\(.95D<s_i\) integrate the individual upper scalar speed \(f\) above
from the initial square, absorbing the force since \(x_i\gtrsim D/k\).
The reciprocal-speed error is \(\le C(h+k/D^2)\) even if the ending
square is very small, by integrating from the initial square to the
fixed threshold. Since division by \(p_T^2\) increases the reciprocal
this proves (C.7).

\paragraph{Precision on possible first arrivals}

The Gaussian score \(q_i^2/2\) has tail comparable to \(e^{-y}/\sqrt y\)
for \(y\ge1\) by integrating its density. All \(m\) teacher norms
squared are \(k(1+O(\sqrt{D/k}))\) by the chi-square moment generating
function and a sufficiently large constant. All column maxima lie
between \(D-4\log D\) and \(D+C h\) with failure at most
\(k e^{-\kappa D^{7/2}}+Ck e^{-C h}\). Thus all candidates
\(s_j\ge D-C_{13}h\) lie in a Gaussian threshold set
\(q_j^2/2\ge D-C_{14}h\), since \(D\sqrt{D/k}\le h\). Winners are
included by choosing the fixed constants large enough. This set has
expected size at most \(e^{C h}\) and size at most \(e^{(C+1)h}\) except
with probability \(e^{-h}\).

For each \textbf{fixed} pair the other coordinates are independent of
its threshold test. Their maximum square exceeds \(C'h\) with
probability \(\le 2k e^{-C'h/2}\), their sum differs from \(k\) by more
than \(C\sqrt k h\) with probability \(\le 2e^{-\kappa h^2}\). Truncate
their fourth powers at \((C'h)^2\). The mean truncation error per term
is \(o(h^{-20})\) by the Gaussian tail. Hoeffding at error \(k/h^{20}\)
gives exponent \(\gtrsim k/h^{44}\). Multiply each failure by the
expected candidate count, choosing \(C'\) large. This proves the claims
simultaneously, without conditioning on a winner. In particular \[
 |3D^2/(2s_j)-3D^2/q_j^2|=O(Dh/\sqrt k+D^2/k)=o(h^{-20}).
\]

For other coordinates the preceding upper comparison and the log rates
give integrated absolute multiplicative error \(O(h/D+D^2/(kh))\), since
their initial squares are \(O(h/k)\). This proves the stated
\(\sqrt k|w_i|\) estimate and \(\sum_{i\ne j}x_i^2=(3+o(h^{-15}))/k\)
uniformly during the diffuse interval after normalization, allowing the
exponentially small additive error.

Expand the paired \(H'\) to cubic order. Its derivative remainder is
\(O(x^4)\) for \(|x|\le1/2\). Averaging the paired cubic gives \[
 V_i/u_i=\tfrac12\sum_{a\ne i}u_a^2\int w_i^2w_a^2\,d\mu_{\rm bg}
       +\tfrac16 u_i^2\int w_i^4\,d\mu_{\rm bg}+O(D^2/k^2).
\] In the small argument region the paired derivative remainder is
bounded by \(Cw_i^2(|s|^4+|u_iw_i|^4)\) by the mean value theorem, with
\(s\) the signed sum excluding \(i\). The sign fourth moment of the
remaining sum is at most \(3Q^2\), \(Q=CD/k\), and the exceptional sign
and complement costs above are negligible. At this stage teacher
off-diagonal coefficients are identical by permutation symmetry, as are
the mixed complement coefficients. Subtracting the teacher weighted mean
leaves \(O((x_j+\sum x_i^2)/k+D^2/k^2)\). For
\(\mathcal P_j=3/x_j\le C k/D\), differentiate to obtain \[
 \mathcal P_j'=-2\mathcal P_j\{G(p_T v_j)-\sum_i x_iG(p_T v_i)\}
          +2\mathcal P_j(V_j/u_j-\sum_i x_i V_i/u_i)+O(e^{-.5s_0}).
\] The first direct term gives \(-p_T^2+O(x_j)\), the leader's mean term
costs \(O(x_j)\), and the remaining mean gives
\(p_T^2 \mathcal P_j(1+o(h^{-14}))/k\). Thus in
\(\mathcal P_j'=-1+\mathcal P_j/k+\epsilon_j\) the scaled integral of
the absolute errors is at most \[
 C(D^2/k)\{h+(k/D)[(h+1)/k+D/k]\}+o(h^{-14})=o(h^{-10}).
\] Here \(\int(1-p_T^2)=O(h)\) and the \(D/k\) inside the brackets comes
from integrating \(D^2/k^2\) over \(O(k/D)\). Solving gives
\(e^{t_*/k}\mathcal P_j(0)-k(e^{t_*/k}-1)\) plus the integrated error.
After scaling, the first correction is \[
 (D^2/k^2)(\mathcal P_j(0)t_*-t_*^2/2)=9/8+O(h/D)
\] and the rest is \(O(1/D)\). The \(O(q_0)\) initial relative error and
terminal change from \(x_j\) to \(w_j^2\) each cost \(O(D^2/k)\) after
scaling. This proves (C.8) with the claimed precision.

\subsection{The comparison during learning}

Reset time to zero at the end of Lemma 2 or 3. Use \(Q_i^0=q_i^2\) in
the large range and \(Q_i^0=k(v_i^0)^2\) in the intermediate range. Make
one further restriction on the continuum background, requiring for every
prefix \(I_j\), \(j\ge N/2\), that the sum of \(Q_i^0\) be between
\(.9j\) and \(1.1j\), and on each subset of that prefix of size at most
\(\varepsilon j\) that the sum be at most \(.1j\). For any fixed order
the probability cost is at most \(e^{-c_2N}\). Indeed apply the
chi-square bound with a smaller fixed tolerance, also on the full
teacher norm for the normalized version. For subsets of size \(z\) use
\(\binom jz 2^{z/2} e^{-.08j/4}\) and sum for
\(\varepsilon\log(e/\varepsilon)\) small. Lemma 1 implies that every
sampled label passes in the realized order. The cut preserves signs and
complement symmetries and changes moments by at most \(M^C e^{-c_2N}\).
Keep the existing paths up to this time.

A cap on axis \(j\) means \(u_j^2\ge.9\). Assign each actual tail row
once, at its first chord distance at most \(e^{-A}\) from a signed
teacher. Use its actual evolving mass on that exact line in the
reference. The sum there is \(a_j\). Transport the restricted background
in this joint field. Write \(\tau_j\) for the first cap by any tail row
on axis \(j\) and \(\sigma_j\) for the first \(a_j\ge.1\), taking
missing times to be infinite. Set \[
 U(t)=\{j:\sigma_j>t\},\quad h_t=|U(t)|,\quad
 t_L=\inf\{t:h_t\le N\},\qquad L_v=\sum_i b_i Q_i^0 .
\] We call \(U(t)\) the waiting set. In particular \(h_t\) is a count,
distinct from the logarithm \(h\). Define intervals, a lower scale \(W\)
and an error envelope \(F\) as follows.

\textbf{Large range.} Until \(t_L\) use \(W=B\),
\(B_*(t)=\inf_{0\le s\le t}B(s)\) and \[
 F=K(1+\eta D)/B_*+K_2(D/k)e^{-.001t}.
\] Impose the limits \[
 t=3k/D,\qquad D^2\int_0^t B^{-1}ds=1.5D+C_0\log D. \tag{C.9}
\] From \(t_L\) to \(t_f=t_L+T_+\) take \(W=N/(1+T_+)\) and \(F=K'D/W\)
with a strict increase at the switch.

\textbf{Intermediate range.} Let \(T=\max_j\tau_j\). Use the following
three intervals.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Until \(T\) or \(t_L\), whichever comes first, take \(W=B\) and impose
  \[
   D^2\int_0^t ds/B(s)\le C_{15} h .
  \]
\item
  If \(t_L<T\), allow from \(t_L\) up to \(T\) a further \(D/h^6\) units
  with \(W=N/(1+D/h^6)\).
\item
  From \(T\) take \(W=D^2/h^6\) for \((D+s_0)/(4\beta)\) units, ending
  at \(t_f\).
\end{enumerate}

Use \(F=K(q_0+s_0/\inf_{0\le v\le t}W(v))\) throughout these intervals.
Given \(S\le2k\) their total duration is at most \(C_{17}W_0\) for a
fixed \(C_{17}\) depending on \(C_{15}\).

\textbf{Stopping conditions.} All estimates are on prefixes ending at
the first contact with a test or a time limit. Statements about future
hits apply only if the indicated time is available. The first interval
means the interval with \(W=B\). There impose on every sampled and
retained label \[
 L_v\ge c_3 B . \tag{C.10}
\] Take the compact support closure for infima. Write \(M_u\) for the
mass of unassigned tail rows, \(I_{\rm inj}\) for the sum of masses at
assignment, and \(J_0\) for the Frobenius distance on sampled background
and assigned rows. The comparison rows are the transported sample and
the signed axes with the actual radii, respectively. Field errors
compare actual and reference potentials and spherical gradients
uniformly. Between assignments the equations are \[
 \begin{split}
 a_j'&=2a_j(l+g(1-a_j)-b_j+\epsilon^a_j),\\
 b_j'&=2b_j(l+1-X_j+f_j),\quad c'=2c(l-c+f_o).
 \end{split} \tag{C.11}
\] Here \(\epsilon^a_j=-2V(e_j)+O(M^C e^{-A/2})\) under the distance and
field tests. Indeed average the half log mass rates of assigned rows
with mass weights and use the bounded kernel derivatives and the pole
rate \(-2\mathcal H(e_j)=l+g(1-a_j)-b_j-2V(e_j)\). On empty lines use
the pole correction. At assignment the background moments are continuous
and \(a_j\) increases by the incoming mass. The sampled background stays
outside the caps by its square bound and relative error test. At reset
all sample teacher squares are \(o(1)\) by (C.5) or the scalar estimate
in Lemma 3.

The following list includes auxiliary stops, with the arguments that
exclude them. A lift cutoff changes the estimate used on a row and does
not stop the flow.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Quantity tested
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Bound or endpoint
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Closing argument
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Large range start & Coordinate ratios in (C.5) between \(1/2\) and
\(2\), \(c/b\le2\), relative and Frobenius errors \(d^{-10}\) & Lemma
2 \\
Intermediate uniform start & Distance stopped at
\(1/(1+\sqrt{2S_0+4k})\) & Lemma 3 and Appendix B, ``The uniform
start'' \\
Intermediate restricted start & Background square \(4s_0/k\) in the
normalized projection, omitted mass \(e^{-.8s_0}\), distance
\(k^{-10}\), relative errors \(k^{-2}\), actual maximum below a fixed
small square & Lemma 3 \\
\(S\), first interval \(B\), integral of \(F\) & \(2k\), lower bound
\(.75h_t\), \(\iota\) & Lemma 4 \\
Background \(R_i,f_i,f_o\) and line \(\epsilon^a_j\) in absolute value &
\(F\) & Lemma 5 \\
Deterministic interpolation distance and individual relative errors &
\(M^{-110}\) each & Lemma 6 \\
\(J_0\), background relative errors, field errors, assigned chord
distances & \(e^{-3A},e^{-A},e^{-2A},e^{-A/2}\) & Lemma 6 \\
Normalized small coordinates after cutoff & Fixed multiple of
\(M^{1-L_{\rm cut}}+e^{-A}\) & Lemma 7 \\
Early count of axes reaching \(d^{-20}\) and matched coordinate log
errors & \(kD^{-50}\) and \(1\) & Lemmas 8 and 9 \\
\(M_u,I_{\rm inj}\) & \(e^{-10A}\) each & Lemmas 8 and 16 \\
First interval (C.10) and time limits & (C.9) or the intermediate clock
limit \(C_{15}h\) & Lemmas 10 and 15 \\
Completion after crossing & \(T_+\) or \(D/h^6\) to finish caps in
interval 2 & Lemmas 11, 13 and 15 \\
Autonomous continuation errors and transfer & \(F_+\), then \(e^{-A}\)
for distance and omitted mass & Lemma 17 \\
\end{longtable}

At a proposed assignment first estimate mass on the preceding history
including the continuous actual masses at the endpoint. Next allow the
whole jump, using its mass bound for the distance and moment estimates.
Apply waiting set estimates to both limits. This order also applies to
simultaneous events. At a switch the new interval starts only after the
previous conclusions have been obtained. For initialization the sample
mass outside the background is bounded by the tail count times the
maximum sample mass at reset. The initial field error is then bounded by
this mass, the initial distance and the sampling bound of Lemma 6 at
time zero, where no forcing history is needed. The two starts and the
prefix cut give (C.10) strictly, and the coordinate error estimates
below apply at time zero. We give strict improvements to exclude first
contact.

\paragraph{Moment estimates}

\textbf{Lemma 4 (moments).} Under the stopping conditions in either
range the preliminary mass, first interval \(B\) and integral tests
improve strictly. The moment bounds (C.12) to (C.15) below hold, with
\(b_j\ge M^{-C}\) and, when present, \(c\ge d^{-C}\) in the large range
or \(n\ge k^{-C}\) in the intermediate range. The lower bound on \(a_j\)
after learning is \(.1\).

\textbf{Proof.} First, \[
 -.051\le l\le C F,\quad .899\le X_j\le1+\delta\min(a_j,1-a_j)+C F,
 \quad a_j\le1+CF . \tag{C.12}
\]

Subtract each nondecreasing cumulative injection \(I^{\rm inj}_i\) from
\(a_i\) and recompute \(X,S,l\). This removes jumps, with changes
\(O(e^{-10A})\) in variables, \(O(M^Ce^{-10A})\) in drift including the
log background equations. The adjusted \(a_i\) can be slightly negative,
at worst \(-e^{-10A}\). Write \(E=2F\) and use adjusted variables in
this paragraph. Errors in the rates cost at most \(E\) with negligible
additive terms, since \(F\gtrsim1/k\) on this interval. Use lower faces
\(l\ge-.05\) and \(X_i\ge.9\). Suppressing the coordinate index, at the
proposed upper faces \[
 l\le10E,\qquad Y=X-\delta a\le1+16E,\qquad Z=b+ga\le g+16E
\] we have \(a\le1+16E/g,\ X\le1+\delta\min(a,1-a)+16E\le1.08\). Until
contact \(n,c=O(k^{-1/4})\) in the large range and \(O(q_0)\) in the
intermediate range from their log upper rates. \(F=o(1)\) by the
preliminary stop, and its downward speed is \(\le.001 F\) since the
running inverse minimum is nondecreasing. At \(X=.9,\ l\ge-.05\), the
two rates before the factor two are at least \(.05-o(1)\) since
\(a\le .9\). At \(Z=g+16E\), \(g(1-a)-b=-16E\) and
\(1-X\le-16E+\delta16E/g\). Both beat \(11E\) and the barrier speed. At
\(Y=1+16E\), \[
 Y'/2\le Y(l+1-X+E)+(1-\delta)\delta a(1-a)+o(E)\le-5EY+o(E)
\] using \(1-X=-16E-\delta a\). These inequalities tolerate the tiny
negative part of adjusted \(a\).

For \(l\) the bracket in \(-l'/4\) is \[
 Sl+kn+l/2-\sum(X_i-1)^2+\delta A_*-knc+\mathrm{err},\quad
 A_*=\sum a_i(1-a_i),\quad |\mathrm{err}|\le SE+o(kE).
\] This follows by summing (C.11) and using \(\sum(1-X_i)=kn+l/2\). At
\(-.05\) it is negative by \(\delta/4<.036\) and \(n=o(1)\). Put
\(P_+=\sum(X_i-1)_+\). From positive and negative deviations bounded by
.08 and .1, the square sum is \(\le .18P_++ .1(kn+l/2)\). On \([0,1]\),
\(\min(a,1-a)\le2a(1-a)\), and above one the excess is \((a-1)(2a-1)\).
Thus \(P_+\le2\delta A_*+22kE\), \(A_*\ge-15kE\), including the
negligible negative part. At \(l=10E\) the bracket is at least \[
 9SE+.9(kn+l/2)-knc+.64\delta A_*-3.96kE-o(kE)>3kE .
\] This dominates the moving barrier. Initial \(X=1-n-l/(2k)\) up to the
extra cut error and the start bounds give strict faces for large \(K_2\)
or, in the intermediate range, large \(K\), including when \(l<0\) since
\(X=b\le S/k+o(1/k)\le1+O(1/k)\) at reset. Restoring injections yields
(C.12) and \(b\ge .799\) on waiting axes. Thus \(S<2k\) and
\(B\ge .79h_t\). Upward envelope jumps relax the faces. For the
unadjusted variables the upper faces hold with the additional error
\(O(e^{-10A})\) and the two lower faces with the same loss, which
accounts for the slack in (C.12).

Positive \(a_j\) below .1 has log growth bounded below by a constant by
(C.12) and \(\delta(1-2a_j)-.051>0\). Hence no return,
\(\int^{\sigma_j} a_j\le C\) and \(a_j(s)\le C\exp(-c_4(t-s))\) for
\(s<t\le\sigma_j\). Limits and integrals are truncated to available
times throughout. Put \[
 R(t)=\exp(2\theta\int_0^t l),\qquad B_g=(\prod b_j)^{1/k},\qquad \nu=1+1/(2k).
\] By subtraction in (C.11), \[
 (\log B_g)'=2(\nu l+n)+O(F),\qquad
 b_j(t)\asymp\frac{R(t)}{R(s)/b_j(s)+\int_s^t R}\quad(t\ge s\ge\sigma_j). \tag{C.13}
\] For the latter integrate the reciprocal of \(b_j/a_j^{1/g}\) whose
log derivative before reciprocation is \(2\theta(l-b_j)+O(F)\), with
total absolute log jumps after the hit \(O(e^{-10A})\). More explicitly,
let \(Y_j=b_j/a_j^{1/g}\) and
\(R_j^*=R\exp(\int O(F)+\text{log jumps of }Y_j)\) from the hit, using
the actual error in the log equation. Then \(R_j^*/Y_j\) is continuous
and has derivative \(2\theta R_j^* a_j^{1/g}\) between jumps. Use
\(.1\le a_j\le2\). Since \(R(t)\le 2R(s)\) forward,
\(b_j(t)\le C/(1+t-\sigma_j)\) after learning and \(b_j(t)\le C b_j(s)\)
for all \(s\le t\) using \(b_j\asymp1\) before learning. The constants
in this comparability are independent of \(K,K_2,\eta\) under the
integral test.

In the large range \(B(t)\le CB_*(t)\) gives from (C.9) \[
 \int F\le CK(1+\eta D)(1.5D+C_0\log D)/D^2+1000K_2D/k
          +O(K'D T_+(1+T_+)/N).
\] The last term is \(O(K'J_*^{-.20})\). Choose \(\eta\) sufficiently
small after fixing \(K\). In the intermediate range the first interval
contributes \(O_K(h/D+s_0h/D^2)\) by the clock limit and forward
comparability. On the other intervals the running minimum is at least a
constant times \(D^2/h^6\), giving \(O_K(D^2/k+s_0h^6/D)=o(1)\). Thus
the integral stop is excluded.

For a nonempty complement subtracting the geometric mean equation
divided by \(\nu\) from \((\log c)'\) gives \(-2(c+n/\nu)+O(F)\). Thus
\(n+c\le C/(1+t)\) and \(\int(n+c)=O(\log k)\). Indeed put
\(\gamma_o=(1+p/(k\nu))/(1+p/k)\) and \(H_o=(B_g/B_g(0))^{1/\nu}\) times
the exponential of the integrated error in this subtraction. Solving the
reciprocal equation gives
\(n+c=H_o/((n(0)+c(0))^{-1}+2\gamma_o\int_0^t H_o)\). Use
\(H_o(t)\le C H_o(s)\) for \(s\le t\) and \(H_o\le C\). For an empty
complement take \(n+c=0\) directly. Now \(b_j\ge c_5 R(t)/(1+t)\) by
(C.13), also before the hit. Taking geometric means and using
\(B_g=R^{\nu/\theta}e^{O(\log k)}\) gives \(R\ge k^{-C}\). As
\(\int l_+\le C\iota\), the definition of \(R\) gives
\(\int |l|\le C\log k\). Consequently \[
 \int (|l|+\max_j(1-X_j)_+)\le C\log k,\qquad
 \int_{\sigma_j}^t |1-a_j|\le C\log k . \tag{C.14}
\] Indeed the deficit satisfies an upper inequality with damping at
least one and forcing \(C(|l|+F)\) by adding (C.11) and using
\(a_j(1-a_j)\ge-CF\), with favourable jumps. Integrate the common
exponential convolution to bound the maximum. For the last estimate
integrate the axis log equation with bounded endpoints and jumps,
\(\int_{\sigma_j}^t b_j=O(\log k)\) by (C.13), and \((a_j-1)_+\le CF\).
Integrating the complement log equation gives the asserted lower bound
on \(c\) or \(n\), and (C.13) gives that on \(b_j\). No inverse of a
line mass before learning is used. Also for \(t\le\sigma_j\) \[
 |1-b_j(t)|\le C[\omega_0 e^{-t}+\int_0^t e^{-(t-s)}(|l|+F)(s)\,ds+a_j(t)] \tag{C.15}
\] by \((b_j-1)'=-2b_j(b_j-1)+2b_j(l-a_j+f_j)\) with \(2b_j>1\) and the
backward exponential estimate on \(a_j\). Its integral is \(O(\log k)\).

Here \(\omega_0=k^{-1/4}\) in the large range and \(\omega_0=q_0\) in
the intermediate range.

Also \(n+c=O(\omega_0)\) throughout by its log upper bound. In the
intermediate range \(\int n=O(q_0 W_0)=o(1)\). When \(p=0\) the
complement estimates are vacuous.

\paragraph{Background support}

\textbf{Lemma 5 (support and errors).} Under the tests in the first
interval, and on subsequent intervals given \(B(t_L)\asymp N\),
\(L_v(t_L)\gtrsim N\) if a crossing started the next interval, one has
\(L_v\gtrsim W\) and strict improvement of the moment and coordinate
error tests. In the intermediate range, when interval 2 occurs assume
also (C.40) up to \(t_L\). Throughout the intermediate learning
intervals at least \(\gamma k/h\) indices have \(b_i\gtrsim1/W_0\).
Background densities stay between \(M^{-C}\) and \(M^C\).

\textbf{Proof in the large range.} After the crossing,
\(R(t_L)/R(t)=O(1)\) over the allowed interval. Indeed \(B(t_L)\le C N\)
implies \(b_j(t_L)\le D^{-4}\) except on \(O(N D^4)\) axes. On those
small coordinates learning has already occurred, and (C.13) gives
\(b_j(t_L)/b_j(t)\le C R(t_L)/R(t)\) since \(T_+D^{-4}=o(1)\). On the
others there is at most an extra factor \(C(1+T_+)\) using (C.13) from
the hit if necessary. Since \((1+T_+)^{O(N D^4/k)}=1+o(1)\), the
geometric mean ratio is at most \(C R(t_L)/R(t)\) but is comparable to
\((R(t_L)/R(t))^{\nu/\theta}\) by (C.13), since \(n\le Ck^{-1/4}\). It
follows that every \(b_j(t)\) is at least \(c_6 b_j(t_L)/(1+T_+)\).

Thus \(\sum b_j q_j^2\ge c_7 W\) throughout, using (C.10) in the first
interval and the crossing hypothesis thereafter. Integration of
(C.3),(C.11),(C.5) shows \[
 z_j^2\asymp b_j q_j^2,\qquad z_h^2\asymp c q_h^2\quad(h>k) \tag{C.16}
\] on the background. Hence \(Q\le C(\eta D+1)/W\) for all squares since
\(c\le Ck^{-1/4}\). The density \(r\) is between \(c_7 W/C\) and \(d^C\)
by (C.16). Each mixed fourth moment in (C.4) is the original label
integral of \(z_i^2 z_j^2/r\), hence at most \(C/W\) by the Gaussian
fourth moments. Thus \[
 |V_j/u_j|+|V|+|u\cdot\nabla V|+|f_j|+|f_o|\le C/W . \tag{C.17}
\] For the averages in (C.3) the single-coordinate term follows from
(C.16) after dividing by \(b_j\). Indeed the averaging density is at
most \(Cq_j^2\) even off the span, where the normalizing moment is
\(c\). For the common teacher term bound \(\sum u_i^4\) by
\(C\sum b_i^2 q_i^4/W^2\) before crossing and use Gaussian sixth moments
with the weighting coordinate. After crossing use instead
\(\sum u_i^4\le C\sum b_i^2 q_i^4/(\sum b_i q_i^2)^2\) and \(B\le C N\).
To obtain \(C/W\) also then, split at \(\sum b_i q_i^2=B/2\). Above it
the bound is \(C/B\). Below it Cauchy-Schwarz and the weighted Gaussian
lower tail \(e^{-c_8 B}\) suffice using \(\sum u_i^4\le1\) and
\(B\gtrsim W\) (from the moment comparison at crossing). The tail
follows by applying
\(e^{\lambda B/2}\prod_i(1+2\lambda b_i)^{-1/2}\le e^{-c_8B}\) with
small fixed \(\lambda>0\) and \(b_i\le2\). This integrates over the
original Gaussian law for each weight vector. It requires no
independence between sample weights and a sampled row.

All sign errors \(CS e^{-c_1/Q}\) are negligible since \(W/D\gg D\).
Thus the individual errors are at most \(C(\eta D+1)/W\), strictly
closing the tests with \(K\) large in terms of \(c_3\), then \(K'\)
large. Constants can use the fixed integral test. The same estimates
initialize these tests directly from (C.5). In particular \[
 \int_{\rm before\ crossing} W^{-1}\le C/D,\qquad
 \int_{\rm after} D/W=o(1). \tag{C.18}
\]

\textbf{Proof in the intermediate range.} For a fixed endpoint \(t\) set
\(r_s=R(s)/R(t)\), \(u_s=\int_s^t r_v\,dv\). The reciprocal formula
gives

\(b_i(s)/b_i(t)\le C(r_s+b_i(s)u_s)\le C'(r_s+u_s)\) and by absorption
\(\le C' r_s\) if \(u_s b_i(t)\) is at most a sufficiently small fixed
\(c_{16}\). If the hit intervenes, start there and use
\(r_{\sigma_i}\le2r_s\), \(u_{\sigma_i}\le u_s\) and
\(b_i(s)\asymp b_i(\sigma_i)\). If no hit yet, \(r_s\ge1/2\) suffices.
On a backwards interval \(r_s\le M_b\) we have \(u_s\le C_{17}M_b W_0\).
Suppose fewer than \(\gamma k/h\) indices have
\(b_i(t)\ge c_{16}/(2C_{17}M_b W_0)\). Take geometric means, applying
the improved bound on the others, to get \[
 r_s^{\nu/\theta}\le C r_s(1+2C_{17}M_b W_0)^{\gamma/h}\le C' r_s .
\] The last constant is independent of fixed \(M_b\) eventually since
\(W_0\le k\). Here we used (C.13) and \(\int n=o(1)\) to evaluate the
geometric mean. Choose \(M_b\) above the implied bound and extend to
zero. A small index then has \(b_i(0)\lesssim M_b b_i(t)=O(1/W_0)\),
impossible. Thus \(B\gtrsim k/(W_0 h)\), and the subset cut gives
\(L_v\gtrsim k/(W_0 h^3)\gtrsim D^2/h^5\). This suffices on interval 3.

For interval 2, (C.40) implies \(t_L\ge D/h^5\), since otherwise
\(k\le2N+O(D^3/h^4)=O(k/h^2)\). At \(t_L-D/h^5\) at most \(O(k/h^2)\)
axes were waiting. All others have \(b_i(t_L)\le C h^5/D\) by (C.13).
For \(s=t_L\le t\le s+D/h^6\), forward comparability gives
\(\int_s^t R\le2(t-s)R(s)\). Formula (C.13) thus gives
\(b_i(s)/b_i(t)\le C R(s)/R(t)\) on these older axes since
\((t-s)b_i(s)=O(1/h)\). The rest cost at most an extra factor
\(C(1+t-s)\), starting at an intervening hit if necessary. The geometric
mean is comparable to \((R(s)/R(t))^{\nu/\theta}\), yet at most \[
 C(R(s)/R(t))(1+D/h^6)^{O(1/h^2)}.
\] Consequently \(R(s)/R(t)=O(1)\) and \(L_v(t)\gtrsim N/(1+D/h^6)\).

To verify the error tests, background coordinate comparison gives \[z_i^2(t)=z_i^2(0)(b_i(t)/b_i(0))e^{O(\int F)},\] and likewise with
\(n\) on the complement, directly by (C.3),(C.11). At zero the absolute
teacher coordinates of the direction are comparable to \(|v_i^0|\) by
the diffuse start, with no additive error for continuum labels. Relative
to the starting density, the squared teacher norm is at least a constant
times \(L_v/k\), and each teacher numerator is at most \(Cs_0/k\). Thus
the teacher squares on the transported support are \(\le C s_0/W\), and
mass densities are \(k^{\pm C}\). This strictly closes the errors by
(C.4) and (C.3), since the individual teacher terms cost \(C s_0/W\),
the complement derivative quotient costs \(C Q c\) plus the sign error,
and \(W/s_0\gg h\).

\paragraph{Sampling and real row errors}

\textbf{Lemma 6 (uniform comparison).} Except with probability \(o(1)\)
the background sampling error in output norm is at most \(e^{-D/5}\) on
every stopped history with the bounds of Lemmas 4 and 5, including
continuations satisfying the deterministic bounds of Lemma 17. On the
learning intervals, under the two mass budgets, the tests on \(J_0\),
field and individual distances improve strictly. In fact
\(J_0\le M^C e^{-6A}\).

\textbf{Proof.} On background segments at relative distance at most
\(M^{-10}\) the upper Hessian of the negative row potential is bounded
by \[
 G_0=C(|l|+\max(1-X_j)_++F),\qquad \int G_0\le C\log M .
\] Indeed the quadratic part is exact, the complement quadratic has
favourable sign, the higher teacher terms in the radial and tangential
blocks cost \(O(Q)\) by \(H''(x)=O(x^2)\) at small \(x\),
\(\sum u_i^4\le C Q\) and \(\| (H'(u_i))_{i\le k}\|\le C Q\) on these
segments (enlarge the support bound by a fixed factor), and (C.4) and
Lemma 5 control the remaining blocks after dropping the negative
projected ambient Hessian of \(V\). Background masses are between
\(M^{-C}\) and \(M^C\) by Lemma 5. For the continuation we use the
global bound Appendix B (B.8) including the complement term \(c\).

Consider for each order a deterministic family of forced backgrounds
with those bounds. Allow all forcing paths of line masses with
polynomially bounded total variation, duration at most \(2k^{100}\), and
all endpoints. Require the density and curvature bounds just described
with fixed constants, including the global bound on the continuation.
These conditions involve only deterministic paths. Equation (C.11), the
jump budget and the duration bound give polynomial variation for our
paths. The density and kernel bounds give polynomial speeds of the
transported labels. All these polynomials are in \(M\). Use zero
contributions on exclusions. In the intermediate range multiply by the
independent \(U_0^{\rm rad}\) truncated at two, causing bias at most
\(k^Ce^{-\kappa d}\) and no sample truncations on the event of Lemma 3.
The bounded differences argument at a fixed path and endpoint at
tolerance \(e^{-D/5}/4\) gives a negative log failure probability of at
least \(e^{.6D}/M^C\).

For two such histories on the same order let \(J_F\) be the \(L^2\)
distance of continuum rows on the common retained labels and
\(v=\int\sum|\Delta a_j|\) on the common time interval. We have \[
 (J_F^2)'/2\le G_0 J_F^2+C(\sqrt k J_F^3+J_F^4)
                  +C\sqrt k J_F\sum|\Delta a_j|.
\] Here \(G_0\) includes the global upper Hessian bound on the
continuation. Indeed apply the square calculation of Appendix B (B.7) to
the background alone. The remainder in Appendix A (A.16) integrates by
Hölder to \(C(k^{1/4}J_F^{3/2}+J_F^2)\) and the external line output
difference has norm at most \(C\sum|\Delta a_j|\). Pair the latter
separately with the linearized output of norm at most \(C\sqrt k J_F\).

Stop at \(J_F=M^{-110}\) or individual relative error \(M^{-110}\)
throughout this interpolation. After division by \(J_F\) the extra
linear coefficient is at most \(C(\sqrt k\,M^{-110}+M^{-220})\), with
integral \(o(1)\) even over \(2k^{100}\). Regularizing the norm at zero
and integrating gives \(J_F\le M^C v\). Individual absolute error has
upper derivative at most \(G_0\) times itself plus
\(M^C(J_F+\sum|\Delta a_j|)\) by the field derivative bound. The lower
density bound converts it to relative error \(\le M^C v\). For
\(v\le M^C e^{-.3D}\) both tests strictly improve.

Mesh the endpoint, times and forcing values at \(\Delta=e^{-.3D}\) and
choose one deterministic representative from each occupied cell. On
common full cells the integrated distance to step values is at most
\(\Delta\) times total variation plus rounding error \(O(k\,t\Delta)\).
The last partial interval costs \(M^C\Delta\) by bounded forcing and
background speeds. Consequently the interpolation error of both
empirical and mean outputs is \(\le M^C\Delta=o(e^{-D/5})\). The log
number of choices is at most \(\log(k!)+M^C e^{.3D}\) including all
orders, endpoints and grid values. This is \(o(e^{.6D}/M^C)\) for
sufficiently large fixed \(P\). The union proves simultaneous sampling
discrepancy \(\le e^{-D/5}\). Restricting the deterministic family by
the displayed pathwise bounds is legitimate since those bounds were
proved up to each stopped endpoint, independently of this concentration
conclusion.

For the actual sample use the comparison row \(\sqrt r\,e\) on each
assigned axis, with \(e\) the chosen signed teacher and \(r\) the real
row mass. The missing mass \(M_u\) contributes at most \(CM_u\) to
output, and the derivative estimate gives field error
\(\le C(\sqrt k J_0+M_u+e^{-D/5})\). For an assigned row differentiate
\(r|u-e|^2/2\). Per \(r|u-e|^2\) the reference radial term is
\(l+1-X_j+\delta(1-a_j)+O(F+M e^{-A/2})\). The angular term is at most
\[
 X_j-1+\max_i(1-X_i)_+-b_*(1-a_j)+O(F+M e^{-A/2}).
\] Indeed the quadratic tangent linearization subtracts the transverse
quadratic coefficient from the pole coefficient, \(H'(1)=b_*\), the
ambient \(-V\) Hessian is favourable and the remaining scalar is
\(O(F)\). Appendix A (A.4) and the regularity argument following it
bound the error of linearizing by \(O(k|u-e|)\) after division. Their
sum is bounded by \(C(G_0+M e^{-A/2})\) since \(b_*>\delta\), and the
angular term alone has this bound by \(X_j-1\le\delta(1-a_j)+CF\).

Let \(P_{u^\perp}\) denote orthogonal projection onto the tangent space.
The angular perturbation pairs the negative output error with
\(rD\psi_u[P_{u^\perp}(u-e)]\). Its difference from \(r(\psi_u-\psi_e)\)
has norm \(O(r|u-e|^{3/2})\) by the wedge remainder Appendix A (A.16)
applied to a unit row, with the radial derivative removed and the
\(O(|u-e|^2)\) normal component. Summing costs \(\le Ck^{1/4}J_0^{3/2}\)
by Hölder. Let \(D_1\) be the sum of these angular derivatives with
weights \(r\) and the background derivative applied to the row
differences. The negative pairing is at most \[
 -\|D_1\|^2+C\|D_1\|(k^{1/4}J_0^{3/2}+J_0^2+M_u+e^{-D/5})
\] by the background remainder and the angular estimate together.
Complete this square. The radial perturbation is bounded by the field
error times \(CJ_0^2\), absorbed by the same terms. Hence \[
 (J_0^2)'\le C(G_0+M e^{-A/2})J_0^2+
 C(e^{-2D/5}+M_u^2+\sqrt k J_0^3+J_0^4).
\] Assignments add at most \(e^{-2A}\) times injected mass to squared
distance. At the provisional \(J_0=e^{-3A}\) and background relative
\(e^{-A}\) stops, nonlinear coefficients have negligible integral.
Initial error \(\le e^{-12A}\) by Lemma 2 or 3 and total jump addition
\(\le e^{-12A}\) yield \(J_0\le M^C e^{-6A}\), field error
\(\le e^{-5A}\). For individual angles integrate the angular bound with
that forcing from initial distance \(e^{-A}\), obtaining
\(\le M^C e^{-A}<e^{-A/2}\). For individual background errors multiply
rows by \(\sqrt m\) before using the absolute comparison, with radii
bounded above and below by powers of \(M\) thanks to Lemma 5 and, in the
intermediate range, \(U_0^{\rm rad}\in[1/2,2]\). Division back gives
relative error \(\le M^C(e^{-12A}+e^{-5A})\). This proves all distance
improvements assuming only the two mass budgets on the stopped interval.

\paragraph{Angular coordinates}

\textbf{Lemma 7 (lift).} On a stopped learning interval with the support
bounds of Lemma 5, the following lift of every real tail direction
satisfies (C.19), with \(Z^2\gtrsim W\) until cutoff. After cutoff every
teacher coordinate whose lift modulus was at most \(M\) at cutoff has
direction square at most \(M^{-20}\).

\textbf{Proof.} Write \(d_i=b_i\) on teachers and \(d_i=c\) off the span
in the large range. In the intermediate range use
\(d_i=c_i=b_i(t)/b_i(0)\) on teachers and \(d_i=c_o=n(t)/n(0)\) on the
complement, treating the latter as one vector block. All factors lie
between \(M^{-C}\) and \(M^C\) by Lemma 4. Set \[
 u_i=\sqrt{d_i}y_i/Z,\qquad Z^2=\sum_{\rm all} d_i|y_i|^2 .
\] In the large range take \(Z(0)\) equal to the deterministic unscaled
test norm of (C.5), giving \(y_i(0)=q_i(1+O(k^{-1/2}))+O(e^{-3A})\). In
the intermediate range take \(y(0)=\sqrt k\,w\). The reference angular
velocity before tangent projection has diagonal rates
\(1-X_i+(1-a_i)G(u_i)-V_i/u_i\) with the first two terms replaced by
\(-c\) off the span. Choose \(Z'/Z\) equal to \(l\) plus the scalar
removed in the projection. Subtract \(d_i'/(2d_i)\) using (C.11). Thus
\[
 y_j'=[(1-a_j)G(u_j)-V_j/u_j-f_j]y_j+\zeta_j,\qquad
 |\zeta|\le M^C e^{-2A}|y|, \tag{C.19}
\] with the first term omitted in the complement. The quotient there in
the vector convention is the scalar multiplying \(u_o\) in the
derivative of \(V\). The tangent field perturbation is multiplied by
\(Z/\sqrt{d_i}\), giving the asserted norm bound.

Until \(|y|=M^{L_{\rm cut}}\), additive errors are at most
\(e^{-1.8A}\). Upper comparisons may add \(e^{-A}\) to absolute
coordinates and absorb the forcing as a negligible linear rate. By
(C.12), (C.4) and Lemma 5 the diagonal rates are bounded below by
\(-CF\). Integration gives \(|y_i|\ge \kappa |y_i(0)|-e^{-A}\), with
factor \(1-o(1)\) in the intermediate range. The weighted norm triangle
inequality, Lemmas 2 and 3 and \(L_v\gtrsim W\) give the lower bound on
\(Z^2\).

After cutoff normalize by \(|y|\). The common subtraction can increase
the log rate by at most \(CF+M^C e^{-2A}\). For a normalized coordinate
\(\widehat y_i=y_i/|y|\) the modulus satisfies \[
 (|\widehat y_i|)'\le (CF+M^Ce^{-2A})|\widehat y_i|+M^{C_1}|\widehat y_i|^3+M^C e^{-2A}
\] since \(u_i^2\le M^{C_1}|\widehat y_i|^2\) with a fixed \(C_1\) from
the moment bounds. A complement block needs only the linear and forcing
terms. Start at most at \(M^{1-L_{\rm cut}}\) and stop at a large fixed
multiple of \(M^{1-L_{\rm cut}}+e^{-A}\). The linear integral is bounded
and the nonlinear coefficient integrates to at most
\(C M^{C_1+2}(M^{1-L_{\rm cut}}+e^{-A})^2=o(1)\) over the learning
intervals. Taking \(L_{\rm cut}>C_1+200\) excludes the stop and gives
the claimed direction bound. When only one coordinate can exceed \(M\)
at cutoff it must already be in its cap, by summing the remaining
squares.

\subsection{Learning in the large range}

\textbf{Lemma 8 (large range tail).} Under the stopped bounds and the
hypotheses of Lemma 5, with probability \(1-o(1)\) only a coordinate
with \(s_j>.95D\) can reach a cap. Such a coordinate is unique on its
row. A cap before learning implies learning within \(C_4D\) if that
duration is available. Both mass budgets improve strictly.

\textbf{Proof.} By (C.17) and (C.18) the lift lower bound before
crossing improves to \(|y_i|\ge(1-O(1/D))|q_i|-e^{-A}\). Indeed \[
 \int (a_j-1)_+\le C\int(l_++|\epsilon^a_j|)+O(e^{-9A}).
\] This follows by integrating the positive part inequality
\((a_j-1)'\le-2g(a_j-1)+C(l_++|\epsilon^a_j|)\) on \(a_j>1\) and adding
the jumps. For the sharper factor we need \(\int l_+=O(1/D)\) before
crossing. Apply the barrier proof of Lemma 4 with envelope
\(K_3/B_*+K_2(D/k)e^{-.001t}\) before crossing, since only
\textbf{averaged} errors and axis errors occur there, bounded by (C.17).
This smaller envelope has the same downward speed bound, dominates the
initial errors and is at least a constant times \(1/k\). Its integral is
\(O(1/D)\). Thus the lower factor holds even on learned axes.

Put \[
 E_0=3k/(2D)-C_E k\log D/D^2
\] with a sufficiently large fixed \(C_E\). Through \(E_0+k/D^2\) the
number learned is at most \(kD^{-50}\). We give the bootstrap, including
the estimates for tail rows. Stop at \(kD^{-50}\) axes having reached
\(d^{-20}\). Each such event requires an earlier cap \(u_j^2\ge .9\).
Before this count, (C.15) and (C.12) give
\(b_i=1+O(k^{-1/4}+D^{-50}+D/k)\) on the remaining axes. Indeed the
spread there is \(O(d^{-20}+1/k)\) by subtracting the log equations with
damping, using (C.17), and their mean follows from \(S=k-l/2\). Here
\(W\asymp k\). Thus \(Z^2\ge k(1-C/D)\) by the preceding lower
comparison, the sample norm and the maximum square bound, since the
removed initial squares total at most \(4DkD^{-50}\). For
\(Y=|y_j|+e^{-A}\), use \(G(x)=x^2/6+O(x^4)\) and \(b_j\le1+O(F)\) (by
(C.12)'s \(X-\delta a\) barrier). Until \(Y^2=D^4\), \[
 Y'\le (C/k)Y+(1+C/D)Y^3/(6k).
\] Consequently reaching that level requires \(t\ge 3k/q_j^2-O(k/D^2)\)
for \(q_j^2\gtrsim D\) by integrating
\((3/Y^2)'\ge-(2C/k)(3/Y^2)-(1+C/D)/k\) with factor \(e^{2Ct/k}\).
Smaller initial values can be compared from above at a fixed small
multiple of \(D\) in square. There can be no earlier cap with smaller
\(Y\), and hence any axis reaching \(d^{-20}\) must have
\(M_j\ge D+\kappa C_E\log D\). The expected number is
\(O(kD^{-\kappa C_E})\), so for \(\kappa C_E>51\) Markov strictly closes
the count with probability \(1-o(1)\). The same scalar comparison gives
\[
 |y_i|\le C(|q_i|+e^{-A})\quad(q_i^2\le1.9D)
                                                                         \tag{C.20}
\] through \(E_0\) up to the lift cutoff. For these initial squares the
relative reciprocal remaining is at least \(1-1.9/2-o(1)\), by the
integrating factor. The possible large coordinate is unique. The
complement coordinates have the same bound. At cutoff all these small
coordinates are negligible by Lemma 7. Thus any cap requires the
indicated level crossing before cutoff, including on the short extension
to \(E_0+k/D^2\), where the count test still gives \(W\asymp k\). This
verifies the count argument also for simultaneous events. Under this
count estimate the integral in (C.9) at the end of the extension is
\(1.5D-C_E\log D+1+o(1)\), so neither the time limit nor the crossing
can precede the extension on an otherwise admissible history.

After \(E_0\) up to crossing, \[
 \int dt/W=O(\log D/D^2). \tag{C.21}
\] Indeed \(B\le k+O(1)\) and subtraction of \(D^2 E_0/(k+O(1))\) from
the integral limit in (C.9) leaves \(O(\log D)\). Thus (C.20) persists
with a larger constant by the upper cubic coefficient \(C/W\),
(C.17),(C.18), also after crossing since \(D\int_{\rm after}dt/W=o(1)\).
All teacher coordinates except possibly the unique one with \(s_j>.95D\)
have square \(\le CD/W\) up to cutoff and negligible square after it. In
particular only that coordinate can cause assignment. For a row with
such a coordinate \(j\), the \textbf{other} teacher squares at
initialization are \(\le .2D\) in \(q\) units by item 1.

Up to the earlier of \(\sigma_j\) and the first cap of this row at its
possible leader \(j\) we have \[
 \int u_j^2\,dt\le C\log d . \tag{C.22}
\] For the possible leader use (C.19), \(1-a_j\ge .9\),
\(G(x)\ge x^2/6\), and the polynomial upper and lower bounds before
cutoff. More explicitly \((\log|y_j|)'\ge.9u_j^2/6-C/W-d^Ce^{-2A}\),
since \(|y_j|\gtrsim\sqrt D\). From cap entry until learning there is
exponential angular contraction to \(O(d^Ce^{-2A})\). Indeed the
advantage in the diagonal log rates over each transverse coordinate is
at least \[
 .9G(\sqrt{.9})-.1(\pi/2-1)-.101-.1\delta-o(1)>.05
\] by (C.12),(C.17), monotonicity of \(G\) from its series, and
\(c\ge0\). For the numerical margin use
\(G(x)\ge x^2/6+3x^4/40+5x^6/112+35x^8/1152\) at \(x=\sqrt{.9}\). In
fact the ratio of transverse norm to leader modulus has upper derivative
at most \(-.05\) times itself plus \(Ce^{-2A}\). This keeps the cap
invariant until learning and gives bounded integral of the angular
distance. Assignment follows in \(C A\) time unless learning occurs
first. Before the cap or learning the log mass change is \(O(\log d)\)
in absolute value. For the upper bound use (C.14),(C.22) and
\(\sum u_i^4\le u_j^4+CD/W\) in the potential. For the lower bound one
must also account for \(X_i>1\). Direct subtraction using (C.19) gives
\[
 (\log(\sqrt r/Z))'=\sum_i(1-a_i)[2H(u_i)-u_i H'(u_i)]+O(1/W+d^C e^{-2A})
\] (the \(f_i\) terms cancel against the moment derivatives). Use
(C.22),(C.18) and polynomial bounds on \(Z\). Here \(r\) includes the
sample factor \(1/m\). For rows with no such large coordinate only the
upper bound is needed. From cap entry until learning the log mass gain
over length \(v\) is at least \(4H(1)v-O(\log d)\) by (C.14), (C.15),
\(\int^{\sigma_j}a_j\le C\), (C.17) and the integrable angular distance
to the axis. The angular gradient is bounded by a constant by the
quadratic coefficients, the series bounds and (C.17). The exact
reference pole rate is \(2(l+1-X_j+\delta(1-a_j)-2V(e_j))\). Therefore
\[
 \text{cap before learning at }s\quad\Longrightarrow\quad
 \sigma_j\le s+C_4D \tag{C.23}
\] if that much time is available, since the starting mass is at least
\(d^{-C}/m\) by (C.5), and by then the assigned mass would exceed two
for sufficiently large \(C_4\). Conversely each hit requires a preceding
cap. This argument also applies if another row learns the axis first.

Up to assignment or the endpoint each row has log mass gain at most
\(C\log d+C A\). Indeed once its unique possible large coordinate has
learned, its contribution costs \(O(\log d)\) by (C.14), and time in the
cap before assignment and learning costs \(O(A)\) by contraction. The
diffuse terms cost \(O(1)\) by (C.18). Thus the sum over the tail at the
respective times is at most \(d^C e^{-.7\eta D+CA}\) by Lemma 2 and the
count. Choose \(\alpha\) with \((C+12)\alpha<.3\eta\) and then take
\(P\) large. This sum is less than \(e^{-10A}\) and includes both
budgets. The argument uses left limits at prospective jumps, so covers
simultaneous assignments. These estimates, like the comparison, are
conditional only on the stops still in force.

\paragraph{Accuracy of the common clock}

\textbf{Lemma 9 (large range timing).} Under the stopped bounds through
the first interval and the events of Lemmas 1, 2 and 8, the clock
defined below satisfies (C.26) and the winner inequality following it,
for each of the two choices in (C.2).

\textbf{Proof.} We need more precision than a first-order arrival-time
approximation. We describe the common correction explicitly. Only rows
with \(s_j>.95D\) need be timed, and only up to the first cap on the
axis by any row. Write \[
 P_j=3D^2/y_j^2 .
\] On this interval \(P_j=O(D)\) and no lift cutoff has occurred. The
early part of the proof needs the following symmetry observation.

\textbf{Early symmetry.} Let \(\mathcal I\) denote the teacher indices
which have not reached \(d^{-20}\) through \(E_0\) (use the current
endpoint if earlier). Up to \(E_0\), the \(f_i\) on this set agree to
\(O(D^{-10}/k)\), and for some scalar \(v(t)=O(1/k)\), \[
 V_i(u)/u_i=v(t)+O\left(k^{-1}\left[D^{-10}+u_i^2+\sum_{h\notin \mathcal I}u_h^2\right]\right)
 \quad(i\in \mathcal I). \tag{C.24}
\] The final sum includes the complement. We prove it to specify the
precision needed from symmetry despite the order-dependent cut.

For any transposition of two such indices match each background label to
its transposed label if both pass the extra prefix cut. Unmatched
probability is \(\le 2e^{-c_2N}\) and the initial paths before the cut
agree exactly under the transposition. Denote by \(e(t)\) the supremum
of absolute log ratios of corresponding absolute \textbf{unnormalized}
coordinates of matched rows, omitting coincident zeros. Work up to
\(e=1\) and use the integrated log equations, also on the closure by
continuity. Then matched masses and absolute direction coordinates
differ relatively by \(O(e)\). On this early interval \(Q\le CD/k\). The
sign pairing proof of (C.4), expanded one term further, gives for every
coordinate \[
 V_i/u_i=\tfrac12\sum_{h\ne i} u_h^2 \int w_i^2w_h^2\,d\mu_{\rm bg}
       +\tfrac16 u_i^2\int w_i^4\,d\mu_{\rm bg}+O(D^2/k^2). \tag{C.25}
\] Indeed the derivative remainder in the pairing is bounded by
\(Cw_i^2(|s|^4+|u_iw_i|^4)\) for signed remaining sum \(s\) in the
small-argument region, and \(\mathbb E s^4\le3Q^2\). The exceptional
sign cost is negligible. Thus the paired quotients on corresponding
tests differ by \(O(e/k+D^2/k^2)\), since each fourth moment is
\(O(1/k)\) and unmatched contributions are negligible. The same holds
for \(V\) by integrating along rays. In extending the paired quotient to
a test \(r u\) with \(0<r<1\), the exceptional bound is still uniform.
For \(r\ge 1/2\) use
\(|\arcsin(r x)-\arcsin(r y)|\le |\arcsin x-\arcsin y|\) and the sphere
reflection bound, and for \(r<1/2\) use the bounded second derivative
directly.

The remaining terms of (C.3) differ by \(O((D/k)e+D^2/k^2)\) using the
series at small coordinates, including the axis forcing differences
\(\le d^{-20}\). The normalized averaging weights on matched labels
change relatively by \(O(e)\) up to a negligible normalization error
from the discarded part. Averaging with squared coordinate weights gives
the same bound on differences of corresponding \(f_i\), using (C.16),
polynomial lower moments and \(|R_i|\le CD/k\). For the two interchanged
moments, subtract their log equations. The damping from \(b_i-b_j\) is
at least a constant times the log difference since both are near one.
Hence the integral of \(|b_i-b_j|\) up to \(t\) is bounded by the
negligible initial discrepancy plus \(C\int_0^t ((D/k)e+D^2/k^2)\).
Inserting this in (C.3) gives the same bound on \(e(t)\). Gronwall over
\(O(k/D)\) gives \(e=O(D/k)\), closing the test. This proves the
assertion on \(f_i\) and shows all off-diagonal fourth moments within
\(\mathcal I\) agree up to \(O(D^2/k^2)\) by at most two transpositions.
Taking \(v\) to be half one such moment proves (C.24).

Let \(x(0)=0\) and \[
 x'=D^2/(B\mu(x)).
\] Thus \(x=D^2\int dt/B+O(1)\) through (C.9) by integrating \(\mu(x)\),
since \(\mu=1+O(1/D)\) up to \(2D\), and \(x(E_0)=1.5D-C_E\log D+O(1)\)
since \(B=k(1+O(k^{-1/4}+D^{-50}))\) there. Consider a stopped endpoint
before or at crossing, with \(h_s\ge n_*\) up to its left limit, using
either pair of parameters in (C.2). Except for at most \(r_*\) rows, the
following estimates apply simultaneously at all available times. For a
row with \(s_j>.95D\) time it until the \textbf{first cap by anyone on
axis \(j\)}. Then \(a_j=0\) up to the timing endpoint. At a first cap by
this row, \[
 |\xi(q_j)-x(t)|\le \Delta,\qquad
 \Delta=
 \begin{cases}
 D^{-1.94}&(n_*=N_1),\\
 J_*^{-1.08}&(n_*=N).
 \end{cases} \tag{C.26}
\] At any timed point the column winner satisfies
\(\xi_j\ge x(t)-\Delta\). In fact, for that winner the scaled reciprocal
\(3D^2/\widetilde y_j^2\) defined below differs from \(\xi_j-x(t)\) by
at most \(\Delta\). The estimates prior to \(E_0\) hold for \textbf{all}
timed rows.

Here are details. On the early part use
\(\widetilde y=y\exp(\int(v+f_i))\) with any one \(i\in \mathcal I\) and
the scalar from (C.24), freezing the multiplier at \(E_0\). Write
\(\widetilde Z\) for the similarly rescaled norm and \[
 x_{\rm row}(t)=\int_0^t D^2/\widetilde Z^2\,ds
\] for the individual row clock. The common multiplier is \(1+O(1/D)\)
by (C.17) and (C.24). One can always take the set in (C.24) through the
earlier of \(E_0\) and the timing endpoint, so it includes \(j\). The
choice of representative scalar affects no estimates. On this early part
\(x_{\rm row}\le1.6D\) by the sharp lower bound for \(Z^2\) used at
\(E_0\). For \(i\ne j\) in \(\mathcal I\), (C.20),(C.24) imply \[
 \widetilde y_i^2=\phi_{x_{\rm row}}(q_i)+O(D^{-7}(1+q_i^2)). \tag{C.27}
\] Indeed in (C.19) after rescaling, the cubic log rate is
\(\widetilde y_i^2 x_{\rm row}'/(6D^2)\) up to a relative \(O(D^{-9})\)
since \(b_i=1+O(D^{-10})\), \(a_i\le d^{-20}\) and \(u_i^2=O(D/k)\). The
remaining linear error has integral \(O(D^{-10})\) by (C.24), since the
excluded mass in direction squares is \(O(D^{-49}+D k^{-1/4})\) by
(C.20), and the complement estimate \(c\sum q_h^2\le4Dkn\). With initial
value \(q_i\) the explicit cubic solution has square
\(\phi_{x_{\rm row}}(q_i)\) since \(q_i^2\le.2D\) for every other
teacher. Its denominator is bounded away from zero. Integration or
scalar stability with integrated Lipschitz bound \(O(Dt/k)\) proves
(C.27), including small coordinates.

For the leader, differentiate \(3D^2/\widetilde y_j^2\) instead. Its
derivative is \(-x_{\rm row}'\) with integrated error \(O(D^{-7})\),
since the extra relative \(O(u_j^2)\) in \(6G(u_j)/u_j^2\) and the
diagonal term of (C.24) cost at most \(C(D^2/k+D/k)\int u_j^2\) by
(C.22).

By Lemma 1, item 3 at \(j_0=k\), (C.27), the tiny excluded fraction, and
\(b_i=1+O(D^{-10})\) on \(\mathcal I\), we have \[
 \left|\widetilde Z^2(1-u_j^2)/B-\mu(x_{\rm row})\right|\le C D^{-6}.
\] The omission of \(j\) costs at most \(CD/k\) in the Gaussian sum.
Comparing the clock derivatives using
\(1/\widetilde Z^2=(1-u_j^2)/[\widetilde Z^2(1-u_j^2)]\) and
\(|\mu'|\le C/D^2\), Gronwall in the measure \(D^2dt/B\) gives
\(|x_{\rm row}-x|\le C D^{-5}\) by (C.22). The initial scaled reciprocal
differs from \(\xi(q_j)\) by \(O(D k^{-1/2})\) by (C.5). At a cap the
remaining reciprocal is \(O(D^2/k)\). This proves the early assertions.
In particular at \(E_0\) each still timed winner has remaining
reciprocal \(O(\log D)\) by item 1.

On the later part (C.21) and (C.10) imply
\(x_{\rm row}-x_{\rm row}(E_0)=O(\log D)\) and \(x_{\rm row}\le 2D\).
For \(i\ne j\) in \(\mathcal I\), the following weaker substitute
follows from (C.27) and (C.19), \[
 |\widetilde y_i^2-\phi_x(q_i)|
 \le C D^{-6}(1+q_i^2)+C(\log D/D^2)(q_i^2+q_i^4). \tag{C.28}
\] Indeed each log rate in absolute value is \(\le C(1+q_i^2)/B\) by
(C.17),(C.20) up to negligible additive errors, and
\(|\partial_x\phi_x|\le Cq_i^4/D^2\). The total \(b\) weight of indices
outside \(\mathcal I\) among teachers is \(\le C D^{-40}B\). Through
\(E_0+k/D^2\) use the early count. Later each of them learned by
\(E_0+C\log d\) by the positive log growth below .1, so (C.13) bounds
their total weight by \(CkD^{-50}D^2/k\) once \(t\ge E_0+k/D^2\). The
complement costs \(\le C D^2/B\) relatively since \(n\le C/(1+t)\).
Therefore, putting \[
 E_{\rm row}(t)=\left|\widetilde Z^2(1-u_j^2)/B-\mu(x)\right|,
\] we have on every timed late interval \[
 E_{\rm row}\le \left|\sum b_i(\phi_x(q_i)-\mu(x))/B\right|
 + C D^2/B+C D^{-5}
 + C(\log D/D^2)\sum b_i(q_i^2+q_i^4)/B . \tag{C.29}
\] All sums here are over teachers. The denominator
\(\widetilde Z^2(1-u_j^2)\) is bounded below by a constant times \(B\)
up to the cap by (C.10). Thus the additional clock discrepancy is at
most \[
 C\int_{E_0}^t E_{\rm row}\,D^2 ds/B+C D^2(\log d)/n_* \tag{C.30}
\] by (C.22), since the leader fraction is at most \(.9\). To bound the
integral, take the right side of (C.29) even for rows no longer timed,
integrate to the common stopped endpoint, and choose the \(r_*\) largest
integrals. By (C.2),(C.21) their mean is at most \[
 C\log D\,\big[\sqrt{D/n_*}+\sqrt{D/r_*}+D^2/n_*+
                 (\log D/D^2)(1+D\sqrt{D/n_*}+D\sqrt{D/r_*})\big].
\] This is \(o(\Delta)\) in both cases. In the second case
\(\sqrt{D/r_*}\le D^{-1/2}J_*^{-.675}\le J_*^{-1.175}\),
\(D^3/N\le J_*^{-1.5}\) and \(\log D\le J_*^{.025}\). In the first case
the deterministic \((\log D)^2/D^2\) term is \(o(D^{-1.94})\). Thus the
same exceptional set works throughout the stopped history.

Finally, on this later interval the derivative of the scaled leader
reciprocal is \(-x_{\rm row}'\) up to integrated error \[
 C D^2(\log d)/n_*+ C(\log D/D^2)\sup 3D^2/\widetilde y_j^2 . \tag{C.31}
\] In fact the leading derivative is \(-b_j x_{\rm row}'6G(u_j)/u_j^2\)
since \(a_j=0\). Use (C.15),(C.22) for \(b_j-1\) and the higher cubic
terms, and (C.17),(C.21) for the linear terms. The supremum is
\(O(\log D)\) for winners, by its initial value at \(E_0\) and Gronwall.
It is also \(O(\log D)\) on any trajectory reaching the cap on this
interval, by integration backwards from a value \(\le C D^2/n_*\) and
the individual clock increment bound. Both errors are \(o(\Delta)\).
This proves (C.26).

\paragraph{From most clocks to every row}

\textbf{Lemma 10 (large range waiting set).} With the hypotheses of
Lemma 9, \(B\asymp h_t\) and \(L_v\le CB\) for every sample row through
\(t_L\). The lower test (C.10) improves strictly. The crossings of
\(N_1\) and \(N\) occur before (C.9), with relative jumps \(o(1)\), and
(C.36) holds up to the first crossing.

\textbf{Proof.} At every stopped endpoint \(t\) up to and including
crossing use \(n_*=N_1\) if the waiting count through the left limit is
at least \(N_1\), otherwise \(n_*=N\). The set \(U(t)\) is squeezed
between \[
 \{\xi_j>x(t)+C_5\Delta\}\ \subset\ U(t)\ \subset\
 \{\xi_j\ge x(t)-C_5\Delta\} \tag{C.32}
\] up to at most \(2r_*\) arbitrary columns in total. Indeed any learned
axis had a first cap, and (C.26) applies to that row outside the
exceptions, giving \(\xi_j\le\xi(q_j)\le x(t)+\Delta\) by monotonicity
of \(x\). For an axis still waiting take time \(t-C_4 D\) (increase
\(C_4\) slightly). By (C.23) it then had no first cap. Apply the winner
estimate, using the \textbf{same} exceptional set and
\(x(t)-x(t-C_4D)\le C D^3/n_*=o(\Delta)\). When \(t<C_4D\) the upper
inclusion is automatic. Each exceptional row can serve at only one axis
by item 1. This also handles a cap that has occurred without yet
producing substantial mass.

We spell out the counting consequences. Write \(\lambda_1=D^{-.94}\),
\(\lambda_2=J_*^{-.08}\) as upper bounds for \(J_*\Delta\) in the two
regimes. By (C.1),(C.32) the survival count at \(x(t)\) is
\((1+O(\lambda_i))h_t\) and the ambiguous rank band has length
\(O(\lambda_i h_t)\). In applying this at a jump use the left squeeze as
well, since \(x\) is continuous and the left count is at least \(n_*\).
Indeed the two endpoint survival counts in (C.32) differ by at most
\(C\lambda_i\) times the larger plus \(CD^{1.1}\), and
\(r_*+D^{1.1}=o(\lambda_i n_*)\). This proves also that the count cannot
jump below \((1-o(1))n_*\) from above it. Consequently \(U(t)\) contains
all but \(o(h_t)\) of a prefix of size \((1-o(1))h_t\), and is contained
in a prefix of size \((1+O(\lambda_i))h_t\) plus \(2r_*\) columns. This
statement remains true at either crossing.

For every sampled row, \[
 \left|\sum_{j\in U(t)}(f(q_j)-\mathbb E f)\right|
 \le C h_t[\lambda_i\log D+\sqrt{D/h_t}+D r_*/h_t] \tag{C.33}
\] for \(f=q^2,\phi_x\). Use Lemma 1, item 3 on the prefix and on
removed subsets within the larger prefix, and \(4D\) per arbitrary extra
column up to an absolute factor. The deletion bound follows from
\(z\log(eh_t/z)\le C\lambda_i h_t\log D\) for \(z\le C\lambda_i h_t\).
In particular the last term is \(O(D^{-3})\) or \(O(J_*^{-.15})\).
Retained continuum labels have sum of squares at least \(.7h_t\) on
\(U(t)\) by the extra cut. These estimates concern unweighted sets. We
next control the contribution of the past.

For \(s\le t\) before crossing (including its endpoint), \[
 h_s\le 2h_t+C D^2 J_*(t-s). \tag{C.34}
\] Indeed a fall from \(h_s\) to half that count requires an \(x\)
increment of at least \(c_{10}/J_*\) by (C.1),(C.32), including either
side of the change of regimes. Until then \(x'\le C D^2/h_s\) by
\(B\ge .79h_t\). This proves (C.34). For \(u=D^2\) in the first regime
and \(u=D J_*^{.02}\) in the second, the number learned in the last
\(u\) time is \[
 O((\lambda_i+D^2 J_* u/h_t)h_t).
\] Use (C.32) at both ends, \(x(t)-x((t-u)_+)\le C D^2 u/h_t\) and
(C.1). In the second regime one may apply the weaker pair of (C.2) to
the whole past, so the error count is the same at the two ends. With
weights \(q_j^2\) or \(\phi_x(q_j)\) this bound becomes \[
 O\big((\lambda_i+D^2 J_* u/h_t)h_t\log D + D r_*\big) \tag{C.35}
\] by the rank band and subset argument of (C.33). For older learned
indices, group ages in \([v,2v]\) dyadically from \(u\). By (C.13),
(C.33),(C.34) their total \(b\) weight, also multiplied by any of these
test functions, is bounded after summing by \[
 C\sum_v (h_t+D^2 J_* v)/v\le C(h_t/u+D^2 J_*^2).
\] Here each shell is contained in the waiting set just before its
earliest possible hit, and there are \(O(\log k)\) shells. On \(U(t)\)
the deviations of \(b_j\) from one are bounded by (C.15). Its common
term has integral \(O(\log k)\), and the \(a_j(t)\) term can be
estimated from the past. If \(a_j(t)>d^{-10}\), some first cap has
already occurred. By (C.23) it was within the last \(C_4D\) if still
waiting. Such axes lie in the same band as in (C.35), up to exceptions,
by (C.26) at the first cap and (C.32). This also bounds their count
without weights.

In particular \(D^2J_*^2/N\le J_*^{1/2}/D=o(1)\),
\(D^2J_*u/N\le J_*^{-.48}\) in the second regime, and
\(J_*^{-.08}\log D=o(1)\). The learned weight is therefore \(o(h_t)\),
so \(.79h_t\le B\le3h_t\) and (C.10) holds with a fixed strictly larger
constant than \(c_3\) for all retained and sampled labels by the lower
bound on \(b_j\) in \(U(t)\). All comparability constants used here can
be fixed independently of \(c_3\) for sufficiently large \(d\) because
the shell estimate uses only (C.12),(C.13) and \(B\ge .79h_t\), and all
rank errors are \(o(h_t)\) even with constants depending on \(c_3\).
Thus there is no circular choice of \(K,\eta\). In the first regime we
obtain the stronger estimate for \textbf{every sampled} row \[
 \left|\sum b_j(\phi_x(q_j)-\mu(x))/B\right|
 \le C D^{-.94}\log D+C H_0(t), \tag{C.36}
\] where \(H_0(t)=k^{-1/4} e^{-t}+\int_0^t e^{-(t-s)}(|l|+F)(s)\,ds\) is
the common term in (C.15), \(\int H_0\le C\log k\). Indeed the old
contribution divided by \(h_t\) is \(O(D^{-2}+D^4/N_1)\) and the recent
one is covered by (C.35). Also \(\sum b_j q_j^2\le CB\) for every sample
row in either regime by these same estimates.

The integral stop in (C.9) is now excluded. If reached before crossing,
(C.32) would require survival of order at least \(N\) although
\(x>\xi_{\max}+1\) by item 1 for sufficiently large \(C_0\). The
ordinary time stop is later by \(B\le k+O(1)\). Hence the two crossings
occur. These deductions hold on every stopped prefix. At an equality in
(C.10) they give strict improvement by continuity, and the estimates on
masses at a jump use only the preceding real trajectories. This closes
the first interval estimates.

\paragraph{The last axes in the large range}

\textbf{Lemma 11 (completion in the large range).} Under the events and
estimates of Lemmas 8 to 10 the comparison runs to \(t_f\) and every
\(\sigma_j\le t_f\).

\textbf{Proof.} Let \(t_1\) be the first \(h_t\le N_1\). Then
\(|\xi_{\max}-x(t_1)|\le C\log D/J_*\) by (C.32), Lemma 1, item 2 and
the small relative jump. Indeed the survival count there is between
\(N_1/2\) and \(2N_1\), so \(x(t_1)\) lies between two of the first
\(3N_1\) order statistics. For any still uncapped axis at \(t_1\), apply
(C.29) to (C.31) on its winner, now using (C.36) instead of (C.2). The
fourth power term obeys \(\sum b_j q_j^4\le 4D\sum b_j q_j^2\le C D B\).
The common term integrates against \(D^2dt/B\) to \(O(D^2\log k/N_1)\).
Thus every such winner has \[
 3D^2/\widetilde y_j^2(t_1)\le C(D^{-.94}(\log D)^2+(\log D)/J_*)\le J_*^{-.90}.
\] Through \(t_L\) this upper bound increases by at most a factor two by
(C.19),(C.17),(C.21) as long as the axis has no cap. At \(t_L\) we have
\(B\asymp N\) and the lower bounds used for the post-crossing estimates
above. Lemma 5 therefore applies after crossing. Lemmas 6 to 8 keep the
field, distances, small coordinates and mass budgets within their bounds
through the extra \(T_+\) units with no new ordering requirement.

If still uncapped, the winner has \(\widetilde Z^2\le C N\) until first
cap. Indeed the remaining terms use (C.20), forward comparability and
\(\sum b_j(t_L)q_j^2\le C N\), together with
\(c\sum_{h>k}q_h^2\le C D^2\), and the designated fraction is at most
.9. Since \(a_j=0\), \(b_j\ge .79\) and \(G(u_j)\ge u_j^2/6\), (C.19)
gives for \(\mathcal P=3D^2/\widetilde y_j^2\) \[
 \mathcal P'\le -c_{11}D^2/N+C \mathcal P/W+e^{-A}.
\] The linear coefficient has bounded integral. Thus the remaining time
to a cap is at most \(C N D^{-2}J_*^{-.90}=O(D J_*^{.60})\). By (C.23)
every axis learns by \(t_f=t_L+T_+\). The transverse estimate used the
full set waiting at \(t_L\), so it remains valid even when only one axis
is left.

\subsection{Learning in the intermediate range}

Use the hypotheses of Lemmas 4 to 7 on the three stopped intervals, with
the events of Lemmas 1 and 3. In particular (C.2) for \(q^2\) with
\(n_*=N\), \(r_*=\lceil D^2/h^{12}\rceil\) gives error
\(O(h^6/\sqrt D+h^4/D)=o(h^{-20})\).

\textbf{Lemma 12 (intermediate tail directions).} Through \(T\) only the
unique possible coordinate with \(s_i>.95D\) can reach a cap. Through
\(t_f\) no coordinate with \(s_i<s_0\) can reach square \(\rho\). The
log mass change up to cap or learning is \(O(h)\) for a row with a
possible leader through \(T\). The same bound holds through \(t_f\) for
a row with a designated coordinate of score at least \(s_0\) and all
others below \(s_0\). From any cap before learning the log gain over
length \(v\) up to learning is \(4\beta v+O(h)\).

\textbf{Proof.} From the limits on time and the definition of \(W\), \[
 D\int_{\text{intervals 1,2}}dt/W
 \le C(h/D + D(D/h^6)(1+D/h^6)/N)=o(1),\qquad
 s_0\int_0^{t_f}dt/W=o(1). \tag{C.37}
\] In fact the last interval contributes \(O(h^{-24})\) to the second
integral. Until cutoff, \(Y=|y_i|+e^{-A}\) satisfies \[
 Y'\le(CF+e^{-.8A})Y+C Y^3/W
\] by Lemma 7. Removing the linear integrating factor changes the cubic
coefficient by a factor \(1+o(1)\). The relative loss in the inverse
square is bounded by \(CY(0)^2\int dt/W\). By Lemma 3 this is \(o(1)\)
for \(s_i\le.95D\) through \(T\) and for \(s_i<s_0\) through \(t_f\).
Thus \(|y_i|\le(1+o(1))(\sqrt k|w_i|+e^{-A})\) there. Before cutoff the
complement norm has only the linear term. In particular
\(c_o|y_o|^2=O(D)\) since \(n(t)/n(0)\le C\) by the log upper rate. The
corresponding teacher squares are at most \(CD/W\) or \(C s_0/W\),
respectively, both \(o(\rho)\) on the indicated intervals. After cutoff
use Lemma 7. Uniqueness through \(T\) follows from the score sum of
Lemma 3.

For a possible leader \(j\) before cap or learning, \(|y_j|\) starts at
least inverse polynomial and stays so. Its log rate is at least
\(.9u_j^2/6-CF-o(k^{-100})\). Integration to the polynomial upper cutoff
gives \(\int u_j^2=O(h)\). For the mass lower bound the positive
excesses of \(X_i\) cannot simply be dropped. Differentiating \(Z\) with
the diagonal rates above and using the tangent nature of the lift
perturbation gives \[
 (\log(\sqrt r/Z))'=\sum_i(1-a_i)(2H(u_i)-u_i H'(u_i))
                  -2V+u\cdot\nabla V+O(e^{-2A}).
\] The last terms cost \(O(F+e^{-2A})\). The absolute sum is bounded by
\(C(u_j^4+\max_{i\ne j}u_i^2)\) over teacher indices. The other squares
have integrable maximum by (C.37). With polynomial \(Z\) bounds this
proves log mass change \(O(h)\) in both directions. This argument also
applies in interval 3 to the single-coordinate comparison rows used
below.

At square at least .9 and before its hit, \(j\)'s advantage over each
transverse log rate is at least \[
 .9 G(\sqrt{.9})-.1b_*-.101-.1\delta-O(F)>.05 .
\] Use the series lower bound in the proof of Lemma 8 with
\(X_j-1\le.1\delta+CF\), \(1-X_i\le.101\) and \(-c\le0\). Thus the ratio
of transverse norm to leader modulus has derivative at most \(-.05\)
times itself plus \(Ce^{-2A}\). The cap is invariant to learning,
distance integrates to \(O(1)\) on the available polynomial interval,
and assignment occurs within \(CA\) unless learning intervenes. The pole
log mass rate is \(2(l+1-X_j+\delta(1-a_j)-2V(e_j))\). Its difference
from \(4\beta\) has absolute integral \(O(h)\) by (C.14),(C.15), the
pre-hit \(a_j\) integral and \(\int F\). Replacing pole by the actual
direction costs \(O(1)\) by contraction and bounded angular gradient
from the quadratic, higher teacher and paired bounds. Hence gain over
length \(v\) from cap to any pre-hit endpoint is \(4\beta v+O(h)\),
including time before assignment.

\paragraph{The delay between angular and mass events}

\textbf{Lemma 13 (delay).} Under the stopped bounds, \[
 \sigma_j\le\tau_j+L_D+C h \tag{C.38}
\] where \(L_D=D/(4\beta)\) and the implication is used when the right
side is available. If learning is observed on interval 1, then \[
 \sigma_j\ \text{observed}\quad\Longrightarrow\quad
 \sigma_j\ge\tau_j+L_D-C h . \tag{C.39}
\] Every individual cap entry before learning on interval 1 requires
\(s_j\ge D-C_{18}h\) for a fixed \(C_{18}\). We call such pairs
candidates, enlarging \(C_{18}\) to include all column winners.

\textbf{Proof.} A hit needs a preceding cap by continuity and the
assignment rule. If still unlearned \(L_D+C h\) after the first cap, the
row is already assigned since \(A=o(D)\). Its mass is at least
\(k^{-C'} e^{-D}\exp(4\beta(L_D+C h)-C'h)>2\) for large fixed \(C\),
impossible. This is (C.38) whenever that endpoint is available. All axes
therefore learn by \(t_f\) once \(T\) is reached since \(s_0\gg h\).

In interval 1 consider a row entering its cap before or at learning.
Necessarily \(s_j>.95D\). Until cap the reciprocal \(P_j=3D^2/y_j^2\)
has \[
 |P_j'|\le CD^2/B+CF P_j+o(k^{-100})
\] from \(G(u_j)\le b_*u_j^2\), \(Z^2\gtrsim B\) and the lift lower
bound. At cap \(P_j\lesssim D^2/N\) since \(c_j\le C\). Backwards
integration gives \(P_j(0)=O(h)\) by the clock stop. By (C.7),
\(3D^2/(2s_j)\le 3D/2+O(h)+O(D^2 h/k+1)\), so \(s_j\ge D-C_{18}h\)
without removing any exceptions. The Gaussian count above bounds the
number of such pairs by \(e^{Ch}\). At an observed hit each assigned
mass is at most \(k^C e^{-D+4\beta(\sigma_j-\tau_j)}\) by the pre-cap
bound and the gain estimate. This includes rows entering at the hit
itself. Summing and using \(.1\le a_j(\sigma_j)\) yields (C.39). This
argument would not justify (C.39) on interval 3 and it is not used
there.

\paragraph{The shifted clock}

\textbf{Lemma 14 (intermediate timing).} At a stopped endpoint of
interval 1 there are at most \(r_*\) exceptional rows such that outside
them each first cap on an axis satisfies
\(|\xi(q_j)-\mathcal X(t)|\le h^{-4}\) and each winner before its axis
has a cap satisfies \(\xi_j\ge \mathcal X(t)-h^{-4}\). Here
\(\mathcal X\) is the scalar clock below. Both statements hold
throughout the past of this endpoint.

\textbf{Proof.} Use \(\mathcal X(t)=D^2t_*/k-9/8+D^2\int_0^t ds/B\)
extended constantly to negative times. For each candidate on axis \(j\),
stop timing at the \textbf{first} cap on that axis, so \(a_j=0\) until
then, \(c_j\asymp1\), and its own square has not exceeded .9. By (C.8)
and the lift lower rate \(P_j=O(h)\) throughout. Other initial lift
squares are \(O(h)\) and their integrated multiplicative changes cost at
most \(C(\int F+h\int dt/B)=O(h/D+h^2/D^2)=o(h^{-10})\) on this
interval. With Lemma 3 for the other teacher coordinates,
\(b_i(0)=1+O(q_0)\) and \(c_o|y_o|^2=O(D)\), this gives \[
 |Z^2(1-u_j^2)/B-1|\le C|\sum b_i(q_i^2-1)/B|+o(h^{-9}).
\] The deleted term is \(O(D/N)\). In multiplying a relative error by
the empirical weighted mean one can use
\(\text{mean}\le1+|\text{mean}-1|\) here before establishing (C.41). The
transverse quantity divided by \(B\) is bounded below by a positive
constant from \(Z^2\gtrsim B\) and \(1-u_j^2\ge.1\).

At any stopped endpoint apply the integrated version of (C.2) to weights
\(b_i\), \(B\ge.799N\) up to the crossing from the left, and measure
\(D^2dt/B\) of mass \(O(h)\). The largest \(r_*\) integrated absolute
deviations average \(o(h^{-19})\). Outside at most \(r_*\) rows the
transverse error integrates to \(o(h^{-6})\), for every shorter history
as well by positivity. Differentiating gives \[
 P_j'=-\frac{D^2 c_j}{Z^2}\frac{6G(u_j)}{u_j^2}+O(FP_j)+o(k^{-100}) .
\] On squares through .9 the quotient is \(1+O(u_j^2)\). In replacing
\(1/Z^2\) by \(1/B\) the relative error is bounded by \(C\) times the
transverse error plus \(C u_j^2\), using the lower bound just proved. By
Lemma 12 and its proof the \(u_j^2\) contribution integrates to
\(O(D^2h/N)\). By (C.15) with \(a_j=0\), \(\int|c_j-1|\le C(h+q_0W_0)\).
Thus the remaining integrated error is bounded by \[
 C h\int F+C D^2(h+q_0W_0)/N=O(h^2/D+h^9/D)=o(h^{-6}).
\] At cap \(P_j\lesssim D^2/N=o(h^{-6})\). It follows that
\(P_j=\xi(q_j)-\mathcal X(t)+o(h^{-6})\) on the timed interval, by
(C.8). At the first cap this yields the claimed absolute bound
\(h^{-4}\) for its row outside the exceptions. Before any cap on the
axis it gives \(\xi_j\ge \mathcal X(t)-h^{-4}\) for its winner outside
the same exceptions. No uniform assertion for later caps on that axis is
needed.

\textbf{Lemma 15 (intermediate waiting set and last caps).} Under the
stopped bounds on interval 1, \[
 h_s\le 2h_t+C D^2 h(t-s),\qquad s\le t. \tag{C.40}
\] and \[
 B\asymp h_t,\qquad L_v\gtrsim B\ \text{on all required labels},\qquad
 L_v\le C B\ \text{on the sample}. \tag{C.41}
\] Test (C.10) improves strictly. The first clock limit and the interval
2 time limit cannot be reached with a missing cap.

\textbf{Proof.} For this range write \(x(t)=\mathcal X((t-L_D)_+)\),
\(\Delta=h^{-4}\). If \(\sigma_j\le t\), (C.39) gives
\(\tau_j\le t-L_D+C h\). The actual first cap has \(\xi(q_j)\ge\xi_j\)
and hence \(\xi_j\le x(t)+C\Delta\) outside the exceptions. If still
waiting there was no cap by \(t-L_D-C h\) by (C.38), taking \(C\)
slightly larger. Apply the winner bound there to get
\(\xi_j\ge x(t)-C\Delta\). For negative test time use
\(\mathcal X(0)<\min_j\xi_j-1\) for large \(C_*\). Indeed
\(M_j\le D+Ch\) for all \(j\) on the event of Lemma 3, so
\(\min_j\xi_j\ge\tfrac32D-O(h)\), while
\(\mathcal X(0)=\tfrac32D-C_*h-\tfrac98\). Both time errors cost
\(O(D^2h/N)=o(\Delta)\), also if clipping at zero. Each exceptional row
can represent only one candidate column. Thus \[
 \{\xi_j>x(t)+C\Delta\}\subset U(t)\subset\{\xi_j\ge x(t)-C\Delta\}
\] up to at most \(2r_*\) arbitrary columns in total. Both inclusions
hold at every earlier time because Lemma 14 uses one exceptional set on
the whole past and the delay implications require only observed events.
Almost everywhere \(x'\le CD^2/h_t\) since the earlier waiting count is
at least the current one.

Let \(p_+,p_-\) be the larger and smaller prefix counts at these
endpoints. Equation (C.1) gives \(p_+-p_-\le C h^{-3}p_++C D^{1.1}\). On
the left of the crossing \(h_t\ge N\), and \(r_*+D^{1.1}=o(N h^{-3})\).
Using the two inclusions gives \(p_\pm=(1+O(h^{-3}))h_t\). At a jump
apply the same bounds on both sides at the same clock value, enlarging
the band by \(\Delta\) to cover endpoint conventions. Thus no jump from
above \(N\) can cross to below \((1-o(1))N\), and \(h_{t_L}\sim N\) if
crossing occurs in interval 1.

On the sample the removed subset of the larger prefix has size
\(O(h^{-3}h_t)\), hence squared sum \(O(h^{-3}h_t\log h+D)\) by the
subset bound. The arbitrary extras cost \(\le8D r_*\) with
\(D r_*/N=O(h^{-4})\). Including the full-prefix fluctuation proves the
required version of (C.33), with error
\(O(h^{-3}\log h+\sqrt{D/h_t}+D r_*/h_t)\) relative to \(h_t\). The
prefix cut gives lower bound \(.9p_+-.1p_+\ge.7h_t\) for normalized
teacher squares on the waiting set for all retained labels, also on the
sample. This uses only the fraction removed, regardless of which labels
generated the order.

A drop from \(h_s\) to at most half needs clock increment at least
\(\kappa /h\) by (C.1) and the preceding band sizes. Until that first
drop the shifted speed is \(\le CD^2/h_s\). Thus either \(h_s\le2h_t\)
or \(t-s\ge \kappa h_s/(D^2 h)\), proving (C.40).

For each age shell \([v,2v)\) with \(v=1,2,4,\dots\) the learned weights
are \(\le C/v\) per axis. The axes were waiting at \(t-2v\) (use time
zero when negative). By (C.40) and the sample waiting bound their total
weight, also weighted by the sample squares, is at most
\(C(h_t+D^2 h v)/v\). The sum over \(O(h)\) shells is
\(O(h_t+D^2 h^2)\). For ages below one use the waiting set at
\((t-1)_+\), with the same bound after adding current waiters. Since
\(D^2 h^2/N=O(h^{10}/D)\), \(B\asymp h_t\) and the sample
\(L_v\le C B\). The waiting lower face \(.799\) and the normalized cut
give \(L_v\gtrsim B\) for all required labels. This proves (C.41) and
strictly improves the interval 1 test for a small fixed \(c_3\). The
upper comparability constant uses only fixed moment bounds, a factor two
for the prefix estimate, and the vanishing shell error. It can be fixed
independently of \(c_3,C_{15},K\).

If some axis has no cap, its Gaussian winner is a candidate with other
scores \(O(h)\). Until .9 the transverse squared lift norm is
\(\le C B\) by (C.41), the \(1+o(1)\) other-coordinate bound and
complement \(O(D)\). Hence \(Z^2\le10 C B\). Using \(c_j\gtrsim1\) and
\(G(u_j)\ge u_j^2/6\) in the reciprocal equation gives \[
 P_j'\le-c_{20}D^2/B+CFP_j+o(k^{-100}) .
\] This holds even on an exceptional row. By (C.8) the initial value is
\(\le C_{19}h\) with \(C_{19}\) depending on \(C_*\) and the maximum
event only. Remove the linear term with \(\int F=o(1)\). Choose
\(C_{15}> 2(C_{19}+1)/c_{20}\) to contradict positivity at the clock
stop. The constants for \(c_{20}\) use only the upper bound in (C.41),
the transverse estimates at factor two and the waiting face. If \(T\)
comes first there is no interval 2.

If \(t_L<T\), (C.40) and (C.41) now give all hypotheses for interval 2
of Lemma 5. For an uncapped winner \(P_j(t_L)\le C h\) by the lower lift
rate. The other coordinates remain bounded by fixed multiples of their
starting bounds through interval 2 by (C.37), so forward comparability
from the crossing gives transverse squared norm \(\le C N\) even if all
but this axis have since learned. Until .9 the preceding reciprocal
inequality holds with \(N\) in place of \(B\). Therefore
\(O(Nh/D^2)=O(D/h^7)\) extra time suffices, strictly less than
\(D/h^6\). There is no sum of these times over missing axes.

\paragraph{Mass on the unassigned rows and at assignment}

\textbf{Lemma 16 (intermediate mass budgets).} With the preceding
events, except for further probability \(o(1)\),
\(M_u+I_{\rm inj}\le e^{-.05s_0}\) at every stopped endpoint.
Consequently the comparison runs to \(t_f\) and all axes learn by then.

\textbf{Proof.} Call a sampled row regular at an endpoint if
\(|L_v/B-1|\le C/h\) throughout its past since reset, for a sufficiently
large fixed \(C\).

For fixed \(0\le b_i\le2\),
\(\log\mathbb E\exp(\lambda\sum b_i(q_i^2-1))\le C\lambda^2\sum b_i^2\le2C\lambda^2 B\)
for \(|\lambda|\le1/8\). Use \(\lambda=\pm \kappa /h\) and the same
bound on the normalizing chi-square. Failure at relative tolerance
\(C/h\) for \(L_v\) costs \(\le C e^{-\kappa B/h^2}\). Lemma 5 gives
\(B\gtrsim k/(W_0h)\gtrsim D^2/h^3\), hence \(B/h^2\gg D\). For a fixed
mesh vector above half this lower sum, independence of original rows
bounds the probability of \(k^3\) failures by
\((m C e^{-\kappa B/h^2})^{k^3}\). The log mesh size at spacing
\(k^{-5}\) is \(O(kh)\), negligible against \(k^3 D^2/h^5\). Rounding
changes \(B,L_v\) by at most \(k^{-4}\) each.

All \(b_i\) are continuous with bounded speed by (C.11), including
across assignments in the Lipschitz sense. Along any realized history of
length at most \(k^2\) take at most \(2k^7\) grid times at the same
spacing and enlarge the tolerance by a constant. This gives fewer than
\(k^{11}\) exceptional rows over that whole history, with \textbf{no}
time-grid independence assumption. The exceptional set can be chosen at
the current endpoint for its whole past.

Activate coordinate \(i\) up to cutoff at the first time
\(u_i^2\ge\rho\) or \(|y_i|\ge k\). The normalized estimate after cutoff
excludes later large squares on unactivated coordinates. Through
intervals 1 and 2, \(s_i\le.95D\) gives \(|y_i|\le C\sqrt D+o(1)\) and
\(u_i^2\le CD/W=o(\rho)\) since \(W\gtrsim D^2/h^2\). For \(s_i<s_0\) in
interval 3 use \(C s_0/W=O(1/(D h^{24}))=o(\rho)\). Thus only
coordinates in \({\mathcal J}=\{i:s_i\ge s_0\}\) can activate and the
ones with scores at most \(.95D\) can do so only after \(T\).

For a regular row with \(s_0\le s_j\le.95D\) suppose activation at
\(t_j^{\rm act}<\sigma_j\). Put
\(C_j(t)=\int_0^t(1-a_j(s))c_j(s)k\,ds/B(s)\) before the hit. For
\(\mathcal P=3k/y_j^2\) the exact leading derivative is \[
 \mathcal P'=-(1-a_j)c_j(k/Z^2)\,6G(u_j)/u_j^2+O(F\mathcal P)+o(k^{-100}).
\] Here \(|y_j|\) stays inverse polynomial or larger. Until activation,
regularity and the lower lift estimate give \(Z^2\ge(1-o(1))B\), and the
quotient is \(\le1+C\rho\). At activation
\(\mathcal P\le Ck/(\rho W)+3/k=o(k/D)\), as
\(D/(\rho W)\le C h^{46}/D\). Integrating
\(\mathcal P'\ge-(1+o(1))C_j'-CF\mathcal P-o(k^{-100})\) with the linear
factor removed yields \[
 C_j(t_j^{\rm act})\ge3k/(2s_j)-t_*-o(k/s_j). \tag{C.42}
\] by (C.6). The factor error is relative to \(O(k/s_j)\), independent
of how large the subsequent clock becomes.

For \(n_j=\lfloor s_j\rfloor\) use rows with score in
\([1.01n_j,1.01n_j+1]\) in this column, all others \(\le C h\). Even
after dropping every nonregular row there are at least
\(\exp(D-1.01n_j-O(h))\) by the exponential margin in Lemma 3. The other
coordinates are below \(s_0\), so up to .9 or learning their lift moduli
are \((1+o(1))\sqrt k |v_i^0|\) up to exponentially small additive
error, by the diffuse comparison and (C.37). The complement contributes
\(O(D)\). The transverse squared norm \(Z_{-j}^2=Z^2-c_jy_j^2\) is thus
at most \((1+o(1))B\), and bounded below by \((1-o(1))B\) since removing
the one designated initial coordinate costs only \(O(D)=o(B)\). It is
forward comparable from above by the moment ratios, also over interval
3. Cutoff cannot precede .9 by the bound on the other lift components
and the polynomial lower bound on \(c_j\).

Before first \(\rho\) and learning,
\(Z^2=Z_{-j}^2/(1-u_j^2)\le(1+o(1))B\). The reverse inequality
\(\mathcal P'\le-(1-o(1))C_j'+CF\mathcal P+o(k^{-100})\), with
\(\mathcal P\ge0\), yields \[
 C_j(t)\le 3k/(2\cdot1.01n_j)-t_*+o(k/n_j)
\] since \(1.01n_j+1<.97D\). The difference of the two leading
reciprocal terms divided by \(k/s_j\) tends uniformly to
\(\tfrac32(1-1/1.01)>0\), because \(s_j/n_j=1+O(1/s_0)\). Thus every
such row reached \(\rho\) by \(t_j^{\rm act}\).

From its first \(\rho\) at time \(s\) through .9 or learning,
\(Z^2\le10Z_{-j}^2\le C Z_{-j}^2(s)\), \(c_j\asymp1\) and
\(1-a_j\ge.9\). The same reciprocal inequality for \(3/y_j^2\) has
negative term at least \(\kappa /Z_{-j}^2(s)\) in magnitude, and starts
at most \(C/(\rho Z_{-j}^2(s))\). Integrating gives time \(\le C/\rho\)
to .9 or learning, truncated at the available endpoint. The mass at cap
is \(\ge k^{-C}/m\) by the scaled norm identity in Lemma 12. The other
terms use \(s_0\int dt/W=o(1)\) all the way to this cap. Put
\(t'=\min(t,\sigma_j)\). If \(t'-t_j^{\rm act}\le C/\rho+C A\), (C.43)
follows because \(A=o(s_0)\) and \(n_j\ge s_0-1\).

Otherwise increase these fixed constants so all comparison rows are
assigned before \(t'\) and sum their masses, including growth from cap
entry. This gives \[
 2\ge \exp(D-1.01n_j-O(h))\, k^{-C}e^{-D}
          \exp(4\beta(t'-t_j^{\rm act}-C/\rho)-O(h)).
\] Taking logs proves \[
 4\beta(t'-t_j^{\rm act})\le1.01n_j+O(h+1/\rho). \tag{C.43}
\] At a hit take a left limit. This derivation does not charge a
separate delay \(A\) to the lower mass estimate.

For each tail row use its own earlier endpoint of assignment and the
current time. From the potential, dropping \(V,c\) and positive
quadratic excesses, its log gain is at most \[
 O(h)+4\int\sum_i(1-a_i)_+H(u_i)
\] by (C.14) and integrated field error. Until \(T\), all nonleaders
together cost \(O(D\int dt/W)=o(1)\) before cutoff and \(o(1)\)
afterwards from their negligible maximum. For the sole possible leader
use \(\int u_j^2=O(h)\) before cap or learning, then at most \(CA\) time
from cap to assignment or learning, and \(O(h)\) after learning by
(C.14). This proves the pre-\(T\) bound \(O(h+A+1)=o(s_0)\) also for an
endpoint before \(T\).

In interval 3 the sum of fourth powers on squares below \(\rho\) is at
most \(\rho\), giving \(O(D\rho)=o(s_0)\). Each activated coordinate
costs \(O(h)\) after learning and at most \(O(A)\) while in its cap
before learning and assignment, by contraction from first entry. On
\([\rho,.9)\) in square one has \(H\le.81\beta\). For a regular row the
remaining pre-hit cost per index with \(s_0\le s_i\le.95D\) is at most
\(.81(1.01 n_i+O(h+1/\rho))\) by (C.43). An index starting above
\(.95D\) costs at most \(.81(D+s_0)\le.87 n_i\) eventually. All other
additive costs per index are \(o(s_0)\), uniformly since
\((h+h^{40}+A)/s_0\to0\). The row has \({\mathcal J}\ne\varnothing\) on
our sample event, so the regular total gain is
\(\le.9\sum_{\mathcal J} n_i\). On an exceptional row bound the sum of
fourth powers on squares below .9 by .9, paying at most \[
 .9(D+s_0)+O((D/s_0)(h+A))+o(s_0)\le.92D .
\] Here \((D/s_0)A=D/h^4=o(D)\).

Multiply by the initial \(k^C e^{-D}\) upper mass and the simultaneous
bin counts. A regular specification contributes at most
\(\exp(-.1\sum_{\mathcal J} n_i+o(s_0))\) and
\(\sum_{\mathcal J} n_i\ge s_0-1\). Summing over \(\exp(o(A))\)
specifications and adding \(\le k^{C+11}e^{-.08D}\) from exceptions
gives \(\le e^{-.05s_0}<e^{-10A}\). The sum contains every injection
exactly once at its actual injection mass and every still unassigned row
at the current endpoint.

For a proposed jump, first use the pre-jump history including the
continuous real masses at that time. In the charging argument a hit
exactly at the endpoint can be treated as still waiting up to its left
limit. The regular-row estimate uses continuous \(b_i\). Thus the bound
includes all rows about to be assigned and strictly allows the jump. The
squared distance jump is then covered by the same budget, and the
continuous adjusted barriers and post-jump error estimates apply. The
waiting count is estimated on both sides only after allowing this jump.
At a continuous first contact the estimates apply with equality in the
provisional tests and give strict improvements. In particular closure of
the mass tests before \(T\) used no assertion that \(T\) would be
reached. The first two intervals therefore close without using any
estimates beyond their endpoints.

Thus Lemmas 4 to 7 and 12 to 16 exclude first contact in each successive
interval. Once \(T\) is reached, (C.38) gives learning by \(t_f\) since
\(s_0/h\to\infty\).

\subsection{Autonomous continuation and transfer}

\textbf{Lemma 17 (entry into the local region).} In either range,
suppose the preceding comparison reaches \(t_f\) with every axis learned
and the established support and distance bounds. On the uniform sampling
event of Lemma 6, after another \(k^{100}\) units the actual loss is at
most \(2^{-584}k^{-110}\).

\textbf{Proof.} Cease assignment and evolve the reference autonomously
with its exact pole rates and transported background. Write \(s=t-t_f\).
Set \[
 Q_+=
 \begin{cases}
 D(1+T_+)/N &\text{in the large range},\\
 s_0 h^6/D^2 &\text{in the intermediate range},
 \end{cases}
 \qquad F_+(s)=K_+ Q_+/(1+.001s).
\] Use \(F_+\) for the individual, averaged and pole errors. The last
learning envelope is \(O(Q_+)\) in both ranges, since
\(q_0/Q_+\le h^{26}/D\) in the intermediate range. The integral of
\(F_+\) is \(O(K_+ Q_+\log k)=o(1)\) since \(D Q_+=O(J_*^{-.85})\) in
the large range and \(hQ_+=o(1)\) in the intermediate range. The
previous integral remained strictly below the fixed tolerance with a
fixed margin.

Choose \(K_+\) larger than the previous envelope coefficient by an
adequate fixed factor. The proof of (C.12) first bounded variables after
subtraction of injections. The original variables can exceed those
bounds by \(O(e^{-10A})\). Taking the indicated strict envelope increase
absorbs this even if \(X-\delta a\) or \(b+ga\) was at its former upper
bound. The lower faces have fixed slack. With \(E=2F_+\), use the
inequalities in Lemma 4 with lower faces \(.899,-.051\). Positive
deviations are \(\le .08\), negative ones \(\le .101\), so the square
sum is \(\le .181 P_++ .101(kn+l/2)\). The upper \(l\) bracket divided
by \(kE\) is bounded below by \[
 9S/k-.181\cdot22-(1-2\cdot .181)\delta\cdot15-o(1)>3.6
\] using \(.899kn-knc\ge0\). The two upper coordinate inequalities use
the same \(Y,Z\) substitutions since neither involves a lower face. The
lower \(l\) bracket divided by \(k\) is at most
\(-.051+\delta/4+o(1)<0\). At \(X=.899\), \(a\le X\) so both drifts are
at least \(1-.899-.051-o(1)>0\). The barrier speed is dominated because
\(|F_+'|\le .001 F_+\). At \(a=.1\) the same positive rate as in Lemma 4
applies. Thus all \(a_i\ge .1\), and \(n,c\) stay small by integration
of their log upper bounds.

Use (C.13) from \(t_f\) with no jumps, writing
\(\varrho=R(t_f+s)/R(t_f)\), \(u_*=\int_0^s\varrho\). This gives
\(b_i\asymp\varrho/(1/b_i(t_f)+u_*)\le C/(1+s)\) by forward
comparability. Since \((\log c)'=2(l-c+f_o)\), integrating the
reciprocal gives \[
 c\le C\varrho^{1/\theta}/(1+\int_0^s\varrho^{1/\theta})\le C\varrho/(1+u_*).
\] For the last inequality, \(\varrho(v)\ge\varrho(s)/2\) for
\(v\le s\), so
\(\int\varrho^{1/\theta}\ge(\varrho(s)/2)^{1/\theta-1}u_*\), and
\(\varrho(s)\le2\). For \(n+c\) use the reciprocal formula in Lemma 4
over the full interval (the integral of the errors remains bounded), to
obtain \(C/(1+s)\) even for large \(p/k\).

The upper estimates give \(l_+,(a_i-1)_+\le CF_+\). For the other sides,
let \(H_1=C_{12}/(1+.001s)\). In the bracket for \(l\) discard the
negative square and \(-knc\), and use \(a_i(1-a_i)\le H_1\) at a first
lower contact under the deficit test. This gives \[
 l'\ge-4(S+1/2)l-4k(n+\delta H_1+2F_+).
\] At \(l=-H_1/2\) this exceeds \(( -H_1/2)'\le .0005H_1\) for
sufficiently large \(C_{12}\), as \(n/H_1\le C/C_{12}\),
\(F_+/H_1=o(1)\), \(S\sim k\). At \(1-a_i=H_1\),
\(a_i'\ge2a_i[(g-1/2)H_1-b_i-F_+]\) exceeds \(-H_1'\le.001H_1\) using
\(a_i\ge .1\) and \(b_i/H_1\le C/C_{12}\). These choices also initialize
the tests. Thus \[
 |l|+\max|1-a_j|+\max b_j+n+c\le C/(1+s). \tag{C.44}
\] with constants independent of fixed large \(K_+\) for all
sufficiently large \(d\).

In the large range integrating (C.3) minus the half moment log rate
extends (C.16) with bounded constants under the \(F_+\) stop. For
\(i\in U(t_L)\), \(1/b_i(t_f)\le C(1+T_+)\) by Lemma 5, and their
original square sum is \(\gtrsim N\) for every retained label. Thus its
teacher squared norm is \(\gtrsim N\varrho/(1+T_++u_*)\), whereas any
single squared coordinate is \(\le CD\varrho/(1+u_*)\) by (C.13) and the
complement estimate. The quotient is \(O(Q_+)\).

Now (C.4) gives \(C Q_+/(1+s)+Ck e^{-c_1/Q_+}\) since
\(b_i,c\le C/(1+s)\). In (C.3) each teacher coefficient
\(|1-a_i|\le C/(1+s)\) multiplies \(O(u_i^2)\) individually or a sum
bounded by \(C\sum u_i^4\le C Q_+\). The same estimate applies to the
averages and pole errors. Since \(1/Q_+\gg D\), the exponential is
negligible uniformly even at \(k^{100}\). This strictly improves \(F_+\)
for large \(K_+\), as all constants used a fixed integral bound. At the
switch the square bound already follows from the same crossing estimate.
Continuity closes the continuation tests. The potential is
\(O(1/(1+s))\) globally by (C.44) and the covariance bound on \(V\), so
log mass changes by \(O(\log k)\) and label masses retain polynomial
bounds.

In the intermediate range integrate the individual coordinate comparison
from the original reset through this interval. At \(t_f\) at least
\(\gamma k/h\) indices have \(b_i\gtrsim1/W_0\). They carry
\(\gtrsim h^{-3}\) initial square on every retained label. The squared
teacher norm relative to reset mass is therefore at least
\(\kappa \varrho/[(W_0+u_*)h^3]\), whereas each numerator is at most
\(C(s_0/k)\varrho /(1+u_*)\). The resulting support bound is
\(C(s_0/k)W_0h^3\le C s_0 h^5/D^2\le C Q_+\). The paired estimates give
individual, averaged and line errors \[
 \lesssim Q_+(\max|1-a_i|+\max b_i+c)+O(k^{-500}),
\] strictly inside \(F_+\) using (C.44) since \(e^{-\kappa /Q_+}\) beats
every fixed inverse polynomial. Polynomial mass bounds follow by
integrating the potential bound Appendix B (B.8), which together with
the global upper Hessian integrates to \(O(h)\) by (C.44). This verifies
the continuation premises for Lemma 6.

For arbitrary segments the quadratic Hessian is controlled by (C.44).
For \(H(u_i)\) on a unit tangent \(\xi\), \(\xi_i^2\le1-u_i^2\) controls
the singular \(H''\) for \(|u_i|>1/2\), of which there are at most four.
The remaining diagonal sum is bounded by \(C\sum\xi_i^2\). Values,
radial and gradient terms use the bounded series quotients. Multiply by
\(\max|1-a_i|\). Discard the negative projected ambient Hessian of \(V\)
and bound its value and gradient by \(C(\max b_i+c)\) via
\(|H'(x)|\le C|x|\) and covariance Cauchy-Schwarz. This proves a global
upper Hessian \(C/(1+s)\) including through zero by splitting segments,
with integral \(O(\log k)\). It is also the curvature input for
deterministic path interpolation used earlier.

Split each line among its assigned rows in the proportions at \(t_f\)
and let all these reference radii follow that pole. Omit only the then
unassigned real rows. Initially \(J_0\le M^C e^{-6A}\),
\(M_u\le e^{-10A}\). Stop either at \(e^{-A}\). The field discrepancy is
at most \(C(\sqrt k J_0+M_u+e^{-D/5})\) by Lemma 6 and the feature
derivative estimate. Its integral is negligible over \(k^{100}\), so the
log mass equation gives \(M_u\le M^C e^{-10A}\). Appendix B (B.7) for
the retained rows, now with no jumps, yields \[
 J_0^2\le M^C\{J_0(t_f)^2+k^{100}(e^{-2D/5}+M^C e^{-20A})\},
\] since \((\sqrt k e^{-A}+e^{-2A})k^{100}=o(1)\). This excludes both
stops. At \(s=k^{100}\) the normalized reference output error is bounded
by \(C(\sum|1-a_i|+\sum b_i+kn)=O(k^{-99})\) by the triangle inequality
and (C.44). Sampling and transfer add \(o(k^{-100})\). Since \(L\) is
the squared normalized error divided by \(\pi\), eventually
\(L\le2^{-584}k^{-110}\) uniformly as \(k\to\infty\).

\subsection{Conclusion}

The finite parameter argument in Appendix A, ``Local decay and
convergence'', applies with unit teacher lengths, separation one and
\(m\ge k\). Its threshold \(\epsilon_0=2^{-584}k^{-110}\) therefore
gives convergence of the actual rows to an exact fit. The time to the
threshold, including the factor \(\pi/2\) returning to original time, is
\(O_{B_0}(\log d+k^{100})\) in the two ranges proved here.

All estimates requiring an exponentially small quantity times a
polynomial after reset use only finitely many inequalities
\(C\log M\le \kappa A\) with fixed \(C,\kappa>0\), or weaker ones. In
the large range they hold by increasing the fixed \(P\) after \(\alpha\)
is fixed. In the intermediate range \(A/\log k\to\infty\). The bounds
before reset that involve \(d\) and \(m\) and the comparison of the
sampling exponent with the logarithm of the net size likewise require
only a fixed lower bound on \(P\). The initial range theorem in Appendix
B allows every width above its polynomial bound. Choose \(P\) meeting
all these requirements and \(C_{\rm time}\) exceeding both time
exponents with room for fixed factors.

The estimates of failure probability tend to zero uniformly within each
range. Indeed all growth comparisons used there hold along every
sequence in that range, with constants uniform over the allowed \(S_0\).
Rotation invariance removes dependence on the orthonormal system. Any
sequence violating uniformity would have a subsequence in one of the
three ranges, contradicting its probability estimate. This proves the
theorem.

\subsection{ReLU rows in opposite pairs}

\textbf{Corollary.} Consider the ReLU student with \(2m\) rows and a
trained linear term in Appendix B, ``ReLU rows in opposite pairs'', with
the starting values given there and \(m=\lceil d^P\rceil\) independent
draws. For every \(1\le k\le d\) and \(d^{-B}\le S_0\le Bd\) the
conclusions of the theorem hold for this flow, with the loss level
divided by four and the time multiplied by four.

Proof. The argument there shows, for every \(k,m,d\) and \(S_0\), that
the paired flow has \(b(t)=b(0)\) and that the rows \(y_i=\sqrt2\,z_i\),
\(i\le m\), follow the flow of the present theorem at a quarter of its
speed, with a quarter of its loss. They start independently with law
\(N(0,S_0I_d/(md))\). The theorem applies to them. \(\square\)

\section{Proof of Theorem~\ref{thm:indep}: independent ReLU rows}\label{app:D}
\textbf{Theorem D.1.} Let \(B\ge1\). There are positive constants
\(P,C,A\) depending only on \(B\) with the following property. Let \(X\)
be standard Gaussian in \(\mathbb R^d\), let \(e_1,\ldots,e_k\) be
orthonormal, and let \(b_*\in\mathbb R^d\). Use the student and teacher
\[
 f(X)=b^TX+\sum_{i=1}^m |z_i|(z_i^TX)_+,\qquad
 f_*(X)=b_*^TX+\sum_{j=1}^k(e_j^TX)_+ .
\] Run Euclidean gradient flow in all the displayed student parameters
for \(\mathcal L=\mathbb E(f-f_*)^2/2\). Initialize \[
 b=b_0=b_*+\tfrac12\sum_j e_j,\qquad
 z_i\ \text{independently with law}\ N(0,S_0 I_d/(md)).
\] Suppose \(d^{-B}\le S_0\le Bd\), \(1\le k\le d\),
\(k\log(2k)\le(\log d)^3\), and \[
 m\ge d^P,\qquad L_m=\log m\ge h_*+A k^{1/4}\sqrt{\log(2k)},\qquad
 h_*=\sqrt{6\beta k},\quad \beta=\pi/2-3/2 .
\] Then with probability \(1-o(1)\) as \(d\to\infty\), uniformly over
these data, the loss reaches \(\epsilon_0=2^{-584}k^{-110}\) or less by
original time \(d^C\), and the parameters converge to an exact fit. In
particular a single choice of \(P\) suffices at width
\(\lceil d^P\rceil\) for \(k\le(\log d)^2\). All logarithms are natural.

\subsection{Proof}

Write I for Appendix A and II for Appendix B. We state the inputs from
those proofs where they occur. We use (A.B) with the entry estimate
following (A.19), the kernel and regularity in (A.1), (A.4), the
comparison bounds (A.16), (A.17), (A.18) and the integral estimate
following (A.19), and the even gradient estimate following (A.23). The
deterministic inputs from II are the even mass bound in (B.1), the field
estimates (B.3), (B.5), (B.8), (B.9), the uniform and restricted
evolutions (B.10), (B.11) with the density and derivative estimates
there, and the continuation from (B.13), (B.14) through (B.19), (B.20),
(B.21) to (B.23), (B.27), (B.29). We give the joint comparison, sampling
and arrival arguments below.

For \(k\) in any fixed bounded range take failure probability \(d^{-1}\)
in (A.B), with independent Gaussian rows. The ReLU case of that
comparison uses the full product residual and includes the linear
coefficient in the parameter distance. In detail, at the deterministic
first time the continuum even energy is at most \(\epsilon_0/8\), its
normalized residual has norm at most \(\sqrt{\epsilon_0}/2\) by
antipodal symmetry. Taking tolerance \(\sqrt{\epsilon_0}/2\) in (A.19)
bounds the full finite residual by \(\sqrt{\epsilon_0}\) with the stated
probability. The resulting sufficient width in (A.B) is
\(d(2d)^{C_B}\exp(C_B k^{C_B})\), eventually covered by any \(P>C_B+2\).
The time estimate after (A.19) gives entry by original time
\(O_B(\log(2d)+k^{C_B})\). The local argument at the end of this proof
applies for every \(k\). Hence we may work along sequences with
\(k\to\infty\). Indeed any sequence violating uniformity would have a
subsequence with failure probability bounded away from zero and with
\(k\) either bounded or tending to infinity.

Set \[
 D=\min(\sqrt k,L_m),\qquad q=D/k,\qquad
 W_0=(1+k/D^2)\log k,\qquad J_1=\log k+(k/D^2)\log\log k .
\] Then \(h_*\le D\le\sqrt k\), \(W_0,J_1\asymp\log k\), \(qD\le1\) and
\(\log k=o(D)\). The dimension exceeds every fixed power of \(k\)
eventually. Constants in the proof may depend on \(B\) and fixed choices
made below. Until the estimate for the largest individual mass we use
only \(L_m\ge h_*\) from the second width condition.

\paragraph{The joint equations and comparison}

Use time \(\tau=\mu^2 t_{\rm original}/4\), where \(\mu=\sqrt{2/\pi}\),
and write primes for its derivatives. Put \(r_i=|z_i|^2\),
\(u_i=z_i/|z_i|\), \(\psi_u=|u^TX|/\mu\). The symbol \(\int\) denotes
summation for finite rows and integration against the original label
probability for a continuum. In the continuum \(r_i\) is the mass
density, written explicitly in each integral. We write
\(\widehat z=z/|z|\) for \(z\ne0\). Define \[
 S=\int r_i,\quad p_z=\int r_i u_i,\quad C_z=\int r_i u_i u_i^T,\quad
 G=\int r_i\psi_{u_i}-\sum_j\psi_{e_j},\quad
 \omega=(p_z+2(b-b_0))/\mu^2 .
\] The residual function is \((\mu G+\mu^2\omega^T X)/2\) and the two
terms are orthogonal. Thus the product residual
\(\mathcal R=(G,\mu\omega)\) satisfies
\(\mathcal L=\|\mathcal R\|^2/(4\pi)\) and the objective in the new
clock is \(\|\mathcal R\|^2/2\). With \(h(u)=\langle G,\psi_u\rangle\)
and \(\Phi(u)=h(u)+u\cdot\omega\), the row gradient in the new clock is
\(\sqrt{r_i}(2\Phi u_i+\nabla_s\Phi)\) evaluated at \(u_i\), where
\(\nabla_s\) is spherical gradient. Thus \[
 (\log r_i)'=-4\Phi(u_i),\qquad u_i'=-\nabla_s\Phi(u_i),\qquad b'=-2\omega .
\] The odd part of \((r_i u_i)'\) is \(-r_i(I_d+3u_i u_i^T)\omega\).
Adding \(2b'\) to \(p_z'\) gives \[
 \mu^2\omega'=-[(S+4)I_d+3C_z]\omega
             -\int r_i(4h(u_i)u_i+\nabla_s h(u_i)).
\] The mean of \(G\) gives \(|S-k|\le\|\mathcal R\|\). Loss decreases,
so finite rows and then \(b\) stay bounded. The regularity in (A.4) and
the discussion following it give global existence and uniqueness, with
positive radii remaining positive on finite intervals. For the even
continuum use (B.1), \(4S(k-\pi S/2)\le S'\le4S(k+\pi/2-1-S)\). For the
even bounds use \(0\le J(y)\le(\pi/2-1)y^2\) from (A.1), so the teacher
correction is at most \(\pi/2-1\) and the student correction at most
\((\pi/2-1)S\). The joint equation is
\(S'=-4\int r_i h(u_i)-4p_z\cdot\omega\). We will bound the real mass by
loss monotonicity.

We compare with an even reference residual \((h_{\rm res},0)\), writing
\(h(u)=\langle h_{\rm res},\psi_u\rangle\) henceforth for its field. Let
\(Y_i\) follow this prescribed field, so
\(Y_i'=-\nabla_{Y_i}(|Y_i|^2 h(\widehat Y_i))\), and let the comparison
coefficient be \(b_0\). Let \(J_0\) be the Euclidean distance including
the coefficient and all retained rows, \(M\) the mass of omitted real
rows, and \(N\) the norm of the difference between the comparison
residual and the prescribed residual in the product space. Denote by
\(\mathcal A_i\) a nonnegative upper bound on the largest eigenvalue of
the Hessian of \(-|z|^2h(\widehat z)\) on the nonzero part of the
corresponding segment, and put \(\mathcal A=\max_i\mathcal A_i\). All
comparison estimates are pathwise, including for a reference chosen from
the sample. If both retained masses are \(O(k)\), then with
\(\Delta_i=|z_i-Y_i|/|Y_i|\), \[
 \begin{aligned}
 (J_0^2)'/2&\le\mathcal A J_0^2+C(N^2+M^2+\sqrt k J_0^3+J_0^4),\\
 \Delta_i'&\le(\mathcal A_i+2h(\widehat Y_i))\Delta_i+
 C(1+\Delta_i)(N+M+\sqrt k J_0).
 \end{aligned}                                                    \tag{D.1}
\] Indeed the prescribed gradient difference costs at most
\(\mathcal A J_0^2\) by segment integration, with zero Hessian on the
linear block. If \(D_1\) is the product student derivative at the
retained real parameters applied to their difference from the
comparison, the full residual minus the prescribed residual is \(D_1\)
plus the Taylor remainder, the comparison discrepancy and the omitted
output. The remaining pairing is therefore at most \[
 -\|D_1\|^2+\|D_1\|\{C(k^{1/4}J_0^{3/2}+J_0^2)+N+CM\}
\] by (A.16). The odd row derivative is \(|z|(I_d+uu^T)/\mu\) and the
coefficient has zero Taylor remainder. Completing the square gives the
first inequality. The field error in value and spherical gradient on the
whole sphere is at most \(C(N+M+\sqrt k J_0)\) by (A.16) and the bounded
feature derivative. Division by \(|Y_i|\) gives the second inequality,
using upper derivatives at zero distance. The same calculation works
with a common upper bound on the square roots of the masses plus one in
place of \(\sqrt k\).

\paragraph{Uniform evolution and restriction}

Start the deterministic even continuum with uniform directions and
density \(S_0\). Its odd moment vanishes by antipodal symmetry. Realize
the actual initialization as \[
 z_i(0)=\sqrt{S_0 U_i/m}\,\theta_i ,
\] where the \(\theta_i\) are independent uniform directions and the
\(U_i\) are independent \(\chi_d^2/d\) variables, independent also of
the directions. Use these same labels and multipliers whenever sampling
a continuum. The first comparison takes direction \(u(\tau,\theta_i)\)
and mass \(r(\tau,\theta_i)U_i/m\) from the uniform continuum, so
\(J_0(0)=0\). Run to \[
 t_b=\log(\sqrt d/(C_B\sqrt k))
\] for the sufficiently large fixed coefficient of (B.10). The
prescribed field and its upper curvature are bounded by \(C A_0\) for
\(A_0=1+|S-k|+S/k\) of the continuum, as in I before (A.16). Here
\(d\ge2k\) and \(\int_0^{t_b} A_0=O_B(\log d)\) by the estimate
following (A.19).

With probability \(1-O(1/m)\) the initial real mass is at most \(2S_0\)
by the second moment of \(U_i\). Loss monotonicity gives a bound
\(M_0=C\sqrt{S_0+k}\) on the real row norm. By (A.18) and Markov's
inequality, \[
 N(t_b)^2+\int_0^{t_b}N^2\le d^{C(B)}m^{-9/10}
\] except with probability \(O(m^{-1/10})\). Up to \(J_0=1/(1+M_0)\) the
nonlinear terms in (A.17) cost \(O(J_0^2)\), so integration from zero
gives \(\sup J_0\le d^{C(B)}m^{-9/20}\). This excludes contact for large
\(P\). On this interval the comparison row norm is at most \(M_0+1\) by
the triangle inequality. The second inequality of (D.1) with \(1+M_0\)
up to a constant and Cauchy-Schwarz for \(\int N\) give the same bound
with a changed dimension exponent for \(\sup_i\Delta_i\). Indeed the
integrated forcing coefficient is at most \(d^{C(B)}m^{-9/20}=o(1)\) and
the other exponential factor is polynomial in \(d\). Choose \(H_B\) to
bound the dimension exponents here and in \(1+M_0\). Then \(P>4(H_B+2)\)
gives \(J_0+\max_i\Delta_i\le m^{-1/5}\) at \(t_b\). The sampled mass
there differs from the continuum mass by at most \(N(t_b)\) by the even
mean.

Restart time at \(t_b\). Write \(p\) for the length of the teacher
projection of a direction \(u\), \(v\) for its normalized projection and
\(u_j=u\cdot e_j\). Use \(p_0,v^0\) for the original values and set
\(s_j=k(v_j^0)^2/2\), \(s=\max s_j\). Call a label ordinary if
\(p_0\in[1/2,2]\sqrt{k/d}\). The deterministic estimates of (B.10) and
the paragraph on densities there give \[
 S(t_b)=k+O(1),\qquad \mathbb E r(t_b)^2=O(k^2),\qquad
 c\le p\le1-c,\quad v_j=(1+O(q))v_j^0,\quad r\asymp k
\] with the last three estimates for ordinary labels with \(s\le A_1D\),
for any fixed \(A_1\). These estimates describe the continuum. At
restart the real mass is \(O(k)\) since the square roots of the real and
sampled masses differ by at most \(J_0\). Since \(|b-b_0|\le m^{-1/5}\),
the product residual is then \(O(k)\), giving real mass \(O(k)\) at all
later times.

Retain as background the ordinary labels with \(s\le\eta D\) for which
every set of at least \(k/2\) teacher indices carries at least \(c_5\)
of the squared norm of \(v^0\). Use sufficiently small fixed
\(\eta,c_5>0\) as in (B.11). Keep their original weights. Failures of
the projection or subset condition and labels with \(s>A_1D\) are
exceptional. All other labels outside the background form the tail. Only
the reference law is restricted. All real parameters continue along the
original joint flow.

For the next deterministic evolution run the background alone. More
generally, when line masses \(a_j\) are added with equal weights at the
two poles of each line, write \(b_j\) for background second moments
along the teachers, \(kn\) for the total complementary second moment,
\(c_o=kn/(d-k)\), \(X_j=a_j+b_j\) and \(\ell=2(k-S)\). These scalar
\(b_j\) are separate from the linear parameter. Put \[
 J(y)=\sqrt{1-y^2}+y\arcsin y-1,\qquad H(y)=J(y)-y^2/2,\qquad
 V(u)=\int_{\rm bg}r_w H(u\cdot w).
\] The kernel in I is \(1+J\). Its constant \(J(1)\) is \(1/2+\beta\) in
our notation. Reflections and complement rotations give (B.3), \[
 h=-\ell/2+\tfrac12\sum_j(X_j-1)u_j^2+\tfrac12 c_o(1-p^2)
      -\sum_j(1-a_j)H(u_j)+V .
                                                               \tag{D.2}
\] The power series gives \(0\le H(y)\le\beta y^4\) and
\(y^2/6\le H'(y)/y\le(\pi/2-1)y^2\) with continuous quotients.

Without added line masses, through time \(100k/D\), (B.11) gives on the
support \[
 \max v_j^2\le4\eta q,\qquad p\ge c,\qquad
 1-p^2+|\ell|+|1-b_j|\le C((1+t)^{-1}+q),\qquad b_j=S/k-n .
                                                               \tag{D.3}
\] Densities are comparable to \(k\). By (B.5) with \(Q=O(q)\) and the
improvement after (B.11), for every test direction \(V,u\cdot\nabla V\)
and coordinate derivative quotients are \(O(q)\), and
\(|\partial_j V/u_j|\le C/k\) on teacher coordinates. The improvement
uses \(\int_{\rm bg}r_w w_j^4\le C/k\) and sign averaging. All these
estimates concern deterministic even fields.

\paragraph{Sampling estimates}

Choose a small fixed \(\lambda>0\) and set \[
 T_c=\frac{3k}{2h_*}+\frac{h_*}{4\beta},\qquad
 t_s=T_c-\frac{\lambda D}{4\beta}.
\] Thus \(4\beta T_c=2h_*\) and \(t_s\asymp k/D\) lies below \(100k/D\).

We need the sampled background error, including its odd output, to be at
most \(e^{-D/5}\) throughout \([0,t_s]\) and during subsequent
deterministic continuations with admissible axis masses in \([0,1]^k\).
For the latter assertion suppose the interval is common, of polynomial
length in \(k\), and the densities and total mass are polynomially
bounded uniformly. We verify these hypotheses below. Excluded labels
contribute zero. A background row contributes the feature
\((\psi_u,u/\mu)\) times its sampled mass. Its expectation summed over
the rows is the continuum output with zero odd part.

Truncate \(U_i\) at two. The expected excess is \(O(e^{-cd})\) by the
chi-square exponential moment, so Markov's inequality controls the
discarded empirical average uniformly, at tolerance \(e^{-D/5}/8\) after
multiplication by any fixed power of \(k\), since \(D=o(d)\). The
deterministic truncation error satisfies the same bound. At fixed
parameters and time the mean norm of the centred error is at most
\(k^C/\sqrt m\) by independence. Changing one sample changes this norm
by at most \(k^C/m\). The bounded differences inequality gives failure
probability at most \(2\exp(-m e^{-2D/5}/k^{C'})\) at tolerance
\(e^{-D/5}/4\) for large \(k\). The vector field for directions,
densities and axis masses has polynomial Lipschitz bound in the supremum
norm by (A.4), the density bound and summation over \(k\) axes.
Comparing any two admissible evolutions gives Lipschitz constant at most
\(\exp(k^C)\) for the truncated outputs and their means in initial axis
masses and time. Use one admissible representative per occupied cube of
side \(\exp(-k^{C+2})\), increasing \(C\) if needed. The logarithm of
the number is polynomial in \(k\), whereas \(m e^{-2D/5}\ge e^{3D/5}\).
A separate time mesh before the addition gives the same conclusion. This
proves the claimed simultaneous estimate.

The projection and subset exclusions have probability \(O(e^{-ck})\) by
Gaussian squared norm tails and a union bound over subsets. For the
latter, except with exponentially small probability fewer than \(k/4\)
of the teacher normals have modulus below a sufficiently small fixed
constant and their total squared norm is at most \(2k\). By polar
integration the density of \(s_j\) is proportional to
\(y^{-1/2}(1-2y/k)^{(k-3)/2}\) on \((0,k/2)\). The normalizing integral
is bounded above and below by constants. The density is at most
\(Cy^{-1/2}e^{-y}\) and is comparable to this for \(1\le y\le A_1D+2\)
by \(D^2\le k\). For the exceptional set \(\mathcal E\) this gives \[
 \mathbb P(\mathcal E)\le Ce^{-ck}+Ck e^{-A_1D},\qquad
 \mathbb E\sum_{i:\theta_i\in\mathcal E}r(t_b,\theta_i)U_i/m
 \le Ck\sqrt{\mathbb P(\mathcal E)}.
\] Hence the sampled exceptional mass at restart is at most
\(e^{-A_2D}\) with high probability for any fixed \(A_2\) by the second
moment of \(r(t_b)\), Cauchy-Schwarz and Markov's inequality, taking
\(A_1>2A_2+4\). We take \(A_2\) large enough to absorb bounded log
growth through \(t_s=O(D)\) and leave at most \(e^{-2D}\). The speed
bound here follows from (D.2), (D.3) and field error at most one,
independently of \(A_1\).

With probability tending to one the following bounds hold for the
sampled restart masses.

\begin{itemize}
\tightlist
\item
  Each unit integer bin \([y,y+1)\) meeting \([\eta D,A_1D]\) has tail
  mass at most \(k^C e^{-y}\), and all tail labels have
  \(s\le L_m+C\log k\). Indeed the expected bin mass is at most
  \(Ck^2e^{-y}\), and the maximum follows by a union bound over \(mk\)
  coordinates. Apply Markov's inequality with a factor \(k^3\) for the
  bins.
\item
  For every \(j\) and both signs there are at least
  \(c m D^{-1/2} e^{-h_*} k^{C_1}\) labels with that sign of \(v_j^0\)
  and \(s_j\) in the unit interval starting at \(h_*-C_1\log k\),
  satisfying the projection and subset conditions, \(1/2\le U_i\le2\),
  \(\max_{l\ne j}(v_l^0)^2\le C\log k/k\) and
  \(\sum_{l\ne j}(v_l^0)^4\le C/k\). Indeed conditional on \(s_j\) the
  remaining normalized direction is uniform. The last two tests succeed
  jointly with probability at least \(1/2\) by the coordinate tail and
  the fourth moment \(3/((k-1)(k+1))\) on that sphere. The projection
  and radius are independent of \(v^0\), and the absolute subset
  exclusion is negligible compared with the interval probability. The
  sign costs a factor two. Since \(m\ge e^{h_*}\) and
  \(D^{-1/2}\ge k^{-1/4}\), taking \(C_1=7\) makes each mean count at
  least \(k^5\) eventually. The variance is at most the mean, so the
  probability that any count falls below half its mean is at most
  \(8k/k^5\). Call these labels selected. Each contributes at least
  \(ck/m\) at restart and their total on each pole is at least
  \(e^{-h_*-C\log k}\).
\end{itemize}

These sets are defined by the original labels and radii throughout. Each
real mass at restart differs from its comparison mass by a factor
\(1+O(m^{-1/5})\). The direction error is \(O(m^{-1/5})\) in Euclidean
norm, hence also for the normalized teacher projection on ordinary tail
labels by the lower bound on \(p\). This is an additive estimate on
coordinates.

\paragraph{Arrival at the teacher lines}

Use the sampled restricted background for the comparison up to \(t_s\).
Stop at the first contact of the total real mass outside the background
with \(e^{-.95\lambda D}\), the joint background distance with
\(k^{-10}\) or a background relative error with \(k^{-2}\). The initial
inequalities are strict for \(\lambda\ll\eta\). The connecting segments
have normalized teacher squares \(O(q)\). The curvature and absolute
field there are at most \(C((1+t)^{-1}+q)\) by (B.9) and (D.3), with
integral \(O(\log k)\). In (D.1) the nonlinear coefficient costs
\(O(k^{-2})\) per unit time up to contact. Integrating first the squared
distance, then each relative inequality, bounds both errors by \[
 k^C(m^{-1/5}+e^{-D/5}+e^{-.95\lambda D}).
\] Here the omitted mass for (D.1) is the entire mass outside the
background. This excludes the two distance tests and bounds the errors
in value and angular velocity seen by every row by \(e^{-.9\lambda D}\),
for sufficiently small \(\lambda\). The exceptional mass is therefore at
most \(e^{-2D}\).

We give the travel estimates both for real tail rows up to this stop and
for rows driven passively from the sampled restart by the deterministic
background through \(t_s\). Call the latter proxy rows. They use
\((\theta_i,U_i)\) and the deterministic continuum at restart,
independently of the real trajectory after initialization. Write
\(E_d=e^{-.9\lambda D}\). For \(\varphi=\arcsin p\), (D.2) gives \[
 \varphi'\ge(n-Cq)\sin\varphi\cos\varphi-E_d .
\] Indeed the unperturbed derivative of \(\log(p/\sqrt{1-p^2})\) is
\(1-b_j+c_o\) plus the nonnegative weighted average of
\(H'(pv_j)/(pv_j)\) and an \(O(q)\) error. Here the \(b_j\) agree. The
scalar solution without the additive error has odds comparable to the
background odds by (D.3), since the background log odds derivative is
\(n+O(q)\) and \(qt_s\le100\). The scalar Lipschitz coefficient has
integral \(O(\log k)\) since \(n\le C((1+t)^{-1}+q)\). Starting the
comparison angle at the row's restart angle, the positive part of its
excess over \(\varphi\) is at most \(k^C t_s E_d\) by Gronwall's
inequality. This uses the angle inequality only for \(0<p<1\) and
excludes contact with \(p=0\). At \(p=1\) the excess is zero.
Consequently \[
 p\ge c,\qquad 1-p^2\le C((1+t)^{-1}+q).
                                                               \tag{D.4}
\] In the normalized projection the common scalar and quadratic terms
cancel. With \(F(y)=H'(y)/y\) the teacher velocities are \[
 v_j'=v_j\left(F(pv_j)-\sum_l v_l^2 F(pv_l)+O(1/k)\right)+O(E_d)
                                                               \tag{D.5}
\] by the improved quotient bound. Put \(x=\max_j v_j^2\). Up to a small
fixed \(x_0\), the expansion \(F(y)=y^2/6+O(y^4)\) gives almost
everywhere \[
 x'\le x^2/3+C x^3+C x/k ,
\] since \(x\ge1/k\). For a tail label \(s\ge\eta D\), the initial
maximum modulus is of order \(\sqrt q\) by the restart bounds, so the
additive coupling error is \(o(q)\) relative to that maximum. Start the
equality solution at \(x(0)=(2s/k)(1+O(q))\) and denote its time to
\(x_0\) by \(t_*\). By scalar comparison the row cannot reach \(x_0\)
earlier. Its reciprocal speed differs from \(3/x^2\) by at most
\(C(1/x+1/(kx^3))\). Thus \[
 t_*=\frac{3k}{2s}+O(\log k+k/D^2)=\frac{3k}{2s}+O(\log k).
                                                               \tag{D.6}
\] The initial relative error costs \(O(qk/s)=O(1)\). The integral of
the scalar solution up to \(t_*\) is \(O(\log k)\) by its lower speed
\(x^2/3\).

Write \(U=\sum_j H(u_j)\). By (D.2), (D.3),
\(\int_0^{t_s}|h+U|\le C\log k\) along any path. We have \(U\le\beta x\)
and \(U\le\beta\). Consequently \[
 \log(r(t)/r(0))\le4\beta(t-t_*)_++C\log k .
                                                               \tag{D.7}
\] For each unit of time after \(t_*\) with \(\max_j u_j^2\le.99\) one
can subtract \(.04\beta\) since then \(\sum_j u_j^4\le.99\).

For a selected label the designated square \(z=v_j^2\) reaches \(x_0\)
by \(3k/(2s)+O(\log k)\) if the interval lasts that long. In fact (D.5)
keeps each other modulus below twice its starting value plus
\(e^{-.85\lambda D}\) until that hit and for any fixed additional
duration within the interval. Up to such a contact the upper relative
coefficient \(C(v_l^2+1/k)\) has integral \(O(t_s\log k/k)=o(1)\) and
the integrated additive error is \(O(t_s E_d)\). The other fourth powers
thus sum to \(O(1/k)\). By (D.4), (D.5), \[
 z'\ge p^2z^2/3-Cz^3-Cz/k-C E_d\ge c z^2
\] while \(z(0)/2\le z\le x_0\), using \(kz(0)\to\infty\) and small
\(x_0\). This excludes exit at the lower end. Integrating the upper
bound for \((1/z)'\) gives \(1/z(t)\le1/z(0)-t/3+O(\log k)\) because the
integrals of \(1-p^2\), \(z\), \(1/(kz)\) and \(E_d/z^2\) are
respectively \(O(\log k),O(\log k),O(k/s^2),o(1)\). From \(x_0\) to
\(.995\) the leading speed \(2z(1-z)F(p\sqrt z)\) is bounded below by a
positive constant and the error is \(O(1/k)\). By (D.6) the time is
already at least \(c k/D\), so (D.4) gives raw square at least \(.99\).
The leading sign is preserved by the lower bound on \(z\).

Any tail row entering this cap has passed \(x_0\) and hence has
\(\ell,1-b_j=O(q)\) at entry and subsequently. In the background field
the transverse coordinates have log speeds relative to the leader
bounded above by a negative constant. The leader gains at least
\(.99/6\) in \(F\), each other teacher gains at most \(.01(\pi/2-1)\),
and the complement has no such term. The remaining differences are
\(O(q)\). Thus the ratio \(w\) of transverse norm to leader modulus
satisfies \(w'\le-cw+C E_d\), also in upper derivative form at zero. The
cap persists and \(\beta-U\) has bounded integral after entry since
\(|\nabla U|\le C\), the distance to the pole is at most \(Cw\), and
\(t_s E_d=o(1)\). Before entry \(U\ge0\). This gives for selected rows
provided the stopped interval extends to \(t_s\) \[
 \log(r(t_s)/r(0))\ge4\beta(t_s-3k/(2s))-C\log k .
                                                               \tag{D.8}
\]

To exclude the mass stop, sum (D.7) over the bins. Up to \(t_*\) a row
grows by at most a polynomial. For \(t>t_*\) the mass at \(t\)
contributed by rows in a bin with this property is at most
\(k^C\exp(4\beta t-\inf_{\rm bin} f)\), where the infimum is over the
tail range and \[
 f(s)=s+6\beta k/s=2h_*+(s-h_*)^2/s .
\] Rounding costs \(O(1)\) since \(s\ge\eta D\) and \(k/D^2=O(1)\).
Hence the total tail mass through \(t_s\) is at most
\(k^C(e^{-\eta D}+e^{-\lambda D})\), strictly below the stop even with
the exceptional mass added. All estimates now hold through \(t_s\).

Assign each tail row entering a cap by \(t_s-\eta D/(32\beta)\) to that
signed pole. Use the same rule separately on proxy rows. Rows with
\(t_s-t_*<\eta D/(16\beta)\) have total mass at most \(e^{-\eta D/2}\)
by (D.7), since the extra growth exponent is at most \(\eta D/4\)
against the initial cost \(\eta D\). Among the others any row missing
the deadline spends at least \(\eta D/(32\beta)\) after \(t_*\) outside
the caps and thus saves at least \(\eta D/800\) in (D.7). For selected
rows \[
 t_s-3k/(2s)=(h_*-\lambda D)/(4\beta)+O(\log k),
\] so they enter before the deadline for small \(\eta,\lambda\).
Combining (D.8) with their restart mass and using cap contraction gives,
for the actual grouped masses \(a_j^\pm\) and \(a_j^s=a_j^++a_j^-\), \[
 \begin{gathered}
 k^{-C}e^{-\lambda D}\le a_j^\pm\le a_j^s\le k^C e^{-\lambda D},
 \qquad M\le e^{-(\lambda+\kappa)D},\qquad
 \text{angle to the assigned pole}\le e^{-.8\lambda D},\\
 J_{\rm bg}+\max_{\rm bg}\Delta_i\le 2 e^{-.9\lambda D}.
 \end{gathered}                                                 \tag{D.9}
\] Here \(M\) now counts only ungrouped rows outside the background, and
\(J_{\rm bg}\) includes \(b-b_0\). The tail bounds hold for proxies as
well, with omission measured just on the proxy tail. Choose \(\kappa\)
below half the smaller fixed mass saving and \(\lambda\) small enough
for \(\kappa>4\lambda\), the contraction estimate and the deterministic
continuation below. All choices of \(\eta,A_2,A_1\) and the travel
constants can precede this choice.

\paragraph{Independence and the largest row}

We show that for any fixed \(R>0\) one can choose \(A\) so that with
high probability \[
 \max_j |d_j^s|/a_j^s\le k^{-R},\qquad d_j^s=a_j^+-a_j^- .
                                                               \tag{D.10}
\] The groups defined by the joint flow may depend on all initial signs.
We first control the error in using the proxy groups.

Fix \(\nu>0\) sufficiently small compared with \(\eta\). Discard tail
labels whose second largest \((v_j^0)^2\) exceeds \(\nu q\) for this
comparison. For a fixed \(j\), conditional on \(s_j\) in a specified bin
and without conditioning on maximality, the remaining normalized
direction is uniform. The probability of a specified second square
exceeding \(\nu q\) is at most \(C e^{-c\nu D}\) by the sphere tail.
Thus the expected sampled mass of these labels in bin \(y\) is at most
\(C k^3 e^{-y-c\nu D}\), using the restart density bound on the tail and
summing over ordered pairs. Taking \(0<c_\nu<c\nu\) and applying
Markov's inequality gives simultaneous sampled bin mass bounds
\(k^C e^{-y-c_\nu D}\). By (D.6), (D.7) and the bin sum the discarded
mass at \(t_s\) is at most \(e^{-(\lambda+c')D}\) for both evolutions,
for some \(c'>0\).

For each remaining proxy the leading square \(z\) starts above
\(\eta q\). The other moduli stay at most twice their starting values up
to the hit of \(x_0\) and for a fixed additional duration within the
interval. Indeed up to first contact the upper relative speed in (D.5)
with zero additive error has integral at most \(C(\nu q+1/k)t_s\),
smaller than \(\log 2\) for small \(\nu\). Their fourth powers sum to at
most \(C\nu q\). Hence \[
 z'\ge p^2 z^2/3-Cz^3-Cz(\nu q+1/k)\ge c z^2
\] up to \(x_0\) by first working above \(z(0)/2\). The leader stays
largest and \(\int z=O(\log k)\) up to that hit or the endpoint. From
\(x_0\) to any fixed level below one takes bounded time if available, by
the leading speed following (D.7) with error \(O(\nu q+1/k)\). In view
of (D.4), (D.6), a level sufficiently close to one places the proxy in
an arbitrarily small fixed neighbourhood of the pole, where it stays by
cap contraction.

For a unit tangent \(\xi\) the upper bound for
\(\nabla_s^2(-h)[\xi,\xi]\) is \[
 C((1+t)^{-1}+q+\max_j u_j^2).
\] Indeed in (D.2) discard the negative projected ambient Hessian of
\(-V\) by convexity and use \(u\cdot\nabla V=O(q)\). For \(U\) use the
spherical Hessian formula \[
 \nabla_s^2 U[\xi,\xi]=\sum_j H''(u_j)\xi_j^2-\sum_j u_j H'(u_j)
\] with pole values taken by continuity. Use \(H''(y)=O(y^2)\) for
\(|y|\le1/2\) and \(\xi_j^2\le1-u_j^2\) for the at most four larger
coordinates. Near a pole the projected second derivative of its \(H\)
term is \(O(\sqrt{1-u_j^2})\), and the spherical correction tends to
\(-H'(1)=-(\pi/2-1)\). The other teacher terms are small there. Thus
after time \(c k/D\) the Hessian of \(-h\) has a strictly negative upper
bound in a sufficiently small fixed pole neighbourhood.

For each remaining label stop the angular distance between the real row
and its proxy at \(k^{-2}\). The first variation of distance along the
joining short geodesic bounds its upper derivative by the supremum of
this Hessian on the arc times the distance, plus \(C E_d\). This follows
by integrating the tangential derivative of the field along the arc, and
by the velocity bound at coincidence. The maximum square on the arc
changes by \(O(k^{-2})\) from the proxy value. The positive rate
integral is \(O(\log k)\) before \(x_0\), bounded during the transition
and zero once the proxy is in a smaller pole neighbourhood. Gronwall's
inequality with the restart error \(O(m^{-1/5})\) excludes contact and
gives distance at most \(e^{-c''D}\). The log mass ratio has the same
bound with a smaller \(c''>0\) by integration, since (D.2), (D.3) and
the derivative quotients bound the spherical gradient uniformly.

When both rows are grouped their poles therefore agree. When only one is
grouped the other contributes to the omitted mass and their masses are
comparable. A common group contributes at most \(C e^{-c''D}\) times its
proxy mass to the absolute error from matched rows. The total error from
unmatched rows is at most a constant times the two omitted masses. Thus
the sum of absolute errors is at most \[
 C k^{C+1}e^{-(\lambda+c'')D}+C e^{-(\lambda+\kappa)D}
      +C e^{-(\lambda+c')D},
\] where the last term accounts for the discarded labels. We obtain \[
 \sum_j |d_j^s-\widetilde d_j|\le e^{-(\lambda+c_1)D}
                                                               \tag{D.11}
\] for some \(c_1>0\), where \(\widetilde d\) is the signed mass vector
of the remaining grouped proxies.

The chi-square exponential moment at \(1/4\) and a union bound give
\(\max_i U_i\le C(1+L_m/d)\) with high probability. By (D.6), (D.7) and
\(s\le L_m+C\log k\), the largest proxy tail mass is at most \[
 k^C(1+L_m/d)
 \left[e^{-L_m}+e^{-\lambda D}
 \exp\left(2h_*-L_m-\frac{h_*^2}{L_m+C\log k}\right)\right].
                                                               \tag{D.12}
\] The first term covers \(t_s\le t_*\). For \(t_s>t_*\) use the second
term regardless of cap entry. Since \(h_*\le L_m\), replacing
\(L_m+C\log k\) in the denominator by \(L_m\) costs at most \(C\log k\)
in the exponent. The exponent is therefore at most \[
 -\frac{(L_m-h_*)^2}{L_m}+C\log k .
\] If \(D=L_m<\sqrt k\), the saving before the logarithmic cost is at
least \(A^2\log(2k)\) because \((L_m-h_*)^2\ge A^2\sqrt k\log(2k)\) and
\(L_m<\sqrt k\). Here \(1+L_m/d\le2\). If \(D=\sqrt k\), it is at least
\((1-\sqrt{6\beta})^2 L_m\). This linear saving absorbs any fixed power
of \(k\) and the multiplier \(1+L_m/d\), even for arbitrarily large
widths. Also \(L_m-\lambda D\ge(1-\lambda)L_m\). Thus the bound in
(D.12) is at most \(k^{-R_1} e^{-\lambda D}\) for any fixed \(R_1\) on
choosing \(A\) sufficiently large.

Condition on the individual unoriented initial lines and radii. Proxy
membership, unsigned destination and mass are fixed, since the
deterministic fields commute with antipodal reversal. The orientations
are conditionally independent fair signs by the product Gaussian law. In
particular the remaining signed proxy contributions are independent
centred vectors on this conditioning, even when several rows are sent to
the same line. The total and maximum proxy mass bounds can be tested on
these conditioning data alone. On their event, \[
 \mathbb E\big[|\widetilde d|^2\mid\text{lines and radii}\big]
   =\sum_{\rm retained\ grouped\ proxies} r_i(t_s)^2
   \le k^{C-R_1}e^{-2\lambda D}.
\] If \(k^{-C_2}e^{-\lambda D}\) is the lower bound in (D.9), take
\(R_1>C+2R+2C_2+4\). Conditional Markov's inequality at norm
\(\tfrac12 k^{-R-C_2}e^{-\lambda D}\) gives failure probability
\(o(1)\). Intersecting afterwards with (D.9), (D.11) proves (D.10). No
sign independence is asserted for the actual groups.

\paragraph{Growth of the sign imbalance}

At \(t_s\) adjoin the actual totals \(a_j^s\) as line masses to the
deterministic background. Evolve this reference by the even equations.
We specify the deterministic continuation used from II. Allow all
initial vectors with \(|\log a_j^s+\lambda D|\le C_3\log k\) for the
fixed constant required by (D.9). They meet the mass conditions of
(B.13), (B.14) with all indices in the set there. Indeed the largest log
mass minus the smallest is at most \(2C_3\log k\) and
\(W_0,J_1\asymp\log k\). The background is exactly the one of (B.11),
and \(h_c\) of II equals \(h_*\). The constants in the deterministic
estimates are uniform over these vectors.

Measure time from the addition. Up to the first hit \(T_p\) of
\(\max_j a_j=k^{-10}\) the estimates from (B.19), (B.20) leading to
(B.21) give \[\begin{gathered}
 |\ell|+n+\max_j|1-X_j|=O(q),\qquad
 \max_{\rm bg,\,j}u_j^2=O(q),\\
 (\log a_j)'=4\beta+O(q),\qquad
 T_p=\lambda D/(4\beta)+O(\log k).\end{gathered}\tag{D.13}\] Indeed the axis rate is \(2[\ell+(1+2\beta)(1-a_j)-b_j-2V(e_j)]\).
The addition changes mass by \(o(q)\), and the estimates preceding
(B.21) hold up to the earlier of the hit and \(\lambda D/(2\beta)\) for
sufficiently small \(\lambda\). The integrated rate error is then
\(O(qD)=O(1)\). At the proposed upper time the leading increment would
be \(2\lambda D\), forcing the hit earlier. At the hit
\(k^{-C}\le a_j\le k^{-10}\), \(b_j=1+O(q)\) and the log spread is
\(O(\log k)\). With \(v=t-T_p\) the estimates (B.23), (B.27), (B.29)
give \(a_j\le2\) and \[
 |\ell|+\max_j |1-a_j|+\max_j b_j+n
 \le C/(1+(v-W)_+),\quad W=O(\log k),\qquad 0\le v\le k^{100}.
                                                               \tag{D.14}
\] Here \(W=t_0+J_2\) in II, with \(t_0=O(W_0)\) by the growth argument
after (B.23). The background densities are polynomially bounded
throughout. Before \(T_p\) this follows from (D.2), (D.13), and
subsequently from the bounds before and in (B.29), since
\(J_2=O(J_1)=O(\log k)\) there. Thus the simultaneous sampling estimate
applies through the common endpoint \(t=k^{100}/2\) measured from
addition, including the sample dependent choice of initial vector. These
moment estimates are used solely on the even reference.

Use the sampled background of this reference. Place each grouped
comparison row on its assigned signed pole at its actual mass at
grouping, and keep \(b=b_0\) in the comparison. All these rows follow
the prescribed even field. For a comparison row on line \(j\) its mass
at time \(t\) is its mass at grouping times \(a_j(t)/a_j^s\), since the
even field has identical values at opposite poles and zero angular
velocity there. Each group reproduces its even line output exactly and
its comparison pole fractions stay fixed. Its contribution to the
product discrepancy, summed over lines, has norm \[
 N_{\rm pole}(t)=\mu^{-1}\left(\sum_j(a_j(t)d_j^s/a_j^s)^2\right)^{1/2}
 \le C k^{1/2-R} a_{\max}(t),\qquad a_{\max}=\max_j a_j .
                                                               \tag{D.15}
\] In particular (D.13) gives
\(N_{\rm pole}(t)=e^{4\beta t+O(qt)}N_{\rm pole}(0)\) up to \(T_p\). Its
amplification there is \(e^{\lambda D+O(\log k)}\). When \(a_j\) reaches
a fixed positive level, the absolute signed comparison mass on that line
has grown by a factor \(1/a_j^s\) times that level. The fractional
imbalance is unchanged. We use \(N\le e^{-D/5}+N_{\rm pole}\) with its
time dependence below.

The comparison mass is \(O(k)\) since the reference mass is at most
\(2k\) and the even mean bounds the sampled background mass error by
\(e^{-D/5}\). The real mass bound already holds. Initially
\(J_0\le e^{-.89\lambda D}\), because the cost of moving the grouped
rows is at most \(e^{-.8\lambda D}\sqrt{\sum_j a_j^s}\) in addition to
the background distance in (D.9). Every retained relative error is at
most \(2e^{-.8\lambda D}\).

Up to \(T_p\) stop at \(J_0=k^{-10}\), \(M=k^{-10}\) or any
\(\Delta_i=k^{-2}\). By (D.2), (D.13) we have \(h\ge-\beta-O(q)\)
everywhere, \(h=-\beta+O(q)\) on axes and \(|h|=O(q)\) on the
background. The field error in (D.1) is \(o(1)\) up to contact for large
fixed \(R\). Hence \[
 M(t)\le e^{-(\lambda+\kappa)D+(4\beta+o(1))T_p}\le e^{-\kappa D/2}.
\] On background segments (B.9) gives curvature \(O(q)\). On pole
segments it is at most \(2\beta+C(q+k^{-2})\). To see this, the negative
row Hessian has blocks \(-2h\), \(-\nabla_s h\) and
\(-2hI-\nabla_s^2 h\). At distance \(O(k^{-2})\) from the axis, (D.2)
and (B.5) give radial block \(2\beta+O(q+k^{-2})\) and off-diagonal norm
\(O(q+k^{-2})\). The tangential block is smaller than the radial scalar
times the identity by a fixed positive multiple of the identity, since
\(\nabla_s^2(-h)\le[-(\pi/2-1)+O(q+k^{-2})]I\) there. This uses the
projected derivative estimate before (D.11), with \(a_j\le k^{-10}\) and
the favourable sign of the projected Hessian of \(-V\). This proves the
claimed bound. In particular the positive part of
\(\mathcal A_i+2h(\widehat Y_i)\) in (D.1) can be bounded by
\(C(q+k^{-2})\) on all segments.

The squared distance has upper rate \(4\beta+o(1)\) including the
nonlinear terms. For \(0\le s\le t\le T_p\), \[
 a_{\max}(s)\le a_{\max}(t)e^{-(4\beta-Cq)(t-s)}
\] by (D.13). Thus the convolution of \(a_{\max}^2\) with the squared
distance growth factor is at most \[
 a_{\max}(t)^2\int_0^t e^{(-4\beta+o(1))(t-s)}\,ds\le C a_{\max}(t)^2.
\] The remaining terms after taking square roots cost at most \[
 e^{(2\beta+o(1))T_p}
 \left[e^{-.89\lambda D}+C\sqrt{T_p}(e^{-D/5}+e^{-\kappa D/2})\right]
 \le e^{-.3\lambda D}.
\] We conclude that \[
 J_0(t)\le e^{-.3\lambda D}+C k^{1/2-R}a_{\max}(t).
                                                               \tag{D.16}
\] In the relative inequality the integrated upper coefficient is
\(O(1)\) since \(qD\le1\). Using \(1+\Delta_i\le2\) and
\(\int_0^t a_{\max}(s)\,ds\le C a_{\max}(t)\) gives relative errors at
most \(e^{-.25\lambda D}+C k^{1-R}a_{\max}(t)\). All three stops are
excluded for large fixed \(R\).

From \(T_p\) to the common endpoint stop at \(J_0=k^{-300}\) or
\(M=k^{-300}\), choosing \(R\) large enough for strict initial bounds.
By (B.8) the global curvature and \(|h|\) are bounded by \[
 C(|\ell|+\max_j|1-a_j|+\max_j b_j+c_o)
\] with integral \(O(\log k)\) by (D.14). The integrated error in
omitted log growth is \(o(1)\) by (D.1), (D.15) and
\(k^{100}\sqrt k\,k^{-300}=o(1)\), for \(R>400\). The integrated
nonlinear coefficient in (D.1) is also \(o(1)\). In particular, writing
\(G_1\) for an upper bound on the integral of the displayed bound, we
have \[
 \sup M\le e^{4G_1+o(1)-\kappa D/2},\qquad
 \sup J_0\le e^{G_1+o(1)}
 \left[J_0(T_p)+Ck^{50}(e^{-D/5}+k^{1/2-R}+\sup M)\right].
\] The factor \(k^{50}\) bounds the square root of the duration. Thus \[
 \sup(M+J_0)\le k^{C_4}(e^{-cD}+k^{1/2-R})
\] up to the stop, for a fixed \(C_4\) independent of \(R\). Zero
omitted mass stays zero. Choose \(R>C_4+401\), then \(R_1\) and \(A\) as
above. This excludes both stops and gives error \(o(k^{-300})\)
throughout this last interval.

\paragraph{Entry and convergence}

At the common endpoint \(v-W\ge k^{100}/3\) for large \(k\). By (D.14)
the prescribed residual has norm at most \[
 \sqrt{\pi/2}\left(\sum_j|1-a_j|+\sum_j b_j+kn\right)\le C k^{-99}.
\] The joint discrepancy is at most \(C(\sqrt k J_0+M+N)=o(k^{-100})\).
Thus \(\mathcal L\le C k^{-198}\le\epsilon_0\) eventually. Original time
is \(O_B(\log d+k^{100})\) including the clock conversion, bounded by
\(d^C\).

For completeness let \(L\) be the half squared loss of the same rows in
the absolute value model and \(\zeta=b-b_0+p_z/2\). In original time
\(\mathcal L=L/4+|\zeta|^2/2\). In this sublevel
\(\sqrt{2L}\le\sqrt{8\epsilon_0}\le2^{-152}k^{-13}\) and the even mean
gives \(S\le k+1\). The even bound following (A.23) is
\(\|\nabla_Z L\|\ge2^{-78}k^{-7}L^{3/4}\). It holds in the actual
orientations since reversing a row preserves the even gradient norm. The
linear gradient is \(\zeta\) and the odd row gradient is
\(\sqrt{r_i}(I_d+u_i u_i^T)\zeta/2\). Consequently \[
 |\zeta|\le\|\nabla\mathcal L\|,\qquad
 \|\nabla_Z L\|/4\le(1+\sqrt S)\|\nabla\mathcal L\|.
\] Since \(\mathcal L^{3/4}\le L^{3/4}+|\zeta|\) here,
\(\|\nabla\mathcal L\|\ge c_k\mathcal L^{3/4}\) for some \(c_k>0\). Loss
dissipation forces loss to zero and differentiation of
\(\mathcal L^{1/4}\) bounds the remaining path length by
\(4\mathcal L^{1/4}/c_k\). A zero loss is stationary. This length
includes motion of \(b\), so all parameters converge and continuity
gives a fit. In particular
\(b_\infty=b_0-\tfrac12\sum_i |z_i(\infty)| z_i(\infty)\).

The choices are compatible. Fix the restart coefficient, \(\eta,c_5\),
the exceptional mass exponent and \(A_1\) first. The cap estimates allow
\(\kappa\) and then \(\lambda\) to be fixed as above, also meeting the
requirement preceding (B.21). The exponents in (D.9) now fix the
admissible range for the continuation. Since \(W_0,J_1\asymp\log k\),
the smallness requirements in II for \(W_0/D\) hold eventually for any
fixed constants. The deterministic continuation and \(C_4\) are
independent of \(R,R_1,A\). Choose these three in that order. The
bounded range and the uniform comparison impose fixed lower bounds on
\(P\) depending only on \(B\).

For example, let \(x=\log d\) and \(k=\lfloor x^3/(3\log x)\rfloor\).
Then \(k\log(2k)\le x^3\) eventually, yet \(h_*/x\to\infty\). The two
width conditions both apply in this range.

Finally take one \(P\) satisfying the preceding lower bounds on \(P\)
and \(P>\sqrt{6\beta}\). For \(k\le(\log d)^2\) the width bound on
\(L_m\) has right hand side at most \[
 \sqrt{6\beta}\log d+A\sqrt{\log d}\sqrt{\log(2(\log d)^2)}
 =(\sqrt{6\beta}+o(1))\log d .
\] The dimension condition also holds eventually. This proves the stated
consequence with the same \(P\).

\section{Proof of Theorem~\ref{thm:local}: a loss threshold independent of $k$, $d$ and $m$}\label{app:E}
Let \(X\) be standard Gaussian in \(\mathbb R^d\), \(1\le k\le d\), and
let \(e_1,\ldots,e_k\) be orthonormal. Use any finite number of rows
\(z_i\in\mathbb R^d\) and either pair of functions \[
\begin{array}{c|c|c}
 &f& f_*\\ \hline
\text{absolute value}&\sum_i |z_i|\,|z_i^TX|&\sum_a |e_a^TX|\\
\text{ReLU}& b^TX+\sum_i |z_i|(z_i^TX)_+&
 b_*^TX+\sum_a(e_a^TX)_+
\end{array}
\] where \(b_*\) is arbitrary. Use \(\mathcal L=\mathbb E(f-f_*)^2/2\)
and Euclidean gradient flow in all student parameters, including \(b\)
when present.

\textbf{Theorem E.1.} There are absolute constants \(c,c',C>0\) such that at
every parameter with \(\mathcal L\le c\), \[
 \|\nabla\mathcal L\|\ge c' k^{-\alpha}\mathcal L^{3/4},
 \qquad
 \alpha=\begin{cases}1/4&\text{absolute value},\\3/4&\text{ReLU}.\end{cases}
\] From any time \(t_0\) in this sublevel the parameters converge to an
exact fit and \[
 \mathcal L(t)\le
 [\mathcal L(t_0)^{-1/2}+(c')^2 k^{-2\alpha}(t-t_0)/2]^{-2}
 \quad(t\ge t_0),
\] with value zero for zero initial loss. In particular reaching
\(2^{-584}k^{-110}\) takes at most \(Ck^{113/2}\) additional time.

\subsection{Proof}

Use \(C\) for increasing absolute upper bounds. Write
\(\phi(x)=|x^TX|\), \(\mu=\sqrt{2/\pi}\), \(\bar f=f-\mathbb Ef\),
\(F(x)=\overline{\phi(x)}=\phi(x)-\mu|x|\). Put \[\begin{gathered}
 w_i=|z_i|z_i=r_i u_i,\quad r_i=|z_i|^2,\quad S=\sum_i r_i,\\
 G=\sum_i\phi(w_i),\quad G_*=\sum_a\phi(e_a),\quad
 g=G-G_*,\quad\delta=\|g\|_2,\quad L=\delta^2/2 .\end{gathered}\] Here \(u_i=z_i/|z_i|\) for nonzero rows. Zero rows have zero output
and derivative and are omitted. For \(x\ne0\) the Gaussian \(L^2\)
derivative is \(D\phi(x)y=\operatorname{sign}(x^TX)y^TX\) by dominated
convergence, with the difference quotient error dominated by \(2|X|\)
for unit increments. It is homogeneous of degree zero under positive
dilation. The row derivative at zero follows from
\(\|\phi(w_i)\|_2=r_i\).

We first work with \(L\), freely reversing individual rows by orthogonal
changes of parameters. For \(0<\delta\le c_0\) we will construct a
parameter vector \(D\) such that \[
 \|g-DG[D]\|_2\le .8\delta,\qquad
 \|D\|^2\le C\sqrt k\,\delta .                                      \tag{E.1}
\] Indeed \(\langle\nabla L,D\rangle\ge .2\delta^2\) then gives the
asserted even bound.

\paragraph{Kernel and moments}

For nonzero \(x,y\) put \(q=\widehat x\cdot\widehat y\), hats denoting
normalization. Then \[
 K(x,y)=\langle F(x),F(y)\rangle
 =\mu^2|x||y|J(q),\qquad J(q)=\sqrt{1-q^2}+q\arcsin q-1 .
\] For unit vectors at angle \(\theta\), the Gaussian planar squared
radius has mean two. Splitting at the zeros gives the integral of
\(|\cos t\cos(t-\theta)|\) over a period \(2\pi\) as
\(2(\sin\theta+(\pi/2-\theta)\cos\theta)\). This gives the formula
including collinear pairs by continuity or direct evaluation. Since
\(J'=\arcsin\), the series of \(J\) has positive even coefficients
starting with \(1/2,1/24\) in degrees two and four, by integrating the
binomial series of \((1-q^2)^{-1/2}\) twice. The sum at one is finite by
monotone convergence. In particular \(0\le J(q)\le Cq^2\).

For fixed unit \(y\), \(K(\cdot,y)\) has uniformly Lipschitz Hessian on
\(1/2\le |x|\le2\). Indeed with \(u=\widehat x\), \(v=y-qu\), its
gradient divided by \(\mu^2\) is \(uJ(q)+v\arcsin q\), and its Hessian
divided by \(\mu^2\) is \[
 |x|^{-1}\left[(|v|-1)(I-uu^T)+vv^T/|v|\right].
\] The last quotient extends by zero and is Lipschitz by its bounded
derivative away from zero and continuity through zero. The gradient
formula extends continuously, and integrating on lines across a pole
gives the displayed Hessian there as well (on the polar line the radial
second derivative is zero). The gradient is jointly Lipschitz in the two
unit directions since \(\arcsin q\) is \(\pi/2\) minus spherical
distance and that distance is bounded by \(\pi/2\) times chord length.

Squaring the uncentered residual using the series gives \[
 |S-k|+\sum_{j=2,4}\left\|\sum_i r_i u_i^{\otimes j}-\sum_a e_a^{\otimes j}\right\|_F
 \le C\delta .
\] Indeed the constant term is \(\mu^2(S-k)^2\) and each power
contributes its coefficient times \(\mu^2\) times the squared tensor
error. Thus \(D_a=\sum_i r_i u_{ia}^2(1-u_{ia}^2)\),
\(u_{ia}=u_i\cdot e_a\), has \(\ell^2\) norm at most \(C\delta\) by the
two diagonals.

Take the closed caps \(I_a\) about the lines \(e_a\) with
\(u_{ia}^2\ge(1+h_0^2)^{-1}\), \(h_0=1/16\), and let \(I_*\) be their
complement. They are disjoint by orthogonality. Orient both sides toward
\(e_a\) and write on \(I_a\) \[
 u_i=c_i(e_a+v_i),\quad v_i\perp e_a,\quad s_i=|v_i|\le h_0,\quad
 c_i=(1+s_i^2)^{-1/2},\qquad p_i=r_i c_i .
\] Put \(P_a=\sum_{I_a}p_i\), \(Z_a=\sum_{I_a}p_i v_i\),
\(E_a=\sum_{I_a}p_i s_i^2\), \(V=\sum_{a,i\in I_a}p_i v_i v_i^T\),
\(V_*=\sum_{I_*}r_i u_i u_i^T\). With Euclidean norms on families,
including vector families, \[
 \|P-\mathbf1\|_2+\|Z\|_2+\|E\|_2+\|V\|_F+\|V_*\|_F\le C\delta.       \tag{E.2}
\] In fact
\(\sum_{i\notin I_a}r_i u_{ia}^2+\sum_{I_a}r_i s_i^2\le C D_a\) by the
fixed cutoff. This gives the mass and square bounds from the quadratic
diagonal since \(|c_i^j-c_i|\le Cs_i^2\) for \(j=2,4\). Project the
fourth error with three slots fixed at \(e_a\) onto \(e_a^\perp\) in its
last slot. Outside the cap the norm contribution is bounded by
\(\sum_{i\notin I_a}r_i |u_{ia}|^3\), inside the result differs from
\(Z_a\) by at most \(CD_a\). These slices have sum of squared norms
bounded by the squared tensor norm. In the quadratic expansion the
coefficients \(\sum_{I_a}r_i c_i^2-1\) and \(\sum_{I_a}r_i c_i^2v_i\)
therefore have family norms \(O(\delta)\). Multiplying by \(e_a\) in one
slot preserves these norms after summation. The remaining matrix
\(V_*+\sum_{a,i\in I_a} r_i c_i^2v_i v_i^T\) has Frobenius norm
\(O(\delta)\) and dominates both \(V_*\) and \(V/2\). Here and below
\(0\preceq B\preceq A\) implies
\(\|B\|_F^2\le\operatorname{tr}(AB)\le\|A\|_F\|B\|_F\).

\paragraph{A common scale}

For \(t=h_0 2^{-l}\), \(l\ge0\), let \(m_a(t)\) be the sum of \(p_i\) in
\(I_a\) with \(t/2<s_i\le t\). Then \[
 \sum_{a,t} t^3m_a(t)^2\le C\delta^2 .                                 \tag{E.3}
\] Write \(\rho\) for the standard normal density and take
\(\chi(y)=16(y-1)^2(2-y)^2\) on \([1,2]\), zero elsewhere. Use the tests
\(t^{-2}\chi''(x/t)/\rho(x)\) in \(x=e_a^TX\). Their norms are at most
\(Ct^{-3/2}\) by integration on \([t,2t]\). They are mutually orthogonal
by disjoint interiors for one coordinate and by independence and zero
integrals against \(\rho\) for distinct coordinates. Conditional on
\(Y=X-xe_a\), each teacher is affine on this interval. Integration twice
by parts, using the vanishing endpoint values and first derivatives,
gives for student \(i\) with \(u_{ia}\ne0\) the pairing
\(2r_i|u_{ia}|\mathbb E\chi(-u_i^TY/(tu_{ia}))\), and zero otherwise.
All terms are nonnegative. On the specified shell the argument is normal
with standard deviation in \([1/2,1]\), so the expectation is bounded
below by an absolute positive constant by integration on \([5/4,7/4]\).
Bessel's inequality for the normalized tests proves (E.3).

For a small \(\epsilon\in(0,1/4)\) take a dyadic
\(h\le\min(\epsilon,1/32)\) from the same sequence. Put \[
 N_a=\{i\in I_a:s_i\le h\},\quad
 (R_a,M_a,A_a)=\sum_{N_a}p_i(1,v_i,s_i^2),\qquad B_a=P_a-R_a .
\] We can choose \(h\) simultaneously for all axes so that \[
 \|A\|_2/\sqrt h+\sqrt h\,\|M\|_2+h^{3/2}\|B\|_2\le\epsilon\delta,\quad
 \max_a|R_a-1|\le\epsilon .                                             \tag{E.4}
\] Indeed put \(d_a(t)=t^{3/2}m_a(t)\). The three quantities before
taking family norms are bounded respectively by \[
 \sum_{t\le h}(t/h)^{1/2}d_a(t),\qquad
 \sqrt h\,|Z_a|+\sum_{t>h}(h/t)^{1/2}d_a(t),\qquad
 \sum_{t>h}(h/t)^{3/2}d_a(t).
\] Zero slopes contribute only to mass. Each shifted sequence in the
scale index has joint \(\ell^2(a,h)\) norm at most \(\|d\|_2\) after
zero extension. The geometric weights are summable and
\(\sum_h h\le2h_0\). Thus the sum over \(h\) of the squares of the first
left side in (E.4) is at most \(C\delta^2\). Among the first
\(N>C/\epsilon^2\) eligible scales one works. With \(h_{\min}\) the last
of these scales,
\(\|R-\mathbf1\|_2\le(C+\epsilon h_{\min}^{-3/2})\delta\) by (E.2). Take
\(c_0\) sufficiently small for the second bound and
\(\sqrt{c_0}\le h_{\min}\). We specify \(\epsilon\) below with constants
independent of the scales.

\paragraph{Two tests on a cap}

For \(v\perp e_a\), \(s=|v|\le h\), put \[\begin{gathered}
 q_a(v)=\phi(e_a+v)-\phi(e_a)-D\phi(e_a)v,\quad
 w_a(v)=q_a(v)-\tfrac12Dq_a(v)v,\\
 b_a(v)=q_a(v)-(s/h)^2q_a(hv/s),\end{gathered}\] all zero at zero. Let \(Q_a,W_a,T_a\) be the sums of \(q_a,w_a,b_a\)
with weights \(p_i\) on \(N_a\), respectively, and
\(U^2=\sum_a\|Q_a\|_2^2\). We claim \[
 \|W_a\|_2\le .51\|Q_a\|_2,\qquad
 \|\bar T_a-Q_a\|_2\le C A_a/\sqrt h .                                   \tag{E.5}
\] Conditional on \(Y=X-(e_a^TX)e_a\), write \(l=|v^TY|\),
\(x=|e_a^TX|\). On the side opposite to \(v^TY\) and \(0<x<l\), the
functions \(q,w\) are \(2(l-x),l-2x\) and elsewhere zero almost surely.
For lengths \(l\le l'\) on the same side, integration in Lebesgue
measure gives products with integrals \[
 I_w=l^3/3,\qquad I_q=2l^2l'-2l^3/3,\qquad
 I_w\le I_q/4,\qquad \int |ww'|\le l^2l'\le I_q .
\] Here primes on functions denote the second interval. Opposite sides
have zero product. To account for the normal density integrate the
transverse Gaussian in the span of the two slopes, of dimension
\(n=1,2\) for nonzero slopes. At fixed transverse direction write the
radius as \(R\) and \(x=Ry\). The product and differential supply
\(R^3\), so integrating \(R^{n+2}\exp(-(1+y^2)R^2/2)\) gives the factor
\((1+y^2)^{-(n+3)/2}\) relative to using the coordinate density at zero.
On the common interval \(0\le y\le h\) this lies between \(1-5h^2/2\)
and one. Hence each \(w\) pairing is at most \[
 \frac{1/4+5h^2/2}{1-5h^2/2}<.51^2
\] times the corresponding \(q\) pairing for \(h\le1/32\). Sum with
positive weights.

The bounded density gives \(\|q_a(v)\|_2^2\le C\mathbb E l^3\le Cs^3\)
and \(\mathbb E q_a(v)\le Cs^2\). Subtracting the scaled triangles of
length parameter \(h\) costs \(C A_a/\sqrt h\) in norm and centering
costs \(CA_a\), proving (E.5). For \(y\perp e_a\) we also have \[
 \|Dq_a(v)y\|_2^2\le C\mathbb E[l(y^TY)^2]\le Cs|y|^2,\qquad
 |\langle\bar b_a(v),D\phi(e_a)y\rangle|\le Cs^2|y|.
\] The first follows from the sign change interval. For the second,
\(D\phi(e_a)y\) has zero mean, and the integral against one triangle is
bounded by \(C\mathbb E[l^2|y^TY|]\le Cs^2|y|\) by Cauchy-Schwarz. The
rescaled triangle has the same bound.

\paragraph{Pairings on different lines}

For either centered test \(\bar b_a(v),\bar w_a(v)\) with \(v=sn\),
\(s>0\), \(|n|=1\), let \(\Pi\) project onto
\(\operatorname{span}(e_a,n)\). Its pairing \(f_a(y)\) with \(\phi(y)\)
is obtained from \(f(t)=K(e_a+tn,y)\) by one of \[
 f(s)-f(0)-sf'(0)-(s/h)^2[f(h)-f(0)-hf'(0)],\qquad
 f(s)-f(0)-s(f'(s)+f'(0))/2.
\] Both vanish on quadratics, including lower degrees. The Taylor
remainders for value and derivative at \(t\) are bounded by \(Ct^3\) and
\(Ct^2\) times the Lipschitz constant of \(f''\). Thus
\(|f_a(y)|\le Chs^2|y|\) by the kernel regularity. Whenever
\(1/2\le |y|\le2\) and the correlations for \(0\le t\le h\) stay a fixed
absolute distance from \(\pm1\), \[
\begin{aligned}
 |f_a(y)|&\le Chs^2|\Pi y|^2,\\
 |\partial_z f_a(y)|&\le Chs^2(|\Pi y|\,|\Pi z|+|\Pi y|^2|z|),\\
 |\partial_z^2 f_a(y)|&\le Chs^2(|\Pi z|^2+|\Pi y|^2|z|^2).
\end{aligned}                                                             \tag{E.6}
\] Indeed \(J(q)=q^2 j(q)\) with smooth \(j\) on this compact interval.
In \(K(x,y)\) factor out \((x\cdot y)^2\). Three \(t\) derivatives
retain two factors bounded by \(C|\Pi y|\). Each \(y\) derivative may
replace one by a factor bounded by \(C|\Pi z|\). Derivatives on the
remaining smooth factor cost at most an absolute constant for unit
increments by the chain rule for norms and inner products. Absorb the
mixed product in the last bound by \(2ab\le a^2+b^2\).

For two tests at distinct axes with slopes \(sn,tm\) the pairing is
bounded in modulus by \[
 Ch^2s^2t^2\big((n\cdot e_b)^2+(m\cdot e_a)^2+(n\cdot m)^2\big).
\] Indeed the correlations are at most \(2h+h^2\) in modulus. Apply the
Taylor bounds successively, using the derivative of order three in each
variable. Each of the two numerator factors and its derivatives is
bounded by the sum of the three absolute inner products by expanding
\((e_a+\xi n)\cdot(e_b+\eta m)\). Put \[
 V_N=\sum_{a,i\in N_a}p_i v_i v_i^T,\quad
 D_A=\sum_a A_a e_a e_a^T,\quad H_0=D_A+V_N=\sum_{a,i\in N_a}p_i s_i^2\Pi_i ,
\] omitting zero slopes in the projection sum. The weighted cross bound
sums to at most
\(Ch^2(2\operatorname{tr}(V_N D_A)+\operatorname{tr}(V_N^2))\le Ch^2\delta^2\)
by (E.2), since \(V_N\preceq V\) and \(A_a\le E_a\). The same holds with
extra factors \(1/R_a,1/R_b\) by (E.4). Adding the diagonal blocks using
(E.5) and contraction under centering gives \[
 \left\|\sum_a\bar T_a\right\|_2\le U+C(\epsilon+h)\delta,\qquad
 \left\|\sum_a\bar W_a/R_a\right\|_2\le .51 U/(1-\epsilon)+Ch\delta .       \tag{E.7}
\]

We next show \[
 \left|\sum_a\left\langle\bar T_a,\,
 g-\sum_{I_a}p_i\phi(e_a+v_i)+\phi(e_a)\right\rangle\right|
 \le Ch\delta^2 .                                                         \tag{E.8}
\] The outside rows have angular separation at least
\(\arctan h_0-\arctan(h_0/2)>0\) from both test poles. Their cost by
(E.6) is at most \(Ch\operatorname{tr}(H_0 V_*)\). For another cap
\(b\ne a\) expand \(f_a(e_b+v_j)\) at \(e_b\) through degree one. The
correlations along the segments are bounded by \(h+h_0+hh_0\). With
\(d_b=e_b^TH_0 e_b\), the summed constant term after subtracting
teachers costs at most \(Ch\sum_b d_b|P_b-1|\). For the remainder use
\(|\Pi(e_b+\xi v_j)|^2\le2|\Pi e_b|^2+2|\Pi v_j|^2\) for
\(0\le\xi\le1\). The sum costs at most \[
 Ch\left(\sum_b d_b E_b+\operatorname{tr}(H_0 V)\right).
\] These bounds are \(O(h\delta^2)\) since
\(\|d\|_2\le\|H_0\|_F\le C\delta\).

In the linear term \(\partial_{Z_b} f_a(e_b)\) separate
\(J(q)=q^2/2+q^4 j_4(q)\). The second term retains at least three
projection factors by the proof of (E.6), and so costs at most
\(Ch\sum_b d_b|Z_b|\). For the first term the test yields
\(y^TH_i y/|y|\), where \(H_i\) is the functional on
\(\mu^2xx^T/(2|x|)\), \(x=e_a+tn\). It is supported on \(\Pi_i\) and has
operator norm at most \(Chs_i^2\) by the Taylor bound applied to unit
quadratic forms. Thus \(H=\sum p_i H_i\) over all near tests has
\(\|H\|_F\le Ch\|H_0\|_F\) since the sums of the positive and negative
parts are each dominated by \(ChH_0\). As \(Z_b\perp e_b\), including
all pairs gives \[
 \left|2\sum_b Z_b^T H e_b\right|\le 2\|Z\|_2\|H\|_F .
\] Deleting the same-axis terms costs at most \(Ch\sum_b A_b|Z_b|\).
This proves (E.8).

On its own cap the near sum minus teacher is
\(Q_a+(R_a-1)\phi(e_a)+D\phi(e_a)M_a\). The remaining cap rows and the
last two explicit terms together cost in the pairing at most \[
 C\sum_a [h A_a(B_a+|R_a-1|)+A_a|M_a|]\le C(\epsilon+h)\delta^2 .
\] Here we used the uniform pairing bound, the derivative estimate after
(E.5), \(|R_a-1|\le |P_a-1|+B_a\), and paired \(\|A\|_2/\sqrt h\) with
\(h^{3/2}\|B\|_2\) and \(\sqrt h\|M\|_2\). By (E.5) replacing
\(\bar T_a\) by \(Q_a\) against \(Q_a\) costs at most
\(C\epsilon\delta U\) in sum. Hence (E.7), (E.8) and Cauchy-Schwarz give
\[
 U^2\le\delta[U+C(\epsilon+h)\delta]+C\epsilon\delta U+C(\epsilon+h)\delta^2,
 \qquad U\le (1+C\epsilon)\delta ,
\] the latter by division by \(U\) when \(U>\delta\).

\paragraph{Centered derivatives}

Let \(\lambda_i=p_i/R_a\) on \(N_a\). For \(y_a\perp e_a\) we have \[
 \left\|\sum_{a,i\in N_a}\lambda_i
 [DF(e_a+v_i)-DF(e_a)]y_a\right\|_2^2
 \le C(h+\delta)\sum_a|y_a|^2 .                                           \tag{E.9}
\] Within each axis use Jensen, contraction under centering and the
derivative estimate after (E.5). This gives \(Ch\sum_a|y_a|^2\). For the
other pairs let \(x_i=u_i\), \(x_i^0=e_{a(i)}\) and form matrices
\(B,B^0\) of columns \(\sqrt{\lambda_i}x_i,\sqrt{\lambda_i}x_i^0\). Then
\(\|B^0\|_{\rm op}=1\) and \[
 (B-B^0)(B-B^0)^T\preceq C(D_A+V_N),\qquad
 \|B-B^0\|_{\rm op}\le C\sqrt\delta ,
\] by \(x_i-x_i^0=(c_i-1)e_a+c_i v_i\), \((1-c_i)^2\le s_i^2\) and
(E.4). In particular \(B\) has bounded operator norm. For either list on
each side, denoted \(\xi_i,\eta_j\), put \(q_{ij}=\xi_i\cdot\eta_j\).
Then \[
 \sum_{j:a(j)\ne a(i)}\lambda_j q_{ij}^2\le C(h^2+\delta)
\] uniformly in \(i\), and likewise for columns. Indeed the axis list on
the right gives at most \(h^2\) by orthogonality and the squared error
is bounded by \(\|(B-B^0)^T\xi_i\|^2\).

By homogeneity of \(DF\) use the unit lists in the mixed derivatives of
\(K\). Write \(y_i=y_{a(i)}\) for label indices and
\(Y_0^2=\sum_a|y_a|^2\). The quadratic kernel is \(\mu^2/2\) times the
matrix inner product of \(xx^T/|x|\) and its counterpart. Its derivative
feature at unit \(x\) is \[
 T(x,y)=yx^T+xy^T-(x\cdot y)xx^T .
\] The matrix \(\sum_i\lambda_i[T(x_i,y_i)-T(x_i^0,y_i)]\) has Frobenius
norm at most \(C\sqrt\delta\,Y_0\). For the first two terms multiply
\(B-B^0\) by the transpose of the matrix of columns
\(\sqrt{\lambda_i}y_i\), of Frobenius norm \(Y_0\), and transpose the
product. The last term vanishes at the axes. Multiply \(B\) by the
transpose of the matrix with columns
\(\sqrt{\lambda_i}(x_i\cdot y_i)x_i\), of squared norm at most
\(\max_a(A_a/R_a)Y_0^2\le C\delta Y_0^2\). Thus the full quadratic
contribution is at most \(C\delta Y_0^2\). Restriction to distinct axes
subtracts a sum of squared matrix norms, so this upper bound persists.

For the remainder \(q^4 j_4(q)\) each mixed derivative on distinct axes
is at most \(Cq_{ij}^2|y_i||y_j|\) in modulus, since
\(|q_{ij}|\le2h+h^2\) and at most two powers are lost. For each of the
four choices of lists, sum with \(\lambda_i\lambda_j\) using
\(2|y_i||y_j|\le |y_i|^2+|y_j|^2\) and the row and column estimates.
This costs \(C(h^2+\delta)Y_0^2\) and proves (E.9).

\paragraph{Approximation in the derivative range}

Write \(x_i=e_a+v_i\) now, \(m_a=M_a/R_a\), and set \[
 H_a=\sum_{N_a}\lambda_i\left[\phi(x_i)-\tfrac12D\phi(x_i)(v_i+m_a)\right],
 \qquad G_a=\sum_{N_a}\lambda_i\phi(x_i).
\] Expanding \(q_a\) and using \(\sum\lambda_i v_i=m_a\) gives \[
 \bar H_a-F(e_a)=\bar W_a/R_a
 -\tfrac12\sum_{N_a}\lambda_i[DF(x_i)-DF(e_a)]m_a .
\] By (E.4), (E.7), (E.9), \(\delta\le h\) and the bound on \(U\), the
sum of these errors has norm at most
\([.51(1+C\epsilon)/(1-\epsilon)+C\epsilon]\delta\).

Put \(\gamma_a=(\mu-\mathbb E H_a)/\mathbb E G_a\). The denominator is
at least \(\mu\) and \(|\gamma_a|\le CA_a\). Indeed
\(\mathbb E\phi(x_i)=\mu\sqrt{1+s_i^2}\) and
\(\mathbb E D\phi(x_i)(v_i+m_a)=\mu(s_i^2+v_i\cdot m_a)/|x_i|\), with
\(|m_a|^2\le A_a/R_a\) by Jensen. The centered correction satisfies \[
 \left\|\sum_a\gamma_a\bar G_a\right\|_2^2
 \le C\sum_{i,j}\lambda_i\lambda_j|\gamma_{a(i)}\gamma_{a(j)}|(u_i\cdot u_j)^2
 \le C\|\gamma\|_2^2 .
\] Indeed \(|x_i|\le2\), \(J(q)\le Cq^2\) and the full weighted row sums
are \(\|B^Tu_i\|^2\le C\) in the notation of (E.9). Use twice the
product bounded by the sum of squares. Thus
\(H=\sum_a(H_a+\gamma_a G_a)\) has the exact teacher mean and \[
 \|H-G_*\|_2\le [ .51(1+C\epsilon)/(1-\epsilon)+C\epsilon]\delta .
\] All constants here are independent of \(\epsilon,h,c_0\) under the
stated restrictions. First choose \(\epsilon\) so the bracket is below
\(.8\), then fix the first eligible scale and \(N\) in (E.4), then take
\(0<c_0\le1\) small enough for (E.4), \(\sqrt{c_0}\le h_{\min}\) and
\(S\le2k\) by the mean bound. The selected \(h\) can vary with the
configuration. Constants below may absorb fixed powers of
\(h_{\min}^{-1}\).

For \(w(z)=|z|z\) the derivative at a nonzero row is
\(J_i=\sqrt{r_i}(I+u_i u_i^T)\), invertible with
\(\|J_i^{-1}\|_{\rm op}\le r_i^{-1/2}\). In the oriented coordinates put
\[
 d_i=\lambda_i[(1+\gamma_a)x_i-(v_i+m_a)/2]\quad(i\in N_a),
 \qquad d_i=0\quad\text{otherwise}.
\] Since \(w_i=p_i x_i\) on the near rows and
\(D\phi(x_i)x_i=\phi(x_i)\), \(\sum D\phi(w_i)d_i=H\). Undoing a
reversal negates both \(w_i,d_i\), preserving the derivative value. As
\(J_i z_i/2=w_i\), take the parameter direction
\(D_i^{\rm par}=J_i^{-1}(w_i-d_i)\) on nonzero rows and zero elsewhere.
Its image is \(G-H\). On near rows its squared length is bounded by \[
 C r_i[(R_a-1)^2+\gamma_a^2+s_i^2+|M_a|^2]
\] by subtraction and (E.4). Since
\(\|R-\mathbf1\|_2+\|M\|_2+\|\gamma\|_2\le C\delta\) with the scales
fixed and \(\sum_{N_a}r_i\le 2R_a\), the sum costs at most
\(C(\delta^2+\sum_a A_a)\le C\sqrt k\,\delta\). Elsewhere the squared
length is \(r_i/4\) and \[
 \sum_{i\notin\cup_a N_a}r_i\le S-\sum_a R_a
 \le |S-k|+\sqrt k\,\|R-\mathbf1\|_2\le C\sqrt k\,\delta .
\] This proves (E.1) with \(D=D^{\rm par}\), hence
\(\|\nabla L\|\ge c' k^{-1/4}L^{3/4}\), also true at zero.

\paragraph{ReLU and flow}

Use the original signed rows and put \[
 \zeta=b-b_*+\tfrac12(\sum_i w_i-\sum_a e_a).
\] By \(t_+=(|t|+t)/2\) and orthogonality of even and odd functions, \[
 \mathcal L=L/4+|\zeta|^2/2,\qquad
 \nabla_b\mathcal L=\zeta,\qquad
 \nabla_{z_i}\mathcal L=\nabla_{z_i}L/4+J_i^T\zeta/2
\] with \(J_i=0\) at zero. Thus
\(\|\nabla L\|/4\le(1+\sqrt S)\|\nabla\mathcal L\|\). Choose
\(c\le\min(c_0^2/8,1/2)\) so \(\delta\le c_0\) in both models and
\(|\zeta|\le1\) for ReLU. Now \(\mathcal L^{3/4}\le L^{3/4}+|\zeta|\)
for ReLU. Using \(S\le2k\) and the trained linear gradient gives the
stated exponent \(3/4\) on \(k\) after decreasing \(c'\).

For completeness the vector field is locally Lipschitz. With
\(h(u)=\langle g,\phi(u)\rangle\) on the unit sphere, the even row
gradient is \(\sqrt{r_i}(2h(u_i)u_i+\nabla_s h(u_i))\) by radial and
angular differentiation. The kernel and its angular gradient are bounded
and jointly Lipschitz on unit pairs by the formulas above, including the
constant mode. Source rows carry squared length and the evaluated row
carries length, so local Lipschitz continuity through zero follows from
\(|y|\,|\widehat x-\widehat y|\le2|x-y|\) for nonzero vectors. The same
holds for \(J_i\) and hence the odd field. Local existence and
uniqueness follow, and zero rows stay zero. Along the solution
\(\dot{\mathcal L}=-\|\nabla\mathcal L\|^2\). The mean bound controls
\(S\) and the odd residual then controls \(b\), giving global existence
by continuation.

The sublevel persists. While the loss is positive, \[
 (\mathcal L^{-1/2})'\ge (c')^2 k^{-2\alpha}/2,\qquad
 -(\mathcal L^{1/4})'\ge(c'/4) k^{-\alpha}\|\nabla\mathcal L\| .
\] The first gives the decay bound and the stated time since
\(55+2\alpha\le113/2\). The second gives finite remaining path length in
the full parameter space. At zero loss the flow is stationary. Thus the
parameters converge and by continuity their limit fits exactly in
\(L^2\), hence everywhere by continuity of the functions and full
Gaussian support.

\section{Proof of Theorem~\ref{thm:data}: perturbed flows, finite samples and discrete steps}\label{app:F}
\subsection{Theorem}

Let \(B\ge1\) be fixed. There exists \(P=P(B)>0\) such that for each
\(A>0\) there exist \(T,H,C>0\) depending only on \(B,A\) with the
following properties. For integers \(1\le k\le d\) fix an orthonormal
system \(e_1,\ldots,e_k\) in \(\mathbb R^d\), \(d^{-B}\le S_0\le Bd\)
and \(m=\lceil d^P\rceil\). Draw independent
\(y_i\sim N(0,S_0 I_d/(md))\), \(1\le i\le m\). Write \(v_+=\max(v,0)\)
and use Euclidean length \(|\cdot|\). Let \(f_\Theta\) and \(f_*\)
denote the student and teacher functions, respectively, in either of the
following models.

\begin{itemize}
\tightlist
\item
  Absolute values use \(\sum_{i\le m}|z_i|\,|z_i^TX|\) and
  \(\sum_{j\le k}|e_j^TX|\), with \(z_i(0)=y_i\).
\item
  ReLU uses \(b^TX+\sum_{i\le 2m}|z_i|(z_i^TX)_+\) and
  \(b_*^TX+\sum_{j\le k}(e_j^TX)_+\) for arbitrary
  \(b_*\in\mathbb R^d\). Start \(z_i(0)=y_i/\sqrt2\) and
  \(z_{m+i}(0)=-z_i(0)\) for \(1\le i\le m\), and
  \(b(0)=b_*+\sum_{j=1}^k e_j/2\). Train all parameters freely.
\end{itemize}

Write \(\Theta\) for all student parameters with the Euclidean metric,
using the Frobenius norm on the row array. For \(X\sim N(0,I_d)\) and
independent copies \(X_1,X_2,\ldots\) independent of initialization, set
\[
 L(\Theta)=\tfrac12\mathbb E[(f_\Theta(X)-f_*(X))^2],\qquad
 L_n(\Theta)=\tfrac1{2n}\sum_{\nu=1}^n(f_\Theta(X_\nu)-f_*(X_\nu))^2.
\] Define \(\mathcal D_n(\Theta)\) by differentiating \(L_n\), allowing
separate slopes in \([-1,1]\) for absolute values and \([0,1]\) for
positive parts at zero, independently for each row and observation. The
differential of a zero row's entire output is zero. An empirical flow is
an absolutely continuous solution of
\(\dot\Theta\in-\mathcal D_n(\Theta)\) almost everywhere. We include
flows for the smaller inclusion using the closed convex hull of limits
of gradients at nearby differentiability points. Gradient descent with
step \(\eta\) means \(\Theta_{l+1}=\Theta_l-\eta g_l\) with any
\(g_l\in\mathcal D_n(\Theta_l)\). All runs start as specified above.

\textbf{Stability.} On a single initialization event of probability
\(1-o(1)\) as \(d\to\infty\), for both models every absolutely
continuous trajectory from the indicated initialization on \([0,d^T]\)
satisfying \[
 \dot\Theta=-\nabla L(\Theta)+\mathfrak e,\qquad
 |\mathfrak e_i|\le d^{-H}|z_i|,\qquad |\mathfrak e_b|\le d^{-H}\quad\text{when present}
\] a.e. has \(L\le d^{-A}\) throughout the last unit of time. The errors
can depend arbitrarily on the initialization and trajectory.

\textbf{Empirical corollary.} With probability \(1-o(1)\) jointly over
initialization and inputs, simultaneously for both models and every
integer \(n\ge\lceil d^C\rceil\), every empirical flow has
\(L\le d^{-A}\) at time \(d^T\) and every full batch empirical gradient
descent run with constant step \(d^{-C}\) has \(L\le d^{-A}\) at index
\(\lfloor d^{C+T}\rfloor\). The two inclusions admit global solutions. A
prescribed single-valued slope rule is covered for any solution that
exists. No pairing constraint is imposed after initialization.

The failure bounds tend to zero uniformly over the stated choices of
\(k,S_0\), the teacher frame and the linear target. The initialization
event can depend on these fixed parameters. The empirical assertion uses
a single sequence of inputs and all its indicated prefixes. It therefore
applies also to each fixed sample size in this range. For \(B<1\) with a
nonempty initialization interval one can apply the result with \(B=1\),
and for \(A\le0\) one can use any positive accuracy exponent.

\subsection{Proof}

The row derivative of the student output is homogeneous of degree one.
The loss gradient also involves the changing residual, so the sampling
argument controls products of two features. In the small range a
comparison with the exact finite population trajectory suffices. For
larger \(k\) we transfer the stopped comparison of Appendix C directly.
For ReLU the central extra estimate is (F.46). It bounds the odd
residual by separating the response to each learned line. The proof uses
the decay of transverse moments in (F.52) and the trained linear
coefficient in the dissipative equation (F.54). The two estimates needed
to sum over lines are (F.50) and (F.57).

\paragraph{Empirical velocities}

Write \(b_0=b_*+\sum e_j/2\), omit linear terms for absolute values, and
use \(S=\sum|z_i|^2\). The loss \(L_n\) is locally Lipschitz. On each
open cell of the finite hyperplane arrangement given by the nonzero
observations the ordinary gradient extends continuously to the closure,
including at a zero row since the row derivative vanishes there. Zero
observations make no contribution. At a differentiability point on a
face every incident cell gives the same gradient, by testing directional
derivatives in an open cone into that cell.

The multifunction \(-\mathcal D_n\) is locally bounded and upper
semicontinuous with compact convex values by the closed slope graphs,
the vanishing derivative bound at zero and affinity in slopes. Its
values contain the smaller velocity sets by limits and convexification.
Local solutions exist for either inclusion. Indeed Euler polygons on a
ball with common speed bound have a uniformly convergent subsequence on
a common short interval. Near each limit point all velocities lie in any
prescribed convex closed enlargement by a positive ball of the velocity
set there, by upper semicontinuity. Passing to difference quotients over
sufficiently short intervals and then differentiating proves the
assertion. For the smaller inclusion, the convex hull of gradients from
incident cells is compact and upper semicontinuous since only finitely
many cells occur and each such gradient is continuous on its closed
cell. Along a solution the chain rule gives \(L_n'=-|\dot\Theta|^2\)
a.e., since each scalar preactivation has derivative zero a.e. on its
zero set and the output of a zero row has zero differential. Indeed the
derivative along the curve equals the pairing with every allowed
gradient at such a time. Thus finite-time length is bounded by
\(\sqrt{t L_n(0)}\), permitting continuation. We assert no uniqueness or
existence for a \emph{prescribed single-valued} kink convention in
continuous time. No kink convention is needed for the population
gradient.

\paragraph{Uniform sampling}

For any fixed \(R,H>0\) there is \(C_0(R,H)\) such that with probability
\(1-o(1)\), simultaneously for every prefix length
\(n\ge d^{C_0(R,H)}\), every allowed empirical gradient on
\(S+|b-b_0|\le d^R\) differs from the population one by at most
\(d^{-H}|z_i|\) per row and \(d^{-H}\) in the coefficient. The event is
independent of the width requirement.

Indeed use unit vectors \(a,v,w\) and the scalar products of two
features \[
 F_a(X)\, (w\cdot X)\,s(v\cdot X),
\] where \(F_a\) is absolute value, positive part or identity on
\(a\cdot X\) and \(s\) is 1, sign or the indicator of a positive
argument, allowing arbitrary kink slopes per observation. This includes
products with a second absolute value or positive part by taking
\(w=v\). For any fixed \(K>0\) we prove uniform accuracy \(d^{-K}\) for
all the averages when \(n\ge n_0=\lceil d^{2K+16}\rceil\).

Set each product to zero outside \(|X|\le d\). For
\(U=|X|^2{\bf1}_{|X|>d}\),
\(\mathbb E U+\mathbb E U^2\le e^{-\kappa d^2}\) by the chi-square
exponential moment. Markov's inequality controls the discarded empirical
envelope for each \(n\). For simultaneous control on prefixes apply the
maximal inequality for centred independent sums to \(U-\mathbb E U\) up
to \(2^{j+1}n_0\), at threshold \(2^j n_0 d^{-K-4}\). The sum of the
failure bounds for \(j\ge0\) is at most \(4d^{2K+8}\mathbb E U^2/n_0\).
The maximal inequality follows by stopping at the first crossing of
either sign and bounding the expected terminal square below by the
expected square at that stop on the crossing event, using independence
of the remaining increments.

Use Euclidean nets of mesh \(\eta=d^{-2K-12}\) on each sphere, size at
most \((1+2/\eta)^d\) by packing. Fix one admissible slope at zero for
net tests. On the truncated ball replacement costs \(C\eta d^2\) plus
\(2d^2\) times the indicator of \(|v_{\rm net}\cdot X|\le d\eta\). The
band has probability \(O(d\eta)\) and covers even arbitrary kink
choices. Hoeffding on the net products bounded by \(d^2\) and the net
band indicators to tolerance \(d^{-K-4}\) has failure at most \[
 C(1+2/\eta)^{3d}\sum_{n\ge n_0}\exp(-\kappa n d^{-2K-12})=o(1).
\] The empirical and mean replacement costs, including the band and
tails, are then \(o(d^{-K})\). On a nonzero row \(z=ru\) with \(r\)
denoting length here only, the directional derivative of its output in a
unit direction \(w\) is \[
 r[(u\cdot w) F_u(X)+(w\cdot X)s(u\cdot X)] .
\] Expand the residual with sum of absolute coefficients at most
\(S+2k+|b-b_0|\) by combining the linear terms first. The coefficient
derivative uses \(s=1\). Thus the row error is at most
\(2r(S+2k+|b-b_0|)d^{-K}\) and at a zero row it vanishes. Take
\(K>H+R+4\). This event refers only to the inputs and involves no count
of rows, iterates or slope patterns.

\paragraph{Polynomial bounds and interpolation}

Write \(g=\nabla L\). On the same region there is \(Q=d^{O_R(1)}\),
uniform in width, such that \(|g_i|\le Q|z_i|\), \(|g_b|\le Q\), and for
two configurations at Euclidean distance \(J\), \[
 |g_i-\widetilde g_i|\le Q(|z_i-\widetilde z_i|+|\widetilde z_i|J),\qquad
 |g_b-\widetilde g_b|\le QJ .
\] Indeed residuals are bounded by \((S+2k+|b-b_0|)|X|\), differences by
\(C(1+d^{R/2})J|X|\) by Cauchy-Schwarz, and row derivatives by
\(2|z_i||X|\). In their difference the bound is \(C|X|\) times row
distance plus \(C|X|\) times smaller length on sign disagreement. This
follows by adding and subtracting the direction factors, since smaller
length times chord is at most row distance. For nonzero rows
disagreement has probability angle divided by \(\pi\), independent of
radius, and angle is at most \(\pi/2\) times chord. Integrate with
\(\mathbb E|X|^2=d\). This proves the bounds also at coinciding
directions, opposite directions and zero rows. Differentiation follows
by dominated convergence. The field is jointly Lipschitz with polynomial
constant by summation.

Fix a polynomial horizon \(d^T\). On the initialization event
\(S(0)\le2Bd\) (chi-square concentration), \(L(0)=O_B(d^2)\). For any
absolutely continuous perturbed population descent \[
 \dot\Theta=-g+\mathfrak e,\qquad |\mathfrak e_i|\le\epsilon |z_i|,\quad |\mathfrak e_b|\le\epsilon,                 \tag{F.P}
\] one has \[
 L'\le-|g|^2/2+\epsilon^2(S+1)/2,\qquad
 S+|b-b_0|\le C(k+\sqrt L).
\] The residual mean is \(\lambda\sqrt{2/\pi}(S-k)\) for \(\lambda=1\)
or \(1/2\) respectively. For ReLU the norm of the odd residual vector
\(b-b_0+\sum |z_i|z_i/2\) is at most \(\sqrt{2L}\) by orthogonality and
the sum has norm at most \(S\) before division by two. This proves the
second bound. Stop at \(L(0)+1\) to exclude that contact for
\(\epsilon=d^{-H}\), \(2H>T+5\). Thus \(S+|b-b_0|=O_B(d)\) throughout.
Indeed the possible increase in loss before contact is
\(O_B(d^{T+1-2H})\). Positive initial lengths stay positive by
integrating the bounded logarithmic velocity, and zero rows stay zero by
Gronwall. For the empirical flow take the sampling event with \(R=4\)
and stop on exiting this region, which is thereby excluded.

For a gradient descent step of length \(h=d^{-C}\) use linear
interpolation. On the region with \(R=4\) take sampling precision
\(d^{-H-2}\). The speed is polynomial and each row speed at most a
polynomial times its starting length. Up to the region exit,
displacements from the grid point are thus at most \(h\) times these
bounds. Row lengths remain within a factor two of their grid values for
large \(C\). The preceding gradient estimates show that (F.P) holds on
the segment with \(\epsilon\le 2d^{-H-2}+h d^{O(1)}\le d^{-H}\) by
increasing \(C\). This excludes exit as before. In particular no
smoothness of the empirical field has been assumed.

For example if the speed bounds, including the relative ones, are
\(d^q\) and \(Q\le d^q\), the gradient difference along the segment is
bounded by \(2h d^{2q}\) times the starting length per row and by
\(h d^{2q}\) for the coefficient. It suffices to take \(C>2q+H+4\) in
addition to the sampling requirement. Interpolate through the first grid
point at or beyond the horizon and use only the part up to the horizon.
Indeed \(0\le d^T-d^{-C}\lfloor d^{C+T}\rfloor<d^{-C}\le1\), so the
stated grid point lies in the last unit.

The data event will be intersected with the initialization event. Both
the empirical flows and the interpolants then satisfy the very same
population differential inequalities, with no restriction on the
dependence of their errors on past or future observations.

\paragraph{From entry to arbitrary accuracy}

Use the pointwise gradient inequality in the theorem of Appendix E with
its absolute constants \(c,c'>0\). It applies to arbitrary finite
configurations, with the coefficient trained for ReLU, and gives
\(|g|\ge c' k^{-\alpha} L^{3/4}\) for \(L\le c\), where \(\alpha=1/4\)
for absolute values and \(\alpha=3/4\) for ReLU. Suppose \(L\le c/2\) at
some time \(t_0\) in the original clock. Set \(a=d^{-A}/2<c/2\). On
\(a\le L\le c\) we have \[
 |g|\ge c'd^{-3/4}a^{3/4},\qquad
 |\mathfrak e|\le d^{-H}\sqrt{S+1}\le |g|/2
\] for \(H>2+3(1+A)/4\) and large \(d\). Hence
\(L'\le-|g|^2/2\le-(c')^2 d^{-3/2}a^{3/2}/2\) almost everywhere there.
If starting above \(a\), integrate up to first contact with either
endpoint. The upper endpoint is excluded and the lower one is reached
within \(O(d^{3(1+A)/2})\) provided that much time is available. Once at
or below \(a\), integrate from the left endpoint of any component of
\(\{L>a\}\) up to first contact with \(c\) or any earlier point of the
component. Strict decrease contradicts the excursion. Thus the loss
remains at most \(a\) up to the horizon. We shall leave more than one
unit after this time. This uses only the pointwise inequality from that
theorem.

\subsection{Transfer through entry}

Write I, II, III and IV for Appendix A, Appendix B, Appendix C and
Appendix D respectively. We invoke the indicated lemmas and estimates
with their local notation. In particular, when a scalar function is
denoted by \(G(x)\) it is distinguished by its argument from the even
residual \(G\). All logarithms are natural. Upper constants denoted by
\(C\) may increase, and \(\lesssim,\asymp\) denote a bound up to a
constant and mutual such bounds. We use \(B_0\) for the initialization
bound when \(B\) denotes a moment sum. The local final cap time \(T\) in
III is distinct from the horizon exponent, and the complement moment
\(c\) in III is distinct from the threshold constant. Write \(r=|z|^2\)
for mass, \(u=z/|z|\), \(\psi_u=|u^TX|/\mu\), \(\mu=\sqrt{2/\pi}\) and
\(G=\sum r\psi_u-\sum_j\psi_{e_j}\). The even field of residual \(G\) is
\(h(u)=\langle G,\psi_u\rangle\). Its row potential is
\(|z|^2 h(\widehat z)\) with the field held fixed. Absolute values use
time \(\mu^2 t_{\rm original}\) and objective \(\|G\|^2/2\). Conversion
to the normalized clocks multiplies \(\epsilon\) by at most an absolute
constant. In ReLU use the product residual notation of IV \[
 \mu=\sqrt{2/\pi},\quad p_z=\sum r u,\quad \omega=(p_z+2(b-b_0))/\mu^2,
 \quad \mathcal R=(G,\mu\omega).
\] By orthogonality \(L=\mu^2\|\mathcal R\|^2/8\). Time is
\(\mu^2 t_{\rm original}/4\) and the objective in this time is
\(\|\mathcal R\|^2/2\). Thus the extra row velocity is
\(-|z|(I+uu^T)\omega\) and \(b'=-2\omega\) up to the forcing. With zero
odd field, identical opposite copies of mass half each are precisely the
absolute-value dynamics, by the paired corollary of II. Indeed
\(\sqrt2\) times a row has the corresponding absolute velocity in the
normalized clock, since the even velocity is homogeneous of degree one
at fixed field. The odd terms above follow from \(D(|z|z)=|z|(I+uu^T)\)
and differentiation in \(b\). All the even estimates below allow these
copies (sum their masses for sampling). We use \(d^{-H}\) with \(H\)
chosen after the width exponent. We may require \(d^{-H}\) to be smaller
than any fixed finite list of inverse powers of \(d\).

\paragraph{Two distance rules}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  In I (A.17), II (B.7) or IV (D.1), the extra term on the right of the
  half squared distance inequality is at most
  \(C\epsilon(1+\sqrt{S_{\rm real}})J_0\) by Cauchy-Schwarz, with
  \(J_0\) the distance. For comparison row \(Y_i\) put
  \(\Delta_i=|z_i-Y_i|/|Y_i|\). The relative inequality gains
  \(C\epsilon(1+\Delta_i)\). Thus on duration at most \(T_0\) we may add
  \((1+T_0)^{-1}\) to the linear coefficient and
  \(C(1+T_0)(1+S_{\rm real})\epsilon^2\) to the source by Young's
  inequality. In angular and log mass comparisons the errors are at most
  \(C\epsilon\) by projection and differentiation. These statements also
  hold for an arbitrary rowwise force without a common potential. All
  differential inequalities in this proof are integrated a.e., using
  regularized norms or the absolute continuity of norms at zeros.
\item
  We can also follow an exact finite paired or absolute run \(Y\),
  holding its own field fixed in the segment term. Use I (A.16),(A.17)
  with zero sampling discrepancy, including the coefficient in the
  distance. Suppose on a polynomial interval the upper negative row
  Hessian on the joining segments is bounded by a common nonnegative
  function of integral \(O(\log d)\) up to an individual relative stop
  \(d^{-R_1}\). Suppose also the absolute base potential
  \(|\Phi(\widehat Y_i)|\), with \(\Phi=h\) in the even case, has such a
  bound. Then starting at distance and maximum relative error
  \(\le d^{-H_1}\), the distance and relative errors remain
  \(\le d^{C_1}(d^{-H_1}+\epsilon)\) for sufficiently large \(H_1,H\).
  Indeed stop also the distance at \(d^{-R_2}\) with \(R_2\) exceeding
  the duration exponent plus 10, absorb the cubic and quartic into the
  linear coefficient, at a cost of at most
  \(C(\sqrt d\,d^{-R_2}+d^{-2R_2})\), using \(S_{\rm real}=O_B(d)\),
  integrate, then use the individual calculation in II (B.7) or IV (D.1)
  with field difference \(O((1+\sqrt d)J_0)\) by I (A.16). This excludes
  both stops. Exponents may depend on \(P\) here. To verify the segment
  bound one can use the Hessian at the exact row plus \(O(k+d)\) times
  relative distance by I (A.4) and the radial block formula in I for the
  even part, adding \(O(|\omega|)\) for the odd part when present. To
  replace a finite field by an even comparison field in an upper Hessian
  estimate, a value and spherical gradient discrepancy \(\xi\) gives an
  extra \(O(\xi+\sqrt{K\xi})\) if both masses plus \(k\) are \(\le K\).
  Indeed the spherical Hessians are \(CK\)-Lipschitz under parallel
  transport by I, so difference quotients of the gradient along
  geodesics with length \(\sqrt{\xi/K}\) give this bound. This argument
  also works with \(K=O(k)\) independently of \(d\).
\end{enumerate}

More explicitly, for two runs with the second as base, use its potential
\(\Phi=h+u\cdot\omega\) in the joint case. Put
\(D_1=D\mathcal A(\Theta)(\Theta-Y)\) for the product student map of I.
The field difference term in the distance calculation is \[
 -\langle D_1,\mathcal A(\Theta)-\mathcal A(Y)\rangle
 \le -\tfrac12\|D_1\|^2+C(\sqrt{S_{\rm real}}J_0^3+J_0^4).
\] The remaining field term is bounded by the upper Hessian of the
negative potential, with zero coefficient block. If the second run is
forced as well, use the sum of force bounds in rule 1, including
\(O(\epsilon)\) in the base log length derivative. With \(a\) the common
nonnegative curvature bound, the individual inequality becomes \[
 \Delta_i'\le (a+2|\Phi(\widehat Y_i)|+C\epsilon)\Delta_i+
 C(1+\Delta_i)((1+\sqrt d)J_0+\epsilon).
\] Thus the same polynomial estimate applies. In the Hessian replacement
one may truncate the difference quotient length at one, since a
discrepancy \(\xi\ge K\) already pays for the full Hessian. The odd
potential adds curvature of norm \(O(|\omega|)\) directly. These
estimates concern the Hessian with the residual fixed. The variation of
the residual itself was included in the pairing.

In particular, on an interval of length \(\le d^p\) with upper bounds
\(a\) and \(\sup_i|\Phi(\widehat Y_i)|\) of integral at most
\(K_0\log d\), the first integration uses \[
 (J_0^2)'\le (2a+C\sqrt d\,d^{-R_2}+Cd^{-2R_2}+(1+d^p)^{-1})J_0^2+
 C(1+d^p)(1+d)\epsilon^2 .
\] For \(R_2>p+10\) this gives \(J_0\le d^{C(p,K_0)}(J_0(0)+\epsilon)\).
Substitution in the individual estimate and integration while
\(\Delta_i\le d^{-R_1}\) gives the same form of bound with enlarged
exponent and initial maximum relative error added. Taking input errors
smaller than both tests divided by these factors excludes first contact.
The inequalities hold on every prefix on which the hypotheses hold.

\paragraph{Bounded and small range, both models}

For bounded \(k\) use the uniform continuum of I. Stop it at the
deterministic first time \(\|G\|\le\delta_0\) with
\(\delta_0=\min(1/4,\sqrt c/4)\). By Theorem I of I with absolute loss
tolerance \(\mu^2\delta_0^2/2\), and the integral bound after I (A.19)
with \(d\ge2k\) eventually, its duration \(t\) and \(\int_0^t A_0\) are
bounded by \(C_{B_0}\log(2d)+O_{B_0,k,c}(1)\). Use its sampled
characteristics as in I (A.16) to (A.19). Each independent pair
contributes exactly the original even sample and zero odd sample. On
\(S(0)\le2B_0d\) use the common energy bound and stop the distance at
\(d^{-2}\). The added nonlinear coefficient integrates to \(o(1)\). By
rule 1 and I (A.17) the supremum squared distance is at most \[
 C_{B_0,k,c}d^{C_{B_0}}\left(\int_0^t N^2+\epsilon^2\right).
\] By I (A.18) the integral and \(N(t)^2\) are together at most
\(C_{B_0,k,c}d^{C_{B_0}+1}/m\) except with probability \(d^{-1}\).
Increase \(P,H\) so the distance is \(o(d^{-2})\). This excludes the
stop and gives endpoint residual norm at most \(2\delta_0\) by I (A.16),
hence \(L\le c/2\). Only the additive constant in the bound on
\(t+\int A_0\) depends on the bound for \(k\) along a bounded
subsequence. Exponentiation therefore leaves the powers of \(d\)
independent of this bound.

Now let \(k\to\infty\) in II's range \(k\log(2k)\le(\log d)^3\). We show
that rule 2 applies over the whole run through II's common endpoint.
Thus in this range even the full parameter error can be made smaller
than any prescribed inverse power of \(d\). It suffices to check
integrated upper curvature and absolute potential along the exact finite
run. Opposite copies trace it exactly in normalized time. Use II with
\(D=\min(\sqrt k,\log m)\), \(q=D/k\), \(W_0=(1+k/D^2)\log k\),
\(t_b=\log(\sqrt d/(C_B\sqrt k))\) and
\(t_s=3k/(2h_c)+(h_c-\lambda D)/(4\beta)\) after \(t_b\), where
\(h_c=\min(\sqrt{6\beta k},\log m)\) and \(\beta=(\pi-3)/2\). The
duration \(T_p\) starts at \(t_s\) and ends when the largest reference
axis mass reaches \(k^{-10}\).

\begin{itemize}
\tightlist
\item
  To \(t_b\) use I's bound \(CA_0\) with integral \(O_B(\log d)\) as in
  II. In passing to the exact finite field, the output discrepancy from
  the continuum is at most \(N+C(1+\sqrt d)J_0\) by I (A.16). The
  integral of its square is \(d^{O_B(1)}m^{-9/10}\) by the uniform start
  proof in II. The sampled reference mass is also \(O_{B_0}(d)\) by the
  distance bound and the exact sample mass bound. Indeed
  \(\int\sqrt{K\xi}\le \sqrt K\,t_b^{3/4}(\int\xi^2)^{1/4}\), with
  \(K=O_{B_0}(d)\) and \(\xi\) bounded by a constant times the output
  discrepancy. Thus rule 2 costs a negligible additional integral for
  large \(P\).
\item
  From restart to \(t_s\) the exact field differs from II's (B.11) field
  by at most \(e^{-.9\lambda D}\) in value and spherical gradient by the
  comparison through (B.13), including the omitted mass. The Hessian
  replacement with \(K=O(k)\) costs \(o(1)\) in integral as
  \(\log k=o(D)\). At any direction the upper negative row curvature and
  absolute potential in this field are bounded by \[
   C((1+t)^{-1}+q+\max_{j\le k} u_j^2).
  \] Use II (B.3),(B.5),(B.11) and the block proof of II (B.9),
  inserting the actual test maximum in the higher teacher terms. Use II
  (B.8) when that maximum exceeds \(1/4\). If \(k/D^2\le10\) the
  duration is \(O(D)\), covering exceptional rows too. Otherwise
  \(D=\log m\), exceptional rows are absent and every nonbackground
  score is \(\le D+C\log k\). In II's scalar upper comparison before
  (B.16) use the same initial maximum \(2(D+C\log k)(1+Cq)/k\) for every
  tail row. Its integral to \(x_0\) is \(O(\log k)\) by the
  cubic-coordinate estimate \(x'=x^2/3+C x^3+C x/k\ge x^2/3\) for the
  scalar solution. Travel time is at least \(3k/(2D)-O(W_0)\) by (B.16).
  Since \(h_c=D\), at most \(O(D+W_0)\) time remains. Background
  directions obey the \(O(q)\) bound by (B.11) and relative coupling.
  This controls the integral of the simultaneous maximum, even if
  different rows are large at different times.
\item
  During the interval of length \(T_p\) after grouping the duration is
  \(O(D+W_0)\) and the comparison field is globally bounded as in II
  (B.8) and (B.21)'s proof. After that hit use (B.27) in (B.8), of
  integral \(O(W_0+\log k)\). In both intervals II's transfer gives
  exponentially small output discrepancy (the pre-hit bounds on
  \(M,J_0,N\) and the final displayed transfer bounds), so rule 2's
  Hessian replacement is integrably negligible. The comparison covers
  all omitted rows by the global bound. Here \(W_0=O(D)\) and
  \(D\le\log m=O_P(\log d)\). In both uses of exponential discrepancy
  the durations are at most polynomial in \(k\), and \(\log k=o(D)\)
  absorbs the factors of \(k\) from the Hessian estimate.
\end{itemize}

This verifies rule 2, taking \(R_1\) larger than the horizon exponent
plus 10. The selection, grouping, separate mass tests and sampling of II
are applied solely to the exact run. At \(t_s+k^{100}/2\) after \(t_b\)
the transfer in II gives vanishing endpoint loss, so the perturbed loss
is below \(c/2\) by I (A.16).

\paragraph{Intermediate and large ranges for the even system}

Outside II's range put \(D=\log m\), \(h=\log k\). The intermediate
range is \(h\le(\log D)^{40}\) and the large range is its complement.
Indeed \(kh^2/D^3>(\log d/D)^3h^2/(h+\log2)\to\infty\). Thus
\(D\le\sqrt k\) eventually. In the intermediate range \(D\) exceeds
every fixed power of \(h\) and \(d\) every fixed power of \(k\). In the
large range \(k\) exceeds every fixed power of \(D\), including when
\(k=d\). Use III's scales, calling its angular exponent \(A_r\). In the
large range \(M=d\), \(A_r=\alpha D\), \(N=\lceil D^3h^{1.5}\rceil\),
\(N_1=\lceil D^{12}\rceil\). In the intermediate range \(M=k\) after the
uniform start, \(s_0=D/h^{30}\), \(A_r=D/h^{34}\),
\(N=\lceil D^3/h^8\rceil\). Use III's background cuts, scored labels,
reference, clocks, envelopes and stopping table. We specify the
modifications to the estimates below. Up to reset use (F.P). After reset
a rowwise force bounded by \[
                         e^{-30 A_r}|z_i|                                      \tag{F.45}
\] suffices through the end of III Lemma 17, even if it is only given on
a prefix. Here and below references to (C.1) to (C.44) and Lemmas 1 to
17 are to III unless otherwise indicated. The transfer means strict
improvement of the tests up to the available endpoint and the stated
conclusions for any stages completed by then. In the large range \(P\)
is large enough that fixed powers of \(M=d\) used in III are absorbed
with its stated slack. In the intermediate range \(M=k\) and
\(A_r/\log k\to\infty\). Use the actual \(O(k)\) mass bound on this
interval. For (F.P) this follows from \(L=O(k^2)\) at reset and the
common energy inequality above thereafter, or by the comparison stops.
For (F.45) alone use the comparison stops, since the retained mass is
bounded by the reference mass, sampling and distance and the omitted
mass by its test.

\paragraph{Starts, Lemmas 1 to 3}

All label events and deterministic comparisons are unchanged. Use rule 2
up to reset for both models. In the large range Lemma 2 gives the
integrated upper bound \(O_{B_0}(\log d)\) on segments near the tests,
including the tail. The even field discrepancy of the exact finite run
is bounded by \(d^{O(1)}e^{-.4\eta D}\) from the background distance,
omitted mass and sampling in that lemma. Its Hessian replacement costs
\(o(1)\) in integral. In the intermediate range use the uniform argument
for II up to \(t_b\). For the subsequent restricted start the scalar
solution in Lemma 3 bounds the simultaneous maximum and has integral
\(O(h)\). Thus II (B.3),(B.5),(B.8),(B.9) give an integrated bound
\(O(h)\) as in the small range, with \(q_0=D/k\) replacing \(q\). The
field replacement on this interval costs \(k^{O(1)}e^{-.35s_0}\) by
Lemma 3. In detail the scalar bound for the maximum normalized teacher
square uses \(x(0)\le2(D+Ch)(1+O(q_0))/k\) and
\(x^\prime=x^2/3+Cx^3+Cx/k\) through \(t_*=3k/(2D)-C_*kh/D^2\). Its
integrated value is \(O(h)\), while
\(\int_0^{t_*}((1+t)^{-1}+q_0)\,dt=O(h)\). Only the uniform part of II
is used before this restart, in the range justified at the beginning of
Lemma 3. In both ranges we can therefore require distance and maximum
relative error from the exact finite run at reset below \(d^{-J}\) for
any fixed \(J\) chosen after \(P\), by increasing \(H\). This includes
the coefficient in the paired case.

\paragraph{Reset data}

The tests \(d^{-10}\) in Lemma 2 and the uniform and restricted start
stops of Lemma 3 need only be run on the exact trajectory. Add
\(O(d^{-J})\) at reset to the actual Frobenius and relative errors and
to the direction errors. The start proofs have slack before weakening to
\(e^{-.4\eta D}\) or \(e^{-.6s_0}\), respectively. Log mass errors
change by \(O(d^{-J})\). In (C.6) to (C.8), the moduli are at least a
constant times \(\sqrt{s_0/k}\) for the indicated scores, so the
additional reciprocal error is \(\le k^{O(1)}d^{-J}\), also after
scaling. This is \(o(h^{-10})\). In the unscaled one-sided (C.7) enlarge
its constant by one. The other coordinates in (C.8) gain at most
\(\sqrt k\,O(d^{-J})\), absorbed by the additive slack. For (C.5) use
the deterministic test unchanged, with the additional relative error
charged at the initial lift in (C.19). These errors are smaller than the
required exponential tolerances for \(J\) sufficiently large. No
variable in a deterministic cut is recomputed from a perturbed
direction.

In the large range the labels are the original independent standard
normal vectors \(q\) and scores are \(q_j^2/2\). In the intermediate
range the scores are \(k(v_j^0)^2/2\) with \(v^0=q_T/|q_T|\) the initial
normalized teacher projection. In both ranges order columns by
increasing \(\max_i q_{ij}^2/2\), and write \(I_z\) for the prefix of
size \(z\). Restrict the original background of Lemma 2 or 3 further by
the prefix and subset cut preceding (C.9), with the original integration
weights. It retains all sampled background labels on the event of Lemma
1. Its cost \(M^C e^{-c_2N}\) in moments is negligible. The order and
all deterministic background initial data are fixed for the subsequent
comparison, even if the actual directions lose all sign symmetry.

\paragraph{Reference and moment tests}

Keep the original Gaussian order and prefix cuts. Transport the
background with the current assigned line masses. Assign a real tail row
once at its first chord distance \(\le e^{-A_r}\) from a signed teacher,
using its current and subsequent actual squared length. Only comparison
rows are placed on the lines. Let \(a_j\) be these masses summed on line
\(j\), \(b_j\) the teacher second moments of the background,
\(B=\sum b_j\), \(c\) the common complement moment, \(kn=(d-k)c\),
\(X_j=a_j+b_j\) and \(l=2(k-S)\) with \(S\) now the reference total. Use
zero for \(n,c\) if \(k=d\). Write \(\tau_j\) for the first cap
(\(u_j^2\ge .9\)) on axis \(j\), \(\sigma_j\) for the first
\(a_j\ge .1\), \(t_L\) for the first time at most \(N\) lines remain
unlearned, \(T=\max_j\tau_j\) in the intermediate range, and \(t_f\) for
the learning endpoint of III. All these times use the perturbed rows.
Measure field error by the sum of the uniform even field discrepancy and
a constant times the relative force bound, so it controls the log mass
and projected velocity errors together. In (C.11) the extra half-log
error is \(O(e^{-30A_r})\), already inside \(O(M^Ce^{-A_r/2})\). The
assigned masses are absolutely continuous between jumps, with the same
polynomial variation bound. Lemmas 4 and 5, including subtraction of
cumulative jumps, moving faces, integral tests, support cuts and (C.17),
use only these errors and deterministic background equations. The
sharper averaged envelope in Lemma 8 still applies. If the relative
force is \(\lambda_0\), the additional angular velocity is
\(P_{u_i^\perp}\mathfrak e_i/|z_i|\) and the half log mass error is
\(u_i\cdot\mathfrak e_i/|z_i|\). Both have norm at most \(\lambda_0\).
Thus every use of a uniform field error in a real velocity bound can
include \(\lambda_0\), leaving the field itself unchanged for output
pairings. No derivative of a perturbation is taken.

More explicitly, \(Q_j^0=q_j^2\) or \(k(v_j^0)^2\) respectively,
\(L_v=\sum b_jQ_j^0\), \(h_t=\#\{j:\sigma_j>t\}\) and \(W=B\) in
interval 1. In the large range interval 1 ends at \(t_L\), with the time
and clock limits (C.9). Write \(B_*=\inf_{0\le v\le t}B(v)\). Then \[
 F=K(1+\eta D)/B_*+K_2(D/k)e^{-.001t}.
\] For the following \(T_+=D h^{.65}\) time units use \(W=N/(1+T_+)\)
and \(F=K'D/W\), ending at \(t_f=t_L+T_+\). In the intermediate range
interval 1 ends at \(\min(T,t_L)\) and has clock limit
\(D^2\int dt/B\le C_{15}h\). If \(t_L<T\), allow at most \(D/h^6\)
further units to \(T\) with \(W=N/(1+D/h^6)\). From \(T\) use
\(W=D^2/h^6\) until \(t_f=T+(D+s_0)/(4\beta)\) with \(\beta=(\pi-3)/2\).
Throughout these intermediate intervals put \(q_0=D/k\),
\(W_0=kh/D^2+D\) and \[
 F=K(q_0+s_0/\inf_{0\le v\le t}W(v)).
\] These definitions apply as the indicated endpoints are reached. The
constants are those of III. The provisional mass and envelope tests give
\(S\le 2k\), \(B\ge .75 h_t\) on interval 1 and \(\int F\le\iota\). The
moment calculation under these tests has exactly the form \[
 a_j'=2a_j(l+g(1-a_j)-b_j+\epsilon^a_j),\quad
 b_j'=2b_j(l+1-X_j+f_j),\quad c'=2c(l-c+f_o).
\] Here \(g=\pi-2\), \(f_j,f_o\) are the squared coordinate weighted
averages of (C.3)'s remainders and \(\epsilon_j^a\) is the mass weighted
average of the deviations of assigned half log rates from
\(l+g(1-a_j)-b_j\). At an empty line take the reference pole correction.
Subtracting accumulated injection adds at most \(M^C e^{-10A_r}\) to
drifts. Thus the tolerance \(2F\) for the adjusted equations in Lemma 4
covers (F.45), since \(F\gtrsim1/k\). By (C.12) each waiting axis has
\(b_j\ge .799\), so \(B\ge .799h_t\). The support argument uses (C.10)
on interval 1, the bounds at crossing thereafter and (C.40) if
intermediate interval 2 occurs. It improves
\(|R_i|,|f_i|,|f_o|,|\epsilon_j^a|\le F\) with the same envelope
choices. At reset the omitted sample mass is bounded by the tail count
times the maximum mass from the start, and the initial field test
follows from this, the initial distance and the sampling estimate at
zero. These estimates are conditional on the distance, support and
budget tests, which will be improved on the same prefix.

\paragraph{Sampling and distance}

Lemma 6's path family, interpolation stops and net are deterministic,
with the same variation and density bounds. The endpoint and forcing
mesh \(e^{-.3D}\) and the two deterministic interpolation stops
\(M^{-110}\) need no enlargement. Here \(J_0\) includes the sampled
background differences and the differences from the signed poles at
actual length on assigned rows, with all other tail rows omitted. For
the actual squared distance, background forcing costs
\(C\sqrt k e^{-30A_r}J_0\). On assigned rows differentiating
\(r|u-e|^2/2\) adds at most \(Ce^{-30A_r}r(|u-e|^2+|u-e|)\) per row. Sum
by Cauchy-Schwarz and apply rule 1 with \(T_0=2k^{100}\), adding at most
\(M^{O(1)}e^{-60A_r}\) to the squared source. The negative output square
uses only the even field difference and is unchanged. Individual angles
and background relative comparisons gain \(O(e^{-30A_r})\) and
\(O((1+\Delta_i)e^{-30A_r})\) respectively. More explicitly the extra
terms before Young's inequality are bounded by
\(C e^{-30A_r}(\sqrt k J_0+J_0^2)\). After it the added linear
coefficient has bounded integral. Together with the original nonlinear
terms at the \(e^{-3A_r}\) stop, this yields \[
 \sup J_0^2\le M^C\left(J_0(0)^2+e^{-2A_r}I_{\rm inj}
       +k^{100}(e^{-2D/5}+\sup M_u^2+M^C e^{-60A_r})\right)
\] where \(I_{\rm inj}\) is cumulative injection and \(M_u\) unassigned
tail mass, both tested at \(e^{-10A_r}\). Thus \(J_0\le M^Ce^{-6A_r}\),
effective field error \(\le e^{-5A_r}\), and the same strict
improvements hold. At jumps the squared cost is still at most injected
mass times \(e^{-2A_r}\).

In particular the angular inequality in Lemma 6, integrated from each
assignment, gives chord distance
\(\le M^C(e^{-A_r}+e^{-5A_r})<e^{-A_r/2}\). The background comparison
after multiplying by \(\sqrt m\) gives relative error at most
\(M^C(e^{-12A_r}+e^{-5A_r})<e^{-A_r}\), using the lower density bound
and, for the paired sample, a fixed factor \(\sqrt2\). On the
provisional \(J_0\) stop the nonlinear coefficient costs
\(O(k^{100}(\sqrt k e^{-3A_r}+e^{-6A_r}))=o(1)\) in integral. In
particular these estimates use no decrease of the finite loss.

\paragraph{Lifts and clocks}

For a tail direction put \(u_p=\sqrt{d_p}y_p/Z\),
\(Z^2=\sum_p d_p|y_p|^2\). The scales \(d_p\) are \(b_p,c\) in the two
blocks in the large range, and \(b_p(t)/b_p(0),n(t)/n(0)\) in the
intermediate range. Omit an empty complement. The initial \(Z\) is the
unscaled deterministic test length in (C.5) or \(\sqrt k\) respectively.
Choose \(Z^\prime/Z\) as in Lemma 7. The diagonal rate of \(y_p\) is
\((1-a_p)G(u_p)-V_p/u_p-f_p\), with the teacher term omitted and the
corresponding complement errors off the span. Here
\(G(x)=\arcsin(x)/x-1\) with \(G(0)=0\) and \(V\) is the background
integral of the higher order kernel as in III. Equation (C.19) gains a
vector of norm \(\le M^Ce^{-30A_r}|y|\) by the same \(Z/\sqrt{d_i}\)
projection. It lies inside the existing allowance with the field test.
All uses before cutoff use the absolute error \(e^{-1.8A_r}\), and after
cutoff the normalized bound in Lemma 7. The log ratio of radius to \(Z\)
in Lemmas 8 and 12 gains \(O(e^{-30A_r})\) since the angular error is
tangent. The pre-cap integrals, scalar comparisons (C.20), (C.22),
contraction, gain and delay (C.23),(C.38),(C.39) thus retain their
errors. In Lemma 9 the transposition argument (C.24),(C.25) concerns
only the background driven by line masses bounded as there. The real
cubic comparisons (C.27),(C.28), the clock discrepancy (C.30) and the
reciprocal derivatives leading to (C.31) are before cutoff with
inverse-polynomial or larger leader modulus. The additive lift error is
already allowed there. The same applies to the winner comparison in
Lemma 11, and Lemmas 13 to 15 through (C.41) in the intermediate range.
The common clocks use actual reference moments and need no time
derivative of their errors. Lemmas 10 and 15 are deterministic
implications of those estimates and the original Gaussian events,
including the exceptions chosen after integration. In particular, for a
reciprocal \(K_1/y_i^2\) the direct extra derivative is bounded by
\(2K_1 M^C e^{-30A_r}|y|/|y_i|^3\). For the timed leaders
\(K_1\le 3M^2\), \(|y|\le M^{L_{\rm cut}}\) and \(|y_i|\ge M^{-C}\). The
integrated cost is below \(e^{-10A_r}\) by the choice of \(P\). The
upper log rate for \(|y_i|+e^{-A_r}\) at small coordinates pays at most
\(e^{A_r}\) times the additive error. Beyond cutoff the bound on
normalized small coordinates is a fixed multiple of
\(M^{1-L_{\rm cut}}+e^{-A_r}\) by the cubic inequality in Lemma 7, with
the added force included in the existing \(M^C e^{-2A_r}\) term. The
error in (C.27) from the added force uses the bounded scalar stability
factor on the other coordinates. Consequently the precisions
\(D^{-1.94},h^{-1.08}\) in (C.26), \(h^{-.90}\) in Lemma 11 and
\(h^{-4}\) in Lemma 14 are retained. The common clocks use the new
moments in their denominators. For clarity the large range clock is
\(x(0)=0\), \(x^\prime=D^2/(B\mu(x))\) with \(\mu(x)\) the expectation
of the truncated function \(\phi_x\) in Lemma 1. The intermediate cap
clock is \(\mathcal X(t)=D^2t_*/k-9/8+D^2\int_0^t ds/B\), extended
constantly to negative times. In particular the delay shift
\(D/(4\beta)\) with uncertainty \(O(h)\) in (C.38),(C.39) still costs
\(O(D^2 h/N)\) in the intermediate clock. The early count and all
waiting tests close on the stopped prefix.

For the early large range count, the scalar inequality for
\(Y=|y_j|+e^{-A_r}\) up to \(Y^2=D^4\) still has coefficients \(C/k\)
and \((1+C/D)/(6k)\) on \(Y\) and \(Y^3\). It forces a score
\(\ge D+\kappa C_E\log D\) for reaching \(d^{-20}\) in axis mass by
\(E_0+k/D^2\), where \(E_0=3k/(2D)-C_Ek\log D/D^2\). The upper count is
strictly below \(kD^{-50}\) on the event of Lemma 8. The log ratio test
at one in Lemma 9 concerns matched deterministic labels, giving
\(O(D/k)\) from the integrated inequality there. Neither calculation
relies on comparison between two perturbed directions by reflection.

The timing estimates concern a row up to the first cap on its axis by
any row. If a line has learned, apply the estimate at its first cap. For
a line still waiting, apply the winner inequality at the earlier time
guaranteed free of caps by (C.23) or (C.38). In the large range moving
back \(C_4D\) costs \(O(D^3/n_*)\) in the clock, with \(n_*=N_1\) or
\(N\). In the intermediate range the clock is evaluated at
\((t-D/(4\beta))_+\) and the uncertainty costs \(O(D^2 h/N)\). Use
(C.39) only for an observed hit in interval 1. Thus (C.32) and the
inclusions in Lemma 15 apply on both sides of any proposed crossing. The
age sums in Lemmas 10 and 15 then improve \(L_v\ge c_3B\) and give
\(B\asymp h_t\) and the sampled upper bound \(L_v\le CB\). In particular
\(h_{t_L}\sim N\) at a crossing in interval 1. The clock stops are
excluded by the survival estimate in Lemma 10 and the uncapped winner
estimate in Lemma 15. With the crossing data the remaining cap times in
the large extension and intermediate interval 2 are bounded respectively
by \(O(D h^{.60})\) and \(O(D/h^7)\), less than \(T_+=D h^{.65}\) and
\(D/h^6\). These implications are used only if the corresponding times
are available. The mass delays fit within the large extension or the
intermediate interval of length \((D+s_0)/(4\beta)\) after \(T\).

\paragraph{Mass budgets and switches}

The direct perturbation changes the log gain bounds used in Lemmas 8 and
16 by at most \(O(k^{100}e^{-30A_r})\). The exceptional-set grid in
Lemma 16 uses the same bounded speed of \(b_i\). Activation and
comparison-row calculations (C.42),(C.43) use (C.19) with the same lower
modulus and additive slack. The exclusions are uniform in the weights,
followed by the time grid of the realized continuous \(b_i\). Hence the
bound \(k^{11}\) on exceptional labels holds over the whole past of each
endpoint. The lower mass bound for the comparison rows integrates growth
from cap entry, including the period before assignment. The reverse
clock comparison for the rows at score \(1.01\lfloor s_j\rfloor\) saves
\((\tfrac32(1-1/1.01)+o(1))k/s_j\) in (C.42). Thus the bound in (C.43)
uses the same \(O(h+1/\rho)\) allowance, \(\rho=h^{-40}\). The log gain
estimates \(.9\sum_{\mathcal J}\lfloor s_i\rfloor\) on regular rows and
\(.92D\) on exceptional rows retain their slack. Thus the original bin
sum gives the bound \(e^{-.05s_0}\) in Lemma 16. In the large range the
upper log gain before assignment remains \(C\log d+C A_r\), giving the
budget by the same choice of \(\alpha\). At a proposed jump apply these
mass bounds through its left history, count all incoming rows in that
budget, allow the full jump in distance and adjusted moments, then apply
the waiting estimates on both sides, exactly in the order of III's
stopping table. No use of post-switch bounds is needed to justify a
switch.

\paragraph{Continuation}

At \(t_f\) cease assignment, split each line in its current proportions
and use autonomous comparison radii. The tests on \(F_+\) in Lemma 17
and the autonomous calculation (C.44) do not involve the real field. The
omitted log gain has additional integral \(O(k^{100}e^{-30A_r})\). Apply
rule 1 to the last squared inequality of Lemma 17 adding
\(M^{O(1)}e^{-60A_r}\) inside its braces. Both \(e^{-A_r}\) stops still
improve and the transfer error is \(o(k^{-100})\). The normalized even
residual is \(O(k^{-99})\) at this endpoint by (C.44).

All comparisons on stopped intervals apply also to two opposite initial
copies of half mass per draw in the even system, with separate errors
satisfying (F.45). Use \(D=\log m\) as before. Counts and squared mass
bounds use the independent labels, each duplicated at most twice. For
(C.2) rank the integrated upper bounds from (C.29) or Lemma 14 once per
independent label. They depend only on that label and the common
history. Mark both copies of each exceptional label. The exceptional
column count is unchanged since a label can contribute on only one
candidate column in these estimates. In the grid argument allow twice
the exception count. The first cap can use either copy and the winner
estimate can use a fixed one. In Lemma 1 the order omitting one draw
omits both copies. Halving starting masses changes log gains required by
at most \(\log 2\), absorbed in the stated delays. The background
interpolation uses the exact duplicate average. These changes allow
separate assignment times for the two copies. In particular the
comparison at a cap only needs one copy of each selected label for lower
mass bounds.

\subsection{Opposite pairs in the two remaining ranges}

Use the even comparison conditional on a stop for \(\omega\) in the
learning interval. The difficulty is that an exponentially small mass at
assignment can subsequently gain an exponential factor. We keep the
fractional difference of the two masses through this growth. An
imbalance can feed later arrivals via \(\omega\), so a polynomial bound
on each individual response alone would be insufficient.

In this section put \(h=\log k\) and keep \(D=\log m\) of III. Work from
reset until \(t_f\) in the large range, and until the earlier of
\(T,t_L\) in the intermediate range. The remainder of the intermediate
learning time is \(O(D)\) and will be handled separately. Write \(B\)
for the moment sum, \(F\) for III's envelope, and \(A_r\) for the
angular precision exponent. The following convention clarifies the
precision requirements. A negligible coefficient means bounded by
\(k^{-R}\) with a fixed arbitrarily large required exponent \(R\),
chosen \textbf{before} increasing \(P\). Constants and exponents in
polynomial-in-\(k\) estimates below are independent of sufficiently
large \(P\). Indeed \(D\le k^{1/2}\) here, the durations from reset
under consideration here are \(O(k)\), \(h\le D\), and the estimates
will use no dimension factors. Thus \(k^C e^{-c_1 A_r}\) for any fixed
\(C,c_1>0\) can be made negligible. For the input at reset and direct
forcing we may demand any fixed inverse power of \(d\) after fixing
\(P\), by rule 2 and (F.P).

In this section (C.1) to (C.44) refer to III by default. Write
\(\mathcal H(u)\) for its prescribed even potential on the sphere and
\(V\) for its higher order background term. In particular \[
 \mathcal H(u)=-l/2+\tfrac12\sum_{j\le k}(X_j-1)u_j^2+
 \tfrac c2|u_o|^2-\sum_{j\le k}(1-a_j)H(u_j)+V(u).
\] Here \(H(x)=\sqrt{1-x^2}+x\arcsin x-1-x^2/2\), \(G(x)=H'(x)/x\) by
continuous extension, \(\beta=H(1)\), \(\delta=2\beta\), \(g=1+\delta\),
and \(\beta_1=\pi/2-1\) in scalar formulae. These local functions and
constants are distinct from the forcing exponent, residual vector and
linear target. \(V\) integrates \(H(u\cdot w)\) against the background
mass measure. A waiting axis \(i\) has not yet reached \(\sigma_i\). The
first interval ends at \(t_L\) in the large range and at \(\min(T,t_L)\)
in the intermediate range. The large extension lasts \(T_+=D h^{.65}\)
and uses \(W=N/(1+T_+)\). On the first interval \(W=B\). The envelope
\(F\) of III has bounded integral and dominates \(1/W\).

Stop provisionally at \(|\omega|=d^{-H_0}\) with \(H_0\) large enough
for (F.45) and all smallness conditions below. The even row equations
have relative forcing at most \(2|\omega|+C d^{-H}\). This is within
(F.45). Thus the even transfer applies through the current stopped
prefix, including the distance and field estimates. In particular we may
use the bounds for completed stages and all conditional bounds up to the
current endpoint. We will prove on every such prefix \[
 \int|\omega|+\sup|\omega|\le k^{C} E,                                      \tag{F.46}
\] where \(E\) bounds the relative direct row forcing and absolute
coefficient forcing, \(|b-b_0|\) at reset and the maximum relative
difference \(|z_i+z_{m+i}|/|z_i|\) there. Use for \(E\) the maximum of
these bounds, including the normalized forcing tolerances, so that
\(E\le d^{-J}\) can be secured for any prescribed fixed \(J\) by
increasing the input precision. In particular this stop can be excluded.
All arguments below are pathwise on these prefixes except for one
additional uniform sampling estimate.

\paragraph{Some variation bounds for the even comparison}

Put \(d_j^*=l+1-X_j\) on teachers and \(l-c\) on the complement,
\(D_+=\max_j(d_j^*)_+\) including the complement. On this interval \[
 \int D_+\le C,\quad
 \max_j({\rm TV}\,a_j+{\rm TV}\,b_j)\le C,\qquad
 \int |d_j^*|\le C(1+h) .                                               \tag{F.47}
\] The last estimate uses (C.14),(C.15) and \(\int^{\sigma_j} a_j=O(1)\)
before learning, and \(|X_j-1|\le |a_j-1|+b_j\) with (C.13),(C.14)
afterwards. Off the span use \(\int c=O(h)\) from the reciprocal formula
following (C.13). We detail the stronger positive-part estimate. We use
that a scalar filter \(x'=p(t)(v-x)+e\), \(p\ge0\), tracks a bounded
variation input with \(\int p|v-x|\le |v(0)-x(0)|+{\rm TV}\,v+\int|e|\),
by differentiating \(|v-x|\) (include jumps by the triangle inequality).
Its variation is at most this bound plus \(\int |e|\). Additive jumps of
the output cost at most twice their variation.

Filter \(l\) by keeping in its equation in Lemma 4 only the rate
\(4(S+1/2)\) and target \[
 v=\frac{\sum(X_j-1)^2-\delta\sum a_j(1-a_j)-kn(1-c)}{S+1/2}.
\] Call the result \(\bar l\) with the same initial value. The omitted
error is \(O(kF)\) and total jumps negligible, so
\(\int|l-\bar l|\le C\) by damping. Put \(U={\rm TV}\,\bar l\),
\(V_x,V_a,V_b\) the maximum individual variations of \(X,a,b\). Here
\(n,c\) have bounded variation since their positive log rates when
present are bounded by \(C F\) by (C.11),(C.12), and they are bounded.
All variations are finite on a prefix. In differentiating the
denominator use \(S=\sum X_j+kn\). In fact \(|v|\le .05\) eventually by
(C.12), \(n=o(1)\) and \(\max |X_j-1|\le .101\) (the square term and
negative \(a_j(1-a_j)\) part beyond one are small). Indeed
\(\max|X_j-1|^2\le .101^2\), \(\delta a_j(1-a_j)\le\delta/4\) with
negative part \(O(F)\), and \(S=k+O(1)\). Differentiating the numerator
costs at most \(.202 k V_x+(\delta+o(1))k V_a+O(k)\) in variation. The
denominator contributes at most \((.05+o(1))V_x+O(1)\) after division.
These bounds apply along linear interpolations at jumps as well.
Filtering gives \[
 U\le C+.26 V_x+.15 V_a .
\] For \(X_j\) the target at rate \(2X_j\) is
\(1+\bar l+\delta a_j(1-a_j)/X_j\) up to integrable errors. Indeed
\(X_j^\prime=2X_j(l+1-X_j)+2\delta a_j(1-a_j)+O(F)\) between injections.
The last term of the target has partial derivatives bounded by \(.16\)
in \(a_j\) and \(.045\) in \(X_j\) by (C.12). For \(a_j\) at rate
\(2g a_j\) the target is \(1+(\bar l-b_j)/g\). Thus \[
 .955 V_x\le C+U+.16 V_a,\qquad V_a\le C+(U+V_b)/g .
\] Finally \(w_j=1+\bar l-X_j\) satisfies
\(w_j'\le\bar l'-2X_jw_j+C(F+|l-\bar l|)\) since \(a_j(1-a_j)\ge-CF\),
with downward jumps. Compare all positive parts to the same convolution
with rate \(1.798\) and forcing \(|\bar l'|+C(F+|l-\bar l|)\). Hence
\(\int D_+\le C+U/1.798\) using also \(\int l_+=O(1)\). Since
\(b_j\le1-(1-\delta)a_j+CF\le1+o(1)\) by (C.12),
\((b_j^\prime)_+\le2(1+o(1))(D_++F)\). Twice the positive variation plus
the initial value gives \(V_b\le C+2.24 U\). The coefficient on
substituting these bounds in the inequality for \(U\) is \[
 \frac{.26}{.955}\left(1+.16\frac{3.24}{g}\right)+.15\frac{3.24}{g}<.823 .
\] This proves (F.47).

\paragraph{Linear response conventions and crude estimates}

For a pair write \(z,\tilde z\) for either member and the negative of
its partner, fixing this choice throughout a response calculation. Set
\(x=(z-\tilde z)/\sqrt2\), and use \(Y=\sqrt2 z\) as base row, of mass
\(r=|Y|^2\). The odd output of this pair is \[
 T(Y)x+O(|x|^2),\qquad T(Y)=|Y|(I+uu^T),\quad u=\widehat Y .
\] Indeed \(|z|z-|\tilde z|\tilde z=T(z)(z-\tilde z)+O(|z-\tilde z|^2)\)
and \(T(\sqrt2 z)=\sqrt2 T(z)\). Interchanging the physical rows leaves
\(x\) unchanged. Their actual even field is common and even in
direction, so the two even velocities in the difference equation are
values of the same odd vector field at \(z,\tilde z\). The two odd
forces add with the same sign after subtraction. With \(H_Y\) the
Hessian of the negative row potential of the even reference at \(Y\),
the difference equation to first order is \[
 x'=H_Y x-T(Y)\omega .                                                    \tag{F.48}
\] In the rest of the proof we keep track of the errors in using (F.48).
Use \(\epsilon\) for the direct normalized error bound, excluding the
odd term. On any prefix put \(U_0=\int|\omega|\), \(E_1=E+U_0\). The
actual finite even field has value and gradient error \(\le e^{-2A_r}\),
so by rule 2 its Hessian error is \(O(\sqrt k e^{-A_r})\). Taylor errors
in (F.48), divided by \(|Y|\), are bounded by \[
 C\epsilon+C\sqrt k e^{-A_r}|x|/|Y|+
 Ck(|x|/|Y|)^2+C|\omega||x|/|Y| .
\] Indeed use I's Lipschitz Hessian on directions and the Lipschitz
derivative of \(|z|z\). The estimate for the actual odd force follows
from \((T(z)+T(\tilde z))/\sqrt2=T(Y)+O(|x|)\) in operator norm. The
same estimates allow replacing the base trajectory in the homogeneous
propagator by the solution driven by the prescribed reference field from
its own reset value, provided the relative displacement is negligible.

We bound the homogeneous propagators needed for linearization. On
background rows the upper row curvature is bounded by \(C(D_++F)\) by
the proof of III Lemma 6, using the exact diagonal quadratic part. The
actual background directions have the same square bound up to a constant
by the relative test. Relative propagation costs at most a polynomial in
\(k\) since the squared norms relative to reset vary by polynomial
factors by (C.16) of III or the intermediate moment representation. On
tail rows through our interval only one teacher coordinate \(i\) can be
large, by Lemmas 8 and 12. All others have squared maximum with bounded
integral by (C.18),(C.20),(C.37) and the cutoff. Up to the first cap of
this row or learning of \(i\), whichever is earlier,
\(\int u_i^2=O(1+h)\) by (C.19) up to cutoff and the lower lift estimate
(use \(M=d\) in the large range only with the refinement below). After
learning use \(\int|1-a_i|=O(1+h)\). Outside the interval from cap to
learning the higher teacher Hessian costs \(C\max_j (|1-a_j|u_j^2)\) by
the block proof of II (B.8) (when a square is large use the bounded pole
estimate). To divide a homogeneous propagator from \(s\) to \(t\) by the
length growth, add \(\log(|Y(s)|/|Y(t)|)\) to its log norm bound. Before
cap or learning this is \(O(1+h)\) by the log mass identity of Lemmas 8
and 12, since \(Z\) is polynomial above and below and the higher terms
have integral \(O(1+h)\). This uses the signed change of log radius and
so includes the quadratic excesses \(X_j-1\). After learning we need
only an upper bound on this log ratio. The lower bound on \(Z(t)/Z(s)\)
proved below suffices, even beyond cutoff, since the higher terms now
cost \(O(1+h)\) by (C.14) and the transverse square estimates. For rows
with no possible leader cutoff cannot occur. From cap to learning the
upper \textbf{relative} curvature (upper Hessian plus
\(2\mathcal H(u)\)) is bounded by \(C(D_++F+|u-e|)\) with \(e\) the
signed pole, by the radial and tangential blocks and the pole inequality
of Lemma 6. Here the variation from the pole costs \(C|u-e|\) for the
quadratic and teacher terms, by I (A.4) for the single large teacher
term and the small-coordinate block bounds for the others. For \(V\)
drop its favourable projected Hessian and use (C.4) of III. In
particular at the pole before learning the relative tangential block has
upper bound \(X_i-1+\max_p(1-X_p)_+-\beta_1(1-a_i)+O(F)<0\) by (C.12),
the relative radial block is zero and the mixed block vanishes. The
distance has bounded integral by contraction. These estimates apply on
any subinterval.

Here is a dimension independent justification of the lift bounds used
for this propagation. For the given direction and tangent error continue
the scalar equation \(Z^\prime/Z=l+\lambda\) with \(\lambda\) the scalar
removed in the projection of Lemma 7, even beyond the cutoff used in III
for coordinate estimates. Define the lift by \(y_p=Zu_p/\sqrt{d_p}\), so
(C.19) continues to hold. In the large range retain \(d_j=b_j\) on
teachers and rescale the entire complement by \(d_o=c(t)/c(0)\) when
present. Its initial lift vector has entries
\(\sqrt{c(0)}q_p(1+O(k^{-1/2}))\), \(p>k\), up to the sample coupling
error in norm. The deterministic norm squared is \(\le C D k n(0)\) by
(C.5). The ratio \(c(t)/c(0)\) and its inverse are polynomial in \(k\)
by (C.11),(C.14) and \(\int c=O(h)\). Its diagonal errors are bounded in
operator norm by (C.17), even without rotation symmetry. Also
\(b_j\ge k^{-C}\) by (C.13) and \(R\ge k^{-C}\). At reset the error
relative to the deterministic test in these lift coordinates has norm at
most \(k^C e^{-.4\eta D}\) after allowing the additional reset
precision. The factors \(1+O(k^{-1/2})\) of (C.5) remain in the
deterministic initial data. In the intermediate range use the block
convention of Lemma 7. All scales and their inverses in either
representation are now at most \(k^C\).

Every diagonal rate in (C.19) is bounded below by \(-CF\), since
\((a_j-1)_+\le CF\), and the transformed tangent error has norm at most
\(k^C e^{-2A_r}|y|\). Hence \[
 (\log|y|)'\ge-CF-k^C e^{-2A_r},\qquad Z(t)/Z(s)\ge k^{-C}\quad(s\le t).
\] This uses no upper bound on the leader lift after learning. The
identity for \(\log(\sqrt r/Z)\) in Lemma 12 follows by cancelling the
common projection scalar and remains valid beyond cutoff. Prior to cap
or learning, the other teacher lifts are \(O(\sqrt D)\) by (C.20) or
(C.37), and the complement contribution is polynomial in \(k\) by its
linear rate bound. The original cutoff cannot intervene here by Lemma 7.
Since \(u_i^2\le .9\), \(Z\) and the leader lift are polynomial from
above as well. The lower lift estimate gives \(|y_i|\gtrsim\sqrt D\) for
a possible leader. Integration of
\((\log|y_i|)'\ge .9u_i^2/6-CF-k^C e^{-2A_r}\) proves the claimed
\(O(1+h)\) integral. If there is no possible leader, all teacher squares
have integrable maximum and the same lower ratio bound suffices. For
backgrounds, ratios of squared lengths are polynomial by (C.16) and the
intermediate coordinate comparison, since the density is \(\gtrsim W\)
and at most polynomial in \(k\). Thus these estimates introduce no
\(\log d\) in place of \(h\).

Writing \(P_Y(t,s)\) for the homogeneous propagator in (F.48), we have
proved \[\|P_Y(t,s)\|\,|Y(s)|/|Y(t)|\le k^C\] on any subinterval. One may
use the actual radius for this division, since its additional log drift
has negligible integral. This also proves that the true maximum relative
pair difference is \(\le k^C E_1\). To see this, stop at \(k^{-L}\) with
\(L\) larger than the propagator exponent plus 10, apply variation of
constants to (F.48), absorb the linearized errors, then take \(H_0\) and
input precision sufficiently large. Comparing the base row to the
prescribed-field trajectory by the identical Taylor argument gives
relative error \(k^C e^{-2A_r}\), from equal initial data. For
backgrounds one can instead use the transported sample by the relative
test. Consequently in relative responses and in summed odd output,
errors from these replacements, initial data and direct forces cost at
most \[
                    k^{C} E+\text{negligible}\cdot U_0 .                  \tag{F.49}
\] This follows by variation of constants once more, using the Lipschitz
Hessian, \(S=O(k)\) and the polynomial horizon. In particular the
unforced test can be used to calculate the derivative of a tail
trajectory with respect to a velocity impulse. Reversing a base
direction preserves the bounds.

For example, writing \(q_x=\sup |x|/|Y|\), Duhamel's formula before the
relative stop gives \[
 q_x\le k^{C_0}\{E_1+(e^{-A_r}+q_x+U_0)q_x\}
\] with all duration factors included. Here \(U_0\le Ck d^{-H_0}\).
Choose the stop exponent greater than \(C_0+10\) and take \(P,H_0\) and
the reset precision sufficiently large. This proves
\(q_x\le 2k^{C_0}E_1\). With the same argument for the change of base,
each coefficient difference of size \(\nu\) contributes at most
\(k^C\nu E_1\) to the response error. The summed Taylor remainder is at
most \(Ckq_x^2\). Both estimates give (F.49) since \(E_1\) is small on
the provisional stop. In these calculations one freezes the entire
realized reference history when varying an impulse. There is no
differentiation of its dependence on the rows or of hitting times.

For the replacement by a prescribed trajectory \(\bar Y\), the relative
displacement satisfies the same estimate with input \(e^{-2A_r}\), since
\(Y\) follows the reference field up to that relative velocity error
times an absolute constant. If \(P_{\bar Y}\) denotes its propagator,
the identity \[
 P_{\bar Y}(t,s)-P_Y(t,s)=\int_s^t P_Y(t,v)(H_{\bar Y(v)}-H_{Y(v)})P_{\bar Y}(v,s)\,dv
\] with the same radius weights gives a polynomial bound for
\(P_{\bar Y}\) in relative units and a difference at most
\(k^C e^{-2A_r}\) in those units. Indeed the Hessian difference is
bounded by \(Ck\) times the relative displacement, and its integrated
product with the propagator bound is \(o(1)\). For the transported
background base one uses the relative test \(e^{-A_r}\) instead. In
particular these replacement errors in the response to \(\omega\)
multiply \(U_0\). An absolute error of size \(e^{-A_r}\) alone would not
give (F.49).

\paragraph{A transverse impulse before arrival}

We prove the estimate needed to pass from one axis to another. Call the
first interval of III (with \(W=B\)) the first interval here as well. In
this interval \(B\) is forward comparable from above, \(B\gtrsim N\),
\(\int dt/B\le C/D\). For a tail row which reaches a cap on \(i\) before
its learning and in this interval, consider an impulse of unit
time-integrated \(\omega_j\) on another teacher coordinate \(j\) at time
\(s\) before this cap. Require that \(a_j\) has already reached
\(k^{-L_0}\), \(L_0\) any fixed large constant. At a later time \(t\)
through this cap, or subsequently while \(i\) is still waiting in this
interval, the relative response is bounded by \[
                       C\sqrt{B(s)/B(t)} .                               \tag{F.50}
\] Here the cap time is that of this row, which can be later than
\(\tau_i\). The same estimate holds up to a still pre-cap endpoint for a
possible leader \(i\) while waiting, restricting to candidates of Lemma
13 in the intermediate range. It is important here to allow a change of
time of arrival, even when the transverse coordinates themselves remain
small.

We supply the details. Use the unforced test above, with \(d_p=b_p\) on
teachers in the large range, \(d_p=b_p(t)/b_p(0)\) there in the
intermediate range, and the complement scales of Lemma 7. Use its lift
as in (C.19), writing \(n_p=\sqrt{d_p} y_p\) for its components,
\(Z=|n|\), and \(x=u_i^2\). This \(n\) denotes a vector only in this
calculation. Up to the cap, \(Z^2\asymp B\), \(|n_p|\le C\sqrt{D b_p}\)
on other teachers, and \(b_i\asymp1\). For the transverse sum use (C.20)
and the sampled bound \(\sum b_pq_p^2\le CB\) in Lemma 10 throughout the
first interval in the large range. In the intermediate range use (C.37)
and (C.41) for candidates. In the intermediate range a row used for a
switch in this interval must have entered its own cap before learning,
so is a candidate by Lemma 13. The upper bound on \(Z^2\) follows by
bounding the transverse sum and dividing by \(1-x\ge .09\). It uses
(C.20) or (C.37) through this individual cap, with no timing assertion
for a later cap. For intermediate candidates the initial transverse
teacher lifts are \(O(\sqrt h)\) and the weighted sum uses the original
Gaussian coordinates by Lemma 3. Complement squared norm is \(O(D)\)
there. In the large range the complement contribution is
\(\le C Dkn+o(1)\) by (C.5),(C.19),(C.20) and
\(\sum_{p>k}q_p^2\le4D(d-k)\). This is \(O(B)\) since through \(E_0\)
one has \(B\asymp k\), \(n=O(k^{-1/4})\), and later \(n\le C/(1+t)\).
All estimates transfer to the unforced base by the preceding relative
bound. For the lift, integrate the diagonal lift with no error,
observing that the scalar defining \(Z\) changes in log by at most
\(k^C e^{-2A_r}\) by the angular comparison. In the large range the
initial exponentially small additive error in the other teacher lifts
can be absorbed in \(C\sqrt D\). The estimates hold up to the actual cap
time with \(x\le .91\). For a leader, \(y_i^2\gtrsim D\) by (C.5) or
Lemma 3 and the lower rate. Also \[
 \int x^2\le C .
\] Indeed \((y_i^2)'\ge c x y_i^2-CF y_i^2\). Remove the integrable
linear term and use \(x\le C y_i^2/B(t)\) at all earlier times by
forward comparability. More precisely, for
\(Y_1=y_i^2\exp(C\int_0^v F)\) one has \(Y_1^\prime\ge c xY_1\) and
\(x(v)\le C Y_1(v)/B(t)\) for \(v\le t\). Integrating
\(x^2\le C Y_1^\prime/B(t)\) costs at most \(C y_i(t)^2/B(t)\le C\).

For differentiating the paired potential we record a useful detail. In
the diagonal lift rates the terms \(V_p/u_p\) can be treated as
functions of the squared coordinates with partial derivatives bounded by
\(C/B\) up to negligible operator errors. More precisely replace \(H\)
in \(V\) by a smooth even function agreeing on \([-1/2,1/2]\) and having
bounded derivatives through order four on \([-1,1]\). The spherical
value, gradient and Hessian errors are negligible by the sign tail bound
of III (C.4), since the projected singular Hessian of each kernel is
bounded by I (A.4). The quotient error itself is negligible by the
reflected arcsine bound in III (C.4). For this impulse calculation use
the smoothed \(V\) in the unforced test, leaving the background and
moment paths unchanged. The change in the actual Euclidean test velocity
per unit length and its row derivative is negligible by the spherical
estimates and radial block formula. Thus the trajectory and its relative
linear response change negligibly by the same polynomial propagation and
Taylor argument as for (F.49), comparing Hessians at different
directions using the original field. The lift scale also changes
negligibly in log before cap by integrating its scalar equation (the
ambient first derivatives on the sphere are Lipschitz by the arcsine
angle formula). This avoids differentiating any singular ambient
quotient. For the smooth part, pairing sign \(p\) writes the quotient as
\(w_p^2\) times an average of \(H''\) along the reflected interval.
Pairing sign \(q\) and using bounded fourth derivative bounds its
derivative in \(u_q^2\) by \(Cw_p^2 w_q^2\), also for \(p=q\) by
symmetry of the interval. Integrate and use III (C.17)'s mixed moment
proof. In the intermediate range for two teacher indices the same
\(C/B\) follows from the lower density \(\gtrsim B\) on retained labels
by (C.10), (C.11) and the moment representation in Lemma 5, with fourth
moments of \(\sqrt k v^0\) bounded. Complement indices cost at most
\(c=O(k/d)\) by rotation symmetry. These arguments also bound the
tangential restriction of the ambient Hessian of the smoothed \(V\) in
norm by \(C/B\) on this interval, using the quotient bound \(C/B\) (pair
signs as in III (C.4) with the mixed moments just proved) and the matrix
bound \(C|u_p u_q|/B\) for the remaining entries. On the large-range
extension use \(C/W\) instead. Negligible operator errors throughout
this calculation are harmless by the crude polynomial propagator since
the smoothed Euclidean response differs by less than any required
inverse power of \(k\).

In detail, for the smoothed function write \(A_p=V_p/u_p\) and
\(t_q=u_q^2\). The sign average defining \(A_p\) is the integral of \[
 \frac{w_p^2}{2}\int_{-1}^1 H_{\rm sm}''\left(\sum_{q\ne p}u_q w_q+\theta u_p w_p\right)d\theta
\] averaged over the remaining signs. The first derivative in \(u_q\)
vanishes at zero and the second is bounded by \(Cw_p^2w_q^2\) before
integration over magnitudes. This proves the bound for
\(\partial_{t_q}A_p\) including zero by taking limits. The Hessian is
\(\operatorname{diag}(A_p)+(2u_pu_q\partial_{t_q}A_p)_{pq}\), whose
second term costs \(C/W\) by Cauchy-Schwarz, with no factor \(d\). For
the original potential use spherical derivatives from I (A.4),
subtracting the quadratic term, and the radial block formula. There is
no need to evaluate an ambient second derivative at a pole. The
exceptional sign error is bounded by \(Ck e^{-\kappa/Q}\) plus the
complement tail of III (C.4) where applicable, for support square bound
\(Q\). Here \(Q\lesssim (1+\eta D)/W\) in the large range and
\(Q\lesssim s_0/B\) in the intermediate range. Thus \(1/Q\gg h\)
throughout. This also supplies the two-sided row Hessian bound
\(O(1/W)\) for the contribution of \(V\) below.

Freeze the history, including \(a,b,c\) and all switching times. The
linear response to a unit impulse at \(s\) means propagation with
initial vector \(-T(Y(s))e_j\) at \(s\). In a neighbourhood of this
unforced path up to the indicated pre-cap endpoint the smoothed lift has
bounded first derivatives, with \(Z\) bounded away from zero and all
teacher squares bounded away from one. The variational equations follow
by subtracting the integral equations, dividing by the impulse size and
using bounded convergence and Gronwall. Choose the initial change in
\(n\) at the impulse to be \(-Z(s)e_j\), projecting by normalization
(the change of log radius is \(-2u_j(s)\) and the direction change is
\(-e_j+u_j(s)u(s)\)). Evolve thereafter by the unprojected lift rates \[
 n_p'=[d_p^*+(1-a_p)G(u_p)-V_p/u_p]n_p
\] with teacher term omitted off the span. Use dots for variations. Put
\(P_i=3/y_i^2\) with \(\dot P_i(s)=0\),
\(L=\sum_{p\ne i}|n_p\dot n_p|\). In this computation \(L\) denotes the
indicated sum, primes differentiate time and dots differentiate the
impulse amplitude at zero. For \(s\le v\le t\) before cap, with
arguments suppressed, \[
 |\dot P_i|'\le CF|\dot P_i|+C L/B^2,\qquad
 L(v)\le C\sqrt{B(s)D}\,{b_j(v)\over\sqrt{b_j(s)}}
       +C B(v)D\int_s^v (L/B^2+x^2|\dot P_i|)\,du .                    \tag{F.51}
\] The following calculation is for the smoothed test. Returning to the
original response costs a negligible additive operator error as above.
To verify the first inequality differentiate the leading term
\(-b_i^*(1-a_i)(6G(\sqrt x)/x)(1-x)/\sum_{p\ne i} n_p^2\) in \(P_i'\),
where \(b_i^*=d_i\) is the lift scale. At fixed transverse norm it is
nonincreasing in \(P_i\) because \((1-x)G(\sqrt x)/x\) decreases by the
decreasing positive coefficients of the arcsine series after the linear
term. Indeed the coefficients of \(G(\sqrt x)/x\) are
\(\binom{2r}{r}4^{-r}/(2r+1)\) for powers \(x^{r-1}\), \(r\ge1\). At
fixed \(P_i\), the derivatives in the transverse squared norm cost
\(C/B^2\) on \(x\le .91\). The other term is \(2P_i(V_i/u_i+f_i)\). Use
\(\sum|\dot{(u_p^2)}|\le C(L/B+B x^2|\dot P_i|)\), \(P_i x\le C/B\) and
the derivative bound just proved. In fact \(n_i^2=3d_i/P_i\) gives
\(|\dot{(n_i^2)}|\le C B^2 x^2|\dot P_i|\), and
\(\sum_{p\ne i}|\dot{(n_p^2)}|=2L\). Division by \(Z^2\asymp B\) bounds
both the normalized square variations and \(|\dot Z/Z|\). The error
\(P_i\sum|\dot{(u_p^2)}|/B\) is bounded by \(C L/B^2+C|\dot P_i|/B\)
since \(P_i\lesssim 1/D\) and \(P_ix^2\le C/B\). For the second
inequality separate the direct diagonal term in the variation of
\(G(u_p)\) on a transverse teacher. Writing \(G(u_p)=g_2(u_p^2)\), this
term in \(\dot n_p'\) is \(2(1-a_p)g_2'(u_p^2)u_p^2\dot n_p\). Put it in
the scalar homogeneous propagator. It costs a bounded factor since
\(|g_2'|\le C\) there and \(\int D/B\le C\). The remaining normalization
term in the log rate costs at most \(C u_p^2|\dot Z/Z|\) with
\(|\dot Z/Z|\le C(L/B+B x^2|\dot P_i|)\). Thus the remaining variation
of each transverse log rate is at most \(CD(L/B^2+x^2|\dot P_i|)\) by
\(u_p^2\le CD/B\) on transverse teachers and the paired bound.
Integrating the linear equation gives a contribution to
\(|\dot n_p(v)|\) bounded by \(C|n_p(v)|\) times the integral of this
last bound, since the extra homogeneous term has bounded absolute
integral. The same holds at zeros directly. Multiply by \(|n_p(v)|\) and
sum, using \(Z^2(v)\le C B(v)\). The direct impulse term is bounded
using \(|n_j(v)|\le C\sqrt{D b_j(v)}\) and the propagator of the scalar
transverse equation bounded by \(C\sqrt{b_j(v)/b_j(s)}\) by
(C.11),(C.19) and \(\int D/B=O(1)\). This proves (F.51).

With \(I(v)=\int_s^v L/B^2\) we have \(|\dot P_i|\le C I\) and the
integral in (F.51) is \(\le C I(v)\) by \(\int x^2\le C\). Gronwall in
\(D\,dv/B\) therefore gives \[
 I(t)\le C\sqrt{B(s)D}\int_s^t {b_j(v)\over\sqrt{b_j(s)} B(v)^2}\,dv
       \le C\sqrt{B(s)}\, B(t)^{-3/2}.                                   \tag{F.52}
\] For the last inequality, the part of \([s,t]\) preceding \(\sigma_j\)
has at most \(C_{L_0}\log k\) time units by positive growth and
\(b_j(s)\asymp1\) if this part occurs. Its cost satisfies the bound
since \(B(t)\gtrsim N\gg D h^2\). After the hit use
\(\int b_j(v)^2\,dv\le C b_j(s)\) by the minimum of forward
comparability and the age bound (C.13), and
\(\int_s^t B^{-4}\le C/(D B(t)^3)\). Indeed for
\(v\ge\max(s,\sigma_j)\), \[
 b_j(v)\le C\min\{b_j(s),(1+v-\sigma_j)^{-1}\}.
\] Splitting the age integral at \(1/b_j(s)\) proves the first square
estimate. Forward comparability gives \(B(v)\gtrsim B(t)\), hence the
second estimate from \(\int B^{-1}\le C/D\). Cauchy-Schwarz cancels both
\(\sqrt{b_j(s)}\) and \(\sqrt D\) in (F.52). The part before learning
contributes at most \(C_{L_0}\sqrt{B(s)D}\,h/B(t)^2\) and is absorbed
uniformly for fixed \(L_0\).

Now \(|\dot n_i/n_i|\le C B(t)x(t) I(t)\). The norm of the transverse
variation divided by \(Z(t)\) is at most \(C(\sqrt{B(s)/B(t)}+D I(t))\)
by the integrated log rate calculation. This proves the angular bound.
For the radius use III Lemma 12's identity for \(\log(\sqrt r/Z)\). The
variation of its right hand side is bounded by \[
 C(x+D/B)(L/B+B x^2 I).
\] Indeed \(2H(u)-uH'(u)\) has derivative \(O(u^2)\) in \(u^2\) up to
square \(.91\), and the \(V\) terms use the paired derivative bounds. To
integrate the \(xL/B\) term, (F.51) gives
\(L/B\le C\sqrt{B(s)D}/B+CD I\), and Cauchy-Schwarz applied to the
impulse term gives
\(\int x\,\sqrt{B(s)D}\, b_j/(\sqrt{b_j(s)}B)\le C\sqrt{B(s)/B(t)}\),
using \(\int x^2\le C\), \(\int b_j^2/b_j(s)\le C_{L_0}(1+h)\) and
\(D(1+h)\lesssim B(t)\). In particular the factor
\(C_{L_0}\sqrt{D(1+h)/B(t)}\) can be bounded by one eventually. The
remaining \(D I(t)\int x\) is bounded as desired since \(\int x=O(1+h)\)
and \(D(1+h)\lesssim B(t)\). Use (F.52) at the integration point and
\(\int x^2\le C\) for the \(B x^2 I\) terms, and \(D I(t)\) for
\(D L/B^2\). The initial variation of \(\log(\sqrt r/Z)\) is
\(-u_j(s)\). Adding the variation of \(\log Z\) proves (F.50). From the
individual cap to learning, or the end of the available interval,
relative propagation costs only a constant by (F.47), the integrable
angular distance and the pole block estimate above. This also handles
impulses after cap, since \(B(t)\le C B(s)\) and
\(\|T(Y(s))\|\le2|Y(s)|\). The pre-cap assertion in the intermediate
range is used only for the indicated candidates.

On the large-range extension from \(t_L\) to \(t_f\), relative
propagation for a possible leader still waiting, up to cap and then
learning, costs at most \(D^C\). If the row has not reached its cap at
the crossing, the norm of the transverse components of \(n\) there is
\(O(\sqrt N+D)\) by the weighted bound of Lemma 10 and the complement
estimate, and remains so up to a constant by (C.20) and forward
comparability. Before cap the leader lift is therefore \(\le D^C\) since
\(b_i\gtrsim1\) and it starts at least \(\gtrsim\sqrt D\). Thus
\(\int u_i^2=O(\log D)\) there. The weighted norm \(Z\) stays between
inverse and positive powers of \(D\) before cap by the preceding bounds
and Lemma 7. The log radius identity and the curvature argument for
(F.48) give the asserted bound, since the upper Hessian is bounded by
\(C(D_++F+u_i^2+D/W)\) before cap. Its integral and the signed change of
log radius are \(O(1+\log D)\) there. From cap to learning use the
constant relative bound, also if the cap preceded the crossing. In
particular (F.50) through the crossing followed by this factor suffices
for late targets. When applying the relative bound to a homogeneous
perturbation at the crossing, a perturbation of log radius alone stays
constant and an angular perturbation is covered by the same row
propagator.

\paragraph{Reduction to a diagonal response with signed sources}

From here on \(s_i\) denotes a time and \(f_i\) a signed source,
superseding the score and averaged error notation of III. Choose a fixed
large \(L_0\) and let \(s_i\) be the first time \(a_i\ge k^{-L_0}\),
using only observed times. Before \(s_i\) discard the assigned pairs on
that axis from the odd output calculation. Their difference at \(s_i\)
will be included. At \(s_i\) keep all pairs with at least one member
assigned to \(i\) by then, called the group on \(i\). Choose such a
member as the base in (F.48) over its entire past. This is possible even
for a switch at a jump. Since \(a_i(s_i)\le k^{-L_0}+e^{-10A_r}<.1\),
the axis is still waiting. The reversed members are close to the same
signed pole by the pair bound, and cannot be assigned elsewhere. Prior
to this switching time each group member with an assignment has entered
its cap before learning. Hence the other member is close to the pole at
the switch too. At \(s_i\) the total mass of this group is
\(\le k^{-L_0}+O(e^{-10A_r})\) by the injection and unassigned budgets.
The mass of assignments on \(i\) from outside this group after the
switch is subsequently at most \(k^{C(L_0)}e^{-10A_r}\). Their odd
output, summed by whole pairs, is thus bounded by this mass times
\(k^C E_1\). In fact between switch and learning there are at most
\(C_{L_0}h\) units by (C.12), and afterwards the absolute pole log rate
has integral \(O(1+h)\) by (C.13),(C.14). Assigned log rates differ by
\(O(k^C e^{-A_r/2})\). These arguments apply also to a truncated prefix.
The unassigned mass is already negligible. Throughout this proof when
summing pairs with one omitted member use the relative pair bound to
charge the whole pair to the counted member up to a factor three.

At the switch place each base row \(Y\) of the group on its signed pole
and evolve by the exact pole rate in the prescribed reference. This
changes relative coefficients negligibly by Lemma 6, the pair proximity
and integration of the log rate difference. In particular the sum
\(\tilde a_i\) of the resulting squared lengths differs from \(a_i\) by
a negligible amount (including the difference between \(2|z|^2\) and the
actual pair total, bounded by \(k^C E_1\) times mass). For each pair the
chosen base is an assigned row and stays within the assigned direction
test for the rest of the prefix. After the switch \(\tilde a_i\) follows
the exact pole rate with no subsequent jumps. For the portion assigned
at switch the log length discrepancy is at most \(k^Ce^{-A_r/2}\) by
integrating the assigned direction and field tests. Unassigned partners
contribute at most the unassigned budget at any time they remain
unassigned. Together with the later injection bound and (F.49), this
gives \[
 \sup_{t\ge s_i}|\tilde a_i(t)-a_i(t)|
 \le k^{C(L_0)}e^{-A_r/2}+k^C E_1 .
\] The variation is bounded by (F.47), since the difference in
continuous derivatives is bounded by a constant times this error plus
\(k^C e^{-A_r/2}\), and the jumps have bounded total size. Extending
\(\tilde a_i\) by zero before switching gives variation \(O(1)\)
uniformly for any fixed sufficiently large \(L_0\) eventually.
Homogeneous transverse propagation in (F.48) at a pole has upper rate \[
 d_p^*-(\beta_1-\delta)(1-a_i)+O(F)\quad(p\ne i),
\] At \(e_i\) the higher teacher term in the tangential row block
contributes \((2H(1)-H'(1))(1-a_i)=(\delta-\beta_1)(1-a_i)\). This is a
two-sided estimate by the projected Hessian bound for \(V\) above and
the block formula. Reflection symmetry makes the blocks diagonal. Its
positive part integrates to \(O(1)\) by (F.47). The initial transverse
differences at switches may thus be discarded with total output error
\(\le k^{C-L_0/2} E_1\) by the small mass at switching, Cauchy-Schwarz,
and the crude bound before switches. Here \(C\) is independent of
\(L_0\). More explicitly the sum of the switched squared transverse
initial errors is at most \(k^{C+1-L_0}E_1^2\), and the subsequent
transverse propagators have bounded norm. The final output operator has
norm \(O(\sqrt k)\). Equivalently apply (F.48) after switch with pole
coefficients, charging the small changes in the coefficients times the
actual differences by (F.49). Radial propagation in relative units has
no growth. In particular no loss depending on \(L_0\) multiplies the
\(k^{-L_0/2}\) error.

Keep the radial difference as a signed source \(f_i(t)e_i\) starting at
\(s_i\). At a pole the radial component of \(x\) divided by \(|Y|\) in
the fixed coordinate \(e_i\) for either pole sign has derivative
\(-2\omega_i\) by (F.48), because the radial homogeneous rate is exactly
the log length rate. Its output is twice this quotient times the base
squared length in coordinate \(i\). Thus, up to (F.49), with
\(U_i=\int|\omega_i|\), \[
 f_i=2\tilde a_i(t)\left(c_i-2\int_{s_i}^t\omega_i\right),\qquad
 |c_i|\le \max_{\rm group}|x(s_i)|/|Y(s_i)|,\qquad
 \sup|f_i|+{\rm TV}\, f_i\le C(|c_i|+U_i).                              \tag{F.53}
\] The average \(c_i\) uses the fixed mass proportions at switching. In
particular if \(Y_\nu\) are the group bases at switching,
\(c_i=\sum_\nu |Y_\nu|\langle e_i,x_\nu\rangle/\sum_\nu |Y_\nu|^2\)
there. Extend \(f_i\) by zero before \(s_i\) and take zero for missing
switches. Jumps are included. Constants here can be taken independent of
\(L_0\) for large \(d\).

For backgrounds use the linear response (F.48) with transported sample
bases. We can replace the resulting odd output operator by its continuum
counterpart, with error negligible times \(U_0\), uniformly on the
histories used here. We give details because the forcing and arrival
order are sample dependent. If \(P_Y(t,s)\) is the homogeneous
propagator, the impulse kernel being averaged is \[
                    T(Y(t))P_Y(t,s)T(Y(s)) .
\] Here \(Y\) is the continuum row before sample scaling. Include zero
on excluded labels and the same truncated radial multiplier as in III
Lemma 6. The kernel has norm and endpoint Lipschitz bounds \(k^C\) by
(F.47), the background density bounds and the Hessian bound \(O(k)\).
For the large range the upper density in III (C.16) can be taken
polynomial in \(k\) since \(\sum b_j q_j^2\le 4DB\) and
\(c\sum_{j>k}q_j^2\le4Dkn\). Relative density lower bounds follow from
the support cut as there. For histories in the same mesh cell in Lemma
6, individual labels are within relative \(M^C e^{-.3D}\) by its
interpolation proof. Hessians differ in operator norm by at most
\(M^{C'}e^{-.3D}\) in integrated norm. To see this, integrate the
jointly Lipschitz transported kernel Hessian of I (A.4) against the two
measures, using the individual relative errors and the integrated line
discrepancy. The joint estimate follows directly from I (A.4), since
\(w_0w_0^T/|w_0|\) is Lipschitz in \(w_0\) and spherical distance is
Lipschitz in either argument. The identification of ambient radial
blocks costs at most a constant times rotation angle per unit mass.
Variation of constants between the two polynomially bounded propagators
proves the same interpolation bound with a changed polynomial. Mesh both
endpoints as in Lemma 6. For fixed paths and times test bilinear forms
on two \(1/4\)-nets of the sphere, whose log sizes are \(O(d)\), using
Hoeffding at \(e^{-D/5}/10\) with negative log failure
\(\gtrsim e^{.6D}/k^C\). Approximation by the nets bounds operator norm
by twice the supremum. The log count of Lemma 6 plus \(O(d)\) is still
negligible compared with this exponent for large \(P\). The truncation
bias is \(k^C e^{-c_2 d}\) in the intermediate range. As there, restrict
representatives to deterministic paths satisfying the proved bounds, now
including (F.47). This proves the claimed replacement. No union over the
forcing \(\omega\) itself is required.

Explicitly, on a fixed order use the path cells of III Lemma 6 with mesh
\(e^{-.3D}\) and choose representatives within the family satisfying the
bounds. For two histories in a cell, the log density and direction
errors on common times are \(O(M^C e^{-.3D})\), and the integral of the
sum of absolute differences in line masses has the same bound. In the
propagator comparison integrate \[
 P_1(t,v)(H_1(v)-H_2(v))P_2(v,s)
\] over \(v\) from \(s\) to \(t\), where the \(H_i\) here are the
respective row Hessians. Short unmatched endpoint intervals cost
\(k^C e^{-.3D}\) by the endpoint bounds. The kernel average therefore
differs from its continuum value by at most \(e^{-D/5}\) on the
simultaneous event, using \(\log(k!)+M^C e^{.3D}+O(d)\) for the
logarithm of the number of tests. Both factors \(T\) are homogeneous of
degree one and the propagator is of degree zero under constant positive
row scaling, so a sampled pair contributes precisely the kernel divided
by \(m\) with the one radial multiplier where applicable. Integration
against the actual input costs at most \(e^{-D/5} U_0\).

Consequently, in a Hilbert space consisting of the continuum background
rows with original label probability, the switched transverse pole
variables and the linear coefficient, we have \[
 X'=\mathcal H X-\mathcal V\omega,\quad X(0)=0,\qquad
 \mu^2\omega=\mathcal V^*X+f+r_0 .                                       \tag{F.54}
\] Here \(X\) denotes response variables only and \(\mathcal H\) in
(F.54) denotes the block operator. The Hilbert norm is the sum in
quadrature of the background \(L^2\) norm, the Euclidean norms on the
spaces \(e_i^\perp\) and the coefficient norm. The blocks of
\(\mathcal H\) are \(H_Y\), the transverse pole Hessians, and zero
respectively. Those of \(\mathcal V\) are \(T(Y)\),
\(\sqrt{\tilde a_i}(I-e_i e_i^T)\) and \(2I\). The pole group is
combined by its fixed proportions (the transverse solution per initial
length is common). Use zero coupling and zero state before switch. The
coefficient block evolves from zero by \(-2\omega\) and \(r_0\) includes
twice the initial coefficient offset and twice the integrated direct
force. Equations (F.48),(F.49),(F.53) and the omissions prove \[
                 \sup |r_0|\le k^{C}E+k^{-R}U_0                            \tag{F.55}
\] for any fixed required \(R\), first choosing \(L_0\) large enough,
then \(P,H_0\) large enough. The exponent on \(E\) may be enlarged. In
particular the discarded assigned masses before switches cost
\(O(k^{C+1-L_0}E_1)\) using the crude pair estimate independent of
\(L_0\). The discarded transverse states cost \(k^{C-L_0/2}E_1\). On
switched rows replace coefficients in (F.48) using the actual solution
in the error terms. In units of the pole radius these errors cost at
most \(k^C(E+(e^{-A_r/2}+E_1)E_1)\) after integration, since radii of
the base and pole agree relatively to \(O(k^C e^{-A_r/2})\). The
homogeneous radial factor cancels in relative units. The transverse
factor is bounded in absolute units, and converting between any two pole
radii costs at most \(k^{C(L_0)}\) by the switch to hit duration and
(C.14). Thus this last loss multiplies only direct errors or terms with
an additional small coefficient. Sum using the \(O(k)\) bound on total
mass. The estimate for discarded transverse initial data uses absolute
units throughout and incurs no such loss. Explicitly, in bounding the
residual one may take \[
 \sup|r_0|\le k^{C(L_0)}E+
 \left[k^{C+1-L_0}+k^{C-L_0/2}
 +k^{C(L_0)}(e^{-A_r/2}+e^{-D/5}+E_1)\right]U_0 .
\] Here \(k^C\) in the first two powers is fixed by the crude
propagation and mass bounds. This estimate uses \(E_1^2=E_1 E+E_1 U_0\)
and the provisional bound \(E_1\le E+Ck d^{-H_0}\). All statements are
estimates for the actual input \(\omega\) in the linear equation, so the
residual \(r_0\) need not be independent of that input.

Fix the realized coefficients, the functions \(f_i\) of (F.53) and the
residual \(r_0\). Substitution of the algebraic equation gives a linear
equation with bounded measurable operator coefficients on each finite
interval. Picard iteration of its integral form gives a unique
absolutely continuous state, including through the switches. We use the
algebraic equation pointwise with the chosen representatives of the
inputs.

Coordinate reflections commute with the homogeneous evolution and
intertwine \(\mathcal V\) with those reflections in output space. For
the background, reflect simultaneously the label and the response
vector, using invariance of all cuts under signs. For transverse poles
use the diagonal Hessian. Thus the response to a single input coordinate
in (F.54) has output only on that coordinate, since the reflected
impulse kernel commutes with every coordinate reflection. For a
reflection \(R\), let \(\mathcal U_R\) act by \(X(q)\mapsto R X(Rq)\) on
the background and by \(R\) on coefficient and transverse vectors. Then
\(\mathcal U_R\mathcal V=\mathcal V R\) and
\(\mathcal U_R\mathcal H=\mathcal H\mathcal U_R\). The reflected closed
equation has the reflected input, so uniqueness gives the same
conclusion for that equation. This symmetry concerns the continuum
response operator alone. In particular the solution decomposes into the
response to \(r_0\) and separate responses to \(f_i\). The former has \[
       \int|\omega^{(0)}|+\sup|\omega^{(0)}|\le k^C \sup|r_0|              \tag{F.56}
\] by substituting in (F.54), dropping \(-\mathcal V\mathcal V^*/\mu^2\)
in the energy estimate, and using \(\|\mathcal V\|\le C\sqrt k\),
\(\mathcal H\le C(D_++F)I\) and (F.47). Indeed
\(\|X\|^\prime\le C(D_++F)\|X\|+C\sqrt k |r_0|\) in this equation and
its duration is \(O(k)\). There is no dimension factor.

\paragraph{Gain of a single signed source}

For a scalar source \(f_i\) vanishing before \(s_i\), with
\(J=\sup|f_i|+{\rm TV}(f_i)\) including its initial jump, we claim \[
                  \int|\omega_i^{(i)}|\le C(1+h)J/k .                    \tag{F.57}
\] We prove this stronger estimate in detail. Write
\(v=\mathcal V e_i\), \(H=\mathcal H\) on the response space, and
\(f=f_i\). We have \(\|v\|^2\asymp k\) since
\(\|v\|^2=4+B+kn+3b_i+\sum_{j\ne i}\tilde a_j=k+O(1)\), using
\(\tilde a_j=0\) before switch and the discarded mass bounds. There is a
nonnegative diagonal operator \(Q\) and a remainder \(H_1\) such that \[
 H=-Q+H_1,\qquad \int\|H_1\|\le C,\qquad
 \int\langle v,Qv\rangle\le Ck(1+h) .                                    \tag{F.58}
\] Indeed on the background take \(Q\) with entries \((-d_p^*)_+\) and
on transverse pole \(j\) add \((\beta_1-\delta)(1-a_j)_+\) to those
entries. Take zero on the coefficient and on unused pole coordinates
until their switch (set \(H=0\) on them too). The background higher
teacher blocks cost \(O(F)\) by the small squares, the \(V\) Hessian
costs \(O(F)\) as shown above, and the positive parts cost \(O(D_++F)\).
For the last integral the principal background component in direction
\(i\) costs \(Ck\int |d_i^*|\). The remaining \(uu^T e_i\) part costs
\(C\int b_i\max|d_p^*|\le Ck\) since duration is \(O(k)\). The
transverse poles cost
\(Ck\int|d_i^*|+C\sum_j\int_{s_j} \tilde a_j |1-a_j|\), bounded as
asserted by (C.14) and \(\int^{\sigma_j} a_j\le C\).

In this last estimate \(\int_{s_j}^{\sigma_j}\tilde a_j=O(1)\) even for
a prefix ending before the hit, by the positive growth of \(a_j\) below
\(.1\) and the uniform approximation of \(\tilde a_j\). All such
integrals end at the current endpoint if the indicated hit has yet to
occur.

We also need the following derivative estimates, on \([s_i,t]\) through
the current endpoint. There is a decomposition of \(dv\) as a vector
measure of total variation \(\le C\sqrt k\) plus \(w\,dt\), with \[
 \int |Q^{-1/2}w|^2\le Ck(1+h),\qquad
 {\rm TV}(\|v\|^2)\le Ck .                                                 \tag{F.59}
\] Here inverses act on the range only. The last bound follows from the
background identity \(\int_{\rm bg}|T(Y)e_i|^2=\sum b_j+kn+3b_i\),
(F.47), bounded variation of \(n\), and the switched pole variations.
Switch jumps of \(v\) cost at most \(Ck\, k^{-L_0/2}\). The derivative
of the pole entry \(\sqrt{\tilde a_j}\) is that entry times
\(l+1-X_j+\delta(1-a_j)-2V(e_j)=l-b_j+g(1-a_j)-2V(e_j)\). The \(V\) term
costs \(O(\sqrt k)\) in total variation by \(\int F=O(1)\).

For a switched transverse pole \(j\ne i\) put \(r_j=l-b_j+g(1-a_j)\).
Use \[
 (r_j)_+\le CF+g(1-a_j)_+.
\] Place \(\sqrt{\tilde a_j}\min\{(r_j)_+,g(1-a_j)_+\}\) in \(w\) in
coordinate \(i\) of this block. Its squared cost after applying
\(Q^{-1/2}\) is at most \(C\tilde a_j(1-a_j)_+\) since
\(\beta_1-\delta>0\). This term lies in the range of \(Q^{1/2}\), and
integration and summation use (F.58). The remaining positive terms
contribute variation \(O(\sqrt k)\) by \(\int F=O(1)\).

The negative parts have integrable simultaneous maximum. For
\(a_j\le .1\) the upper face \(X_j\le1+\delta\min(a_j,1-a_j)+CF\) in
(C.12) gives \(b_j\le1-(1-\delta)a_j+CF\), hence
\(r_j\ge-.051+\delta(1-2a_j)-CF>0\). After learning put
\(q_j=\bar l-b_j+g(1-a_j)\), with \(\bar l\) from the proof of (F.47).
Then \[
 q_j'=\bar l'-b_j'-2ga_j q_j+O(F+|l-\bar l|).
\] Here \((b_j')_+\le C(D_++F)\), and \(2ga_j\ge .2g\). At learning
\(a_j=.1+o(1)\) because each jump is at most the injection budget. More
precisely the overshoot is at most \(e^{-10A_r}\). Substituting the same
upper face of (C.12) and \(\bar l\ge-.052\) gives \[
 b_j=X_j-a_j\le1-(1-\delta)a_j+CF,\qquad
 q_j\ge -.052+\delta(1-2a_j)-CF>.06
\] for sufficiently large \(d\), since \(.8(\pi-3)-.052>.061\) and the
filter for \(\bar l\) starts at \(l(0)\ge-.051\) with target of modulus
at most \(.05\). Between injections the displayed equation for \(q_j\)
holds almost everywhere and each injection on \(j\) decreases \(q_j\) by
\(g\) times its size. If \(dI\) is the total injection measure then for
\(t\ge\sigma_j\) \[
 (-q_j(t))_+\le\int_{[0,t]} e^{-.2g(t-v)}
 \left[(|\bar l^\prime|+C(D_++F+|l-\bar l|))\,dv+g\,dI(v)\right].
\] The right hand side is common to all learned axes and has bounded
integral by (F.47) and its proof. There is no sum of initial deficits at
the different learning times. Restoring \(l\) proves the assertion, so
these pole terms cost \(C\sqrt k\) in variation.

For the background, write \(v=|Y|e_i+|Y|u_i u\). The derivative of the
second term has \(L^2\) norm at most \(C\sqrt{b_i}\) by (C.3) of III and
bounded rates, including at a zero coordinate. Its integral from \(s_i\)
is \(O(\sqrt k)\) by the age bound \(b_i\lesssim(1+t-\sigma_i)^{-1}\)
after the hit and the \(O_{L_0}(h)\) pre-hit time, which is
\(o(\sqrt k)\) for fixed \(L_0\). For the first term the derivative norm
is bounded by \[
 C\sqrt k F+C W^{-1/2}\left(\sum b_j |d_j^*|+kn|l-c|\right).
\] Indeed \(|Y|\gtrsim\sqrt W\) on retained labels by the moment
representation and the support cut (in the intermediate range the reset
densities are comparable to \(k\)). The latter comparability follows in
Lemma 3 from bounded integrated pairwise log density differences. Each
\(Y_j^2\) has label \(L^2\) norm \(O(b_j)\) by (C.16) or its normalized
intermediate version and the initial fourth moments. The complement
squared block has norm \(O(kn)\) by summing in the large range. In the
intermediate range it is comparable across retained labels by the odds
and density comparisons at reset and the block log equation thereafter.
In fact (C.3) gives
\(\left|(|Y|)^\prime\right|\le CF|Y|+(\sum_{j\le k}Y_j^2|d_j^*|+|Y_o|^2|l-c|)/|Y|\).
Taking the label norm gives the display. On the first interval the
teacher sum is at most \(-B'/2+C B(D_++F)\) by (C.11), and division by
\(\sqrt B\) gives integral \(O(\sqrt k)\). On the large extension
integrate the same inequality with constant \(W\), using \(B\le C N\)
and \(\int(D_++F)=O(1)\). The cost is \(O(N/\sqrt W)=O(\sqrt k)\) since
\(k\) exceeds every fixed power of \(D\). For the complement on the
first interval \(kn\le CB\). In the large range use \(B\asymp k\) up to
\(E_0\) and \(kn\le CD\) thereafter by \(n\lesssim (1+t)^{-1}\), and in
the intermediate range \(kn=O(D)\). Thus \(kn/\sqrt B\le C\sqrt{kn}\),
and integration uses the same derivative argument on \(\sqrt{kn}\) via
(C.11), namely
\(\sqrt{kn}|l-c|\le-(\sqrt{kn})^\prime+C\sqrt{kn}(D_++F)\) when the
complement is present. On the extension use \(kn\le CD\) and the same
bounds or the polynomial-in-\(D\) length. This proves (F.59) with the
original \(C\sqrt k\) bound.

For the single input \(f e_i\) the symmetry gives
\(\mathcal V^*X=e_i\langle v,X\rangle\). Now set \(y=X+vf/\|v\|^2\) in
the single-source solution of (F.54), with \(r_0=0\). Then
\(\mu^2\omega_i^{(i)}=\langle v,y\rangle\), and \[
 dy=(H y-v\langle v,y\rangle/\mu^2-Hvf/\|v\|^2)\,dt+d(vf/\|v\|^2).
\] By (F.58),(F.59) the forcing here is a measure of variation
\(O(J/\sqrt k)\) plus \(Q^{1/2}g_1\,dt\) with
\(\int |g_1|^2\le C J^2(1+h)/k\). Indeed for \(a=\|v\|^2\asymp k\) one
has \(\operatorname{TV}(1/a)\le C/k\). In \(d(vf/a)\) all terms except
\(wf/a\,dt\) have variation at most \(C J/\sqrt k\) by the product
inequality, including switch jumps and the initial jump. The term
\(-H_1vf/a\) has this same integrated bound. The remaining terms are
\(Q^{1/2}(Q^{-1/2}w+Q^{1/2}v)f/a\,dt\). Taking the energy pairing with
\(y\) and absorbing half the \(Q\) dissipation by Young's inequality
gives \[
 \sup\|X\|^2+\int\langle X,Q X\rangle\le C J^2(1+h)/k .
\] Indeed use an integrating factor for \(2\|H_1\|\), charge variation
by twice the supremum of \(\|y\|\) times total variation including
jumps, absorb by the supremum inequality, and subtract the shift using
(F.58). In detail, for \(Y_*=\sup\|y\|\) this gives \[
 Y_*^2+\int\|Q^{1/2}y\|^2\le C Y_*J/\sqrt k+C J^2(1+h)/k
\] including the initial shift from the zero state. Young's inequality
absorbs the first term. The shift itself has squared supremum
\(O(J^2/k)\) and integrated \(Q\) energy \(O(J^2(1+h)/k)\). Finally
differentiate \(\mu^2\omega_i^{(i)}=\langle v,X\rangle+f\). The damping
is \(\|v\|^2\ge c_3' k\) on \(\omega_i^{(i)}\). The other terms are
\(df,\langle dv,X\rangle,\langle v,H X\rangle dt\). Their combined
variation is at most \[
 J+C\sqrt k\sup\|X\|+
 \left(\|Q^{-1/2}w\|_{L^2(dt)}+\|Q^{1/2}v\|_{L^2(dt)}\right)
 \|Q^{1/2}X\|_{L^2(dt)}
 \le C(1+h)J .
\] The state \(X\) is continuous, so this includes all jumps. Including
the initial jump in \(df\), the damped absolute value inequality gives
\(c_3^\prime k\int|\omega_i^{(i)}|\le C(1+h)J\). This proves (F.57).

\paragraph{Closing the odd estimate without a future assumption}

Here are details of the resulting triangular inequalities. The response
to \(f_j\) vanishes before \(s_j\). Write \(J_j=|c_j|+U_j\) for observed
switches. The integrals \(U_j\) use the full current prefix. Although
\(f_j\) itself uses \(\omega\), we fix its realized values in the linear
decomposition. Only its variation estimate in (F.53) introduces \(U_j\)
on the right. The crude response bound and (F.56) cost at most
\(k^{C_2}\sup|r_0|\) in any initial fractional offset, with \(C_2\)
independent of \(L_0\). Initial and linearization errors cost (F.49). By
(F.53),(F.57), \[
 U_i\le k^{C_2}\sup|r_0|+ C(1+h)J_i/k
\] on a switched axis. For first-interval switches in order, put
\(Z_i=\sqrt{B(s_i)}J_i\). By (F.50) applied to each earlier coordinate
impulse up to \(s_i\), and forward comparability of \(B\), \[
 Z_i\le k^{C_3}(E+\sup|r_0|)+ k^{-R'} U_0+
        C(1+h)k^{-1}\sum_{s_j<s_i} Z_j .                                 \tag{F.60}
\] The self term from \(U_i\) was absorbed. A source at \(s_i\) changes
no state instantaneously, so ties need no ordering. The \(k^{-R'}\) term
allows arbitrary fixed precision for (F.49). The input from the axis
\(i\) itself before its switch can only be from the residual response
(F.56). Only pairs already assigned by \(s_i\) or their reversals are
needed, so the candidate restriction in (F.50) applies. The group base
in (F.48) is a member assigned by \(s_i\). Its partner may have a
different cap time. The value of \(x\) does not depend on the choice,
and the change in \(T(Y)x\) on interchanging the members is \(O(|x|^2)\)
since \(T\) is even and Lipschitz. All estimates were uniform in the
base choice. In detail, an impulse at \(v\in[s_j,s_i)\) costs at most
\(C\sqrt{B(v)/B(s_i)}\) in a group member's relative response.
Multiplying by \(\sqrt{B(s_i)}\) leaves at most \(C\sqrt{B(s_j)}\).
Integrating (F.57) on that coordinate gives exactly the summand in
(F.60). The estimate also uses \(\sqrt{B(s_i)}\le C\sqrt k\) on the
errors in (F.49) so we take their precision larger than \(R^\prime+2\).
This uses the full variation on the stopped prefix even when the
fractional offset is measured earlier. Iteration costs at most
\((1+C(1+h)/k)^k\le k^{C_4}\).

We verify the order of the choices involving \(L_0\). In
(F.50),(F.57),(F.60) their multiplicative constants can all be taken
independent of fixed \(L_0\) eventually. The pre-hit length \(C_{L_0}h\)
in (F.52) is absorbed using \(D h^2/N=o(1)\) (in the intermediate range
\(D h^2/N=h^{10}/D^2\)). In the radius estimate involving
\(\int b_j^2/b_j(s)\) use the same slack. In (F.59) the pre-hit length
is \(o(\sqrt k)\), and jumps of \(v\) contribute \(O(k^{1-L_0/2})\). The
remaining multiplicative constants use (F.47), (C.14) or the fixed
forward comparability and support bounds. Thus \(C_4\) is independent of
\(L_0\).

If there is a large-range extension, at most \(N\) additional switches
are possible since an unswitched line has not learned. For such an
offset, the input from all first-interval sources may now be charged
with the crude \(k^C\) factor, using their already proved bounds. Inputs
from other late switches cost at most \(D^C\) times their integrated
response, by the extension estimate after (F.52). Thus the extra
coefficient on the maximum late \(J_i\) is \(\le C N D^C(1+h)/k=o(1)\)
and can be absorbed. This argument also holds for a prefix ending before
any further switch.

For example put \(D_0=E+\sup|r_0|+k^{-R^\prime}U_0\). Iteration of
(F.60) gives \(\max_{\rm first}J_i\le k^C D_0\) as \(B(s_i)\gtrsim N\).
For the late maximum \(J_{\rm late}\), taken as zero if empty, the
resulting inequality is \[
 J_{\rm late}\le k^C D_0+C(1+h)k^{-1}(1+ND^C)J_{\rm late}.
\] Here the exponent on \(D\) comes only from propagation between two
late times. For an earlier source the crude polynomial bound applies to
impulses anywhere in its history. Since \(h\le D\) and \(k\) exceeds
every fixed power of \(D\) in this range, the late maximum is at most
\(2k^C D_0\). By the triangle inequality
\(U_0\le k^C\sup|r_0|+C(1+h)k^{-1}\sum_j J_j\) with the sum over
observed switches only.

Summing the source bounds and (F.56), we obtain \[
 U_0\le k^{C_5}(E+\sup |r_0|)+k^{C_5-R'}U_0 .
\] Here \(C_5\) is independent of \(L_0\) and of the requested residual
precision. Choose \(R,R'>C_5+5\), then \(L_0\) and the exponential
precisions in (F.49),(F.55) as above. Absorb the \(U_0\) terms. The
supremum estimate follows from (F.54) and the polynomial propagator
bound as in (F.56), or from the crude relative pair estimate and
\(b'=-2\omega+O(\epsilon)\). This proves (F.46) with a fixed polynomial
loss. At a proposed odd stop, all even estimates have been proved
through that prefix under (F.45), so (F.46) gives a strict improvement
for sufficiently small \(E\). Conversely the conditional even proof
improves its tests with only the provisional odd bound. This closes the
simultaneous stops, also at assignments, with the jump ordering of the
absolute proof.

\paragraph{Finishing the paired comparison}

In the intermediate range the time left from this endpoint through
\(t_f\) is at most \(C D\) by III. Compare the actual configuration to
its image under the orthogonal symmetry swapping and negating partners
and negating \(b-b_0\). Both follow (F.P) with transformed errors
because the population loss is invariant. Their initial distance and
maximum relative error here are \(k^C E\) by (F.46) and the crude pair
estimate. Use the calculation of rule 2 between these two trajectories,
adding both forcing errors. Freeze the actual field of the transformed
trajectory in the segment term. This field has upper negative Hessian
and absolute potential bounded by a constant by II (B.8), (C.12) of III,
the effective field test, rule 2's Hessian replacement, and the odd row
potential, of curvature \(O(|\omega|)\). This holds under the
provisional odd stop. The global bound of II (B.8) uses only diagonal
covariance for the background, as in the final curvature calculation of
III Lemma 17. It applies to all directions, including omitted rows. Thus
the growth factor is at most \(e^{O(D)}=d^{O_P(1)}\). The relative
inequality uses the same common bound and the product residual
difference. Taking \(E\) sufficiently small excludes the odd stop
through \(t_f\) by \(|\omega|\le C(1+\sqrt k)\) times symmetry distance
(by I (A.16) and the opposite odd outputs). This argument does not
require single-leader behaviour in interval 3.

From \(t_f\) the same symmetry comparison works in both ranges through
Lemma 17. On the provisional odd stop use the conditional even transfer
on each prefix, giving effective field error
\(O(\sqrt k e^{-A_r}+e^{-D/5})\) there, and use (C.44) and the global
curvature bound in that lemma. The integrated upper curvature and
absolute potential are \(O(1+h)\) by rule 2, since
\(k^{100}(\xi+\sqrt{k\xi}+d^{-H_0})=o(1)\) for
\(\xi=C(\sqrt k e^{-A_r}+e^{-D/5})\). Thus only another polynomial
factor is needed to exclude the stop. In these two symmetry comparisons
take distance and relative stops at sufficiently high inverse powers as
in rule 2, using the estimate on the preceding interval before starting
the next one. At entry both \(G=o(1)\) and \(\omega=o(1)\), proving the
joint loss bound.

\subsection{Order of choices and conclusion}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Use the fixed constants of I, II and III in their stated orders up to
  the final enlargement of \(P\). In III take the Gaussian and integral
  constants first, then the early clock and waiting constants, then the
  intermediate timing and candidate constants. Choose the initial
  envelope coefficients before \(\eta\), then the remaining envelope and
  continuation constants. Take \(L_{\rm cut}\) after the moment powers
  and the delay constants before \(\alpha\), as in III, Scales and order
  of choices. The \(O(1)\) bounds above are for these fixed choices. For
  ReLU the two copies per independent draw use only fixed factors in the
  tail counts and fixed additive delays, so allow these in the delay
  constants of III before choosing the angular precision.
\item
  In (F.47) to (F.60) first fix all crude relative propagation
  exponents, the constant in (F.57), the first-interval transfer
  constant and the power in the large extension. These are uniform for
  every fixed sufficiently large \(L_0\) eventually as shown after
  (F.60). This fixes the polynomial losses through (F.60) and its
  summation. Choose residual and offset precision exponents \(R,R'\) as
  after (F.60), then the switching exponent \(L_0\). This fixes the
  remaining polynomial losses on exponentially small errors. The
  pre-switch discarded mass and the transverse initial errors have
  powers \(-L_0\) and \(-L_0/2\) with losses independent of \(L_0\).
\item
  Choose a single \(P\) sufficiently large for I to III, the extra
  kernel sampling estimate and the finite list of exponential smallness
  requirements above. In III's large range this uses
  \(A_r=\alpha\log m\) and \(\log k\le\log d\). In its intermediate
  range \(A_r/\log k\to\infty\) and all post-reset precision
  requirements on \(e^{-A_r}\) are in powers of \(k\), including the
  sampling replacement after taking the net. The initial \(d\)-dependent
  comparisons use the same choice of large \(P\) as before or a fixed
  enlargement. No exponent in the odd summation requires \(P\) to
  dominate an expression growing with \(P\).
\item
  Choose the fixed original-time exponent \(T\) larger, with room for
  rounding and the clock changes, than the entry exponents of the three
  proofs and \(3(1+A)/2+1\). The bounded-\(k\) comparisons work with the
  same exponents along each bounded subsequence since the extra factors
  there are fixed constants. Fix the odd stop exponent \(H_0\) to imply
  (F.45) with room for the direct force, the relative linearization
  stops, and the error tolerances after switching. Increase the required
  precision of \(E\) to beat the polynomial losses in (F.46), the two
  symmetry comparisons and the odd stop. Finally choose \(H\) large
  enough for that reset precision by rule 2, the absolute comparisons,
  the bounded and small range comparisons, \(2H>T+5\), and the final
  gradient inequality. More explicitly one may bound the total loss of
  precision from reset through entry in the symmetry estimates by
  \(d^{p_1}\), and the loss up to reset by \(d^{p_2}\) with \(p_1,p_2\)
  fixed after \(P,T\), including the amplification in (F.46) in \(p_1\).
  Take \(J>H_0+p_1+10\) also exceeding the reset data requirements, then
  \(H>J+p_2+10\) in addition to the other lower bounds. The choice of
  \(H_0\) can include \(H_0>30P+10\) for (F.45). No bound on a
  propagator depends on \(H\). The entry time plus the additional
  \(O(d^{3(1+A)/2})\) time is \(o(d^T)\), so persistence gives the
  asserted bound on the final unit. For empirical training choose \(C\)
  last for sampling with \(R=4\) and precision exponent \(H+2\), and the
  interpolation error. Enlarging \(C\) only improves the bounds.
\item
  The events used are the initial Gaussian events and uniform samplings
  in I to III for the applicable range, the extra deterministic-family
  sampling event above, and the independent uniform data estimate. They
  impose no condition on how a trajectory selects its errors. Their
  failure probabilities tend to zero uniformly by the same subsequence
  argument as in III (a bounded subsequence or one tending to infinity
  in one of the three ranges). The data estimate holds simultaneously
  for all the indicated prefixes by the two summable bounds in the
  sampling proof. Both models can use the same independent labels and
  the same data by intersection. In particular the choice of \(P\)
  precedes every requirement involving the accuracy \(A\). \(\square\)
\end{enumerate}

\section{A loss threshold for unequal weights}\label{app:G}
Let \(X\) have the standard Gaussian law on \(\mathbb R^d\). Let
\(1\le k\le d\) and let \(e_1,\ldots,e_k\) be orthonormal. Fix
\(\kappa\ge1\) and weights \(\kappa^{-1}\le\omega_a\le\kappa\). Write
\(\omega=(\omega_a)_{a=1}^k\) and \(A_*=\sum_a\omega_a\). For any finite
family of rows \(z_i\in\mathbb R^d\), consider either of the following
pairs of student and teacher functions, evaluated at \(X\). Here
\(t_+=\max(t,0)\) and \(|\cdot|\) denotes Euclidean length or absolute
value. \[
\begin{array}{c|c|c}
 &f& f_*\\ \hline
\text{absolute value}&\sum_i |z_i|\,|z_i^TX|&\sum_a\omega_a |e_a^TX|\\
\text{ReLU}& b^TX+\sum_i |z_i|(z_i^TX)_+&
 b_*^TX+\sum_a\omega_a(e_a^TX)_+
\end{array}
\] In the second model \(b_*\in\mathbb R^d\) is arbitrary and
\(b\in\mathbb R^d\) is trained. Let \(\theta\) denote all student
parameters and set \[
 \mathcal L=\tfrac12\mathbb E[(f-f_*)^2],\qquad
 \dot\theta=-\nabla\mathcal L(\theta)
\] with the Euclidean gradient.

\textbf{Theorem.} There are constants \(c,c',C>0\) depending only on
\(\kappa\) such that whenever \(\mathcal L\le c\), \[
 \|\nabla\mathcal L\|\ge c' k^{-\alpha}\mathcal L^{3/4},
 \qquad
 \alpha=\begin{cases}1/4&\text{absolute value},\\3/4&\text{ReLU}.\end{cases}
\] From every initial parameter the flow has a unique solution for all
forward times. If \(\mathcal L(t_0)\le c\), the remaining path has
finite length and the parameters converge to an exact fit. For
\(t\ge t_0\), \[
 \mathcal L(t)\le
 \left[\mathcal L(t_0)^{-1/2}+\tfrac12(c')^2 k^{-2\alpha}(t-t_0)\right]^{-2},
\] where the right side is zero if \(\mathcal L(t_0)=0\). Within
\(Ck^{113/2}\) additional time the loss is at most \(2^{-584}k^{-110}\).
For \(\kappa=1\) the weights are all one and the constants are absolute.

\subsection{Proof}

Write \(\|\cdot\|_2\) for the Gaussian \(L^2\) norm and also for the
Euclidean norm of a finite family, with squared lengths summed for
vector entries. Write \(\|\cdot\|_F\) for the Frobenius norm and
\(\|\cdot\|_{\rm op}\) for the Euclidean operator norm. The letter \(C\)
denotes positive upper bounds which may increase from line to line and
depend only on \(\kappa\).

For a random variable \(Y\) write \(\bar Y=Y-\mathbb EY\). Put \[
 \phi(x)=|x^TX|,\qquad \mu=\mathbb E|e_1^TX|=\sqrt{2/\pi},\qquad
 F(x)=\overline{\phi(x)}=\phi(x)-\mu|x|.
\] Define \[
\begin{aligned}
 w_i&=|z_i|z_i,\qquad r_i=|z_i|^2=|w_i|,\qquad S=\sum_i r_i,\\
 G&=\sum_i\phi(w_i),\qquad G_*=\sum_a\omega_a\phi(e_a),\\
 g&=G-G_*,\qquad \delta=\|g\|_2,\qquad L=\delta^2/2 .
\end{aligned}
\] On nonzero rows \(u_i=z_i/|z_i|\) and \(w_i=r_i u_i\). For \(x\ne0\)
the derivative into \(L^2\) is \[
 D\phi(x)y=\operatorname{sign}(x^TX)y^TX .
\] Indeed, the linearization error divided by the increment length tends
to zero whenever \(x^TX\ne0\) and is bounded by \(2|X|\). Dominated
convergence applies to its square. The derivative is unchanged by
positive dilation of \(x\). At \(z_i=0\) the map \(z_i\mapsto\phi(w_i)\)
has zero derivative since \(\|\phi(w_i)\|_2=r_i\). The same holds for
\(z_i\mapsto w_i\). Omit zero rows in sums involving directions.

We first treat the even loss \(L\). Reversing any subset of rows
preserves \(G\) and acts orthogonally on the parameters. For
\(0<\delta\le c_0\), where \(c_0\) will depend only on \(\kappa\), we
shall construct a row direction \(\Delta\) such that \[
 \|g-DG[\Delta]\|_2\le 0.8\delta,\qquad
 \|\Delta\|^2\le C\sqrt k\,\delta .                                      \tag{G.1}
\] Here \(DG\) differentiates in the parameters \(z_i\). Then
\(\langle\nabla L,\Delta\rangle=\langle g,DG[\Delta]\rangle\ge 0.2\delta^2\),
so \(\|\nabla L\|\ge 0.2 C^{-1/2} k^{-1/4}\delta^{3/2}\).

We shall approximate \(G_*\) by a function \(H\) in the range of \(DG\).
Low moments control the mass and directions in caps about the teacher
lines. Tests at a common scale inside these caps control the error near
the hyperplanes \(e_a^TX=0\). We estimate the centred error first and
match the mean separately. Finally we realize \(G-H\) as \(DG[\Delta]\)
with the length bound in (G.1).

\paragraph{Kernel and moments}

For nonzero \(x,y\) let \(\widehat x=x/|x|\), \(\widehat y=y/|y|\) and
\(q=\widehat x\cdot\widehat y\). Then \[
 K(x,y)=\langle F(x),F(y)\rangle
 =\mu^2|x||y|J(q),\qquad J(q)=\sqrt{1-q^2}+q\arcsin q-1 .
\] Indeed, for unit vectors at angle \(\vartheta\in(0,\pi)\), the planar
Gaussian has mean squared radius two and independent uniform angle. On
\([-\pi/2,\pi/2]\) the second cosine in \(\cos t\cos(t-\vartheta)\)
changes sign at \(\vartheta-\pi/2\). Integrating
\((\cos\vartheta+\cos(2t-\vartheta))/2\) with this sign and doubling
gives \[
 \int_0^{2\pi}|\cos t\cos(t-\vartheta)|\,dt
 =2\big(\sin\vartheta+(\pi/2-\vartheta)\cos\vartheta\big).
\] Multiplying by \(2/(2\pi)\) and subtracting \(\mu^2\) gives the
formula. For collinear unit vectors the uncentred product has
expectation one, giving the same result.

Since \(J(0)=J'(0)=0\), \(J'=\arcsin\) and \(J''(q)=(1-q^2)^{-1/2}\) in
the interior, integration of the binomial series gives \[
 J(q)=\sum_{m\ge1} a_{2m}q^{2m},\qquad
 a_{2m}=\frac{\binom{2m-2}{m-1}}{4^{m-1}(2m-1)(2m)},\qquad
 a_2=\tfrac12,\quad a_4=\tfrac1{24}.
\] By monotone convergence \(\sum_m a_{2m}=J(1)=\pi/2-1\). Thus the
series holds also at both endpoints and \(0\le J(q)\le J(1)q^2\).

For fixed unit \(y\) the Hessian of \(K(\cdot,y)\) is uniformly
Lipschitz in operator norm on \(1/2\le |x|\le2\). To see this, put
\(u=\widehat x\), \(v=y-qu\) and \(P=I-uu^T\). Since \(Du=P/|x|\) and
\(\nabla q=v/|x|\), differentiation gives \[
 \mu^{-2}\nabla_x K=uJ(q)+v\arcsin q,\qquad
 \mu^{-2}\nabla_x^2 K=|x|^{-1}\left[(|v|-1)P+\frac{vv^T}{|v|}\right].
\] Here \(J-qJ'=|v|-1\). The last quotient extends by zero at \(v=0\).
Its derivative off zero in direction \(z\) has operator norm at most
\(3|z|\), by the product rule. Integration on segments, splitting at
zero if necessary, proves Lipschitz continuity. All other factors are
bounded and Lipschitz on the annulus. The gradient extends continuously
to the poles by the first formula and differentiability of \(\phi\) away
from zero. Integrating the Hessian formula for the gradient on short
segments across a pole gives the same derivative there by continuity. On
a segment of the annulus lying on the polar line the gradient is
constant and the displayed Hessian annihilates the radial direction. On
unit pairs the gradient is jointly Lipschitz since \(\arcsin q\) equals
\(\pi/2\) minus spherical distance, and spherical distance is at most
\(\pi/2\) times chord length.

Write \[
 \mathcal E_j=\sum_i r_i u_i^{\otimes j}-\sum_a\omega_a e_a^{\otimes j}.
\] The identity
\(\langle u^{\otimes j},v^{\otimes j}\rangle=(u\cdot v)^j\) and absolute
convergence give \[
 \delta^2=\mu^2\left((S-A_*)^2+\sum_{m\ge1}a_{2m}\|\mathcal E_{2m}\|_F^2\right).
\] In particular \(|S-A_*|\le\delta/\mu\),
\(\|\mathcal E_2\|_F\le\sqrt2\,\delta/\mu\) and
\(\|\mathcal E_4\|_F\le\sqrt{24}\,\delta/\mu\). With
\(u_{ia}=u_i\cdot e_a\) put \[
 D_a=\sum_i r_i u_{ia}^2(1-u_{ia}^2)
 =\langle\mathcal E_2,e_a^{\otimes2}\rangle-\langle\mathcal E_4,e_a^{\otimes4}\rangle .
\] The diagonal tensors are orthonormal at each order, so
\(\|D\|_2\le C\delta\).

Set \(h_0=1/16\) and \(I_a=\{i:u_{ia}^2\ge(1+h_0^2)^{-1}\}\). These caps
about the lines are disjoint since \((1+h_0^2)^{-1}>1/2\). Denote their
complement by \(I_*\). Orient each row in \(I_a\) towards \(e_a\) and
write \[
 u_i=c_i(e_a+v_i),\quad v_i\perp e_a,\quad s_i=|v_i|\le h_0,\quad
 c_i=(1+s_i^2)^{-1/2},\qquad p_i=r_i c_i .
\] Define \[
 (P_a,Z_a,E_a)=\sum_{i\in I_a}p_i(1,v_i,s_i^2),\quad
 V=\sum_a\sum_{i\in I_a}p_i v_i v_i^T,\quad V_*=\sum_{i\in I_*}r_i u_i u_i^T .
\] We claim that \[
 \|P-\omega\|_2+\|Z\|_2+\|E\|_2+\|V\|_F+\|V_*\|_F\le C\delta .       \tag{G.2}
\] Outside \(I_a\), \(1-u_{ia}^2\ge1/257\). Inside,
\(u_{ia}^2(1-u_{ia}^2)=s_i^2/(1+s_i^2)^2\). Hence \[
 \sum_{i\notin I_a}r_i u_{ia}^2+\sum_{i\in I_a}r_i s_i^2\le257D_a .
\] This bounds \(E_a\) and, since \(|c_i^j-c_i|\le Cs_i^2\) for
\(j=2,4\), bounds the difference between \(P_a-\omega_a\) and
\(e_a^T\mathcal E_2 e_a\) by \(CD_a\).

Contract \(\mathcal E_4\) with \(e_a\) in three slots and project the
last slot onto \(e_a^\perp\). The teacher gives zero. The rows outside
\(I_a\) contribute at most \(\sum_{i\notin I_a}r_i|u_{ia}|^3\le257D_a\)
in norm. The inside contribution \(\sum_{i\in I_a}r_i c_i^4 v_i\)
differs from \(Z_a\) by at most \(CD_a\). The projected slices have sum
of squared lengths at most \(\|\mathcal E_4\|_F^2\) by orthogonality in
the first three slots. This proves the bound for \(Z\).

Put \(\beta_a=\sum_{i\in I_a}r_i c_i^2-\omega_a\) and
\(\xi_a=\sum_{i\in I_a}r_i c_i^2 v_i\). The same coefficient comparison
gives \(\|\beta\|_2+\|\xi\|_2\le C\delta\). Now \[
 \mathcal E_2=\sum_a(\beta_a e_a e_a^T+e_a\xi_a^T+\xi_a e_a^T)
       +V_*+\sum_a\sum_{i\in I_a}r_i c_i^2 v_i v_i^T .
\] The three sums in parentheses have Frobenius norms
\(\|\beta\|_2,\|\xi\|_2,\|\xi\|_2\) separately. The remaining matrix
thus has Frobenius norm at most \(C\delta\) and dominates both \(V_*\)
and \(V/2\) in positive semidefinite order, since \(c_i\ge1/2\). This
proves (G.2), using \[
 0\preceq B\preceq A\quad\Longrightarrow\quad
 \|B\|_F^2\le\operatorname{tr}(AB)\le\|A\|_F\|B\|_F
\] by nonnegativity of \(\operatorname{tr}(B^{1/2}(A-B)B^{1/2})\).

\paragraph{A common scale}

For \(t=h_0 2^{-l}\), \(l=0,1,\ldots\), let \(m_a(t)\) be the sum of
\(p_i\) in \(I_a\) with \(t/2<s_i\le t\). We first prove \[
 \sum_{a,t} t^3m_a(t)^2\le C\delta^2 .                                 \tag{G.3}
\] Write \(\rho\) for the standard normal density and set
\(\chi(y)=16(y-1)^2(2-y)^2\) on \([1,2]\), zero elsewhere. With
\(x=e_a^TX\) use the tests \[
 \psi_{a,t}=t^{-2}\chi''(x/t)/\rho(x),\qquad
 \|\psi_{a,t}\|_2^2=t^{-3}\int_1^2\frac{\chi''(y)^2}{\rho(ty)}\,dy\le Ct^{-3}.
\] The second derivative is taken almost everywhere. Each test has mean
zero since \(\chi'\) vanishes at both endpoints. The tests are
orthogonal by disjoint interiors for one coordinate and by independence
for distinct coordinates.

Condition on \(Y=X-xe_a\). Each teacher summand is affine in \(x\) on
\([t,2t]\), and hence pairs to zero. Integration by parts twice,
splitting at the corner of the absolute value and using the vanishing
endpoint values of \(\chi,\chi'\), gives, for \(u_{ia}\ne0\), \[
 \langle r_i\phi(u_i),\psi_{a,t}\rangle
 =2r_i|u_{ia}|\,\mathbb E\chi\left(-\frac{u_i^TY}{tu_{ia}}\right).
\] For \(u_{ia}=0\) the pairing is zero. All contributions are
nonnegative. On the indicated shell the argument is normal with standard
deviation \(s_i/t\in(1/2,1]\). On \([5/4,7/4]\) its density is at least
\(\rho(7/2)\) and \(\chi\ge9/16\). Thus
\(\langle g,\psi_{a,t}\rangle\ge c_1 m_a(t)\) for an absolute \(c_1>0\).
Summing the squared pairings with the normalized tests gives (G.3) by
Bessel\textquotesingle s inequality.

Let \(0<\epsilon<1/4\). For a scale \(h\) in the same sequence with
\(h\le\min(\epsilon,1/32)\) define \[
 N_a=\{i\in I_a:s_i\le h\},\qquad
 (R_a,M_a,A_a)=\sum_{i\in N_a}p_i(1,v_i,s_i^2),\qquad B_a=P_a-R_a .
\] For sufficiently small \(\delta\) we can select one such \(h\) for
all axes with \[
 \frac{\|A\|_2}{\sqrt h}+\sqrt h\,\|M\|_2+h^{3/2}\|B\|_2\le\epsilon\delta,
 \qquad \max_a|R_a-\omega_a|\le\epsilon/\kappa .                         \tag{G.4}
\] Indeed, write \(d_a(t)=t^{3/2}m_a(t)\). The shell bounds and
\(M_a=Z_a-\sum_{i\in I_a\setminus N_a}p_i v_i\) give \[
\begin{aligned}
 A_a/\sqrt h&\le\sum_{t\le h}(t/h)^{1/2}d_a(t),\\
 \sqrt h\,|M_a|&\le\sqrt h\,|Z_a|+\sum_{t>h}(h/t)^{1/2}d_a(t),\\
 h^{3/2} B_a&=\sum_{t>h}(h/t)^{3/2}d_a(t).
\end{aligned}
\] Among \(R_a,M_a,A_a,B_a\), zero slopes contribute only to \(R_a\). In
the joint \(\ell^2(a,h)\) norm, each shift of the scale sequence
extended by zero has norm at most \(\|d\|_2\). The weights of these
shifts are geometric with ratios \(2^{-1/2}\) or \(2^{-3/2}\), and
\(\sum_h h\le2h_0\). By the triangle inequality, (G.2) and (G.3), the
sum over \(h\) of the squares of the left side of the first inequality
in (G.4) is at most \(C_1\delta^2\), with \(C_1\) independent of
\(\epsilon\). Among the first \(N>C_1/\epsilon^2\) eligible scales at
least one therefore satisfies the first inequality.

Let \(h_{\min}\) be the last of these \(N\) scales. For the selected
scale, (G.2) implies \[
 \|R-\omega\|_2\le(C_2+\epsilon h_{\min}^{-3/2})\delta .
\] It suffices to impose
\((C_2+\epsilon h_{\min}^{-3/2})c_0\le\epsilon/\kappa\) and
\(0<c_0\le h_{\min}^2\). Then \(\delta\le h\) and \[
 (1-\epsilon)\omega_a\le R_a\le(1+\epsilon)\omega_a,\qquad
 1/R_a\le2\kappa,\qquad \omega_a/R_a\le(1-\epsilon)^{-1}.
\] We shall fix \(\epsilon\) after deriving estimates uniform in these
scales.

\paragraph{Two tests on a cap}

For \(v\perp e_a\), \(0<s=|v|\le h\), set \[
\begin{aligned}
 q_a(v)&=\phi(e_a+v)-\phi(e_a)-D\phi(e_a)v,\\
 \mathfrak w_a(v)&=q_a(v)-\tfrac12Dq_a(v)v,\\
 b_a(v)&=q_a(v)-(s/h)^2q_a(hv/s).
\end{aligned}
\] Set all three to zero at \(v=0\). Let \(Q_a,W_a,T_a\) be the
respective sums with weights \(p_i\) at \(v_i\) for \(i\in N_a\), and
put \(U^2=\sum_a\|Q_a\|_2^2\). We claim \[
 \|W_a\|_2\le 0.51\|Q_a\|_2,\qquad
 \|\bar T_a-Q_a\|_2\le C A_a/\sqrt h .                                  \tag{G.5}
\] Condition on \(Y=X-(e_a^TX)e_a\) and write \(\ell=|v^TY|\),
\(x=|e_a^TX|\). When \(e_a^TX\) has sign opposite to \(v^TY\) and
\(0<x<\ell\), the sign change gives \(q_a(v)=2(\ell-x)\) and
\(Dq_a(v)v=2\ell\), so \(\mathfrak w_a(v)=\ell-2x\). Elsewhere both
tests \(q_a(v),\mathfrak w_a(v)\) vanish almost surely.

For two intervals on the same side of zero with \(\ell\le\ell'\), the
unweighted product integrals are \[
\begin{aligned}
 I_w&=\int_0^\ell(\ell-2x)(\ell'-2x)\,dx=\ell^3/3,\\
 I_q&=4\int_0^\ell(\ell-x)(\ell'-x)\,dx=2\ell^2\ell'-2\ell^3/3 .
\end{aligned}
\] Thus \(I_w\le I_q/4\). Also
\(\int_0^\ell |(\ell-2x)(\ell'-2x)|\,dx\le\ell^2\ell'\le I_q\). Opposite
sides give zero product.

For nonzero slopes project \(Y\) onto their span, of dimension \(n=1\)
or \(2\). At fixed direction \(\sigma\) in this span write the
projection as \(R\sigma\) and set \(x=Ry\). The two lengths scale with
\(R\) and their order and sides are fixed. The product and differential
contribute \(R^3\). Integration of the radial factor gives \[
 \frac{\int_0^\infty R^{n+2}\exp(-(1+y^2)R^2/2)\,dR}
      {\int_0^\infty R^{n+2}\exp(-R^2/2)\,dR}
 =(1+y^2)^{-(n+3)/2}.
\] Thus the product integrals for the lengths at radius one acquire this
weight, up to a common positive factor. On the overlap \(0\le y\le h\)
the weight lies between \(1-\eta\) and \(1\), with \(\eta=5h^2/2\), by
convexity. The signed integral for \(\mathfrak w\) is at most
\(I_w+\eta I_q\) by the absolute product bound, and the integral for
\(q\) is at least \((1-\eta)I_q\). Since \(h\le1/32\), \[
 \frac{1/4+\eta}{1-\eta}\le\frac{512+5}{2048-5}
 =\frac{517}{2043}<0.253060<0.2601=0.51^2 .
\] Integrating over directions and summing over pairs with positive
weights proves the first inequality in (G.5).

The bounded coordinate density gives
\(\|q_a(v)\|_2^2\le C\mathbb E\ell^3\le Cs^3\) and
\(\mathbb E q_a(v)\le Cs^2\). In particular
\(\|T_a-Q_a\|_2\le C\sum_{i\in N_a}p_i(s_i/h)^2h^{3/2}=CA_a/\sqrt h\).
Since centring is a contraction and \(\mathbb E Q_a\le CA_a\), this
proves the second inequality in (G.5).

For \(y\perp e_a\) we also have \[
 \|Dq_a(v)y\|_2^2\le C\mathbb E[\ell(y^TY)^2]\le Cs|y|^2,\qquad
 |\langle\bar b_a(v),D\phi(e_a)y\rangle|\le Cs^2|y|.
\] The derivative difference is bounded by \(2|y^TY|\) on the sign
change interval and vanishes elsewhere. Also \(D\phi(e_a)y\) has mean
zero. The area of the triangle for \(q_a(v)\) is \(\ell^2\), giving a
pairing bounded by \(C\mathbb E[\ell^2|y^TY|]\le Cs^2|y|\). The rescaled
triangle satisfies the same bound. These expectation bounds follow from
Cauchy-Schwarz and \(\mathbb E(y^TY)^4=3|y|^4\).

\paragraph{Pairings on different lines}

Fix a centred test \(\bar b_a(v)\) or \(\overline{\mathfrak w_a(v)}\)
with \(v=sn\), \(s>0\), \(|n|=1\). Let \(\Pi\) project onto
\(\operatorname{span}(e_a,n)\). Its pairing \(f_a(y)\) with \(\phi(y)\)
is obtained by applying one of the following functionals to
\(f(t)=K(e_a+tn,y)\). \[
\begin{aligned}
 \mathcal B_s f&=f(s)-f(0)-sf'(0)-(s/h)^2[f(h)-f(0)-hf'(0)],\\
 \mathcal W_s f&=f(s)-f(0)-s(f'(s)+f'(0))/2 .
\end{aligned}
\] Here \(\mathcal B_s\) corresponds to \(b_a(v)\) and \(\mathcal W_s\)
to \(\mathfrak w_a(v)\). Both annihilate polynomials of degree at most
two. If \(f''\) has Lipschitz constant \(M\) on \([0,h]\), subtraction
of the quadratic Taylor polynomial at zero leaves value and derivative
bounded by \(Mt^3/6\) and \(Mt^2/2\) at \(t\). Thus \[
 |\mathcal B_s f|\le M(s^3+s^2h)/6,\qquad
 |\mathcal W_s f|\le M s^3(1/6+1/4).
\] The kernel Hessian bound and homogeneity in \(y\) give
\(|f_a(y)|\le Chs^2|y|\) even at collinearity.

Whenever \(1/2\le |y|\le2\) and the correlations for \(0\le t\le h\)
stay a fixed absolute distance from \(\pm1\), directional derivatives in
\(y\) satisfy \[
\begin{aligned}
 |f_a(y)|&\le Chs^2|\Pi y|^2,\\
 |\partial_z f_a(y)|&\le Chs^2(|\Pi y|\,|\Pi z|+|\Pi y|^2|z|),\\
 |\partial_z^2 f_a(y)|&\le Chs^2(|\Pi z|^2+|\Pi y|^2|z|^2).
\end{aligned}                                                             \tag{G.6}
\] Indeed \(J(q)=q^2 j(q)\) with \(j\) smooth on the compact correlation
interval. Write \(K(x,y)=\mu^2(x\cdot y)^2 j(q)/(|x||y|)\),
\(x=e_a+tn\). After three \(t\) derivatives each surviving numerator
factor from \((x\cdot y)^2\) is either \(x\cdot y\) or \(n\cdot y\),
bounded by \(2|\Pi y|\). Each \(y\) derivative may replace one by a
factor bounded by \(2|\Pi z|\). Derivatives of the remaining smooth
factor are bounded for unit increments by the chain rule for norms and
inner products, uniformly in dimension. Apply the functional bounds with
the supremum of the third \(t\) derivative and use \(2ab\le a^2+b^2\)
for the mixed product in the last estimate.

For two centred tests at distinct axes \(a,b\) with slopes \(sn,tm\) the
pairing is bounded in modulus by \[
 Ch^2s^2t^2\big((n\cdot e_b)^2+(m\cdot e_a)^2+(n\cdot m)^2\big).
\] Indeed the correlations are at most \(2h+h^2\) in modulus. Apply the
functional bounds successively to \(K(e_a+\xi n,e_b+\eta m)\), using its
derivative of order three in each variable. The two numerator factors
are copies of \[
 \xi(n\cdot e_b)+\eta(m\cdot e_a)+\xi\eta(n\cdot m).
\] Each copy and all its derivatives on \([0,h]^2\) are bounded by the
sum of the three absolute inner products. Squaring this bound gives the
claim.

Write \(\sum_{a,i\in N_a}\) for \(\sum_a\sum_{i\in N_a}\). Define \[
 V_N=\sum_{a,i\in N_a}p_i v_i v_i^T,\quad
 D_A=\sum_a A_a e_a e_a^T,\quad H_0=D_A+V_N=\sum_{a,i\in N_a}p_i s_i^2\Pi_i ,
\] where \(\Pi_i\) projects onto \(\operatorname{span}(e_a,v_i)\) for
\(s_i>0\) and zero slopes are omitted from the projection sum. By (G.2),
\(V_N\preceq V\) and \(A_a\le E_a\) give \(\|H_0\|_F\le C\delta\).
Summing the cross bound with weights \(p_i p_j\) and extending the
nonnegative sums to all pairs gives at most \[
 Ch^2\big(2\operatorname{tr}(V_N D_A)+\operatorname{tr}(V_N^2)\big)
 \le Ch^2\delta^2 .
\] For example the first trace sums \(p_i(v_i\cdot e_b)^2 A_b\) over
near rows \(i\) and all \(b\). The bound also holds with extra factors
\(\omega_a/R_a,\omega_b/R_b\) by (G.4). The diagonal blocks for
\(\bar T_a\) have joint norm at most \(U+C\|A\|_2/\sqrt h\) by (G.5).
For \(\bar W_a\) use contraction under centring and (G.5). Taking square
roots gives \[
\begin{aligned}
 \left\|\sum_a\bar T_a\right\|_2&\le U+C(\epsilon+h)\delta,\\
 \left\|\sum_a\omega_a\bar W_a/R_a\right\|_2&\le 0.51 U/(1-\epsilon)+Ch\delta .
\end{aligned}                                                             \tag{G.7}
\]

We next prove \[
 \left|\sum_a\left\langle\bar T_a,\,
 g-\sum_{i\in I_a}p_i\phi(e_a+v_i)+\omega_a\phi(e_a)\right\rangle\right|
 \le Ch\delta^2 .                                                         \tag{G.8}
\] The rows in \(I_*\) have angular separation at least
\(\arctan h_0-\arctan(h_0/2)>0\) from both signs of each test direction
\(\widehat{e_a+tn}\), \(0\le t\le h\). By (G.6) their total contribution
is at most \(Ch\operatorname{tr}(H_0 V_*)\le Ch\delta^2\) in modulus.

For each near test \(i\in N_a\) with \(s_i>0\) use \(f_a\) for its
pairing, and consider a cap \(b\ne a\). Expand \(f_a(e_b+v_j)\) at
\(e_b\) through degree one. The correlations along the segments are
bounded by \(h+h_0+hh_0\). After summing on \(I_b\) and subtracting the
teacher, the constant and linear terms are \[
 (P_b-\omega_b) f_a(e_b)+\partial_{Z_b} f_a(e_b).
\] Put \(d_b=e_b^TH_0 e_b\). The total constant term is bounded by
\(Ch\sum_b d_b|P_b-\omega_b|\). For each remainder, (G.6) and
\(|\Pi_i(e_b+\xi v_j)|^2\le2|\Pi_i e_b|^2+2|\Pi_i v_j|^2\) for
\(0\le\xi\le1\) give the bound \[
 Chs_i^2\left(|\Pi_i v_j|^2+|\Pi_i e_b|^2 s_j^2\right),
\] since \(s_j\le1\). Summation with weights \(p_i p_j\) gives at most
\[
 Ch\left(\operatorname{tr}(H_0 V)+\sum_b d_b E_b\right).
\] Both estimates are at most \(Ch\delta^2\) by (G.2) and
\(\|d\|_2\le\|H_0\|_F\).

For the linear term split \(J(q)=q^2/2+q^4 j_4(q)\), with \(j_4\) smooth
away from the endpoints. In the second term at least three factors from
\((x\cdot y)^4\) retain a projection of \(e_b\) after one \(y\)
derivative and three \(t\) derivatives. Since \(|\Pi_i e_b|\le1\), its
contribution per test is at most \(Chs_i^2|\Pi_i e_b|^2|Z_b|\). The
total is at most \(Ch\sum_b d_b|Z_b|\le Ch\delta^2\).

For the quadratic term the test yields \(y^T \mathcal H_i y/|y|\), where
\[
 \mathcal H_i=\mathcal B_{s_i}\left[t\mapsto\frac{\mu^2 xx^T}{2|x|}\right],
 \qquad x=e_a+tn,\qquad n=v_i/s_i .
\] Set \(\mathcal H_i=0\) at zero slope. We have
\(\mathcal H_i=\Pi_i \mathcal H_i\Pi_i\) for nonzero slopes and
\(\|\mathcal H_i\|_{\rm op}\le Chs_i^2\) by applying the functional
bound to unit quadratic forms. The positive and negative spectral parts
\(\mathcal H_i^\pm\) are each dominated by \(Chs_i^2\Pi_i\). Thus \[
 0\preceq\sum_{a,i\in N_a}p_i \mathcal H_i^\pm\preceq ChH_0,\qquad
 \left\|\mathcal H\right\|_F\le Ch\|H_0\|_F,\qquad
 \mathcal H=\sum_{a,i\in N_a}p_i \mathcal H_i .
\] Here the Frobenius bound follows by applying positive semidefinite
monotonicity separately to the two sums. Since \(Z_b\perp e_b\), the
derivative of \(1/|y|\) vanishes at \(e_b\) in direction \(Z_b\).
Including all pairs in the quadratic term therefore gives \[
 \left|2\sum_b Z_b^T\mathcal H e_b\right|
 \le 2\|Z\|_2\left(\sum_b|\mathcal H e_b|^2\right)^{1/2}
 \le 2\|Z\|_2\|\mathcal H\|_F .
\] Removing the terms with \(a=b\) changes the sum by at most
\(Ch\sum_b A_b|Z_b|\). Both bounds are at most \(Ch\delta^2\), proving
(G.8).

\paragraph{Control of the triangles by the residual}

On its own cap the near sum minus teacher equals \[
 Q_a+(R_a-\omega_a)\phi(e_a)+D\phi(e_a)M_a .
\] In the pairing with \(\bar T_a\), the other rows in \(I_a\) and the
last two explicit terms contribute in total at most \[
 C\sum_a\left[h A_a(B_a+|R_a-\omega_a|)+A_a|M_a|\right]
 \le C(h+\epsilon^2)\delta^2 .
\] Indeed use \(|f_a(y)|\le Chs_i^2|y|\) and the derivative pairing
after (G.5). Then \(|R_a-\omega_a|\le |P_a-\omega_a|+B_a\), and
\(h\|A\|_2\|P-\omega\|_2\le Ch\delta^2\) by (G.2). The remaining
products pair \(\|A\|_2/\sqrt h\) with \(h^{3/2}\|B\|_2\) and
\(\sqrt h\|M\|_2\) in (G.4). Replacing \(\bar T_a\) by \(Q_a\) against
\(Q_a\) changes the sum by at most \(C\epsilon\delta U\) by (G.5).
Combining (G.7), (G.8) and Cauchy-Schwarz yields \[
 U^2\le\left\|\sum_a\bar T_a\right\|_2\delta+C\epsilon\delta U+C(h+\epsilon^2)\delta^2
 \le (1+C\epsilon)\delta U+C\epsilon\delta^2 .
\] If \(U>\delta\) divide by \(U\). In all cases
\(U\le(1+C\epsilon)\delta\).

\paragraph{Centred derivatives}

Let \(a(i)\) denote the axis of a near row and set \(\lambda_i=p_i/R_a\)
on \(N_a\), so \(\sum_{i\in N_a}\lambda_i=1\). The derivative \(DF(x)y\)
is the centred \(D\phi(x)y\) since centring is a bounded linear map.
Mixed derivatives in the two arguments of \(K\) are therefore inner
products of the corresponding derivatives of \(F\). For \(y_a\perp e_a\)
we claim \[
 \left\|\sum_{a,i\in N_a}\lambda_i
 [DF(e_a+v_i)-DF(e_a)]y_a\right\|_2^2
 \le C(h+\delta)\sum_a|y_a|^2 .                                           \tag{G.9}
\] Put \(Y_0^2=\sum_a|y_a|^2\). Within each axis the squared norm of the
average is bounded by the average of squared norms. Centring is a
contraction and the estimate for \(Dq_a\) after (G.5) gives a total at
most \(Ch Y_0^2\) for these blocks.

For the other pairs use \(DF(e_a+v_i)=DF(u_i)\) by homogeneity. Form
matrices \(\mathsf B,\mathsf B^0\) of columns
\(\sqrt{\lambda_i}u_i,\sqrt{\lambda_i}e_{a(i)}\) over the near rows.
Then \[
 \mathsf B^0(\mathsf B^0)^T=\sum_a e_a e_a^T,\qquad
 (\mathsf B-\mathsf B^0)(\mathsf B-\mathsf B^0)^T\preceq 4\kappa(D_A+V_N).
\] Indeed \(u_i-e_a=(c_i-1)e_a+c_i v_i\), \((1-c_i)^2\le s_i^2\) and
\(\lambda_i\le2\kappa p_i\). Apply \((r+s)^2\le2r^2+2s^2\) in each
quadratic form. Hence \[
 \|\mathsf B^0\|_{\rm op}=1,\qquad
 \|\mathsf B-\mathsf B^0\|_{\rm op}^2\le4\kappa\|H_0\|_F\le C\delta,\qquad
 \|\mathsf B\|_{\rm op}\le C .
\] Choose independently on either side one of the lists \((u_i)\) and
\((e_{a(i)})\), denoting the choices by \((\xi_i)\) and \((\eta_j)\).
Write \(q_{ij}=\xi_i\cdot\eta_j\). Uniformly in \(i\), \[
 \sum_{j:a(j)\ne a(i)}\lambda_j q_{ij}^2
 \le 2\sum_{b\ne a(i)}(\xi_i\cdot e_b)^2+2\|(\mathsf B-\mathsf B^0)^T\xi_i\|^2
 \le C(h^2+\delta).
\] The first sum before the factor two is at most \(h^2\) by
orthogonality and the slope bound. Interchanging the lists gives the
column estimate.

For the quadratic part of the kernel use the feature \(xx^T/|x|\), whose
matrix inner product with the corresponding feature of the other
argument is multiplied by \(\mu^2/2\). Its derivative at unit \(x\) is
\[
 T(x,y)=yx^T+xy^T-(x\cdot y)xx^T .
\] Let \(\widetilde y_i=y_{a(i)}\). Write \(Y\) and \(Z'\) for the
matrices with columns \(\sqrt{\lambda_i}\widetilde y_i\) and
\(\sqrt{\lambda_i}(u_i\cdot\widetilde y_i)u_i\) respectively. Then \[
 \|Y\|_F=Y_0,\qquad
 \|Z'\|_F^2\le\sum_a(A_a/R_a)|y_a|^2\le C\delta Y_0^2,
\] using \(|u_i\cdot y_a|\le s_i|y_a|\) and (G.2), (G.4). Put \[
 \mathcal T_a=\sum_{i\in N_a}\lambda_i[T(u_i,y_a)-T(e_a,y_a)] .
\] Since \(e_a\cdot y_a=0\), \[
 \sum_a \mathcal T_a=(\mathsf B-\mathsf B^0)Y^T+Y(\mathsf B-\mathsf B^0)^T-\mathsf B(Z')^T .
\] The inequality \(\|PQ^T\|_F\le\|P\|_{\rm op}\|Q\|_F\) and invariance
under transposition bound this sum in Frobenius norm by
\(C\sqrt\delta\,Y_0\). The contribution of the quadratic kernel for
distinct axes is exactly \[
 \tfrac{\mu^2}{2}\left(\left\|\sum_a \mathcal T_a\right\|_F^2-\sum_a\|\mathcal T_a\|_F^2\right)
 \le C\delta Y_0^2 .
\]

For the remainder \(q^4 j_4(q)\) we have \(|q_{ij}|\le2h+h^2\) on
distinct axes. Each mixed derivative of the corresponding kernel in
directions \(\widetilde y_i,\widetilde y_j\) is bounded by
\(Cq_{ij}^2|\widetilde y_i||\widetilde y_j|\) since at most two powers
of \(q\) are lost. For each of the four list choices, sum with weights
\(\lambda_i\lambda_j\) using
\(2|\widetilde y_i||\widetilde y_j|\le|\widetilde y_i|^2+|\widetilde y_j|^2\).
The row and column estimates give \(C(h^2+\delta)Y_0^2\). Together with
the within-axis estimate this proves (G.9).

\paragraph{Approximation in the derivative range}

On \(N_a\) put \(x_i=e_a+v_i\), \(\nu_a=M_a/R_a\) and set \[
 H_a=\sum_{i\in N_a}\lambda_i\left[\phi(x_i)-\tfrac12D\phi(x_i)(v_i+\nu_a)\right],
 \qquad G_a=\sum_{i\in N_a}\lambda_i\phi(x_i).
\] Expanding \(\mathfrak w_a(v_i)\) and using
\(\sum_{i\in N_a}\lambda_i v_i=\nu_a\) gives \[
 \bar H_a-F(e_a)=\bar W_a/R_a
 -\tfrac12\sum_{i\in N_a}\lambda_i[DF(x_i)-DF(e_a)]\nu_a .
\] Multiply by \(\omega_a\) and sum. In (G.9) take
\(y_a=\omega_a \nu_a\). The second term has norm at most \[
 C\sqrt{h+\delta}\,\|M\|_2\le C\epsilon\delta
\] by (G.4) and \(\delta\le h\). By (G.7) and the bound on \(U\) the
resulting norm of \(\sum_a\omega_a(\bar H_a-F(e_a))\) is at most
\([0.51(1+C\epsilon)/(1-\epsilon)+C\epsilon]\delta\).

To match the mean put \(\gamma_a=(\mu-\mathbb E H_a)/\mathbb E G_a\). We
have \(\mathbb E G_a\ge\mu\) and \[
 \mathbb E\phi(x_i)=\mu\sqrt{1+s_i^2},\qquad
 \mathbb E D\phi(x_i)(v_i+\nu_a)=\mu(s_i^2+v_i\cdot \nu_a)/|x_i| .
\] Since \(\sqrt{1+s_i^2}-1\le s_i^2/2\) and
\(\sum_{i\in N_a}\lambda_i |v_i\cdot \nu_a|\le\sqrt{A_a/R_a}\,|\nu_a|\le A_a/R_a\),
we obtain \(|\gamma_a|\le 3A_a/(2R_a)\). Thus
\(\Gamma_a=\omega_a\gamma_a\) satisfies
\(\|\Gamma\|_2\le C\|A\|_2\le C\epsilon\delta\) by (G.4). The centred
correction obeys \[
 \left\|\sum_a\Gamma_a\bar G_a\right\|_2^2
 \le C\sum_{i,j}\lambda_i\lambda_j|\Gamma_{a(i)}\Gamma_{a(j)}|(u_i\cdot u_j)^2
 \le C\|\Gamma\|_2^2 ,
\] where \(i,j\) range over near rows. Indeed \(|x_i|\le2\) and
\(J(q)\le Cq^2\). The full weighted row sums
\(\sum_j\lambda_j(u_i\cdot u_j)^2=\|\mathsf B^Tu_i\|^2\) are bounded by
\(C\), so the second inequality follows by bounding twice each absolute
product by the sum of squares. Consequently \[
 H=\sum_a\omega_a(H_a+\gamma_a G_a),\qquad
 \mathbb E H=\mu A_*=\mathbb E G_*,\qquad
 \|H-G_*\|_2\le\left[0.51\frac{1+C\epsilon}{1-\epsilon}+C\epsilon\right]\delta .
\]

All constants in this last bound are independent of \(\epsilon,h,c_0\)
under the stated restrictions. First fix \(\epsilon\) so the bracket is
below \(0.8\), possible since it tends to \(0.51\). Take
\(N=\lfloor C_1/\epsilon^2\rfloor+1\) and the corresponding \(h_{\min}\)
from (G.4). Choose \[
 0<c_0\le\min\left\{h_{\min}^2,\frac{\epsilon}{\kappa(C_2+\epsilon h_{\min}^{-3/2})},\mu\right\}.
\] Then \(S\le A_*+\delta/\mu\le2\kappa k\). The selected \(h\) may vary
with the rows. From here on constants may absorb fixed powers of
\(h_{\min}^{-1}\).

\paragraph{A direction in the row parameters}

For \(w(z)=|z|z\) the derivative at a nonzero row is
\(J_i=\sqrt{r_i}(I+u_i u_i^T)\), with
\(\|J_i^{-1}\|_{\rm op}\le r_i^{-1/2}\) and \(J_i z_i/2=w_i\). Set
\(J_i=0\) at zero. In oriented coordinates put \[
 d_i=\omega_a\lambda_i[(1+\gamma_a)x_i-(v_i+\nu_a)/2]\quad(i\in N_a),
 \qquad d_i=0\quad\text{otherwise}.
\] Since \(w_i=p_i x_i\) on near rows and \(D\phi(x_i)x_i=\phi(x_i)\),
we have \(\sum_{i:r_i>0} D\phi(w_i)d_i=H\). Undoing a reversal negates
both \(w_i,d_i\) and leaves \(J_i\) unchanged, preserving this identity.
Take \[
 \Delta_i=J_i^{-1}(w_i-d_i)\quad(r_i>0),\qquad \Delta_i=0\quad(r_i=0).
\] Then \(DG[\Delta]=G-H\) and
\(\|g-DG[\Delta]\|_2=\|H-G_*\|_2\le0.8\delta\).

For a near row, in oriented coordinates, \[
 w_i-d_i=\lambda_i\left[(R_a-\omega_a-\omega_a\gamma_a)x_i+
                 \tfrac12\omega_a(v_i+\nu_a)\right],\qquad
 \lambda_i\le 2\kappa r_i .
\] It follows that \[
 |\Delta_i|^2\le C r_i[(R_a-\omega_a)^2+\gamma_a^2+s_i^2+|M_a|^2].
\] By (G.2), (G.4) and the fixed lower bound on \(h\),
\(\|R-\omega\|_2+\|M\|_2+\|\gamma\|_2\le C\delta\). Since \(r_i\le2p_i\)
in the caps and \(R_a\le(1+\epsilon)\kappa\), the sum over near rows is
at most \[
 C(\delta^2+\sum_a A_a)\le C(\delta^2+\sqrt k\,\|A\|_2)\le C\sqrt k\,\delta .
\] On every other row \(\Delta_i=z_i/2\), and \[
 \sum_{i\notin\cup_a N_a}r_i\le S-\sum_a R_a
 \le |S-A_*|+\sqrt k\,\|R-\omega\|_2\le C\sqrt k\,\delta .
\] This proves (G.1). Since \(\delta^{3/2}=2^{3/4}L^{3/4}\), there is
\(c_L>0\) depending only on \(\kappa\) such that
\(\|\nabla L\|\ge c_L k^{-1/4}L^{3/4}\) for \(\delta\le c_0\), including
\(\delta=0\).

\paragraph{ReLU}

Use the original signed rows and put \[
 \zeta=b-b_*+\tfrac12\left(\sum_i w_i-\sum_a\omega_a e_a\right).
\] By \(t_+=(|t|+t)/2\) the residual is \(g/2+\zeta^TX\). The two terms
are orthogonal by parity and \(\mathbb E(\zeta^TX)^2=|\zeta|^2\).
Therefore \[
 \mathcal L=L/4+|\zeta|^2/2,\qquad
 \nabla_b\mathcal L=\zeta,\qquad
 \nabla_{z_i}\mathcal L=\nabla_{z_i}L/4+J_i^T\zeta/2 .
\] Since \(\|J_i\|_{\rm op}\le2\sqrt{r_i}\), the stacked odd
contribution to the row gradient has squared norm at most
\(S|\zeta|^2\). With \(D_*=\|\nabla\mathcal L\|\), we have \[
 |\zeta|\le D_*,\qquad \|\nabla L\|/4\le D_*+\sqrt S\,|\zeta|\le(1+\sqrt S)D_* .
\] Choose \(c=\min(c_0^2/8,1/2)\). At \(\mathcal L\le c\) we have
\(\delta\le c_0\) in both models and \(|\zeta|\le1\) for ReLU.
Subadditivity of the power \(3/4\) and \(S\le2\kappa k\) give for ReLU
\[
 \mathcal L^{3/4}\le L^{3/4}+|\zeta|
 \le\left[4c_L^{-1}k^{1/4}(1+\sqrt{2\kappa k})+1\right]D_*
 \le C k^{3/4}D_* .
\] Taking \(c'\) small enough for both models proves the gradient
inequality.

\paragraph{Existence and convergence of the flow}

The gradient field is locally Lipschitz. At each parameter fix \(g\) and
define \(h_g(u)=\langle g,\phi(u)\rangle\) for unit \(u\). Applying
\(\langle g,\cdot\rangle\) to the radial and angular derivatives of the
row output \(|z_i|^2\phi(u_i)\) yields \[
 \nabla_{z_i}L=|z_i|\left(2h_g(u_i)u_i+\nabla_{\!S}h_g(u_i)\right)
 \qquad(z_i\ne0),
\] where \(\nabla_{\!S}\) denotes the tangential gradient. In dimension
one its value is zero. On unit pairs the uncentred kernel is
\(K+\mu^2\). It and its tangential gradient are bounded and jointly
Lipschitz by the kernel formulas and the Lipschitz dependence of the
tangent projection on the direction.

In the row gradient each student summand thus has the form
\(|z_i||z_j|^2\) times a bounded Lipschitz function of \(u_i,u_j\), and
each teacher summand has the factor \(|z_i|\omega_a\). For nonzero
\(x,y\), \[
 |y|\,|\widehat x-\widehat y|\le |x-y|+\big||x|-|y|\big|\le2|x-y| .
\] Consequently \(|x|^p\) times a bounded Lipschitz function of
\(\widehat x\) extends by zero to a locally Lipschitz function for
\(p=1,2\). Applying this in each slot separately covers also \(i=j\) by
restriction to the diagonal. Thus the even field is locally Lipschitz
through zero, as is \(J_i\) by the same estimate. The formulas for
\(\zeta\) and the ReLU gradients give the result for the full field.

Local existence and uniqueness follow from the finite-dimensional
existence and uniqueness theorem for locally Lipschitz vector fields.
Zero rows have zero velocity and remain zero by uniqueness. Along the
solution \[
 \dot{\mathcal L}=-\|\nabla\mathcal L\|^2,\qquad
 S\le A_*+\delta/\mu,\qquad \delta^2\le8\mathcal L .
\] The row parameters are therefore bounded on the forward interval of
existence. In the ReLU case \(|b-b_*|\le|\zeta|+(S+A_*)/2\) and
\(|\zeta|\le\sqrt{2\mathcal L}\). A bounded trajectory stays in a
compact ball on which the field is bounded, so it has a limit at any
finite terminal time and can be continued there. This gives global
forward existence.

If \(\mathcal L(t_0)\le c\), the sublevel persists. While the loss is
positive, \[
\begin{aligned}
 (\mathcal L^{-1/2})'
 &=\frac{\|\nabla\mathcal L\|^2}{2\mathcal L^{3/2}}
 \ge \tfrac12(c')^2 k^{-2\alpha},\\
 -(\mathcal L^{1/4})'
 &=\frac{\|\nabla\mathcal L\|^2}{4\mathcal L^{3/4}}
 \ge \tfrac14 c' k^{-\alpha}\|\nabla\mathcal L\|.
\end{aligned}
\] At zero loss the gradient vanishes and the flow is stationary.
Integrating the first inequality proves the stated decay bound. For
\(\tau=2^{-584}k^{-110}\) and positive loss at \(t_0\), the additional
time until \(\mathcal L\le\tau\) is at most \[
 \frac{2k^{2\alpha}}{(c')^2}
 \left(\tau^{-1/2}-\mathcal L(t_0)^{-1/2}\right)_+
 \le \frac{2^{293}}{(c')^2}k^{55+2\alpha}
 \le \frac{2^{293}}{(c')^2}k^{113/2}.
\] For zero loss this time is zero. Integrating the second inequality,
up to the first zero if necessary, bounds the remaining length by \[
 \int_{t_0}^\infty\|\dot\theta(t)\|\,dt
 \le 4k^\alpha\mathcal L(t_0)^{1/4}/c' .
\] Thus the parameters are Cauchy at infinity. By continuity and the
decay bound their limit has zero loss. The student and teacher functions
then agree everywhere by continuity in the input and full Gaussian
support. \(\square\)

\section{Many weights close to the smallest one}\label{app:H}
\subsection{Statement}

Fix \(B_0\ge1\), \(0<c_-\le c_+<\infty\) and \(1\le R<\infty\). In
dimension \(d\) fix an orthonormal frame \((e_j)_{j\le k}\), weights
\(\omega_j\in[c_-,c_+]\) and \(S_0\in[d^{-B_0},B_0d]\). Write \[
 a_*=\min_j\omega_j,\qquad a_j=\omega_j/a_*\le R,\qquad
 m=\lceil d^P\rceil,\quad D=\log m,\quad D^{2.99}\le k\le d.                  \tag{H.1}
\] All logarithms are natural. Write \(v_\pm=\max(\pm v,0)\) and use
\(|\cdot|\) for absolute value or Euclidean length. We use two ranges
and the following lower tail conditions. Round counts upwards.

\begin{itemize}
\tightlist
\item
  In the large range \(\log k>(\log D)^{40}\) put \(h=\log k\),
  \(N_1=\lceil D^{50}\rceil\), \(N=\lceil D^3h^{1.1}\rceil\). At least
  \(\exp(h^{.62})\) indices must have \(a_i-1\le1/D\). One may replace
  \(1/D\) by \(C_{\rm band}/D\) for a fixed \(C_{\rm band}>0\), included
  among the fixed bounds. Alternatively use the deterministic test (H.3)
  below.
\item
  In the intermediate range \(\log k\le(\log D)^{40}\) put
  \(h=D^{1/200}\) and \(N=\lceil D^3/h^8\rceil\). At least \(2N\)
  indices must have \(a_i-1\le h^2/D\).
\end{itemize}

Here is the scalar function for the alternative test. For a standard
normal \(Q\) conditioned on \(Q^2\le .2D\), define \(f(q,z)\) on that
support, for \(|z|\le1.8/D\), by \[
\begin{gathered}
 f(q,0)=q/(\mathbb E Q^2)^{1/2},\qquad
 \partial_z f=f(f^2-m_4)/6,\qquad m_4(z)=\mathbb E f(Q,z)^4.
 \\
 H_0(z)=\exp\left(-\int_0^z m_4/3\right),\quad
 R_0(z)=\int_0^z H_0(v)\,dv .
\end{gathered}\tag{H.2}
\] Continue \(R_0\) to the right by its tangent. With \(F_s\) the
distribution function of half the square of an unconditioned standard
normal, set \[
\begin{gathered}
 t_i(x)=D^2 R_0(a_i^2 x/D^2),\qquad
 \mathcal N(x)=\sum_{i=1}^k F_s(3D^2/(2t_i(x)))^m,\quad x>0.
 \\
 \mathcal N^{-1}(D^{-2})-\mathcal N^{-1}(4N_1)\le h^{-.58}.
\end{gathered}\tag{H.3}
\] Only the large range uses (H.3).

For \(X\sim N(0,I_d)\) consider the absolute value model \[
\begin{gathered}
 F_\Theta(X)=\sum_{i=1}^m |z_i|\,|z_i^TX|,\quad
 F_*(X)=\sum_{j=1}^k\omega_j |e_j^TX|,\\
 L=\tfrac12\mathbb E(F_\Theta-F_*)^2,\quad
 z_i(0)=y_i^0\sim N(0,S_0 I_d/(md))
\end{gathered}\tag{H.4}
\] with independent starts. Use Euclidean gradients on all parameters.
Use the Frobenius norm on row arrays. For independent copies
\(X_1,X_2,\ldots\) independent of the start, \(L_n\) replaces
expectation by the average over the first \(n\). Let \(\mathcal D_n\)
consist of derivatives of this formula allowing independent slopes in
\([-1,1]\) at zero for each observation and row, with zero differential
for a whole zero row. An empirical flow is an absolutely continuous
solution of \(\dot\Theta\in-\mathcal D_n\) almost everywhere. Include
also the smaller inclusion using the closed convex hull of limiting
gradients at differentiability points. A full batch step of size
\(\eta_{\rm step}\) subtracts \(\eta_{\rm step}g\) with any
\(g\in\mathcal D_n\).

\textbf{Theorem 1.} For all sufficiently large fixed \(P\) depending on
the fixed bounds, under (H.1) and the indicated tail condition the
following conclusions hold as \(d\to\infty\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  With probability \(1-o(1)\) population gradient flow has
  \(L\le2^{-584}k^{-110}\) by time \(O(\log d+k^{100})\) and the
  parameter vector converges to an exact fit.
\item
  For population ReLU use \[
\begin{gathered}
 b^TX+\sum_{i\le2m}|z_i|(z_i^TX)_+,\qquad
   b_*^TX+\sum_{j\le k}\omega_j(e_j^TX)_+ ,
   \\
 z_i(0)=-z_{m+i}(0)=y_i^0/\sqrt2,\quad
   b(0)=b_*+\tfrac12\sum_j\omega_j e_j .
\end{gathered}\tag{H.5}
\] Here \(i\le m\) in the initialization, \(b_*\) is arbitrary and all
  parameters are trained freely. The same conclusion holds with one
  quarter of the loss level and four times the time.
\item
  For absolute values and any fixed \(q_{\rm acc}>0\) there are fixed
  \(T_{\rm hor},H_{\rm err},C_{\rm emp}>0\). On a single initialization
  event of probability \(1-o(1)\) every absolutely continuous trajectory
  on \([0,d^{T_{\rm hor}}]\) from (H.4) satisfying \[
   \dot z_i=-\nabla_i L+\mathfrak e_i,\qquad
   |\mathfrak e_i|\le d^{-H_{\rm err}}|z_i|\quad\text{a.e.}                   \tag{H.6}
  \] has \(L\le d^{-q_{\rm acc}}\) throughout the last unit. Jointly
  over inputs and initialization, with probability \(1-o(1)\)
  simultaneously for \textbf{every}
  \(n\ge\lceil d^{C_{\rm emp}}\rceil\), all empirical flows have this
  population accuracy at \(d^{T_{\rm hor}}\) and all full batch runs of
  step \(d^{-C_{\rm emp}}\) at index
  \(\lfloor d^{C_{\rm emp}+T_{\rm hor}}\rfloor\). All these runs start
  from the same draw in (H.4). Both inclusions admit global solutions. A
  prescribed slope rule in continuous time is covered whenever a
  solution exists.
\end{enumerate}

Failure bounds are uniform over admissible deterministic data. The event
may depend on the list and frame, which are fixed before sampling. The
width assertion concerns fixed polynomial exponents only. Tests are
evaluated at the chosen width. The empirical assertion concerns finite
time. The theorem leaves out lists failing the stated tests, smaller
unequal ranks, growing ratios and empirical flow of unrestricted ReLU
rows.

\textbf{Corollary 2.} A fixed positive fraction at the minimum suffices,
in particular for any two-valued list with such a fraction at its
smaller value. Indeed \(\exp(h^{.62})=o(k)\) in the large range, and in
the intermediate range \(D=h^{200}\), \(k\ge h^{598}\) and
\(N\sim h^{592}\).

For an equally spaced list including both endpoints of \([1,1+w]\),
\(w>0\), the number within \(v\) of one is
\(\min(k,1+\lfloor(k-1)v/w\rfloor)\). Thus every bounded length passes
eventually in the large range. In the intermediate range \(w\le10^{-4}\)
and \(k\ge D^4/h^{10}\) suffice. At \(w=1\) and
\(k=\lceil D^4/h^{10}\rceil\) the count is only \((1+o(1))N\). A
constant list is covered by Corollary 2.

\subsection{Proof outline and scalar preliminaries}

A restricted Gaussian population supplies a diffuse background. Each
exceptional sample row is followed individually until very close to a
teacher line. Its mass then enters the comparison on that line. The key
common quantity is the total mass deficit. Its positive part has bounded
integral even over long intervals. This controls the remaining
background after each line gains substantial mass. We time the growth of
large coordinates by inverse squares and count the lines in transition.
This count makes the common deficit small at every time. Near the end we
use the remaining background to force the last entries, bound the mass
spent on assignments and let the comparison evolve autonomously. All
comparisons are on the elapsed history, so they also apply under (H.6).

In the proof \(C\) and \(c\) denote positive upper and lower constants
which may change between occurrences. These and the constants in
\(\lesssim,\asymp\) may depend on the fixed data and previously chosen
constants. All asymptotic estimates are uniform on the histories under
discussion. Put \(M=d\) in the large range and \(M=k\) in the
intermediate range. Eventually \(\log k\le h\le D\) and, in the
intermediate range, \(d\) exceeds any fixed power of \(k\). We keep
\(\log k\) in estimates that will be exponentiated.

\textbf{Lemma 3 (scalar normalization).} Equation (H.2) has a unique
continuous solution with \(\mathbb E f^2=1\), \(|f|\asymp |q|\),
\(|\partial_z f^2|\lesssim D^2\) and \(m_4=3+O(D^{-1})\). On its
original domain \[
 3H_0(z)/f(q,z)^2=3\mathbb E Q^2/q^2-R_0(z)\quad(q\ne0),\qquad
 R_0(z)=z-z^2/2+O(D^{-3}).                                                \tag{H.7}
\] For \(0\le x\le2D\), even with the extension,
\(t_i'=a_i^2(1+O(D^{-1}))\) and \(t_i=a_i^2 x+O(1)\).

\textbf{Proof.} The equation is locally Lipschitz on continuous
functions of the compact label. Differentiating the second moment gives
\(m_4(1-\mathbb E f^2)/3\). Until \(|f|=2|q|\) on a nonzero label the
fourth moment is bounded. Forward comparison with \(f'=f^3/6\) in
modulus loses at most \(.2(1.8)/3+o(1)\) of the initial inverse square.
Backwards the linear growth rate in modulus is bounded by \(m_4/6\).
These estimates give continuation, both comparisons with \(|q|\) and the
derivative bound, with zero preserved. Gaussian sixth moments bound
\(m_4'\) and the discarded tails at zero are exponentially small.
Differentiating the first identity proves it, and integration gives the
second and the derivative assertions. In particular the inverses in
(H.3) exist for large \(d\). \(\square\)

\subsection{Field and moment estimates}

Divide rows by \(\sqrt{a_*}\) and use time \(2a_*t_{\rm orig}/\pi\),
writing primes for this time derivative. Use \(S_0/a_*\) for the initial
scale. Write \(\widehat z=z/|z|\) for a nonzero row. For a row \(z\) let
\(r=|z|^2\), \(u=z/|z|\), \(\psi_u=|u^TX|/\sqrt{2/\pi}\). An output in
these units is the sum or integral of \(r\psi_u\). The residual is the
student output minus \(\sum a_j\psi_{e_j}\). The original loss is
\(a_*^2/\pi\) times the squared norm of the normalized residual in
Gaussian \(L^2\). The potential \(\mathcal H(u)\) is the inner product
of that residual with \(\psi_u\). By Appendix A (A.1) to (A.4), \[
 \langle\psi_u,\psi_w\rangle=1+J(u\cdot w),\quad
 J(x)=\sqrt{1-x^2}+x\arcsin x-1,\qquad
 u'=-\nabla_s\mathcal H,\qquad (\log r)'=-4\mathcal H,                     \tag{H.8}
\] where \(\nabla_s\) denotes spherical gradient. For total student mass
\(S\) and \(A_0=\sum a_i\), autonomous evolution satisfies \[
 4S(A_0-\pi S/2)\le S'\le4S(A_0+b_0\max a_i-S),\qquad b_0=\pi/2-1          \tag{H.9}
\] by \(0\le J(x)\le b_0 x^2\) and orthogonality. The kernel gradient is
jointly Lipschitz and the spherical Hessian Lipschitz under parallel
transport by Appendix A (A.4) and its proof. On compact label sets the
equations for lengths and directions are locally Lipschitz in the
supremum norm. The upper mass bound and bounded log rates give
continuation, also with bounded nonnegative prescribed line masses added
to the student field, since they decrease mass growth. We concatenate at
finitely many jumps.

Write \(H=J-x^2/2\), \(G(x)=H'(x)/x\) by continuity, \(\beta=H(1)\),
\(\delta=2\beta=\pi-3\), \(g=1+\delta\), \(\theta=\delta/g\). The
positive series gives \[
 0\le H(x)\le\beta x^4,\qquad x^2/6\le G(x)\le b_0 x^2,\qquad G(x)=x^2/6+O(x^4). \tag{H.10}
\] Use a background measure \(\mu\) of mass on directions, invariant
under separate coordinate reflections and under permutations in the
orthogonal complement \(o\) of the teacher span. Complete the frame to
an orthonormal basis. Set \[
 b_j=\int w_j^2\,d\mu\ (j\le k),\quad c_o=\int w_i^2\,d\mu\ (i>k),\quad
 kn=(d-k)c_o,\quad B=\sum_{j\le k}b_j . \tag{H.10a}
\] For \(k=d\) set \(n=c_o=0\) and omit all complement terms and tests.
Put additional masses \(p_j\) on the teacher lines, called poles. Write
\(X_j=b_j+p_j\), \(d_j=X_j-a_j\), \(S=\sum X_j+kn\), \(l=2(A_0-S)\).
Sums without an indicated range in the field are over teachers. By
diagonal covariance, \[
 \mathcal H=-l/2+\tfrac12\sum d_i u_i^2+\tfrac{c_o}2|u_o|^2-\sum(a_i-p_i)H(u_i)+V(u),
 \quad V(u)=\int H(u\cdot w)\,d\mu(w).                                    \tag{H.11}
\] Symmetry keeps lines stationary in angle. For \(V_i=\partial_i V\)
projection gives \[
\begin{gathered}
 (\log|z_i|)'=l-d_i+R_i,\quad R_i=(a_i-p_i)G(u_i)-V_i/u_i+C(u),
 \\
 C(u)=\sum_j(a_j-p_j)(2H(u_j)-u_jH'(u_j))-2V+u\cdot\nabla V .
\end{gathered}\tag{H.12}
\] Off the span use \(c_o\) for \(d_i\) and omit the \(G\) term. Use the
multiplicative equation at zeros. At a zero test coordinate the paired
derivative vanishes by reflection. Its quotient is understood by
continuity of the spherical Hessian. Let \(f_i\) be the \(z_i^2\)
weighted average of \(R_i\) on background labels, with \(f_o\) for a
complement coordinate. The notation \(f_i\) always means this rate,
whereas \(f(q,z)\) denotes (H.2).

If every background direction square is \(\le Q_b\), Appendix C (C.4)
gives on every unit test \[
 |V_i/u_i|\le C\max_j\int w_i^2w_j^2\,d\mu+CS e^{-c_1/Q_b}
 \le C Q_b\int w_i^2\,d\mu+CS e^{-c_1/Q_b}.                             \tag{H.13}
\] Indeed pairing sign \(i\) gives the quotient of the difference of
\(H'\) at the remaining signed sum plus and minus \(|u_iw_i|\), times
\(|w_i|/(2|u_i|)\). On arguments of modulus at most \(1/2\) use
\(H''(x)=O(x^2)\) and average the signed second moment. Else the
quotient is bounded by reflection through angle \(2\arcsin|u_i|\) and
the signed sum has exponential moment at most \(\exp(\lambda^2 Q_b/2)\).
Also \(0\le V\le u\cdot\nabla V\).

\textbf{Lemma 4 (positive integral and fast relaxation).} Start a time
interval of length at most \(2k^{100}\) with positive background
moments, no poles and \(\omega_0=|l(0)|+\max|d_i(0)|+n(0)+c_o(0)=o(1)\).
Suppose \[
 b_i'=2b_i(l-d_i+f_i),\quad c_o'=2c_o(l-c_o+f_o),\quad
 p_i'=2p_i(l-d_i+\delta(a_i-p_i)+f_i^p).                                  \tag{H.14}
\] Allow finitely many positive injections into the poles of total mass
\(I_{\rm inj}=o(1)\), leaving \(b_i,c_o\) continuous. All errors in
(H.14) have modulus at most \(F=o(1)\) with \(\int F\le1\). Assume
provisionally \[
 |l|\le\epsilon,\qquad n+c_o\le\epsilon .                                    \tag{H.15}
\] There is a fixed \(\epsilon\in(0,.005]\) for which
\(\int l_+\lesssim1\) and \(n+c_o=o(1)\). A hit is the first time
\(\sigma_i\) when \(p_i\ge.1\), with missing time infinite. A line waits
before its hit and is called learned from its hit onwards. Then \[
 d_i\ge-.01,\quad d_i-\delta p_i\le.01,\quad b_i\le a_i+.01,\quad
 X_i<1.18a_i,\quad b_i\ge.89\ \text{before hit}.                          \tag{H.16}
\] There is no return below \(.1\). If also
\(\sup_t k^{-1}\sum p_i b_i=o(1)\) then \(|l|=o(1)\) throughout.

\textbf{Proof.} With \(D_i=b_i+gp_i\) and \(s_i^*=\delta p_i b_i/D_i\),
addition gives \[
 d_i'/2=X_i l-D_i(d_i-s_i^*)+O(X_iF),\qquad
 l'/4=-Sl+\sum D_i(d_i-s_i^*)+kn c_o+O(SF).                                  \tag{H.17}
\] The first error has constant one. A jump \(J_i\) adds \(J_i\) to
\(d_i\) and the combined jump in \(l\) is \(-2\sum J_i\). At
\(d_i=-.01\) the drift is positive. For \(Y=d_i-\delta p_i\), \[
 Y'/2\le(a_i+Y)(l+F-Y)+\delta p_i[(1-\delta)(a_i-p_i)-(a_i+Y)] . \tag{H.17a}
\] This points down for \(Y\ge.009\) and jumps add at most
\(I_{\rm inj}\) in total. This proves (H.16) using
\(b_i+(1-\delta)p_i\le a_i+.01\). The pole half log speed for
\(0<p_i\le.1\) is at least \(\delta(a_i-2p_i)-.015-F>.05\). This proves
persistence and, before hit, \(p_i(s)\le .1e^{-.1(v-s)}\) up to any
waiting endpoint \(v\), taking the left limit at a hit. In particular
its waiting integral is at most one.

Put \(I=\int l_+\). For total variation including atoms we first prove
\[
 \operatorname{Var}(s_i^*)\le C(1+\epsilon I).                             \tag{H.18}
\] All constants here are uniform for \(\epsilon\le.005\). Suppress the
index. The partial derivatives in \(b,p\) are
\(\delta g p^2/D_i^2,\delta b^2/D_i^2\). Both are bounded, the first
also by \(Cp\) and the second by \(Cb\) since \(D_i\ge.99\). Between
jumps \(|b'|\le Cb\) and \(|p'|\le Cp\). Thus before hit variation costs
\(C\int p\) and atoms cost \(CI_{\rm inj}\) including a jump over
\(.1\). After hit \(w=b p^{-1/g}\asymp b\) has downward jumps and \[
 w'=2w[\theta(l-b)+f_i-f_i^p/g]. \tag{H.18a}
\] Integration gives \(\int b(b+l_-)\le C(1+\int b l_+)\). Use
\(b l_+\le\lambda b^2+l_+^2/(4\lambda)\) with sufficiently small fixed
\(\lambda\) and \(\int l_+^2\le\epsilon I\). Thus both \(\int b(b+l_-)\)
and \(\int b l_+\) are \(O(1+\epsilon I)\). By (H.17),
\((d_-)'\le-2D_i d_-+2X_i(l_-+F)\) with downward jumps. The product
\(bd_-\) has damping at least one since \(2D_i\ge1.98\) and
\(b'/b\le2(.005+.01+F)\). Integration bounds \(\int bd_-\) by
\(C(1+\epsilon I)\), and the signed equation for \(b\) gives the same
for \(\int bd_+\). Since \(a-p=b-d\), we have \(|p'|\le C(|l|+|d|+b+F)\)
and \(|b'|\le2b(|l|+|d|+F)\). Thus the derivative cost after hit is at
most \(Cb(|l|+|d|+b+F)\). This proves (H.18).

Put \(E_i=d_i-s_i^*\). Set \(L_E=\sum(E_i)_++l_+/2\). Between jumps \[
 L_E'\le-L_E+CkF+\sum |(s_i^*)'|,\qquad
 (l_+)'\le-2k l_++C(L_E+kn c_o+kF).                                        \tag{H.19}
\] For \(l\le0\) differentiate the positive parts using (H.17). For
\(l>0\) use \(\sum d_i=-kn-l/2\) to write
\(L_E=\sum(E_i)_--kn-\sum s_i^*\). Negative parts have damping at least
\(1.98\) and favourable common term. The extra \(kn\) in their sum
absorbs \(-(kn)'\le2kn(c_o+F)\). Where \(E_i<0\) the two derivatives of
\(s_i^*\) cancel, elsewhere pay one absolute derivative. Derivatives on
zero sets vanish almost everywhere. The second inequality follows from
\(S\ge.99k\) and bounded \(D_i\). Atoms cost \(CI_{\rm inj}\) in the
first inequality and have no positive cost in the second. Also
\(\int n c_o\le n(0)/2+\epsilon I+\epsilon\int F\) by (H.14). Integrate
(H.19) in order using (H.18). This gives
\(\int L_E/k\le C(1+\epsilon I)\) and then \(I\le C(1+\epsilon I)\).
Choose \(\epsilon\) so the last coefficient \(C\epsilon\le1/2\).
Integrating the complement log equation now gives
\(n+c_o\lesssim n(0)+c_o(0)\).

Finally write \(L_d=\sum(d_i)_++l_+/2\) and \(m_b=k^{-1}\sum p_i b_i\).
The same two sign cases applied directly to \(d_i\) give \[
 (L_d/k)'\le-L_d/k+C(F+m_b),\qquad
 (|l|)'\le-k|l|+Ck(L_d/k+n+m_b+F).                                      \tag{H.20}
\] The source \(2\delta p_i b_i\) costs only in the positive parts. For
the second bound use \(\sum|d_i|\le2L_d+kn+|l|/2\) in (H.17) and absorb
\(O(|l|)\) for large \(k\). Total jump costs are \(CI_{\rm inj}/k\) and
\(2I_{\rm inj}\). Convolving at rates one and \(k\) proves the
assertion. \(\square\)

\textbf{Lemma 5 (forward and age bounds).} Under the hypotheses of Lemma
4, without the extra hypothesis on \(m_b\), put
\(\mathcal R(t)=\exp(2\theta\int_0^t l)\), \(B_g=(\prod b_i)^{1/k}\),
\(\nu=1+1/(2k)\). For \(s\le t\), \[
\begin{gathered}
 \mathcal R(t)\lesssim\mathcal R(s),\quad b_i(t)\lesssim b_i(s),\quad
 n(t)+c_o(t)\lesssim(1+t)^{-1},\\
 b_i(t)\asymp\frac{\mathcal R(t)}{\mathcal R(s)/b_i(s)+\int_s^t\mathcal R}
 \lesssim\frac1{1+t-s}\quad(s\ge\sigma_i).
\end{gathered}\tag{H.21}
\] With \(Z_i=b_i+gp_i-ga_i\) and \(\alpha_i=(a_i-p_i)b_i\), \[
 \int\max_i(Z_i)_+\lesssim1,\quad
 \int(|l|+\max_i(d_i)_-)+\int_{\sigma_j}^t|a_j-p_j|\lesssim1+\log k,\quad
 \int|\alpha_j-a_j^2{\bf1}_{v<\sigma_j}|\,dv\lesssim1+\log k .             \tag{H.22}
\] All integrals end at the current time, with empty intervals
contributing zero. Before hit, \[
 |b_i(t)-a_i|\lesssim \omega_0 e^{-t}+
 \int_0^t e^{-(t-v)}(|l|+F)(v)\,dv+p_i(t).                                 \tag{H.23}
\]

\textbf{Proof.} The first comparison follows from the positive integral
bound obtained with (H.19). After hit multiply \(\mathcal R\) by the
exponential of the accumulated error in \(\log w\) and of its log jumps,
starting at \(s\). This factor is bounded above and below since
\(\sum\Delta\log p_i\le10 I_{\rm inj}\). For the resulting
\(\mathcal R^*\), \(\mathcal R^*/w\) is continuous with derivative
\(2\theta\mathcal R^* p_i^{1/g}\). Integration gives (H.21) for \(b_i\),
since the integral in the denominator dominates a constant times
\((t-s)\mathcal R(t)\). Before hit use (H.16), also at the hit for
continuous \(b_i\). In particular \(b_i(t)\gtrsim\mathcal R(t)/(1+t)\).

Averaging the log equations gives \((\log B_g)'=2(\nu l+n)+O(F)\).
Subtract \(1/\nu\) times this from the complement log equation. For
\(m_o=n+c_o\), \[
\begin{gathered}
 m_o(t)=\frac{H_o(t)}{1/m_o(0)+2\gamma_o\int_0^t H_o},\quad
 H_o=(B_g/B_g(0))^{1/\nu}\exp\left(\int_0^t O(F)\right),\\
 \gamma_o=(c_o+n/\nu)/(c_o+n)\in[1/\nu,1].
\end{gathered}\tag{H.24}
\] The ratio \(\gamma_o\) is constant. The forward upper bound for
\(B_g\) proves (H.21) for \(m_o\). Hence
\(B_g=\mathcal R^{\nu/\theta}\exp(O(1+\log k))\) over this horizon.
Taking geometric means in the lower bound for \(b_i\) gives
\(\mathcal R\ge k^{-C}\) since \(\nu/\theta>1\). Thus
\(\int |l|\lesssim1+\log k\) and \(b_i\), and the complement moments
relative to their initial values, are bounded below by \(k^{-C}\).

Since \(d_i=(Z_i+\delta b_i)/g\) and the pole half rate is
\(l-Z_i+f_i^p\), on \(Z_i>0\) we have \(Z_i'/2\le D_i(l_++F-Z_i/g)\).
Convolution with a common exponential, allowing \(g\) times the sum of
all jump measures, bounds the integral of the maximum positive part by a
constant. Also \(g(p_i-a_i)=Z_i-b_i\). The negative deviation inequality
in Lemma 4 similarly bounds \(\int\max(d_i)_-\). Integrating the signed
pole log equation after hit now bounds the absolute integral of
\(a_i-p_i\), using bounded endpoints and log jumps, the excess bound and
the age integral of \(b_i\). Before hit the equation for \(b_i-a_i\) has
damping \(2b_i>1\) and forcing \(2b_i(l-p_i+f_i)\). Use the backwards
exponential bound for \(p_i\) to get (H.23). Integrate
\(a_i(b_i-a_i)-p_i b_i\) in absolute value before hit and use (H.21)
after hit. This proves (H.22). \(\square\)

\subsection{Gaussian labels and the initial interval}

In row equations \(z_i\) denotes coordinate \(i\) of the row \(z\) under
discussion. For arrays indexed by rows, as in (H.4) and (H.6), \(z_i\)
denotes the whole row. Use independent standard normal label vectors
\(q\) in the completed frame, one per row, retaining their radii. Sample
rows are continuum rows divided by \(\sqrt m\). A restriction of the
continuum keeps the original Gaussian measure on the remaining labels.
The mass measure weights it by \(r\). A test row follows the same
deterministic field even if excluded. Write \[
 s_i=q_i^2/2,\qquad \xi(q_i)=3D^2/q_i^2,\quad M_i=\max_{\rm rows}s_i,\quad
 \xi_i=3D^2/(2M_i). \tag{H.24a}
\] Scores, maxima, bins and leaders refer to teacher coordinates only. A
column means one teacher coordinate across rows. Its winner attains
\(M_i\). In the intermediate range set \(s_0=D/h^{30}\), \(A=D/h^{34}\),
\(\rho=h^{-40}\). In the large range set \(A=\alpha D\) for a small
fixed \(\alpha>0\).

\textbf{Lemma 6 (label events).} With probability \(1-o(1)\) all
coordinate squares are at most \(4D\), teacher square sums are
\(k(1+O(\sqrt{D/k}))\), and all \(M_i\in[D-4\log D,1.01D]\). A score
above \(.95D\) excludes another above \(.1D\) in the same row. Every
column has more than \(2\lceil D^{24}\rceil\) rows above \(D-100\log D\)
in the large range. In the intermediate range \(M_i=D+O(h)\), there are
more than \(2\lceil D^{2.8}\rceil\) rows per column above \(D-10h\) with
all other teacher scores \(\le Ch\), and a score at least \(D-D^{.3}\)
forces all others to be \(O(D^{.3}+h)\).

In the intermediate range put \(\mathcal J=\{i:s_i\ge s_0\}\),
\(n_i=\lfloor s_i\rfloor\). Simultaneously \[
 |\mathcal J|\le2D/s_0,\quad \sum_{\mathcal J}s_i\le D+o(s_0),\qquad
 \#\{\text{rows in specified bins}\}\le
 \exp(D-\sum_{\mathcal J} n_i+C|\mathcal J|+\sqrt A).                       \tag{H.25}
\] The fraction with \(\mathcal J\ne\varnothing\) is at most
\(e^{-.9s_0}\). For each column and integer \(s_0-1\le n'\le.95D\) there
are at least \(\exp(D-1.01n'-O(h))\) rows in its score interval
\([1.01n',1.01n'+1]\) with every other teacher score \(\le Ch\).

\textbf{Proof.} Use the density \(e^{-s}/\sqrt{\pi s}\), the chi-square
exponential moment \((1-2t)^{-j/2}\) in dimension \(j\) and the exact
two score tail \(e^{-s}\) for their sum. The unions over \(m\) rows and
at most \(d^2\) pairs give the upper and pair bounds for large \(P\).
The probability of missing \(D-4\log D\) in one column is
\(\le\exp(-cD^{3.5})\). The near maximum counts have means
\(\gtrsim D^{99.5}\) and \(\gtrsim e^{10h}/\sqrt D\) respectively, with
the other score condition costing at most half by independence. Binomial
lower tails prove the claims, likewise for the comparison intervals
since \(1-.95(1.01)>0\). The log number of bin specifications through
\(\lceil2D/s_0\rceil\) entries and scores at most \(2D\) is
\(O(h^{31})=o(\sqrt A)\). Integrate the product density, then use
Markov\textquotesingle s inequality at factor \(e^{\sqrt A}\). At the
largest size the upper bound is below one. Adding one per bin gives
(H.25), and a one coordinate union and Markov\textquotesingle s
inequality give the fraction. We also use
\(\sum_{i\le k}q_i^4\lesssim k+D^2\) on all samples. The \(j\)th largest
square is at most \(C(\log(ek/j)+D/j)\) by a union of \(\binom kj\)
Gaussian tail products over \(j\) and rows. Square and sum these bounds.
\(\square\)

\textbf{Lemma 7 (start and settling).} Start the continuum at
\(\sqrt{S_0/(a_*d)}\,q\). Take \(t_b=k^{1/4}\) in the large range and
\(t_b=C_b\log d\) in the intermediate range. The deterministic
restriction below, evolved without poles to \(t_b\), gives \[
\begin{gathered}
 |l|+\max_{i\le k}|b_i-a_i|+n+c_o=O(1/t_b),\\
 c_o\ge d^{-C}\ \text{if present},\qquad n\gtrsim(1+t_b)^{-1}
 \ \text{in the intermediate range}.
\end{gathered}\tag{H.26}
\] All actual rows follow their tests to relative error at most
\(e^{-.4\eta D}\) and the Frobenius error on sampled background rows is
at most this much, also under (H.6) for sufficiently large
\(H_{\rm err}\). For intermediate timing define, using this
deterministic start only, \[
 \Lambda_i=D^2\int_0^{t_b}a_i b_i/S\,dt=O(h^2),\qquad
 t_i(x)=D^2 R_0(a_i^2x/D^2)+\Lambda_i .                                   \tag{H.27}
\] Use \(\Lambda_i=0\) in the large range. For a test coordinate
\(z_i^*\) at the end of the intermediate start, on sample rows with
\(s_i>.95D\), \[
 3D^2 b_i/(z_i^*)^2=\xi(q_i)-\Lambda_i+o(h^{-30}).                         \tag{H.28}
\]

\textbf{Proof.} Require the square bound \(4D\), teacher squared norm
within relative \(k^{-1/4}\) in the large range or \(.1\) in the
intermediate range, and complement squared norm \(\le C(d-k+D)\), also
within a factor two of \(d-k\) if \(d-k\ge k/(400R)\). Require every
subset of at least \(k/(400R)\) teachers to have square sum
\(\ge c_R k\). For any size \(j\) the probability of at least half that
many moduli below \(c j/k\) is at most \((C c)^{\lfloor j/2\rfloor}\) by
the subset union. This proves the last cut, and for later use gives
square sum \(\gtrsim k/h^3\) on every subset of size at least
\(\lceil\gamma k/h\rceil\) in the intermediate range, for fixed
\(0<\gamma<.1\). The norm cuts follow by chi-square tails. All sample
tests pass these cuts with high probability. Impose also
\(s_i\le\eta D\) on background teachers only, \(0<\eta<.05\). Take
closures for support estimates. Removed probability and relative initial
mass are \(\le e^{-.8\eta D}\) by the Gaussian tails, integrating each
excluded square at cost \(O(1+D)\) and using Cauchy-Schwarz on the norm
and subset exclusions. Here \(P\) is large compared with \(1/\eta\).
Markov\textquotesingle s inequality gives omitted sample fraction
\(\le e^{-.7\eta D}\).

For the duration of Lemma 7 extend \(a\) by zeros and write \(v_i=b_i\)
or \(c_o\), \(d_i=v_i-a_i\) on all coordinates. Stop at
\(\max v_i=100RS/k\) or when a ratio \(z_i^2/(v_i q_i^2)\) with
\(q_i\ne0\) leaves \([1/2,2]\). We prove \[
 z_i^2=v_i q_i^2(1+O(\varepsilon_b)),\qquad
 \varepsilon_b=k^{-1/2}\ \text{or}\ D^2/k                                 \tag{H.29}
\] on the background and sample tests, using the multiplicative equation
at zeros. Initially all moments have exponentially small relative
changes by Gaussian integration. If teachers carry at least half the
mass, coordinates with \(v_i\ge S/(4k)\) carry at least \(S/4\) and
number at least \(k/(400R)\). Otherwise \(d-k\ge k/(200R)\) and the
complement cut applies. Thus \(r\gtrsim S\), \(Q_b\lesssim D/k\) and
(H.12),(H.13) give \(|R_i|+|f_i|\lesssim(D/k)(1+S/k)\) since
\(k/D\gg D\). By (H.9), \(\int S\lesssim kt_b+\log d\) using
\(S'\le-2S^2\) above \(4A_0\). Subtracting \((\log v_i)'/2=l-d_i+f_i\)
proves (H.29).

Mass enters \([A_0/4,4A_0]\) in \(O((1+\log d)/k)\) by log growth below
and reciprocal growth above, and stays there. Through this time and
another \(O(\log k/k)\) the maximum log ratio of moments is \(o(1)\)
since its upper derivative is at most \(2R+4\max|f_i|\) by favourable
damping. Hence \(\max v_i\le(1+o(1))S/d\). The equation
\(l'=-4\sum v_i(l-d_i+f_i)\) tracks a weighted mean in
\([-R-o(1),4R+o(1)]\) after mass entry, giving \(|l|\le5R\) after the
additional time. Now \(E_0=C D/k\) bounds \(|f_i|\). At a coordinate
attaining \(\max(l-2E_0,\max d_i)\) the derivative is at most
\(6v_i E_0\), and at the \(l\) face it is negative. Up to value \(6R\)
this gives bounded coefficient and \(t_b E_0=o(1)\), so that value is
excluded. The lower \(l\) face at \(-6R\) points up. Thus
\(\max v_i\le7R\), \(S=A_0+O(1)\) and the maximum test improves
strictly.

From here put \(\mathcal E=\sum[v_i-a_i-a_i\log(v_i/a_i)]\), using
\(v_i\) at zero target, and \(\mathcal Q=l^2/2+\sum d_i^2\). The moments
start this stage comparable to \(k/d\), so \(\mathcal E=O(k\log d)\).
Directly, \[
 \mathcal E'=-l^2-2\sum d_i^2+2\sum d_i f_i\le-2\mathcal Q+Ck E_0,\qquad
 \mathcal Q'=4\sum v_i(d_i-l)(l-d_i+f_i)\le S E_0^2.                       \tag{H.30}
\] Some time within \(C'\log d\) thus has
\(\mathcal Q/k\lesssim1/C'+E_0\), with later increase
\(O(t_b E_0^2)=o(1)\). Since
\(|\sum v_i d_i|/S\le(\max v_i\,\mathcal Q/S)^{1/2}\), a large \(C'\)
and one more unit give persistent \(|l|\le.1\). All teachers below
\(.5\) now have log speed at least \(.7\) and reach \(.5\) within
\(O(\log d)\) since bounded log speeds left them at least \(d^{-C}\).
Choose \(C_b\) to leave half the interval after this stage.

At elapsed time \(v\) from there \(B_g\asymp1\), so (H.24) yields
\(n+c_o\lesssim(1+v)^{-1}\). In the intermediate range, starting (H.24)
at mass entry gives the lower bound at \(t_b\) since \(n\asymp1\) there,
\(B_g\) stays bounded above and its final value is bounded below. Once
\(c_o\le.1\), (H.20) applies with no poles, \(F=E_0\) and teachers only.
Its proof needs \(2b_i\ge1\), \(2(c_o+E_0)<1\), bounded moments and
\(S=A_0+O(1)\). Convolution first for \(L_d/k\), then for \(|l|\), then
in each teacher equation gives \(O((1+v)^{-1}+E_0)\) for all three
including \(\max_{i\le k}|d_i|\). This proves (H.26) except for the
lower bound on \(c_o\). On the transient integrate
\((|\log(S/A_0)|)'\le-4|S-A_0|+O(1+S/k)\) using (H.9) and the maximum
test. With the bounded rates in the next \(O(\log d)\) and the final
decay this gives \[
 \int_0^{t_b}(|l|+c_o+\max_{i\le k}|d_i|+(D/k)(1+S/k))\,dt\lesssim\log d .     \tag{H.31}
\] The complement log equation proves the remaining bound.

In the intermediate range the deterministic weights \(v_i/S\le100R/k\)
sum to one. The chi-square exponential moment on a sufficiently fine
inverse polynomial time mesh and (H.29) give
\(r/S=1+O(\sqrt{D/k}+D^2/k)\) on all sample tests. Indeed the centred
weighted log moment is \(\le C\lambda^2/k\) for \(|\lambda|\le c k\),
and the speeds of the weights are polynomial by (H.9),(H.14). Mixed
moments in (H.13) are \(O(S/k^2)\) by (H.29) and \(r\gtrsim S\). The
common teacher term in (H.12) costs \(O(1/k)\) by Lemma 6, also in
squared coordinate averages by Gaussian sixth moments. In particular the
averaged \(G\) term is \(O(1/k)\). For \(y=z_i/\sqrt{b_i}\) on a large
score, subtraction gives \[
 (3D^2/y^2)'=-D^2 a_i b_i/r\,(1+O(D/k))+O(D(1+S/k)/k). \tag{H.31a}
\] Since \(D^2 t_b/k\lesssim h^2\), the integrated error in (H.28) is
\(O(h^2(\sqrt{D/k}+D^2/k)+D^2/k)=o(h^{-30})\). Ordinary log integration
gives relative error \(O((1+q_i^2)D/k)\) in (H.29) on intermediate
samples, adding \(k^{-1}\sum_{j\le k}q_j^4\) inside the parentheses for
continuum labels.

For the comparison to actual rows, a deterministic sampled output with
contributions bounded by \(U_0\) before division by \(m\) has expected
centred norm at most \(U_0/\sqrt m\) by variance. Changing one input
costs \(2U_0/m\), so bounded differences gives failure
\(\le\exp(-c m\varepsilon^2/U_0^2)\) at \(\varepsilon\ge2U_0/\sqrt m\).
Use zero on exclusions, polynomial bounds from (H.29) and a time mesh
\(e^{-D}\) to get error \(\le e^{-D/4}\) throughout. Stop background
Frobenius error \(J_b\) and individual relative errors at \(d^{-10}\).
Total sample mass is \(O(S_0+k)\) by (H.29) and sample coordinate square
averages \(\le2\) by chi-square tails. Omitted real mass is
\(\le d^C e^{-.7\eta D}\). On relative segments about all tests the
absolute potential and upper Hessian of \(-|z|^2\mathcal H(\widehat z)\)
are bounded by \(G_b\) equal to a constant times the integrand in
(H.31). Indeed the quadratic is exact, \(H''(x)=O(x^2)\) on small
coordinates and (H.13) controls \(V\) and its gradient after dropping
the nonpositive projected ambient Hessian of \(-V\).

For clarity, Appendix A (A.16) and Appendix B (B.7) give, with
\(U=S_0+k\) and \(\varepsilon=d^C e^{-.7\eta D}+e^{-D/4}\), \[
 (J_b^2)'\le C(G_b+\sqrt U J_b+J_b^2)J_b^2+C\varepsilon^2+
 C d^{-H_{\rm err}}\sqrt U J_b .                                         \tag{H.32}
\] The linearized output pairs negatively with itself, and the remainder
is \(\lesssim U^{1/4}J_b^{3/2}+J_b^2\) by Hölder. Complete the square
with the omitted and sampling errors. The last term uses (H.6) with
constant rescaling. Its Young coefficient on \(J_b^2\) can be
\((1+t_b)^{-1}\). For each relative error \(\Delta\) subtract the two
row equations in the fixed comparison field and bound the remaining
field difference by output norm using the bounded feature derivative.
This gives
\(\Delta'\le C G_b\Delta+C(1+\Delta)(\sqrt U J_b+\varepsilon+d^{-H_{\rm err}})\),
also for omitted tests. The nonlinear coefficient in (H.32) integrates
to \(o(1)\). Integrating in order gives
\(d^C(e^{-.7\eta D}+e^{-D/4}+d^{-H_{\rm err}})\), proving the claimed
precision for large \(P\) and then large \(H_{\rm err}\). The powers of
\(d\) here are independent of large fixed \(P\) by (H.31) and the choice
\(C_b\log d\). \(\square\)

\subsection{Orders and simultaneous Gaussian bounds}

In the large range, order the columns by decreasing
\(\chi_i=t_i^{-1}(\xi_i)\). In the intermediate range put
\(L_i=D/(4\beta a_i)\). For any nondecreasing clock \(x\) starting at
zero with values in \([0,2D]\) and speed at most \(2D^2/N\), consider \[
 \{i:\xi_i\ge t_i(x((t-L_i)_+))+\zeta\},\qquad |\zeta|\le1.                \tag{H.33}
\] Bin \(1/a_i\) at spacing \(h^{-25}\), rounding the delay by this
rule. Allow a separate argument in \([0,2D]\) for each bin and a common
shift, meshed at \(h^{-12}\). Include two extra shift mesh points at
each end for outward rounding. Use this finite family for cuts. Its log
size is \(O(h^{27})\). Rounding errors are
\(O(h^{8-25}+h^{-12})=o(h^{-6})\), so outward rounding of the shift
encloses the original sets. In the large range use prefixes,
equivalently thresholds \(\chi_i\ge x\).

\textbf{Lemma 8 (bands, deletions and cuts).} With probability
\(1-o(1)\) the following hold simultaneously.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  For a movement of the threshold by \(v\le c/h\) the number of columns
  in the intervening closed band is at most \[
   C h(v+\epsilon_m)\,j+C D^{1.1},                                         \tag{H.34}
  \] where \(j\) is the larger survival count, \(\epsilon_m=D^{-12}\) in
  the large range and \(h^{-12}\) in the intermediate range. In (H.33)
  one may move all arguments by at most \(v\) and enlarge the common
  shifts by \(Cv\), staying inside the mesh range. In the large range
  the largest \(3N_1\) statistics lie within \(h^{-.58}\) of each other.
\item
  For each sample row and every large prefix or intermediate mesh set of
  size \(j\ge N/3\), sums of \(q_i^2-1\) with weights \(1,a_i,a_i^2\)
  are \(O(\sqrt{Dj}+D)\). The same holds in the large range for
  \(f(q_i,\min(a_i^2x/D^2,1.8/D))^2-1\) with \(0\le x\le2D\), setting
  scalar squares to zero outside their label domain. Square sums on any
  \(z\) of the \(j\) columns are \(\le C(z\log(ej/z)+D)\), and on
  arbitrary \(z\) columns use \(k\) for \(j\).
\item
  For each realized list of these sets cut the continuum at reset to
  labels having square sum in \([.9j,1.1j]\) on each such set and sum at
  most \(.1j\) on each subset of size \(\le\varepsilon_0 j\), for small
  fixed \(\varepsilon_0\). All samples pass. For each fixed list this
  costs probability \(\le e^{-cN}\).
\end{enumerate}

\textbf{Proof.} The survival at threshold \(y>0\) for \(\xi_i\) is
\(F_s(3D^2/(2y))^m\), extended by one for \(y\le0\). Where it is at
least \(k^{-2}\) we have \(m(1-F_s)\le2\log k\) and absolute log
derivative \(O(h)\) by the density to tail ratio at score arguments
comparable to \(D\). At arguments above \(2D\) exponential decay absorbs
the additional squared argument divided by \(D^2\) from differentiation.
Smaller arguments than \(D/2\) cannot qualify. The \(t_i'\) are bounded.
For the unrounded intermediate delays the argument error \(O(h^{-17})\)
is smaller than the shift mesh spacing. The part below survival
\(k^{-2}\) costs at most \(1/k\) in expected band count. Thus the
expected count in the band satisfies (H.34) with the expected larger
count. For the large range it suffices to mesh \([0,2D]\) since all
\(\chi_i\) lie there on Lemma 6\textquotesingle s event. For fixed mesh
choices independent indicator exponential moments bound band counts by
twice their means plus \(CD^{1.1}\) and survival counts below by half
their means minus \(CD^{1.1}\). Failure \(\le C e^{-cD^{1.1}}\) suffices
for all pairs of mesh choices, using spacing \(D^{-12}\) in the large
range. Enlarge bands outwards and absorb the small multiple of the band
count arising on rounding the starting count. This proves (H.34).

The levels \(x_-,x_+\) of \(\mathcal N\) in (H.3) at \(4N_1,D^{-2}\) lie
between \(cD/R^2\) and \(1.7D\) by Gaussian tails at these endpoints.
Throughout, the score arguments are comparable to \(D\). For each
survival the log derivative of its negative logarithm is bounded above
and below by positive constants by the density to tail ratio and (H.7).
Under the large band hypothesis its thresholds at \(x_-\) are at most
the minimum weight threshold at \(x_-+C\) by (H.7). Hence the minimum
weight survival there is at most \(4N_1 e^{-h^{.62}}\). Moving back by
\(C\) keeps its negative logarithm \(\gtrsim h^{.62}\), and all other
negative logarithms are at least this large by monotonicity of \(R_0\).
Thus \(x_+-x_-\lesssim\log D/h^{.62}=o(h^{-.58})\). With either
hypothesis the count at \(x_-\) exceeds \(3N_1\) with high probability
by concentration, and at \(x_+\) it vanishes by Markov\textquotesingle s
inequality.

Delete the tested row before forming the sets. Reinsertion changes at
most one membership or one prefix exchange since winners have scores
above \(.95D\). Conditional on the deleted order or sets, use
independent Gaussian exponential moments, also valid for the truncated
squares bounded by \(Cq_i^2\). The scalar means differ from one
exponentially little. For (b) use spacing \(d^{-10}\) in \(x\). The
derivative bound in Lemma 3 makes the total interpolation error \(o(1)\)
even for \(j=k\). For subsets union over \(\binom jz\le(ej/z)^z\). The
log family cost in addition to the row union is \(O(\log d+h^{27})\) in
the intermediate range and \(O(\log d)\) in the large range. Taking
failure exponents above \(3D\) suffices. Reinsertion costs \(O(D)\).
This proves (b) and the sample cuts. On independent continuum labels use
the chi-square bound and for the subsets sum
\(\binom jz 2^{z/2}e^{-.1j/4}\) for \(z\le\varepsilon_0 j\). This proves
(c). The log number of possible joint lists is at most \(\log(k!)\) in
the large range or \(k\exp(O(h^{27}))\) in the intermediate range.
\(\square\)

\textbf{Lemma 9 (averages over selected rows).} Let \(0\le b_i\le2R\),
\(B=\sum b_i\ge n_*/2\). Take \(r_*\) distinct rows. For \(w_i=b_i\) or
\(b_i^2\) and functions \(\phi_i\) equal to \(q^2\),
\(q^4{\bf1}_{q^2\le4D}/D\) or the truncated \(f(q,z_i)^2\) with
arbitrary \(|z_i|\le1.8/D\), the mean over these rows of \[
 B^{-1}\left|\sum_i w_i(\phi_i(q_i)-\mathbb E\phi_i)\right|
 \ \text{is at most}\ C\left(\sqrt{J_*/n_*}+\sqrt{J_*/r_*}+D^{-28}\right).    \tag{H.35}
\] Here \(J_*=D\) and \(n_*,r_*\gg D\). In the intermediate range, if
each row has a designated entry of score \(\ge D-D^{.3}\) and it is
omitted from the centred sum, one may take \(J_*=C(D^{.3}+h)\). The
assertions hold simultaneously with probability \(1-o(1)\).

\textbf{Proof.} Mesh column parameters at \(D^{-30}\), costing
\(O(z\log D)\) in log size for \(z\) chosen columns. The error follows
from (H.2). For \(z\) columns and \(r_*\) rows use row signs and sum the
centred variables. The log moment generating function is at most
\(Czr_*\lambda^2\) for small \(|\lambda|\) by domination by
\(C(1+q^2)\). In the designated case omit these entries before taking
moments. The probability of their required scores cancels the
\(m^{r_*}\) choices up to \(\exp(Cr_*D^{.3})\), and designation costs
\(k^{r_*}\). Thus union over subsets, sizes, signs and meshes gives
bound \(C(\sqrt{zr_*J_*(z+r_*)}+J_*(z+r_*))\) by exponential Markov.
Integrate over sets \(\{i:w_i>v\}\) using \(\int z(v)dv\le C B\) and
\(\int\sqrt{z(v)}dv\le C\sqrt B\). Divide by \(Br_*\) to obtain (H.35).
The same bound times the length holds on integration against any common
positive measure of that length, even for the worst subset selected
afterwards. \(\square\)

\subsection{The comparison after reset}

Reset time to zero at \(t_b\). In the intermediate range impose
\(s_i<s_0\) on all retained teachers and the \(\lceil\gamma k/h\rceil\)
subset cut of Lemma 7. Apply Lemma 8(c) in both ranges. By (H.29),
Gaussian tails and Cauchy-Schwarz for the subset cuts, relative moment
changes are \(O(e^{-.85s_0})\) in the intermediate range plus
\(M^C e^{-cN}\) from the order cuts in either range. For the score cut
integrate the squared coordinate directly. Even the change of \(l\) is
negligible. Each sample test has \(r\asymp k\) before sample scaling by
(H.26),(H.29) and the norm cuts. Retained samples form the sampled
background, all others the tail. The continuum remains sign symmetric
with complement permutation symmetry.

A cap on axis \(j\) means \(u_j^2\ge.9\). Assign a real tail row once,
when its direction first has chord distance \(\le e^{-A}\) from a signed
teacher. Until the end of learning use its actual evolving mass on that
exact line in the reference field. Transport the restricted continuum in
this field. Let \(\tau_j\) be the first cap on \(j\) by any tail row,
\(\sigma_j\) the pole hit of Lemma 4, missing times infinite. Define \[
\begin{gathered}
 U(t)=\{j:\sigma_j>t\},\quad h_t=|U(t)|,\quad t_L=\inf\{t:h_t\le N\},
 \\
 L_q=\sum b_i q_i^2,\quad x(t)=D^2\int_0^t ds/B(s).
\end{gathered}\tag{H.36}
\] Here \(L_q\) is the raw square sum weighted by the background teacher
moments and \(h_t\) is a count. Interval 1 lasts to \(t_L\) in both
ranges. Use \(W=B\) and the limits \[
 t\le4Rk/D,\quad x\le1.5D+C_0
 \begin{cases}\log D&\text{large},\\ h^{10}&\text{intermediate}.\end{cases} \tag{H.37}
\] In the large range write \(t_1=\inf\{t:h_t\le N_1\}\) and after
\(t_1\) impose also \(x\le x(t_1)+4h^{-.58}\). After \(t_L\) allow
\(T_+=D h^{.54}\) more time, \(W=N/(1+T_+)\), ending at \(t_f=t_L+T_+\).

In the intermediate range let \(T=\max_j\tau_j\). If \(t_L<T\), interval
2 lasts from \(t_L\) until \(T\) with limit \(D/h^{5.5}\) and
\(W=N/(1+D/h^{5.5})\). Interval 3 begins at \(T'=\max(T,t_L)\) and lasts
\((D+s_0)/(4\beta)\) with \(W=D^2/h^{10}\), ending at \(t_f\). In
particular precise timing continues to \(t_L\) even when \(T\) comes
first.

Write \(W_*=\inf_{0\le s\le t} W(s)\). The error envelope is \[
 F=\begin{cases}
 K(1+\eta D)/W_*+K_2(D/k)e^{-.001t}&\text{large interval 1},\\
 K'D/W&\text{large extension},\\
 K s_0/W_*+K_2(D/k)e^{-.001t}&\text{intermediate}.
 \end{cases}                                                            \tag{H.38}
\] Use the following simultaneous provisional bounds on every elapsed
interval.

\begin{itemize}
\tightlist
\item
  Use (H.15), \(S\le2Rk\), \(\int F\le\iota\le1\), and
  \(|R_i|,|f_i|,|f_o|,|f_i^p|\le F\) on the background and in (H.14).
  The pole error equals \(-2V(e_i)+O(M^C e^{-A/2})\) by (H.11),
  averaging actual half log rates on that pole under the distance tests
  below. On empty poles use \(-2V(e_i)\). In interval 1 require
  \(B\ge.75h_t\) and \[
\begin{gathered}
 L_q\ge c_3B\ \text{on samples and retained labels},\\
 \int_0^x(B/L_q-1)_+\,dx\le .002D/R^2\ \text{on samples},\\
 a_j^2 x\le1.52D\ \text{through hit on }j .
\end{gathered}\tag{H.39}
\]
\item
  Let \(M_u\) be unassigned tail mass and \(I_{\rm inj}\) cumulative
  mass at assignment. Require each \(\le e^{-10A}\). Let \(J_0\) be
  Frobenius distance from the reference on sampled background and
  assigned rows, using scaled transported rows and signed axes with
  actual radii respectively. Require \(J_0\le e^{-3A}\), individual
  background relative errors \(\le e^{-A}\), assigned chords
  \(\le e^{-A/2}\) and uniform field errors in value and spherical
  gradient \(\le e^{-2A}\). Allow in addition the force in (H.6),
  bounded in normalized units by \(e^{-30A}|z_i|\) after choosing
  \(H_{\rm err}\). Its angular and half log mass contributions are at
  most \(e^{-30A}\) each.
\end{itemize}

Use suprema on compact support closures. In bounds containing \(M^C\)
the exponents are fixed independently of sufficiently large \(P\). The
tests on \(R_i,f_i,f_o\) are pointwise. For the pole rate test use the
absolute error computed without (H.6) plus \(e^{-30A}\), including on an
empty pole. This continuous upper bound between assignments dominates
the actual error almost everywhere. Bounds forcing an event after a
duration apply only if the duration is available. The arguments below
prove strict improvements jointly. A crossing is evaluated first from
the left. We give the jump order and initialization in detail at the
end.

\textbf{Lemma 10 (support and rates).} Under the provisional bounds,
whenever \(B\gtrsim W\) and \(L_q\gtrsim W\) on retained labels, the
background has density \(M^{-C}\le r\le M^C\) and \[
 z_i^2\asymp b_i q_i^2,\quad z_j^2\asymp c_o q_j^2\ (j>k),\qquad
 |V_i/u_i|+|V|+|u\cdot\nabla V|+|f_i|+|f_o|\lesssim1/W .                   \tag{H.40}
\] Here the first two comparisons concern retained labels. In the last
bound \(u\) may be any unit direction. The individual and averaged rate
tests improve with large envelope constants. In interval 1 the integral
cost is \(O(K(\eta+1/D)+K_2 D/k)\) in the large range and
\(O(Ks_0/D+K_2D/k)\) in the intermediate range.

\textbf{Proof.} Subtract the half moment log rates in (H.12), using
(H.29) and the integral allowance. This gives the square comparisons
without additive error. Hence \(r\gtrsim W\) and the upper bound follows
from the norm cuts and \(c_o(d-k)=kn\). All direction squares are
\(\lesssim (1+\eta D)/W\) in the large range since
\(c_o\lesssim k^{-1/4}\), and \(\lesssim s_0/W\) in the intermediate
range since \(c_o\lesssim k/d\). The sign tails beat every needed
inverse power of \(M\) since in the large range \(W/D^2\gtrsim h^{.56}\)
and in the intermediate range \(W/s_0\gg h\). The mixed moments in
(H.13) are integrals of \(z_i^2z_j^2/r\), hence \(\lesssim v_i v_j/W\)
by Gaussian fourth moments, writing \(v_i=b_i\) or \(c_o\). This proves
the field bounds. For (H.12) the averaging density is at most
\(Cq_i^2\). The individual \(G\) term costs \(O(1/W)\) in average. For
the common teacher term split at \(\sum b_i q_i^2=B/2\). Above,
integrate \(C\sum b_i^2 q_i^4/B^2\) using sixth moments. Below, use
\(\sum u_i^4\le1\) and Cauchy-Schwarz with probability \(\le e^{-c'B}\)
by \(e^{\lambda B/2}\prod(1+2\lambda b_i)^{-1/2}\) for small fixed
\(\lambda>0\). This integrates over the original Gaussian law for each
fixed weight vector. For individual errors use the maximum square bound.
This proves strict improvement including the pole errors. Finally
\(B\lesssim W_*\) in interval 1 by (H.21), and \(\int dt/B=x/D^2\).
\(\square\)

\subsection{Real directions, caps and gains}

\textbf{Lemma 11 (lift and separation).} Suppose the support bounds of
Lemma 10 hold on the elapsed history. On each tail row use factors
\(\lambda_i=b_i\) on teachers and \(\lambda_i=c_o\) in the large
complement. In the intermediate range use \(\lambda_o=n(t)/n(0)\) on the
whole complement block. For the actual unit direction \(u\) and the
unscaled deterministic reset test \(z^*\) define \[
 Z(0)=|z^*|,\qquad y_i(0)=|z^*|u_i(0)/\sqrt{\lambda_i(0)},\qquad
 u_i=\sqrt{\lambda_i}y_i/Z,\quad Z^2=\sum_{\rm all}\lambda_i |y_i|^2 .          \tag{H.41}
\] Call a teacher coordinate with \(s_j>.95D\) a leader. It is unique on
its row if present. Through interval 1, the large extension and interval
2, only a leader can cap. For teacher coordinates before the cutoff
defined below, \[
 |y_i|\le C(|q_i|+e^{-.9A})\quad(s_i\le.95D).                              \tag{H.42}
\] For \(s_i<s_0\) this continues through intermediate interval 3. There
is no cap before \(c' k/D\) for small fixed \(c'>0\). A cap before hit
in interval 1 requires \(a_j^2x>1.44D\).

\textbf{Proof.} By (H.26),(H.21) the factors are between \(M^{-C}\) and
\(M^C\). Lemma 7 adds to the deterministic initial lifts an error
bounded by \(|z^*|O(e^{-.4\eta D})/\sqrt{\lambda_i(0)}\), at most
\(e^{-3A}\) for our choices. In the intermediate range the complement
error is in vector norm, at most \(C\sqrt k e^{-.4\eta D}\). Thus
(H.28),(H.29) still apply to teachers with these additive allowances and
the negligible cut changes.

Let \(B_i^{\rm ang}=-d_i+(a_i-p_i)G(u_i)-V_i/u_i\) with the complement
convention of (H.12). Choose
\(Z'/Z=l+\sum_{\rm all}u_i^2 B_i^{\rm ang}\). Subtracting
\(\lambda_i'/(2\lambda_i)\) after undoing tangent projection gives \[
 y_i'=[(a_i-p_i)G(u_i)-V_i/u_i-f_i]y_i+\zeta_i,\qquad
 |\zeta|\le M^C e^{-2A}|y| .                                               \tag{H.43}
\] On the complement omit \(G\), use \(f_o\) and keep the diagonal
operator even in the block. The forcing is the tangent discrepancy
multiplied componentwise by \(Z/\sqrt{\lambda_i}\). Cut off the
unnormalized estimates when \(|y|=M^{L_{\rm cut}}\) for a sufficiently
large fixed exponent. Before cutoff the forcing is \(\le e^{-1.8A}\).
The diagonal rates are bounded below by \(-C(F+\max(Z_i)_+)\) by
(H.22),(H.40) and \(g(p_i-a_i)=Z_i-b_i\). This has bounded integral.
Thus \(|y_i|\gtrsim|q_i|\) up to additive \(e^{-A}\) on teachers and
\(Z^2\gtrsim L_q\) by the weighted triangle inequality. The complement
squared contribution is \(O(Dkn)\) in the large range by (H.29) and the
upper linear rates, and \(O(kn)\) in the intermediate range by
\(|z_o^*|^2\lesssim kn(0)\) and the block estimate.

Up to cutoff, on interval 1 and throughout intermediate learning we have
more precisely for teacher coordinates and the full norm \[
 |y_i|\ge(1-o(1))|q_i|-e^{-A},\qquad Z^2\ge(1-o(1))L_q .                   \tag{H.44}
\] On each excursion \(|y_i|\le2|q_i|\), \(u_i^2\lesssim D/W=o(1)\), so
the possible negative teacher cost is \(o(1)\int\max(Z_i)_+\). The other
linear costs integrate to \(O(1/D)\) in interval 1 by (H.40), and to
\(o(1)\) later in the intermediate range by the durations and (H.38).
Indeed on interval 2 \(D\int dt/W=O(h^{-3})\), and on interval 3
\(s_0\int dt/W=O(h^{-20})\). Integrate from reset or the last equality,
allowing the additive forcing. This gives (H.44) also for tiny
coordinates.

After cutoff normalize by \(|y|\). For \(\widehat y_i=|y_i|/|y|\) the
term \(-(\log|y|)'\) is bounded above by
\(C(F+\max_j(Z_j)_+)+M^C e^{-2A}\) by taking the square weighted mean of
the diagonal rates in (H.43). Thus \[
 \widehat y_i'\le [C(F+\max(Z_j)_+)+M^C e^{-2A}]\widehat y_i+M^{C_1}\widehat y_i^3+M^C e^{-2A}. \tag{H.44a}
\] Here \(u_i^2\le M^{C_1}\widehat y_i^2\) independently of
\(L_{\rm cut}\). The complement block needs no cubic. For a coordinate
of modulus \(\le M\) at cutoff, stop at a large multiple of
\(M^{1-L_{\rm cut}}+e^{-A}\). With \(L_{\rm cut}>C_1+200\) increased
also for the initial polynomial bounds, the cubic coefficient times the
square of this stop has negligible integral. This improves the stop and
keeps \(u_i^2\le M^{-20}\). The same reasoning handles the complement
using its polynomial bound at cutoff in place of \(M\). If only one
teacher could exceed \(M\) it must already have capped by cutoff.

For (H.42) provisionally bound the modulus by a large fixed multiple of
its right hand scale. Then \(u_i^2=O(D/W)\). Add \(e^{-A}\) to the
modulus to absorb forcing, remove the upper linear rate of integral
\(O(1/D)\), and integrate the inverse square using (H.10),(H.44). The
fractional loss is at most \[
 (1+o(1))\frac{(|q_i|+e^{-.9A})^2}{3D^2}
 \int_0^x (\alpha_i)_+ B/L_q\,dx . \tag{H.44b}
\] By (H.22),(H.39) the integral is at most
\(1.52D+.002D+C D^2(1+\log k)/N\). Indeed the main term stops at hit and
the absolute remainder in ordinary time is divided by \(L_q\gtrsim N\).
The last term is \(o(D)\). Since \(1.522(1.9)/3<.97\), a sufficiently
large multiple improves strictly. Up to local clock \(a_i^2x=1.44D\)
before hit the same argument works even for \(q_i^2\le2.02D\) since
\(1.442(2.02)/3<.98\). This excludes earlier cap or cutoff for that
possible leader. Before any cap \(B\gtrsim k\), so the same comparison
with \(4D\) and just \(L_q\gtrsim B\) excludes every cap for a
sufficiently small multiple of \(k/D\). In particular \(kn\lesssim D\)
subsequently by (H.21).

On the large extension \(D\int dt/W=O(h^{-.02})\), and interval 2 has
the bound above. The upper cubic coefficient \(C/W\) in (H.43) therefore
continues (H.42) with a fixed factor. For scores below \(s_0\) use
\(s_0\int dt/W=o(1)\) over the entire intermediate history, obtaining
factor \(1+o(1)\) up to additive \(e^{-.9A}\). All statements past a
switch use the support bound there once established. \(\square\)

\textbf{Lemma 12 (cap contraction and delays).} In interval 1, and
subsequently provided \(x(t_L)\ge1.44D\), a pre-hit cap contracts until
hit, even on a line lighter than other waiting lines. A first cap forces
hit within \(C_4D\) in the large range and \(L_j+O(h)\) in the
intermediate range, if available. Both mass budgets improve throughout
large learning and through \(T'\) in the intermediate range.

\textbf{Proof.} At entry on \(j\) in interval 1 any \(i\) with
\(a_i>1.1a_j\) has hit and has age \(\gtrsim N/D\), by Lemma 11, (H.39),
\(1.44(1.1)^2>1.52\) and \(x'\lesssim D^2/N\). For later entries use the
same gap at \(t_L\) with \(a_j\ge1\). Thus by (H.21),(H.16) such \(i\)
have \(a_i-p_i=b_i-d_i\le.01+o(1)\) from entry onwards. Every transverse
coefficient satisfies \((a_i-p_i)_+\le1.1a_j\). The diagonal advantage
in (H.43) before subtraction of the moment rates, namely
\(B_j^{\rm ang}-B_i^{\rm ang}\), on \(u_j^2\ge.9\) before hit is at
least \[
 a_j[.9G(\sqrt{.9})-.11 b_0]-.02-.1\delta-o(1)>.05 .                     \tag{H.45}
\] Use \(d_j\le.01+\delta p_j\), \(d_i\ge-.01\), \(c_o\ge0\), (H.40) and
the lower series \(G(x)\ge x^2/6+3x^4/40+5x^6/112+35x^8/1152\). Hence
the ratio of transverse norm to leader modulus has upper derivative at
most \(-.05\) times itself plus \(Ce^{-2A}\). This preserves the cap,
bounds the integral of angular distance and gives assignment within
\(CA\) unless hit occurs first. This calculation allows arbitrary
transverse configurations in interval 3.

For a sole possible leader up to its own cap or hit, (H.43) gives
\((\log|y_j|)'\ge.9u_j^2/6-C/W-M^C e^{-2A}\), since its modulus stays
bounded below and cutoff cannot precede cap. Thus
\(\int u_j^2\lesssim\log M\). This also holds for a designated score
\(\ge s_0\) with all others below \(s_0\) through interval 3.
Subtraction gives the exact comparison \[
 (\log(\sqrt r/Z))'=\sum_i(a_i-p_i)(2H(u_i)-u_iH'(u_i))-2V+u\cdot\nabla V
 +O(e^{-2A}).                                                            \tag{H.46}
\] Transverse fourth powers sum to at most their maximum square, of
bounded integral by (H.42) and \(D\int dt/W=O(1)\) through the first two
intervals and large learning, or by the \(s_0\) bound for designated
rows. Since \(Z\) is polynomially bounded above and below, the absolute
log mass change to cap is \(O(\log M)\). From cap until hit the log gain
over duration \(v\) is \[
 4\beta a_j v+O(\log M).                                                   \tag{H.47}
\] Indeed the line rate is \(2(l-d_j+\delta(a_j-p_j)-2V(e_j))\). Apply
(H.22),(H.23), the waiting pole integral and the bounded field gradient
from (H.11),(H.40) with the integrable angular distance. This includes
the time before assignment. Starting at mass \(\ge M^{-C}/m\) at cap,
the row would exceed \(2R\) after the stated delay and would already
have been assigned. First caps in the intermediate range all occur by
\(T'\), so this proof uses only sole leaders up to first cap there. In
the large range choose \(\alpha\) small and \(P\) large to fit
assignment and polynomial factors into \(C_4D\). Every hit requires an
earlier cap.

For an upper gain before assignment drop favourable terms in (H.11). By
(H.22) the cost is at most \[
 C\log M+4\int\sum_i(a_i-p_i)_+H(u_i).                                    \tag{H.48}
\] A sole leader costs \(O(\log M)\) to cap or hit, \(O(A)\) in cap
before assignment or hit and \(O(\log M)\) after hit by (H.22). Other
coordinates together cost \(O(1)\) including after cutoff. Sum at each
row\textquotesingle s own assignment or current endpoint. In the large
range this gives \(d^C e^{-.7\eta D+CA}<e^{-10A}\) for
\((C+12)\alpha<.3\eta\) and large \(P\). In the intermediate range
through \(T'\) it gives \(k^C e^{-.9s_0+O(h+A)}<e^{-10A}\) by (H.25).
These bounds include every incoming mass on the left history.
\(\square\)

\subsection{Timing the first interval}

Use the following parameters, rounding counts upwards. The second row
applies after the refinement at \(t_1\). The last two columns will
control the width of count bands and the age separating recent from
older hits.

\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2700}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1600}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1400}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1600}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1300}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1400}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Range
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(n_*\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\Delta\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(r_*\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\lambda\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(u_*\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Large to \(t_1\) & \(N_1\) & \(D^{-5}\) & \(D^{24}\) & \(D^{-4}\) &
\(D^5\) \\*
Large to \(t_L\) after \(t_1\) & \(N\) & \(h^{-1.04}\) & \(D^2h^{1.02}\)
& \(h^{-.04}\) & \(Dh^{.02}\) \\*
Intermediate & \(N\) & \(h^{-6}\) & \(D^{2.8}\) & \(h^{-5}\) &
\(h^{10}\) \\
\end{longtable}
\endgroup

\textbf{Lemma 13 (continuum timing coefficients).} In the large range up
to \(t_1\), and in the intermediate range throughout interval 1, put \[
 \upsilon_i(t)=\int_0^t \alpha_i\,ds/B,\qquad B_2=\sum b_i^2,\qquad
 \overline C=\frac{\int C(w)\,d\mu(w)}{\int d\mu(w)} . \tag{H.48a}
\] With \(e=D^{-10}\) in the large range up to \(t_1\) and \(e=h^{-20}\)
in the intermediate range, \[
 |\upsilon_i|\le1.7/D,\qquad |\overline C|\lesssim1/B,\qquad
 B(f_i-\overline C)=\alpha_i m_4(\upsilon_i)/6-b_i B_2/(2B)+O(e).                 \tag{H.49}
\]

\textbf{Proof.} By (H.22),(H.39),
\(|\upsilon_i|\le1.52/D+C(1+\log k)/n_*\) even on learned lines. Before
\(c' k/D\), \(B\asymp k\), and later \(kn\lesssim D\). Thus
\(kn/B=O(D^{-40})\) in the large range up to \(t_1\), even allowing an
extra factor \(D\) in the label bound. In the intermediate range
\(kn/B=O(1/\log d+D/N)=o(e)\) and \[
 \int (kn/B)\,dx\lesssim D^2\log k/k+D^2/N=o(h^{-15})                       \tag{H.50}
\] by (H.21) on the first piece and the clock length on the second.

Fix the continuum history to the available endpoint. Write
\(f_i^{\rm sc}=f(q_i,\upsilon_i)\), setting it to zero outside the label
domain. Use tolerance \(D^{-16}\) in the large range up to \(t_1\) and
\(h^{-40}\) in the intermediate range. Call a label good if each of the
following sums divided by \(B\) stays within this tolerance of its
expectation under the independent Gaussian law throughout the history.
\[
 \sum b_i(f_i^{\rm sc})^2,\quad \sum b_i^2(f_i^{\rm sc})^2,\quad
 \sum(a_i-p_i)b_i^2(f_i^{\rm sc})^4,\quad\sum b_i(f_i^{\rm sc})^4 .          \tag{H.51}
\] In the intermediate range also exclude teacher squares above \(h^2\),
costing \(O(k e^{-h^2/2})\), and use this extra truncation for
concentration only. Variance sums are \(O(B)\) by Gaussian eighth
moments. For summands bounded in modulus by \(U\) the exponential series
at \(|\lambda|\le c/U\) gives failure
\(\le2\exp[-cB\min(\varepsilon^2,\varepsilon/U)]\) at relative tolerance
\(\varepsilon\). Here \(U=CD^2\) or \(Ch^4\), giving exponents at least
of order \(D^{18}\) or \(h^{512}\). Extra truncation changes
expectations negligibly. A mesh of inverse polynomial spacing in time
and total parameter variation suffices by (H.14),(H.2), recording both
sides of jumps larger than the spacing. The number of points is
polynomial in \(M\). Thus bad probability beats the required inverse
powers of \(M\). In independent integrals the missing labels from
background cuts cost exponentially little in the cut scales by Gaussian
moments and Cauchy-Schwarz, with at most powers of \(D\) needed after
normalizing the weights. This calculation is deterministic for each
history.

Write \(r_i=z_i/\sqrt{b_i}\) on the continuum. Stop the maximum \(E_1\)
of \(|\log|r_i/f_i^{\rm sc}||\) on good retained labels at \(.1\),
omitting coincident zeros. Initially it is \(O(k^{-1/2})\) or
\(O((1+h^2)D/k)\) by Lemma 7 and the fourth sum of (H.51) at reset,
where \(b_i\asymp1\). The first sum and the complement estimate give
\(r/B=1+O(E_1+e)\). For distinct teacher coordinates, \[
 B\int w_i^2 w_j^2\,d\mu=b_i b_j\int_{\rm retained} r_i^2r_j^2(B/r)\,d\Pr
 =b_i b_j(1+O(E_1+e)). \tag{H.51a}
\] Use independence only in the approximating scalar integral. On the
diagonal replace one by \(m_4(\upsilon_i)\). Bad retained labels cost
negligibly by (H.40) and \(r\gtrsim B\).

For an arbitrary unit test write \(L_b=\sum b_i u_i^2\). Expanding the
paired derivative in (H.13) with \(H'(x)=x^3/6+O(x^5)\) gives
coefficients \(1/2\) on \(u_j^2\int w_i^2w_j^2\) for \(j\ne i\) and
\(1/6\) on \(u_i^2\int w_i^4\). The remainder before multiplication by
\(B\) is \(O(b_i(D/B)^2)\) plus the sign tail, since the derivative of
the remainder is \(O(x^4)\) near zero and the signed fourth moment is at
most \(3Q_b^2\). Complement mixed terms after multiplication cost
\(O(c_o)\) by (H.40) and its mixed moment proof. Hence \[
 BV_i/u_i=b_i L_b/2+O(E_1+e+u_i^2).                                      \tag{H.52}
\] On good labels \(L_b=B_2/B+O(E_1+e)\) by the second sum. Ray
integration of the cubic term gives \(BV=L_b^2/8+O(E_1+e)\) and
\(Bu\cdot\nabla V=L_b^2/2+O(E_1+e)\). The complement derivative uses
(H.13) with the mixed bound. The common teacher term times \(B\) is
\(-B\sum(a_i-p_i)u_i^4/12+O(D^2/B)\) by (H.10). The last two sums
replace it by a common scalar to \(O(E_1+e)\), controlling also the
absolute fourth sum. Thus \(BC(u)=B\overline C+O(E_1+e)\) there and in
each squared coordinate average, since bad labels have negligible
weighted contribution by (H.40). Averaging \(B(a_i-p_i)G(u_i)\) yields
\(\alpha_i m_4(\upsilon_i)/6+O(E_1+e)\) by the diagonal moment. This
proves (H.49) provisionally with \(O(E_1+e)\).

Subtract the half moment log rate in (H.12) and then the scalar log rate
(H.2). The \(b_i B_2/(2B)\) terms cancel in the scaled equation. The
absolute log difference derivative is at most \(C(1+q_i^2)(E_1+e)/B\)
using \(D^2/B=o(e)\). Since \(D\int dt/B\le2\),
Gronwall\textquotesingle s inequality gives \(E_1=O(e)\) and proves
(H.49). \(\square\)

\textbf{Lemma 14 (real reciprocal).} In the two regimes of Lemma 13 let
\(Y=y\exp(\int_0^t\overline C)\) and \(Z_Y=Z\exp(\int_0^t\overline C)\).
Outside at most \(r_*\) rows on the entire available history, for a
leader \(j\) through its own first cap or the hit, whichever is earlier,
\[
 H_0(a_j^2x/D^2)P_j=\xi(q_j)-t_j(x)+o(\Delta),\qquad P_j=3D^2/Y_j^2 .     \tag{H.53}
\] In the intermediate range require \(s_j\ge D-D^{.3}\) for this
precision. For all intermediate leaders outside the exceptions the error
is \(O(D^{.2})\). At a cap in this timing interval
\(P_j\lesssim D^2/B\).

\textbf{Proof.} Put \(U=u_j^2\), \(d\lambda=dt/B=dx/D^2\),
\(V_r=1+\max_{i\ne j}q_i^2\) over teachers. Write \(O_r\) for the
complement contribution to \(Z_Y^2/B\) and put \[
 E_r=B^{-1}+\sum_{\ell=1,2}\left|B^{-1}\sum_{i\ne j} b_i^\ell
 (f(q_i,\upsilon_i)^2-1)\right|,\qquad
 L_r=\max_{i\ne j}\frac{|Y_i-f(q_i,\upsilon_i)|}{1+|q_i|}. \tag{H.53a}
\] The first term includes the missing mean on deleting the leader. All
transverse teacher scores are below \(.1D\). By (H.29),(H.41),
\(L_r(0)\lesssim k^{-1/2}\) in the large range and \(\lesssim V_r D/k\)
in the intermediate range up to exponentially small errors. We claim \[
 \begin{aligned}
 |Z_Y^2(1-U)/B-1|&\lesssim E_r+L_r+O_r,\\
 |L_b-B_2/B|&\lesssim E_r+L_r+O_r+U,\\
 L_r(t)&\lesssim L_r(0)+\int_0^t[e+V_r(E_r+O_r+U)]\,d\lambda+M^{-90}.
 \end{aligned}                                                          \tag{H.54}
\] For \(E_r\le1\), \(\sum_{i\ne j}b_i q_i^2\lesssim B\) by scalar
comparability. Compare squares using (H.42) with both weights and use
\(Z_Y^2\gtrsim B\), \(1-U\ge.1\). For larger \(E_r\) the transverse sum
is \(O((1+E_r)B)\), which suffices directly. For the last estimate, the
positive rescaling cancels \(-\overline C\) in (H.43). In \(d\lambda\)
units the cubic coefficient on \(Y_i^3/6\) is
\(\alpha_i B/Z_Y^2+O(D/B)\) by (H.10), and the linear coefficient by
(H.49),(H.52) is
\(-\alpha_i m_4(\upsilon_i)/6+b_i(B_2/B-L_b)/2+O(e+u_i^2)\). Subtract
(H.2) along \(\upsilon_i\). The extra coefficient of \(L_r\) is
\(\le CV_r\), with bounded integral, and \(V_rD/B=o(e)\). Gronwall gives
(H.54), comparing signed coordinates without division by small moduli.

For \(P_j=O(D)\) the leading derivative is
\(-D^2(B/Z_Y^2)(6G(u_j)/U)\,d\upsilon_j+P_j m_4(\upsilon_j)d\upsilon_j/3\).
By (H.54) and (H.44) the product of the two factors following \(-D^2\)
differs from one by \(O(E_r+L_r+O_r+U)\). Thus \[
 dP_j=-D^2d\upsilon_j+P_j m_4(\upsilon_j)d\upsilon_j/3+
 O(D^2(E_r+L_r+O_r+U)+De)\,d\lambda+O(M^{-90})dt .                         \tag{H.55}
\] The additive term follows from (H.43) and \(|Y_j|\gtrsim\sqrt D\).
Multiply by \(H_0(\upsilon_j)\) and integrate. Before hit, (H.22) gives
\(|\upsilon_j-a_j^2x/D^2|\lesssim(1+\log k)/n_*\) in both the primitive
and multiplier. Also \(\int U\,dx\lesssim D^2\log M/n_*\) by Lemma 12.
The initial reciprocal in the large range differs from \(\xi(q_j)\) by
\(O(Dk^{-1/2})\), and (H.28) applies in the intermediate range.
Integrating (H.54) once more using \(V_r\lesssim D\) bounds the error in
(H.53) by a constant times \[
 DL_r(0)+e+D^2(1+\log M)/n_*+\int(E_r+O_r)\,dx                            \tag{H.56}
\] plus \(O(D^{-9})\) in the large range up to \(t_1\) or \(o(h^{-15})\)
in the intermediate range. At cap \(b_jY_j^2=.9 Z_Y^2\gtrsim B\).

For \(O_r\) use (H.50) and the estimate for the large range preceding
it. Apply (H.35) to the two centred sums, with the omission costing at
most \(CD/B\) and the truncation bias exponentially small. The
integrated mean over the worst \(r_*\) rows costs
\(O(D(\sqrt{J_*/n_*}+\sqrt{J_*/r_*}))\) plus mesh and omission costs.
This is \(o(D^{-9})\) in the large range up to \(t_1\). In the
intermediate range use \(\lfloor r_*/3\rfloor\) rows for each test,
discarding a whole eligible set if smaller. For ordinary leaders this
gives \(O(D^{.1}+h^4)\) with \(DL_r(0)=O(h^2)\). For fine leaders use
the designated version, giving \(O(D^{-.35}h^4+D^{-.25})=o(h^{-20})\)
and \(DL_r(0)=o(h^{-15})\) by Lemma 6. The positive errors can be
integrated over the whole history for ranking rows even if an individual
timing interval ends earlier. Discarding the largest integrated errors
proves the simultaneous assertion. \(\square\)

\textbf{Lemma 15 (order on an elapsed interval).} The local clock test
in (H.39) improves strictly. In the large range up to \(t_1\), outside
at most \(r_*\) columns the waiting set lies between the sets
\(\chi_i\ge x\pm C\Delta\), with the higher threshold giving the inner
set. In the intermediate range the analogous enclosure uses (H.33) with
shifts \(\pm C\Delta\). In particular the enclosure holds on both sides
of any observed hit. In the large range after \(t_1\) the same large
enclosure holds with its own parameters once the timing estimate of
Lemma 17 below is available.

\textbf{Proof.} While a cap is missing choose on that line a near
maximum row of Lemma 6 outside the timing exceptions at the current
endpoint. It is a tail row. Nonnegativity in (H.53) and
\(\Lambda_j\ge0\) give \[
 a_j^2x\le1.5D+O(\log D)\quad\text{or}\quad1.5D+O(h)                       \tag{H.57}
\] respectively, also at first entry by continuity. Until hit add at
most \(C D^3/n_*\) by Lemma 12 and \(B\ge.75h_t\). Hence
\(a_j^2x<1.51D\) throughout these waiting intervals. In the large range
after \(t_1\) the further allowed increase is at most \(4R^2h^{-.58}\).
This argument for the local test needs no count enclosure.

Remove the possible leader columns of exceptional rows, at most one per
row. In the large range at first cap the arriving row in (H.53) gives
\(\xi_j\le t_j(x(\tau_j))+O(\Delta)\) since \(D^2/B=o(\Delta)\). The
winner through that time gives the reverse inequality. For an uncapped
line use the winner at the endpoint. For a waiter already capped look
back at most \(C_4D\) to first entry, since otherwise the hit was
forced. The clock cost \(O(D^3/n_*)=o(\Delta)\) proves the enclosure by
the derivative bounds. This reasoning also applies with late precision
if all earlier first caps have that precision off the new exceptions.

In the intermediate range the winner gives
\(t_j(x(\tau_j))\le\xi_j+O(\Delta)\). Any pre-hit arrival is within
\(O(D)\) after first cap, hence within \(O(h^8)\) in clock. Coarse
(H.53) on that arriving row gives \(\xi(q_j)\le\xi_j+O(D^{.2}+h^8)\),
thus \(s_j\ge D-D^{.3}\) by \(M_j=D+O(h)\) and the bounded conversion
derivative near \(D\). Fine (H.53) now gives two sided first cap timing
and \(s_j\ge D-C h^9\) for every such arrival. Fix the constant \(C\) in
this score threshold. The expected count per column is at most
\(\exp(C h^9)\). By Markov\textquotesingle s inequality the probability
of exceeding \(\exp((C+1)h^9)\) in any column is at most
\(k e^{-h^9}=o(1)\). At \textbf{any observed} time \(v\) through hit
with \(p_j(v)\ge1/h\), summing the assigned masses using (H.46),(H.47)
from their own caps gives \[
 1/h\le p_j(v)\le\exp(-D+4\beta a_j(v-\tau_j)+O(h^9)),
 \qquad v\ge\tau_j+L_j-O(h^9).                                           \tag{H.58}
\] This includes injections at a hit. For observed hits by \(t\) we get
\(\tau_j\le t-L_j+O(h^9)\). For a waiter the line was uncapped at
\(t-L_j-C h\) if positive, by the upper delay with slack. Apply the
winner estimate there. Clipping at zero is harmless since
\(t_j(0)=O(h^2)\ll\xi_j\). Both shifts cost \(O(D^2 h^9/N)=o(\Delta)\).
This proves (H.33) with the stated shifts, without any inference from
future hits. \(\square\)

\textbf{Lemma 16 (counts, background and simultaneous transitions).} On
each scale with the enclosure of Lemma 15, \[
 h_s\le2h_t+C D^2 h(t-s)\quad(0\le s\le t),\quad
 B\asymp h_t,\quad L_q\lesssim B\ \text{on samples},\qquad
 \sup_t m_b=o(1).                                                        \tag{H.59}
\] The first two tests of (H.39) improve strictly and the count at
crossing is \((1+o(1))n_*\). In the large range after \(t_1\) use its
weaker enclosure also for the earlier history.

\textbf{Proof.} On each row of the parameter table \(h\Delta\le\lambda\)
and \(r_*+D^{1.1}=o(\lambda n_*)\). The two enclosing counts differ by
\(O(\lambda)\) times the larger plus \(O(D^{1.1})\) by (H.34). Both
limits at a jump satisfy this enclosure with the arbitrary exceptional
columns. Starting with the left count at least \(n_*\) proves relative
jump \(o(1)\) and the crossing assertion. The outer mesh set or prefix
has size \((1+O(\lambda))h_t\) and loses \(O(\lambda h_t)\) entries to
form the waiting set, with at most \(r_*\) arbitrary additions. Thus by
Lemma 8 the square sum on waiters is at least \(.7h_t\) for all retained
and sample labels. On samples the relative error for centred waiting
sums in Lemma 8(b), divided by \(h_t\), is at most \[
\begin{gathered}
 C\left(\lambda\log(1/\lambda)+\sqrt{D/h_t}+(D+E_{\rm extra})/h_t\right),
 \\
 E_{\rm extra}=Dr_*\ \text{in the large range},\quad hr_*\ \text{in the intermediate range}.
\end{gathered}\tag{H.60}
\] Use the subset bound for deletions and the arbitrary column bound for
additions.

Before the first halving after \(s\) every shifted argument advances at
speed \(\lesssim D^2/h_s\) because the delays refer to earlier times. A
halving requires movement \(\gtrsim1/h\) by (H.34) and the enclosures,
proving the first bound of (H.59). The number hit within age \(u_*\) is
\(O(\lambda h_t+D^2hu_*)\) by applying the two endpoint enclosures and
(H.34) with movement \(\lesssim D^2u_*/h_t\). If this exceeds the small
band range use the first bound of (H.59). For the square weighted count
put \(\epsilon_u=\lambda+D^2hu_*/h_t\). The earlier outer set has size
\(O(h_t)\) by the first bound of (H.59). Lemma 8(b) on this set and the
arbitrary additions give a bound
\(C(\epsilon_u\log(e/\epsilon_u)h_t+D+E_{\rm extra})\) when
\(\epsilon_u=o(1)\), as holds on each scale. For older ages \([v,2v)\)
use the waiting set at the earliest end from the left, its sample square
sum \(O(h_t+D^2hv)\) and weight \(O(1/v)\) by (H.21). Summing dyadically
over \(O(\log k)\) shells gives \[
 \sum_{\rm older}b_i(1+q_i^2)\lesssim h_t/u_*+D^2h^2 .                    \tag{H.61}
\] The same unweighted bound follows without the sample. In the large
range after \(t_1\), \(Dr_*/N,D^2hu_*/N,D^2h^2/N\) are
\(O(h^{-.08}),O(h^{-.08}),O(h^{-.1})\) and \(\log D\le h^{.025}\). In
the intermediate range \(hr_*/N=O(h^{-31})\), \(D^2hu_*/N=O(h^{-181})\).
In the large range up to \(t_1\), \(Dr_*/N_1=O(D^{-25})\) and
\(D^2hu_*/N_1=O(D^{-42})\). Hence all learned weight is \(o(h_t)\)
including sample multipliers. Now (H.16) gives \(B\ge.89h_t\),
\(B\le(1.01R+o(1))h_t\), \(L_q\ge.89(.7)h_t\) on the required labels and
\(L_q\lesssim B\) on samples.

On waiters replace \(b_i\) by \(a_i\) using (H.23). The common terms
have ordinary integral \(O(1+\log k)\), hence relative cost
\(O(D^2(1+\log k)/n_*)\) in \(dx\) using the waiting square bound. For
\(H'\le h_t<2H'\) there are at most \(2H'\) distinct waiters by nesting,
each with bounded pole integral. Since \(q_i^2\le4D\) and
\(x'\lesssim D^2/H'\), the integral of \(\sum_U p_i(1+q_i^2)/h_t\) in
\(dx\) costs \(O(D^3/H')\). Sum geometrically to get \(O(D^3/n_*)\).
These bounds, (H.60) and the learned estimates give
\(\int|L_q/B-1|dx=o(D)\) on each sample, improving (H.39) by its lower
bound.

For \(m_b\) the learned contribution is \(o(1)\) already. In the large
range every positive waiting pole has had a first cap in the past
\(C_4D\). Outside exceptions its \(\chi_i\) is within \(O(\Delta)\) of
the current clock by first cap timing and the delay cost. Thus (H.34)
bounds their number by \(o(k)\) including exceptions. In the
intermediate range poles below \(1/h\) cost \(O(1/h)\) in the average.
Every remaining waiting pole off the exceptions satisfies
\(|(t-L_i)_+-\tau_i|\le C h^9\) by (H.58) and the upper delay.
Consequently \[
 |\xi_i-t_i(x((t-L_i)_+))|\le C(\Delta+D^2 h^9/N)=O(\Delta). \tag{H.61a}
\] The same mesh band bounds their number by
\(O(h\Delta k+D^{1.1}+r_*)=o(k)\). This counts growing poles even if the
history ends before their hit. After \(t_L\) the \(O(N)=o(k)\) remaining
lines have bounded products, and the sum of \(b_i\) on previously
learned lines stays \(o(k)\) by forward comparison. This holds also
during autonomous continuation under (H.15). Lemma 4 therefore improves
(H.15) throughout. \(\square\)

\subsection{Crossing and the last lines}

\textbf{Lemma 17 (large crossing).} In the large range the late
enclosure used in Lemma 16 holds. The clock reaches \(t_L\) before its
limits with \(x(t_L)>1.44D\) and the winner of every line still without
a cap then has \(3D^2/y_j^2\lesssim h^{-.58}\).

\textbf{Proof.} The early enclosure excludes the first clock limit with
\(h_t\ge N_1\) by \(t_i(x)\ge x-O(1)\) and
\(\max\xi_j\le1.5D+O(\log D)\), taking \(C_0\) large. The ordinary limit
is later by \(B\le2Rk\) and \(x<2D\). At \(t_1\), \(h_{t_1}\sim N_1\),
so by the enclosure and Lemma 8(a) \[
 \chi_{\max}-2h^{-.58}\le x(t_1)\le\chi_{\max}+C D^{-5},\qquad
 \chi_{\max}=\max_i\chi_i\ge1.5D/1.01-O(1)                               \tag{H.62}
\] using even one minimum column. Indeed below that interval at least
\(3N_1-r_*\) lines would still wait. Thus \(x(t_1)>1.44D\).

We need the early calculation on every timed row, including those
previously discarded. In \(E_r\) replace the scalar parameters on
waiters by \(a_i^2x/D^2\), costing \(O(D^2(1+\log k)/N_1)\) by (H.22)
and the square derivative. Replace \(b_i,b_i^2\) by \(a_i,a_i^2\) there
using the integrated common and pole estimates of Lemma 16, valid with
\(1+q_i^2\) multipliers. The recent and deleted fraction with square
multipliers costs \(O(D^{-4}\log D)\), the older fraction
\(O(D^{-5}+D^2h^2/N_1)\). Apply (H.60) to the clamped deterministic
squares, which are unclamped on waiters by (H.39). This gives
\(\int E_r\,dx=O(D^{-3}\log D)\) on every timed row. Equations
(H.54),(H.56) give \(O(D^{-2})\) timing error and \(L_r(t_1)=O(D^{-3})\)
for each still timed row.

Freeze \(Y/y\) at \(t_1\) and time only rows up to first cap of their
axis. Keep the actual \(\upsilon_i(t_1)\) in the transverse squares.
Over the additional clock length \(4h^{-.58}\), (H.40),(H.42),(H.43)
change each transverse \(Y_i^2\) by at most
\(C h^{-.58}(1+q_i^4)/D^2+O(e^{-.8A})\) since
\(|Y_i|\lesssim |q_i|+e^{-.9A}\). Thus the error in \(Z_Y^2(1-U)/B\)
from one is bounded by the centred weighted deviation for
\(f(q_i,\upsilon_i(t_1))^2\) and a constant times \[
 D^{-3}\sum b_i(1+q_i^2)/B+
 h^{-.58}\sum b_i(1+q_i^4)/(D^2B)+D^2/B . \tag{H.62a}
\] The last term covers the omitted leader and complement. Apply (H.35)
also to \(q^4/D\) on the sample event. For
\(E_*=\sqrt{D/N}+\sqrt{D/r_*}\) the integrated average over the worst
late \(r_*\) rows is \[
 O\big(h^{-.58}(E_*+D^{-2}+D^2/N+D^{-1}E_*)\big)=o(h^{-1.04}).              \tag{H.63}
\] Here \(D\ge h\) and \(D^2/N\lesssim1/(D h^{1.1})\).

Propagate \(H_0(a_j^2x(t_1)/D^2)P_j\) with this multiplier fixed. Its
initial value is \(\xi(q_j)-t_j(x(t_1))+O(D^{-2})\). From (H.43) the
leading derivative in \(dx\) is \(-\alpha_j(B/Z_Y^2)6G(u_j)/U\) times
the frozen multiplier. Replacing the product by \(-a_j^2\) costs the
transverse error above, the integral of \(U\) and the replacement of
\(\alpha_j\) by (H.22), together \(O(D^2(1+\log d)/N)\) beyond (H.63),
and \(O(h^{-.58}/D)\) from the multiplier. The linear rate costs
\(O(h^{-.58}/D)\) by (H.40) and \(P_j=O(D)\), and replacing \(a_j^2\) by
\(t_j'\) costs the same. Each additional error is \(o(h^{-1.04})\).
Hence (H.53) with frozen left multiplier holds off the late exceptions,
together with the earlier all row estimate. This proves the late
enclosure of Lemma 15, including across \(t_1\), since
\(D^3/N=o(h^{-1.04})\). Lemma 16 applies. By (H.62) the extra limit
leaves at most \(r_*\) waiters, and the original limit is excluded as
before. Thus \(t_L\) is reached. At \(t_1\) the winner of every line
then without a cap has reciprocal \(O(h^{-.58})\) by (H.62) and the all
row estimate. Until first cap \(p_j=0\), so (H.43),(H.40) allow only a
bounded increase factor. This proves the assertion. \(\square\)

\textbf{Lemma 18 (intermediate crossing).} Choose \(C_9\) sufficiently
large. The clock reaches \(x_9=1.5D-C_9h^2\) at a time \(t_9\) before
either \(T\) or \(t_L\). At \(t_9\) all weights \(a_i>1.01\) have hit.
Interval 1 reaches \(t_L\) within its limits. If \(T>t_L\), each missing
cap then has a row with reciprocal \(3D^2/y_j^2=O(h^2)\) and all other
scores \(\le Ch\).

\textbf{Proof.} On the bottom band, (H.27) gives \(t_j(x)\le1.5D-C h\)
through \(x_9\) for any required fixed \(C\) by increasing \(C_9\). This
lies below every \(\xi_j\) by more than the fine timing error. By first
cap timing in Lemma 15 at least \(2N-r_*>1.5N\) such lines are uncapped
up to and including \(x_9\). Neither endpoint can precede this clock. By
(H.39), \(1.5(1.01)^2>1.52\) implies every line heavier than \(1.01\)
has hit by then, with age \(\gtrsim N/D\). Also \(t_9\gtrsim k/D\) by
the early no cap estimate and \(B\asymp k\) there.

While a cap is missing, (H.57) gives \(x\le1.5D+C h\). If \(T\) occurs
first, Lemma 12 forces all hits by \(T+\max L_i+C h\) if available.
Until crossing this additional time advances \(x\) by
\(O(D^3/N)=O(h^8)\) at most, strictly inside (H.37). The ordinary limit
is later. Lemma 16 gives \(h_{t_L}\sim N\). For any still missing cap
choose a near maximum row of Lemma 6 outside the timing exceptions at
\(t_L\). By (H.53), \(P_j\lesssim1.5D+C h-x(t_L)=O(h^2)\) and the
rescaling is bounded. \(\square\)

\textbf{Lemma 19 (support after crossing and completion).} The bounds
\(B,L_q\gtrsim W\) hold after crossing on the required labels. Any first
caps still missing at crossing occur strictly within the large extension
or within the time allowed for interval 2 respectively, and all hits
occur by \(t_f\).

\textbf{Proof.} First take the large extension or intermediate interval
2, starting at \(s=t_L\), of allowed length \(V_0=T_+\) or
\(D/h^{5.5}\). In the large range, \(B(s)\lesssim N\) implies
\(b_i(s)\le D^{-4}\) except on \(O(ND^4)\) axes. In the intermediate
range, by (H.59) at \(s-D/h^5\) at most \(O(N+D^3/h^4)=O(k/h^2)\) were
waiting. This time is positive by Lemma 18. All other moments at \(s\)
are \(O(h^5/D)\) by (H.21). On the nonexceptional lines in either case
the hit has occurred and \(V_0 b_i(s)=o(1)\). By (H.21),
\(\int_s^t\mathcal R\lesssim(t-s)\mathcal R(s)\), hence
\(b_i(s)/b_i(t)\lesssim\mathcal R(s)/\mathcal R(t)\) there. On the
exceptions allow the extra factor \(1+V_0\), starting at an intervening
hit if necessary using (H.16),(H.21). The exceptional fraction times
\(\log(1+V_0)\) tends to zero. Since \(\int_s^t n=o(1)\) by (H.21) and
(H.26) in the large range or \(kn\lesssim D\) in the intermediate range,
the log identity preceding (H.24) gives \[
 (\mathcal R(s)/\mathcal R(t))^{\nu/\theta}\asymp B_g(s)/B_g(t)
 \lesssim\mathcal R(s)/\mathcal R(t). \tag{H.63a}
\] Thus the ratio is bounded and every \(b_i(t)\gtrsim b_i(s)/(1+V_0)\).
This proves support by the crossing estimates. The large extension costs
\(\int F=O(K'D T_+(1+T_+)/N)=O(K'h^{-.02})\), and interval 2 costs
\(O(K h^{-3})+o(1)\).

For an uncapped line take the winner in the large range or the row of
Lemma 18 in the intermediate range. The transverse squared lift norm
stays \(\lesssim N\) by (H.42), the sample upper bound at crossing,
forward comparison and the complement estimate. Until cap \(Z^2\) is at
most ten times this and \(a_j b_j\ge.89\). Thus (H.43) and (H.10) give
\[
 (3D^2/y_j^2)'\le-c'D^2/N+(C/W)(3D^2/y_j^2)+o(M^{-90}). \tag{H.63b}
\] Remove the linear term using its bounded integral. In the large range
the initial value is at most \(h^{-.575}\) eventually, so
\(O(Dh^{.525})\) time suffices. Together with \(C_4D\) for hits this
fits inside \(T_+\). In the intermediate range \(O(Nh^2/D^2)=O(D/h^6)\)
suffices, strictly inside interval 2. These times apply simultaneously.

It remains to justify support in interval 3. Put \(H_9=h_{t_9}\) and \[
 W_0=H_9 h^2/D^2+D\le2kh^2/D^2,\qquad H_9/W_0\gtrsim D^2/h^8.              \tag{H.64}
\] From \(t_9\) to \(\min(T,t_L)\) the time is \(O(H_9 h^2/D^2)\) by
(H.57),(H.59). If \(T<t_L\) add \(O(D)\) by Lemma 12. Otherwise include
interval 2. Thus through interval 3 the elapsed time since \(t_9\) is at
most \(C_{17}W_0\) and \(\int_{t_9}^t n\lesssim DW_0/k=o(1)\). Interval
3 costs \(O(Ks_0 h^{10}/D)+o(1)=o(1)\) in (H.38).

For a current endpoint \(t\) in interval 3 work backwards only to
\(t_9\). Write \(r_s=\mathcal R(s)/\mathcal R(t)\),
\(u_s=\int_s^t r_v\,dv\). Then \[
 b_i(s)/b_i(t)\le C(r_s+b_i(s)u_s),\qquad
 b_i(s)/b_i(t)\le 2C r_s\quad\text{if }u_s b_i(t)\le c_{16}               \tag{H.65}
\] for \(c_{16}=1/(2C)\). The first inequality is (H.21) after hit.
Across hit use \(r_{\sigma_i}\lesssim r_s\), \(u_{\sigma_i}\le u_s\) and
comparability of pre-hit moments. Without a hit use \(r_s\gtrsim1\). The
second follows by absorption.

Call moments at \(t\) above \(c_{16}/(2C_{17}M_bW_0)\) large, for fixed
\(M_b\). If fewer than \(\gamma k/h\) are large, on a backwards interval
with \(r_s\le M_b\) use \(u_s\le C_{17}M_bW_0\) and take geometric means
in (H.65). By (H.24)\textquotesingle s log identity, \[
 r_s^{\nu/\theta}\le C r_s(1+C M_b W_0)^{\gamma/h}\le C' r_s . \tag{H.65a}
\] The last constant is independent of fixed \(M_b\) eventually since
\(W_0\le k\) and \(\log k\le h\). Choose \(M_b\) above the implied bound
and extend back to \(t_9\). Every waiter there must now have a large
moment, since otherwise \(b_i(t_9)\lesssim M_b b_i(t)=O(1/W_0)\)
contradicts (H.16). Their square sum is \(\ge.7H_9\). In the alternative
of at least \(\gamma k/h\) large moments use the subset cut for square
sum \(\gtrsim k/h^3\). Thus in both cases, writing \(J\) for the raw
square sum on the large moments, \[
 B,\ L_q,\ J/W_0\gtrsim D^2/h^8,                                          \tag{H.66}
\] by (H.64). Indeed the number of large moments is at least \(H_9\) or
at least \(\gamma k/h\) in the respective cases. In the latter case
\(k/(h^3W_0)\gtrsim D^2/h^5\). This argument used only the error tests
after \(T'\) and so supplies the support needed in Lemmas 10 to 12. By
the upper delay every hit is forced by \(t_f\) since \(s_0/h\to\infty\).
\(\square\)

\textbf{Lemma 20 (mass in interval 3).} In the intermediate range, with
probability \(1-o(1)\), \(M_u+I_{\rm inj}\le e^{-.05s_0}\) on every
available history.

\textbf{Proof.} A sample row is regular if \(|L_q/B-1|\le C/h\)
throughout that history. For fixed \(b_i\in[0,2R]\), the log moment
generating function of \(\sum b_i(q_i^2-1)\) is at most \(C\lambda^2 B\)
for small \(|\lambda|\). At \(\lambda=\pm c'/h\) this gives failure
\(\le2e^{-c'' B/h^2}\) with a suitable positive constant. Throughout,
\(B\gtrsim D^2/h^8\) by the waiting bound, Lemma 19 and (H.66), so
\(B/h^2\gg D\). Mesh all weights at \(k^{-5}\) with log size
\(O(k\log k)\). For any mesh point above half the lower sum, \(k^3\)
failures cost at most \((2m e^{-c B/h^2})^{k^3}\) by independence.
Rounding costs \(O(k^{-4})\) in both sums by Lemma 6. The \(b_i\) are
continuous with bounded speed, so a time mesh of the same spacing on a
history of length at most \(k^2\) costs at most \(2k^7\) points.
Enlarging the tolerance gives fewer than \(k^{11}\) exceptional rows on
the entire history.

Activate a coordinate before or at cutoff at its first \(u_i^2\ge\rho\)
or \(|y_i|\ge k\). Unactivated coordinates at cutoff stay below \(\rho\)
afterwards by Lemma 11. By (H.42) only \(\mathcal J\) can activate, and
scores \(\le.95D\) can do so only in interval 3 since \(D/W=o(\rho)\)
earlier and \(s_0/W=o(\rho)\) throughout.

For a regular row with \(s_0\le s_j\le.95D\) activating at
\(t_j^{\rm act}<\sigma_j\), put \[
 C_j(t)=\int_0^t\alpha_j k\,ds/B,\qquad \mathcal P=3k/y_j^2 . \tag{H.66a}
\] Until activation (H.43) gives \[
 \mathcal P'=-\alpha_j(k/Z^2)6G(u_j)/u_j^2+O(F\mathcal P)+o(k^{-100}). \tag{H.66b}
\] The designated lift modulus is bounded below by (H.44). Regularity
gives \(Z^2\ge(1-o(1))B\), the quotient is \(\le1+C\rho\) and
\(\alpha_j>0\). At activation \(\mathcal P\le Ck/(\rho W)+3/k=o(k/D)\).
Removing the linear error by an integrating factor with \(\int F=o(1)\)
and using (H.29),(H.41) gives \[
 C_j(t_j^{\rm act})\ge3k/(2s_j)-o(k/s_j).                                \tag{H.67}
\] For comparison use the regular rows of Lemma 6 with score in
\([1.01n_j,1.01n_j+1]\) in this column and all others \(\le Ch\). Even
after deletion there are \(\ge\exp(D-1.01n_j-O(h))\). Their other lifts
stay within factor \(1+o(1)\) of initial moduli up to additive
\(e^{-.9A}\) by (H.43), \(h\int dt/W=o(1)\) and the lower estimate.
Complement cost is \(o(B)\) by (H.50) and \(kn\lesssim D\) later.
Deleting the designated square costs \(O(D)=o(B)\). Thus
\(Z_{-j}^2=Z^2-b_jy_j^2=(1+o(1))B\) until cap or hit and cutoff cannot
precede cap there. Before first \(\rho\) in square, \(Z^2\le(1+o(1))B\).
The bound \(6G(u_j)/u_j^2\ge1\) gives
\(\mathcal P'\le-(1-o(1))C_j'+CF\mathcal P+o(k^{-100})\). Multiply by
\(\exp(-C\int F)\) and use \(\mathcal P\ge0\) to obtain \[
 C_j(t)\le3k/(2\cdot1.01n_j)+o(k/n_j). \tag{H.67a}
\] The fixed gap from (H.67), since \(s_j/n_j=1+o(1)\), forces these
comparison rows to reach \(\rho\) by \(t_j^{\rm act}\).

From first \(\rho\) at \(s\) to cap or hit,
\(Z^2\le10Z_{-j}^2\lesssim Z_{-j}^2(s)\) by forward comparison. The
reciprocal \(3/y_j^2\) starts at most \(C/(\rho Z_{-j}^2(s))\) and has
negative term of magnitude \(\gtrsim1/Z_{-j}^2(s)\) by (H.16) and
\(a_j-p_j\ge.9\). Integration gives travel time \(O(1/\rho)\). At cap
mass is at least \(k^{-C}/m\) by (H.46). Put \(t'=\min(t,\sigma_j)\). If
\(t'-t_j^{\rm act}\le C/\rho+CA\) the following bound is immediate since
\(1/\rho+A=o(s_0)\). Otherwise all comparison rows are assigned before
\(t'\) for sufficiently large constants, and (H.47) gives \[
 2R\ge e^{D-1.01n_j-O(h)} k^{-C}e^{-D}
 e^{4\beta a_j(t'-t_j^{\rm act}-C/\rho)-O(h)},\qquad
 4\beta a_j(t'-t_j^{\rm act})\le1.01n_j+O(h+1/\rho).                       \tag{H.68}
\] Use the left limit at a hit. Growth starts at cap, so no assignment
duration is lost.

Apply (H.48) at each row\textquotesingle s own endpoint. Through \(T'\)
the gain is \(O(h+A+1)\) by Lemma 12. In interval 3 squares below
\(\rho\) cost together \(O(D\rho)=o(s_0)\). Each activated coordinate
costs \(O(h)\) after hit by (H.22) and \(O(A)\) in cap before hit and
assignment by (H.45). For remaining pre-hit terms \(H\le.81\beta\) below
cap. Regular middle scores cost at most \(.81(1.01 n_i+O(h+1/\rho))\) by
(H.68), cancelling the weight. All waiting weights here are \(\le1.01\)
by Lemma 18. Above \(.95D\) the cost is at most
\(.81(1.01)(D+s_0)<.87 n_i\) eventually. Thus regular gain is at most
\(.9\sum_{\mathcal J}n_i\), since every tail row has a qualifying entry.
On exceptional rows the sum of fourth powers below cap is at most
\(.9\), giving \(.9(1.01)(D+s_0)+O((D/s_0)(h+A))+o(D)<.92D\).

Multiply by the initial \(k^C e^{-D}\) upper mass and (H.25). Each
regular specification costs \(\exp(-.1\sum n_i+o(s_0))\) with
\(\sum n_i\ge s_0-1\). Sum over \(\exp(O(h^{31}))\) specifications and
add \(k^{C+11}e^{-.08D}\) for exceptions. This gives the claimed budget,
strictly below \(e^{-10A}\), including all simultaneous arrivals.
\(\square\)

\subsection{Uniform sampling and distance estimates}

\textbf{Lemma 21 (comparison on all elapsed histories).} With
probability \(1-o(1)\) the sampled background output differs from the
continuum output by at most \(e^{-D/5}\) on every history satisfying the
deterministic bounds above. This includes the continuation below with
the stated polynomial density and integrated curvature bounds. During
learning the distance and field tests improve strictly whenever the mass
budgets hold, and \(J_0\le M^C e^{-6A}\).

\textbf{Proof.} On segments at relative distance at most \(M^{-10}\)
from retained background rows, an upper Hessian bound for
\(-|z|^2\mathcal H(\widehat z)\) is \[
 G_0=C(|l|+\max_i(d_i)_-+\max_i(Z_i)_++F),\qquad \int G_0\lesssim\log M .    \tag{H.69}
\] Indeed the quadratic part is exact and the complement quadratic
favourable. For higher teacher terms in the radial and tangential blocks
use \(H''(x)=O(x^2)\) near zero and
\(\sum u_i^4, |(H'(u_i))_i|\lesssim Q_b\) with the square bounds of
Lemma 10 enlarged by a constant. For \(V\) drop the nonpositive
projected ambient Hessian of \(-V\) and use (H.40) for values and
gradients, as in Appendix B (B.8) to (B.9). The integral follows from
(H.22). The additional positive \(Z_i\) term will be used on assigned
rows.

For each cut list consider deterministic forcing histories of
nonnegative line masses starting at zero up to \(2k^{100}\) with
polynomially bounded total variation, density between \(M^{-C}\) and
\(M^C\), transported mass \(O(k)\) and the preceding curvature integral,
allowing the global bound of Lemma 22 at the end. Include every
endpoint. Our paths have this variation by (H.14) and the injection
budget. Speeds are polynomial in \(M\) by the kernel bounds. For a fixed
history and endpoint use the bounded differences argument of Lemma 7,
with zero contributions on exclusions and the actual Gaussian labels. At
tolerance \(e^{-D/5}/4\) the negative log failure bound is at least
\(e^{.6D}/M^C\).

For two such histories on the same list, let \(J_F\) be their continuum
row distance in label \(L^2\), and \(v=\int\sum|\Delta p_i|\) on the
common time interval. The square calculation of (H.32) gives \[
 (J_F^2)'/2\le G_0 J_F^2+C(\sqrt k J_F^3+J_F^4)+C\sqrt k J_F\sum|\Delta p_i| . \tag{H.69a}
\] Here the background output remainder is
\(\le C(k^{1/4}J_F^{3/2}+J_F^2)\) by Appendix A (A.16), and the external
line output pairs separately with the linearized output of norm
\(\le C\sqrt k J_F\). Stop at \(J_F=M^{-110}\) or individual relative
error \(M^{-110}\). After division by the norm, regularizing at zero,
the nonlinear coefficient has negligible integral even through
\(2k^{100}\). Thus \(J_F\le M^C v\). Individual absolute error has upper
derivative at most \(G_0\) times itself plus
\(M^C(J_F+\sum|\Delta p_i|)\) by the field derivative bound. The lower
density bound gives relative error \(\le M^C v\).

Mesh endpoints, times and forcing values at \(\Delta_F=e^{-.3D}\) and
choose a deterministic representative from each occupied cell. On full
time cells the integrated difference from the step approximation costs
at most spacing times total variation plus \(O(kt\Delta_F)\) from
rounding. A partial cell costs \(M^C\Delta_F\) by bounded forces and
speeds. Thus \(v\le M^C\Delta_F\) improves the interpolation stops and
both mean and empirical outputs change by \(M^C\Delta_F=o(e^{-D/5})\).
The log number of choices is at most \(M^C e^{.3D}\) plus the log list
count in Lemma 8, which together are \(o(e^{.6D}/M^C)\) for large fixed
\(P\). This union applies to histories selected by the sample or by
arbitrary perturbations.

For actual rows the field discrepancy is at most
\(C(\sqrt k J_0+M_u+e^{-D/5})\) by the row derivative bound. Here the
sampled background mass is \(O(k)\) by taking the Gaussian mean of the
sampled output estimate, and the assigned mass is \(\sum p_i=O(k)\).
Hence the distance and omitted mass tests also give actual mass
\(O(k)\). On an assigned row with chosen signed teacher \(e_j^\pm\)
write \(e=e_j^\pm\) and differentiate \(r|u-e|^2/2\). Per \(r|u-e|^2\)
the reference radial term and an upper bound on the angular term are
respectively \[
 l-d_j+\delta(a_j-p_j),\qquad d_j+\max_i(d_i)_--b_0(a_j-p_j),              \tag{H.70}
\] up to \(O(F+M e^{-A/2})\). The quadratic tangent term subtracts the
transverse coefficient from the pole coefficient. The transverse higher
teacher derivatives vanish at zero and \(H'(1)=b_0\). Drop the
favourable ambient Hessian of \(-V\) and bound its scalar part by
(H.40). The Lipschitz Hessian in Appendix A (A.4) gives error
\(O(k|u-e|)\) after division. Both the sum and the angular term alone
are bounded above by \(C(G_0+M e^{-A/2})\), because
\(d_j-b_0(a_j-p_j)=Z_j+(\delta-b_0)(a_j-p_j)\) and
\((p_j-a_j)_+\le(Z_j)_+/g\).

Let \(D_1\) be the sum of the background output differential at actual
rows applied to their differences and the assigned angular derivatives
\(rD\psi_u[P_{u^\perp}(u-e)]\), with orthogonal tangent projection. The
latter differ from \(r(\psi_u-\psi_e)\) by \(O(r|u-e|^{3/2})\) in norm
by Appendix A (A.16), removing the radial part of order \(r|u-e|^2\).
Thus the pairing with negative output discrepancy is bounded above by \[
 -\|D_1\|^2+C\|D_1\|(k^{1/4}J_0^{3/2}+J_0^2+M_u+e^{-D/5}). \tag{H.70a}
\] Use Hölder and the background remainder as in (H.32). The radial
discrepancy costs at most the field error times \(CJ_0^2\). The
additional force (H.6), normalized as in Appendix F (F.45), costs on
assigned rows \(Ce^{-30A}r(|u-e|^2+|u-e|)\) and in total
\(Ce^{-30A}(\sqrt k J_0+J_0^2)\). Complete the output square and apply
Young\textquotesingle s inequality to this last source with coefficient
\((2k^{100})^{-1}\). We obtain \[
 (J_0^2)'\le C(G_0+M e^{-A/2}+k^{-100})J_0^2+
 C(e^{-2D/5}+M_u^2+\sqrt k J_0^3+J_0^4+M^C e^{-60A}).                       \tag{H.71}
\] Each assignment adds at most \(e^{-2A}\) times its mass to \(J_0^2\).
Initial error is \(\le e^{-12A}\) by Lemma 7 for \(12\alpha<.4\eta\) and
large \(d\). Total jump cost is \(\le e^{-12A}\). The nonlinear
coefficients integrate to \(o(1)\) at the provisional stops. Hence
\(J_0\le M^C e^{-6A}\) and field error \(\le e^{-5A}\). Integrate the
angular bound alone from chord \(e^{-A}\) with this forcing to obtain
chord \(\le M^C e^{-A}<e^{-A/2}\). For individual background errors
first multiply rows by \(\sqrt m\) and use the absolute comparison as
for \(J_F\). Polynomial bounds on the whole reference radius give
relative error \(\le M^C(e^{-12A}+e^{-5A})\). This also keeps sampled
background directions outside caps. No componentwise lower bound on real
coordinates is required. \(\square\)

\subsection{Autonomous evolution and entry}

\textbf{Lemma 22 (final decay).} At \(t_f\) cease assignment and evolve
the reference autonomously with exact pole rates. After another
\(k^{100}\) time units the actual normalized residual norm is
\(O(k^{-99})\), also under (H.6).

\textbf{Proof.} Use elapsed time \(s=t-t_f\) and \[
 Q_+=\begin{cases}D(1+T_+)/N&\text{large},\\ s_0 h^{10}/D^2&\text{intermediate},\end{cases}
 \qquad F_+(s)=K_+ Q_+/(1+.001s). \tag{H.71a}
\] Impose the rate tests with \(F_+\), (H.15) and the total integral
allowance, now with no injections. At the switch the previous envelope
is \(O(Q_+)\), and \(Q_+\log k=o(1)\) so the additional integral is
negligible. The last part of Lemma 16 still proves small \(m_b\) and
improves (H.15). With \(\varrho(s)=\mathcal R(t_f+s)/\mathcal R(t_f)\)
and \(u_+(s)=\int_0^s\varrho\), (H.21) gives \[
 b_i\asymp\frac{\varrho}{1/b_i(t_f)+u_+},\qquad
 c_o\lesssim\frac{\varrho^{1/\theta}}{1+\int_0^s\varrho^{1/\theta}}
 \lesssim\frac{\varrho}{1+u_+}. \tag{H.71b}
\] The first bound for \(c_o\) follows by integrating (H.14). For the
second,
\(\int_0^s\varrho^{1/\theta}\gtrsim\varrho(s)^{1/\theta-1}u_+(s)\) since
\(\varrho(v)\gtrsim\varrho(s)\) for \(v\le s\), and
\(\varrho(s)\lesssim1\). Consequently
\(\max b_i+n+c_o\lesssim(1+s)^{-1}\) by (H.21),(H.24). All poles have
hit, so \(m_b\lesssim(1+s)^{-1}\). Convolve (H.20) successively and then
(H.17) on each line to get \[
 |l|+\max|d_i|+\max|a_i-p_i|+\max b_i+n+c_o\lesssim(1+s)^{-1}.                \tag{H.72}
\] Indeed \(F_+\le C/(1+s)\) independently of fixed \(K_+\) eventually,
and convolution with \(\lambda e^{-\lambda s}\) for \(\lambda\ge1\)
preserves this bound by splitting at \(s/2\).

The coordinate comparisons (H.40) continue by subtraction under the rate
tests. In the large range each index waiting at \(t_L\) has
\(1/b_i(t_f)\lesssim1+T_+\) by Lemma 19. Their raw square sum is
\(\gtrsim N\). Hence the squared norm is at least a constant times
\(N\varrho/(1+T_++u_+)\) and any single square at most
\(CD\varrho/(1+u_+)\). In the intermediate range take the set in (H.66)
at \(t_f\). It gives norm squared \(\gtrsim J\varrho/(W_0+u_+)\) and
each teacher numerator is \(\lesssim s_0\varrho/(1+u_+)\). For the
complement also \(c_o\lesssim(k/d)\varrho\) by the log upper rate since
\(\varrho\) is bounded, so its ratio to \(\varrho/(1+u_+)\) is
\(O(k^{101}/d)\), negligible even with \(4D\) for a raw square. Thus all
direction squares are \(\lesssim Q_+\). By (H.13),(H.72) the paired
costs are \(O(Q_+/(1+s))+Ck e^{-c'/Q_+}\). In (H.12) the teacher
coefficients are \(O(1/(1+s))\) multiplying individual squares or the
fourth sum. These estimates also control the averages and \(-2V(e_i)\).
Since \(1/Q_+\gg D\), this strictly improves \(F_+\) for large \(K_+\).

Globally the absolute potential and the upper row Hessian of the
negative potential are \(O(1/(1+s))\). For the higher teacher Hessian
use a unit tangent \(\xi\) and \(\xi_i^2\le1-u_i^2\) at the at most four
coordinates with \(|u_i|>1/2\) to control \(H''\). On the rest sum
\(C\xi_i^2\). Values and gradients use (H.10) and the maximum
coefficient in (H.72). Drop the nonpositive projected ambient Hessian of
\(-V\) and use covariance Cauchy-Schwarz and \(|H'(x)|\le C|x|\) for its
value and gradient, costing \(C(\max b_i+c_o)\). Split segments through
zero there. These bounds integrate to \(O(\log k)\), preserving
polynomial masses and supplying the curvature for Lemma 21.

Split each reference pole among its assigned rows in the proportions at
\(t_f\) and evolve their radii on the line. Stop Frobenius distance and
omitted real mass at \(e^{-A}\) each. The field discrepancy bound in
Lemma 21 has negligible integral over \(k^{100}\) under these stops,
hence omitted mass stays \(\le M^C e^{-10A}\) by (H.8) and the potential
integral. Now every retained comparison row follows the reference field.
Apply (H.32) with the global curvature, the forcing estimate of (H.71)
and no jumps to get \[
 J_0^2\le M^C\left[J_0(t_f)^2+k^{100}(e^{-2D/5}+M^C e^{-20A})\right]. \tag{H.72a}
\] The nonlinear coefficients integrate to \(o(1)\) since
\(k^{100}(\sqrt k e^{-A}+e^{-2A})=o(1)\). Both stops improve. At
\(s=k^{100}\) the normalized reference residual is bounded by
\(C(\sum|a_i-p_i|+B+kn)=O(k^{-99})\) by (H.72). Sampling and distance
add \(o(k^{-100})\). \(\square\)

\paragraph{Closure on the elapsed history}

The Gaussian events and the deterministic path sampling event are
simultaneous. At reset (H.26) and the cuts initialize (H.15),(H.16),
(H.39) and the moment tests. Indeed \(b_i=a_i+o(1)\) and the teacher
square sums are bounded below by a fixed fraction of \(k\). The tail
count times maximum reset mass divided by \(m\) bounds omitted mass.
Lemma 7 and sampling at time zero initialize the distance and field
bounds. Lemma 10 at zero uses (H.29) directly. In the intermediate range
\(s_0<\eta D\) eventually, so every sample exclusion is counted by
(H.25). In the large range use the fraction from Lemma 7. The order and
subset cuts remove no further samples.

On a continuous interval up to a first contact, use (H.15) provisionally
for Lemmas 4 and 5. The lower support test gives Lemma 10, and (H.39)
gives Lemmas 11 and 12. Lemmas 13 to 15 improve the local limits before
using the waiting enclosure. Lemma 16 then improves support, integrated
error and (H.15). Apply the early large estimates first and the frozen
calculation only from \(t_1\). Lemmas 17 and 18 exclude the clock limits
if reached. After crossing first use the last part of Lemma 16 and
(H.21) under the provisional rate tests. Up to the last missing cap use
(H.63a) for support, also throughout the large extension. In interval 3
use (H.64) to (H.66) on the current history. These support arguments
require no improvement of the current rate tests. At each switch use the
entering support bound to initialize the new envelope by Lemma 10. Now
Lemmas 12 and 20 supply both budgets, and Lemma 21 improves all distance
tests. Each time bound on a missing event is used only up to the
available endpoint. Continuous contact is therefore impossible.

At a proposed assignment first charge all incoming real masses at their
continuous left values by the budget proof, treating a hit at that
instant as still waiting from the left. Add the entire increment to the
poles, its negative double to \(l\) and at most \(e^{-2A}\) times the
increment to the squared distance. The background moments and lift
factors are continuous. Equations (H.16) to (H.23) include these jumps.
The provisional small faces have strict slack on the left and the total
jump is exponentially small. The bound on the effective pole error uses
the continuous field and chord bounds with a fixed allowance
\(e^{-30A}\) for the measurable force. There is no first contact test on
the force itself. The field and pole rate bounds on the right follow
from the same estimates with the new reference and assigned angles.
Apply the observed count estimates on both sides at the same clock,
including (H.58) for new hits. Thus no simultaneous jump can skip the
crossing estimates. There are finitely many assignments. Each switch
uses the preceding conclusions first, with \(W_*\) keeping any earlier
smaller scale in the intermediate range. The last switch has no new
assignments. Lemma 22 closes its tests by the same continuous argument.
This proves entry for all the indicated perturbations on one event.

\subsection{Original variables, population pairs and sample training}

\textbf{Lemma 23 (entry and stability).} Conclusions 1 and 2 and the
perturbation assertion of Theorem 1 hold.

\textbf{Proof.} Return to original units. The start, clock and
completion times and Lemma 22 give entry by \(O(\log d+k^{100})\) with
\(L=O(k^{-198})\) by (H.8) and the loss scaling. Since \(k\to\infty\)
this is below \(2^{-584}k^{-110}\) and below half any fixed positive
basin level. Take \(\kappa\ge\max(1,c_+,1/c_-)\). For \(g=F_\Theta-F_*\)
and \(0<\|g\|_2\) sufficiently small, Appendix G (G.1) gives a parameter
direction \(\Delta\) with \(\|g-DF_\Theta[\Delta]\|_2\le.8\|g\|_2\) and
\(\|\Delta\|^2\le C\sqrt k\|g\|_2\). Pair with \(g\) to obtain fixed
\(c_{\rm basin},c'>0\) such that \[
 \|\nabla L\|\ge c' k^{-1/4}L^{3/4}\qquad (L\le c_{\rm basin}).              \tag{H.73}
\] For ordinary flow the field is locally Lipschitz by the kernel
regularity in (H.8) or the estimate in Lemma 24 below. The residual mean
gives \(|S_{\rm orig}-\sum\omega_i|\le C\sqrt L\) for
\(S_{\rm orig}=\sum|z_i|^2\), hence bounded parameters and global
existence by descent. On entering (H.73),
\((L^{-1/2})'\ge(c')^2 k^{-1/2}/2\) while positive, and
\(-(L^{1/4})'\ge c' k^{-1/4}\|\dot\Theta\|/4\). Thus loss tends to zero
and remaining length is at most \(4 k^{1/4}L^{1/4}/c'\) at entry. Zero
loss is stationary. Parameters converge and the limiting functions agree
everywhere by continuity and Gaussian full support.

For (H.5), the odd residual is the linear form with vector
\(b-b_*+(\sum_i|z_i|z_i-\sum_j\omega_j e_j)/2\). It vanishes on the
indicated paired subspace with fixed initial \(b\). The even residual is
half the absolute residual for rows \(y_i=\sqrt2 z_i\), \(i\le m\).
Parity kills the linear gradient. Differentiating a single row holding
its partner fixed gives \(\nabla_{y_i}L_{\rm abs}/(4\sqrt2)\) because
the derivative of the absolute row feature is homogeneous of degree one
and the even part contributes a factor \(1/2\) in both derivative and
residual. The partner gradient is opposite. Local uniqueness follows
from the absolute field and the locally Lipschitz derivative of
\(z\mapsto |z|z\). Thus pairing persists,
\(\dot y_i=-\nabla_{y_i}L_{\rm abs}/4\) and
\(L_{\rm ReLU}=L_{\rm abs}/4\). This proves the claimed population
statement.

For (H.6) take \(T_{\rm hor}>\max(101,3(1+q_{\rm acc})/2+1)\) and choose
\(H_{\rm err}\) large enough for Lemma 7, (H.43),(H.71) and
\(2H_{\rm err}>T_{\rm hor}+5\). The fixed change of units modifies
relative error by a fixed factor only. On the initialization event
\(S_{\rm orig}(0)\le2B_0d\) by concentration and \(L(0)=O(d^2)\). Along
(H.6) \[
 \dot L\le-\|\nabla L\|^2/2+d^{-2H_{\rm err}}S_{\rm orig}/2 .                 \tag{H.74}
\] Stopping at \(L(0)+1\) gives \(S_{\rm orig}=O(d)\) by the mean bound,
excluding contact since the integrated increase is
\(O(d^{T_{\rm hor}+1-2H_{\rm err}})\). Positive initial row lengths
remain positive by the bounded relative velocity on this ball. This
argument also applies on any prefix. The preceding entry proof therefore
applies. On \(d^{-q_{\rm acc}}/2\le L\le c_{\rm basin}\) even the weaker
factor \(k^{-3/4}\) in (H.73) beats twice the force for
\(H_{\rm err}>2+3(1+q_{\rm acc})/4\). Thus descent across this strip
takes at most \(O(d^{3(1+q_{\rm acc})/2})\) by (H.74), and strict
decrease there precludes upward excursions. This gives the entire last
unit. \(\square\)

\textbf{Lemma 24 (empirical transfer).} The empirical assertion of
Theorem 1 holds with a single input event for all the indicated
prefixes.

\textbf{Proof.} The independent slope inclusion has locally bounded
compact convex values and is upper semicontinuous by closed slope
graphs, affinity in slopes and the vanishing derivative of a zero row.
The smaller inclusion has these properties because gradients on the
finitely many open cells of the observation hyperplanes extend
continuously to their closures. At a differentiability point on a face
all incident limits agree by directional derivatives into the cells.
Zero observations contribute zero. For either inclusion take Euler
polygons on a ball with common local speed bound. A subsequence
converges uniformly on a common short interval. Near each limit point
all velocities belong to the convex enlargement of its velocity set by
any prescribed positive closed ball, by upper semicontinuity. Passing to
short difference quotients and then differentiating gives a solution.
Preactivations have derivative zero almost everywhere on their zero
sets, so the path derivative of \(L_n\) pairs with every allowed
gradient there as well. Hence \(\dot L_n=-\|\dot\Theta\|^2\) almost
everywhere, and length up to time \(t\) is at most \(\sqrt{t L_n(0)}\).
The bound on the integral of squared speed gives a limit at every finite
terminal time and global continuation.

For a fixed \(K_s>H_{\rm err}+10\) we prove on one event accuracy
\(d^{-K_s}\) for all empirical averages of \[
 |a\cdot X|(w\cdot X)\,s(v\cdot X)                                       \tag{H.75}
\] with unit \(a,v,w\) and \(s\) the sign, allowing arbitrary slopes at
zero, or the constant one. Use \(n_0=\lceil d^{2K_s+16}\rceil\).
Truncate at \(|X|\le d\). For \(U=|X|^2{\bf1}_{|X|>d}\) the first two
moments are at most \(e^{-c d^2}\) by the chi-square exponential moment.
On prefixes up to \(2^{j+1}n_0\) apply the maximal second moment
inequality to centred tail sums at threshold \(2^j n_0 d^{-K_s-4}\). It
follows by stopping at first absolute crossing and using independence of
the remaining centred increments in the terminal square. Summed over
\(j\ge0\) the failure is at most \(4d^{2K_s+8}\mathbb E U^2/n_0\).

Mesh each sphere to \(\varepsilon=d^{-2K_s-12}\) with at most
\((1+2/\varepsilon)^d\) points by packing. On the truncated ball
replacement costs
\(C\varepsilon d^2+2d^2{\bf1}_{|v_{\rm net}\cdot X|\le d\varepsilon}\).
The band has probability \(O(d\varepsilon)\) and includes arbitrary zero
slopes. Fix a slope for net tests. The bounded variable exponential
inequality for products bounded by \(d^2\) and band indicators at
tolerance \(d^{-K_s-4}\) gives total failure \[
 C(1+2/\varepsilon)^{3d}\sum_{n\ge n_0}\exp(-c n d^{-2K_s-12})=o(1). \tag{H.75a}
\] The band, mesh and tail errors are \(o(d^{-K_s})\). For a row
\(z=|z|u\) its derivative along unit \(w\) is
\(|z|[(u\cdot w)|u\cdot X|+(w\cdot X)s(u\cdot X)]\). The first product
is included by taking \(w=v=u\) in (H.75). Expand the residual with
absolute coefficient sum \(\le S_{\rm orig}+c_+k\). Thus on
\(S_{\rm orig}\le d^4\) the gradient error per row is
\(\le2|z_i|(S_{\rm orig}+c_+k)d^{-K_s}\le d^{-H_{\rm err}-2}|z_i|\).
This is uniform in configurations, observations at zero and choices of
slopes.

On this ball write \(g=\nabla L\) and \(J=\|\Theta-\widetilde\Theta\|\).
There is a fixed \(p\) such that \[
 |g_i|\le d^p |z_i|,\qquad
 |g_i-\widetilde g_i|\le d^p(|z_i-\widetilde z_i|+|\widetilde z_i|J).       \tag{H.76}
\] Indeed residuals are bounded by \((S_{\rm orig}+c_+ k)|X|\) and their
differences by \(C d^2 J|X|\) by Cauchy-Schwarz. Derivative differences
cost \(C|X|\) times row distance plus \(C|X|\) times the smaller length
on sign disagreement, since smaller length times chord is at most row
distance. For nonzero rows disagreement has probability angle divided by
\(\pi\), independent of radius, and angle is at most \(\pi/2\) times
chord. Integrating with \(\mathbb E|X|^2=d\) proves (H.76) including
zero rows by continuity. Increase \(p\) for whole array and relative
speed bounds including the empirical errors.

For flows, (H.74) excludes exit from \(S_{\rm orig}\le d^4\) by (H.6).
For descent take \(C_{\rm emp}>\max(2K_s+16,2p+H_{\rm err}+4)\) and
interpolate each step linearly. Up to exit the displacements from the
grid point are at most \(d^{p-C_{\rm emp}}\) for the array and that
times the starting length per row. Lengths stay within a factor two of
their grid values. By (H.76) this adds \(O(d^{2p-C_{\rm emp}})\)
relative error, giving (H.6) along each segment. Again exit is excluded.
Interpolate through the first grid point at or beyond the horizon. The
time \(d^{-C_{\rm emp}}\lfloor d^{C_{\rm emp}+T_{\rm hor}}\rfloor\)
misses the horizon by less than \(d^{-C_{\rm emp}}\le1\). Apply Lemma 23
and intersect the initialization and input events. This proves all
prefix and all run quantifiers. \(\square\)

\subsection{Order of constants}

All choices below are fixed before taking \(d\) large. In particular the
width does not depend on the requested accuracy.

\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.0800}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2800}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.6400}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Order
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Constants
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Choice and dependence
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & Fixed data, \(\iota,\epsilon\) & Take \(0<\iota\le1\). Derive
(H.18),(H.19) with \(\epsilon\le.005\) and integral allowance one.
Decrease \(\epsilon\) for absorption, then fix (H.21) to (H.23). \\
2 & Gaussian constants, \(\gamma,\varepsilon_0,C_b\) & Choose the norm
and subset constants, \(0<\gamma<.1\) and the deletion fraction. Choose
\(C_b\) by (H.30). The start is uniform for each later fixed \(\eta\)
once \(P\) absorbs its tail costs. \\
3 & \(C_0,C_9,c_3\) & Use the raw maximum bounds in (H.37), then (H.27)
with \(t_b\le C_bD\) and the bottom band for \(C_9\). Take \(c_3\)
strictly below \(.89(.7)/(2R)\) using the leading upper bound in Lemma
16. \\
4 & \(C_{17},c_{16},M_b\) & Use (H.57), the leading delay \(D/(4\beta)\)
with \(o(D)\) slack in the intermediate range and (H.64). The upper
bound for \(B/h_t\) needs only (H.16) and vanishing shell fractions.
Choose \(c_{16}\) by (H.65) and then \(M_b\). \\
5 & \(K,K_2,\eta,K',K_+\) & Choose \(K,K_2\) large by (H.40) using the
fixed integral allowance, then \(\eta<.05\) small for cost below
\(\iota/2\) in interval 1 eventually. Choose \(K'\) and \(K_+\) for
strict rate slack at the switches. Later integrals are \(o(1)\). \\
6 & \(L_{\rm cut},C_4,\alpha\) and comparison constants & Fix the
polynomial bounds, then the cutoff exponent, cap contraction, delay,
enclosure and comparison constants. Take \(C_4\) with slack in (H.47)
for large \(P\). Take \(\alpha\) small for the large mass budget and
\(12\alpha<.4\eta\). The leading bound (H.57) uses only near maximum
scores and vanishing timing error. \\
7 & \(P\) & Fix the polynomial interpolation and precision exponents
first. Increase \(P\) so all Gaussian unions hold, all required
\(d^C e^{-cA}\) in the large range beat the specified inverse powers,
and the mesh union in Lemma 21 holds. In the intermediate range
\(A=h^{166}\) dominates \(\log M\) and the interpolation powers use
\(M=k\). \\
8 & \(T_{\rm hor},H_{\rm err},K_s,p,C_{\rm emp}\) & Use Lemma 23 after
fixing \(q_{\rm acc}\), then the sampling precision, polynomial speeds
and step bound of Lemma 24. \\
\end{longtable}
\endgroup

This completes the proof of Theorem 1.

\section{Every list of weights, \texorpdfstring{$k\ge(\log m)^{2.99}$}{k >= (log m)\string^2.99}}\label{app:I}
\subsection{Statement and outline}

Fix \(B_0\ge1\), \(0<c_-\le c_+<\infty\) and a ratio bound \(R\ge1\).
Fix an orthonormal frame \((e_i)_{i=1}^k\) in \(\mathbb R^d\), weights
\(\omega_i\in[c_-,c_+]\) and a scale \(d^{-B_0}\le S_0\le B_0d\). Put \[
 a_*=\min_i\omega_i,\qquad a_i=\omega_i/a_*\le R,\qquad
 m=\lceil d^P\rceil,\quad D=\log m,\quad H=\log k,\qquad D^{2.99}\le k\le d. \tag{I.1}
\] One can always take \(R=c_+/c_-\). All logarithms are natural. For a
standard Gaussian input \(X\) use the loss
\(L=\tfrac12\mathbb E(F(X)-F_*(X))^2\) and the negative Euclidean
gradient flow in all student parameters. Draw independent
\(y_j^0\sim N(0,S_0 I_d/(md))\), \(1\le j\le m\).

\textbf{Theorem 1.} For every sufficiently large fixed \(P\) depending
only on the fixed bounds, the following conclusions hold with
probability \(1-o(1)\) as \(d\to\infty\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For \[
   F(X)=\sum_{j=1}^m |z_j|\,|z_j^TX|,\quad
   F_*(X)=\sum_{i=1}^k\omega_i |e_i^TX|,\quad z_j(0)=y_j^0, \tag{I.2}
  \] the loss reaches \(2^{-584}k^{-110}\) or less by time
  \(O(\log d+k^{100})\). The parameters converge to an exact fit.
\item
  Write \(v_\pm=\max(\pm v,0)\). For any \(b_*\in\mathbb R^d\) take \[
   \begin{aligned}
   F(X)&=b^TX+\sum_{j=1}^{2m}|z_j|(z_j^TX)_+,&
   F_*(X)&=b_*^TX+\sum_i\omega_i(e_i^TX)_+,\\
   z_j(0)&=-z_{m+j}(0)=y_j^0/\sqrt2\quad(j\le m),&
   b(0)&=b_*+\tfrac12\sum_i\omega_i e_i .
   \end{aligned} \tag{I.3}
  \] The same conclusion holds with one quarter of the loss level and
  four times the time.
\end{enumerate}

The failure bound is uniform over deterministic data fixed before
sampling. The event may depend on the frame and list. There is no
restriction on spacing or multiplicities. Smaller ranks for unequal
weights, growing ratios and general ReLU starts are outside the
statement. This text concerns the population loss.

\textbf{Outline.} A symmetric Gaussian population represents rows still
spread over many directions. Very close to a line we represent a row by
its mass on that line. We time the first entries by inverse squares. At
a prescribed count of lines still waiting we change the restrictions on
the Gaussian population. A lower bound on its total mass allows this
change even if the remaining lines have widely separated dates. Many
rows on each line give upper bounds on waiting times. For the few rows
whose weighted square sums may be small we need more. We estimate the
dates when lines receive substantial mass, including growth from scores
below the maximum. Integrating over the ages of learned lines then gives
a one-sided reciprocal estimate on every row. This bounds the mass spent
on assignments until the last hit. An autonomous comparison finishes the
proof.

Constants in \(O,\lesssim,\asymp\) are uniform in the list and may
depend on fixed bounds and earlier choices. Counts given by powers are
rounded upwards unless specified otherwise. Estimates with time limits
are on the elapsed history, including both limits at a jump. A deadline
means that continued waiting through that date is impossible if the date
is available.

\subsection{Field, moments and the total background}

Use time \(2a_*t_{\rm orig}/\pi\) and divide rows by \(\sqrt{a_*}\). In
these units write \(r_z=|z|^2\), \(u=\widehat z=z/|z|\),
\(\psi_u=|u^TX|/\sqrt{2/\pi}\). Use the Gaussian \(L^2\) norm for
outputs and the Frobenius norm for row arrays. The normalized residual
is the student sum of \(r_z\psi_u\) minus \(\sum a_i\psi_{e_i}\). Its
inner product with \(\psi_u\) is the potential \(\mathcal H(u)\). By
Appendix A (A.1) to (A.4), \[
 \langle\psi_u,\psi_w\rangle=1+J(u\cdot w),\quad
 J(v)=\sqrt{1-v^2}+v\arcsin v-1,\qquad
 u'=-\nabla_s\mathcal H,\quad (\log r_z)'=-4\mathcal H. \tag{I.4}
\] Here \(\nabla_s\) is the spherical gradient. Write \[
\begin{gathered}
 J_4(v)=J(v)-v^2/2,\quad G(v)=J_4'(v)/v,\quad b_0=\pi/2-1,\\
 \beta=J_4(1),\quad\delta=2\beta,\quad g=1+\delta,\quad\theta=\delta/g .
\end{gathered}\tag{I.4a}
\] Quotients use continuous values at zero. By Appendix H (H.10),
\(0\le J_4(v)\le\beta v^4\) and \(v^2/6\le G(v)\le b_0v^2\), with
\(G(v)=v^2/6+O(v^4)\).

Complete the frame to an orthonormal basis. The reference student
consists of a background mass measure \(\mu\) on directions, invariant
under separate coordinate reflections and permutations off the span, and
masses \(p_i\) on the teacher lines, called poles. Transport the
background by (I.4) in the reference field. Use the same symbol
\(\mathcal H\) for that field when discussing the reference. Put \[
\begin{gathered}
 b_i=\int w_i^2\,d\mu\quad(i\le k),\qquad c_o=\int w_j^2\,d\mu\quad(j>k),\quad
 kn_o=(d-k)c_o,\quad B=\sum_i b_i,\\
 X_i=b_i+p_i,\quad d_i=X_i-a_i,\quad S=\sum_i X_i+kn_o,\\
 l=2(\sum_i a_i-S),\quad Z_i=b_i+gp_i-ga_i,\quad \alpha_i=(a_i-p_i)b_i .
 \end{gathered}\tag{I.5}
\] Unqualified sums run over teachers. Omit the complement \(o\) and set
\(n_o=c_o=0\) at full rank. Write \(V(u)=\int J_4(u\cdot w)d\mu(w)\),
\(V_i=\partial_i V\). Thus \[
 \begin{aligned}
 \mathcal H(u)&=-l/2+\tfrac12\sum_i d_i u_i^2+c_o|u_o|^2/2-\sum_i(a_i-p_i)J_4(u_i)+V(u),\\
 C(u)&=\sum_i(a_i-p_i)(2J_4(u_i)-u_iJ_4'(u_i))-2V+u\cdot\nabla V,\\
 R_i(u)&=(a_i-p_i)G(u_i)-V_i/u_i+C(u),\qquad
 (\log|z_i|)'=l-d_i+R_i(u).
 \end{aligned} \tag{I.6}
\] Here \(z_i\) denotes a coordinate of a single row. Off the span omit
the teacher term and use \(c_o\) for \(d_i\). Use the multiplicative
equation at zeros. These are Appendix H (H.11) to (H.13), which use only
symmetry. Denote the \(z_i^2\) weighted averages of \(R_i\) by \(f_i\)
or \(f_o\). Write \(f_i^p\) for the pole rate error in \[
 b_i'=2b_i(l-d_i+f_i),\quad c_o'=2c_o(l-c_o+f_o),\quad
 p_i'=2p_i(l-Z_i+f_i^p). \tag{I.7}
\] For an exact pole \(f_i^p=-2V(e_i)\). A hit is the first time
\(\sigma_i\) with \(p_i\ge.1\), with value infinity if missing. Let
\(U(t)=\{i:\sigma_i>t\}\) and \(h_t=|U(t)|\). A line waits until hit and
is learned thereafter.

\textbf{Lemma 2 (moment estimates with deletions).} Start at time zero
with positive background moments, no poles and
\(\omega_0=|l(0)|+\max_i|d_i(0)|+n_o(0)+c_o(0)=o(1)\). Allow positive
pole injections of total mass \(o(1)\) and background deletions of total
mass \(o(1)\) with cumulative absolute log losses \(o(1)\) uniformly per
moment. Through \(2k^{100}\) assume the errors in (I.7) are bounded by
\(F=o(1)\) with \(\int F\le1\), and provisionally
\(|l|,n_o+c_o\le\epsilon\) for a sufficiently small fixed \(\epsilon\).
Then \(\int l_+\lesssim1\), \(n_o+c_o=o(1)\), hits persist and \[
 d_i\ge-.01,\quad d_i-\delta p_i\le.01,\quad X_i<1.18a_i,\quad
 b_i\le a_i+.01,\qquad b_i\ge.89\quad\text{while waiting}. \tag{I.8}
\] Waiting poles grow at log rate at least \(.1\) when positive and have
waiting integral at most one. If \(m_b=k^{-1}\sum p_i b_i=o(1)\)
uniformly, then \(\sup|l|=o(1)\). Put
\(\mathcal R(t)=\exp(2\theta\int_0^t l)\), \(B_g=(\prod b_i)^{1/k}\),
\(\nu=1+1/(2k)\). For \(v\le t\), \[
 \begin{gathered}
 \mathcal R(t)\lesssim\mathcal R(v),\quad b_i(t)\lesssim b_i(v),\quad n_o+c_o\lesssim(1+t)^{-1},\\
 b_i(t)\asymp\frac{\mathcal R(t)}
 {\mathcal R(v)/b_i(v)+\int_v^t\mathcal R}\lesssim(1+t-v)^{-1}\quad(v\ge\sigma_i),\\
 (\log B_g)'=2(\nu l+n_o)+O(F),\qquad
 \int\max_i(Z_i)_+\lesssim1,\\
 \int(|l|+\max_i(d_i)_-)+\int_{\sigma_j}^t|a_j-p_j|+
 \int|\alpha_j-a_j^2{\bf1}_{v<\sigma_j}|\,dv\lesssim1+H .
 \end{gathered} \tag{I.9}
\] The log identity is between jumps. Empty integrals vanish. Teacher
moments and complement moments relative to their initial values are
\(\ge k^{-C}\). Before hit, with \(dJ_-\) the deleted mass measure in
time, \[
 |b_i(t)-a_i|\lesssim \omega_0 e^{-t}+
 \int_{[0,t]} e^{-(t-v)}((|l|+F)\,dv+dJ_-)+p_i(t). \tag{I.10}
\]

\textbf{Proof.} Appendix H Lemmas 4 and 5 are deterministic consequences
of (I.7), with the extra smallness of \(m_b\) used only in (H.20) there.
We give the changes for deletions. A deletion of size \(j\) decreases
\(b_i,kn_o\) by nonnegative amounts totalling \(j\), raises \(l\) by
\(2j\) and decreases or preserves every \(Z_i\). In the face argument of
Appendix H (H.17), (H.17a) the lower drift already points up at
\(-.009\), so cumulative losses fit. The upper face is helped. The
derivatives of \(\delta p_i b_i/(b_i+gp_i)\) are bounded on these faces.
Thus variation in (H.18) there, the negative deviations and the sums of
positive parts in (H.19), (H.20) there incur at most \(Cj\) per
deletion. After hit \(w_i=b_i p_i^{-1/g}\) has only downward jumps and
\[
 (\log w_i)'=2\theta(l-b_i)+2(f_i-f_i^p/g). \tag{I.11}
\] The integrated upper bound on \(\int b_i(b_i+l_-)\) is unchanged.
Hence the same two integrations in (H.19) there give
\(\int l_+\le C(1+\epsilon\int l_+)\), and (H.20) there still gives the
stated relaxation. In the reciprocal of (I.11) include the log jumps in
the integrating factor. Their absolute sum is bounded by the relative
loss plus \(10/g\) times total injections. The same applies to the
geometric mean and complement calculation of Appendix H (H.24), with the
corresponding log jumps. The upper convolution for \((Z_i)_+\) has no
new positive cost. The damped waiting equation gives exactly the extra
convolution in (I.10). This proves all assertions. \(\square\)

\textbf{Lemma 3 (backward bounds).} Put \(\lambda(t)=\int_0^t dv/B(v)\)
and \(x=D^2\lambda\). Under Lemma 2, \[
 B(t)\le k^{1/4}\quad\Longrightarrow\quad B(t)\lambda(t)\gtrsim H^2 . \tag{I.12}
\] On any interval of length \(a\) the last line of (I.9), restricted to
that interval, costs \(O(1+\log(1+a))\), and
\(\mathcal R(v)/\mathcal R(t)\lesssim(1+a)^{.4}\) there for \(v\le t\).

\textbf{Proof.} From (I.8), (I.9), \(b_i(t)\gtrsim\mathcal R(t)/(1+t)\).
Taking geometric means and integrating the log identity with
\(\int_0^t n_o\lesssim\log(2+t)\) gives
\(\mathcal R(t)\gtrsim(1+t)^{-C}\) since \(\nu/\theta>1\). Thus in
(I.12), \(t\ge k^{c'}\) for some \(c'>0\).

On a backward interval ending at \(t\) let \(M_b\) bound
\(r_v=\mathcal R(v)/\mathcal R(t)\). Then \[
 b_i(v)\le C b_i(t)\{r_v+M_b(t-v)b_i(v)\}. \tag{I.13}
\] Use (I.9) from \(v\) or from the intervening hit, where
\(b_i(\sigma_i)\asymp b_i(v)\) and \(r_{\sigma_i}\lesssim r_v\). For a
waiter use (I.8). Take \(U_*=\min(t/2,k^{1/4})\) and stop backwards
within \(U_*\) at a large fixed \(M_b\). Absorb the last term except on
\(O(M_b U_* B(t))\) indices. These cost an extra factor \(C(1+M_b U_*)\)
each. Since \(\int_v^t n_o=O(1)\) here, geometric averaging gives \[
 r_v^{\nu/\theta}\le C r_v[C(1+M_b U_*)]^{O(M_b U_*B(t)/k)} . \tag{I.13a}
\] The power factor tends to one, excluding contact. Now
\(b_i(t-u)\lesssim b_i(t)\) for \(u\le c/b_i(t)\) within this interval
and is bounded thereafter. Integrate with weight \((1+u)^{-2}\) to
obtain a sum \(\lesssim B(t)\). Cauchy Schwarz against \(1/B\) gives
\(B(t)\lambda(t)\gtrsim\log^2(1+U_*)\), proving (I.12).

For general \(a\) take the actual maximum \(M_b\). The complement
reciprocal in Appendix H (H.24) started at \(v\) gives
\(\exp(2\int_v^t n_o)\lesssim(1+a)^\nu\). Indeed
\(n_o\le\nu(c_o+n_o/\nu)\) and the log of the denominator ratio
integrates twice the latter sum, with bounded forward geometric factor.
Thus (I.13) and geometric averaging at the maximum give
\(M_b^{\nu/\theta-1}\lesssim(1+a)^{1+\nu}\). The exponent
\((1+\nu)/(\nu/\theta-1)\) is below \(.4\). This bounds \(\int|l|\) by
the positive integral and the log ratio. Convolve the negative deviation
inequality from (I.7), (I.8), starting with a bounded transient. Use
(I.10) before hit and the signed pole log equation after hit, with
\((p_i-a_i)_+\le (Z_i)_+/g\) and the age bound in (I.9). This gives all
the local assertions. \(\square\)

\subsection{Start and first crossing}

Use independent standard normal label vectors \(q\) in the completed
frame. The continuum starts at \(\sqrt{S_0/(a_*d)}\,q\) and sampled rows
have the extra divisor \(\sqrt m\). Restrictions keep the original
Gaussian measure on the remaining labels. The measure \(\mu\) weights
this restriction by the squared row radius. A test follows the continuum
field even if excluded. Write \[
 s_i=q_i^2/2,\quad \xi(q_i)=3D^2/q_i^2,\quad M_i=\max_{\rm rows}s_i,\quad
 \xi_i=3D^2/(2M_i),\quad L_q=\sum_i b_i q_i^2 . \tag{I.13b}
\] A column means a teacher coordinate over the rows. Its winner attains
\(M_i\). A leader is an entry with \(s_i>.95D\). Use the following two
ranges and parameters. In formulae with two alternatives the large range
comes first. Here \(\eta_o,\alpha_o>0\) are small fixed constants and
\(C_b\) is a fixed settling constant.

\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.2400}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.0900}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1400}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.0800}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1200}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1400}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1900}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Range
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(h\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Initial time \(t_b\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(M\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Count \(N_s\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Score cut \(s_{\rm old}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Assignment exponent \(A_{\rm old}\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Large, \(H>(\log D)^{40}\) & \(H\) & \(k^{1/4}\) & \(d\) & \(D^{50}\) &
\(\eta_o D\) & \(\alpha_o D\) \\*
Intermediate, \(H\le(\log D)^{40}\) & \(D^{.005}\) & \(C_b\log d\) &
\(k\) & \(D^{2.96}\) & \(D/h^{30}\) & \(D/h^{34}\) \\
\end{longtable}
\endgroup

We use Appendix H Lemmas 3, 6 and 7. Their proofs use the scalar
equation, Gaussian label bounds and settling with no poles,
respectively, for the bounds in (I.1). In particular none requires a
count of low weights. All sample squares are \(\le4D\), the teacher sums
are \(k(1+O(\sqrt{D/k}))\), \(D-4\log D\le M_i\le1.01D\) and a leader
excludes any other score above \(.1D\) on its row. In intermediate rank
\(M_i=D+O(h)\). Here and below scores refer to teacher coordinates. The
continuum uses the norm, subset and \(\eta_o D\) teacher score cuts of
Appendix H Lemma 7. In particular complement square sums are
\(O(d-k+D)\). The start gives Appendix H (H.26) to (H.29), including
actual relative and sampled background Frobenius errors
\(\le e^{-.4\eta_o D}\). Reset time to zero at \(t_b\). Write \(z^*\)
for the unscaled deterministic test there. Its squared norm is
comparable to \(k\) on samples.

For \(Q\) standard normal conditioned on \(Q^2\le.2D\), define
\(f(q,0)=q/(\mathbb E Q^2)^{1/2}\) and on \(|z|\le1.8/D\) use \[
 \partial_z f=f(f^2-m_4)/6,\quad m_4(z)=\mathbb E f(Q,z)^4,\quad
 H_0(z)=\exp(-\int_0^z m_4/3),\quad R_0(z)=\int_0^z H_0 . \tag{I.13c}
\] Extend \(R_0\) to the right by its tangent. In sample sums set scalar
squares to zero outside their label domain. The second moment is one,
\(|f|\asymp|q|\), \(|\partial_z f^2|\lesssim Dq^2\) and \(m_4=3+O(1/D)\)
by Appendix H Lemma 3. Let \(\Lambda_i=0\) in large rank and
\(\Lambda_i=D^2\int_0^{t_b}a_i b_i/S\) on the deterministic start in
intermediate rank, so \(0\le\Lambda_i=O(h^2)\) there. Put \[
 t_i(x)=D^2 R_0(a_i^2 x/D^2)+\Lambda_i,\quad
 \chi_i=t_i^{-1}(\xi_i),\qquad L_i=D/(4\beta a_i). \tag{I.14}
\] The inverses exist on the sample event. On any fixed multiple of
\(D\), \(t_i=a_i^2x+\Lambda_i+O(1)\) and \(t_i'=a_i^2(1+O(1/D))\) by
Appendix H (H.7) and the tangent extension.

Order large columns by decreasing \(\chi_i\). In intermediate rank use
the sets \[
 \{i:\xi_i\ge t_i(x((t-L_i)_+))+\zeta'\},\qquad |\zeta'|\le1 . \tag{I.15}
\] Use the finite family of Appendix H (H.33), rounding \(1/a_i\) at
\(h^{-25}\) with a separate argument in \([0,2D]\) per bin and common
shift at spacing \(h^{-12}\), including outward rounding. At reset apply
the intermediate score and additional subset cuts of Appendix H Lemma 7
and the order cuts of Appendix H Lemma 8(c), with minimum set size
\(N_s/3\). They require square sums between \(.9j\) and \(1.1j\) on the
indicated sets of size \(j\) and at most \(.1j\) on their subsets of
size \(\le\varepsilon_0 j\) for small fixed \(\varepsilon_0\). The norm
and subset cuts pass all samples. Relative moment changes from the extra
cuts are \(O(e^{-.85s_{\rm old}})\) in intermediate rank plus
\(M^C e^{-cN_s}\) in both ranges by Gaussian integration and Appendix H
(H.29). Thus \(\omega_0=O(1/t_b)\).

Retained samples constitute the sampled background. Other samples are
tail rows. The chord distance of two unit vectors is the Euclidean
length of their difference. A cap on \(i\) initially means
\(u_i^2\ge.9\). Assign a tail row once, at first chord distance
\(\le e^{-A_{\rm old}}\) from a signed teacher. Use its actual evolving
mass on that line in the reference until learning ends. Let \(s\) be the
first time \(h_t\le N_s\). Use the value at this crossing before the
changes in Section 4 for old endpoint estimates. Include any hits at the
changes in the new history at the same clock, with the old cap times
retained. From reset onwards \(F(t)\) denotes an upper bound on the rate
errors.

\textbf{Lemma 4 (first crossing).} With probability \(1-o(1)\) the
comparison reaches \(s\) with \[
\begin{gathered}
 s\gtrsim k/D,\quad s\le4Rk/D,\quad x(s)\asymp D,\quad h_s\sim N_s,\\
 B\asymp h_t,\quad h_v\le2h_t+CD^2h(t-v)\quad(0\le v\le t\le s).
\end{gathered}\tag{I.16}
\] On this history \(L_q\gtrsim B\) on retained labels, \(L_q\asymp B\)
on all samples and \[
 \int_0^{x(s)} (|L_q/B-1|+|B/L_q-1|)\,dx=o(D)
 \quad\text{on every sample}. \tag{I.17}
\] For weights \(1,a_i,a_i^2\) the centred sample square sums on
\(U(t)\) divided by \(h_t\) are \(O(D^{-3})\) in large rank and
\(O(D^{-.02})\) in intermediate rank. Unassigned tail mass and
cumulative injected mass are each at most \(e^{-10A_{\rm old}}\).
Moreover \(\sup(|l|+m_b)\) is \(O(D^{-3})\) in large rank and
\(O(D^{-.024})\) in intermediate rank.

\textbf{Proof.} We specify the first interval argument and its stopping
tests. In Appendix H (H.36) to (H.39) stop at \(N_s\), use only \(W=B\),
the first clock limit in (H.37) there and the time limit \(4Rk/D\). Use
the first large or the intermediate envelope in (H.38) there, with
integral at most a fixed fraction of one. Impose (I.8) via Lemma 2 under
its provisional tests, \(S\le2Rk\), and the envelope on \(R_i\) on
retained labels and on the errors in (I.7). Test \(B\ge.75h_t\),
\(L_q\ge c_3 B\) on samples and retained labels,
\(\int(B/L_q-1)_+dx\le.002D/R^2\) on samples and \(a_i^2x\le1.52D\)
through hit. Here \(c_3>0\) is small and the envelope is
\(K_o(1+\eta_o D)/\inf_{[0,t]}B+K_2(D/k)e^{-.001t}\) in large rank, with
\(K_o s_{\rm old}\) replacing the first numerator in intermediate rank.
Use the mass limits in the statement. In the first interval the pole
error is \(-2V(e_i)+O(M^C e^{-A_{\rm old}/2})\) by (I.6) and the chord
and field bounds below. For \(A=A_{\rm old}\) test the Frobenius
discrepancy \(J_0\) on sampled background and assigned rows at
\(e^{-3A}\), individual background relative errors at \(e^{-A}\),
assigned chords at \(e^{-A/2}\) and field discrepancy in value and
spherical gradient at \(e^{-2A}\). The comparison rows are the
transported rows divided by \(\sqrt m\) and the signed axes with actual
radii. Individual relative error means the row difference divided in
norm by the comparison radius. There is no external force.

Here are the order facts needed from Appendix H Lemma 8. For either
order the count in a closed band of movement \(v\lesssim1/h\) is bounded
by \[
 Ch(v+\epsilon_m)j+CD^{1.1}, \tag{I.18}
\] where \(j\) is the larger count and \(\epsilon_m=D^{-12}\) or
\(h^{-12}\) respectively. Indeed the survival at threshold \(y>0\) is
\(F_s(3D^2/(2y))^m\), with \(F_s\) the distribution function of a score,
of density \(e^{-z}/\sqrt{\pi z}\). Above survival \(k^{-2}\) the
absolute log derivative is \(O(h)\) since \(m(1-F_s)\le2H\) and the
density to tail ratio is bounded at scores comparable to \(D\). Above
\(2D\) the exponential decay absorbs the differentiated argument.
Smaller survivals at the lower threshold contribute at most \(1/k\) in
expectation. Independent column exponential moments compare counts to
their means within factors two and additive \(CD^{1.1}\) on the meshes
of log size \(O(\log D+h^{27})\) in intermediate rank and \(O(\log D)\)
in large rank. Round outwards, absorbing the small relative band from
rounding. This proves (I.18) without a bound on the width of the extreme
order statistics. Parts (b),(c) of that lemma use deletion of the tested
row and Gaussian subset bounds only. Reinsertion changes at most one
membership or one prefix exchange. In particular on sets of size \(j\)
their centred errors are \(O(\sqrt{Dj}+D)\), and sums on any \(z\)
entries cost \(O(z\log(\exp(1)j/z)+D)\), with \(j=k\) for arbitrary
additions.

In the following three items the lemma and equation numbers refer to
Appendix H, except that the forward comparison is (I.9) above.

\begin{itemize}
\tightlist
\item
  Lemma 10 gives the support and rate improvements by the lower tests,
  the forward comparison and the integrated envelope. In particular
  \(z_i^2\asymp b_i q_i^2\) on the continuum, with \(c_o\) off span, and
  the averaged errors and paired field terms are \(O(1/B)\). Lemma 11
  through (H.44b) uses only these facts and the clock and sample tests.
  Only leaders can cap, no cap occurs before \(c k/D\), and a waiting
  cap requires \(a_i^2x>1.44D\). Hence \(kn_o\lesssim D\) subsequently.
\item
  For Lemma 12 use just entries during this interval. At entry on line
  \(i\) every weight above \(1.1a_i\) has hit with age \(\gtrsim N_s/D\)
  by \(1.44(1.1)^2>1.52\) and the clock speed. This fact persists for
  the contracting cap. Thus (H.45) there gives contraction at rate
  \(.05\) up to the field error. Equations (H.46) to (H.48) there give
  the two strict mass improvements and upper delay from cap to hit
  \(C_4D\) in large rank or \(L_i+O(h)\) in intermediate rank. These
  estimates include contraction time. In the first range the omitted
  fraction is \(\le e^{-.7\eta_oD}\) and the gain factor at most
  \(d^C e^{CA_{\rm old}}\). In the second the bounds are
  \(e^{-.9s_{\rm old}}\) and \(k^C e^{C(h+A_{\rm old})}\). Only the sole
  possible leader incurs the cap cost.
\item
  For Lemmas 13 and 14 use only the following scales. Here \(\Delta\) is
  the reciprocal tolerance, \(r_*\) the row exception count,
  \(\lambda_*\) a fractional band and \(u_{\rm age}\) a recent age.
\end{itemize}

\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2700}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1600}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1400}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1600}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1300}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1400}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Range
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Lower count
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\Delta\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(r_*\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\lambda_*\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(u_{\rm age}\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Large & \(N_s\) & \(D^{-5}\) & \(D^{24}\) & \(D^{-4}\) & \(D^5\) \\*
Intermediate & \(N_s\) & \(h^{-6}\) & \(D^{2.8}\) & \(h^{-5}\) &
\(h^{10}\) \\
\end{longtable}
\endgroup

Their inputs are the tests above, the independent continuum integrals
and Appendix H Lemma 9, a Gaussian rectangle bound independent of the
order. The larger lower count in the large case improves every
denominator. In intermediate rank the precise estimate is for scores
\(\ge D-D^{.3}\) and the ordinary error is \(O(D^{.2})\). Positivity of
the reciprocal on one of the more than \(2r_*\) near winners in each
column from Appendix H Lemma 6 gives, while a first cap is missing, \[
 a_i^2 x\le1.5D+O(\log D)\quad\text{or}\quad 1.5D+O(h), \tag{I.19}
\] since \(\Lambda_i\ge0\). Add \(O(D^3/N_s)\) through hit. This
improves the local clock before using the counts.

We detail the enclosure argument of Appendix H Lemmas 15 and 16 on these
scales. Remove at most \(r_*\) leader columns. The winner and first
arriving leader bound the first cap clock from opposite sides by (H.53)
there with terminal reciprocal \(O(D^2/N_s)\). In intermediate rank
coarse timing and movement \(O(h^8)\) through hit first qualify every
arrival for precise timing, then give score \(\ge D-Ch^9\). At most
\(\exp(O(h^9))\) rows per column meet this bound by the density and
Markov\textquotesingle s inequality since \(H=o(h^9)\). Summing their
own gains from cap by (H.46),(H.47) there gives, at any observed waiting
time or hit \(v\) with first cap \(\tau_i\), \[
 p_i(v)\le\exp(-D+4\beta a_i(v-\tau_i)+O(h^9)) . \tag{I.20}
\] Include incoming masses. Thus even \(p_i(v)\ge D^{-2}\) requires
\(v\ge\tau_i+L_i-O(h^9)\). Together with the upper delay this encloses
\(U(t)\) between (I.15) with shifts \(\pm C\Delta\) off the exceptions,
since \(D^2h^9/N_s=o(\Delta)\). In large rank the delay movement is
\(o(\Delta)\) and the enclosing sets are \(\chi_i\ge x\pm C\Delta\).
Both limits of any hit satisfy the enclosure.

By (I.18) the band costs \(O(\lambda_* h_t+r_*+D^{1.1})\) including
simultaneous jumps. This proves the crossing count whenever reached. A
halving requires movement \(\gtrsim1/h\) at speed \(O(D^2/h_v)\) before
the halving from \(v\), also on delayed arguments. This gives
(I.16)\textquotesingle s count inequality. Appendix H (H.60),(H.61) now
apply directly. In detail the fractional square error on waiters is
\(O(\lambda_*\log(1/\lambda_*)+\sqrt{D/h_t}+(D+J_*)/h_t)\) with
\(J_*=Dr_*\) or \(hr_*\) respectively. Recent hits have count
\(O(\lambda_*h_t+D^2hu_{\rm age}+r_*+D^{1.1})\). Use the subset bound on
the earlier outer set and the same arbitrary additions. Older shells of
age \([v,2v)\) have weight \(O(1/v)\) on a former waiting set of square
sum \(O(h_t+D^2hv)\). Their total including square multipliers is
\(O(h_t/u_{\rm age}+D^2h^2)\). Thus learned mass is \(o(h_t)\), and the
retained cuts leave at least \(.7h_t\) in raw waiting squares. This
improves the support tests by (I.8). Replacing \(b_i\) by \(a_i\) on
waiters costs \(O(D^2(1+H)/N_s)\) in integrated relative error in \(dx\)
for the common terms of (I.10). On a dyadic count block of scale \(j\)
there are \(O(j)\) distinct waiters with bounded individual pole
integrals, giving \(O(D^3/j)\) with square multipliers. Summing proves
(I.17).

The unweighted learned fractions are
\(O(\lambda_*+D^2hu_{\rm age}/N_s+1/u_{\rm age}+D^2h^2/N_s)\). Waiting
poles in large rank lie in the cap band off exceptions if positive. In
intermediate rank those at least \(D^{-2}\) lie in the delayed band by
(I.20). This gives the asserted rates for \(m_b\), hence for \(|l|\) by
Appendix H (H.20) with actual averaged errors \(O(1/B)\), (H.26) there
and \(n_o\lesssim n_o(0)\).

In large rank (I.19) and the delay, or the enclosure and
\(\max\xi_i\le1.5D+O(\log D)\), exclude the clock limit
\(1.5D+C_0\log D\) above the crossing count. In intermediate rank use
(I.19) while any cap is missing. Once all first caps have occurred, at
most \(O(D)\) further time above that count is possible, with movement
\(O(h^8)\). This excludes \(1.5D+C_0h^{10}\). The ordinary limit is
later by \(B\le2Rk\). The initial interval without caps gives the lower
bound on \(x(s)\). The distance and sampling estimates of Appendix H
Lemma 21 use the curvature and list bounds only, as detailed in Lemma 5
below. At reset the norm cuts and settling initialize all tests. At each
assignment first bound incoming masses on the left, then apply (I.7)
with the injections and the distance jumps. The enclosure at the
unchanged clock applies on both sides. All continuous tests improve
strictly, so the first crossing is reached. \(\square\)

We will also use a large rank consequence on \textbf{every} leader
through its cap or hit up to \(s\). In Appendix H (H.53a) replace scalar
arguments on waiters by \(a_i^2x/D^2\) using (I.9) and
\(|\partial_z f^2|\lesssim Dq^2\). Replace the weights by \(a_i,a_i^2\)
as for (I.17). Recent and deleted fractions with square multipliers cost
\(O(D^{-4}\log D)\), older ones \(O(D^{-5}+D^2H^2/N_s)\). Apply the
prefix square estimates to the scalar squares with arguments clamped at
\(1.8/D\), inactive on waiters. Thus the integrated centred error there
is \(O(D^{-3}\log D)\), also for raw squares. For raw squares the
argument uses no leader and holds on every sample up to \(s\). For
scalar squares the argument replacement costs at most
\(O(D^2(1+H)/N_s)\) in the integral by (I.9), the derivative bound and
the waiting square bound. The omitted leader costs \(O(D^2/N_s)\).
Appendix H (H.54),(H.56) give reciprocal error \(O(D^{-2})\) and
transverse error \(O(D^{-3})\) for each such row. This deduction uses
only the first scale.

\subsection{Change of comparison}

Choose small \(\zeta,\eta,\alpha>0\) and put \[
 S_1=\lfloor\min(H^{3/2},\zeta D)\rfloor,\quad s_c=\eta S_1,\quad A_c=\alpha s_c,\quad
 H_*=c_0 S_1 H^2 . \tag{I.21}
\] Take \(2S_1<s_{\rm old}\), \(100S_1<A_{\rm old}\) and \(c_0\)
sufficiently small. Keep the same clock, moments and assignments at
\(s\). Change the assignment exponent to \(A_c\). Assign any old tail
rows now within the new distance on their incoming masses. A new cap
requires \(u_i^2\ge1-\gamma\), where \(0<\gamma<.01\) and
\(Rb_0\gamma<.02\). Keep the entry times of earlier caps. For the new
caps (I.6), (I.8) and the paired derivative bound give a diagonal
advantage over every transverse coordinate of at least \[
 .9G(\sqrt{.9})-.02-.02-.1\delta-o(1)>.05 \tag{I.21a}
\] while waiting, using the first four terms of the lower series in the
proof of Appendix H Lemma 12, (H.45). Thus the ratio of transverse norm
to axial modulus has upper derivative at most \(-.05\) times itself plus
\(Ce^{-2A_c}\). Earlier contracting caps on waiters retain the earlier
advantage until they enter the smaller region in bounded time, by the
age argument at their entry. In particular angular distance has bounded
integral to hit and assignment takes \(O_R(A_c+1)\) more time unless hit
intervenes.

Restrict the background to scores \(<s_c\). At elapsed times \(jk^{-6}\)
from \(s\), starting at zero, round each pre-cut \(b_i\) down to a
multiple \(\widetilde b_i\) of \(k^{-6}\) and retain only labels
satisfying \[
 \sum_i \widetilde b_i q_i^2\ge.8\sum_i \widetilde b_i . \tag{I.22}
\] Apply the same restrictions to sampled background rows. A removed row
joins the tail and follows its original dynamics. Stop cutting and
assigning at the last hit \(t_f\).

\textbf{Lemma 5 (comparison estimates).} During learning test
\(t\le k^2\), \(\lambda\le100/S_1\), \(B\ge H_*\) after \(s\), the
moment tests of Lemma 2, \(S\le2Rk\) and the mass and distance tests of
Lemma 4 with \(A=A_c\) from \(s\). Use \(n(t)=\inf_{s\le v\le t}B(v)\)
including jump limits. On the new part bound the individual background
rates \(R_i\) and the errors of (I.7) by \[
 F(t)=K s_c/n(t)+F(s-)\exp(-.001(t-s)) \tag{I.23}
\] with a common integral allowance one for the entire proof. Subject to
the two mass budgets the moment, support, rate and distance estimates
improve strictly, and \[
 B\ge4H_*,\quad L_q\ge.79B\ \text{on retained labels},\qquad
 |V_i/u_i|+|V|+|u\cdot\nabla V|+|f_i|+|f_o|+|f_i^p|\lesssim 1/B . \tag{I.24}
\] The field bounds hold on arbitrary unit tests. The estimates on
\(\sup|l|\) of Lemma 4 persist.

\textbf{Proof.} By (I.12) the first assertion of (I.24) follows from the
clock limit, automatically if \(B>k^{1/4}\). Also \(H_*/S_1^2\to\infty\)
and \(\lambda(s)<1/S_1\). By forward comparison \(B\lesssim n\) after
the switch. Thus (I.23) costs \(O(100K\eta)+o(1)\) in integral. In (I.7)
use actual assigned masses, so (I.6) and the distance tests give pole
error \(-2V(e_i)+O(k^C e^{-A_c/2})\), also using the first term alone on
empty poles. By (I.9), \(m_b\lesssim B(s)/k\), at most \(O(D^{-.03})\)
in intermediate rank and smaller than any inverse power of \(D\) in
large rank. For the relaxation estimate in both ranges keep the weighted
error \[
 E_f=\sum_i(b_i|f_i|+p_i|f_i^p|)+kn_o|f_o|.
\] In Appendix H (H.20) replace \(F\) by \(E_f/k\) up to a constant.
Indeed the errors in \(d_i'/2\) are \(b_i f_i+p_i f_i^p\), the error in
\(l'/4\) is minus their sum minus \(kn_o f_o\), and taking either set of
parts in the first inequality costs at most \(C E_f\) before division by
\(k\), including the derivative of \(kn_o\). By (I.24) the background
teacher sum is \(O(1)\). Also \(V(e_i)\le\beta b_i\) and
\(kn_o\lesssim D\) by (I.9),(I.16). Hence \[
 E_f/k\lesssim (1+B(s)+D)/k+k^C e^{-A_c/2}.
\] The two convolutions from reset with the old bounds through \(s\) and
negligible jumps therefore preserve the asserted rates for \(|l|\).

We justify the deletions and (I.24) together. Subtracting the half
moment log rates from (I.6) under the integral test gives \[
 z_i^2\asymp b_i q_i^2,\qquad z_j^2\asymp c_o q_j^2\quad(j>k) \tag{I.25}
\] on the surviving continuum, allowing cumulative log jumps. The score
restriction costs \(O(e^{-.8s_c})\) relatively in each moment and
\(O(k e^{-.8s_c})\) in mass by Gaussian integration since \(s_c/H\) can
be made sufficiently large. Start separate counters for (I.22). On the
pre-cut comparison the sum of rounded weights is at least \(H_*/2\). For
each fixed vector the probability of failing (I.22) is at most
\(e^{.8a\sum \widetilde b_i}\prod_i(1+2a\widetilde b_i)^{-1/2}\le e^{-c_R H_*}\)
for sufficiently small fixed \(a>0\), since
\(\max \widetilde b_i\le2R\). The deletion integral is bounded by the
integral over the original Gaussian labels for each realized vector. By
(I.25) and fourth moments the relative loss in each coordinate is
\(\le C e^{-c_R H_*/2}\). Over \(1+k^8\) cuts the total mass and each
cumulative log loss are \(\le k^{-1000}e^{-20A_c}\). This proves the
bounds inductively using pre-cut values first, then (I.12) with the
jumps. Between cuts the speeds of \(b_i\) are bounded, the teacher
square sum is \(\le2k\), and the losses and rounding cost \(o(1)\) in
the lower test. This gives \(.79B\).

By Appendix H (H.24) with the log losses,
\(n_o\lesssim n_o(0) B_g^{1/\nu}\), so \(kn_o/B=o(1)\) since
\(k^{-C}\le B_g\le B/k\) and \(n_o(0)=o(1)\). Also \(Dc_o=O(1)\) by
settling and (I.9). The retained squared radii lie between \(cB\) and
\(Ck\) by (I.25) and the norm cuts. The maximum direction square \(Q_b\)
is \(O(s_c/B)\), with \(1/Q_b\gtrsim H^2\). The sign tail
\(Ck e^{-c/Q_b}\) of Appendix H (H.13) is negligible against any fixed
power of \(k\). The mixed moments there are bounded by integrating
\(z_i^2 z_j^2/r_z\), at cost \(C b_i b_j/B\) with the complement
convention. In a squared coordinate average the fourth sum of teacher
coordinates costs \(C\sum b_i^2/B^2\) by sixth moments. This proves
(I.24), and the individual errors are \(O(s_c/B)\), closing (I.23) by
large \(K\) then small \(\eta\). In particular the actual averaged and
pole errors integrate to \(O(\lambda)\) up to negligible terms.

Here and below background sampling is uniform in the whole deterministic
family of reference histories. We give details of the extension of
Appendix H Lemma 21. For diffuse rows on relative segments of size
\(k^{-10}\) the absolute upper bound needed on the positive curvature of
\(-|z|^2\mathcal H(\widehat z)\) is \[
 G_0=C(|l|+\max_i(d_i)_-+\max_i(Z_i)_++F),\qquad \int G_0\lesssim1+H . \tag{I.26}
\] The quadratic is exact, higher teacher terms use \(J_4''(v)=O(v^2)\)
near zero and the square bound. Drop the favourable projected ambient
Hessian of \(-V\) and use (I.24) for the other terms as in Appendix B
(B.8). Use \(M^{-10}\) on the first part with the old envelope. Here and
in (I.27), \(A\) denotes the active assignment exponent. For sampling
allow also a final interval with polynomial density bounds and a global
upper curvature of integral \(O(1+H)\).

Fix an old list of restrictions and a rounded grid list. Their joint log
count is at most \(\log(k!)\) or \(k\exp(O(h^{27}))\) for the old
choice, plus \(O(k^9\log k)\) for the grids. Take deterministic
nonnegative pole histories of polynomial total variation as provided by
(I.7) and the budgets. On a common list and common interval the
continuum row distance \(J_F\) in label \(L^2\) satisfies Appendix H
(H.69a), \[
 (J_F^2)'/2\le G_0 J_F^2+C(\sqrt k J_F^3+J_F^4)+C\sqrt k J_F\sum|\Delta p_i|. \tag{I.26a}
\] Common cuts decrease the square. Up to \(M^{-110}\) in this distance
and individual relative errors the nonlinear coefficient integrates to
\(o(1)\) through \(2k^{100}\). Division with regularization at zero and
the individual row inequality with forcing \(M^C(J_F+\sum|\Delta p_i|)\)
bound both errors by a polynomial times initial discrepancy plus a
polynomial times integrated forcing difference, using the polynomial
lower radii. Mesh switch time, endpoint, time cells and forcing values
at \(e^{-.3D}\). Match the old interval first, paying polynomial speed
on any unmatched fragment, then align by elapsed time from the switch.
Record which cuts have occurred, including both limits. On full cells
total variation times spacing plus rounding bounds the integrated
difference, and on partial cells bounded speed and forces suffice. This
gives interpolation error \(M^C e^{-.3D}\) for both outputs. For joint
interpolation \(M=d\) is allowed in large rank. The log count besides
lists is \(\le M^C e^{.3D}\). For a fixed representative, bounded
differences as in Appendix H Lemma 7, with zero contributions on
exclusions, gives negative log failure \(\gtrsim e^{.6D}/M^C\) at
tolerance \(e^{-D/5}/4\). The union proves sampling error
\(\le e^{-D/5}\) also on histories selected by the sample.

For the actual distance use powers of \(k\) after \(s\). If \(M_u\) is
unassigned tail mass, the field discrepancy \(\mathcal E\) in value and
spherical gradient is \(\lesssim\sqrt k J_0+M_u+e^{-D/5}\) by bounded
feature derivatives and the mass bounds, using the mean of the sampled
output. For assigned rows the radial and angular upper terms per squared
distance in the half derivative are, up to \(O(F+k e^{-A/2})\), \[
 l-d_i+\delta(a_i-p_i),\qquad d_i+\max_j(d_j)_--b_0(a_i-p_i). \tag{I.26b}
\] These are Appendix H (H.70). Their sum and the angular term alone are
bounded above by (I.26) with the small chord error since
\(d_i-b_0(a_i-p_i)=Z_i+(\delta-b_0)(a_i-p_i)\). Combine the diffuse
output derivatives with the assigned angular derivatives. The
discrepancy pairing gives their negative squared norm plus that norm
times \(O(k^{1/4}J_0^{3/2}+J_0^2+M_u+e^{-D/5})\) by Appendix A (A.16)
and Appendix H (H.70a). The radial discrepancy costs
\(O(\mathcal E J_0^2)\). Completing the square gives \[
 (J_0^2)'\le C(G_0+k e^{-A/2})J_0^2+
 C(e^{-2D/5}+M_u^2+\sqrt k J_0^3+J_0^4). \tag{I.27}
\] Assignments add at most \(e^{-2A}\) times injected mass and deletions
decrease the square. Old errors fit by scale separation. Integrating
gives \(J_0\le k^C e^{-6A}\), \(\mathcal E\le e^{-5A}\). The angular
bound with this forcing from chord \(e^{-A}\) and the individual
absolute inequality on unscaled background rows with polynomial lower
radius strictly improve the two individual tests. The same calculation
before \(s\) uses \(M\) in the polynomial bounds and the start errors.
\(\square\)

\subsection{Real directions and deadlines}

For every sample, including one later deleted, use factors
\(\lambda_i=b_i\) on teachers. Off the span use \(c_o\) if \(d\le2k\),
otherwise the block factor \(n_o(t)/n_o(0)\). These and their inverses
cost only powers of \(k\). Indeed for \(d>2k\) start Appendix H (H.24)
at mass entry in Lemma 7 there. Then \(n_o\asymp1\) at entry since
moments are comparable to \(k/d\). The geometric mean stays bounded
above and ends comparable to one at reset. Dividing numerator and
denominator by the final geometric factor gives
\(n_o(0)\gtrsim1/(1+t_b)\), since the integrated averaged error from
entry is bounded by the start estimates. Otherwise use the polynomial
lower bound of (H.26) there and (I.9).

\textbf{Lemma 6 (lift).} Use the actual direction \(u\) and the
deterministic reset norm to define \[
 Z(0)=|z^*|,\qquad y_i(0)=Z(0)u_i(0)/\sqrt{\lambda_i(0)},\qquad
 u_i=\sqrt{\lambda_i}y_i/Z,\quad Z^2=\sum_{\rm all}\lambda_i y_i^2 . \tag{I.28}
\] The complement uses the actual projection also in the block
convention. Up to the cutoff described below, \[
 y_i'=[(a_i-p_i)G(u_i)-V_i/u_i-f_i]y_i+\zeta_i,\qquad
 |\zeta|\le k^C\mathcal E |y|,\quad
 Z^2\gtrsim L_q,\quad Z_o^2\lesssim c_o(d-k+D)+e^{-A_c}, \tag{I.29}
\] where \(Z_o^2\) is the complement contribution and the teacher term
is omitted off span. At a cut multiply by
\(\sqrt{\lambda_i^-/\lambda_i^+}\), leaving \(Z\) unchanged.

\textbf{Proof.} Set \(B_i^{\rm ang}=-d_i+(a_i-p_i)G(u_i)-V_i/u_i\) with
the complement convention. Take
\(Z'/Z=l+\sum_{\rm all}u_i^2 B_i^{\rm ang}\). Undoing tangent projection
and subtracting the half moment log rate gives (I.29). The forcing is
the tangent discrepancy multiplied by \(Z/\sqrt{\lambda_i}\). The
initial additive error on each teacher is
\(O(|z^*|e^{-.4\eta_oD}/\sqrt{b_i(0)})\) and on the block
\(O(|z^*|e^{-.4\eta_oD})\) in norm. Thus Appendix H (H.28),(H.29) still
apply with negligible cut and direction errors.

Stop unnormalized estimates at \(|y|=k^{L_{\rm cut}}\) with a large
fixed exponent, allowing a jump across this level. The forcing before
cutoff is \(\le e^{-1.8A_c}\). The diagonal rates are bounded below by
\(-C(1/B+\max(Z_i)_+)\) with bounded integral by (I.9). Thus
\(|y_i|\gtrsim|q_i|\) up to additive \(e^{-A_c}\), giving the norm bound
by the teacher norm cut and polynomial lower moments. The upper
complement rates and initial complement cut give (I.29), in particular
\(Z_o^2=o(B)\) and \(Z_o^2=O(D)\) after \(s\). The teacher lift before
cutoff agrees with the old convention because \(Z\) has the same
equation.

For any teacher coordinate on excursions \(|y_i|\le2|q_i|\), the adverse
pole term has integral \(O(\sup q_i^2/L_q)\) by (I.9). Consequently the
lower factor can be taken as
\(1-O(\sup q_i^2/L_q+\lambda+\varepsilon_b)\) up to additive
\(e^{-A_c}\), where \(\varepsilon_b=k^{-1/2}\) or \(D^2/k\) respectively
from settling. Use this only where the loss is small, integrating from
reset or the last equality. The same argument applies to transverse
coordinates using a transverse lower sum alone. For upper comparisons
add \(e^{-A_c}\) to the modulus, absorb forcing into a negligible linear
rate and use \(G(u_i)\le b_0u_i^2\). In particular if \(s_i\int dt/L_q\)
is sufficiently small, the modulus stays within a fixed multiple of
\(|q_i|+e^{-.9A_c}\) by integration of the inverse square.

After cutoff \(\widehat y_i=|y_i|/|y|\) satisfies \[
 \widehat y_i'\le C(1/B+\max(Z_j)_++k^C\mathcal E)\widehat y_i+
 k^{C_1}\widehat y_i^3+k^C\mathcal E \tag{I.29a}
\] by the lower diagonal bound and \(u_i^2\le k^{C_1}\widehat y_i^2\),
independently of \(L_{\rm cut}\). The complement block needs no cubic.
Choose \(L_{\rm cut}\) large enough that any modulus \(\le k^{21}\) at
cutoff stays at direction square \(\le k^{-20}\) thereafter. Indeed stop
the normalized modulus at a large multiple of
\(k^{21-L_{\rm cut}}+e^{-A_c}\), where the cubic coefficient times its
square has negligible integral. The log jumps cost \(o(1)\). Increase
the exponent also for the polynomial complement bound. Thus if only a
waiting leader can be large it must have capped by cutoff. \(\square\)

For later use put \(U_i=u_i^2\). On entries with lift modulus bounded
below by a positive constant, (I.29) yields \[
\begin{gathered}
 (3/y_i^2)'=-\alpha_i(6G(u_i)/U_i)/Z^2+O(1/B)(3/y_i^2)+O(k^{-100}),\\
 (\log|y_i|)'\ge .9 U_i/6-C/B-O(k^{-100})\quad\text{while waiting}.
\end{gathered}\tag{I.30}
\] Negligible inverse powers here and below can be increased by choosing
\(P\). The mass identities from (I.4),(I.6),(I.28) are \[
 \begin{aligned}
 (\log(\sqrt{r_z}/Z))'&=C(u)+O(\mathcal E),\\
 \log(r_z(t)/r_z(0))&\le C(1+H)+4\int_0^t\sum_i(a_i-p_i)_+J_4(u_i).
 \end{aligned} \tag{I.31}
\] The first uses the actual mass and holds before cutoff. The second
uses (I.9) and holds throughout learning. From any waiting cap the log
gain through a waiting endpoint or hit is \(4\beta a_i\) times duration
up to \(O(1+H)\), by (I.10), waiting pole growth, (I.6) and contraction,
\textbf{including} the time before assignment. On an interval of
polynomial length in \(D\) the integrated common and single-line errors
here cost \(O(1+\log D)\) by Lemma 3.

\textbf{Lemma 7 (counts and comparison rows).} Fix small
\(\delta_0,\delta_1>0\), a small tolerance \(\varepsilon\) and a large
constant \(R_{\rm test}\). Put \(\mathcal J_q=\{i:s_i\ge s_c\}\),
\(N_q=\sum_{\mathcal J_q}\lfloor s_i\rfloor\). For integer levels
\(s_c/3\le v\le(1+2\delta_0)D\) call a row bad at \(v\) if somewhere
from reset \(B\ge R_{\rm test} v\) and \(|L_q/B-1|>\varepsilon\). Set
aside the rows bad at \(\lfloor D/5\rfloor\) as exceptional. On each
other row put \[
 w=\max(\lceil s_c/2\rceil,N_q,1+\text{largest bad level}), \tag{I.31a}
\] using zero if none. With probability \(1-o(1)\), simultaneously on
the histories in use, \[
 \begin{gathered}
 \sum_{\mathcal J_q}s_i\le(1+\delta_0)D,\quad
 \#\{N_q\ge v\}\le m e^{-(1-\delta_0)v},\quad
 \#\{\text{exceptional rows}\}\le k^{20},\\
 \#\{\text{nonexceptional tail rows of level }w\}\le m e^{-(1-2\delta_0)w}.
 \end{gathered} \tag{I.32}
\] For each column \(i\) and integer \(s_c\le j\le(1-\delta_1)D\) there
are \(\ge m\exp(-j-O(H))\) rows with \(s_i\in[j,j+1]\), all other scores
\(\le10H\) and \(|\sum_{\ell\ne i} b_\ell q_\ell^2/B-1|\le\varepsilon\)
throughout.

\textbf{Proof.} For \(\delta_*=\delta_0\) or \(\delta_0/2\) the
exponential moment of \(N_q\) at \(1-\delta_*/3\) is at most
\((1+C_{\delta_*} e^{-\delta_*s_c/3})^k\le2\). Apply
Markov\textquotesingle s inequality to counts, summing geometric errors,
and union over rows at the upper limit. Restore floors using
\(|\mathcal J_q|\le N_q/(s_c-1)\).

Mesh weights in \([0,2R]\) at \(k^{-6}\). At a fixed vector with
\(B\ge R_{\rm test} v/2\) the half-tolerance failure probability is
\(\le2e^{-c_{\varepsilon,R}R_{\rm test} v/2}\) by the weighted square
exponential moment. The probability of \(j'\) or more failures is
bounded by \((2em e^{-c_{\varepsilon,R}R_{\rm test} v/2}/j')^{j'}\).
With \(j'=\lceil m e^{-6v}\rceil+k^3\) this beats the log mesh cost
\(O_R(k\log k)\) and the level union. A time net of \(O(k^8)\) points
suffices on any path by bounded speeds, tiny jumps and the norm cut. At
\(\lfloor D/5\rfloor\) this leaves at most \(k^{20}\) rows. Below
\(D/5+2\) the additive polynomial and net factor fit (I.32) since
\(s_c/H\) is sufficiently large. Above it only the score count is needed
by nesting. A tail row with no large score must have failed (I.22) at
\(B\ge H_*\), giving a bad level above the artificial floor or an
exception.

The bin mean with the other score restrictions is
\(\gtrsim m e^{-j}/\sqrt D\) by independence. On a fixed mesh vector of
sum \(\ge H_*/2\), bin membership and transverse half-tolerance failure
have joint probability \(\lesssim e^{-j-cH_*}\) by omitting \(i\), whose
missing mean is bounded. Use the same binomial argument with
\(\lceil m e^{-j-c'H_*}\rceil+k^3\), \(0<c'<c\), and the path net.
Together with binomial lower tails the unions fit since \(H_*\gg H\) and
\(D-j\ge\delta_1D\) for large \(P\). This argument works even for
\(B\ll j\). \(\square\)

\textbf{Lemma 8 (deadlines).} Write
\(C_i(t)=\int_0^t\alpha_i\,d\lambda\) even beyond hit. For any fixed
sufficiently small \(\epsilon_1>0\), with the tolerances chosen below,
if \(i\) waits through \(t\ge v\) and \(j\) is a bin of Lemma 7, then \[
 C_i(v)>(1+\epsilon_1)3/(2j)\quad\Longrightarrow\quad
 4\beta a_i(t-v)\le j+C_R(H+1/\rho_1+A_c+A_{\rm old}{\bf1}_{j+1\ge s_{\rm old}}), \tag{I.33}
\] where \(\rho_1\) is a small fixed square threshold.

\textbf{Proof.} On the comparison rows the transverse sum supplies a
coarse norm lower bound. On transverse lower excursions the adverse pole
cost is \(O(H/H_*)\) and the upper cubic cost is \(O(H\lambda)\) by
Lemma 6. Thus \(Z_{-i}^2=Z^2-b_i y_i^2\) is arbitrarily close to \(B\)
relatively by small \(\varepsilon\) and sufficiently small \(H/S_1\).
Until first \(U_i=\rho_1\), \(Z^2\le Z_{-i}^2/(1-\rho_1)\). Integrate
(I.30) with \(6G/U_i\ge1\) and linear integral \(o(1)\), including
negligible log jumps. A missing crossing implies
\(C_i(v)\le(1+\epsilon_1)3/(2j)\). A row still in the background cannot
reach this square. No transverse assignment or cutoff can intervene.

Write \(B_{\rm entry}\) for \(B\) at the square crossing. From the
crossing \(b_i y_i^2\gtrsim\rho_1 B_{\rm entry}\) until cap by
(I.8),(I.29), and forward comparison gives
\(Z^2\le Z_{-i}^2/\gamma\lesssim B_{\rm entry}\) before cap. Hence the
negative term in (I.30) forces cap in \(O_R(1/\rho_1)\) time by the
integrating factor. The transverse fourth sum integrates to
\(O_R(H\lambda+1/\rho_1)\) and \(\int U_i\lesssim H+1\) by the second
inequality of (I.30) and the polynomial norm at cap. Equation (I.31)
gives mass \(\ge m^{-1}\exp(-C_R(H+1/\rho_1))\) there. Sum the masses
after contraction using the full gain from cap. If time suffices for
assignment, \(2R\ge p_i(t)\ge\exp(-j-O_R(H+1/\rho_1)+4\beta a_i(t-v))\).
Otherwise pay the travel and assignment duration directly. Only a bin
touching the old cut can require the old assignment time because all
transverse entries are smaller. This proves (I.33), including caps
straddling \(s\). \(\square\)

While waiting \(C_i'\ge.7/B\). At \(\lambda=4/S_1\) take \(j=S_1\) in
(I.33). This leaves \(O_R(S_1)\) ordinary time, costing
\(O_R(S_1/H_*)=o(1/S_1)\) in \(\lambda\). Thus the clock limit cannot
occur with missing hits, nor can \(k^2\) since \(B\le2Rk\). From a first
\(B\le R_{\rm test} w\) there remain \(O_{R,R_{\rm test}}(\sqrt w)\)
time units. Indeed \(w\gtrsim H_*\gg S_1^2\) there, so
\(j=\lceil\sqrt w\rceil\) is available below the old cut. Forward
comparison gives the threshold in \(O(w/j)\) time and (I.33) gives the
rest.

Fix a small \(b>0\). On a tested history ending at or after \(s\) let
\(T\) be its endpoint truncated at the first \(B\le bD^2\) from \(s\),
including the crossing. At \(\lambda=4/D\) use \(j=\lfloor .8D\rfloor\)
to leave \(O_R(D)\) time. By (I.9) and the tiny jumps, \[
 B\gtrsim bD^2,\qquad x\le C(b)D,\qquad T-s\lesssim_b B(s)/D\le D^{52}
 \quad\text{through }T . \tag{I.34}
\] From an actual small crossing use \(j=\lceil\sqrt b D\rceil\) and
\(B\lesssim bD^2\) forward. The remaining duration is at most \[
 C_R\sqrt b D+C_R(H+1/\rho_1+A_c+A_{\rm old}), \tag{I.35}
\] with leading constant independent of \(b\). All these duration
estimates apply up to the available endpoint.

\subsection{Revealing large scores and estimating old moments}

Use the scales \[
 n_0=D^{2.72},\quad n_1=D^{3.008},\quad r=D^{1.998},\quad
 \Delta_t=D^{.9995},\quad E=D^{1.002},\quad L_a=D^{1.3}. \tag{I.36}
\] In large rank let \(u_*\) denote the first time from \(s\) with
\(B\le n_1\), truncated at \(T\). In intermediate rank put \(u_*=s\). In
this and subsequent sections, bounds through a lower scale include its
first crossing, with negligible jump errors. In large rank let \(I\) be
the first \(\lceil D^{51}\rceil\) columns of the decreasing \(\chi_i\)
order. In intermediate rank take all columns. Call a row fine if it has
a score \(\ge D-D^{.56}\) in \(I\).

\textbf{Lemma 9 (conditional estimates).} In large rank \(I\) contains
all waiters at \(s\) and all hits within \(D^{10}\) before \(s\).
Throughout \(I\), \(M_i=D+O(\log D)\) in large rank. In both ranges
\(\log |I|\le D^{o(1)}\). On fine rows all other scores in \(I\) are
\(O(D^{.56})\). For fixed small \(c>0\) the specifications of entries
\(\ge cD\) in \(I\) by location and integer bin \(j_i\) satisfy \[
 \#\{\text{rows in a specification}\}\le\exp(D-\sum j_i+O_c(D^{.1})),\qquad
 \sum_{\rm specified}s_i\le D+O_c(D^{.1}). \tag{I.37}
\]

For the estimates below reveal every position with score \(>.95D\) and
its value, including absence marks elsewhere. Prescribe from this
revelation alone a family of tests, counting the set, the bounded
weights, the functions and their arguments jointly. For log family size
\(O(D^{.135}+\log D+H)\) we have on every sample, for each such test on
a set of size \(j\), \[
 \left|\sum_i w_i'(\phi_i-\mathbb E\phi_i)\right|\lesssim\sqrt{Dj}+D,\qquad
 \sum_{\text{any }z\text{ entries}}q_i^2\lesssim z\log(\exp(1)j/z)+D . \tag{I.38}
\] The subset is taken inside the set. Tests \(\phi_i\) are \(q_i^2\),
\(q_i^4{\bf1}_{q_i^2\le4D}/D\) and truncated scalar squares with
prescribed arguments. Expectations refer to the unconditioned normal
with the displayed test fixed. For fine rows on families of log size
\(O(D^{.135}+\log D+\log|I|)\) replace \(D\) under the square root by
\(D^{.56}\).

More generally for \(a\) selected rows, coefficients \(w_i'\) common to
them with \(|w_i'|\le A_0'\), \(\sum|w_i'|\le m'B\), the mean of the
absolute centred sums divided by \(B\) is bounded by \[
 C\left(\sqrt{A_0'm'J_r/B}+A_0'J_r/B+
 m'\sqrt{K_r/a}+m'K_r/a+D/B+D^{-28}\right). \tag{I.39}
\] Use bounded \(A_0',m'\), \(J_r=CD\) or \(CD^{.56}\) on fine rows,
\(K_r=C(\log D+\log |I|)\) on \(I\) and \(C(\log D+H)\) outside. Scalar
arguments can be arbitrary in the scalar domain per column, common
across rows. Use the two column costs on the respective domains
separately. A single term per row can be omitted. All assertions hold
simultaneously with probability \(1-o(1)\) for the families used below.

\textbf{Proof.} The large clock moves by \(O(D^{-38})\) in the preceding
\(D^{10}\) time units by (I.16). The all-row estimate following Lemma 4,
the winner comparison and the upper delay put the stated columns in
\(\{\chi_i\ge x(s)-O(D^{-2})\}\). By (I.18) and the old enclosure this
has \(O(D^{50})\) members. On the first \(2D^{51}\) deterministic
lightest columns all maxima are \(\le D+(C/2)\log D\) with high
probability by the density. A heavier column with maximum above
\(D+C\log D\) has all these statistics ahead of it by monotonicity of
(I.14). This proves the assertions on \(I\).

With high probability the revelation determines the maxima and \(I\) and
no row has two marks. Conditional on the revelation alone, the remaining
entries are independent normals restricted to score \(\le.95D\). Impose
all other events by intersection afterwards. The mean shifts for the
tests are exponentially small even summed over \(k\) for large \(P\).
The number of fine rows is \(\le\exp(CD^{.56})\) by a binomial upper
tail per column, valid simultaneously on all columns, and multiplication
by \(|I|\). A union gives the other score bound on \(I\). By (I.32) each
specification has bounded size for \(s_c<cD\). The number of choices has
logarithm \(O_c(\log D+\log|I|)\). Simultaneously over all columns the
marked count in bin \(j\) is at most \(\exp((D-j)_++O(\log D))\) by a
binomial upper tail with polynomial slack. On \(I\) the excess over
\(D\) is \(O(\log D+h)\) with \(h\) used only in intermediate rank. Use
this trial count for one marked entry, \(m\) trials otherwise, splitting
a straddling bin by mark status. Multiply by \(\prod C e^{-j_i}\) for
the unrevealed entries and apply conditional Markov with slack
\(\exp(CD^{.1})\). This proves (I.37), including the sum bound by
integrality.

Omitting marks, the centred log moment generating function of each test
is \(\le C\lambda'^2\) for small \(|\lambda'|\) by domination by
\(C(1+q_i^2)\). Exponential moments, the row counts and the subset union
prove (I.38), restoring a mark for \(O(D)\). For (I.39) take a rectangle
of \(a\) rows and \(z\) columns and arbitrary row signs. The signed sum
has log moment \(\le Caz\lambda'^2\). Mesh scalar arguments at
\(D^{-30}\). The log cost of choices, signs and meshes is bounded by
\(T_0=aJ_r+zK_r\). Exponential Markov and summation over sizes give a
simultaneous bound \(C(\sqrt{azT_0}+T_0)\). Integrate positive and
negative coefficient layers separately. Their integrated sizes are at
most \(m'B\) in sum and integrated square roots at most
\(C\sqrt{A_0'm'B}\). Divide by \(aB\) and restore or omit a position for
\(O(D/B)\). The mesh error follows from the scalar derivative. In
particular the column selection cost \(m'\sqrt{K_r/a}\) depends on the
total absolute weight. A small maximum alone gives no reduction in that
term. \(\square\)

\textbf{Lemma 10 (age kernel).} For \(0\le v<t\) define \[
 K_t(v)=\frac{\mathcal R(t)}{2\theta\int_v^t\mathcal R}. \tag{I.39a}
\] At diverging age \(a=t-\sigma_i\) through \(T\), \[
 b_i(t)=(1+o(1))K_t(\sigma_i). \tag{I.40}
\] The relative error is \(O_b(D^{-.024})\) for \(a\ge L_a\), and
\(O_b(D^{-1})\) in large rank for \(a\ge D^{10}\). In large rank also \[
 \mathcal R(v)/\mathcal R(t)=1+o(1)\qquad(s\le v\le t\le T). \tag{I.41}
\]

\textbf{Proof.} The pole equation for \(a_i-p_i\) after hit has damping
\(2gp_i\ge.2g\) and forcing bounded by \(C(|l|+b_i+|f_i^p|)\) apart from
the small jumps. Thus the absolute error is
\(O((1+a)^{-1}+\sup|l|+1/\inf B)\) with negligible injection costs. From
(I.11), up to a relative \(O_b(1/D)\) by (I.24),(I.34) and cumulative
log jumps, \(b_i(t)\) equals \[
 \frac{p_i(t)^{1/g}\mathcal R(t)}
 {\mathcal R(\sigma_i)/w_i(\sigma_i)+2\theta\int_{\sigma_i}^t\mathcal R(v)p_i(v)^{1/g}\,dv}. \tag{I.41a}
\] Here \(w_i=b_i p_i^{-1/g}\) as in (I.11). The integral without pole
factors is \(\gtrsim a\mathcal R(t)\). Replacing pole factors in the
denominator by \(a_i^{1/g}\) and dropping the initial term costs
relatively \(O(a^{-.6}\log(2+a))\) by Lemma 3 and the initial face. The
factors cancel to the stated precision by Lemmas 4 and 5.

In large rank only \(O(D^{125})\) moments at \(s\) exceed \(D^{-75}\).
The others have diverging age by (I.8) and bounded log speed with
negligible losses. On them \(p_i=a_i+o(1)\) and
\(\int_s^T b_i\lesssim D^{-75}D^{52}\). Their log ratios thus equal
\(\log(\mathcal R(v)/\mathcal R(t))+o(1)\) by (I.11). The exceptions
each cost \(O(\log D)\) by (I.13) and Lemma 3. Since
\(\int_s^T n_o=o(1)\) by (I.16),(I.34), geometric averaging in (I.9)
yields \((\nu/\theta-1)\log(\mathcal R(v)/\mathcal R(t))=o(1)\).
\(\square\)

For later layer integrals note that for \(v_*\le t-L_a\) and
\(\ell=1,2\), \[
 k K_t(0)^\ell+\int_0^{v_*}h_v\,d(K_t(v)^\ell)\lesssim B(t). \tag{I.42}
\] The coefficient on line \(i\) is \(K_t(\min(\sigma_i,v_*))^\ell\).
For early hits use (I.40). For later hits the clipped denominator
includes the integral from hit and dominates the initial term in (I.11)
up to constants, using the unit before hit if available after \(v_*\),
otherwise the unit following hit. For waiters use (I.8) and
\(K_t(v_*)\lesssim1/(t-v_*)\).

\textbf{Lemma 11 (centred sums outside the order).} For \(s\le t\le T\)
consider centred sums with weights \(b_i^\ell\), \(\ell=1,2\), in
(I.38), including scalar squares at \(C_i(t)\) or frozen at \(s\). On
\(I\) use (I.39). On its complement in large rank the corresponding
worst average divided by \(B\) is bounded by \[
 O_b\left(D^{-3}+D^{-1}(\sqrt{D/a}+D/a)+
 \sqrt{D^{-12}J_r/B}+D^{-11}J_r/B+D/B+D^{-28}\right). \tag{I.43}
\]

\textbf{Proof.} All these outside columns hit by \(v_0=s-D^{10}\). Use
the layers in (I.42) restricted to the complement of \(I\), clipped at
\(v_0\). For scalar squares prescribe the revealed parameter
\(z_{\chi,i}=\min(1.8/D,a_i^2\chi_i/D^2)\). On each old layer compare
\(U(v)\setminus I\) with its enclosing prefix minus \(I\). By (I.38) and
the old band and subset estimates the error relative to
\(h_v\gtrsim D^{50}\) is \(O(D^{-4}\log D+D^{-25}+\sqrt{D/h_v})\) on
every row. Use the full enclosing prefix for deletions and \(4D\) per
arbitrary addition. The baseline uses (I.38) directly. By (I.42) these
kernel sums have normalized centred errors \(O(D^{-3})\), also for raw
squares. By the large all-row refinement, the delay, (I.9) and the local
learned integral, \[
 |C_i(t)-z_{\chi,i}|\lesssim D^{-4}+D^{-10}\log D/n(t). \tag{I.43a}
\] Indeed the old cap and hit clocks differ by \(O(D^3/N_s)\), and after
\(s\) the moment is \(O(D^{-10})\) by (I.9). Clamping is inactive on
these old hit clocks. The derivative \(CD q_i^2\) and the raw sum give
cost \(O(D^{-3})\), also for the frozen value. Finally the actual age
expansion error in (I.40) is a signed coefficient remainder of maximum
\(O_b(D^{-11})\) and absolute sum \(O_b(B/D)\). Apply (I.39) with
\(K_r=C(H+\log D)\) to this remainder, giving (I.43). \(\square\)

The estimates for worst averages apply after integration by bounding the
average on a selected set by the integral of the pointwise worst
average. One can extend nonnegative error tests to the whole available
interval. Discarding the largest \(a\) integrated errors thus suffices,
even for rows stopped at different times. At both ends of each
successive halving of \(n\), including the final endpoint, use
(I.39),(I.43) on raw squares with \(a=r\). Outside \(O(r\log D)\) rows
\(L_q\asymp B\) on \([s,T]\), by (I.9) forward from the earlier endpoint
for the upper bound and towards the later endpoint for the lower bound.
On this set, after discarding \(O(r)\) more rows, \[
 \int_{x(s)}^{x(T)} |L_q/B-1|\,dx=O_b(D^{.51}). \tag{I.44}
\] Indeed the row term is \(O_b(D^{.5})\) and the inside column term
\(D^{.001+o(1)}\). Through \(s\) the raw integral is \(O(D^{-2})\) in
large rank by Lemma 4\textquotesingle s refinement, and \(O(D^{.03})\)
outside \(O(r)\) rows in intermediate rank by (I.39) with
\(D\sqrt{D/N_s}=D^{.02}\).

\subsection{Precision of cap times}

We first work through \(n\ge n_0\). On a waiter by (I.9),(I.10) and
Lemma 3, \[
 |D^2 C_i-a_i^2x|\lesssim D^2((1+H)/B(s)+(1+\log D)/n) \quad(t\ge s). \tag{I.45}
\] For earlier times use the first term. By (I.33) at a bin just below
\(D\) by a small fixed fraction, the clock can move only \(O(D^3/n_0)\)
after the comparison threshold while still waiting. Consequently
\(a_i^2x\le(1.5+\varepsilon')D\) for any required fixed small
\(\varepsilon'\) by choosing the bin and tolerances appropriately.
Before \(s\) use (I.19) plus delay. The absolute learned remainder in
\(D^2 C_i\) satisfies the same error bound by (I.9) and Lemma 3. Thus
\(|C_i|\le1.7/D\).

On the comparable rows satisfying (I.44), all scores \(\le.95D\) have \[
 |y_i|\le C(|q_i|+e^{-.9A_c}) \tag{I.46}
\] before cutoff on this part. In fact the excursion lower loss is
\(O(D/n+1/D+\varepsilon_b)\) by (I.29). Stop at a large multiple in
(I.46), so \(U_i=O(D/B)\). Integrating (I.30), or the upper modulus
equation with a tiny additive allowance at zero, gives fractional
inverse loss bounded by \[
 (1+o(1))\frac{(|q_i|+e^{-.9A_c})^2}{3D^2}
 \int_0^x(\alpha_i)_+ B/L_q\,dx . \tag{I.46a}
\] By (I.17),(I.44),(I.45) and comparability the integral is at most
\(1.53D\) even on learned axes, and \(1.53(1.9)/3<.97\). This proves
(I.46). A waiting leader before cap has \(Z^2\lesssim B/\gamma\) by its
transverse bounds. Hence \(\int_s^t U_i\lesssim\log D\) until cap or hit
by (I.30), since \(B\le D^{O(1)}\) there. Equations (I.30),(I.31) and
contraction give upper delay \(C_4D\) increasing \(C_4\) if needed.

When rows are discarded, exclude their actual assignment destinations
for implications from hits, and their leader columns and winner columns
for first cap timing. Each costs at most one column per row. Use the
first \textbf{nondiscarded} pre-hit cap \(\tau_i\), including earlier
ones, with infinity if absent. Off these column exceptions a hit
requires such a cap and the winner is available. The final discarded
rows and columns number \(O(r\log^C D)=o(D^2)\). Temporary larger
discards in the next two lemmas apply only to the estimates specified
there.

\textbf{Lemma 12 (preliminary timing).} Let
\(\overline C=\int C(w)d\mu/\int d\mu\), \(Y=y\exp\int_0^t\overline C\),
\(Z_Y=Z\exp\int_0^t\overline C\), \(P_j=3D^2/Y_j^2\). For leaders on
lines waiting at \(s\), through own cap or hit and \(n\ge n_0\), \[
 H_0(a_j^2x/D^2)P_j=\xi(q_j)-t_j(x)+\text{error}. \tag{I.47}
\] Ordinary error is \(O(D^{.16})\) outside \(O(r\log^C D)\) rows. Fine
error is \(O(D^{-.07})\) outside \(O(D^{2.65})\) rows. Include the old
history in intermediate rank even for lines already hit. In large rank
use the all-row refinement through \(s\). At the first nondiscarded cap
\(t_i(x(\tau_i))=\xi_i+O(D^{-.07})\) off the preliminary column
exceptions, with the upper inequality also on uncapped lines.

\textbf{Proof.} Write \(B_2=\sum b_i^2\). Through \(s\) use Appendix H
Lemma 13. After \(s\) the needed coefficients are \[
 B(f_i-\overline C)=\alpha_i m_4(C_i)/6-b_i B_2/(2B)+O(D^{-.09}),\qquad
 |\overline C|\lesssim1/B. \tag{I.48}
\] We prove the extension. Fix the continuum history. For
\(f_i^{\rm sc}=f(q_i,C_i)\) require each sum \[
 \sum b_i(f_i^{\rm sc})^2,\quad \sum b_i^2(f_i^{\rm sc})^2,\quad
 \sum(a_i-p_i)b_i^2(f_i^{\rm sc})^4,\quad\sum b_i(f_i^{\rm sc})^4 \tag{I.48a}
\] to differ from its independent Gaussian expectation by at most
\(BD^{-.12}\). Variance sums are \(O(B)\) by eighth moments and summands
are bounded by \(CD^2\). Bernstein\textquotesingle s inequality gives
exponent \(\gtrsim D^{2.72-.12-2}=D^{.60}\). Polynomially many time
points in \(D\) suffice by (I.34),
\(\sum|b_i'|+\sum b_i|p_i'|\lesssim B\), bounded scalar speeds and
negligible total jumps. Keep the old good-label test of Appendix H
(H.51) through \(s\). No union over sample rows or columns is needed
here. Bad retained labels cost a vanishing exponential times powers of
\(D\) in the normalized integrals by (I.25) and \(r_z\gtrsim B\).
Removed labels cost negligibly in the approximating independent
integrals by the score and grid probabilities and Gaussian moments.

On good retained labels stop the maximum absolute log ratio of
\(|z_i|/\sqrt{b_i}\) to \(|f_i^{\rm sc}|\) at \(.1\), omitting common
zeros, and call it \(E_1\). Put \(\varepsilon_D=D^{-.09}\). The first
sum gives \(r_z/B=1+O(E_1+\varepsilon_D)\) including the complement
\(O(D^2/B)\). Hence
\(B\int w_i^2w_j^2d\mu=b_i b_j(1+O(E_1+\varepsilon_D))\) for distinct
teachers by independent scalar integration, replacing one by
\(m_4(C_i)\) on the diagonal. Pair signs in \(V_i\) as in Appendix H
(H.13),(H.52). The cubic derivative term has coefficients \(1/2,1/6\)
off and on the diagonal. Its remainder after multiplication by \(B\)
costs \(O(D^2/B)+O(Bk e^{-cB/D})\) by the signed fourth moment and
\(J_4''(v)-v^2/2=O(v^4)\) near zero. Complement mixed terms cost
\(O(c_o)\). For \(L_b=\sum b_i u_i^2\) this gives \[
 BV_i/u_i=b_i L_b/2+O(E_1+\varepsilon_D+U_i). \tag{I.48b}
\] On good labels \(L_b=B_2/B+O(E_1+\varepsilon_D)\) by the second sum.
Radial integration gives \(BV=L_b^2/8+O(E_1+\varepsilon_D)\) and
\(Bu\cdot\nabla V=L_b^2/2+O(E_1+\varepsilon_D)\). Since
\(2J_4(v)-vJ_4'(v)=-v^4/12+O(v^6)\), the last two sums make \(BC(u)\)
common up to the same error, also in squared coordinate averages.
Averaging the teacher term gives \(\alpha_i m_4/6\) to that accuracy.
This proves (I.48) provisionally with \(E_1\) added. Subtract the half
moment and scalar log equations. The log ratio rate is bounded by
\(C(1+q_i^2)(E_1+\varepsilon_D)/B\). The old errors \(O(D^{-10})\) or
\(O(h^{-20})\) and cut log losses fit \(\varepsilon_D\). Since
\(D\lambda=O_b(1)\), Gronwall\textquotesingle s inequality proves
(I.48).

For a leader \(j\) let \[
 \begin{aligned}
 E_q&=B^{-1}+\sum_{\ell=1,2}\left|B^{-1}\sum_{i\ne j} b_i^\ell((f_i^{\rm sc})^2-1)\right|,
 \quad O_q=Z_{Y,o}^2/B,\\
 L_r&=\max_{i\ne j}\frac{|Y_i-f_i^{\rm sc}|}{1+|q_i|},\quad V_r=1+\max_{i\ne j}q_i^2
 \end{aligned} \tag{I.48c}
\] on transverse teachers, with \(Z_{Y,o}^2\) the complementary squared
contribution. Comparing the two weighted sums using (I.46) bounds
\(|Z_Y^2(1-U_j)/B-1|\) by \(C(E_q+L_r+O_q)\) and \(|L_b-B_2/B|\) by the
same plus \(CU_j\). For \(E_q>1\) use the direct upper transverse sum
\(O((1+E_q)B)\). In \(d\lambda\) units the cubic coefficient on
\(Y_i^3/6\) is \(\alpha_i B/Z_Y^2+O(D/B)\) and the linear coefficient is
\(-\alpha_i m_4/6+b_i(B_2/B-L_b)/2+O(\varepsilon_D+U_i)\). Subtract the
scalar equation in signed coordinates. The coefficient on \(L_r\) is
\(O(V_r)\) with bounded integral and \(V_rD/B=o(\varepsilon_D)\). Thus
\[
 L_r(t)\lesssim_b L_r(s)+\int_s^t[\varepsilon_D+V_r(E_q+O_q+U_j)]\,d\lambda+k^{-80}. \tag{I.49}
\] For \(P_j=O(D)\) the leading differential is
\(-D^2(B/Z_Y^2)(6G(u_j)/U_j)dC_j+P_j m_4(C_j)dC_j/3\). The product
\((B/Z_Y^2)(6G(u_j)/U_j)\) differs from one by \(O(E_q+L_r+O_q+U_j)\).
Multiplication by \(H_0(C_j)\) cancels the linear \(m_4\) term. The
principal integral is then \(-D^2 R_0(C_j)\) from reset. Use (I.45) in
primitive and multiplier, and Appendix H (H.28),(H.29) for the initial
value \(\xi(q_j)-\Lambda_j\) up to the start error. By (I.49), (I.30)
and \(Z_o^2\lesssim D\), the new error is bounded by \[
 C(b)\left(DL_r(s)+\varepsilon_D+D^2(1+\log D)/n+\int_{x(s)}^x E_q\,dx\right) \tag{I.50}
\] in addition to the earlier reciprocal error. At cap
\(P_j\lesssim D^2/B\). Before \(s\) use Appendix H (H.50),(H.54),(H.56)
with the same sums and the old tolerances. In intermediate rank
\(DL_r(0)\) costs \(O(D^{2.56}/k)\) on fine rows and \(O(D^3/k)\)
otherwise by the refined start estimate following (H.31a) there. The
residual \(o(h^{-15})\) fits. The earlier integrated estimate bounds
\(DL_r(s)\) too by (H.54) there. In large rank use the all-row bounds
following Lemma 4.

Apply (I.39),(I.43) to the integrated errors. Ordinary row cost
\(D\sqrt{D/n_0}=D^{.14}\) fits. On \(D^{2.65}\) fine rows the row and
inside column costs are \(D^{-.08}\) and \(D^{-.325+o(1)}\). The outside
remainder costs at most \(O_b(D^{-.825})\) from its column term. These
prove (I.47) with the indicated discards. At first cap the winner bounds
\(t_i\) above by \(\xi_i+O(D^{-.07})\). The arriving leader by coarse
timing has score \(\ge D-O(D^{.16}+\log D)\) in large or
\(\ge D-O(D^{.16}+h)\) in intermediate rank. Fine timing now gives the
opposite inequality. \(\square\)

\textbf{Lemma 13 (refined timing).} In (I.47) the fine error is
\(O_b(D^{-.016})\) outside \(O(r\log^C D)\) rows. The first cap
enclosure has this precision off the corresponding columns. In large
rank for \(x-x(s)\le C_*\log D\) and \(n\ge n_1\) it also has error
\(O(D^{-1.002})\) off \(O(D^{3.004})\) columns, for any fixed \(C_*\).
The latter exceptions are local to this estimate.

\textbf{Proof.} First consider the short large clock. Freeze \(Y/y\) and
the left multiplier of (I.47) at \(s\). By (I.29),(I.46) the change in
each transverse square of \(Y\) is at most \(C(1+q_i^4)\log D/D^2\) plus
negligible forcing. The initial transverse error costs \(O(D^{-3})\)
times the normalized sum of \(1+q_i^2\). Apply (I.39),(I.43) to the
frozen scalar squares, raw squares and \(q_i^4/D\) with the truncation
in Lemma 9, whose mean is \(O(1/D)\). For \(D^{3.004}\) fine rows the
two square root exponents on \(I\) are \(-1.224,-1.502+o(1)\) before
logarithms. Replacement of \(\alpha_j\), the complement,
\(\int U_j\,dx\) and the terminal value cost together
\(O(D^{-1.008}\log^C D)\) by the local bounds used in (I.45),(I.50). In
fact with the frozen scaling the leading derivative in \(dx\) is
\(-H_0(a_j^2x(s)/D^2)\alpha_j(B/Z_Y^2)6G(u_j)/U_j\) by (I.30), with
\(Z_Y\) using the frozen factor. The product \((B/Z_Y^2)6G(u_j)/U_j\)
differs from one by at most a constant times the transverse relative
error plus \(U_j\). At an arrival giving the first cap, preliminary
timing gives initial \(P_j=O(\log D)\), and (I.29) preserves that bound.
For an uncapped winner only thresholds within \(O(\log D)\) or earlier
need testing, and the large all-row estimate at \(s\) excludes a
substantially earlier one. Thus the linear cost is \(O(\log^2 D/D^2)\).
Keep the frozen multiplier in the leading term since \[
 t_j'(x)=a_j^2 H_0(a_j^2 x(s)/D^2)+O(\log D/D^2) \tag{I.50a}
\] in the tested range. The winner and arriving leader therefore give
the asserted short enclosure. The same calculation through
\(n\ge D^{3.2}\) on \(D^{2.65}\) rows has exponents
\(-1.32,-1.325+o(1)\) and terminal and integral exponent \(-1.2\) up to
logs. It gives preliminary short precision \(D^{-1.07}\). In these
arguments one can remove the additional leader columns of the rows
failing the estimate, retaining the first cap defined using the smaller
basic discard set. If that first arrival were removed its leader column
would already be excluded.

We next approximate the actual coefficients on \(I\) through
\(n\ge n_0\). Write \(P_x=\{i:\xi_i\ge t_i(x)\}\). Beyond the short
clock in large rank this set and its fixed enlargements lie among the
first \(2D^{51}\) deterministic lightest columns for sufficiently large
\(C_*\). Indeed every heavier weight must have
\(t_i(x(s))\ge1.5D-O_R(\log D)\), since otherwise all those light
columns would be ahead of the crossing threshold by their maxima,
contradicting the enclosure at \(s\). Now use (I.14) and the upper bound
on \(\xi_i\). Apply (I.18) on this fixed list with \(O(\log D)\) in
place of \(H\), by using its own size in the survival cutoff. Intersect
with \(I\) as needed. In intermediate rank refine the argument and shift
spacing in (I.15) and in the unshifted test to \(D^{-.10}\), keeping the
delay bins. Enlarge outward shifts by the full delay rounding error
\(O(h^{-17})=O(D^{-.085})\) as well as a mesh step. The log cost remains
\(O(h^{27})\). The proof of (I.18) applies with these rounding errors.

Off preliminary exceptions, the uncapped set differs from \(P_x\) only
in a band of width \(O(D^{-.07})\) after the short clock or in
intermediate rank after \(s\). The uncapped set here means the lines
without a nondiscarded pre-hit cap. Its good part is contained in
\(U(t)\). For columns hit before \(s\) use the earlier squeeze. The band
fraction is \(O(D^{-.07}(\log D+D^{.005}))\) and the additive cost
\(O(D^{2.65}+D^{1.1})\). Absorb the fractional error against the larger
count. Thus the difference is \(O(D^{-.06}B)\) and the prefix has size
\(O(B)\). On the short large clock through \(n\ge D^{3.2}\) the
preliminary short precision gives the same fractional estimate with
additive \(O(D^{2.65}+D^{1.1})\) since \(HD^{-1.07}\le D^{-.07}\). For
intermediate times before \(s\) use (I.15) for \textbf{waiters}, with
(I.20) outside the preliminary exceptions. Indeed all pre-hit arrivals
are within \(O(h^8)\) in clock from the first cap, qualify by the coarse
bound and then have scores \(\ge D-Ch^9\). The delay displacement
\(O(D^2 h^9/N_s)=O(D^{-.915})\) fits. This gives the same
\(O(D^{-.06}B)\) difference for the delayed sets.

We construct for \(\ell=1,2\) a positive approximation to \(b_i^\ell\)
on \(I\). All its layers have locations fixed by the revelation and the
finite families just described, with arbitrary nonnegative mixing
weights. First represent waiting weights by \(a_i^\ell\) on the
unshifted prefix after \(s\), using zero during the short large clock,
and on an outward rounded delayed set before \(s\) in intermediate rank.
Use the refined mesh of the preceding paragraph for this set. In large
rank the prefixes intersected with \(I\) have at most \(|I|+1\)
locations, including on the old layers below. The short clock costs
\(O(\log D)\) in integrated relative absolute weight. Elsewhere the
prefix error just proved applies. To replace uncapped lines by waiters
on a dyadic block of running minimum \(n'\) pay \(O(D^3/n')\) in \(dx\)
on the first \(C_4D\) ordinary time using bounded relative mass.
Thereafter at most \(O(n')\) distinct waiters can contribute, each
capped for at most \(C_4D\) time, also for pending hits. Divide by \(B\)
and multiply by speed \(O(D^2/n')\). This gives the same bound. The
common terms and individual pole terms in (I.10) cost
\(O(D^2(1+\log D)/n_0)\) after \(s\) by nesting on these blocks, and
\(O(D^2(1+H)/N_s)\) before \(s\) in intermediate rank. These are
estimates of absolute coefficient sums divided by \(B\). Before \(s\) in
intermediate rank the entire learned part already costs \(O(D^{-.024})\)
relatively by Lemma 4\textquotesingle s shell bounds.

For \(t\ge s\) add the clipped layers of (I.42) through \(v_*=t-L_a>0\),
restricted to \(I\), with the following choices.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For \(v\le s\) use the old outer sets in place of \(U(v)\). The
  absolute count error is \(O(D^{-.024}h_v)\) by Lemma 4, including the
  \(D^{24}\) or \(D^{2.8}\) arbitrary misses relative to the
  \textbf{full} old count. Hence the integrated layer error is
  \(O(D^{-.024}B(t))\) by (I.42).
\item
  On new large layers while \(n(v)\ge D^{3.2}\) replace hits by caps and
  use the preliminary prefixes, including the stronger short estimate.
  For a good line waiting at \(s\) the clipped hit argument changes by
  at most \(C_4D\), using \(\max(s,\tau_i)\), also if hit is pending.
  Since \(d\log K_t(v)/dv\lesssim1/(t-v)\) by (I.41), relative cost is
  \(O(D/L_a)\). The prefix count error is \(O(D^{-.06})\) times the
  uncapped count plus \(O(D^{2.65}+D^{1.1})\). Integrating costs
  \(O(D^{-.06}B(t)+(D^{2.65}+D^{1.1})/L_a)\) by (I.42), including
  exceptional lines. Omit later layers and all new intermediate layers.
  By nesting at most \(O(D^{3.2})\) lines remain there, so omission
  costs \(O(D^{3.2}/L_a)\).
\item
  For age at least \(L_a\) use (I.40). For smaller ages count actual
  recent learned mass and the entire artificial clipped contribution on
  \(U(t-L_a)\) as errors. Each has bounded relative mass by (I.42) or
  definition. Discard the first \(2L_a\) ordinary time of each dyadic
  block in this estimate, at cost \(O(D^2 L_a/n')\) in \(dx\).
  Subsequently only \(O(n')\) distinct recent hits can contribute for at
  most \(L_a\) each, giving the same integrated bound as for capped
  waiters with \(L_a\) in place of \(C_4D\). The artificial part then
  costs \(O(1/L_a)\) relatively. After summation and division by \(D\)
  this gives \(O(D L_a/n_0+1/L_a)=O(D^{-.42})\).
\end{enumerate}

The resulting approximant has bounded entries, total weight \(O(B)\) and
bounded total mixing measure by (I.42), the count estimates and
\(K_t(v_*)\lesssim1/L_a\). For the signed remainder of relative absolute
sum \(m'\) we have \[
 m'=O(1),\qquad D^{-1}\int m'\,dx=O_b(D^{-.024}). \tag{I.51}
\] This includes the earlier intermediate portion. On fine rows we can
use raw centred squares on \(I\) here. Indeed truncate
\(f(q_i,C_i)^2-q_i^2\) at \(q_i^2\le C D^{.56}\) and multiply by
\(D^{.44}\). By the scalar equation the result is dominated by
\(C(1+q_i^2)\), with polynomial derivative allowing the same mesh (or
spacing \(D^{-32}\)). The discarded mean is exponentially small in
\(D^{.56}\), all transverse entries in \(I\) pass this truncation and
the leader is omitted. For the weighted sums this replacement changes
only the centred test, keeping the coefficients \(b_i^\ell\) unchanged.
Apply the proof of (I.39) to the scaled difference with actual weights.
Undoing the scaling gains \(D^{-.44}\) even on the \(D^{.001+o(1)}\)
integrated column term. Omission costs \(O(D/B)\) on the original scale.

On each approximating layer of size \(j\) apply the fine version of
(I.38) to raw squares, with weights \(1\) or \(a_i^\ell\), including
intersections with \(I\). Cauchy Schwarz over the bounded mixing measure
gives normalized error \(O(\sqrt{D^{.56}/B}+D/B)\). On the signed
remainder itself use (I.39) with \(J_r=CD^{.56}\), \(a=r\) and the full
factor \(m'\) on the column term. The row cost integrates to
\(O(D^{-.08})\) and the critical column cost is \[
 D^{.001+o(1)}D^{-.024}=o(D^{-.016}). \tag{I.52}
\] Outside \(I\) use (I.43). Rank the integrated errors afresh on all
eligible fine rows. The preliminary exclusions have only been used to
approximate coefficients. Equation (I.50) proves the final precision and
the winner and arriving leader give the corresponding enclosure.
\(\square\)

\subsection{Predicting hits from the remaining scores}

Use a grid of ordinary time spacing \(g_D=D^{.999}\) starting at
\(u_*\). In intermediate rank also use a grid from \(u_*-C_2D\) to
\(u_*\) for a sufficiently large fixed \(C_2\), including the left
endpoint. This lies after reset by (I.16). Use only points on the
available history through \(T\). At each grid point \(w\) record \(x_w\)
by rounding \(x(w)\) down at spacing \(D^{-3}\). For \(i\in I\) the
first proposed date is the first recorded passage \(t_i(x_w)\ge\xi_i\)
plus \(L_i\), with earlier passages clipped to the start and missing
passages infinite. At points \(w\ge u_*\) add the dates \[
 w+\frac{r_i(w)}{4\beta a_i},\qquad r_i(w)=\frac{3D^2}{2a_i^2x_w},
 \qquad r_i(w)\le D-3D^{.96}. \tag{I.53}
\] Keep \(i\) in \(P(t)\) strictly before its earliest date. Thus
\(P(t)\) is the set of lines in \(I\) whose earliest date exceeds \(t\),
also when \(t\) is beyond the grid.

\textbf{Lemma 14 (prediction).} For \(u_*\le t\le T\) in intermediate
rank and \(u_*+C_2D\le t\le T\) in large rank, off a common
\(O(r\log^C D)\) columns, \[
 P(t+\Delta_t)\subset U(t)\subset P(t-\Delta_t). \tag{I.54}
\] On every sample the centred square sums on \(P(t)\) with weights
\(1,a_i\) have error \(o(|P(t)|+D^2)\), and deleting \(O(r\log^C D)\)
entries costs at most this much in a lower bound.

\textbf{Proof.} We first give the two directions of the passage
estimate, then the mass comparison. Discard rows failing comparability
or (I.44) and the timing exceptions of Lemmas 12 and 13 at their final
sizes, including the relevant leader, winner and actual destination
columns as specified above. Only the final exclusions enter (I.54).

\textbf{Activation.} On a line waiting at \(s\) call the first pre-hit
occurrence of \(U_i\ge\rho=D^{-.1}\) or \(|y_i|\ge k\) before \(s\),
\(|y_i|\ge D^{60}\) from \(s\), an activation, using the modulus test
only before cutoff. A jump across the modulus uses the new value. The
square test applies on both parts. At the change of modulus threshold
also test the current value. An unactivated entry at cutoff remains
negligible by Lemma 6. On the good rows, \(D\int_0^T dt/L_q=O_b(1)\) by
comparability and (I.34). Thus scores below a sufficiently small fixed
\(cD\) stay within bounded multiples plus the additive error by (I.29),
and cannot activate. At a pre-hit activation \(z\) of an entry with
\(s_i\ge cD\), \[
 a_i^2 x(z)\ge 3D^2/(2s_i)-O_b(D^{.91}). \tag{I.55}
\] Indeed use (I.30) multiplied by \(D^2\). The terminal inverse is
\(O_b(D^{.1}+D^2/k^2+D^2/D^{120})\). The series factor \(1+O(\rho)\)
costs \(O_b(D^{.9})\). The lower excursion loss and initial error cost
\(O_b(1+D^3/k)\), and the linear integral is \(O_b(1/D)\). The raw
errors of (I.44) and the old bounds following it convert to inverse
errors by comparability. Replacing \(\alpha_i\) costs
\(O(D^2(1+H)/B(s)+O_b(\log D))\) by (I.45). These prove (I.55).

\textbf{Continuous passage.} Compare first to the continuous threshold
\(t_i(x)=\xi_i\). If \(t_i(x(z))\ge\xi_i\), including equality, the
passage has already occurred. No further score qualification is needed.
Suppose instead \(t_i(x(z))<\xi_i\). Then (I.55) excludes scores
\(\le.95D\) by a gap of order \(D\). Through \(n\ge n_0\) the ordinary
(I.47) at activation, with terminal cost \(O(D^{2.1}/n)\) or smaller at
the modulus stop, gives \[
 s_i\ge D-O(D^{.16}+\log D+h_{\rm int}),\qquad
 h_{\rm int}=h\ \text{in intermediate rank and }0\ \text{otherwise}. \tag{I.55a}
\] At lower scales refine the series cost in (I.55). Until activation
\(\int_s^z U_i\lesssim_b\log D\) by (I.30) and the modulus stop. Before
\(s\) use the sole leader bound \(O(\log M)\) and the old minimum \(B\).
Thus the series correction costs \(O_b(D^2\log D/n+D^2\log M/B(s))\)
since \(B/Z^2\) is bounded. The terminal cost, (I.44) and the other
errors now give \(s_i\ge D-O_b(D^{.51}+\log D+h_{\rm int})\). Both
estimates qualify the row as fine. These score implications concern only
activations strictly before the continuous threshold.

Below \(n_0\) the fine error needed in (I.47), while \(a_i^2x\le1.53D\)
and up to cap or hit, is \[
 C(b)\left(1+\log^2D+D\sqrt{J_r/n}+D J_r/n+D^{.001+o(1)}+
 D^2\log D/n\right),\qquad J_r=CD^{.56}. \tag{I.56}
\] To prove it retain (I.49),(I.50) through the last upper scale. On
\(I\) transverse scores are \(O(D^{.56})\). Outside \(I\) they are
\(\le.1D\) and already learned at \(s\). They satisfy (I.46) through
\(s\) and stay bounded multiples thereafter by the cubic comparison
since \(\int_s^T b_j|a_j-p_j|\lesssim_b\log D\) and
\(L_q\gtrsim_b D^2\). On \(I\) use (I.29) and (I.34) for the small
transverse scores. Extend the transverse scalar comparison on \(I\) to
\(|z|\le C'(b)/D\) covering all primitives, with the normal restricted
to \(q^2\le c'D\) and \(c'C'(b)\) small. As in Appendix H Lemma 3 the
cubic inverse loses at most \(c'C'(b)/3+o(1)\), the fourth moment stays
bounded and the second moment stays one. On common labels through
\(1.7/D\) the normalization and omitted fourth moments differ
exponentially little. Subtract the two equations for the ratios to \(q\)
and apply Gronwall with coefficient \(O_b(D)\) on length \(O(1/D)\),
using bounded Gaussian fourth moments for the difference of the means.
Thus the change on transverse labels is negligible. Outside \(I\)
primitives move by \(O_b(\log D/D^2)\) after \(s\) and the original
scalar suffices.

In (I.49) replace \(\varepsilon_D\) by \(C(b)\) since
\(Bf_i,BV_i/u_i,B\overline C\) are bounded and the transverse series
error costs \(O(D^2/n)=O_b(1)\). This source and the leader linear term
each cost \(O_b(1)\) in the final reciprocal. Before cap the polynomial
transverse upper bound still gives \(\int_s^t U_i\lesssim_b\log D\). Use
(I.39) also on the extended scalar family by the same domination and
mesh, and (I.43) outside. Ranking the worst \(r\) rows on each dyadic
prefix proves (I.56). The threshold itself is within the stated local
clock range by (I.14) and the maxima on \(I\).

From activation before continuous passage, the positive shortfall in
\(t_i\) is bounded by the appropriate fine error plus terminal inverse,
since \(\xi(q_i)\ge\xi_i\). Convert to forward time using
\(x'\gtrsim D^2/n\) by (I.9) with \(n\) at activation. Conversely at
continuous passage the uncapped waiting winner\textquotesingle s
remaining reciprocal is bounded by the error there. Here
\(Y_j/y_j=1+O_b(1/D)\), so the same upper bound up to a constant holds
for \(3D^2/y_j^2\). After that point \(Z_{-i}^2\lesssim_b n\) by the
transverse bounds and forward comparison. Until cap
\(Z^2\le Z_{-i}^2/\gamma\), so (I.30) with an integrating factor forces
cap within \(C(b)n/D^2\) times that reciprocal error in scaled units.
This uses the scale at passage even if travel crosses a scale boundary.
At a clipped left endpoint use the same upper estimate there if the
threshold is already past and the winner uncapped. In the intermediate
pre-\(s\) window use the current \(B\) in place of \(n\) in this
conversion. It is \(\lesssim D^{3.005}\) by (I.16). For an activation
earlier than the window with a shortfall still present at the left
endpoint, carry the shortfall forward by monotonicity and use the scale
at that endpoint. In the large window from \(u_*\) with positive
remaining time use \(B\lesssim n_1\). On the upper scales the cost is
\(O(D^{-.016+3.008-2})=O(D^{.992})\). On lower scales the powers from
(I.56) after conversion are at most \(.72\) up to logs, \(.64\),
\(-.44\), \(.721+o(1)\) and logarithmic, respectively. The activation
terminal term costs \(O_b(D^{.1})\).

\textbf{Rounding.} Only now pass to the grid. After a continuous
crossing the rounded clock needs at most \(O(D^{-3+3.008-2})\) extra
ordinary time to cover rounding down, then at most two spacings for the
next record, allowing the change of grid at \(s\) in intermediate rank.
A passage before the window is clipped on the left. If the threshold was
already reached at activation, this same rounding bound applies directly
from activation in the window. All these times are \(o(\Delta_t)\). The
winner estimate is taken at continuous passage even when the first grid
point beyond it has a large overshoot. Bounds on a required later record
assert its existence only if the corresponding time is available.

\textbf{Rows for lower scores.} For the required integer bins
\(j\asymp_b D\), \(j\le D-D^{.96}\) there are at least
\(m\exp(-j-O(\log D))\) rows per tested column with score in
\([j,j+1]\), transverse scores \(O(\log^2D+\log|I|)\) on \(I\), and
\(\le.1D\) outside. For a bin above \(.95D\) require the lower count
first by a binomial tail on all columns, then condition on the
revelation. The other entries are unmarked and the conditional
probability of a transverse score failure is \(o(1)\) by the union bound
\(C|I|e^{-C'(\log^2D+\log|I|)}+Ck e^{-.1D}\). Below \(.95D\) use the
\(m(1-o(1))\) wholly unmarked rows, available by
Markov\textquotesingle s inequality, with independent truncated entries.
Use a half interval on one side at a straddle. Conditional binomial
estimates across rows suffice since the smallest mean is
\(\ge\exp(D^{.96}-O(\log D))\). The same estimates hold in intermediate
rank with \(I\) the full list.

Require also that the raw transverse sum after \(s\) differ from \(B\)
by at most \(D^{-.12}B\). On a polynomial mesh in \(D\) in this
interval, (I.39),(I.43) with \(D^{10}\) rows give worst average
\(o(D^{-.12})\) including omission of one entry. Interpolate by
\(\sum|b_i'|\lesssim B\), the square bound and negligible jumps. At each
mesh point, \(D^{10}\) failures at half tolerance would contradict the
average bound. This removes only polynomially many rows along the
realized path. Include the comparability exclusions of (I.44), so that
the transverse sum, after subtracting one \(O(D)\) entry, is also
bounded below by a fixed multiple of \(B\) through \(s\) and afterwards.
Require the old integrated raw estimate of (I.44) and the fourth sum
estimate below, also losing only polynomially many. The counts still
hold.

On a still waiting designated line, transverse lifts satisfy bounded
multiples as above, including the learned bound outside \(I\). By
integration of (I.29) their squared moduli differ from \(q_\ell^2\) by
\(O_b((1+q_\ell^4)/D+\varepsilon_b q_\ell^2)\) with negligible additive
error. For the fourth sum use Appendix H (H.35) with \(D^{10}\) rows
through \(s\), and (I.39),(I.43) thereafter on \(q_\ell^4/D\) truncated
as in Lemma 9. Omit the designated term for \(O(D/B)\). The integrated
cost including the mean is \(O_b(D^{.51})\) off polynomially many rows.
Thus \(\int (Z_{-i}^2/B-1)_+dx=O_b(D^{.89})\) by the raw tolerance,
Appendix H (H.50) for the old complement and (I.29) afterwards. Before
\(U_i=\rho\), use \(Z^2\le Z_{-i}^2/(1-\rho)\), \(1/(1+v)\ge1-v_+\) for
\(v>-1\) and \(6G/U_i\ge1\) in (I.30). Replacing \(\alpha_i\) by (I.45)
and using the initial errors as in (I.55) gives the reverse inequality
\[
 a_i^2x\le3D^2/(2j)+O_b(D^{.91}) \tag{I.57}
\] until that square or hit. Travel from \(\rho\) to cap costs
\(O_b(D^{.1})\) by the argument of Lemma 8 with the forward transverse
bound. No transverse assignment or cutoff intervenes.

On every waiter at \(s\), (I.19) and the old delay give
\(t_i(x(s))\le1.5D+O(\log D+h_{\rm int}^8+h_{\rm int})\). Thus these
bins cannot have capped earlier by the old large all-row or intermediate
ordinary estimate, removing polynomially many rows, even if the winner
was discarded. Nonleaders were excluded by the old separation estimate.
A row formerly in the background is followed from reset.

For these rows and fine winners capping from \(s\), the squared norm
\(Z^2\) at cap is between \(c(b)D^2\) and a power of \(D\) by the
transverse bounds. Hence (I.30) gives \(\int U_i=O_b(\log D)\) from
reset. The transverse fourth sum has bounded integral by its maximum
square \(O_b(D/B)\) and (I.34). At reset \(r_z/Z^2=(1+o(1))/m\), so
(I.31) gives cap mass at least \(D^{-C(b)}/m\). The log gain from cap
through hit is \(4\beta a_i\) times duration up to \(O_b(\log D)\) by
Lemma 3, including contraction. Choose \(C_R A_c\) below the minimum
relevant growth time, a fixed positive multiple of \(D\) by (I.34).
Assignment time then needs no addition to the growth time.

At a qualifying \(w\) in (I.53) take \(j=\lceil r_i(w)+D^{.96}\rceil\).
The reciprocal threshold decreases by \(\gtrsim_b D^{.96}\), exceeding
the error of (I.57), so these rows have reached \(\rho\) by \(w\) if
still waiting. Summing their assigned masses forces hit by \[
 w+r_i(w)/(4\beta a_i)+O_b(D^{.96}+D^{.1}+\log D). \tag{I.58}
\] Using the single winner gives the first date as an upper deadline up
to \(o(\Delta_t)\) by the passage estimate. Earlier intermediate caps
give an upper delay of \(L_i+O(h+H+1)\) even across \(s\) by (I.31) and
contraction, since both assignment allowances fit strictly inside that
growth time. Old large caps force hit within \(C_4D\) and are covered
before the large test window. This proves the right inclusion of (I.54).

\textbf{Lower dates.} In large rank any line of \(I\) hit or capped by
\(u_*\) off the final exclusions has
\(t_i(x(u_*))\ge\xi_i-O(D^{-.016})\) by the cap enclosure. Hence its
recorded first date is past by \(u_*+C_2D/2\) if available. A
pre-\(u_*\) activation on a waiting destination without a cap there has
a sole leader by (I.46). The winner bound up to first cap and movement
\(O(D^3/n_1)\) until hit give \(t_i(x)\le\xi_i+O(1+D^3/n_1)\) while
waiting through \(u_*\). Thus ordinary timing at activation makes this
leader fine even if its continuous passage is past. The terminal inverse
and fine estimate give the same passage bound at \(u_*\). From square
activation the transverse argument of Lemma 8 gives travel in
\(O_b(D^{.1})\) unless hit occurs first. The modulus \(k\) before \(s\)
or \(D^{60}\) later already forces cap by transverse support on a
waiter. This puts hit before the test window for large enough \(C_2\).
If the line has already hit by \(s\) only the cap enclosure through
\(s\) is needed. For a hit after \(u_*\) but before the test window we
also apply the calculation below at the hit itself.

In intermediate rank a cap before the grid starts forces hit by \(s\).
Its threshold shortfall at the left endpoint is bounded by the fine cap
error by monotonicity, so its clipped date is past by \(s\). Within the
preceding \(C_2D\) window use the continuous estimates and forward
speed, also when the passage falls after the cap. For contributions
capped by \(s\), the proof of (I.20) with the final exceptions gives at
an observed hit \(t\) an upper bound on their total assigned mass \[
 \exp(-D+4\beta a_i(t-\tau_i)+O(h^9+H)). \tag{I.59}
\] Indeed the \(O(h^8)\) clock movement through the earlier arrivals and
coarse then fine timing give the same score count, and (I.31) continues
their cap gain across \(s\). This covers hits through \(s\) as well. If
a destination was activated before \(s\) but capped later, (I.19) with
delay and coarse timing at activation give score at least
\(D-O(h^9+D^{.16}+h)\). Its gain to \(s\) before cap is \(O(H)\) by
(I.30),(I.31). Use \(z=s\) for the subsequent charge. The original
passage has occurred or has at most the fine shortfall at that
activation.

Consider contributions assigned to \(i\) through its observed hit at
\(t\) that remain to be counted. On each row the destination has an
activation with \(s_i\ge cD\). Every other score is \(\le(1-c/2)D\) by
(I.32), taking \(\delta_0<c/4\). The inverse comparison proving (I.46),
using (I.17),(I.19) and the old delay, gives fractional loss at most
\((1-c/2)(1+o(1))\) on those other entries through \(s\), even on
learned axes by (I.9). Thus there is no earlier competing cap or
activation. Learned entries at \(s\) remain bounded multiples by Lemma 3
and the cubic comparison on \([s,T]\). These statements also exclude a
prior cap on another axis of a row contributing to \(i\). At \(s\) only
a waiting leader can have a large lift, and before cap its norm is
bounded by the transverse norm times a cap constant. Thus
\(Z^2(s)\le D^{O(1)}\) in large rank by (I.16) and
\(L_q(s)\lesssim B(s)\). In (I.31), \(2J_4(v)-vJ_4'(v)\le0\) by the
series, \(\int\max(p_i-a_i)_+\lesssim1\) and the field errors integrate
to \(o(1)\). Consequently \(r_z(s)\le D^C/m\) in large rank. In
intermediate rank \(e^{O(H)}/m\) suffices. This estimate includes
previously diffuse rows.

On \([s,T]\) entries below \(cD\) and the bounded learned lifts together
cost \(O_b(1)\) in the integral of the positive fourth order terms by
the maximum square bound, (I.34) and the normalized cutoff estimate.
Each of the bounded number of other large entries costs \(O_b(\log D)\)
before activation while waiting, by (I.30) with the \(D^{60}\le k^{21}\)
modulus stop. This stop exceeds the pre-cap bounds at \(s\). After hit
the cost per such entry is \(O_b(\log D)\) by Lemma 3. The common
positive terms in (I.31) on this part have the same bound.

In large rank no other entry can activate while waiting before \(u_*\),
since (I.45) and (I.33) give \(a_j^2x\le(1.5+c/10)D\) there and
\(1.5/(1-c/2)>1.5+c/10\) in (I.55). For each competing activation at
\(z_j\) after prediction starts take the bin
\(\lceil s_j+5D^{.96}\rceil\) on that line. Its fixed gap below \(D\)
ensures availability. By (I.55),(I.57) the bin rows have reached
\(\rho\) by \(z_j\) if still waiting. The mass argument of (I.58) bounds
the full charge at rate \(4\beta a_j\) from activation until hit or the
current charge endpoint by \[
 s_j+O_b(D^{.97}). \tag{I.60}
\] Only activations while the competing line is still waiting require
this charge. It uses no winner estimate on that line, even if its winner
was discarded.

On the destination pay \(4\beta a_i\) from \(z\) through the hit,
including pole growth after assignment. All competing waiting
activations occur in \(I\). Group the rows by (I.37), specifying all
scores \(\ge cD\) there. In the log sum the \(-D\) from the initial mass
cancels \(D\) in the count. The other charges (I.60) cancel against
their negative bin counts up to bounded floor errors and
\(O_b(D^{.97})\) per entry. The number of entries is bounded and the log
number of specifications is \(o(\Delta_t)\). Bound each group by its
largest contribution times its count. Since the hit total including
incoming masses is at least \(.1\), either (I.59) accounts for at least
\(.05\) or some contributor satisfies \[
 4\beta a_i(t-z)\ge s_i-o(\Delta_t). \tag{I.61}
\] In the first case use the first cap and its passage bound. In the
second, for \(s_i\ge D-10D^{.96}\) the first recorded passage is by
\(z+o(\Delta_t)\) when needed, by the continuous comparison and
rounding. Otherwise the next grid point \(w\) exists by (I.61), since
\(t-z\gtrsim_b D\). By (I.55), \(x(z)\asymp_b D\) and
\(r_i(w)\le s_i+O_b(D^{.91})\le D-3D^{.96}\). Thus (I.53) gives a date
by \(t+o(\Delta_t)\). This also explains why a history ending inside a
grid cell causes no missing record in the lower bound. We have proved
the left inclusion in (I.54).

\textbf{Number of possible predictions.} For any test time retain only
the last \(C_3D\) units of grid history preceding it, with \(C_3\)
sufficiently large. When dropping older points keep a first point still
more than the maximum delay plus \(D\) back. A prior first passage is
detected there by monotonicity. Earlier qualification for (I.53) implies
qualification there too, with date already past. Record origins,
eligibility for added dates and truncation. If the grid ends before the
window, retain its last point and flags. No future point is used. There
are \(O(D^{.001})\) points in a record of rounded clocks with
\(O_b(D^4)\) choices per value. Given the revelation and each fixed
record, the exact dates relative to its first point are determined. Use
all \(\le |I|+1\) nested threshold sets including both limits. With two
grid origins do this separately and intersect. Thus the log cost is
\(O_b(D^{.001}\log D+\log |I|)=o(D)\). This counts literal sets at exact
test times without rounding dates. Apply (I.38). The error
\(O(\sqrt{D|P|}+D)\) and the deletion cost \(O(z\log(\exp(1)|P|/z)+D)\)
for \(z\le\min(|P|,Cr\log^C D)\) are \(o(|P|+D^2)\). This finishes the
proof. \(\square\)

\subsection{A signed reciprocal bound on every sample}

\textbf{Lemma 15.} Through \(T'=\max(s,T-10\Delta_t)\), on every sample,
\[
 L_q(t)\gtrsim_b D^2,\qquad
 \int_0^v\frac{dt}{L_q(t)}\le\lambda(v)+o_b(1/D)\qquad(0\le v\le T'). \tag{I.62}
\]

\textbf{Proof.} Through \(s\) use (I.16),(I.17). We prove the rest
separately in the two ranges. Only a signed bound on prefixes is
asserted.

\textbf{Intermediate rank.} Put \(v_0=s-D^{.97}>0\). Call lines hit by
\(v_0\) old. By (I.16) there are
\(O(D^{2.96}+D^{2+.005+.97})=O(D^{2.975})\) other lines. For \(t\ge s\)
use (I.40) on the old lines. Integrate the increasing kernel with
baseline at zero on \(U(v)\setminus U(v_0)\) for \(v\le v_0\). By Lemma
4, for \(A=U(v)\) and \(C=U(v_0)\) the sample sum on \(A\setminus C\) is
at least \((1-O(D^{-.02}))|A\setminus C|-O(D^{-.02})|C|\). The
subtraction costs \(O(D^{2.975-.02-.97})=O(D^{1.985})\) since
\(K_t(v_0)\lesssim D^{-.97}\). Hence the old part of \(L_q(t)\) is at
least \((1-o(1))B_{\rm old}(t)-o(D^2)\), where subscripts restrict the
sums. At \(w=t+8\Delta_t\le T\) the denominators in (I.40) increase,
giving
\(B_{\rm old}(w)\le(1+o(1))\exp(2\theta\int_t^w l_+)B_{\rm old}(t)\).

Other lines hit by \(t+5\Delta_t\) contribute
\(O(D^{2.975}/\Delta_t)=o(D^2)\) at \(w\). On every line
\(b_i(w)\le a_i+o(1)\) by the damped upper drift of \(b_i-a_i\) in (I.7)
with nonpositive pole term and \(\sup |l|=o(1)\). Those waiting through
\(t+\Delta_t\) have \(b_i(t)=a_i+o(1)\) by (I.10) and backward pole
growth. Off the common exceptions \[
 U(t+5\Delta_t)\subset P(t+3\Delta_t)\subset U(t+\Delta_t). \tag{I.62a}
\] Apply Lemma 14 with weights \(a_i\), removing exceptional entries,
including any old entries in the prediction. The discarded target count
is \(o(D^2)\) and the fractional loss on \(P\) is absorbed by its
positive weighted sum. Thus \[
 B(w)\le(1+o_b(1))\exp(2\theta\int_t^w l_+) L_q(t)+o(D^2). \tag{I.63}
\] The exponential is bounded, so (I.34) gives the floor. After
absorbing the additive error, the excess exponential in the reciprocal
integral costs \(O_b(\Delta_t D^{-2}\int l_+)=o_b(1/D)\) by Fubini. The
relative error integrates against \(1/B(w)\) with total \(O_b(1/D)\) and
the shift costs \(O_b(\Delta_t/D^2)\). This proves (I.62).

\textbf{Large rank, sets before \(u_*\).} Use only the final row
exclusions to define the first nondiscarded cap. Let \(A(v)\) consist of
good columns with no such cap by \(v\). On good columns for
\(s\le v\le u_*\), \[
 A(v)\subset U(v),\qquad U(v+C_4D)\subset A(v) \tag{I.63a}
\] whenever the later time is available. Indeed a hit requires a cap and
the elapsed upper delay applies. For the sample lower bound on \(A(v)\)
remove additionally the short-clock exceptions of Lemma 13 only where
that estimate is used. Write \(G_v\) for the resulting set. During the
short clock the band fraction is \(O(HD^{-1.002})=O(D^{-.002})\) by
(I.18). Later use the deterministic light list and fraction
\(O((\log D)D^{-.016})\), including earlier caps by their final
precision. In both cases an outer prefix of size \(j\) loses at most
\(o(j)+O(F_D)\) entries and misses at most \(O(F_D)\) possible target
entries, where \(F_D=C(D^{3.004}+r\log^C D+D^{1.1})\). The target can be
any subset of \(A(v)\) enlarged by those exceptions. In particular
\(j=O(B(v))\) by absorption as \(B(v)\gtrsim n_1\).

For weights \(w_i'=1,a_i\) or \(a_i-\delta'\) with \(0\le\delta'=o(1)\),
(I.38) on the enclosing prefix gives \[
 \sum_{G_v} w_i' q_i^2\ge(1-o(1))\sum_{\rm target} w_i'-O(D^{.001} F_D). \tag{I.64}
\] Indeed the fractional deletions cost \(o(j)\) and the additive
deletions cost \(O(\sqrt{F_D j}+D)\) by
\(z\log(\exp(1)j/z)\lesssim\sqrt{zj}\). Use
\(O(D^{-.001}j+D^{.001}F_D)\) and the same absorption for \(\sqrt{Dj}\).
The good count is at least \((1-o(1))j-O(F_D)\), so the relative loss
can be taken on the good sum and then transferred to the target. For
terminal weights one may use \((1-\delta')a_i\). The additive error is
\(O(D^{3.005})=o(n_1)\). In particular the loss is \(o(B(v))\) for the
unweighted count comparison with the full good set.

\textbf{Large rank, translated layers.} Take either \(s\le t\),
\(w=t+8E\le u_*\) and \(a=E\), or \(t\ge u_*+20E\),
\(w=t+8\Delta_t\le T\) and \(a=\Delta_t\). We prove \[
 L_q(t)\ge(1-o_b(1))B(w). \tag{I.65}
\] Put \(v_*=w-3a\). By (I.40) and the upper drift bound on \(b_i-a_i\),
\(B(w)\) is at most \(1+o(1)\) times \[
 kK_w(0)+\int_0^{v_*} h_v\,dK_w(v)+
 \sum_{i\in U(v_*)}(a_i-K_w(v_*)). \tag{I.66}
\] Indeed the first two terms give \(K_w(\min(\sigma_i,v_*))\) on each
line. These two alone are \(O(B(w))\) by (I.40) for earlier hits and
(I.8),(I.9),(I.41) for those waiting at \(v_*\), whose moments at \(w\)
are \(\gtrsim1/a\). We need no such upper estimate on the terminal sum.

Make the following substitutions for counts, using sample squares on the
indicated sets, and the same terminal weights for the last sum.

\begin{itemize}
\tightlist
\item
  Through \(s\) use the actual \(U(v)\), including the baseline, with
  the old relative estimates.
\item
  Above \(s\) throughout the first case, and through
  \(u_*+C_2D+4\Delta_t\) in the second, take \(G_{v-C_5D}\) if
  \(v-C_5D\ge s\), otherwise \(U(s)\), where \(C_5>C_2+C_4+10\). The
  shifted argument is at most \(u_*\). The target is covered up to the
  exceptions by the upper delay. For the clipped choice use the relative
  lower estimate on the larger set.
\item
  On later layers take \(P(v-\Delta_t)\) less the final exceptions. This
  contains the target off exceptions and is contained in
  \(U(v-2\Delta_t)\) by (I.54). The loss is relative \(o(1)\) plus
  additive \(o(D^2)\) by Lemma 14. This applies at the second
  case\textquotesingle s terminal point since
  \(t+5\Delta_t>u_*+C_2D+4\Delta_t\) eventually.
\end{itemize}

The substituted expression is at most \((1+o(1))L_q(t)\) pointwise after
summing. To see this compare the whole coefficient on each line. A
terminal member waits past \(t+a\) since \(5E-C_5D>E\) in the first case
and \(5\Delta_t-2\Delta_t>\Delta_t\) in the second. Its earlier layers
sum to at most \(K_w(v_*)\), and \(b_i(t)=a_i+o(1)\) by (I.10).
Otherwise take the supremum of its used times, including zero. Its
coefficient is bounded by the kernel there even without nesting. Waiters
and bounded ages at \(t\) dominate \(K_w(v_*)=O(1/a)\). For diverging
age use (I.40). For hits through \(s\) the unshifted kernel only
decreases up to relative \(1+o(1)\) on extending \(t\) to \(w\) by
(I.41). For hits after \(s\) the kernel is
\((1+o(1))/(2\theta\,\mathrm{age})\) by (I.41). The possible shift
\(C_5D\) is absorbed by \(8E\) in the first case. In the second case
these layers end by \(u_*+O(D)\) and the relative cost is
\(O(D/E)=o(1)\). The later shift \(2\Delta_t\) is absorbed by
\(8\Delta_t\). The same bounds hold at the clipped argument.

To bound the integrated loss on shifted cap layers, (I.41) gives
\(dK_w(v)\lesssim dv/(w-v)^2\) above \(s\). Up to their last argument
\(v_{\rm end}\) we have \(w-v_{\rm end}\gg D\) and \[
 \int_{s+C_5D}^{v_{\rm end}}\frac{B(v-C_5D)}{(w-v)^2}\,dv\lesssim B(w). \tag{I.67}
\] Indeed \(z=w-v+C_5D\asymp w-v\). By (I.13),(I.41) absorb to bound
each earlier moment by \(C b_i(w)\) for \(z\le c/b_i(w)\) and by a
constant thereafter. Integration of \(z^{-2}\) proves (I.67). Thus
\(o(B(v-C_5D))\) deficits integrate to \(o(B(w))\). Old deficits are
relative, and later additive errors integrate to \(o(D^2)\). At the
first terminal layer use (I.64) relative to the target with additive
\(o(n_1)\), which fits \(B(w)\gtrsim n_1\) even if the earlier total is
much larger. At the second terminal layer the additive error is
\(o(D^2)\). Bringing the relative factors to the other side gives
(I.65).

\textbf{Large rank, the interval about \(u_*\).} For \(s\le t\le u_*\)
stop the integral layers at \(t\), omit the terminal sum and use kernel
endpoint \(t+8E\) with \(\mathcal R\) extended constantly after \(t\).
Their total is comparable to \[
 \sum_i\frac{b_i(t)}{1+E b_i(t)}\asymp\sum_i\min(b_i(t),1/E). \tag{I.67a}
\] For growing ages this follows by adding \(8E\mathcal R(t)\) to the
kernel denominator integral, and for bounded ages and waiters by
(I.8),(I.9). Repeat the cap substitutions and pointwise bound. In (I.67)
with denominator \((t-v+8E)^2\), each integral is \(\lesssim b_i(t)\) by
absorption as before and \(\lesssim1/E\) by the bounded face directly.
Thus the loss is relatively \(o(1)\) even on this smaller total. This
gives \(L_q(t)\gtrsim B(t)/E\). For \(u_*\le t\le u_*+20E\) through
\(T\) if \(u_*<T\), stop layers at \(u_*\) with endpoint \(u_*+40E\),
using (I.41) through the available time then constant extension. The
total is comparable to \(\sum_i\min(b_i(u_*),1/E)\) and the pointwise
argument still applies since at least \(20E\) remains for the shifts.
Here \(B(u_*)\asymp n_1\).

Thus on the last \(8E\) before \(u_*\) and the next \(20E\) the floor is
\(\gtrsim n_1/E=D^{2.006}\), with total reciprocal cost
\(O(E^2/n_1)=o(1/D)\). Elsewhere through \(T'\) use (I.65). The
translated intervals before and after \(u_*\) are disjoint, and the
extra right extension for any prefix costs
\(O_b(E/n_1+\Delta_t/D^2)=o_b(1/D)\). The relative loss integrates to
\(o_b(1/D)\) by (I.34). This proves (I.62). \(\square\)

\subsection{Mass charges and the last lines}

\textbf{Lemma 16 (mass budgets).} On each elapsed learning history the
unassigned tail mass and the sum of masses at assignment are strictly
below \(e^{-10A_c}\) from \(s\).

\textbf{Proof.} Classify on the whole history by Lemma 7. Charge each
row from reset to its assignment or the endpoint, using its mass then.
Earlier assignments already covered by Lemma 4, including those newly
possible at \(s\), may be paid from that bound. The classification
includes rows initially retained. A charge ending before the end of a
tested interval uses only its own elapsed portion.

For a nonexceptional row work first up to the first
\(B\le R_{\rm test} w\). The row is regular,
\(|L_q/B-1|\le\varepsilon\), up to this point. The remaining time costs
\(O_{R,R_{\rm test}}(\sqrt w)=o(w)\) in log mass by Lemma
8\textquotesingle s duration consequence and the global rate bound from
(I.6),(I.8),(I.24). Before that crossing
\(Z^2\ge(1-O_R(\varepsilon+1/R_{\rm test})-o(1))B\) by Lemma 6, since
all scores are \(\le w+1\) on the tail rows being charged. Indeed a tail
row with \(N_q=0\) failed (I.22) at \(B\ge H_*\), hence is bad at
\(\lceil s_c\rceil\) since \(H_*/s_c\to\infty\). Otherwise \(N_q\)
controls the maximum up to one. Entries below \(s_c\) stay bounded
multiples plus the additive allowance by \(s_c\lambda\le100\eta\). Their
combined fourth order cost in (I.31) is \(O_R(1)\) by the maximum square
bound and cutoff. Count the entries in \(\mathcal J_q\).

For an exceptional row work through \(T'\) of Lemma 15. For every
\(v\le T'\) while \(i\) waits, (I.62) implies \[
 \int_0^v \alpha_i(1/L_q-1/B)\,dt
 \le a_i^2 o_b(1/D)+O_R((1+H)/B(s))+O_b((1+\log D)/D^2)=o_b(1/D). \tag{I.68}
\] Indeed subtract \(a_i^2\) in both integrals and use (I.9),(I.16)
through \(s\) and (I.10), Lemma 3 and the floor afterwards. Only the
constant term uses the signed prefix inequality. By (I.34),(I.62),
\(D\int_0^{T'}dt/L_q\lesssim_b1\). Count entries with scores
\(\ge\omega D\) for sufficiently small fixed \(\omega>0\), taking
\(s_c<\omega D\). Smaller entries remain bounded multiples up to
additive error and together cost \(O_b(1)\) by the same cubic and fourth
power estimates. The excursion loss on the whole row is \(o_b(1)\) by
the floor.

For both classes use a fixed activation square \(\rho_1\) as in Lemma 8
and modulus \(k\) up to cutoff, starting from reset. Write
\(\mathcal J\) for the counted entries in the case at hand. At each
pre-hit activation \(z\) of a counted entry we have \[
 C_i(z)\ge(1-\epsilon_1)3/(2s_i). \tag{I.69}
\] Indeed before activation \(6G/U_i\le1+C\rho_1\) in (I.30), with
linear integral \(o(1)\). The terminal \(3/y_i^2\) is at most
\(C_R/(\rho_1 B)+3/k^2\) in the regular case and
\(C(b)/(\rho_1D^2)+3/k^2\) in the exceptional case. Use the post-cut
value at a modulus jump. In the first case \(B\ge R_{\rm test} w\), so
small \(\varepsilon,\rho_1\) followed by large \(R_{\rm test}\) suffice
on integrating (I.30) with the regular lower norm. In the second use
\(Z^2\ge(1-o_b(1))L_q\) and (I.68) from reset. This proves (I.69). The
normalized estimate after cutoff protects every still unactivated entry.

Each counted entry costs \(O_R(H)\) in (I.31) before activation while
waiting by (I.30), and \(O_R(H)\) after hit by (I.9). In cap before
assignment or hit it costs
\(O_R(A_c+1+A_{\rm old}{\bf1}_{s_i\ge s_{\rm old}})\) by contraction,
since an old cap requires a leader. For \(s_i\le(1-\mu_1)D\), with
\(\mu_1>0\) small, take \(j=\lceil(1+4\epsilon_1)s_i\rceil\) in (I.33),
choosing \((1+4\epsilon_1)(1-\mu_1)<1-\delta_1\). The strict inequality
\((1+\epsilon_1)/(1+4\epsilon_1)<1-\epsilon_1\) gives the deadline at
activation. The charge below cap from activation to hit or endpoint is
bounded by \[
 (1-\gamma)^2(1+4\epsilon_1)s_i+
 C_R(H+1/\rho_1+1+A_c+A_{\rm old}{\bf1}_{j+1\ge s_{\rm old}}). \tag{I.70}
\] Indeed \(J_4(u_i)\le\beta U_i^2\) and \(U_i\le1-\gamma\) below either
cap. The factor \(4\beta a_i\) cancels on each axis separately. This
permits overlap of the time intervals. A bin touching the old cut has
\(s_i\gtrsim s_{\rm old}\). All per-entry error terms can be made
smaller than any prescribed fixed fraction of that score.

There is at most one higher score by (I.32). If present on \(i\), all
remaining counted scores sum to at most \((\mu_1+2\delta_0)D\). Take the
union of the other counted entries\textquotesingle{} intervals from
pre-hit activation until hit or charge. On this union pay the entire
fourth order gain once at rate \(4\beta R\), costing at most \(R\) times
the sum of their deadline bounds in (I.33) in log mass units since
\(a_j\ge1\). On complementary intervals through the high
axis\textquotesingle s cap or hit, for \(|u_i|\ge k^{-10}\) the angular
equation gives \[
 (\log|u_i|)'\ge .9\gamma U_i/6-C_R\left((d_i)_++\max_j(d_j)_-
 +\sum_{j\ne i}(a_j-p_j)_+ u_j^4+1/B+k^{10}\mathcal E\right). \tag{I.71}
\] Subtract the direction-square weighted average from \(B_i^{\rm ang}\)
in Lemma 6, use \(1-U_i\ge\gamma\) and drop the favourable complement
quadratic. Integrate with \(\log\max(|u_i|,k^{-10})\). Below the clip
the fourth power is negligible through \(k^2\). Each interval costs
\(O(H)\) in endpoints and the pre-hit integral of \((d_i)_+\) is
\(O(1+H)\) by (I.10). Outside the union the transverse terms have only
the small-entry, preactivation and learned costs already bounded. Pay
the high cap separately. Thus outside the union the charge is
\(O_R((1+|\mathcal J|)H+1)\) plus cap allowances and the fixed
small-entry bound. In particular division by \(\gamma\) in (I.71) leaves
the duration charge on the union unchanged.

Take \(R\mu_1<.01\) and \(\epsilon_1\) sufficiently small compared with
\(\mu_1,\gamma\). Without a higher score use (I.70), with
\(|\mathcal J|\le N_q/(s_c-1)\) and
\(\sum_{\mathcal J}s_i\le N_q+|\mathcal J|\). With a higher score
\(w\ge(1-\mu_1)D-1\) on a regular row and the union estimate leaves a
fixed margin. Consequently for some fixed \(\kappa_R>0\) the total log
gain is at most \((1-\kappa_R)w\) on regular rows, and at most
\((1-\kappa_R)(1+2\delta_0)D\) on exceptional rows through \(T'\). This
also covers an empty counted set by the floor on \(w\). The strip from
\(T'\) to \(T\) costs \(O_R(\Delta_t)=o(D)\) even if \(T-s<10\Delta_t\).
After a small crossing use (I.35) times the global log rate. Choose
\(b\) small for its leading term and the other allowances small
separately, leaving gain \(\le(1-\kappa'_R)D\) for some \(\kappa'_R>0\)
on exceptional rows. This step covers all remaining lines regardless of
their number or the separation of their weights.

Reset mass is \(\le C_R k/m\) per row. By (I.32) the two contributions
to either budget are bounded by \[
 C_R k\sum_{w\ge s_c/2} e^{-(\kappa_R-2\delta_0)w},
 \qquad C_R k^{21}e^{-\kappa'_R D}. \tag{I.72}
\] Both are \(o(e^{-10A_c})\) by the choices below. \(\square\)

\textbf{Closure of learning.} The Gaussian events and the sampling event
hold simultaneously. From Lemma 4 the switch uses strict old estimates
first. The score cut and initial grid use the old diffuse support, and
immediate assignments use old unassigned mass. On each succeeding
continuous interval allow equality at a first contact. The moment
bounds, (I.12), then the support and lift estimates hold under the
provisional tests. The two budgets are used provisionally for distances.
The deadlines and (I.34) now apply, followed by the age and conditional
estimates, preliminary and final timing, prediction, (I.62) and Lemma
16. The strip is paid afresh at each endpoint. All bounds on later
events have been used solely to exclude continued waiting over available
durations.

At simultaneous assignments charge all continuous incoming masses on the
left first, treating a possible hit as waiting up to that limit. Add the
entire increment to the poles, its negative double to \(l\) and at most
\(e^{-2A_c}\) times the increment to \(J_0^2\). Apply any grid cut
afterwards with its pre-cut weights. Newly removed samples were diffuse
and their charges include the deviation at that instant. There is no
assignment cascade from deletion. Apply the jump inequalities of Lemmas
2 and 5, including the field and rate estimates on the new sets. With a
longer history the classification may change, but each injection is
counted once at its actual assigned mass. All continuous tests improve
and the finitely many jumps have strict slack. The clock closure
following Lemma 8 therefore forces the actual last hit.

\subsection{Autonomous evolution and exact convergence}

\textbf{Lemma 17 (end phase).} At elapsed time \(k^{100}\) after \(t_f\)
the normalized actual residual norm is \(O_R(k^{-99})\).

\textbf{Proof.} Stop cuts and assignments. Evolve the reference
autonomously with exact pole rates, splitting each pole among its
assigned rows in their current proportions. Put \[
 B_f=B(t_f),\quad Q_+=s_c/B_f,\quad v=t-t_f,\quad
 \varrho(v)=\mathcal R(t_f+v)/\mathcal R(t_f),\quad u_+(v)=\int_0^v\varrho . \tag{I.72a}
\] By (I.21),(I.24), \(Q_+H=O_R(1/H)\) and the retained sum at \(t_f\)
is \(\gtrsim B_f\). Test (I.7) and the individual rates with
\(F_+=K_+ Q_+/(1+.001v)\), of vanishing integral, starting with the
actual support bound. Under these tests (I.25) continues. By (I.9), \[
 b_i(t)\asymp\frac{\varrho}{1/b_i(t_f)+u_+},\qquad
 c_o(t)\lesssim\frac{\varrho^{1/\theta}}{1/c_o(t_f)+\int_0^v\varrho^{1/\theta}}
 \lesssim\frac{\varrho}{1/c_o(t_f)+u_+}. \tag{I.73}
\] The complement inequality follows by its scalar reciprocal and
\(\varrho(w)\gtrsim\varrho(v)\) for \(w\le v\). Thus the span norm
squared on each retained label is \(\gtrsim B_f\varrho/(1+u_+)\) and any
teacher numerator is \(\lesssim s_c\varrho/(1+u_+)\). If \(d>k^{200}\)
then \(Dc_o(t_f)(1+u_+)\lesssim D k^{101}/d=o(1)\). Otherwise
\(D\le201PH\) eventually, so \(S_1=\lfloor\zeta D\rfloor\) for fixed
\(P\) and \(D=O_{\eta,\zeta}(s_c)\). Hence all direction squares are
\(\lesssim Q_+\) and the sign tail beats every fixed inverse power of
\(k\).

Forward comparison preserves \(m_b=o(1)\). All poles have hit, so
(I.9),(I.73) give \(\max b_i+n_o+c_o+m_b\lesssim(1+v)^{-1}\). Convolving
Appendix H (H.20) successively and then (H.17) there on each axis gives
\[
 |l|+\max |d_i|+\max |a_i-p_i|+\max b_i+n_o+c_o\lesssim(1+v)^{-1}. \tag{I.74}
\] The kernels \(\lambda'e^{-\lambda' v}\) for \(\lambda'\ge1\) preserve
this bound by splitting at \(v/2\), and \(F_+\le1/(1+v)\) eventually for
any fixed \(K_+\). Now Appendix H (H.13) and (I.6) give errors
\(O_R(Q_+/(1+v))\) with constants also allowing the fixed support
choices, plus negligible sign tails. This closes the envelope for large
\(K_+\).

The global absolute potential and upper row Hessian of the negative
potential are \(O_R(1/(1+v))\). For the higher teacher terms a unit
tangent \(\xi\) has \(\xi_i^2\le1-u_i^2\) on the at most four
coordinates with \(|u_i|>1/2\), controlling the singular second
derivative. On the others sum \(C\xi_i^2\). For \(-V\) drop the
nonpositive projected ambient Hessian and bound values and gradients by
\(C(\max b_i+c_o)\) by covariance Cauchy Schwarz and
\(|J_4'(x)|\lesssim |x|\). This is the tangent estimate of Appendix B
(B.8) with (I.74). Split segments through zero there. These bounds
integrate to \(O_R(H)\), preserving polynomial radii and supplying the
global curvature used in Lemma 5.

Stop Frobenius distance and omitted real mass at \(e^{-A_c}\) each. The
field discrepancy under these tests has negligible integral through
\(k^{100}\), so omitted mass stays \(\le k^C e^{-10A_c}\) by (I.4).
Every compared row now evolves in its respective field. The square
calculation of (I.27) with global curvature, no jumps and the omitted
mass just bounded gives \[
 J_0^2\le k^C[J_0(t_f)^2+k^{100}(e^{-2D/5}+k^C e^{-20A_c})]. \tag{I.75}
\] Indeed \(k^{100}(\sqrt k e^{-A_c}+e^{-2A_c})=o(1)\) controls the
nonlinear terms. Both stops improve. At elapsed time \(k^{100}\) the
reference norm is at most \(C(\sum |a_i-p_i|+B+kn_o)=O_R(k^{-99})\) by
(I.74). Sampling and distance add \(o(k^{-100})\). \(\square\)

\textbf{Proof of Theorem 1.} Returning to original units multiplies time
by \(\pi/(2a_*)\) and gives loss \(a_*^2/\pi\) times the squared
normalized residual norm. The initial interval, at most \(k^2\) learning
time and Lemma 17 give \(L=O(k^{-198})\) by \(O(\log d+k^{100})\). This
is eventually below both \(2^{-584}k^{-110}\) and the fixed local
threshold. For \(\kappa=\max(1,c_+,1/c_-)\) apply Appendix G (G.1) to
the original residual \(g_{\rm res}\). It supplies a direction with
output differential within \(.8\|g_{\rm res}\|_2\) of the residual and
squared length \(\le C\sqrt k\|g_{\rm res}\|_2\). Pairing gives \[
 \|\nabla L\|\ge c' k^{-1/4}L^{3/4}. \tag{I.76}
\] The field is locally Lipschitz by (I.4) and the kernel regularity of
Appendix A (A.4). The residual mean bounds total squared row norm by
descent, giving global existence. While loss is positive in the
threshold region, \((L^{-1/2})'\ge(c')^2 k^{-1/2}/2\) in original time
and \(-(L^{1/4})'\ge c' k^{-1/4}\|\dot\Theta\|/4\), where \(\Theta\) is
the parameter array. Zero loss is stationary. Remaining length is at
most \(4 k^{1/4}L^{1/4}/c'\) at entry, giving parameter convergence and
exact fit by continuity and Gaussian full support.

For (I.3) the odd residual is linear with vector
\(b-b_*+(\sum_j |z_j|z_j-\sum_i\omega_i e_i)/2\). It vanishes on the
paired subspace with \(b\) fixed at its initial value. The even residual
is half the absolute residual for \(y_j=\sqrt2 z_j\), \(j\le m\). Parity
kills the linear gradient. Differentiating one row with its partner
fixed gives \(\nabla_{y_j} L_{\rm abs}/(4\sqrt2)\) by homogeneity of the
row derivative, and the partner gradient is opposite. Uniqueness, using
also the locally Lipschitz derivative of \(z\mapsto |z|z\), preserves
pairing. Thus \(\dot y_j=-\nabla_{y_j}L_{\rm abs}/4\) and
\(L_{\rm ReLU}=L_{\rm abs}/4\). \(\square\)

\subsection{Exponents and order of constants}

The table gives the scales and the inequalities for which their
exponents are chosen. Powers are of \(D\) unless the base is shown.
Numerical factors in rates and tolerances are fixed constants.

\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.3400}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.6600}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Scale or exponent
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Inequality and use
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(d^{-B_0},d^P\), \(2.99\) & (I.1) and the settling bounds give
\(D^3/k\le D^{.01}\) and \(D^{2.96}/k\le D^{-.03}\). \\
\((\log D)^{40}\), \(.005\), \(k^{1/4}\), \(k^{-1/2}\) & In the
intermediate range \(H=o(h)\), \(h^2=D^{.01}\). In the large range
\(D^C=o(k^{1/4})\) for each fixed \(C\), and \(D k^{1/4}/k=o(k^{-1/2})\)
in the start. \\
\(h^{30},h^{34},h^{-30}\) & \(s_{\rm old}=D^{.85}\),
\(A_{\rm old}=D^{.83}=o(s_{\rm old})\) in intermediate rank,
\(H=o(A_{\rm old})\). The initial inverse error in Appendix H (H.28) is
\(o(D^{-.15})\). \\
\(k^{1/4}\), \(.4\), \(.6\) & In (I.12),(I.13),
\(U_* B(t)/k\le k^{-1/2}\) and \((1+\nu)/(\nu/\theta-1)<.4\). In (I.40)
the denominator error is \(O(a^{-.6}\log(2+a))\). \\
\(50,24,-5,-4,5\) & First large scale in Lemma 4. \(HD^{-5}\le D^{-4}\),
\(Dr_*/N_s=O(D^{-25})\), \(D^2 H D^5/N_s\le D^{-42}\). The all-row
integral \(O(D^{-3}\log D)\) gives timing error \(O(D^{-2})\) and
transverse error \(O(D^{-3})\). \\
\(2.96,2.8,h^{-6},h^{-5},h^{10}\) & First intermediate scale.
\(hr_*/N_s=O(D^{-.155})\), \(h^{-5}\log h=O(D^{-.02})\),
\(D^2 h^{11}/N_s=D^{-.905}\). Unweighted transition fraction
\(O(D^{-.025})\) and \(D^{-2}\) waiting pole cutoff give the
\(D^{-.024}\) relaxation bound. \\
\(.3,.2,h^8,h^9\) & In the old intermediate enclosure
\(D^{.2}+h^8=o(D^{.3})\), \(D^3/N_s=O(h^8)\) and
\(D^2 h^9/N_s=O(D^{-.915})\) in (I.20). \\
\(D^{-12},h^{-12},h^{-25},h^{27},1.1\) & In (I.15),(I.18) the delay
error is \(O(h^{-17})\) and \(\log\) family size
\(O(h^{27})=O(D^{.135})=o(D^{1.1})\). The refined mesh \(D^{-.10}\) uses
the full \(D^{-.085}\) delay allowance. \\
\(H^{3/2},H^2\) & (I.21) gives \(H_*/S_1^2\gtrsim H^{1/2}\) and
\(H_*/s_c\gtrsim H^2\) in (I.24). \\
\(k^2,k^{-6},k^8,k^9,k^3,k^{20},k^{21}\) & At most \(1+k^8\) cuts,
rounding error \(O(k^{-5})\) and log list cost \(O(k^9\log k)\). In
(I.32) \(k^3\) beats log mesh \(O(k\log k)\) and
\(m e^{-6\lfloor D/5\rfloor}=o(1)\), giving the second prefactor of
(I.72). \\
\(k^{-1000}e^{-20A_c}\), \(M^{-10},M^{-110}\) & Grid losses fit by
\(H_*\gg H+A_c\). In (I.26),(I.27) \(k^{100}\sqrt k M^{-110}=o(1)\). \\
\(e^{-.4\eta_oD},e^{-.7\eta_oD},e^{-.8s_c},e^{-.9s_{\rm old}}\) & Start,
old mass fractions and new cut costs in Lemmas 4 to 6. Polynomial
factors fit by \(H\ll s_c\) with sufficiently small fixed ratio and by
the old assignment choices. \\
\(e^{-.3D},e^{-D/5},e^{.6D}\) & Sampling uses \(m e^{-2D/5}=e^{.6D}\)
and \(M^C e^{.3D}=o(e^{.6D}/M^C)\) for large \(P\). \\
\(e^{-10A},e^{-3A},e^{-2A},e^{-A},e^{-A/2}\) & The jump cost in (I.27)
is \(\le e^{-12A}\), hence \(J_0\le M^C e^{-6A}\) and
\(\mathcal E\le e^{-5A}\). The old direction precision and
\(e^{-1.8A_c}\) forcing allow additive \(e^{-.9A_c}\) in (I.46). \\
\(k^{L_{\rm cut}},k^{21},k^{-20},k^{-10},k^{-80},k^{-100}\) &
\(D^{60}\le k^{21}\) and \(k^{C_1+2+42-2L_{\rm cut}}=o(k^{-40})\) in
Lemma 6. The clip in (I.71) costs at most \(k^2 k^{-40}\). Integrated
forcing in (I.30),(I.49) fits by the choice of \(P\). \\
\(2,52,10,51\) & (I.34) gives \(B\gtrsim bD^2\) and \(T-s\le D^{52}\).
In Lemma 9 \(D^{10+2-50}=D^{-38}\) and \(D^{50}=o(D^{51})\). \\
\(75,125,-10,-11,-12\) & In (I.41) at most \(O(D^{50+75})\) exceptional
moments and \(D^{52-75}=o(1)\). Off \(I\) ages \(\ge D^{10}\) give
maximum \(O(D^{-10})\), signed error height \(O(D^{-11})\) and height
times relative sum \(O(D^{-12})\) in (I.43). \\
\(.1,.56,-30,-32,-28\) & (I.37) uses
\(\log(\#\text{specifications})=o(D^{.1})\). In (I.39) the fine log row
cost is \(O(D^{.56})\) and parameter meshes have error \(O(D^{-28})\)
even with the rescaling in Lemma 13. \\
\(1.998,.001,.02,.03,.5,.51\) & \(r\log^C D=o(D^2)\),
\(D/\sqrt r=D^{.001}\). Raw costs \(D\sqrt{D/N_s}\le D^{.02}\) and
\(D\sqrt{D/(bD^2)}=O_b(D^{.5})\) fit (I.44) and its old bound. \\
\(2.72,-.12,-.09\) & In (I.48) the Bernstein exponent is
\(2.72-.12-2=.60\) and \(D^2/n_0=D^{-.72}=o(D^{-.09})\). Old coefficient
tolerances \(D^{-10},h^{-20}\) fit. \\
\(.14,.16,-.08,-.07,2.65\) & (I.50) has row powers \(1+(1-2.72)/2=.14\)
and \(1+(.56-2.72)/2=-.08\), preliminary column power
\(1-2.65/2=-.325\). The old \(h^{-15}=D^{-.075}\) fits the preliminary
fine error. \\
\(3.008,3.004,-1.002\) & Short clock powers \((.56-3.008)/2=-1.224\),
\(-3.004/2=-1.502\), \(2-3.008=-1.008\). Thus
\(HD^{-1.002}\le D^{-.002}\) and \(D^{3.004}=o(n_1)\). \\
\(3.2,-1.07,-.06\) & Stronger preliminary short powers
\(-1.32,-1.325,-1.2\) beat \(-1.07\). Elsewhere
\(D^{.005-.07}=o(D^{-.06})\) and \(D^{2.65}/n_0=D^{-.07}\). \\
\(1.3,1.9,-.42,-.024,.44,-.016\) & In (I.51) \(D^{3.2}/L_a=D^{1.9}\),
\(D L_a/n_0=D^{-.42}\), \(D/L_a=D^{-.3}\). The scalar difference gains
\(D^{-.44}\) and \(.001-.024=-.023<-.016\) in (I.52). \\
\(-.1,60,.9,.91,.96,.97\) & (I.55),(I.57) have terminal cost
\(O_b(D^{.1}+D^{2-120})\) on the new part and series cost
\(O_b(D^{.9})\). The bin slack dominates \(D^{.91}\) and the charge
error \(D^{.97}\) fits (I.61). \\
\(10,-.12,.88,.89\) & At \(D^{10}\) rows the worst raw average is
\(o(D^{-.12})\). In (I.57) \(D^{1-.12}=o(D^{.89})\) and the integrated
fourth moment cost is \(O_b(D^{.51})\). \\
\(.992,-.991,.999,.9995\) & \(3.008-2-.016=.992\), \(3.008-2-3=-.992\)
for clock rounding, also \(O(D^{-.991})\). In (I.56) the converted
powers are at most \(.721+o(1)\). \(D^{.992}+g_D=o(\Delta_t)\) and the
grid log cost is \(O_b(D^{.001}\log D+\log(\# I))\). \\
\(.97,2.975,1.985,1.9755\) & In (I.63) \(2+.005+.97=2.975\),
\(2.975-.02-.97=1.985\) and \(2.975-.9995=1.9755\), both losses below
\(2\). \\
\(1.002,3.005,2.006,-1.004\) & In (I.64) \(3.004+.001<3.008\). In (I.65)
to (I.67) \(D/E=o(1)\), \(n_1/E=D^{2.006}\), \(E^2/n_1=D^{-1.004}\) and
\(\Delta_t/D^2=D^{-1.0005}\). \\
\(k^{200},k^{101},k^{100},k^{-99},k^{-198},k^{-110}\) & In (I.73)
\(D k^{101}/d=o(1)\) for \(d>k^{200}\). At \(v=k^{100}\) the residual is
\(O(k^{-99})\), so \(O(k^{-198})<2^{-584}k^{-110}\) eventually. \\
\end{longtable}
\endgroup

All constants are fixed before the dimension tends to infinity. The
following order allows all strict inequalities simultaneously.

\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.0800}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2800}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.6400}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Order
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Constants
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Choice
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & \(B_0,c_-,c_+,R\), integral allowance and \(\epsilon\) & Use
allowance one in Lemma 2, take \(\epsilon\le.005\) small for absorption
and fix the forward, local and curvature bounds. Reserve separate
fractions of the integral for the two learning intervals and
continuation. \\
2 & \(\gamma,\mu_1,\kappa_R,\kappa'_R\) & Take \(0<\gamma<.01\),
\(Rb_0\gamma<.02\) and \(R\mu_1<.01\). Reserve a saving much smaller
than \(1-(1-\gamma)^2\) and the high score margin, leaving room for the
strip and (I.35). Reserve per-score errors small also after
multiplication by \(R\). \\
3 & \(b,C(b),c,\omega,c'\) & Choose \(b\) small for the leading term of
(I.35) times the global log rate. The \(.8D\) bin with fixed preliminary
tolerance gives (I.34) independently of finer choices. Use this bound
plus one for \(D\int dt/L_q\) in (I.62). Choose \(c,\omega\) small for
the cubic estimates and \(c'\) for the extended scalar law. Fix the
positive lower bin fraction in (I.53),(I.57) using (I.34) and \(c\). \\
4 & \(\delta_0,\delta_1,\epsilon_1,\varepsilon,\rho_1,R_{\rm test}\) &
Take \(\delta_0\) much smaller than both savings and both score
fractions. Take \(\delta_1,\epsilon_1\) small for (I.45) with
\(\varepsilon'\le c/10\), (I.69),(I.70) and
\((1+4\epsilon_1)(1-\mu_1)<1-\delta_1\). Then take small transverse and
regular tolerance \(\varepsilon\), small \(\rho_1\), and large
\(R_{\rm test}\) for (I.32),(I.69). \\
5 & Old cuts, \(C_b,C_0,c_3,K_o,K_2,\eta_o,C_4,\alpha_o\) & Choose the
Gaussian norm and subset constants of Appendix H Lemmas 7 and 8,
including \(\varepsilon_0\), and \(C_b\) by (H.30) there. Take \(C_0\)
large for (I.19), \(c_3<.89(.7)/(2R)\), large envelope constants then
\(\eta_o<.05\) small for the old integral. Fix \(C_4\) with delay slack
and \(\alpha_o\) small for the old budgets, \(12\alpha_o<.4\eta_o\), the
per-score errors and (I.35). \\
6 & \(\zeta,c_0,K,\eta\) & Take \(\zeta\) small for the separations
following (I.21), the clock at \(s\) and all required bins including
\(\sqrt b D\). Fix \(c_0\) by (I.12), then the grid and support
constants and large \(K\) by (I.24). Choose \(\eta\) small for (I.23),
\(100\eta\) in the cubic bound and \(s_c<\min(c,\omega)D\). \\
7 & \(C_*,C_2,C_3,C_5,K_+,L_{\rm cut},\alpha\) & Use the light list for
\(C_*\), the upper delays for \(C_2,C_3\) and \(C_5>C_2+C_4+10\). Choose
\(K_+\) for (I.74), then all polynomial bounds and the cutoff exponent.
Take \(\alpha\) small for (I.27),(I.35),(I.70),(I.72) and \(C_R A_c\)
below the minimum growth time in (I.58). \\
8 & \(P\) & Take a sufficiently large fixed exponent for the Gaussian
unions, interpolation, initial errors and all polynomial losses. Use
\(H/D\le1/P\) and \(H/S_1\lesssim H^{-1/2}+1/(\zeta P)\), in particular
\(21H+10A_c<\kappa'_R D/2\) and \((\kappa_R-2\delta_0)s_c/2>2H+10A_c\).
Only fixed small upper bounds on these ratios are required. \\
\end{longtable}
\endgroup

\section{Every list of weights, \texorpdfstring{$(\log m)^2\le k<(\log m)^{2.99}$}{(log m)\string^2 <= k < (log m)\string^2.99}}\label{app:J}
\subsection{Statement and overview}

Fix \(B_0\ge1\), \(0<c_-\le c_+<\infty\) and put \(R=c_+/c_-\). Fix an
orthonormal frame \((e_i)_{i=1}^k\) in \(\mathbb R^d\), weights
\(\omega_i\in[c_-,c_+]\) and a scale \(d^{-B_0}\le S_0\le B_0d\). Put \[
\begin{gathered}
 a_*=\min_i\omega_i,\qquad a_i=\omega_i/a_*\le R,\\
 m=\lceil d^P\rceil,\quad D=\log m,\quad H=\log k,\qquad D^2\le k<D^{2.99}.
\end{gathered}\tag{J.1}
\] All logarithms are natural. Vector lengths are Euclidean. For a
standard Gaussian input \(X\) use the loss
\(L=\tfrac12\mathbb E(F(X)-F_*(X))^2\) and the negative Euclidean
gradient flow in all student parameters. Draw independent
\(y_j^0\sim N(0,S_0 I_d/(md))\), \(1\le j\le m\).

Write \(v_\pm=\max(\pm v,0)\).

\textbf{Theorem 1.} For every sufficiently large fixed \(P\) depending
only on the fixed bounds, the following conclusions hold with
probability \(1-o(1)\) as \(d\to\infty\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For \[
   F(X)=\sum_{j=1}^m |z_j|\,|z_j^TX|,\quad
   F_*(X)=\sum_{i=1}^k\omega_i |e_i^TX|,\quad z_j(0)=y_j^0, \tag{J.2}
  \] the loss reaches \(2^{-584}k^{-110}\) or less by time
  \(O(\log d+k^{100})\). The parameters converge to an exact fit.
\item
  For any \(b_*\in\mathbb R^d\) take \[
   \begin{aligned}
   F(X)&=b^TX+\sum_{j=1}^{2m}|z_j|(z_j^TX)_+,&
   F_*(X)&=b_*^TX+\sum_i\omega_i(e_i^TX)_+,\\
   z_j(0)&=-z_{m+j}(0)=y_j^0/\sqrt2\quad(j\le m),&
   b(0)&=b_*+\tfrac12\sum_i\omega_i e_i .
   \end{aligned} \tag{J.3}
  \] The same conclusion holds with one quarter of the loss level and
  four times the time.
\end{enumerate}

The failure bound is uniform over deterministic data fixed before
sampling. The event may depend on the frame and list. There is no
restriction on spacing or multiplicities. This text concerns the
population loss.

\textbf{Overview.} We compare the rows with a symmetric distribution of
diffuse rows and masses on teacher lines. Dissipation controls the time
for which the common growth rate is large, even when many lines receive
mass together. An integral bound then keeps enough diffuse mass on each
line still waiting. Inverse squares time the approach to a line. To deal
with exceptional sample projections we predict which lines are waiting
from short records of a single clock and the largest initial scores. A
translation in time turns this prediction into a one-sided integral
bound on every sample. This controls the mass omitted from the
comparison until the last line receives its share. An autonomous
evolution then brings the loss into a region of exact convergence.

Throughout, \(H\asymp\log D\), \(k\) and \(D\) are polynomially
comparable and \(d\) dominates every fixed power of \(k\). Constants in
\(O,\lesssim,\asymp\) may depend on the data bounds and previous fixed
choices. We indicate where fixed \(P\) is allowed in errors. All
probability statements are for fixed deterministic data with uniform
failure bounds. Time estimates apply on each elapsed interval, with both
limits at a jump. A deadline rules out continued waiting through the
indicated time whenever that time is available.

\subsection{Field and moments}

We first treat (J.2). Use time \(2a_*t_{\rm orig}/\pi\) and divide rows
by \(\sqrt{a_*}\). In these units write \(r_z=|z|^2\),
\(u=\widehat z=z/|z|\), \(\psi_u=|u^TX|/\sqrt{2/\pi}\). Use the Gaussian
\(L^2\) norm for outputs and the Frobenius norm for row arrays. The
normalized residual is the student sum of \(r_z\psi_u\) minus
\(\sum a_i\psi_{e_i}\). Its inner product with \(\psi_u\) is the
potential \(\mathcal H(u)\). By Appendix A (A.1), (A.2) and (A.4), \[
 \langle\psi_u,\psi_w\rangle=1+J(u\cdot w),\quad
 J(v)=\sqrt{1-v^2}+v\arcsin v-1,\qquad
 u'=-\nabla_s\mathcal H,\quad (\log r_z)'=-4\mathcal H. \tag{J.4}
\] Here \(\nabla_s\) is the spherical gradient. Write \[
\begin{gathered}
 J_4(v)=J(v)-v^2/2,\quad G(v)=J_4'(v)/v,\quad b_0=\pi/2-1,\\
 \beta=J_4(1),\quad\delta=2\beta,\quad g=1+\delta,\quad\theta=\delta/g .
\end{gathered}\tag{J.5}
\] Quotients use continuous values at zero. By Appendix H (H.10),
\(0\le J_4(v)\le\beta v^4\) and \(v^2/6\le G(v)\le b_0v^2\), with
\(G(v)=v^2/6+O(v^4)\).

Indeed the normalized flow follows by scaling the residual by
\(1/(a_*\sqrt{2/\pi})\) and differentiating in radius and direction. The
series bounds follow by summing the positive coefficients of
\(\arcsin v-v\) and its integral at one. In particular
\(6G(v)/v^2=1+O(v^2)\) on the whole interval.

Write \(\Phi(z)=r_z\psi_{\widehat z}\), with value zero at zero. The
spherical gradient and Hessian of the kernel in (J.4) are bounded and
the gradient is jointly Lipschitz by Appendix A (A.4). In fact with
\(v=u\cdot w\) the Hessian is
\((w-vu)(w-vu)^T/\sqrt{1-v^2}-v\arcsin(v)I_{\rm tan}\), with first term
zero at the poles. Multiplying angular factors by the length in the row
gradient gives a locally Lipschitz field even at zero, by
\(|\widehat z-\widehat y|\le 2|z-y|/|y|\). The source rows carry squared
length. Descent bounds the residual norm, whose mean controls total
student mass. This gives global existence and uniqueness for finite
arrays, with nonzero rows staying nonzero in finite time by (J.4). For
bounded label functions on a probability space the same local argument
in supremum norm applies to integrals, also with prescribed bounded pole
masses between changes of membership. A mass bound gives continuation by
(J.4).

Complete the frame to an orthonormal basis and write \(u_o\) for the
block off the teacher span. Put \(A=\sum_{i=1}^k a_i\). The reference
student consists of a background mass measure \(\mu\) on directions,
invariant under separate coordinate reflections and permutations off the
span, and masses \(p_i\) on the teacher lines, called poles. Transport
the background by (J.4) in the reference field. Use \(\mathcal H\) for
the reference potential in comparisons and \(\mathcal H_{\rm act}\) for
the actual potential when both occur. Put \[
\begin{gathered}
 b_i=\int w_i^2\,d\mu\quad(i\le k),\qquad c_o=\int w_j^2\,d\mu\quad(j>k),\quad
 kn_o=(d-k)c_o,\quad B=\sum_i b_i,\\
 X_i=b_i+p_i,\quad d_i=X_i-a_i,\quad S=\sum_i X_i+kn_o,\\
 l=2(\sum_i a_i-S),\quad Z_i=b_i+gp_i-ga_i,\quad \alpha_i=(a_i-p_i)b_i .
 \end{gathered}\tag{J.6}
\] Unqualified coordinate sums run over teachers. Invariance follows by
uniqueness whenever the initial labels and subsequent restrictions have
these symmetries. In particular all axes are stationary in angle. Write
\(V(u)=\int J_4(u\cdot w)d\mu(w)\), \(V_i=\partial_i V\). Thus \[
 \begin{aligned}
 \mathcal H(u)&=-l/2+\tfrac12\sum_i d_i u_i^2+c_o|u_o|^2/2-\sum_i(a_i-p_i)J_4(u_i)+V(u),\\
 C(u)&=\sum_i(a_i-p_i)(2J_4(u_i)-u_iJ_4'(u_i))-2V+u\cdot\nabla V,\\
 R_i(u)&=(a_i-p_i)G(u_i)-V_i/u_i+C(u),\qquad
 (\log|z_i|)'=l-d_i+R_i(u).
 \end{aligned} \tag{J.7}
\] Here \(z_i\) denotes a coordinate of a single row. Off the span omit
the teacher term and use \(c_o\) for \(d_i\). Use the multiplicative
equation at zeros. The quadratic term follows from diagonal covariance.
Projecting the gradient in (J.4) cancels the quadratic mean from the
coordinate rate. Denote \(\int w_i^2 R_i(w)\,d\mu(w)\) divided by the
corresponding coordinate moment by \(f_i\) on teachers and \(f_o\) off
span. Differentiating the squared coordinates and averaging gives the
background equations below. Write \(f_i^p\) for the pole rate error in
\[
 b_i'=2b_i(l-d_i+f_i),\quad c_o'=2c_o(l-c_o+f_o),\quad
 p_i'=2p_i(l-Z_i+f_i^p). \tag{J.8}
\] For an exact pole
\(-2\mathcal H(e_i)=l-d_i+\delta(a_i-p_i)-2V(e_i)\), so
\(f_i^p=-2V(e_i)\). A hit is the first time \(\sigma_i\) with
\(p_i\ge.1\), with value infinity if missing. Let
\(U(t)=\{i:\sigma_i>t\}\). A line waits until hit and is learned
thereafter.

Here \(n_o\) has the same log rate as \(c_o\). A waiting endpoint at a
hit uses the incoming value. The learned designation persists even if
the mass falls below \(.1\).

\textbf{Lemma 2 (reflection estimate).} If every background direction
square is at most \(Q_b\), on any unit test \[
 |V_i/u_i|\le C\max_{1\le j\le d}\int w_i^2w_j^2\,d\mu+CS e^{-c/Q_b}
 \le C Q_b\int w_i^2\,d\mu+CS e^{-c/Q_b}. \tag{J.9}
\] Also \(0\le V\le u\cdot\nabla V\).

\textbf{Proof.} As in Appendix H (H.13), condition on moduli and average
independent signs. Pairing sign \(i\) gives the difference of \(J_4'\)
at the remaining sum plus and minus \(|u_iw_i|\), times
\(|w_i|/(2|u_i|)\). If both arguments lie in \([-1/2,1/2]\), use
\(J_4''(v)=O(v^2)\). Averaging gives at most
\(C w_i^2\sum_{j=1}^d u_j^2 w_j^2\). Otherwise the divided expression is
bounded since reflection of \(u\) moves it through angle
\(2\arcsin|u_i|\) and \(\arcsin(u\cdot w)\) is a constant minus
spherical distance. Write the two arguments in random order as
\(s+\epsilon t,s-\epsilon t\), where \(s\) is the remaining signed sum,
\(t=|u_iw_i|\) and \(\epsilon\) is an independent uniform sign. This
leaves the exceptional event unchanged. Each argument has exponential
moment at most \(\exp(\lambda^2 Q_b/2)\) at parameter \(\lambda\) by
\(\cosh x\le e^{x^2/2}\) and \(\sum_{j=1}^d u_j^2 w_j^2\le Q_b\). A
union bound gives the exceptional term. The quotient at zero uses the
continuous limit by spherical differentiation. Convexity gives the last
assertion. \(\square\)

\textbf{Lemma 3 (dissipation and the common rate).} In (J.8) start with
positive background moments, \(p_i=0\) and
\(|l|+\max_i|d_i|+n_o+c_o=o(1)\). Through at most \(2k^{100}\) time let
the errors \(f_i,f_i^p,f_o\) have modulus at most a time envelope \(F\),
with \(\sup F=o(1)\) and \(\int F\le1\). Allow finitely many pole
injections and background deletions of total mass variation \(o(1)\),
with cumulative absolute log loss \(o(1)\) per background coordinate
uniformly. Then \[
\begin{split}
 & |l|+\max X_i\le C,\quad \min X_i\ge c,\quad n_o+c_o=o(1),\\
 &\int l_+\le C,\qquad |\{t:|l|>h\}|\le C_h\quad(h>0),\\
 & b_i\ge c\text{ while waiting},\quad p_i\ge c\text{ after hit},\\
 &p_i(s)\le C e^{-c(t-s)}\quad (s\le t\le\sigma_i,\text{ left at hit}).
\end{split}\tag{J.10}
\] The constants are independent of the horizon.

\textbf{Proof.} First test \(n_o\le .01\). Put \[
 Q=l^2/2+\sum(d_i^2+\delta(p_i-a_i)^2)+(d-k)c_o^2,\qquad
 W_0=\sum[b_i(l-d_i)^2+p_i(l-Z_i)^2]+kn_o(l-c_o)^2 . \tag{J.11}
\] The partial derivatives of \(Q\) per coordinate mass are
\(2(d_i-l),2(Z_i-l),2(c_o-l)\) respectively, counting each complementary
copy. Thus \(Q'=-4W_0+O(4\sqrt{W_0 S}F)\) with error constant one, and
\(Q'\le-2W_0+2SF^2\). A jump of variation \(j\) changes \(\sqrt Q\) by
at most \(Cj\) by the triangle inequality, since the complementary
vector changes by at most \(j/\sqrt{d-k}\) in norm. Initially
\(Q\le C_R k\) and \(|S-A|\le\sqrt{Q/2}\). Stopping at twice this
initial upper bound on \(Q\), the continuous error costs
\(O(k\sup F\int F)=o(k)\) and total upward jump costs are
\(o(\sqrt k)\). Hence the bound improves and \(Q+\int W_0\le Ck\),
\(S\asymp k\). Now \[
 l'/4=-Sl+\sum (b_i d_i+p_i Z_i)+kn_o c_o+O(SF). \tag{J.12}
\] The forcing sum is \(O(k)\) since
\(\sum(X_i^2+p_i^2+Z_i^2)+(d-k)c_o^2\lesssim k\). Damping and
\(|\Delta l|\le2j\) give \(|l|\le C\). For \(X_i>2R+2\sup|l|+2\) both
component rates are negative. Allowing the total injection for overshoot
gives \(X_i\le C\).

For each fixed \(h>0\) the time with \(l<-h\) is bounded uniformly.
Indeed on this set \(W_0/k\) has a positive lower bound. Otherwise take
a sequence with \(k\to\infty\) and this ratio tending to zero, extract
limits of \(l,n_o\) and a weak limit of the empirical laws of
\((a_i,b_i,p_i)\) on their compact box. Write \((a,b,p)\) for the
limiting variables and \(X=b+p\). Then \(n_o\to0\) by the complementary
term and \(\int(X-a)=0\) since \(k^{-1}\sum(X_i-a_i)=-n_o-l/(2k)\). The
limiting expectation of the continuous nonnegative teacher integrand in
\(W_0\) is zero. On the limiting support positive \(b\) requires
\(X=a+l\) and positive \(p\) requires \(b+gp=g a+l\). Both positive
would give \(p=a\), \(b=l<0\). Thus \(X\le a-\min(1,h/g)\), a
contradiction. The infimum is therefore positive uniformly for large
\(k\). Dividing the bound on \(\int W_0/k\) by it gives the time bound.

When \(X_i\le1/2\) both half log rates are at least \(l+1/2-F\). Thus
excursions below \(1/2\) have bounded log loss by the preceding estimate
at \(h=1/4\) and the deletion log budget. Indeed outside this set the
rates are positive, inside they are bounded below, and a downward jump
costs at most its log loss on \(b_i\), including a jump across the
level. This gives \(X_i\ge c\).

Now the same compactness proof at \(l>h\) gives a contradiction since
\(c_o=o(1)\) under the test again forces \(n_o\to0\) along a violating
sequence, \(X>0\) and all possibilities have \(X\ge a+h/g\) (in the
mixed case \(p=a,b=l\)). This proves the time estimate in (J.10).

For \(p_i\le .1\) the log ratio \(p_i/b_i\) when positive grows at rate
at least \(2\delta(.9)-4F\), and jumps help. If \(X_i\) has a very small
lower bound this alone need not bound the ratio at first hit. To see the
required pre-hit bounds, use \[
 b_i'/(2b_i)=l+a_i-b_i-p_i+f_i . \tag{J.13}
\] Below \(.4\) before hit the same excursion proof gives \(b_i\ge c\),
also on the incoming side at hit. The terminal waiting ratio is at most
\(.1/\inf b_i\) on the waiting interval. Integration backwards gives
(J.10), also when the earlier mass is zero. After hit, on each excursion
of \(p_i\) below \(.1\) its ratio to \(b_i\) starts bounded below and
increases, hence \(p_i\ge c\) by \(X_i\ge c\).

Write \(I=\int l_+\), \(D_i=b_i+gp_i\), \(s_i^*=\delta p_i b_i/D_i\),
\(E_i=d_i-s_i^*\) and fix \(D_*>0\) below the lower bound for \(X_i\).
Adding (J.8) gives \[
 d_i'/2=X_i l-D_i d_i+\delta p_i b_i+b_i f_i+p_i f_i^p
       =X_i l-D_i E_i+O(X_iF). \tag{J.14}
\] For each small fixed \(h\), \(\int l_+^2\le hI+C_h\). For total
variation including jumps we claim \[
 \operatorname{Var}s_i^*\le C_h+C h I,                              \tag{J.15}
\] with \(C\) independent of \(h\). Before hit use the backward decay,
\(|b_i'|\le C b_i\), \(|p_i'|\le C p_i\), and the partial derivatives
\(\delta g p_i^2/D_i^2,\delta b_i^2/D_i^2\). Thus the variation density
is at most \(Cp_i\), with bounded integral. Jumps cost \(O(j)\). After
hit suppress \(i\) and subtract \(1/g\) times the pole log equation from
the background log equation to obtain \[
 w=b p^{-1/g}\asymp b,\qquad (\log w)'=2\theta(l-b)+2(f-f^p/g) .       \tag{J.16}
\] Jumps decrease \(w\). Integrating its equation gives \[
 \int b^2+\int b l_-\le C+C\int b l_+, \tag{J.17}
\] since \(w\asymp b\) and \(\int wF\le C\). Absorbing a small multiple
of \(\int b^2\) gives \(\int b(b+|l|)\le C(1+\int l_+^2)\). By (J.14) \[
 (d_-)'\le-2D_i d_-+C(l_-+F) \tag{J.18}
\] with positive jumps bounded by deletions. For any fixed \(h_0>0\) a
common upper bound is \(Ch_0+e(t)\) where, for the cumulative deleted
mass \(J_-\), \[
 e(t)=C e^{-2D_*t}+C\int_{[0,t]} e^{-2D_*(t-s)}
 \left[(F+l_-{\bf1}_{l_->h_0})\,ds+dJ_-(s)\right],\qquad \int e\le C_{h_0}.
 \tag{J.19}
\] Choose \(h_0\) with \(2(1+C)h_0<D_*\). Splitting \(l_+\) at this
level too gives \(b'/b\le D_*+e_1\), \(e_1=2(e+F+l_+{\bf1}_{l_+>h_0})\)
with bounded integral. As \(bd_-\) is bounded, \[
 (b d_-)' \le -D_* b d_-+C e_1+Cb(l_-+F). \tag{J.20}
\] Positive jumps cost \(Cj\). Thus \(\int bd_-\le C(1+\int l_+^2)\),
and moving \(2bd_+\) to the left in the signed \(b\) equation gives the
same bound on \(\int bd_+\). Since \(a-p=b-d\),
\(|p'|\le C(|l|+|d|+b+F)\) and \(|\partial_p s^*|\le Cb\), the variation
density after hit is at most \(Cb(|l|+|d|+b+F)\). This proves (J.15) by
splitting \(\int l_+^2\) at the independent level \(h\).

For \(L_E=\sum(E_i)_++l_+/2\) we have \[
 L_E'\le-cL_E+CkF+\sum|(s_i^*)'|,\qquad
 (l_+)'\le-ck l_++C(L_E+kn_o c_o+kF). \tag{J.21}
\] When \(l\le0\) differentiate the positive parts using (J.14). When
\(l>0\), mass balance gives \(L_E=\sum(E_i)_--kn_o-\sum s_i^*\).
Negative parts have damping \(2D_*\) and favourable common term. The
extra damping on \(kn_o\) absorbs \(2kn_oc_o\) since \(c_o=o(1)\) under
the test. The derivatives of \(s_i^*\) cancel on negative parts and cost
at most one absolute derivative elsewhere.

The scalar bound uses \(b_i d_i+p_i Z_i=D_i E_i\) and
\(\sum D_i E_i\le C L_E\). These inequalities hold almost everywhere,
including level sets at zero. At jumps the costs are \(Cj\). Integrating
in order gives \[
 k^{-1}\int L_E\le C+C k^{-1}\sum_i {\rm Var}(s_i^*),\qquad
 I\le C+C k^{-1}\int L_E+C\int n_oc_o. \tag{J.22}
\] The last integral is \(O(k^{101}/(d-k))=o(1)\). Hence
\(I\le C_h+C h I\). Choose \(h\) last with \(Ch<1/2\). Now
\(n_o(t)\le n_o(0)e^{2I+2}\) closes the test strictly. \(\square\)

\subsection{Consequences for the clock}

Put \(\lambda(t)=\int_0^t ds/B(s)\),
\(\mathcal R(t)=\exp(2\theta\int_0^t l)\), \(B_g=(\prod b_i)^{1/k}\) and
\(\nu=1+1/(2k)\).

\textbf{Lemma 4 (age and deviations).} Under Lemma 3,
\(b_i(t)\lesssim b_i(s)\) for \(s\le t\) and
\(b_i(t)\lesssim(1+t-s)^{-1}\) for \(\sigma_i\le s\le t\). We have \[
 \begin{aligned}
 &b_i(t),\ n_o(t)/n_o(0),\ \mathcal R(t)\gtrsim (1+t)^{-C},
 \quad n_o+c_o\lesssim(1+t)^{-1},\quad kn_o=o(B),\\
 &\int (|l|+\max_i(d_i)_-)\lesssim 1+H,\quad
 \int\max_i(Z_i)_+\lesssim1,\quad \int_{\sigma_i}^{\rm end}|a_i-p_i|\lesssim 1+H .
 \end{aligned}\tag{J.23}
\] Integrals after a missing hit are zero. There is a common envelope
\(E_b\) with \[
 |b_i-a_i|\le E_b(t)+C\exp(-c(v-t))\quad(t\le v\le\sigma_i),\qquad
 \int E_b\lesssim1+H,\quad 0\le E_b\le C.                         \tag{J.24}
\] Also \(\int_{\rm waiting}(d_i)_+\le C\) per line and \[
 \int|\alpha_i-a_i^2{\bf1}_{t<\sigma_i}|\lesssim1+H,\qquad
                       \alpha_i\ge c\text{ while waiting}.         \tag{J.25}
\]

\textbf{Proof.} From a learned time \(s\), multiply \(\mathcal R\) by
the exponential of the accumulated error and log jumps of \(w\) in
(J.16), calling the result \(\widetilde{\mathcal R}\). The factor is
bounded above and below since injections after hit cost at most their
mass divided by the pole floor in log units. Then
\(\widetilde{\mathcal R}/w\) is continuous with derivative
\(2\theta\widetilde{\mathcal R}p_i^{1/g}\). Thus \[
 b_i(t)\asymp\frac{\mathcal R(t)}{\mathcal R(s)/b_i(s)+\int_s^t\mathcal R}
 \lesssim(1+t-s)^{-1}. \tag{J.26}
\] Indeed \(\mathcal R(t)\lesssim\mathcal R(v)\) for any \(v\le t\) by
(J.10). The same formula gives forward comparison, which extends across
a hit by the waiting floor. Starting at hit gives
\(b_i(t)\gtrsim\mathcal R(t)/(1+t)\) since \(\mathcal R\) is bounded
above.

Averaging (J.8) gives \((\log B_g)'=2(\nu l+n_o)+O(F)\). Subtract
\(1/\nu\) times this equation from the log equation for \(m_o=n_o+c_o\).
The remaining drift is \(-2\gamma_o m_o+O(F)\),
\(\gamma_o=(c_o+n_o/\nu)/m_o\in[1/\nu,1]\) constant. With \(H_o\) equal
to \(B_g^{1/\nu}\) times the exponential of the integrated error and
jumps of \(\log(m_o/B_g^{1/\nu})\), we have \[
 m_o(t)=\frac{H_o(t)}{H_o(s)/m_o(s)+2\gamma_o\int_s^t H_o}. \tag{J.27}
\] Forward comparison gives \(H_o(t)\lesssim H_o(v)\) for \(v\le t\), so
\(m_o(t)\lesssim(1+t)^{-1}\) and \(n_o\lesssim n_o(0) B_g^{1/\nu}\).
Integrating the mean equation now gives \[
 c\mathcal R/(1+t)\le B_g\le C\mathcal R^{\nu/\theta}(1+t)^C . \tag{J.28}
\] As \(\nu/\theta-1\) is bounded away from zero,
\(\mathcal R\gtrsim(1+t)^{-C}\) and \(\int_0^t |l|\lesssim 1+\log(1+t)\)
by (J.10). Log integration gives the relative complement lower bound.
Since \(B_g\ge k^{-C}\), \(B_g^{1/\nu-1}\le k^{C/(2k+1)}\) and
\(B_g\le B/k\), we get \(kn_o/B\lesssim n_o(0)\).

Convolve the negative deviation inequality with all of \(l_-\) to bound
the integral of \(\max_i(d_i)_-\). On \(Z_i>0\),
\(g d_i=Z_i+\delta b_i\) gives \(Z_i'/2\le D_i(l_++F-Z_i/g)\). A common
exponential convolution with the injections multiplied by \(g\) bounds
the positive parts, giving their asserted integral. Since
\(g(p_i-a_i)=Z_i-b_i\), the excess has bounded integral. Integrate the
pole log equation from hit, with bounded endpoints and bounded log
jumps, and use \(\int b_i\lesssim1+H\) there to control the signed
deficit and hence its absolute integral.

While waiting, damp \(b_i-a_i\) at rate \(2b_i\ge c\) with forcing
\(2b_i(l-p_i+f_i)\). Convolution of \(p_i\) is at most \(C e^{-c(v-t)}\)
by (J.10). The remaining convolution with \(|l|+F\), maximum initial
error and deleted mass gives (J.24), using the common lower damping
constant. It is uniformly bounded by the bounded inputs and total jump
budget. For an upper bound use just \(l_++F\) and favourable deletions,
then add \(p_i\) to bound \((d_i)_+\). Expanding
\(\alpha_i-a_i^2=a_i(b_i-a_i)-p_i b_i\) before hit and using age after
hit proves (J.25). \(\square\)

\textbf{Lemma 5 (a backward estimate).} Under Lemma 3, \[
 B(t)\le k^{1/4}\quad\Longrightarrow\quad B(t)\lambda(t)\gtrsim H^2 . \tag{J.29}
\]

\textbf{Proof.} Summing the polynomial lower bound gives \(t\ge k^{c'}\)
for some \(c'>0\). For \(U_0=\min(t/2,k^{1/4})\) work backwards through
\([t-U_0,t]\), stopping \(r_v=\mathcal R(v)/\mathcal R(t)\) at a large
fixed maximum \(M\). Multiplying out (J.26) yields \[
 b_i(v)\le C b_i(t)(r_v+M(t-v)b_i(v)). \tag{J.30}
\] If the hit intervenes, start (J.26) there and use (J.10), including
\(\mathcal R(\sigma_i)\lesssim\mathcal R(v)\). If still waiting at
\(t\), use (J.10) directly. Absorb the second term except for
\(O(MU_0 B(t))\) indices with \(CMU_0 b_i(t)>1/2\). Each exceptional
ratio is at most \(CM(1+U_0)\). The geometric mean equation and
\(\int_v^t n_o=O(1)\) give \[
 r_v^{\nu/\theta}\lesssim B_g(v)/B_g(t)
 \le C r_v[CM(1+U_0)]^{O(MU_0B(t)/k)} \tag{J.31}
\] since \(r_v\gtrsim1\). The last factor has log
\(O_M(k^{-1/2}\log k)\), excluding contact for large fixed \(M\). Thus
\(b_i(t-u)\lesssim b_i(t)\) up to \(c/b_i(t)\) by absorption and is
bounded thereafter. Integrating with weight \((1+u)^{-2}\) costs
\(O(b_i(t))\) per line. Cauchy-Schwarz gives
\(\log^2(1+U_0)\lesssim B(t)\lambda(t)\) as required. \(\square\)

We record a further consequence of the algebra for intervals without
jumps. Suppose \(S\asymp k\), \(c_o=o(1)\), \(c\le X_i\le C\), and let
\(L_d=\sum(d_i)_++l_+/2\), \(m_b=k^{-1}\sum p_i b_i\). Then \[
 (L_d/k)'\le-c L_d/k+C(F+m_b),\qquad
 (|l|)'\le-ck|l|+Ck(L_d/k+n_o+m_b+F). \tag{J.32}
\] Indeed on \(l\le0\) sum (J.14) on positive parts, paying the source
\(2\delta p_i b_i\). On \(l>0\) use \(L_d=\sum(d_i)_--kn_o\) and absorb
the complement cost as for (J.21). In the scalar equation use
\(\sum|d_i|\le2L_d+kn_o+|l|/2\), absorbing \(O(|l|)\) into damping of
order \(k\). Convolution with \(\lambda'e^{-\lambda' v}\),
\(\lambda'\ge c\), preserves a bound \(C/(1+v)\) by splitting at
\(v/2\).

\subsection{Initial interval}

Generate \(m\) independent labels \(q\) of independent standard normal
coordinates in the completed frame. The actual initial row in normalized
units is \(\sqrt{S_0/(a_*md)}q\). For continuum calculations use the
original Gaussian probability on retained labels, without renormalizing.
Transport the unscaled rows starting at \(\sqrt{S_0/(a_*d)}q\),
weighting the measure of directions by squared radius. Sampled
comparison rows have the extra divisor \(\sqrt m\). A test follows the
continuum field even when excluded. Write \(s_i=q_i^2/2\) for the
teacher scores.

Require \(q_j^2\le4D\) for all coordinates, the teacher square sum
within \(.1k\) of \(k\), the complementary square sum within a factor
two of \(d-k\), and square sum at least \(c_R k\) on every subset of at
least \(k/(400R)\) teachers. Use a sufficiently small \(c_R>0\). For the
initial background also require \(s_i\le\eta_o D\) for all teachers with
fixed \(0<\eta_o<.05\). These cuts preserve the symmetries in Section 2.
There are no poles during this interval.

\textbf{Lemma 6 (reset estimates).} Given any small fixed
\(\varepsilon_s>0\), there is \(t_b=C_b\log d\) with \(C_b\) independent
of large \(P\) such that the following hold for sufficiently large fixed
\(P\), with probability \(1-o(1)\). Write \(v_i=b_i\) on teachers and
\(v_i=c_o\) elsewhere in this interval. At \(t_b\),
\(|l|+\max_i|d_i|=O(1/\log d)\) on teachers. For the unscaled test
\(z^*\) at \(t_b\), \[
 \begin{split}
 & (z_i^*)^2=b_i q_i^2(1+O(\varepsilon_s)),\qquad
 |z^*|^2\asymp k,\qquad n_o\asymp1/\log d,\\
 & \Lambda_i=D^2\int_0^{t_b}a_i v_i/S\,dt\le C D^3/(Pk)\le\varepsilon_s D,\\
 & 3D^2 b_i/(z_i^*)^2=3D^2/(2s_i)-\Lambda_i+
 O_c(1+ D^3 k^{-1}\sqrt{D/k})\qquad (s_i\ge cD).
 \end{split} \tag{J.33}
\] In the last line \(c>0\) is any fixed constant and we use sample
tests. The first coordinate estimate includes complementary coordinates
with \(c_o\) in place of \(b_i\). The first line holds on the support
and all sampled tests. The Frobenius error on sampled background rows
and the individual relative errors on all sampled tests, comparing
actual rows with \(z^*/\sqrt m\), are at most \(e^{-.4\eta_oD}\).

\textbf{Proof.} All samples pass the norm, subset and coordinate
restrictions with high probability. The maximum failure costs
\(O(md e^{-2D})\), and the norm tails are \(O(e^{-ck}+e^{-c(d-k)})\) per
row. A failing subset requires at least half the minimum size to have
modulus below a small fixed number, with probability \(e^{-c_R' k}\) by
a binomial union. Gaussian integration gives removed probability and
relative initial moment changes at most \(e^{-.8\eta_o D}\), using the
normal tail with a factor \(O(1+D)\) for a squared coordinate and
Cauchy-Schwarz for the norm and subset exclusions. The omitted sample
fraction is at most \(e^{-.7\eta_o D}\) with high probability by
Markov\textquotesingle s inequality. On all samples the \(j\)th largest
teacher square is at most \(C(\log(ek/j)+D/j)\), since the subset and
sample union costs \(\exp(D+j\log(ek/j))\) against
\(\exp(-C'(j\log(ek/j)+D))\) for arbitrarily large fixed \(C'\) by
increasing \(C\). Thus \[
 \sum_{i\le k} q_i^4\lesssim k+D^2\lesssim k . \tag{J.34}
\]

Extend \(a_i\) by zeros, \(d_i=v_i-a_i\) and \(f_i=f_o\) off span. Test
\(\max v_i\le100RS/k\) and \(1/2\le z_i^2/(v_i q_i^2)\le2\) on the
support and sampled tests, using the multiplicative solution at zeros.
If teachers carry half the mass, at least \(k/(400R)\) have
\(v_i\ge S/(4k)\), since these carry at least \(S/4\). Otherwise use the
complement norm. Thus \(r=|z|^2\asymp S\) and the largest direction
square is \(O(D/k)\). In (J.9) the tail is
\(CS e^{-ck/D}\le(S/k)O_N(k^{-N})\) for each fixed \(N\). Hence (J.7)
gives \[
 |R_i|+|f_i|\le C(D/k)(1+S/k). \tag{J.35}
\] Here and in the two tests the constants before time integration are
independent of \(C_b,P\).

The student kernel integral lies between \(S\) and \((\pi/2)S\), the
teacher one between \(A\) and \(A+b_0R\) by (J.4) and the series. Thus
above \(4A\), \(S'\le-2S^2\), and below \(A/4\), \((\log S)'\gtrsim k\).
This proves entry and invariance in \([A/4,4A]\) within
\(O((1+\log d)/k)\) and \(\int_0^t S\lesssim kt+\log d\). Subtracting
the moment log rate from twice (J.7) gives total absolute log ratio
change at most \[
 C\frac Dk(C_b\log d+\log d/k)\le C(C_b+1)/P+o(1). \tag{J.36}
\] At \(k=\lceil D^2\rceil\) the factor \(D\log d/k\) tends to \(1/P\).
We impose a fixed small margin on (J.36), including the requested
tolerance.

Through entry and another \(O(\log k/k)\) the same integration gives
\(o(1)\). The spread of log moments has upper derivative at most
\(2R+4\max|f_i|\) by damping of the extremal difference. It stays
\(o(1)\) through this short time, so \(v_i\asymp S/d\). After entry
\(l'=-4Sl+4\sum_{\rm all}v_i(d_i-f_i)\) gives \(|l|\le5R\) after the
additional time. Thereafter \(E_0=CD/k\) bounds \(|f_i|\). At a maximum
of \(l-2E_0\) and all \(d_i\), the former has negative drift if active,
the latter have derivative at most \(6v_iE_0\). Up to \(6R\) this costs
at most \(42R t_b E_0\), made less than \(R/2\) by \(P\). The lower face
\(l=-6R\) points up. Thus \(v_i\le7R\), \(S=A+O(1)\) and the maximum
test improves. These arguments apply simultaneously on every prefix.

At this stage put
\(\mathcal D=\sum_{\rm all}[v_i-a_i-a_i\log(v_i/a_i)]\), using \(v_i\)
at zero target, and \(\mathcal Q=l^2/2+\sum_{\rm all}d_i^2\). Initially
here \(\mathcal D=O(k\log d)\) since \(v_i\asymp k/d\). Direct
differentiation gives \[
 \mathcal D'=-2\mathcal Q+2\sum_{\rm all}d_i f_i\le-2\mathcal Q+Ck E_0,\qquad
 \mathcal Q'=4\sum_{\rm all} v_i(d_i-l)(l-d_i+f_i)\le S E_0^2. \tag{J.37}
\] Within \(C'\log d\) one gets \(\mathcal Q/k\le C/C'+CE_0\) somewhere,
thereafter an increase at most \(Ct_b E_0^2=o(1)\). The forcing average
for \(l\) is bounded by \((\max v_i\,\mathcal Q/S)^{1/2}+E_0\). Thus
\(|l|\le .1\) after one more unit for large \(C'\). Each teacher below
\(.5\) then has log speed at least \(.7\) and cannot cross back. Its log
deficit is at most \(C(1+C')\log d\) by the bounded rates since entry.
These times determine a finite \(C_b\) leaving half the interval. We
choose it under the fixed margins just used and then impose them by
\(P\).

On the last half \(B_g\asymp1\), so (J.27) gives
\(n_o+c_o\lesssim(1+v)^{-1}\) in elapsed time \(v\), since
\(t_bE_0=O(1)\). For the reverse bound start (J.27) at mass entry with
\(n_o\asymp1\). Divide numerator and denominator by the final \(H_o\).
Its earlier values relative to the final one are bounded by bounded
\(B_g\) and its final lower bound. Choose the error factor one at entry,
so the final \(H_o\) is bounded below. Thus
\(n_o(t_b)\gtrsim(1+t_b)^{-1}\). Convolving (J.32) with no poles first
for \(L_d/k\), then \(|l|\), then (J.14) for each teacher gives
\(O((1+v)^{-1}+E_0)\), as claimed. Also \[
 \int_0^{t_b}(|l|+\max_{\rm all}|d_i|+(D/k)(1+S/k))\,dt\lesssim\log d . \tag{J.38}
\] Indeed during entry \((|\log(S/A)|)'\le-4|S-A|+O(1+S/k)\) by the mass
equation and maximum test. Thereafter the rates are bounded.

For precision, \(\int z_i^2z_j^2/r\) in label probability is
\(O(v_i v_j/S)\) by the ratio test. Thus (J.9) costs \(O(S/k^2)\) and
the common teacher fourth sum on samples is \(O(1/k)\) by (J.34). In a
squared coordinate average the same bound follows by Gaussian sixth
moments, and the own \(G\) term costs \(O(1/k)\). Consequently the log
ratio error rate on samples is \(O((1+q_i^2)/k+S/k^2)\) on teachers,
omitting \(q_i^2\) off span. Integrating and using the coarse bound to
exponentiate gives relative square errors \(O((1+q_i^2)D/k)\) and
\(O(D/k)\) respectively throughout.

For each fixed time the deterministic weights \(v_i/S\) sum to one with
maximum \(100R/k\). The centred weighted square log moment is at most
\(C\tau^2/k\) for \(|\tau|\le ck\) by the normal integral. Thus the
weighted sum differs from one by \(O(\sqrt{D/k})\) on all samples
throughout, by exponential Markov on a sufficiently fine \(d^{-C}\) mesh
and a union over samples. The normalized weights have polynomial speeds
by (J.8), (J.35), and the square sums are \(O(d)\). Summing the relative
errors with weights \(v_i q_i^2/S\) costs \(O(D/k)\) by (J.34), so
\(r/S=1+O(\sqrt{D/k}+D/k)\).

For \(s_i\ge cD\), \(y=z_i/\sqrt{v_i}\) satisfies \(y^2\asymp_c D\).
Differentiation gives \[
 (3D^2/y^2)'=-D^2 a_i v_i/r\,(1+O(D/k))+O_c(D(1+S/k)/k). \tag{J.39}
\] The additive error integrates to \(O_c(1)\), the initial moment
change costs exponentially little and replacing \(r\) by \(S\) and
dropping the series error costs \(O_c((D^3/k)\sqrt{D/k})\). This proves
(J.33), keeping the full deterministic shift \(\Lambda_i\).

\textbf{Comparison with the actual start.} We give the distance
calculation also used later. For two arrays write \(J_{\rm row}\) for
their Frobenius distance and suppose the sum of squared lengths in each
is \(O(U)\). For the sum of row outputs the derivative norm is
\(O(\sqrt U)\) and the remainder using the derivative at the first array
is \[
 O(U^{1/4}J_{\rm row}^{3/2}+J_{\rm row}^2). \tag{J.40}
\] This is Appendix A (A.16) for the even output. Indeed the sign change
for directions at angle \(\vartheta\) restricts the Gaussian to wedges
of probability \(\vartheta/\pi\), independent of planar radius and
orthogonal coordinates. The derivative of \(\Phi\) therefore varies by
\(O(\sqrt{|z||h|}+|h|)\) over displacement \(h\), using the size bound
for \(|h|\ge |z|/2\). Integrate and use Hölder\textquotesingle s
inequality, equally for integrals over labels.

For a fixed comparison residual with potential \(\mathcal H\), the row
field is the gradient of \(-|z|^2\mathcal H(\widehat z)\). The Hessian
of \(|z|^2\mathcal H(\widehat z)\) in radial and tangent coordinates is
\[
 \begin{pmatrix}2\mathcal H&(\nabla_s\mathcal H)^T\\
 \nabla_s\mathcal H&2\mathcal H I+\nabla_s^2\mathcal H\end{pmatrix} . \tag{J.41}
\] This follows by differentiating
\(|z|(2\mathcal H u+\nabla_s\mathcal H)\). On relative segments of size
\(d^{-10}\) about start tests the absolute potential and the upper
curvature of the negative expression are bounded by \(G_b\) equal to a
constant times the integrand of (J.38). Indeed the quadratic is exact,
higher teacher terms have \(J_4''(v)=O(v^2)\) at small coordinates and
the projected ambient Hessian of \(-V\) is nonpositive. Bound the other
terms by (J.9) including the projection correction. Thus segment
integration bounds the contribution of the fixed field to the derivative
of half the squared distance by \(G_b J_{\rm row}^2\).

For a fixed deterministic restriction and time the sampled output is an
average of independent Hilbert space variables bounded by \(d^C\), zero
on exclusions. Its expected norm error is at most \(d^C/\sqrt m\) by
variance. Changing one label costs \(2d^C/m\), so bounded differences at
tolerance \(e^{-D/4}/2\) gives failure at most \(\exp(-c e^{D/2}/d^C)\)
for large \(P\). Polynomial speeds and a mesh \(e^{-D}\) give error
\(\le e^{-D/4}\) throughout.

Stop background Frobenius error \(J_b\) and individual errors relative
to test lengths, including omitted tests, at \(d^{-10}\). Total sample
mass is \(O(U)\) with \(U=S_0+k\) by the ratio and norm tests and mass
bounds. Omitted actual mass is at most \(d^C e^{-.7\eta_o D}\). Put
\(\varepsilon_b=d^C e^{-.7\eta_o D}+e^{-D/4}\). Let \(Y\) be the actual
output minus the reference output and \(T_b\) the output differential at
the actual background rows applied to the actual minus comparison row
vector. The contribution from changing fields in the half derivative of
\(J_b^2\) is \(-\langle Y,T_b\rangle\) by the gradient equation. By
(J.40) this contributes at most
\(-N^2+CN(U^{1/4}J_b^{3/2}+J_b^2+\varepsilon_b)\), where \(N=\|T_b\|_2\)
since \(Y-T_b\) consists of the remainder, omission and sampling errors.
Completing the square gives \[
 (J_b^2)'\le C(G_b+\sqrt U J_b+J_b^2)J_b^2+C\varepsilon_b^2 . \tag{J.42}
\] For each relative distance \(h\) the fixed field bound and the log
speed of the comparison length give
\(h'\le C G_b h+C(1+h)(\sqrt U J_b+\varepsilon_b)\) by the derivative
size bound, including on omitted tests. The nonlinear coefficient in
(J.42) integrates to \(o(1)\). Integrating first the square and then the
individual bounds gives \(d^C\varepsilon_b\) by (J.38). All powers of
\(d\) here are independent of large \(P\), so both stops improve and the
asserted precision follows. \(\square\)

\subsection{Comparison during learning}

Reset time to zero at \(t_b\). For positive constants
\(c_0,\eta,\alpha\) put \[
 S_1=\lfloor H^{3/2}\rfloor,\quad s_c=\eta S_1,\quad A_c=\alpha s_c,\quad H_*=c_0 S_1 H^2 . \tag{J.43}
\] Restrict the deterministic background and its sampled part further to
scores \(<s_c\) on teachers. Make grid cuts from zero at spacing
\(k^{-6}\) with \(\widetilde b_i=k^{-6}\lfloor k^6 b_i\rfloor\) computed
before each cut, retaining
\(\sum \widetilde b_i q_i^2\ge .8\sum\widetilde b_i\). All discarded
samples, including the initial exclusions, are called tail rows. The
actual rows always follow the unmodified flow. Assign a tail row once at
first chord distance \(\le e^{-A_c}\) from a signed teacher, adding its
actual squared radius on that line to the reference and continuing to
use its actual radius. The learning interval ends at the last hit. At
simultaneous events take all assignments before the cut and omit the cut
if learning ends. Write \(U_j=u_j^2\) on any unit test. A cap on \(i\)
means \(U_i=u_i^2\ge1-\gamma\), with fixed \(\gamma>0\) sufficiently
small below. Use first entries while waiting.

Write \(n(t)=\inf_{[0,t]}B\). Let \(M_u\) be unassigned tail mass. At
every assignment count the incoming mass once towards cumulative
assignment mass. For a nonempty pole \(f_i^p\) is the mass-weighted
correction to the half log squared-radius rate in (J.8), determined by
the actual flow. For an empty pole use \(-2V(e_i)\).

Until the last hit test \[
 t\le k^2,\qquad \lambda\le L_0/S_1,\qquad B\ge H_*,\qquad
 F=K s_c/n(t),\qquad \int F\le1/2 .                     \tag{J.44}
\] Here \(L_0\) is sufficiently large depending on (J.10), (J.25). Bound
by \(F\) the individual background \(R_i\) of (J.7) and all the errors
in (J.8). Both \(M_u\) and cumulative assignment mass must be
\(\le e^{-10A_c}\). Test the joint Frobenius error \(J_0\) of sampled
background and assigned rows at \(e^{-3A_c}\), individual background
errors relative to comparison radii at \(e^{-A_c}\), assigned chords at
\(e^{-A_c/2}\) and field discrepancy \(\mathcal E\) in supremum norm of
the differences of actual and reference potentials and their spherical
gradients at \(e^{-2A_c}\). Assigned comparison rows are the signed axes
with actual radii. Allow grid deletion losses in mass and cumulative
absolute log per coordinate up to \(k^{-1000}e^{-20A_c}\). Apply the
initial score restriction before initializing (J.8) at reset. Start the
grid loss counters with the first grid cut at time zero.

\textbf{Lemma 7 (background and distances).} On every prefix satisfying
these tests, the lower bound on \(B\), the error envelope and its
integral, deletion bounds, distance bounds and field bound improve
strictly, with probability \(1-o(1)\) simultaneously. On retained labels
and for the indicated field quantities one has \[
 \begin{gathered}
 z_i^2\asymp b_i q_i^2,\quad r\gtrsim B,\quad r\lesssim k,\quad
 L_q:=\sum b_i q_i^2\ge .79 B \quad\text{on retained labels},\\
 |V_i/u_i|+|V|+|u\cdot\nabla V|+|f_i|+|f_o|+|f_i^p|\lesssim1/B,
 \end{gathered} \tag{J.45}
\] Here \(z\) is unscaled, \(r=|z|^2\), \(b_j=c_o\) off span in
coordinate estimates and the field estimates hold for arbitrary unit
tests. Define \(L_q\) by the same teacher sum on all samples.

\textbf{Proof.} The reset score restriction costs \(O(k e^{-.8s_c})\) in
mass, \(O(e^{-.8s_c})\) in relative moments by Gaussian integration and
the coarse bounds in (J.33). Thus Lemma 3 starts with its required small
errors. Under (J.44), \(\sup F=O(K\eta/H^2)\) for fixed \(c_0\). Lemmas
3 to 5 give \(B\ge4H_*\) by (J.29) for sufficiently small \(c_0\) given
\(L_0\), automatically for \(B>k^{1/4}\). Since \(B\lesssim n\),
\(\int F\le CK\eta L_0\).

Subtracting half the moment log equations from (J.7) gives the
coordinate comparison in (J.45) by (J.33) and the integral and log jump
bounds.

At each grid time the probability under the unrestricted Gaussian of
failing the cut for any fixed realized weights is bounded, for small
fixed \(a>0\), by \[
 \exp(.8a\textstyle\sum\widetilde b_i)\prod(1+2a\widetilde b_i)^{-1/2}
 \le e^{-cH_*} \tag{J.46}
\] since \(b_i\le C\) and \(\sum\widetilde b_i\ge H_*/2\). This bounds
the deletion integral over the original labels for every vector of
weights. The incoming coordinate comparison and Cauchy-Schwarz bound
each relative loss by \(Ce^{-cH_*/2}\). Even multiplied by \(Ck(1+k^8)\)
this is \(o(k^{-1000}e^{-20A_c})\). This argument applies first at zero
directly with (J.33). Between cuts the bounded moment speeds, rounding,
teacher square sum \(\le2k\) and negligible jumps change the lower test
by \(O(k^{-5})\). Hence \(L_q\ge .79B\). The norm cuts give
\(cB\le r\le Ck\) and \(Q_b\le C s_c/B\) since \(Dc_o=o(1)\).

In (J.9) the tail is \(Ck e^{-cH^2}\) and mixed moments are
\(O(b_i b_j/B)\) by integrating \(z_i^2 z_j^2/r\). In squared coordinate
averages the teacher fourth sum costs \(C\sum b_i^2/B^2\le C/B\) by
sixth moments, and the own \(G\) term costs \(C b_i/B\). The pole
correction is \(-2V(e_i)+O(k^C e^{-A_c/2})\) by the chord and field
bounds. These prove (J.45) and the individual \(Cs_c/B\) bound in (J.7).
Take \(K\) large and then \(\eta\) small.

\textbf{Curvature.} On relative segments of size \(k^{-10}\) about
diffuse comparisons the upper row curvature is bounded by \[
 G_0=C(|l|+\max(d_i)_-+\max(Z_i)_++F),\qquad \int G_0\lesssim1+H. \tag{J.47}
\] Indeed the quadratic costs only \(C(|l|+\max(d_i)_-)\) in an upper
bound. In (J.41) the higher teacher terms cost \(C Q_b\) and the
remaining terms from \(-V\) cost \(C/B\) after dropping its nonpositive
projected Hessian, as at the start. Integrability follows from (J.23),
(J.44).

For assigned rows write \(e\) for the signed axis. In the half
derivative of \(r|u-e|^2\) up to errors of \(O(F+k e^{-A_c/2})\), the
radial and angular contributions per squared distance in the reference
field are bounded above respectively by \[
 l-Z_i,\qquad d_i+\max_j(d_j)_--b_0(a_i-p_i). \tag{J.48}
\] The first is \(-2\mathcal H(e)\) up to these errors. For the second,
the angular equation multiplies each coordinate by \[
 B_j^{\rm ang}-\sum_{\rm all} U_h B_h^{\rm ang},\qquad
 B_j^{\rm ang}=-d_j+(a_j-p_j)G(u_j)-V_j/u_j, \tag{J.49}
\] where \(d_j=c_o\) and the teacher term is absent off span.
Differentiating \(1-u\cdot e\) gives the transverse weighted advantage
over the axis times \((u\cdot e)(1+u\cdot e)/2\) per squared chord. Use
\(G(u_i)=b_0+O(|u-e|)\) and (J.45). The angular coefficient and the sum
of both coefficients are bounded above by (J.47) with the small chord
error since \(d_i-b_0(a_i-p_i)=Z_i+(\delta-b_0)(a_i-p_i)\),
\(\delta<b_0\) and \(g(p_i-a_i)_+\le (Z_i)_+\).

\textbf{Uniform sampling.} Consider deterministic histories with the
fixed start, a given list of rounded cuts and prescribed nonnegative
pole paths. Use common deterministic bounds on the prefix for all such
histories, including polynomial upper and lower lengths on every
surviving label, polynomial pole variation and integrated upper
curvature \(O(1+H)\) on the indicated relative segments. Allow a final
interval without cuts having the same bounds and global upper curvature
of the same integral order. Fix common bounds large enough for Section
10 below, which establishes them for the autonomous reference
independently of sampling. The variation during learning is polynomial
since \(|p_i'|\lesssim p_i\) and injections have bounded sum.

On the same list the distance \(J_F\) in label \(L^2\) between two
backgrounds satisfies \[
 (J_F^2)'/2\le G_0 J_F^2+C(\sqrt k J_F^3+J_F^4)
                 +C\sqrt k J_F\sum|\Delta p_i| . \tag{J.50}
\] Use the curvature of the first history, with its global bound on the
final interval. Indeed the background difference gives the same negative
square as (J.42) with (J.40), and the pole difference contributes the
last term by the derivative bound. Common cuts decrease the square. Up
to \(k^{-110}\) aggregate and individual relative stops,
\(k^{100}(\sqrt k k^{-110}+k^{-220})=o(1)\). Divide by the norm,
regularizing it by \(\sqrt{J_F^2+\epsilon^2}\) and taking
\(\epsilon\downarrow0\). Integration bounds \(J_F\) by
\(k^C\int\sum|\Delta p_i|\). Each absolute row distance satisfies the
individual inequality with curvature coefficient and forcing
\(k^C(J_F+\sum|\Delta p_i|)\) by the derivative bound. Integrate and use
polynomial lower lengths to get the same polynomial estimate for
relative distances. Thus for exponentially close forcings in integrated
norm the stops improve, and both continuum and individual outputs differ
by at most a polynomial times that norm.

There are at most \(1+k^8\) rounded vectors, each with log count
\(O(k\log k)\). Include the last cut index and endpoint side so that no
unmatched deletion is crossed. Record pole values on time cells of
length \(h_F=e^{-.3D}\), rounding values and endpoints at this
precision. On full cells total variation times spacing plus
\(O(kt h_F)\) bounds the integrated path difference for matching
records. Partial cells and unmatched time at the endpoint cost
\(k^C h_F\) by bounded forces and polynomial speeds. Thus a
deterministic representative from each occupied class suffices with
interpolation error \(k^C h_F\). The log count is at most
\(O(k^9\log k)+k^C e^{.3D}\). For a fixed representative the sampled
background output, zero on exclusions, has expected norm error at most
\(k^C/\sqrt m\) and changing one label costs \(k^C/m\). Bounded
differences at \(e^{-D/5}/4\) gives negative log failure at least
\(e^{.6D}/k^C\). This beats the log count and \(k^C h_F=o(e^{-D/5})\).
Hence the sampled background output differs from its integral by at most
\(e^{-D/5}\) also on paths selected by the sample.

\textbf{Actual distance.} The mean of the sampled output bounds sampled
mass, giving total compared mass \(O(k)\) and
\(\mathcal E\lesssim\sqrt{k}J_0+M_u+e^{-D/5}\) by the derivative bound
and bounded feature value and spherical derivative in \(L^2\). Add to
the diffuse output differential the assigned terms
\(rD\psi_u[(I-uu^T)(u-e)]\). These pair with minus the output
discrepancy in the half derivative of the angular distance square. By
(J.40) the total remainder is \(C(k^{1/4}J_0^{3/2}+J_0^2)\) since
removing the radial part costs \(O(r|u-e|^2)\) per assigned row.
Complete the negative square as in (J.42), adding \(C\mathcal E J_0^2\)
for the radial discrepancy. Thus \[
 (J_0^2)'\le C(G_0+k e^{-A_c/2})J_0^2+
 C(e^{-2D/5}+M_u^2+\sqrt k J_0^3+J_0^4). \tag{J.51}
\] Assignments add at most \(e^{-2A_c}\) times injected mass to the
square, at most \(e^{-12A_c}\) in total, and cuts decrease it.
Integration from Lemma 6 gives \(J_0\le k^C e^{-6A_c}\) and
\(\mathcal E\le e^{-5A_c}\). For individual background rows integrate
the absolute distance inequality in unscaled coordinates with forcing
\(k^C\mathcal E\) and use polynomial lower lengths. For assigned chords
integrate the angular bound alone from \(e^{-A_c}\) with forcing
\(C\mathcal E\). All distance tests improve since \(A_c/H\to\infty\).
\(\square\)

\subsection{Directions and deadlines}

All results through Section 9 concern prefixes with the comparison tests
in force. We take the actual directions and masses on every sample,
including retained and assigned rows.

\textbf{Lemma 8 (persistence in a cap).} For fixed sufficiently small
\(\gamma>0\), entry on a waiting line implies assignment within
\(C(1+A_c)\) unless hit or truncation intervenes. From first entry to
any waiting endpoint the log mass gain is \(4\beta a_i\) times duration
up to \(O(1+H)\).

\textbf{Proof.} By (J.49), while \(U_i\ge1-\gamma_0\) and \(i\) waits,
the advantage over every transverse direction is at least \[
 .9(1-\gamma_0)/6-R b_0\gamma_0-(d_i)_+-\max_j(d_j)_--C/B . \tag{J.52}
\] Take \(\gamma_0\) so the first two terms give \(>.12\). On any
waiting interval of length \(a\) the integral of the negative costs is
\(\le .04a+C\). This follows from (J.19) with a sufficiently small fixed
level, \(\int_{\rm waiting}(d_i)_+\le C\) and (J.45). For the transverse
norm divided by axial modulus the common projection cancels. Its upper
derivative is at most minus the advantage times the ratio plus
\(C\mathcal E\) inside the larger cap. Hence the ratio, starting at time
\(v\), is bounded up to exit by \[
 C e^{-.08(t-v)}\sqrt{(1-U_i(v))/U_i(v)}+C e^{-2A_c}, \tag{J.53}
\] using variation of constants with angular forcing \(O(\mathcal E)\).
Choose \(\gamma\) so entry to \(1-\gamma\) keeps the row in
\(1-\gamma_0\) until hit. Its angular distance has bounded integral
there and assignment occurs within \(C(A_c+1)\) unless hit intervenes.
Indeed a retained sampled row is diffuse by (J.45) and the distance
bound, and a row assigned elsewhere cannot enter by the chord bound. By
(J.7), (J.10), (J.24), (J.45) the log mass gain from cap to any waiting
endpoint or hit is \(4\beta a_i\) times duration up to \(O(1+H)\),
including time after assignment. Indeed on the axis the rate is
\(2(l-d_i+\delta(a_i-p_i)-2V(e_i))\), and the change off axis is bounded
by \(C(1-U_i)+C/B+O(\mathcal E)\). The integrated error is bounded as
asserted by (J.10), (J.23), (J.24), (J.44) and the ratio estimate.
\(\square\)

\textbf{Lemma 9 (lifting the directions).} Write \(Z(0)=|z^*|\),
\(\lambda_i=b_i\) on teachers and \(\lambda_j=n_o(t)/n_o(0)\) on the
complementary block. Define \[
 Z'/Z=l+\sum_{\rm all} U_j B_j^{\rm ang},\qquad
 y_j=Z u_j/\sqrt{\lambda_j},\qquad Z^2=\sum_{\rm all}\lambda_j y_j^2 , \tag{J.54}
\] keeping \(Z\) continuous at jumps. Let \(Z_o^2\) be the complementary
contribution and \(Z_{-i}^2=Z^2-b_i y_i^2\) for a teacher. Up to the
first \(|y|\ge k^{L_{\rm cut}}\), for a sufficiently large fixed
exponent, we have \[
 y_i'=[(a_i-p_i)G(u_i)-V_i/u_i-f_i]y_i+\zeta_i,\qquad |\zeta|\le k^C\mathcal E|y|,       \tag{J.55}
\] with no teacher term and \(f_o\) off span. Moreover \[
 |y_i|\ge c|q_i|-e^{-A_c}\quad(i\le k),\qquad
 Z^2\gtrsim L_q,\qquad Z_o^2\le Ckn_o+e^{-A_c}=o(B). \tag{J.56}
\] After cutoff every teacher with \(|y_i|\le k^{21}\) at cutoff has
\(U_i\le k^{-20}\) thereafter, and the same holds for the whole
complementary block with its norm.

\textbf{Proof.} Substitution of (J.49) cancels the projected mean. The
tangent discrepancy is multiplied by \(Z/\sqrt{\lambda_j}\), giving
(J.55) since the factors \(\lambda_j\) and inverses cost powers of \(k\)
by (J.23). At cuts multiply each \(y_j\) by the square root of the
incoming to outgoing moment ratio. The total log cost is negligible. By
Lemma 6 the initial teacher moduli equal \(|q_i|(1+O(\varepsilon_s))\)
up to exponentially small additive error, and the initial complementary
norm squared is \(O(kn_o(0))\). By (J.45) and the bound on
\((p_i-a_i)_+\), the diagonal rates are bounded below by
\(-C(1/B+\max_i(Z_i)_+)\), of bounded integral, and above on the
complement by \(C/B\). Before cutoff the forcing is at most
\(k^{C+L_{\rm cut}}\mathcal E\). Integrating the modulus inequalities
gives (J.56), using the teacher norm cut and polynomial lower moments to
absorb the additive errors in the sum.

After cutoff divide by \(|y|\). For \(h=|y_i|/|y|\) or the analogous
block ratio, the corresponding direction square is \(\le k^{C_1}h^2\),
with \(C_1\) independent of \(L_{\rm cut}\). The normalized equation
subtracts the mean diagonal rate and the normalized radial forcing. Thus
\[
 h'\le C(1/B+\max_i(Z_i)_+)h+k^{C_2}h^3+k^{C_2}\mathcal E \tag{J.57}
\] in upper derivative, with negligible cumulative multiplicative jumps.
Take \(L_{\rm cut}\) so large that
\(k^{C_2+2}(k^{21-L_{\rm cut}}+e^{-A_c})^2=o(1)\) and
\(k^{C_1}(k^{21-L_{\rm cut}}+e^{-A_c})^2=o(k^{-20})\). Testing at a
large constant times \(k^{21-L_{\rm cut}}+e^{-A_c}\) and integrating
proves the assertion. This applies also at a jump across cutoff.

Here are more precise consequences before cutoff. On a teacher excursion
\(|y_i|\le2|q_i|\) apply (J.55) from reset or the last equality. The
negative teacher term integrates to at most
\(C\sup_{s\le t}q_i^2/L_q(s)\) by (J.56) and
\(\int\max(p_i-a_i)_+\lesssim1\). Thus the relative lower loss against
\(|q_i|\) is at most the initial relative loss plus
\(C(\lambda+\sup_{s\le t}q_i^2/L_q(s))\), allowing a further absolute
error \(e^{-A_c}\). For an upper bound put \(h=|y_i|+e^{-A_c}\). Then
\(h'\le (C/B+k^{-110})h+Ch^3/L_q\). After removal of the linear factor
and log jumps integrate the inverse square. The resulting lower bound
for \(h(t)^{-2}\) is
\(e^{-O(\lambda)-o(k^{-100})}(h(0)^{-2}-C\int_0^t ds/L_q(s))\). This
gives \(|y_i|\le C(|q_i|+e^{-.9A_c})\) if \(s_i\int dt/L_q\) is
sufficiently small, and upper growth of order \(\lambda+s_i\int dt/L_q\)
relative to the initial modulus, with the same additive allowance.
Indeed \(L_q\ge k^{-C}\), so terms from the additive allowance are
negligible to any fixed polynomial order. A transverse raw sum with
polynomial lower bound can replace \(L_q\) in these arguments.

For teacher moduli bounded below by a fixed positive constant, (J.55)
gives before cutoff \[
\begin{gathered}
 (3/y_i^2)'=-\alpha_i(6G(u_i)/U_i)/Z^2+O(1/B)(3/y_i^2)+O(k^{-100}),\\
 (\log|y_i|)'\ge .9 U_i/6-C/B-O(k^{-100})\quad\text{while waiting}.
\end{gathered}\tag{J.58}
\] For the actual mass \(r\), subtract the log derivative of \(Z\) from
\(-2\mathcal H(u)\) to obtain \[
 (\log(\sqrt r/Z))'=C(u)+O(\mathcal E),\qquad
 |C(u)|\lesssim\sum_{i\le k} U_i^2+1/B. \tag{J.59}
\] By dropping favourable terms in \(-4\mathcal H\) and integrating
\(2l_++2\max(d_i)_-\) and the discrepancy, the log gain on any interval,
also after cutoff, is at most \[
 C(1+H)+4\int\sum_i(a_i-p_i)_+J_4(u_i).                              \tag{J.60}
\] \(\square\)

Fix small positive \(\delta_0,\delta_1,\varepsilon\) with
\(\delta_1<.1\), \(\varepsilon<.05\), and large \(R_{\rm test}\). Write
\(\mathcal J_q=\{i:s_i\ge s_c\}\),
\(N_q=\sum_{\mathcal J_q}\lfloor s_i\rfloor\). A row is bad at integer
level \(\lceil s_c/2\rceil\le v\le\lfloor D/5\rfloor\) if
\(|L_q/B-1|>\varepsilon\) somewhere with \(B\ge R_{\rm test}v\). Call
rows bad at the highest level exceptional. For other tail rows put \[
 w=\max(\lceil s_c/2\rceil,N_q,1+\text{largest bad level}), \tag{J.61}
\] using zero for a missing level. These rows are regular while
\(B\ge R_{\rm test}w\). Include among tail rows for counting purposes
those failing a proposed cut at the incoming vector.

\textbf{Lemma 10 (counts).} With probability \(1-o(1)\) simultaneously
on all such prefixes, the scores indexed by \(\mathcal J_q\) on each
sample sum to at most \((1+\delta_0)D\). There are at most \(k^{20}\)
exceptional rows and at most \(m e^{-(1-2\delta_0)w}\) nonexceptional
tail rows of level \(w\). For every teacher column \(i\) and integer
\(s_c\le j\le(1-\delta_1)D\) at least \(m\exp(-j-O(H))\) samples have
\(s_i\in[j,j+1]\), all other scores \(\le10H\) and
\(|\sum_{h\ne i}b_h q_h^2-B|\le\varepsilon B\) throughout.

\textbf{Proof.} The score density is \(e^{-s}/\sqrt{\pi s}\). For any
small fixed \(\delta_*>0\),
\(\mathbb E e^{(1-\delta_*/3)N_q}\le(1+C_{\delta_*}e^{-\delta_*s_c/3})^k\le2\).
Markov\textquotesingle s inequality and summation over integer
\(v\ge\lceil s_c/2\rceil\) bound counts with \(N_q\ge v\) by
\(m e^{-(1-\delta_*)v}\) with high probability. Use \(\delta_*\)
sufficiently small compared with \(\delta_0\) and restore at most
\(N_q/(s_c-1)\) floors to get the score sum bound.

Mesh weights in \([0,C]^k\) at spacing \(k^{-6}\). For any vector of sum
\(\ge R_{\rm test}v/2\) the half-tolerance failure probability is
\(\le2e^{-c_\varepsilon R_{\rm test}v/2}\) by the weighted square
exponential moment. With \(j'=\lceil m e^{-6v}\rceil+k^3\) the binomial
upper bound \((em\,{\rm Prob}({\rm fail})/j')^{j'}\) beats the
\(O(k\log k)\) log mesh count and level union for large
\(R_{\rm test}\). Now use a time mesh of spacing \(k^{-6}\) on any path.
Rounding and interpolation errors are negligible by bounded speeds,
negligible jumps and \(\sum q_i^2\le2k\) on teachers. Hence at most
\(C(1+k^8)j'\) rows are bad at level \(v\). At \(\lfloor D/5\rfloor\)
this is below \(k^{20}\). For \(w\) up to this level use the estimate at
\(w-1\) and the score count, absorbing polynomial factors since
\(w\gg H\) and \(w\le D/5\). Above it only the score count is needed.
The artificial floor adds no uncontrolled rows. Every sampled initial
exclusion has a large score on the norm event, and a deletion without
one fails the rounded test at \(B\ge H_*\), implying badness even at
\(\lceil s_c\rceil\). In particular every score on a nonexceptional tail
row is at most \(w+1\).

For each column and bin the candidate mean before the weighted test is
\(\gtrsim m e^{-j}/\sqrt D\) by independence and the transverse score
cut. Binomial lower tails give this order simultaneously. For a fixed
mesh vector of sum \(\ge H_*/2\), omitting the designated coordinate
changes the mean by \(O(1)\). Joint probability of bin membership and
transverse failure at half tolerance is \(\lesssim e^{-j-cH_*}\). Use
\(\lceil m e^{-j-c'H_*}\rceil+k^3\) with \(0<c'<c\) in the same binomial
upper bound and mesh union. Even after the time mesh this is negligible
relative to the candidate mean since \(H_*\gg H\) and
\(D-j\ge\delta_1D\). \(\square\)

Write \(C_i(t)=\int_0^t\alpha_i\,d\lambda\), \(x=D^2\lambda\) and fix
small \(\epsilon_1>0\). Choose a small fixed square \(\rho_1>0\) and
\(\varepsilon,\varepsilon_s\) sufficiently small in terms of
\(\epsilon_1\).

\textbf{Lemma 11 (deadlines).} For any bin in Lemma 10 and a line
waiting through \(t\ge v\), \[
 C_i(v)>(1+\epsilon_1)3/(2j)\quad\Longrightarrow\quad
 4\beta a_i(t-v)\le j+C_R(H+1/\rho_1+A_c+1),                        \tag{J.62}
\]

\textbf{Proof.} On the preceding bin rows the transverse contribution to
\(Z^2\) is within any prescribed small fraction of \(B\) by Lemma 9 with
the transverse raw sum alone, taking \(\varepsilon,\varepsilon_s\) small
and using \(H\lambda=o(1)\) and \(H/H_*=o(1)\). The initial direction
square is \(O(D/k)=o(1)\). Up to \(U_i=\rho_1\),
\(Z^2\le Z_{-i}^2/(1-\rho_1)\), so (J.33), (J.58) and \(6G/U_i\ge1\)
force that square by \(v\) for small \(\rho_1\). Indeed the initial
reciprocal is at most \((1+O(\varepsilon_s))3/(2j)\) up to negligible
error, while the decrement with the linear integrating factor removed is
at least \((1-O(\rho_1+\varepsilon+\varepsilon_s)-o(1))C_i(v)\) since
\(\lambda=o(1)\).

Write \(B_{\rm entry}\) for \(B\) at the crossing. There
\(y_i^2=\rho_1 Z^2/b_i\gtrsim\rho_1 B_{\rm entry}\) by (J.10) and the
transverse bound. Before cap
\(Z^2\le Z_{-i}^2/\gamma\lesssim B_{\rm entry}\) by forward comparison.
The remaining inverse square is \(O(1/(\rho_1 B_{\rm entry}))\) and its
leading decrement rate is \(\gtrsim 1/B_{\rm entry}\), so (J.25), (J.58)
force cap in \(O_R(1/\rho_1)\) time. No cutoff or transverse assignment
can intervene since before cap the transverse teacher squares are
\(O(H/B)\), the block is small, and the waiting floor bounds
\(y_i^2\le C Z^2\), excluding cutoff.

Up to cap \(\int U_i\lesssim1+H\) by (J.58) and the polynomial endpoint
modulus, and the transverse fourth sum integrates to \(O(H\lambda)\) by
its maximum square. Equation (J.59) gives cap mass \(\ge k^{-C}/m\)
since \(r(0)/Z(0)^2\asymp1/m\) and \(Z^2\gtrsim B\) at cap. If
assignment time is available for all these rows, Lemma 8 gives
\(C\ge p_i(t)\ge\exp(-j+4\beta a_i(t-v)-O_R(H+1/\rho_1+1))\) by summing
their masses. Otherwise charge travel and assignment time directly. This
proves (J.62).

On a line waiting at the tested endpoint or just incoming there,
\(C_i\ge c\lambda\) by (J.25). Thus use \(j=S_1\) at
\(\lambda=L_0/(2S_1)\) for large \(L_0\). This leaves \(O(S_1)\) time at
cost \(O(S_1/H_*)=o(1/S_1)\), excluding both time limits in (J.44) since
\(B\le Ck\) gives \(\lambda(k^2)\gtrsim k\) if that time is reached.

From the first time \(B\le R_{\rm test}w\) the remaining duration is
\(O_{R,R_{\rm test}}(\sqrt w)\) by taking \(j=\lceil\sqrt w\rceil\),
since then \(w\gtrsim H_*\gg S_1^2\) and \(B\lesssim R_{\rm test}w\)
forward. Thus the required clock increment costs
\(O_{R,R_{\rm test}}(w/\sqrt w)\) time and (J.62) bounds the rest.

Fix a small scalar \(b>0\) for the mass threshold in the absolute value
problem. Truncate the tested history at the first time \(B\le bD^2\) or
its endpoint, whichever is earlier, calling this time \(T\). Then \[
 B\gtrsim bD^2,\qquad x\le C_b' D\quad\text{through }T .                \tag{J.63}
\] Indeed at \(\lambda=C/D\) take \(j=\lfloor .8D\rfloor\) in (J.62) for
sufficiently large \(C\) to leave \(O(D)\) time, at clock cost
\(O_b(1/D)\) before the small crossing. The crossing jump is negligible.
At an actual small crossing use \(j=\lceil\sqrt b D\rceil\) and forward
comparison to leave at most \(C_R\sqrt b D+O_R(H+1/\rho_1+A_c+1)\) time,
with leading constant independent of \(b\). Indeed the increment needed
in \(C_i\) is \(O(1/(\sqrt b D))\) at rate at least \(c/(bD^2)\),
followed by (J.62). \(\square\)

\subsection{Projections and passages}

Set \(\Delta=D^{.999}\) and \(T'=\max(0,T-10\Delta)\). The estimate
needed on every sample is \[
 L_q\gtrsim_b D^2,\qquad
 \int_0^v dt/L_q\le\lambda(v)+o_b(1/D)\qquad (v\le T').              \tag{J.64}
\] We first prove passage estimates on a large subset of samples, then
use a translated waiting set to prove (J.64). In Sections 7 and 8
constants in vanishing errors may depend on fixed \(P\).

\textbf{Lemma 12 (Gaussian projections).} Let
\(a=\lceil D^{1.99}\rceil\). With probability \(1-o(1)\), for any \(a\)
selected rows and any common nonnegative coefficients \(b_i\le C\) of
sum \(B>0\), \[
 \frac1a\sum_{\rm selected}|L_q/B-1|
 \lesssim \sqrt{D/B}+D/B+\sqrt{\log D/a}+\log D/a+D^{-28}.        \tag{J.65}
\] On each history through \(T\), outside \(O(a\log D)\) rows, \[
 L_q\asymp B,\qquad
 \int_0^{x(t)} |L_q/B-1|\,dx
 \lesssim_b D\sqrt{D/n(t)}+D^{.006}\quad(0\le t\le T).             \tag{J.66}
\]

\textbf{Proof.} Write \(M_i=\max_{\rm rows}s_i\) and call the maximizing
row the winner of column \(i\). The score density and row independence
give \(M_i=D+O(\log D)\) simultaneously. Indeed the upper tail costs
\(O(km e^{-D-C\log D})\), and the lower failure per column is at most
\(\exp(-cD^{C-1/2})\) by using one bin. A winner index depends only on
its column, so all winners have transverse scores \(O(\log D)\) by a
union over \(k(k-1)\) tests. For any fixed \(c>0\) used below, specify
all scores \(\ge cD\) by location and integer bin. On the score sum
event there are \(O_c(1)\) such scores per row, hence polynomially many
specifications. For each possible pattern of that bounded size with bin
indices at most \(2D\), let \(I_c\) be its set of specified columns. The
unconditional mean count is
\(\le\exp(D-\sum_{i\in I_c}\lfloor s_i\rfloor+O_c(1))\).
Markov\textquotesingle s inequality and a union give counts at most \[
 \exp(D-\textstyle\sum_{i\in I_c}\lfloor s_i\rfloor+O_c(D^{.1})). \tag{J.67}
\]

Reveal only the locations and values of scores above \(.95D\) and
absence elsewhere, calling the revealed entries marks. All maxima are
then known on the stated event, and the probability of two marks in one
row is at most \(Cmk^2e^{-1.9D}\) over the whole array. Conditional on
the revelation alone, unmarked squares are independent truncated normal
squares. Their means differ from one by an exponentially small amount
and their centred log moments are at most \(C\tau^2\) for
\(|\tau|\le c'\) by the bounded exponential second moment near zero. We
impose the other events by intersection afterwards.

For a rectangle of \(a\) rows and \(z\) columns with arbitrary row signs
the signed centred sum omitting marks is bounded simultaneously by \[
 C(\sqrt{azT_0}+T_0),\qquad T_0=C'(aD+z\log D). \tag{J.68}
\] Indeed exponential Markov with parameter a small constant times
\(\min(1,\sqrt{T_0/(az)})\) pays for row choices and signs of log count
\(\le a(D+\log 2)\), column choices of log count \(\le z\log(ek)\) and
the sizes. Choose the signs of the weighted row errors and integrate the
rectangle bounds over layers \(\{i:b_i\ge u\}\), \(0\le u\le C\). The
integrals of their sizes and square roots are \(B\) and at most
\(\sqrt{CB}\). Divide by \(aB\) and restore at most one mark costing
\(O(D/B)\) per row. This gives (J.65) with the mean shift absorbed by
\(D^{-28}\).

Since \(B(t)\asymp n(t)\), split at successive halvings of \(n\) through
\(T\), including the endpoint. There are \(O(\log D)\) blocks by (J.63).
At both ends of each block discard the worst \(a\) rows in (J.65), whose
average error tends to zero. On all remaining rows use forward
comparison of each moment from the earlier end for an upper bound and
towards the later end for a lower bound. At each block end also discard
the worst \(a\) prefix integrals in (J.66). Apply (J.65) to that same
selection at every earlier time and integrate over \(x\le C_b'D\). The
column cost contributes \(O_b(D^{.005}\sqrt{\log D})=O_b(D^{.006})\).
The other terms fit \(O_b(D\sqrt{D/n})\). Nonnegativity extends the
bound to interior times since \(n\) stays within a constant factor on
each block. Include both sides at jumps. \(\square\)

Call the remaining rows good. Exclude from the waiting set comparison
the winner columns of discarded rows and the actual assignment
destinations of discarded rows on the prefix. This costs \(O(a\log D)\)
columns since a row can win at most one column and be assigned once. The
exclusions may depend on the full sample.

Define \[
 Q_i(x)=a_i^2 x+\Lambda_i,\qquad \xi_i=3D^2/(2M_i),\qquad
 E(n)=D\sqrt{D/n}+D^{.006}+D^2(1+H)/n . \tag{J.69}
\] Through \(T\), for a good row call the first pre-hit occurrence of
\(U_i\ge D^{-.1}\) or \(|y_i|\ge k\) an activation, using the modulus
before cutoff, testing both at jumps. Entries still waiting and
unactivated at cutoff stay negligible by Lemma 9.

\textbf{Lemma 13 (passages).} Activation requires \(s_i\ge cD\) for a
sufficiently small fixed \(c=c(b)>0\). At activation time \(z\), \[
 Q_i(x(z))\ge 3D^2/(2s_i)-O_b(E(n(z))+D^{2.1}/n(z)+D^2/k^2).                    \tag{J.70}
\] On good winners and good bin rows with designated score \(s_i\ge cD\)
and transverse scores \(O(\log^2D)\), until cap or hit, \[
 3D^2/y_i^2=3D^2/(2s_i)-Q_i(x)+O_b(E(n)).                         \tag{J.71}
\]

\textbf{Proof.} By (J.63), (J.66), \(\int dt/L_q=O_b(1/D)\) on good
rows. For \(s_i<cD\) take \(c\) small in the cubic bound of Lemma 9.
Then \(|y_i|\le C(|q_i|+e^{-.9A_c})\) and \(U_i=O_b(1/D)\) before
cutoff, excluding activation. We can decrease \(c\) further. For
\(s_i\ge cD\) the modulus is bounded below by \(c'\sqrt D\) before
cutoff by (J.56).

Up to activation the leading decrement of \(3D^2/y_i^2\) from (J.58) is
\(\alpha_i(6G(u_i)/U_i)(B/Z^2)\,dx\). Its integral has magnitude at most
\[
 a_i^2 x+O_b(E(n)). \tag{J.72}
\] Indeed the lower excursions, using the refined starting bound
\(O((1+q_i^2)D/k)\) from the proof of (J.33), give \[
 Z^2\ge L_q-C(b)\left[\frac Dk\sum b_j(q_j^2+q_j^4)
          +\lambda L_q+\frac{1}{n(t)}\sum b_j q_j^4\right]-k^{-100} \tag{J.73}
\] at time \(t\) before cutoff. For each teacher coordinate integrate
(J.55) from reset or last equality with \(2|q_j|\), using
\(L_q\gtrsim n(t)\) throughout the past, \(G\le b_0 U\) and
\(\int\max(p_j-a_j)_+\lesssim1\). Negative lower bounds are harmless,
and the negligible additive error follows by variation of constants on
lower excursions (or the lower linear inequality there).

For the fourth sum a sharper weighted bound than the global one is
useful. On every sample, for any bounded nonnegative weights of sum
\(B\gtrsim_b D^2\), \[
 \sum b_j q_j^4\lesssim B(1+\log^2(e+Ck/B))+D^2 \tag{J.74}
\] by the ordered square estimate in Lemma 6. Fill the largest
\(\lceil B/C\rceil\) positions at the maximum allowed weight \(C\),
allowing one extra, and sum the squared order bounds from Lemma 6, using
\(\sum_{j\le h}\log^2(ek/j)\lesssim h(1+\log^2(ek/h))\) by integral
comparison. Thus the relative lower loss is \(O_b((1+\log^2 D)/D)\),
with the \(\lambda\) term included. This costs \(O_b(1+\log^2D)\) in
\(dx\), absorbed by \(D^{.006}\). Replace \(B/L_q\) by one using (J.66)
and comparability.

The series correction costs \(O_b(D^2(1+H)/n)\) since (J.58) gives
\(\int U_i\lesssim1+H\) up to activation on \(s_i\ge cD\) (the modulus
is bounded below by \(c'\sqrt D\) and above by a power of \(k\)).
Replacing \(\alpha_i\) costs the same by (J.25). The linear term costs
\(O_b(1)\) by (J.63) and the modulus lower bound. The error in (J.33)
fits \(E(n)\) since \(k\ge D^2\) and \(n\lesssim k\). Finally the
terminal reciprocal is \(O_b(D^{2.1}/n+D^2/k^2)\) by (J.63), (J.66) and
\(Z^2\gtrsim L_q\) or the modulus stop. Rescalings cost less than any
fixed inverse power by the deletion estimate. This proves (J.70).

For (J.71), (J.55), (J.63), (J.66) give transverse teacher squares
\(y_j^2=q_j^2(1+O_b((1+\log^2D)/D))+O(k^{-100})\) by upper and lower
integration, using the refined start. The complementary contribution
divided by \(B\) is \(O_P(1/D)\) by (J.56) and Lemma 6 since
\(n_o\lesssim n_o(0) B_g^{1/\nu}\) and \(B_g\le B/k\),
\(B_g\ge k^{-C}\). Removing the designated summand costs \(O_b(D/B)\) in
relative terms. Hence \(Z_{-i}^2/B=L_q/B+O_{b,P}((1+\log^2D)/D)\),
bounded above and below by constants. No transverse cap or cutoff can
intervene before the designated cap, since \(Z^2\le Z_{-i}^2/\gamma\)
and \(b_i\ge c'\) while waiting. The difference between \(B/Z^2\) and
\(B/Z_{-i}^2\) costs \(O_b(D^2(1+H)/n)\) since the difference is
\(U_i B/Z_{-i}^2\) and \(\int U_i\lesssim1+H\) from (J.58), also through
cap. The other errors are as in (J.70), proving (J.71). These rows have
mass at cap \(\ge k^{-C(b)}/m\) by (J.59) as in (J.62), since the
transverse maximum square integrates to \(O_b(\log^2 D/D)\).

The crucial time error is \[
 \sup_{c_bD^2\le n\le Ck} \frac n{D^2} E(n)
 \lesssim_b D^{.995}+D^{.996}+1+H=o(\Delta).                       \tag{J.75}
\] Indeed the first two terms after multiplication are \(\sqrt{n/D}\)
and \(nD^{-1.994}\), and \(n\lesssim k<D^{2.99}\). The extra terminal
cost in (J.70) gives \(O_b(D^{.1}+n/k^2)=o(\Delta)\) in time. After any
activation on a good row the continuous threshold \(Q_i=\xi_i\) has
already passed or must pass within this time error if available through
\(T\) by (J.70), \(s_i\le M_i\), monotonicity and \(x'\gtrsim D^2/n(z)\)
forward. Conversely, at continuous passage a still waiting uncapped good
winner has remaining reciprocal \(O_b(E(n))\) by (J.71). Until cap
\(Z^2\lesssim_b n\) using the scale at passage, so (J.58), (J.25) with
integrating factor force cap within \(O_b(n E(n)/D^2)\) unless hit or
truncation intervenes. This argument uses only the history up to the
test endpoint. \(\square\)

\subsection{Short records and translation}

Record \(x\) rounded down at spacing \(D^{-3}\) on a time grid from zero
of step \(D^{.998}\) through \(T\), writing \(x_w\) for a record. Freeze
the record at \(T\). Give each line the following proposed dates using
available records only.

\begin{itemize}
\tightlist
\item
  The time of the first recorded \(Q_i(x_w)\ge\xi_i\), plus
  \(D/(4\beta a_i)\) in time.
\item
  At any record \(w\) with \(r_i(w)=3D^2/(2Q_i(x_w))\le D-3D^{.96}\),
  the date \(w+r_i(w)/(4\beta a_i)\), taking zero denominator as
  infinite.
\end{itemize}

Let \(\mathcal P(t)\) consist of lines whose earliest date exceeds
\(t\), taking a missing date as infinity.

\textbf{Lemma 14 (prediction).} Off the common column exclusions, \[
                   \mathcal P(t+\Delta)\subset U(t)\subset \mathcal P(t-\Delta)
                   \qquad(0\le t\le T).                              \tag{J.76}
\]

\textbf{Proof.} If the first type of date is already past by \(\Delta\)
at time \(t\le T\), the unrounded passage occurred by its record. The
good winner has capped by the record plus \(o(\Delta)\) if still waiting
by Lemma 13. Its mass at cap is at least \(k^{-C}/m\). The assignment
delay \(O(A_c+1)\) and Lemma 8 would give
\(p_i(t)\ge\exp(4\beta a_i(\Delta-o(\Delta))-O(1+H))\) under continued
waiting, a contradiction.

For the other dates take the bin \(j=\lceil r_i(w)+D^{.96}\rceil\). By
(J.63), (J.33) the relevant \(r_i(w)\gtrsim_b D\). Choose \(c\) smaller
than this lower coefficient. For every integer bin from
\(\lceil cD\rceil\) through \(D-D^{.96}\) there are at least
\(m\exp(-j-O(\log D))\) good rows per column with all transverse scores
\(O(\log^2 D)\). Indeed before discards this follows by independence in
a row, normal tails and a binomial lower tail with exponential mean,
then subtract polynomially many discards. Increasing the score by
\(D^{.96}\) lowers the reciprocal threshold by at least a constant times
\(D^{.96}\) since these scores are \(O(D)\). By (J.71), since
\(E(n)=O_b(D^{.51})\), the bin rows have capped by \(w\) if still
waiting. Sum their cap gains as in (J.62). This forces hit by the
proposed date plus \(O_b(D^{.96}+H+A_c+1)\). Both arguments apply if the
deadline with slack is available.

For the other inclusion consider a hit at \(t\) on a nonexcluded column
\(i\), and its assigned contributors including incoming ones. Each is
good and activates on \(i\) by assignment, since otherwise it could not
reach assignment square. Every competing score is \(\le(1-c/2)D\) by the
large score sum with \(\delta_0<c/4\).

For each competing activation while its own line \(j\) waits, apply
(J.70) to the contributor and (J.71) to good rows on that line with bin
\(\lceil s_j+5D^{.96}\rceil\). This bin lies below \(D-D^{.96}\) for
large \(d\). Its good rows have capped by that activation, since
increasing the score decreases the threshold by \(\gtrsim D^{.96}\).
Thus the charge at rate \(4\beta a_j\) from activation through that
line\textquotesingle s hit or the contributor endpoint, whichever is
first, is at most \(s_j+O_b(D^{.97})\) in log mass. Indeed once the
assignment delay is available the count and Lemma 8 give
\(C\ge p_j\ge\exp(-\lceil s_j+5D^{.96}\rceil+4\beta a_j\,\text{duration}-O_b(1+H))\)
at the waiting endpoint. A shorter duration is covered by \(O(1+A_c)\).
This uses no winner on the competing column, so also applies there after
a column exclusion.

Entries below \(cD\) stay bounded multiples plus negligible errors
before cutoff and negligible afterwards by (J.55), (J.66). Their total
fourth-order cost in (J.60) is \(O_b(1)\) by \(O_b(D/B)\) for the
maximum square and (J.63). Each of the bounded number of larger entries
costs \(O_b(1+H)\) while waiting before activation by (J.58) and the
cutoff bound, and after its hit by (J.25) and the absolute pole deficit
integral proved above. A still waiting entry unactivated at cutoff
remains negligible.

On the destination pay the full rate \(4\beta a_i\) from activation
\(z\) through \(t\), including after assignment. Group contributors by
the score specifications in (J.67). Multiplying the initial mass bound
\(Ck/m\) by the count cancels the competing charges up to
\(O_b(D^{.97})\) in the logarithm, since only \(O_c(1)\) floors are
restored. More explicitly each group contributes at most \[
 \exp\{-\lfloor s_i\rfloor+\max_{\rm group}4\beta a_i(t-z)+O_b(D^{.97})\}. \tag{J.77}
\] The hit mass is at least \(.1\), so by the polynomial group count
some contributor satisfies \(4\beta a_i(t-z)\ge s_i-O_b(D^{.97})\). In
particular \(t-z\gtrsim_b D\).

For \(s_i\ge D-10D^{.96}\) the first recorded passage occurs by
\(z+o(\Delta)\) by (J.75), since rounding down costs at most
\(O(D^{-3} k/D^2)\) ordinary time plus two grid steps. Since
\(D-s_i\le10D^{.96}\) and \(4\beta a_i(t-z)\ge s_i-O_b(D^{.97})\), the
first date is at most \(t+o(\Delta)\). Otherwise at the next record
after \(z\), (J.70) gives \(r_i(w)\le s_i+O_b(D^{.51})\le D-3D^{.96}\),
so the second date works. All records used here exist by the lower bound
on \(t-z\). Nesting extends the assertion to every later test time. At
an incoming endpoint use the same bounds with slack or take limits from
below. This proves (J.76). \(\square\)

\textbf{Lemma 15 (size of the prediction family).} Consider revelations
with at least one mark per column, at most one per row and every marked
score at most \(2D\). Conditional only on such a revelation, all
possible prediction sets at test times through \(T+10\Delta\) belong to
a family of log count \(O_b(D^{.002}\log D+\log k)\). With probability
\(1-o(1)\) on every sample, for every such set \(I\) and each of the two
weight vectors \(h=(1,\ldots,1)\) and \(h=(a_1,\ldots,a_k)\), \[
 \sum_{i\in I} h_i(q_i^2-1)=o(|I|+D^2),\qquad
 \sum_{i\in I\setminus E} h_i q_i^2\ge\sum_{i\in I}h_i-o(|I|+D^2) \tag{J.78}
\] for arbitrary \(|E|\le C a\log D\).

\textbf{Proof.} The \(\xi_i\) are fixed on the revelation event and the
\(\Lambda_i\) are deterministic. For a test time \(\tau\) retain the
records in \([\tau-LD,\tau]\) and one immediately preceding record if
present, with fixed \(L>1/(4\beta)+1\). Truncate at the last available
index, also if \(\tau>T\). Both qualifying conditions are monotone in
recorded \(x\), and both delays are between zero and \(D/(4\beta)\). If
an earlier record qualified, the extra preceding one qualifies and its
date has already passed. If all records are old, keep the last one. Thus
trimming preserves membership, including the first passage rule. Future
records cannot change the set. Negative tests give the full set.

There are polynomially many choices for the boundary and truncation
indices by \(t\le k^2\). There are at most \(C D^{.002}+2\) values to
retain, each with at most \(1+C_b'D^4\) possibilities. For each segment
take all its nested sets as the test time varies, at most \(k+1\)
including both sides of ties. This proves the claimed log count without
conditioning on the realized record.

For a fixed family given the marks, the exponential moments in Lemma 12
and a union over \(m\) rows and all sets give centred error
\(O(\sqrt{Dj}+D)\) at size \(j\), using parameter of order
\(\min(1,\sqrt{D/j})\) for \(j>0\). A further subset union with fixed
small exponential parameter bounds the square sum on any \(z\) of these
entries by \(O(z\log(ej/z)+D)\) for \(1\le z\le j\). Restoring marks
costs \(O(D)\). For \(z\le Ca\log D\) this bound is
\(O(D^{1.99}\log^2 D+D)=o(D^2)\), and \(\sqrt{Dj}+D=o(j+D^2)\)
uniformly. This proves (J.78) even for deletions chosen afterwards.
\(\square\)

\textbf{Lemma 16 (translation).} Estimate (J.64) holds on all samples
simultaneously.

\textbf{Proof.} If \(T<10\Delta\), \(T'=0\). Use \(b_i(0)\gtrsim1\) and
the teacher norm cut to get \(L_q(0)\gtrsim k\ge D^2\). Both integrals
vanish. Otherwise all the following times are available. For \(t\le T'\)
put \(w=t+8\Delta\). By (J.76), off the exceptions \[
              U(t+5\Delta)\subset \mathcal P(t+3\Delta)\subset U(t+\Delta). \tag{J.79}
\] All lines hit by \(t+5\Delta\) have age at least \(3\Delta\) at \(w\)
and contribute at most \(Ck/\Delta\le CD^{1.991}=o(D^2)\) to \(B(w)\) by
the age bound. Excluded columns cost \(O(a\log D)=o(D^2)\) in \(B\).
Other lines have \(b_i(w)\le a_i+E_+(w)\) with \(\int E_+\lesssim1\),
\(0\le E_+\le C\). Indeed \(b_i-a_i\) on its positive part has damping
at least two and forcing \(C(l_++F)\), with favourable deletions. The
lines in the prediction off exceptions have \(b_i(t)\ge c'\) and
\(b_i(t)\ge a_i-E_b(t)-C e^{-c'\Delta}\) by (J.24). Thus with
\(\mathcal P_*=\mathcal P(t+3\Delta)\), \[
 B(w)\le (1+E_+(w))\sum_{\mathcal P_*}a_i+o(D^2),\quad
 \sum_{\mathcal P_*}a_i\le (1+C E_b(t)+C e^{-c'\Delta}) L_q(t)+o(|\mathcal P_*|+D^2). \tag{J.80}
\] The second bound uses \(a_i/b_i(t)\le1+C(E_b(t)+e^{-c'\Delta})\) on
the contributing set and the lower estimate (J.78) after removing the
excluded columns. As \(|\mathcal P_*|\le\sum_{\mathcal P_*}a_i\), absorb
the relative loss and then the additive error by \(B(w)\gtrsim_b D^2\).
This gives the floor in (J.64) and \[
 1/L_q(t)\le [1+o_b(1)+C(E_b(t)+E_+(w))]/B(w). \tag{J.81}
\] The extra integrated cost is \(o_b(1/D)+O_b((1+H)/D^2)\) by (J.63),
bounding the product of envelopes by a constant times their sum. Finally
\[
 \int_0^v\frac{dt}{B(t+8\Delta)}-\int_0^v\frac{dt}{B(t)}
 \le\int_v^{v+8\Delta}\frac{ds}{B(s)}
 \le C_b'\Delta/D^2=o_b(1/D). \tag{J.82}
\] This proves (J.64). \(\square\)

\subsection{Mass budgets and the last lines}

\textbf{Lemma 17 (assignment and omission).} The sum of cumulative
incoming mass at assignments and current unassigned tail mass is
\(o(e^{-10A_c})\). The same bound includes all sampled survivors failing
a proposed grid cut, evaluated on the incoming history.

\textbf{Proof.} Charge each tail row once from reset to its assignment
or the tested endpoint, using the incoming mass. Classify using the
entire available history, including for previously retained rows. Stop
every duration used in the charge at the earlier of the assignment and
the tested endpoint. On nonexceptional rows of level \(w\) first work up
to the first time \(B\le R_{\rm test}w\). Thereafter the log gain is at
most \(O_{R,R_{\rm test}}(\sqrt w)=o(w)\) by the duration estimate after
(J.62) and bounded potential from (J.7), (J.10), (J.45).

If the crossing occurs at a cut, use the incoming vector up to that cut
and charge the remaining time from there. On the first part
\(L_q\ge(1-\varepsilon)B\), all scores are \(\le w+1\), and the lower
excursion estimate gives \[
 Z^2\ge(1-O_R(\varepsilon+\varepsilon_s+1/R_{\rm test})-o(1))B \tag{J.83}
\] before cutoff. Count the entries in \(\mathcal J_q\). Those below
\(s_c\) remain bounded multiples up to the additive allowance by Lemma
9, \(s_c\lambda\le L_0\eta\), and after cutoff are negligible. Together
they cost \(O_R(1)\) in (J.60) by the maximum square bound \(C s_c/B\)
before cutoff.

On exceptional rows work through \(T'\). By (J.64), (J.25), at every
waiting endpoint \(v\le T'\), \[
 \int_0^v\alpha_i(1/L_q-1/B)\,dt
 \le a_i^2 o_b(1/D)+O_b((1+H)/D^2)=o_b(1/D). \tag{J.84}
\] Here subtract \(a_i^2\) before bounding the absolute errors. Count
scores \(\ge\omega D\) for sufficiently small fixed
\(\omega=\omega(b)>0\). All others stay bounded multiples plus the
additive allowance and together cost \(O_b(1)\) by Lemma 9, (J.63),
(J.64). Before cutoff \(Z^2\ge (1-O(\varepsilon_s)-o_b(1))L_q\) by the
lower excursions. Indeed \(D\int_0^{T'}dt/L_q=O_b(1)\) and
\(\max_i q_i^2/L_q=O_b(1/D)\). This applies also to the discarded rows
of Lemma 12.

For this mass calculation on either class activate counted entries on
first \(U_i\ge\rho_1\) or \(|y_i|\ge k\) before cutoff while waiting.
Use both sides at a jump. Still waiting entries unactivated at cutoff
have negligible square thereafter by Lemma 9. At such activation \(z\),
\[
                         C_i(z)\ge (1-\epsilon_1)3/(2s_i).          \tag{J.85}
\] Indeed in (J.58) use \(6G/U_i\le1+C\rho_1\) before activation, linear
integral \(o(1)\), starting reciprocal \((1+O(\varepsilon_s))3/(2s_i)\)
by (J.33), and terminal reciprocal at most \(C/(\rho_1 B)+3/k^2\) on the
regular part or \(C(b)/(\rho_1D^2)+3/k^2\) on the exceptional part.
Relative to \(1/s_i\) these cost \(O(1/(\rho_1 R_{\rm test}))+o(1)\) or
\(o_b(1)\) respectively. To bound the decrement in (J.58), remove the
linear term by its integrating factor \(1+O(\lambda)\), using
\(\alpha_i>0\) up to activation.

The lower norm estimates and the signed bound above for exceptional rows
control the leading integral by
\((1+O_R(\rho_1+\varepsilon_s+\varepsilon+1/R_{\rm test})+o_b(1))C_i(z)+o_b(1/D)\),
with the last error needed only on exceptional rows apart from
negligible forcing and jumps. Take \(\rho_1,\varepsilon_s,\varepsilon\)
sufficiently small and then \(R_{\rm test}\) sufficiently large for the
losses to fit \(\epsilon_1\). This proves (J.85).

Every counted entry costs \(O_R(1+H)\) while waiting before activation
by (J.58), the polynomial modulus stop and the cutoff estimate, and
after hit by the learned integral of \(|a_i-p_i|\). From first waiting
cap to assignment or hit it costs \(O_R(1+A_c)\) by cap contraction. Fix
\(\mu_1>0\) with \(R\mu_1<.01\). A counted score \(s_i\le(1-\mu_1)D\)
permits \(j=\lceil(1+4\epsilon_1)s_i\rceil\) in (J.62) if
\(\epsilon_1,\delta_1\) are small enough. By (J.85) the strict threshold
holds at activation since
\((1+\epsilon_1)/(1+4\epsilon_1)<1-\epsilon_1\). Up to first cap,
\(J_4(u_i)\le\beta(1-\gamma)^2\), so the additional cost from activation
to cap, hit or endpoint is bounded by \[
 (1-\gamma)^2(1+4\epsilon_1)s_i+C_R(1+H+1/\rho_1+A_c).             \tag{J.86}
\] This charge can be summed even over overlapping intervals.

At most one higher score is possible. If present on \(i\), pay the
entire fourth-order gain once at rate \(4\beta R\) on the union of the
other counted entries\textquotesingle{} waiting intervals after
activation. By (J.62) this costs at most
\(R(1+4\epsilon_1)(\mu_1+\delta_0)D\) plus the same type of per-entry
errors. Here \(\sum U_j^2\le1\) and the remaining counted scores sum to
at most \((\mu_1+\delta_0)D\).

On the complement up to the first cap or hit of \(i\), when
\(|u_i|\ge k^{-10}\) the angular equation gives \[
 (\log|u_i|)'\ge .9\gamma U_i/6-C_R\left((d_i)_++\max(d_j)_-
      +\sum_{j\ne i}(a_j-p_j)_+ U_j^2+1/B+k^{10}\mathcal E\right). \tag{J.87}
\] Indeed subtract the direction-square mean in (J.49). The own term is
at least \(.9(1-U_i)U_i/6\) before cap, the other nonlinear teacher
terms cost at most \(b_0\sum_{j\ne i}(a_j-p_j)_+U_j^2\), and the tangent
discrepancy divided by the modulus costs \(C k^{10}\mathcal E\). Use
(J.45) for the background. Integrate the log clipped below at \(-10H\),
costing \(O(H)\) on each of at most \(1+\#\text{counted}\) intervals,
with the ignored fourth powers costing at most \(k^{-40}k^2\). The
transverse terms outside the union have only the small-entry,
preactivation and learned costs already bounded. The waiting integral of
\((d_i)_+\) is bounded, and \(\int\max(d_j)_-\lesssim1+H\). Thus the
remaining cost is \(O_R((1+\#\text{counted})(H+1)+1+A_c)\) plus the
fixed small-entry bound, paying the high cap separately. In particular
the union cost has no inverse factor of \(\gamma\).

Choose \(\epsilon_1,\delta_1\) sufficiently small relative to
\(\gamma,\mu_1\) that the bin fits with strict margin and
\(\chi=(1-\gamma)^2(1+4\epsilon_1)<1\). With no high score the leading
gain in (J.86) is at most \(\chi\) times the sum of counted scores. With
a high score the leading union cost is
\(R(1+4\epsilon_1)(\mu_1+\delta_0)D\), while \(w\ge(1-\mu_1)D-1\) on
that nonexceptional class. Each counted score is at least \(s_c\)
eventually, \(H=o(s_c)\), \(A_c=\alpha s_c\) and \[
 \sum_{\mathcal J_q}s_i\le N_q+|\mathcal J_q|,\qquad
 |\mathcal J_q|\le N_q/(s_c-1). \tag{J.88}
\] Thus the per-entry costs divided by the score are at most
\(o(1)+C_R\alpha\). On nonexceptional rows \(N_q\le w\) and
\(w\ge s_c/2\) absorbs fixed errors even with an empty counted set. On
exceptional rows use the total score bound \((1+\delta_0)D\) for large
scores. This leaves a fixed saving \(\kappa_R>0\), reserved first with
\(\alpha,\delta_0\) and lower order losses set to zero and then reduced
to allow sufficiently small positive \(\alpha,\delta_0\).

The gain is at most \((1-\kappa_R)w\) on nonexceptional rows and
\((1-\kappa_R)D\) through \(T'\) on exceptional rows. The last strip
through \(T\) costs \(O_R(\Delta)=o(D)\), also if \(T'=0\). After a
small crossing it costs at most \(C_R\sqrt b D+o(D)\) by Lemma 11 and
the bounded global potential. Choose \(b\) small enough to leave half
the saving, then choose \(\omega,c(b),\delta_0\) as required above. The
leading savings are independent of \(b\).

With reset masses at most \(Ck/m\) the sum of all charges is bounded by
\[
 Ck\sum_{w\ge s_c/2} e^{-(\kappa_R-2\delta_0)w}+Ck^{21}e^{-\kappa_R D/2}
                    =o(e^{-10A_c}) \tag{J.89}
\] for \(2\delta_0<\kappa_R/2\) and \(10\alpha<\kappa_R/5\). \(\square\)

\textbf{Lemma 18 (closure).} With probability \(1-o(1)\) the last hit
occurs at a time \(t_f\le k^2\) and all comparison bounds hold to that
time.

\textbf{Proof.} Intersect the simultaneous events above. At reset the
initial tail has negligible mass by Lemma 10, the initial grid test and
the reset mass bound. There are no caps since the sample squares in
direction are \(O(D/k)\). The restriction gives the initial moment
bounds and diffuse support directly. Sampling and initial distances give
the field bound. As in Lemma 7, (J.9) then gives the rate bounds with
strict slack.

On every continuous prefix allow equality at first contact. Lemmas 3 to
7 improve the moment, support, field and distance estimates under the
mass budgets. Lemmas 8 to 11 give the lifts and deadlines. Lemmas 12 to
15 use the projection estimates on good rows before Lemma 16 extends the
integral bound to all rows. Lemma 17 now improves both budgets, paying
the last strip for this endpoint. All the probability bounds cover the
choices on such prefixes without a union over stopping times.

At an assignment event include all candidate injections in the single
charge sum on the left along with past injections and remaining tails. A
hit caused by the jump need not yet be counted. On a simultaneous grid
event include sampled survivors failing the proposed test on the
incoming vector in that same sum. They qualify by their score or by a
bad level at the incoming vector, and their actual trajectories satisfy
the estimates from reset even while retained. Thus the budget is
available before changing membership.

Add the injections first, decreasing \(l\) by twice their total mass and
increasing \(J_0^2\) by at most \(e^{-2A_c}\) times that mass. These
leave \(b_i\) unchanged. Apply the grid cut if still learning, taking
its continuum loss from the incoming bound in Lemma 7. Newly removed
rows are diffuse, so none can require immediate assignment. The distance
square decreases on deletion. The field and rate bounds follow again
from the improved distances, mass and support, and the moment estimates
allow the jumps just bounded. At the last hit freeze membership after
any simultaneous assignments and before any further cut.

There are at most \(m\) assignments, \(k\) first hits and \(1+k^8\) grid
cuts. Thus no test can end learning prematurely, and the two time
exclusions of Lemma 11 force the last hit. In particular those deadlines
apply to a single remaining line regardless of whether its winner was
discarded. \(\square\)

\subsection{Autonomous evolution and exact convergence}

\textbf{Lemma 19 (final comparison).} At time \(t_f+k^{100}\) from reset
the normalized actual residual norm is \(O(k^{-99})\).

\textbf{Proof.} Freeze all memberships and evolve the reference
autonomously. Split each comparison pole among its assigned rows in the
current proportions with the assigned signs. There is no distance jump.
The exact poles remain on their axes by reflection symmetry and have
\(f_i^p=-2V(e_i)\). Put \(B_f=B(t_f)\), \(v=t-t_f\), \(Q_+=s_c/B_f\),
\(\varrho(v)=\mathcal R(t)/\mathcal R(t_f)\) and
\(u_+(v)=\int_0^v\varrho(s)\,ds\). Test individual background and moment
rate errors at \[
 F_+(v)=K_+ Q_+/(1+.001v),\qquad 0\le v\le k^{100}. \tag{J.90}
\] This has integral \(O(K_+ Q_+ H)=o(1)\) since \(B_f\gtrsim S_1 H^2\).
The full horizon fits \(2k^{100}\) and the total error integral is at
most one. Lemmas 3 and 4 continue from reset. The individual coordinate
comparison of (J.45) continues by log integration. Formula (J.26) gives
\[
 b_i(t)\asymp\frac{\varrho(v)}{1/b_i(t_f)+u_+(v)} . \tag{J.91}
\] Thus the teacher squared norm on survivors is
\(\gtrsim B_f\varrho/(1+u_+)\) by the retained sum at \(t_f\) and
\(b_i(t_f)\le C\). Each teacher numerator is
\(\lesssim s_c\varrho/(1+u_+)\), and each complement numerator is
\(O(Dk/d)\) since \(c_o\lesssim k/d\). This is negligible since
\(\varrho\ge k^{-C}\) and \(d\) dominates every fixed power of \(k\).
The maximum direction square is \(O(Q_+)\).

By age and (J.23), \(\max b_i+n_o+c_o+m_b\lesssim(1+v)^{-1}\) even for
\(m_b\) initially of order one. Apply (J.32) first to \(L_d/k\), then to
\(|l|\), and finally apply (J.14) to each \(d_i\) with
\(p_i b_i=O((1+v)^{-1})\). All initial values used are bounded. Also
\(F_+\le(1+v)^{-1}\) eventually for each fixed \(K_+\). The convolution
bound after (J.32) gives \[
 |l|+\max |d_i|+\max |a_i-p_i|+\max b_i+n_o+c_o\lesssim(1+v)^{-1}. \tag{J.92}
\] By (J.9) the paired terms are \(O(Q_+/(1+v))\) since \(k e^{-c/Q_+}\)
is smaller than every fixed inverse power of \(k\). Higher teacher
errors on support in (J.7) have the same size by (J.92). All constants
are independent of fixed \(K_+\) for sufficiently large \(d\). This
improves (J.90) for large \(K_+\), including at the initial time where
(J.45) and the bounded moments already give these estimates.

The absolute potential and the upper row curvature of
\(-|z|^2\mathcal H(\widehat z)\) are \(O((1+v)^{-1})\) globally. Indeed
for a unit tangent \(\xi\), \(\xi_i^2\le1-u_i^2\) controls the singular
second derivative on the at most four coordinates with \(|u_i|>1/2\). On
the rest sum bounded multiples of \(\xi_i^2\). Values and gradients of
the teacher terms are bounded using \(|J_4'(x)|\le C|x|\) and (J.92).
For \(-V\) drop the nonpositive projected Hessian and bound values and
gradients by \(C(\max b_i+c_o)\) by covariance Cauchy-Schwarz with the
same derivative estimate. Use (J.41), splitting segments at zero where
the row gradient is continuous. The integral of the bound is \(O(1+H)\),
preserving polynomial upper and lower surviving lengths.

The pole paths have polynomial variation by (J.8), (J.92). These
deterministic bounds supply the final portion of the sampling family in
Lemma 7.

Stop Frobenius distance \(J_0\) on all compared rows and omitted real
mass \(M_u\) at \(e^{-A_c}\) each. The field discrepancy is
\(O(k^C e^{-A_c})\) by sampling and the derivative bound, with
negligible integral through \(k^{100}\). Thus \(M_u\le k^C e^{-10A_c}\)
by (J.4) and the global potential bound. All compared rows now follow
their respective fields. Apply the square calculation (J.42) with global
curvature, no jumps and the sampling and omitted errors just
established. Since \(k^{100}(\sqrt k e^{-A_c}+e^{-2A_c})=o(1)\), \[
 J_0^2\le k^C[J_0(t_f)^2+k^{100}(e^{-2D/5}+k^C e^{-20A_c})]. \tag{J.93}
\] Both stops improve. The reference residual norm at \(v=k^{100}\) is
at most \(C(\sum|a_i-p_i|+B+kn_o)=O(k^{-99})\) by (J.92). Sampling,
distance and omitted mass add \(o(k^{-100})\). \(\square\)

\textbf{Proof of Theorem 1.} Returning to original units multiplies time
by \(\pi/(2a_*)\) and gives loss \(a_*^2/\pi\) times the squared
normalized residual norm. Lemmas 6, 18 and 19 give loss \(O(k^{-198})\)
by \(O(\log d+k^{100})\). This is eventually below both
\(2^{-584}k^{-110}\) and the fixed local loss threshold. For
\(\kappa=\max(1,c_+,1/c_-)\) apply Appendix G (G.1) to the original
absolute residual \(g_{\rm res}\). This estimate is for arbitrary finite
width, orthonormal teachers and weights in \([\kappa^{-1},\kappa]\). At
small positive residual norm it supplies a parameter direction with
output differential within \(.8\|g_{\rm res}\|_2\) of the residual and
squared length \(\le C\sqrt k\|g_{\rm res}\|_2\). Pairing with the
residual gives \[
 \|\nabla L\|\ge c' k^{-1/4}L^{3/4}. \tag{J.94}
\] While loss is positive, \((L^{-1/2})'\ge(c')^2 k^{-1/2}/2\) and
\(-(L^{1/4})'\ge c' k^{-1/4}\|\dot\Theta\|/4\) in original time for
parameter array \(\Theta\). Zero loss is stationary. Thus the loss tends
to zero and the remaining length is finite, giving parameter convergence
and exact fit everywhere by continuity and Gaussian full support.

Return now to the linear parameter \(b\) of (J.3). The odd residual is
linear with vector \(b-b_*+(\sum_j |z_j|z_j-\sum_i\omega_i e_i)/2\). It
vanishes on the paired subspace with \(b\) fixed at its initial value.
The even residual is half the absolute residual for \(y_j=\sqrt2 z_j\),
\(j\le m\). Parity kills the linear gradient. Differentiating one row
with its partner fixed gives \(\nabla_{y_j} L_{\rm abs}/(4\sqrt2)\) by
homogeneity of the row derivative, and the partner gradient is opposite.
The derivative of \(z\mapsto |z|z\) is locally Lipschitz, including at
zero, by the length and direction inequality in Section 2. Thus
uniqueness preserves this paired solution. We have
\(\dot y_j=-\nabla_{y_j}L_{\rm abs}/4\) and
\(L_{\rm ReLU}=L_{\rm abs}/4\), proving the second assertion.
\(\square\)

\subsection{Order of constants}

All choices before \(P\) are independent of \(P\). Bounds at each stage
may use the preceding choices. The preliminary use of (J.33) for fixed
comparisons needs only a factor of two. In the table \(C,c\) in a
condition denote the corresponding fixed upper and lower constants in
its proof.

\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.0800}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2800}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.6400}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Order
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Constants
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Choice
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & \(B_0,c_-,c_+,R\) & Fix the data bounds and ratio. \\
2 & Box, excursion times, floors, \(D_*\) & Bound \(Q/k,l,X_i\) above.
Use the negative excursion at \(1/4\) to get the lower floors, then the
positive excursion bounds in Lemma 3. \\
3 & \(h_0,h\) & First \(2(1+C)h_0<D_*\) in (J.19). After fixing the
variation coefficients take \(Ch<1/2\) after (J.21). Fix Lemmas 4 and
5. \\
4 & \(\gamma_0,\gamma,L_0,c_0\) & Use the \(.12\) and \(.04\) margins in
Lemma 8, decreasing the excursion level if necessary for that estimate.
Fit the smaller cap inside the larger one after propagation. Take
\(L_0\) large by (J.25), (J.62) with \(\epsilon_1<.1\), then \(c_0\)
small by (J.29). \\
5 & \(K,\eta,L_{\rm cut}\) & Dominate the individual bound in Lemma 7.
Take \(CK\eta L_0<1/2\) and \(\eta L_0\) small for Lemma 9 on regular
rows. Take \(L_{\rm cut}\) large for the normalized modulus bound. \\
6 & \(\eta_o,C',C_b\) & Fix the initial cuts. Under fixed ratio and
maximum margins use (J.37) and teacher growth to leave half the initial
interval. \\
7 & \(\mu_1,\epsilon_1,\delta_1,\kappa_R\) & Take \(R\mu_1<.01\), fit
the bin of (J.86) and ensure \(\chi<1\). Reserve a strictly smaller
saving than both leading margins in Lemma 17. \\
8 & \(\rho_1,\varepsilon,\varepsilon_s,R_{\rm test}\) & Take the first
three small for (J.62), (J.85), then the last large for (J.85) and Lemma
10. \\
9 & \(\alpha,b,\omega,c(b),\delta_0\) & Take \(\alpha\) small for
per-entry costs and \(10\alpha<\kappa_R/5\). Take \(b\) small for the
final duration, \(\omega,c(b)\) small for cubic bounds and bins, then
\(\delta_0<c(b)/4\) small for counts and savings with
\(2\delta_0<\kappa_R/2\). \\
10 & \(K_+\) & Choose large for (J.90) using (J.92). \\
11 & \(P\), then \(d\) & Impose (J.36), the maximum margin
\(42Rt_bE_0<R/2\), the shift bound in (J.33) and the start sampling and
distance bounds. Fix any sufficiently large such \(P\) and take \(d\)
large. \\
\end{longtable}
\endgroup

The powers of \(d\) in the start comparison and the constant in the time
bound can be fixed independently of large \(P\). The complementary
fraction \(O_P(1/D)\) in (J.71), constants in the resulting vanishing
passage and translation errors, the onset of the asymptotic bounds and
the failure estimates may depend on fixed \(P\). No uniformity for \(P\)
growing with \(d\) is asserted.

\section{Finite samples, \texorpdfstring{$k\ge(\log m)^{2.99}$}{k >= (log m)\string^2.99}}\label{app:K}
The even part of the output determines a comparison by a diffuse
population and masses on the teacher lines. We first transfer this
comparison to individually perturbed rows. For opposite pairs we must
also control the linear, odd part of the output. We prove a variation
estimate for the weighted moments, estimate the effect of a transverse
impulse on an arriving row, and separate the damped response into
contributions from individual lines. Summing these contributions gives
polynomial stability up to entry into a fixed loss neighbourhood.
Uniform sampling and interpolation then give the finite training times.

\subsection{Models and result}

Fix \(B_0\ge1\), \(0<c_-\le c_+<\infty\) and \(1\le R<\infty\). Use
natural logarithms and put \[
 m=\lceil d^P\rceil,\quad D=\log m,\quad H=\log k,\quad D^{2.99}\le k\le d,
 \qquad d^{-B_0}\le S_0\le B_0d .
 \tag{K.1}
\] Fix orthonormal \(e_1,\ldots,e_k\) in \(\mathbb R^d\), positive
weights \(\omega_i\in[c_-,c_+]\) and, for ReLU, any
\(b_*\in\mathbb R^d\). Put \(a_*=\min_i\omega_i\),
\(a_i=\omega_i/a_*\le R\). These data are deterministic. For independent
standard Gaussian vectors \(q^1,\ldots,q^m\) put
\(y_j^0=\sqrt{S_0/(md)}\,q^j\). With \(v_+=\max(v,0)\) and
\(v_-=(-v)_+\), the student, target and initialization are \[
\begin{gathered}
 \begin{array}{c|c|c}
 f(X)&f_*(X)&\text{initial rows}\\ \hline
 \sum_{j=1}^m|z_j|\,|z_j^TX|&\sum_i\omega_i|e_i^TX|&z_j=y_j^0\\
 b^TX+\sum_{j=1}^{2m}|z_j|(z_j^TX)_+&
 b_*^TX+\sum_i\omega_i(e_i^TX)_+& z_j=-z_{m+j}=y_j^0/\sqrt2\quad(j\le m)
\end{array}
\\
 b(0)=b_{\rm in}:=b_*+\tfrac12\sum_i\omega_i e_i .
\end{gathered}\tag{K.2}
\] The coefficient occurs only for ReLU. All parameters \(\Theta\) are
trained freely with the Euclidean metric, using the Frobenius norm on
arrays. Write \(L=\mathbb E(f-f_*)^2/2\) for standard Gaussian \(X\).
For an independent sequence of independent copies \(X_1,X_2,\ldots\),
let \(L_n\) use the first \(n\) observations with equal weights.

Let \(\mathcal D_n\) be the set of gradients of the empirical formula
allowing a separate slope at each zero for each observation and row, in
\([-1,1]\) for absolute values and \([0,1]\) for ReLU. The differential
at a whole zero row is zero. An empirical flow is an absolutely
continuous solution of \(\dot\Theta\in-\mathcal D_n\) almost everywhere.
Include also the inclusion using the closed convex hull of limiting
gradients at differentiability points. A full batch step of size
\(\eta_{\rm step}\) subtracts \(\eta_{\rm step}g_n\) for any
\(g_n\in\mathcal D_n\).

Call \(H>(\log D)^{40}\) the large range and its complement the
intermediate range. The list condition of Appendix H (H.1) to (H.3) is
as follows.

\begin{itemize}
\tightlist
\item
  In the large range at least \(\exp(H^{.62})\) indices satisfy
  \(a_i-1\le C_{\rm band}/D\), with fixed \(C_{\rm band}>0\) (in
  particular \(C_{\rm band}=1\) is allowed), or \[
   \mathcal N^{-1}(D^{-2})-\mathcal N^{-1}(4\lceil D^{50}\rceil)\le H^{-.58},
   \quad \mathcal N(x)=\sum_i F_s(3/(2R_0(a_i^2x/D^2)))^m .
   \tag{K.3}
  \] Here \(F_s\) is the distribution function of half the square of a
  standard normal and \(R_0\) is the scalar primitive with tangent
  extension of Appendix H (H.2), Lemma 3.
\item
  In the intermediate range set \(h=D^{1/200}\). At least
  \(2\lceil D^3/h^8\rceil\) indices satisfy \(a_i-1\le h^2/D\). In the
  large range use \(h=H\).
\end{itemize}

\textbf{Theorem 1.} For every sufficiently large fixed \(P\) the
following two assertions hold as \(d\to\infty\).

\textbf{(I)} Under the list condition, both models in (K.2) have
conclusions (a) to (c) below.

\textbf{(II)} For every list satisfying the fixed bounds, both models
have the same conclusions, using Appendix I Theorem 1 and the estimates
of its Lemmas 2 to 17 on elapsed histories.

\textbf{(a)} With probability \(1-o(1)\) population gradient flow for
absolute values enters \(L\le2^{-584}k^{-110}\) within
\(O(\log d+k^{100})\) and converges in parameters to an exact fit. For
ReLU the level is one quarter as large and the time bound four times as
large, with the same convergence.

\textbf{(b)} For every fixed \(q_{\rm acc}>0\) there exist fixed
\(T,H_{\rm err},C_{\rm emp}>0\). On one initialization event of
probability \(1-o(1)\) every absolutely continuous trajectory of either
model from (K.2) on \([0,d^T]\) satisfying almost everywhere \[
 \dot\Theta=-\nabla L+\mathfrak e,\qquad
 |\mathfrak e_j|\le d^{-H_{\rm err}}|z_j|,\qquad
 |\mathfrak e_b|\le d^{-H_{\rm err}}\quad\text{when present}
 \tag{K.4}
\] has \(L\le d^{-q_{\rm acc}}\) throughout \([d^T-1,d^T]\). The errors
may depend on the entire sample and may separate the partners.

\textbf{(c)} Jointly over initialization and observations, with
probability \(1-o(1)\) simultaneously in both models and for every
integer \(n\ge\lceil d^{C_{\rm emp}}\rceil\), all empirical flows from
(K.2) have this population accuracy at \(d^T\) and all full batch runs
of constant step \(d^{-C_{\rm emp}}\) at index
\(\lfloor d^{C_{\rm emp}+T}\rfloor\). Both inclusions admit global
solutions. A prescribed slope rule in continuous time is covered
whenever a solution exists.

Failure bounds are uniform over the indicated deterministic data. Events
may depend on the data. The lower bound on \(P\) depends only on the
fixed bounds, including any band constant used. The exponents in (b) may
also depend on \(P,q_{\rm acc}\). The empirical assertions concern
finite time and the indicated initialization.

\subsection{Units, energy and comparison at the start}

Where two references are given as alternatives, the estimates of
Appendix H apply in (I) and those of Appendix I in (II). All uses of
Appendix I are confined to (II). Constants in
\(\lesssim,\asymp,O(\cdot)\) may depend on fixed bounds and earlier
fixed choices. A power denoted by \(C\) may increase between
occurrences. All bounds during a stopped argument apply on every prefix
up to the indicated tests.

\textbf{Lemma 2 (normalization and parity).} In normalized units use
\(z=z^{\rm orig}/\sqrt{a_*}\), \(\mu=\sqrt{2/\pi}\) and
\(\psi_u(X)=|u^TX|/\mu\). For a row put \(r=|z|^2\),
\(u=\widehat z=z/|z|\) when nonzero. Define the even residual and the
normalized coefficient and odd vector by \[
 G=\sum r\psi_u-\sum_i a_i\psi_{e_i},\quad
 \beta_b=(b^{\rm orig}-b_{\rm in})/a_*,\quad
 \mu^2\Omega=\sum |z|z+2\beta_b,\qquad T_z=|z|(I+uu^T).
 \tag{K.5}
\] Use \(T_0=0\) and omit the odd variables for absolute values. In
Gaussian \(L^2\) norm the original losses and normalized times are \[
 \begin{array}{c|cc}
 &L&t\\ \hline
 \text{absolute}&\mu^2 a_*^2\|G\|^2/2&\mu^2a_*t_{\rm orig}\\
 \text{ReLU}&\mu^2a_*^2(\|G\|^2+\mu^2|\Omega|^2)/8&\mu^2a_*t_{\rm orig}/4 .
 \end{array}
 \tag{K.6}
\] Primes below denote normalized time derivatives unless original time
is specified. The even velocity is the negative row gradient of
\(\|G\|^2/2\). In the second clock the extra row velocity is
\(-T_z\Omega\) and \(\beta_b'=-2\Omega/a_*\) up to direct errors. The
Euclidean coordinate is \(\sqrt{a_*}\beta_b\).

\textbf{Proof.} Splitting the positive part into half the sum of
absolute value and identity gives residual
\(a_*(\mu G+\mu^2\Omega^TX)/2\). The terms are orthogonal.
Differentiating half the squared normalized product norm uses
\(D(|z|z)=T_z\). The two changes of variable in gradient dynamics cost
\(1/a_*\) and \(1/a_*^2\) respectively before changing time. Thus the
coupling to the Euclidean coefficient is \(2I/\sqrt{a_*}\) and its
contribution to damping is \(4/a_*\). Direct errors in (K.4) cost
factors \(4/(\mu^2a_*)\) in relative row units and \(4/(\mu^2a_*^2)\) in
\(\beta_b\) units. The absolute case has relative factor
\(1/(\mu^2a_*)\).

On exact opposite pairs with zero offset, \(\Omega=0\). Each first row
in original units has gradient \(1/(4\sqrt2)\) times the absolute
gradient at \(\sqrt2\) times that row, by the two half factors in the
even loss derivative and homogeneity of the row derivative. Its partner
has opposite gradient. Uniqueness by Appendix G, Theorem, preserves this
solution. Hence (a) follows from Appendix H Theorem 1 in (I) and
Appendix I Theorem 1 in (II). \(\square\)

\textbf{Lemma 3 (bounds and initial precision).} Suppose
\(2H_{\rm err}>T+5\). With probability \(1-o(1)\) on every prefix in
(K.4) the original total row mass \(S_{\rm real}\) satisfies \[
 S_{\rm real}+|b-b_{\rm in}|\lesssim k+\sqrt L=O(d),\qquad
 L'\le-\|\nabla L\|^2/2+d^{-2H_{\rm err}}(S_{\rm real}+1)/2
 \tag{K.7}
\] in original time. Omit the offset in the absolute case. In the
normalized clock reset time to zero at \(t_b=k^{1/4}\) in the large
range or \(C_b\log d\) in the intermediate range as in Appendix H Lemma
7. For trajectories reaching reset and any fixed \(J\) chosen after
\(P\), by increasing \(H_{\rm err}\) the distance and maximum relative
row error at reset from the exact finite flow are at most \(d^{-J}\).

\textbf{Proof.} The residual mean is \(\mu(S_{\rm real}-\sum\omega_i)\)
times one or one half. The odd coefficient \(b-b_{\rm in}+\sum |z|z/2\)
has norm at most \(\sqrt{2L}\). This proves the first inequality. Pair
(K.4) with the gradient for the second. Initially \(S_{\rm real}=O(d)\)
by Gaussian concentration and \(L=O(d^2)\) by the triangle inequality.
Before \(L(0)+1\) the increase is at most
\(O(d^{T+1-2H_{\rm err}})=o(1)\), excluding contact. Bounded relative
speeds follow from the row derivative bound \(2|z||X|\) and
Cauchy-Schwarz. Positive rows remain positive at finite times.

We give the distance calculation also for later use. Let \(J_d\) be the
distance between two finite runs in the normalized Euclidean variables
and \(\Delta_j\) their row difference in norm divided by the base
length. Suppose both direct errors are bounded by \(\epsilon\) in the
units of (K.4) after rescaling. Write \(\Phi\) for the base potential
\(\langle G,\psi_u\rangle+u^T\Omega\), omitting the last term when
appropriate. Let \(a\ge0\) bound the upper Hessian of
\(-|z|^2\Phi(\widehat z)\) on the joining segments. Then \[
\begin{aligned}
 (J_d^2)'/2&\le aJ_d^2+C(\sqrt d J_d^3+J_d^4)+C(1+\sqrt d)\epsilon J_d,\\
 \Delta_j'&\le(a+2|\Phi(\widehat z^{\rm base}_j)|+C\epsilon)\Delta_j+
 C(1+\Delta_j)((1+\sqrt d)J_d+\epsilon).
\end{aligned}\tag{K.8}
\] Indeed the product output has components \(\sum r\psi_u\) and
\((\sum |z|z+2\beta_b)/\mu\). The difference minus its differential at
the moving array has norm at most \(C(d^{1/4}J_d^{3/2}+J_d^2)\) by
Appendix A (A.16), the Lipschitz derivative of \(|z|z\) and linearity in
the coefficient. Pair the negative difference with that differential on
the displacement and complete the square. For an individual row the
output difference costs \(C(1+\sqrt d)J_d\) per unit length.
Differentiating the denominator adds the base log speed as in Appendix B
(B.7). This proves (K.8) including two forced runs. On a polynomial
interval of duration \(t_0\) with integral of \(a+\max_j|\Phi|\) bounded
by \(O(\log d)\), stop both errors at sufficiently small inverse powers
of \(d\). Take the distance exponent greater than the duration exponent
plus ten. Young\textquotesingle s inequality with coefficient
\((1+t_0)^{-1}\) and integration first of the square and then of the
individual inequalities cost only \(d^{O(1)}\) on initial errors and
\(\epsilon\), improving the stops for sufficiently accurate inputs.

For two even fields with mass plus targets bounded by \(K_m\),
discrepancy \(\xi\) in value and spherical gradient gives row Hessian
discrepancy \[
 C(\xi+\sqrt{K_m\xi}).
 \tag{K.9}
\] Indeed use transported gradient differences over length
\(\min(1,\sqrt{\xi/K_m})\) and Appendix A (A.4) for the Lipschitz
Hessian, then the radial and tangential blocks of Appendix B (B.8). Zero
discrepancy follows by equality. The odd part costs \(C|\Omega|\).

Apply Appendix H Lemma 7 to the exact finite trajectory, using Lemma 2
for pairs. Equations Appendix H (H.29),(H.31),(H.32) give the required
integral on the deterministic tests including omissions. All have small
direction squares there. The exact finite field differs by
\(d^C e^{-.4\eta_oD}\) at most, with \(\eta_o\) the initial score
fraction in that lemma, by the sampled output estimate, omission bound
and (H.32). By (K.9) its added integral is \(o(1)\) for large \(P\).
Moving on relative segments costs at most \(Cd\max\Delta_j\) by Appendix
A (A.4), negligible at a sufficiently small stop. The base odd potential
vanishes. Thus (K.8) gives the claimed precision, including the pair
discrepancy and coefficient offset up to fixed factors. In the
comparison with the continuum we retain Appendix H (H.26) to (H.29) with
the extra \(O(d^{-J})\) actual error absorbed using the strict estimates
from Appendix H (H.32). \(\square\)

\subsection{The even comparison on perturbed histories}

Complete the frame to an orthonormal basis. Use Appendix H (H.8) to
(H.14) with the following notation. Write \(q\) for a single Gaussian
label and use subscripts on it for coordinates in the completed frame.
For a single row the same convention applies to \(z,u\) and its lifts.
Indices on an array of rows label whole rows. Set
\(J_4(v)=\sqrt{1-v^2}+v\arcsin v-1-v^2/2\), \(G_4(v)=J_4'(v)/v\) by
continuity, \(\beta=J_4(1)\), \(b_0=\pi/2-1\), \(\delta=2\beta\),
\(g=1+\delta\), \(\theta=\delta/g\). The continuum consists of labels
\(q\) of standard Gaussian law, restricted without renormalization. Its
transported rows are unscaled, starting before settling at
\(\sqrt{S_0/(a_*d)}q\). The mass measure \(\nu\) on directions weights
the retained law by squared length. It is invariant under separate
coordinate reflections and permutations off the span. Write \[
\begin{gathered}
 b_i=\int w_i^2\,d\nu(w)\ (i\le k),\quad c_o=\int w_j^2\,d\nu(w)\ (j>k),
 \\
 kn_o=(d-k)c_o,\quad B=\sum_i b_i,\quad L_q=\sum_i b_i q_i^2,\\
 X_i=b_i+p_i,\quad d_i=X_i-a_i,\quad S=\sum_i X_i+kn_o,\\
 l=2(\sum_i a_i-S),\quad Z_i=b_i+gp_i-ga_i,\quad \alpha_i=(a_i-p_i)b_i .
\end{gathered}\tag{K.10}
\] Sums over lines run to \(k\). Complement quantities are zero and
corresponding tests omitted for \(k=d\). Here \(p_i\) is the total
actual mass assigned to line \(i\), initially zero. The reference field
uses this mass on the line and the retained continuum. Its potential is
\[
 \mathcal H(u)=-l/2+\tfrac12\sum_i d_i u_i^2+c_o|u_o|^2/2
 -\sum_i(a_i-p_i)J_4(u_i)+V(u),\qquad V(u)=\int J_4(u^Tw)\,d\nu(w).
 \tag{K.11}
\] Here \(u_o\) denotes projection off the span. The continuum follows
the negative gradient of \(|z|^2\mathcal H(\widehat z)\) with field held
fixed in differentiation. A sampled retained row is represented by its
transported label divided by \(\sqrt m\), or the two signed copies
divided by \(\sqrt{2m}\). A removed sample joins the tail. Assign an
individual tail row once at chord distance at most \(e^{-A}\) from a
signed teacher, using its current radius. A cap is the wider direction
test \(u_i^2\ge.9\) unless specified otherwise. A hit \(\sigma_i\) is
the first \(p_i\ge.1\). A line waits until hit. Missing times are
infinite. Put \[
 U(t)=\{i:\sigma_i>t\},\quad h_t=|U(t)|,\quad
 \lambda(t)=\int_0^t B^{-1},\quad x(t)=D^2\lambda(t),\quad
 C_i(t)=\int_0^t\alpha_i\,d\lambda .
 \tag{K.12}
\] The origin is reset. A column consists of one teacher coordinate over
the draws. Its scores are \(q_i^2/2\) and their maximum is \(M_i\). A
winner attains this maximum. An entry with score above \(.95D\) is a
leader.

\textbf{Lemma 4 (transfer).} Use Lemma 3 at reset with \(d^{-J}\) small
enough to preserve the strict start estimates, in particular
\(d^{-J}\le e^{-D}\) in normalized array and relative units. During
learning and the subsequent \(k^{100}\) normalized time units allow a
measurable force in addition to the actual even velocity, of norm at
most \(e^{-30A}|z|\) on each row, with the current exponent \(A\) below.
On one initialization event of probability \(1-o(1)\) the following
comparisons hold up to any elapsed endpoint with this allowance.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  In (I) use Appendix H (H.36) to (H.39) and Appendix H Lemmas 10 to 22,
  including their support, timing, budget and distance bounds. Set
  \(A=A_o\) equal to \(\alpha_o D\) in the large range and \(D/h^{34}\)
  otherwise, with \(\alpha_o\) as in Appendix H Lemma 12. The first
  interval ends at \(t_L\), the first time \(h_t\le N\), with
  \(N=\lceil D^3H^{1.1}\rceil\) or \(\lceil D^3/h^8\rceil\)
  respectively. In the large range \(t_f=t_L+T_+\), \(T_+=D H^{.54}\).
  In the intermediate range let \(\tau_i\) be the first cap on line
  \(i\). Use \(t_f=\max(t_L,\max_i\tau_i)+(D+D/h^{30})/(4\beta)\) as in
  Appendix H Lemma 19.
\item
  In (II) use Appendix I Lemmas 2 to 16 with their tests. The first
  interval ends at \(s\), the first time \(h_t\le N_s\), with
  \(N_s=\lceil D^{50}\rceil\) or \(\lceil D^{2.96}\rceil\) respectively.
  Use the old exponent \(A_o\) as above with the constants of Appendix I
  Lemma 4. From \(s\) use the small positive constants
  \(\zeta,\eta,\alpha,c_0\) and scales of Appendix I (I.21) to (I.24),
  \[
   S_1=\lfloor\min(H^{3/2},\zeta D)\rfloor,\quad s_c=\eta S_1,\quad
   A=A_c=\alpha s_c,\quad H_*=c_0 S_1 H^2 .
   \tag{K.13}
  \] New caps require \(u_i^2\ge1-\gamma\), \(Rb_0\gamma<.02\),
  \(0<\gamma<.01\). Keep old entries. Learning ends at the last hit
  \(t_f\).
\item
  In both cases learning takes \(O(k^2)\) time or less. Throughout
  learning the unassigned tail mass \(M_u\) and cumulative mass at
  assignment are at most \(e^{-10A}\) each. The actual even potential
  and spherical gradient differ from (K.11) by at most \(e^{-2A}\). The
  comparison error on each retained sample row relative to its
  comparison length is at most \(e^{-A}\), and assigned chords are at
  most \(e^{-A/2}\). For the moment equations let \(f_i,f_o\) denote the
  averages of the excess log coordinate rates over \(l-d_i,l-c_o\),
  weighted by the corresponding squared coordinates on the retained
  background as in Appendix H (H.12). Write \(f_i^p\) for the excess
  pole half log rate over \(l-Z_i\). Between jumps we have \[
   b_i'=2b_i(l-d_i+f_i),\quad c_o'=2c_o(l-c_o+f_o),\quad
   p_i'=2p_i(l-Z_i+f_i^p).
   \tag{K.14}
  \] These errors and the individual retained remainders in Appendix H
  (H.12) are bounded by the envelope \(F\) of Appendix H (H.38) or
  Appendix I Lemmas 4 and 5, with \(\sup F=o(1)\) and \(\int F\le1\).
  Appendix H (H.16),(H.21) to (H.23) hold with the cut convention of
  Appendix I Lemma 2 in (II), and \(\sup |l|=o(1)\). At \(t_f\) cease
  cuts and assignments and keep the last \(A\). At elapsed time
  \(k^{100}\) thereafter \(\|G\|=O(k^{-99})\).
\end{enumerate}

\textbf{Proof.} We verify the transfer of the estimates on stopped
prefixes. At no stage do we prescribe an order of events from an
unperturbed solution.

\textbf{Labels and multiplicity.} Use Appendix H Lemmas 6 and 7 on the
original \(m\) draws. In (I) use Appendix H Lemmas 8 and 9 including the
indicated list tests. In (II) use the order and cuts of Appendix I Lemma
4, which use only the general band and subset bounds of Appendix H Lemma
8 before the first crossing. In particular, at reset retain the score
and norm restrictions of Appendix H Lemma 7, with the additional
intermediate score and subset cuts there. For (I) impose the ordered set
cuts of Appendix H Lemma 8(c) at minimum size \(N/3\), and for (II)
those of Appendix I Lemma 4 at \(N_s/3\). These last cuts remove no
samples on the event in question. The initial tail fraction is at most
\(e^{-.7\eta_o D}\) in the large range and \(e^{-.9D/h^{30}}\) in the
intermediate range by Appendix H Lemmas 6 and 7. Multiplication by
\(Ck\) bounds its mass by the reset norm estimate, strictly within the
first budget. Put \(n_z=m\) for absolute values and \(n_z=2m\) for
pairs. A pair gives exactly the same sampled even function before
comparison errors. Its two physical rows have reset mass
\((1+o(1))|z^*|^2/(2m)\) apiece where \(z^*\) is the deterministic
unscaled reset test. Follow each separately, reversing the Gaussian
label for the negative sign. All squares, scalar square tests, order
statistics and bin counts are on draws. For a lower deadline one may use
one copy per draw, losing \(\log 2\) in log mass. For upper sums count
both. The positive integrated errors of Appendix H (H.35),(H.54) to
(H.56) use common square sums and initial modulus bounds for both signs.
The scalar solution of Appendix H (H.2) is odd in the label by
uniqueness, so reversing the label reverses the signed comparison. Rank
a common majorant on draws, reducing each discarded fraction by a fixed
factor if necessary. The near maximum counts in Appendix H Lemma 6 leave
the required choices. When a draw fails, remove its leader and winner
columns where required and up to two actual destinations. All
exceptional counts change by bounded factors. The first cap and the hit
are taken over the actual copies and their aggregate mass respectively.

\textbf{Moments and distance.} Retained labels are transported without
forcing. Only the pole half log rates in (K.14) receive the direct
force, averaged with actual masses. Its cost is at most \(e^{-30A}\).
For a continuous upper test between events use the modulus of the error
without that term plus its bound, also on empty poles where the unforced
error is \(-2V(e_i)\). A deletion of continuum mass \(m_c\) decreases
moments with \(\sum|\Delta b_i|+|\Delta(kn_o)|=m_c\), increases \(l\) by
\(2m_c\) and decreases \(Z_i\). Thus Appendix H (H.17) to (H.20) pay
\(O(m_c)\) and the log equations pay cumulative relative losses.
Positive pole injections have exactly the jumps of Appendix H Lemma 4.
These facts give Appendix H Lemmas 4 and 5 or Appendix I Lemmas 2 and 3
under their provisional tests. In particular \(b_i(t)\lesssim b_i(v)\)
for \(v\le t\), \(p_i\) has half log speed above \(.05\) while positive
and waiting, and \(\int_0^{\sigma_i}p_i\le1\) on available times.

For (II) at \(s\) first use the entering comparisons and the new chord
threshold, then restrict to scores below \(s_c\). At times
\(s+j k^{-6}\) starting with \(j=0\) use Appendix I (I.22) with moments
rounded down at \(k^{-6}\). The pre-cut estimate
\(z_i^2\asymp b_i q_i^2\) of Appendix I (I.25) follows by subtracting
half moment log rates, with the cumulative relative losses. Gaussian
integration costs \(O(e^{-.8s_c})\) relatively for the score cut.
Separately, by Appendix I (I.12),(I.24) the clock test gives
\(B\ge4H_*\). For each rounded vector the Gaussian negative exponential
moment bounds the failing probability by \(e^{-c_R H_*}\). Fourth
moments bound the relative cost by \(Ce^{-c_RH_*/2}\), integrating on
the original label law for that vector. The \(1+k^8\) grid costs
together in mass and relative log losses are at most
\(k^{-1000}e^{-20A_c}\). This proves the pre-cut comparison inductively.
Bounded moment speeds, rounding and the norm cut preserve \(L_q\ge.79B\)
on survivors. Appendix H (H.40) and Appendix I (I.24),(I.25) now give
averaged errors \(O(1/B)\) and individual errors \(O(s_c/B)\) on the new
part. The pole perturbation fits the averaged bound. For the rate of
relaxation keep the sum of errors weighted by \(b_i,p_i,kn_o\) as in the
proof of Appendix I Lemma 5. Divided by \(k\), the added term is at most
\(C e^{-30A_c}\) since \(\sum p_i=O(k)\). Hence the old bounds
\(O(D^{-3})\) and \(O(D^{-.024})\) for \(|l|\) persist in their
respective ranges. Also \(kn_o/B=o(1)\) by the geometric mean estimate
following Appendix I (I.25). The new envelope integrates to
\(O(100K\eta)+o(1)\) with \(K\) from Appendix I (I.23), within the
shared allowance.

For the distance tests impose the provisional bounds of Appendix H
(H.39) and the tests following it in (I), or Appendix I Lemmas 4 and 5
in (II), including both mass budgets. Write \(J_0\) for the array
distance on retained and assigned rows, the latter compared to their
signed axes with actual radii. Use Appendix H (H.69) to (H.71) or
Appendix I (I.26) to (I.27). The required sampling event is uniform over
deterministic pole paths of polynomial variation by (K.14) and the
injection bound. For clarity, fix a list of cuts and mesh time, switch,
endpoints and pole values at \(\Delta_F=e^{-.3D}\). Write \(M_0=d\) in
the large range and \(k\) otherwise. Total variation times spacing plus
integrated rounding bounds the integrated path discrepancy by
\(M_0^C\Delta_F\). Align times from \(s\) on the new piece, recording
the side of every endpoint cut. Unmatched fragments cost polynomial
speed times length. By Appendix H (H.69a) or Appendix I (I.26a) common
deletions decrease squared distance, so integration and the individual
comparison give relative and output discrepancies at most
\(M_0^C\Delta_F\). The log count is at most \[
 M_0^C e^{.3D}+\log(k!)+k\exp(O(h^{27})){\bf1}_{\rm intermediate}
       +O(k^9\log k){\bf1}_{\rm (II)} .
 \tag{K.15}
\] The two old list bounds are those of Appendix H Lemma 8. Form the
family using deterministic continuum bounds, cut lists and pole
variation alone, before testing the draws. Choose a deterministic
representative in every occupied cell of this family. At tolerance
\(e^{-D/5}/4\) the negative log failure for output sampling is at least
\(e^{.6D}/M_0^C\) by Appendix H Lemma 21, since excluded labels
contribute zero. This proves precision \(e^{-D/5}\) after interpolation,
including the autonomous piece. No force paths have to be meshed.

The field discrepancy is \(O(\sqrt k J_0+M_u+e^{-D/5})\). The assigned
angular and radial terms are Appendix H (H.70). The pairing of assigned
angular and retained full output differentials gives Appendix H (H.70a)
on the expanded array by summing their squared errors. The force adds at
most \[
 Ce^{-30A}(\sqrt k J_0+J_0^2)\le Ck^{-100}J_0^2+Ck^{101}e^{-60A}
 \tag{K.16}
\] to the half square derivative, by projection on assigned directions
and Cauchy-Schwarz. Assignments add at most \(e^{-2A}\) times incoming
mass to \(J_0^2\). Deletions decrease it. Integration as in Appendix H
(H.71) gives \(J_0\le M_0^C e^{-6A}\) on the old piece and throughout
(I). On the new piece of (II) it gives \(J_0\le k^C e^{-6A_c}\) since
\(100S_1<A_o\) and \(P\) absorbs the old polynomial losses. The angular
and individual inequalities with the improved field error give the
strict chord and relative tests. This argument uses the two budgets
provisionally.

\textbf{Actual lifts.} For each row, including a later deletion, take
\(\lambda_i=b_i\) on teachers and \(c_o\) off span if \(d\le2k\).
Otherwise use the block factor \(n_o(t)/n_o(0)\) there. Define \[
 Z(0)=|z^*|,\quad y_i(0)=Z(0)u_i(0)/\sqrt{\lambda_i(0)},\quad
 n_i=\sqrt{\lambda_i}y_i,\quad Z=|n|,\quad u=n/Z .
 \tag{K.17}
\] The initial projection is the actual one on the whole complement too.
In Appendix H (H.41) one may change complement factors by fixed initial
scalings, since \(Z\) is unchanged. For \(d>2k\) at mass entry in
Appendix H Lemma 7, \(n_o\asymp1\) and the geometric mean of the \(b_i\)
is comparable to \(k/d\). That mean stays bounded above and ends
comparable to one at reset. Divide numerator and denominator of Appendix
H (H.24) by the final geometric factor and use the bounded integrated
averaged errors there. This gives \(n_o(0)\gtrsim(1+t_b)^{-1}\). For
\(d\le2k\) use Appendix H (H.26). By Appendix H (H.21) to (H.24) the
factors and their inverses cost only powers of \(k\). The block
initialization error is \(O(\sqrt k e^{-.4\eta_o D})\) up to the extra
precision of Lemma 3.

Write \(V_i=\partial_i V\) and take
\(Z'/Z=l+\sum_{\rm all}u_i^2[-d_i+(a_i-p_i)G_4(u_i)-V_i/u_i]\), using
\(d_i=c_o\) and omitting teacher terms off span. Quotients at zero use
reflection as in Appendix H (H.12). Undoing projection gives \[
\begin{aligned}
 y_i'&=[(a_i-p_i)G_4(u_i)-V_i/u_i-f_i]y_i+\zeta_i,\qquad
 |\zeta|\le k^C(e^{-2A}+e^{-30A})|y|,\\
 (\log(\sqrt r/Z))'&=\sum_i(a_i-p_i)(2J_4(u_i)-u_iJ_4'(u_i))-2V+u^T\nabla V
                   +O(e^{-2A}+e^{-30A}).
\end{aligned}\tag{K.18}
\] Use \(f_o\) off span. Indeed the additional tangent velocity and half
log mass error are each at most \(e^{-30A}\). Multiply the tangent
discrepancy by \(Z/\sqrt{\lambda_i}\) componentwise. At cuts keep
\(n,Z\) continuous and multiply \(y_i\) by
\(\sqrt{\lambda_i^-/\lambda_i^+}\). Use a cutoff \(k^{L_{\rm cut}}\) on
\(|y|\) with fixed sufficiently large \(L_{\rm cut}\). In (I) the proof
of Appendix H (H.44a) applies with powers of \(k\) by (K.17), the block
bound and the duration. Before cutoff the added force on any piece
integrates to at most \(k^{C+L_{\rm cut}+2}e^{-30A}\), and the total
tangent error to at most \(Ck^{C+L_{\rm cut}+2}e^{-2A}\). Thus the
integrated additive error, even with the required fixed polynomial
multipliers, fits Appendix H (H.43) or Appendix I (I.29). Beyond cutoff
divide by \(|y|\) as in Appendix H (H.44a) or Appendix I (I.29a). The
diagonal lower bound is \(-C(F+\max_i(Z_i)_+)\) with bounded integral.
Thus the same normalized tests hold. On lower excursions below
\(2|q_i|\) the adverse teacher cost is bounded by the maximum excursion
square in direction times \(C\int\max(Z_i)_+\). Tiny moduli use the
additive floor in Appendix H (H.44b). Cap contraction Appendix H (H.45)
or Appendix I (I.21a) adds only \(Ce^{-30A}\) to the transverse
inequality. Old waiting caps retain their age advantage until entering
the narrower cap in bounded additional time. The mass identities
Appendix H (H.46) to (H.48) and Appendix I (I.31) gain at most
\(O(e^{-30A})\) per unit time.

\textbf{First interval and completion in (I).} Use Appendix H Lemmas 10
to 16 on these tests. The signed transverse error in Appendix H (H.54)
uses \(L_r\) from (H.53a) there, with divisor \(1+|q_i|\). The leader
reciprocal in Appendix H (H.53) uses a rescaled lift of modulus
\(\gtrsim\sqrt D\), so the added derivative costs at most \(6D^2\) times
the added speed divided by the cubed modulus. The clock and moment
estimates concern the reference with actual injections. Thus the timing
bounds hold for each sign with the same integrated error tests. Use the
arriving copy for one inequality and either winner copy for the other.
The factor two in counts adds \(O(1)\) to Appendix H (H.58), which
applies at observed times through hit with \(p_i\ge1/h\). Use the
enclosures on both sides of hits. The shell estimates Appendix H (H.59)
to (H.61a) therefore apply. Continue to \(t_L\) even when the last first
cap occurred earlier.

In (I) use Appendix H Lemmas 17 and 18 for the crossing, then Appendix H
Lemmas 19 and 20 for completion and budgets. The large extension uses
support scale \(W_e=N/(1+T_+)\) with \(DT_+/W_e=O(H^{-.02})\).
Intermediate time remaining after \(t_L\) is at most
\(D/h^{5.5}+(D+D/h^{30})/(4\beta)\). The bin and path tests count draws,
with each mass charged at its own assignment or current endpoint. The
strict exponential savings in Appendix H Lemmas 12 and 20 absorb the
copy factors. This proves the continuous estimates for (I).

\textbf{Completion in (II).} Through \(s\) use Appendix I Lemma 4,
including its (I.16) to (I.20). In the intermediate range, outside the
exceptional columns of Appendix I Lemma 4, use (I.20) there at any
observed time through hit, including when \(D^{-2}\le p_i<1/h\). The
extra factor two in the count adds at most \(\log 2\) to the exponent,
so \(p_i\ge D^{-2}\) still forces the lower delay \(L_i-O(h^9)\) with
\(L_i=D/(4\beta a_i)\). For the early large refinement use the paragraph
after the proof of Appendix I Lemma 4, which needs only the first scale
of Appendix H (H.54),(H.56),(H.60),(H.61). In the intermediate range
while a cap is missing use Appendix H (H.57), and once all caps have
appeared use the remaining delay of Appendix H Lemma 12. Neither
argument uses a lower count near the minimum.

Use the constants of Appendix I Lemmas 7, 8 and 16. Let \(\delta_0\) be
the count slack, \(\delta_1\) the fractional gap of the upper comparison
bin below \(D\), \(\epsilon_1\) the reciprocal slack, \(\rho_1\) the
small fixed direction square for passage, and \(\mu_1\) the fractional
gap defining a high score. Take the old score cut
\(s_{\rm old}=\eta_oD\) in the large range or \(D/h^{30}\) otherwise.
For the new part take the provisional clock and time limits
\(\lambda\le100/S_1\), \(t\le k^2\) of Appendix I Lemma 5.

\begin{itemize}
\tightlist
\item
  Appendix I Lemma 7 is simultaneous over moment vectors and paths with
  the stated speed and jump bounds. In particular the exceptional draws
  are those failing the raw sum test just before Appendix I (I.31a) at
  level \(\lfloor D/5\rfloor\). The exceptional count \(\le k^{20}\) and
  the comparison bins apply to our paths by (K.14). On a comparison row
  for bin \(j\) the modulus stays \(\gtrsim\sqrt j\) to cap by (K.18).
  In the derivative of \(3/y_i^2\) the extra term is bounded by
  \(6|\zeta_i|/|y_i|^3\). The transverse scores \(\le10H\) give relative
  lift change \(O(H/S_1)+o(1)\) up to additive errors. Thus integration
  to the fixed square \(\rho_1\), travel in \(O_R(1/\rho_1)\) and cap
  mass \(\gtrsim k^{-C}/(2m)\) give Appendix I (I.33) with its fixed
  slack. Explicitly, on a line waiting through \(t\ge v\), for integers
  \(s_c\le j\le(1-\delta_1)D\), \[
   C_i(v)>(1+\epsilon_1)3/(2j)
   \quad\Longrightarrow\quad
   4\beta a_i(t-v)\le j+C_R(H+1/\rho_1+A_c+A_o{\bf1}_{j+1\ge s_{\rm old}}).
   \tag{K.18a}
  \] Indeed at least \(m\exp(-j-O(H))\) comparison draws are available.
  Multiply their cap mass lower bound by the exponential of
  \(4\beta a_i\) times the available growth duration up to \(O(1+H)\) in
  the exponent by (K.18) and contraction. Allow the time to reach the
  chord threshold. A violation would give assigned mass above \(.1\).
  Growth includes the period before assignment. The old assignment
  allowance is used only for bins touching or above the old cut. Taking
  \(j=S_1\) at \(\lambda=4/S_1\) leaves \(O(S_1)\) time, costing
  \(o(1/S_1)\) in clock by \(B\ge4H_*\). This excludes the clock and
  time stops. With \(b_{\rm low}>0\) the small constant of Appendix I
  (I.34), truncate the current prefix at the first
  \(B\le b_{\rm low}D^2\) from \(s\) and denote this endpoint by
  \(t_*\), using the prefix end if earlier. The \(.8D\) and
  \(\sqrt{b_{\rm low}}D\) bins give Appendix I (I.34),(I.35), with the
  additive allowances in Appendix I (I.35).
\item
  Use the revelation in Appendix I Lemma 9, only the locations and
  values above \(.95D\). It determines the column maxima on the good
  revelation event. In the large range take \(I\) to be the first
  \(\lceil D^{51}\rceil\) in decreasing inverse clock order of Appendix
  I (I.14). Recent hits and waiters lie there by the old all-row timing
  and band estimates. The bound \(M_i=D+O(\log D)\) there uses the
  deterministic lightest columns as in Appendix I Lemma 9. In the
  intermediate range \(I\) is all columns and \(M_i=D+O(h)\) by Appendix
  H Lemma 6. The unrevealed entries are independent truncated normals
  conditionally on the revelation alone. In particular we do not
  condition on the switch, the errors or any successful path test. For
  fine rows with score at least \(D-D^{.56}\) in \(I\), use the
  simultaneous column count before using row log cost \(J_r=CD^{.56}\)
  in Appendix I (I.39). Otherwise \(J_r=CD\).
\item
  For \(a\) selected draws and \(z\) columns in one domain, omit the
  revealed entries and centre the other tests at their conditional
  means. The signed sum bound in the proof of Appendix I (I.39) is
  \(C(\sqrt{za T_r}+T_r)\) with \(T_r=aJ_r+zK_r\),
  \(K_r=C(\log D+\log |I|)\) inside and \(C(\log D+H)\) outside.
  Integrating the layers of absolute coefficients of bounded height
  \(A'\) and mass at most \(m'B\) with bounded \(m'\) gives, after
  division by \(aB\), \[
   C\left(\sqrt{A'm'J_r/B}+A'J_r/B+
   m'\sqrt{K_r/a}+m'K_r/a+D/B+D^{-28}\right).
   \tag{K.19}
  \] Indeed \(\int z\le m'B\), \(\int\sqrt z\le\sqrt{A'm'B}\),
  separating signs. The last terms cover a revealed or omitted entry and
  the scalar mesh. Both column costs require the absolute sum. Apply
  this bound to actual histories as follows. In Appendix I Lemma 10 the
  extra factor in Appendix I (I.41a) from pole errors is
  \(\exp(O(k^2 e^{-30A}))\) per piece. The same damping \(2gp_i\) and
  backward ratios therefore give Appendix I (I.40) to (I.42). More
  explicitly, set \(\mathcal R(t)=\exp(2\theta\int_0^t l)\) and
  \(K_t(v)=\mathcal R(t)/(2\theta\int_v^t\mathcal R)\). For \(\ell=1,2\)
  the coefficient \(K_t(\min(\sigma_i,v_*))^\ell\) is the baseline
  \(K_t(0)^\ell\) plus the integral of \(\mathbf{1}_{i\in U(v)}\)
  against \(d(K_t(v)^\ell)\) up to \(v_*\). The total over lines is
  \(O(B(t))\) for \(v_*\le t-D^{1.3}\) by Appendix I (I.42). Off \(I\)
  the layers clipped at \(s-D^{10}\) use the old prefix estimates, with
  signed remainder of height \(O(D^{-11})\) and relative absolute sum
  \(O(1/D)\) by Appendix I Lemma 11. Use (K.19) on that remainder.
  Halving the running minimum \(B_{\min}(t)=\inf_{s\le v\le t}B(v)\) and
  using forward comparison gives Appendix I (I.44), including integrated
  raw error \(O_{b_{\rm low}}(D^{.51})\) off \(O(D^{1.998}\log D)\)
  draws. Worst averages may be integrated before selecting the draws.
\item
  Through \(B_{\min}\ge D^{2.72}\) use Appendix I Lemmas 12 and 13. In
  Appendix I (I.48a) the continuum mesh requires only
  \(\sum |b_i'|+\sum b_i|p_i'|\lesssim B\), bounded scalar speeds and
  negligible jumps, all supplied by (K.14). The exponent
  \(D^{2.72-.12-2}=D^{.60}\) suffices for the polynomial mesh in \(D\)
  for each deterministic history. In Appendix I (I.49),(I.50) the added
  transverse errors have bounded propagation exponent \(O(D\lambda)\)
  and the reciprocal errors have the leader bound above, with jumps
  costing \(O(D)|\Delta\log b_i|\). These are negligible. Keep the
  multiplier in Appendix I (I.50a) on the short large interval. The
  preliminary errors \(O(D^{.16}),O(D^{-.07})\) thus give the same
  enclosures. For the final fine estimate use the positive approximation
  of Appendix I (I.51) for \(b_i,b_i^2\) on \(I\), with age cutoff
  \(D^{1.3}\). Its old layers use the old outer sets, the new large
  layers through \(B_{\min}\ge D^{3.2}\) use the preliminary cap
  enclosures, and later layers cost \(O(D^{3.2-1.3})\) in mass. The
  recent-hit and artificial contributions on each dyadic block of scale
  \(n'\) cost \(O(D^2 D^{1.3}/n')\) in integrated relative error for the
  initial strip and the same for recent arrivals, by counting each
  departure over at most \(D^{1.3}\) units. The earlier intermediate
  delay sets include the full \(O(h^{-17})\) rounding allowance. All
  these estimates use actual hits and (K.14). Thus the signed remainder
  has \(D^{-1}\int m'\,dx=O_{b_{\rm low}}(D^{-.024})\) by Appendix I
  (I.51). The fine scalar difference gains \(D^{-.44}\) by the
  truncation in that lemma. The critical integrated column term in
  (K.19) is \(D^{.001+o(1)}D^{-.024}=o(D^{-.016})\) at
  \(a=\lceil D^{1.998}\rceil\). Rank errors afresh as in Appendix I
  (I.52). The larger preliminary and short interval exceptions are used
  only for their own estimates.
\item
  In Appendix I Lemma 14 use the first activation of each copy at the
  indicated square or modulus, testing also at the change of threshold.
  To activation Appendix I (I.55) pays \(O_{b_{\rm low}}(D^{.1})\) in
  terminal inverse and \(O_{b_{\rm low}}(D^{.9})\) in series error. The
  refinement uses the lower log derivative from (K.18) to integrate the
  designated square to \(O_{b_{\rm low}}(\log D)\) from \(s\). The added
  errors in Appendix I (I.56) remain negligible also for the extended
  scalar family. Use the time conversions only in the windows of
  Appendix I Lemma 14. In the intermediate window before \(s\) the
  current \(B\) is \(O(D^{3.005})\), and from \(s\) use \(B_{\min}\). In
  the large range start at the first \(B\le D^{3.008}\) from \(s\),
  truncated at \(t_*\). Carry an earlier shortfall to the left endpoint
  by monotonicity. Convert a shortfall at activation using the scale
  there and a remaining winner reciprocal at continuous passage using
  the scale at passage. Forward comparison gives the multiplier
  \(O(B/D^2)\) at the respective time. Thus above \(D^{2.72}\) the cost
  is \(O(D^{3.008-2-.016})=O(D^{.992})\), and below it is at most
  \(D^{.721+o(1)}\) by Appendix I (I.56). Only then round the clock and
  allow two grid spacings \(D^{.999}\). For the reverse bins of Appendix
  I (I.57),(I.58) first obtain at least \(\exp(D^{.96}-O(\log D))\)
  draws with the transverse score restrictions, using the conditional
  bin counts there. Only polynomially many of these need be discarded
  for the path tests by (K.19) and Appendix I (I.43),(I.44) and the
  fourth moment estimate in the proof of (I.57) there. Starting with
  \(r/Z^2=(1+o(1))/n_z\), (K.18) gives cap mass at least
  \(D^{-C(b_{\rm low})}/(2m)\) on these rows. For upper charges the sign
  \(2J_4(v)-vJ_4'(v)\le0\) and \(\int\max(p_i-a_i)_+\lesssim1\) give the
  same old large upper bound \(D^C/m\) at \(s\) for large range
  contributions still to be counted after the earlier caps have been
  treated, as in the paragraph following Appendix I (I.59). The
  transverse upper bound and the cap gap give \(Z^2(s)\le D^{O(1)}\)
  there. In the intermediate range use \(e^{O(H)}/m\) and account
  separately for the earlier caps by (I.59) there. Each other activation
  costs at most its score plus \(O_{b_{\rm low}}(D^{.97})\) by Appendix
  I (I.60). Summing both copies per specification changes the log bound
  by at most \(\log 2\). Use the rounded clock records of Appendix I
  (I.53) but exact dates relative to each grid origin. For each fixed
  record take all successive threshold sets including both limits, at
  most \(2|I|+2\) per origin, intersecting for two origins. Thus even
  tied dates fit the log count
  \(O_{b_{\rm low}}(D^{.001}\log D+\log|I|)\). This gives Appendix I
  (I.54) with its final \(O(D^{1.998}\log^C D)\) exceptions, from \(s\)
  in the intermediate range and only from \(u_*+C_2D\) in the large
  range, where \(u_*\) is the truncated crossing of \(D^{3.008}\) and
  \(C_2\) is the window constant there.
\item
  Write \(\Delta_t=D^{.9995}\). By Appendix I Lemma 15 through
  \(\max(s,t_*-10\Delta_t)\) on every sample, \[
   L_q\gtrsim_{b_{\rm low}}D^2,\qquad
   \int_0^v dt/L_q\le\lambda(v)+o_{b_{\rm low}}(1/D).
   \tag{K.20}
  \] In the intermediate range for \(t\ge s\), \(t+8\Delta_t\le t_*\),
  we also have Appendix I (I.63), \[
   B(t+8\Delta_t)\le(1+o(1))\exp(2\theta\int_t^{t+8\Delta_t}l_+)L_q(t)+o(D^2).
   \tag{K.21}
  \] Indeed the old subtraction costs \(O(D^{1.985})\), recent hits
  \(O(D^{2.975}/\Delta_t)\) and the remaining estimate uses Appendix I
  (I.62a). The exponential excess costs
  \(O_{b_{\rm low}}(\Delta_t/D^2)\) by integration in the opposite
  order. In the large range the positive layers in Appendix I Lemma 15
  use only the preceding enclosures and age estimates. For the first
  translated interval of Appendix I (I.65) apply (I.64) there at the
  terminal layer relative to its target, with additive
  \(O(D^{3.005})=o(D^{3.008})\). This works even if the earlier mass is
  much larger. For the second translated interval use the predicted
  terminal set with additive \(o(D^2)\). In the transition strips use
  (I.67a) there without a terminal sum. The strips cost
  \(O(D^{2.004}/D^{3.008})=o(1/D)\) by that lemma. Elsewhere the
  translated intervals are disjoint and their extra right extensions
  cost \(O_{b_{\rm low}}(D^{1.002}/D^{3.008}+\Delta_t/D^2)=o(1/D)\). In
  using (K.20) on a waiting line subtract \(a_i^2\) from \(\alpha_i\) in
  both integrals. The absolute replacement cost is \[
   O((1+H)/N_s)+O_{b_{\rm low}}((1+\log D)/D^2)=o(1/D)
   \tag{K.22}
  \] by Appendix H (H.22),(H.23) and Appendix I Lemma 3 on the new
  interval of length at most \(D^{52}\). Only the constant term uses the
  signed inequality.
\item
  Apply Appendix I Lemma 16 on the entire current prefix. At fixed
  square \(\rho_1\) or the modulus stop the extra inverse error in
  Appendix I (I.69) is negligible by (K.18). The bin
  \(\lceil(1+4\epsilon_1)q_i^2/2\rceil\) in Appendix I (I.70) cancels
  the weight and leaves factor \((1-\gamma)^2(1+4\epsilon_1)<1\). For a
  score above \((1-\mu_1)D\) charge the whole gain on the union of other
  activated intervals, with remaining score at most
  \((\mu_1+2\delta_0)D\) and \(R\mu_1<.01\). Outside this union Appendix
  I (I.71) adds at most \(k^{10}e^{-30A}\) per time on the clipped
  angle. On nonexceptional draws of level \(w\) in Appendix I (I.31a)
  use regularity only up to the first \(B\le R_{\rm test}w\). From there
  the \(\lceil\sqrt w\rceil\) bin leaves
  \(O_{R,R_{\rm test}}(\sqrt w)=o(w)\) time by the consequence of (I.33)
  there, since \(w\gtrsim H_*\gg S_1^2\) at such a crossing. On
  exceptional draws use (K.20),(K.22) through the shortened endpoint,
  pay the last strip by \(O(\Delta_t)\) and the remaining duration by
  Appendix I (I.35). Its leading term is \(O_R(\sqrt{b_{\rm low}}D)\)
  and the additive allowances are chosen separately. Thus Appendix I
  (I.72) bounds each budget by twice the sum there, still
  \(o(e^{-10A_c})\). Classification is made anew at the endpoint and
  counts each injection once at its actual mass.
\end{itemize}

\textbf{Jumps and continuation.} In either part apply the continuous
estimates first up to possible contact under the provisional tests. At
simultaneous assignments charge all continuous incoming masses on the
left with any newly hit line still waiting. Add the entire increment to
\(p\), its negative double in total to \(l\), and the square costs
above. Use the count estimates on both sides at that clock. In (II) if
the switch is triggered use old omissions for immediate assignments and
then perform the score and initial grid restrictions even if learning
ends there. At a grid use the pre-deletion weights. Newly removed rows
are diffuse, remain physically continuous and incur the charge at that
time. The moment and field estimates apply again on the resulting sets.
Finitely many jumps and strict improvement exclude first contact as in
Appendix H Lemmas 19 to 22 or Appendix I Lemmas 5, 8 and 16. All
deadline implications require only available durations.

From \(t_f\) split each reference pole in the current mass proportions
and evolve all reference rows autonomously. Appendix H Lemma 22 applies
in (I). In (II) Appendix I (I.73),(I.74) apply to the unforced reference
with \(Q_+=s_c/B(t_f)\) and \(Q_+H=O(1/H)\) by (K.13) and Appendix I
(I.24). Both give a global absolute potential and upper negative row
Hessian bound \(C/(1+t-t_f)\). Stop distance and omitted mass at
\(e^{-A}\) each. The field error is \(O(\sqrt k e^{-A}+e^{-D/5})\), of
negligible integral. Omitted mass stays \(\le k^C e^{-10A}\) by the log
speed. In Appendix H (H.72a) or Appendix I (I.75) add (K.16) to the
differential inequality, with integrated source at most
\(Ck^{201}e^{-60A}\) before polynomial propagation. The nonlinear
coefficient has negligible integral at the stops. Thus both improve and
the final discrepancy in output is \(o(k^{-100})\). The reference
residual is \(O(k^{-99})\) by summing Appendix H (H.72) or Appendix I
(I.74). This proves Lemma 4. \(\square\)

\subsection{Variation of the weighted moments}

\textbf{Lemma 5.} On every learning prefix of Lemma 4 put
\(d_i^*=l-d_i\) on teachers and \(d_i^*=l-c_o\) on complement
coordinates. Let \(D_+=\max_{\rm all}(d_i^*)_+\). With total variation
including atoms, \[
 \int D_++\int\max_{i\le k}(Z_i-l)_+\lesssim1,\qquad
 \max_{i\le k}({\rm TV}\,b_i+{\rm TV}\,p_i)\lesssim1,\qquad
 \max_{\rm all}\int|d_i^*|\lesssim1+H .
 \tag{K.23}
\]

\textbf{Proof.} The last assertion follows before hit from Appendix H
(H.22),(H.23) and the waiting pole integral, afterwards from
\(d_i=b_i-(a_i-p_i)\) and Appendix H (H.21),(H.22), and off span from
Appendix H (H.21),(H.24). In (II) use the same bounds with deletions by
Appendix I Lemma 2.

Introduce local variables \[
 D_i=b_i+gp_i,\quad c_i=D_i/X_i,\quad s_i^*=\delta p_i b_i/D_i,\qquad
 x_i=c_i(d_i-s_i^*)=d_i-\delta p_i(a_i-p_i)/X_i .
 \tag{K.24}
\] By Appendix H (H.16) both \(X_i,D_i\) are bounded above and away from
zero. The proof of Appendix H (H.18),(H.18a) gives bounded variation of
\(s_i^*\) and, after hit, bounded integral of \(b_i(|l|+|d_i|+b_i+F)\),
with downward cuts charged by their masses in the product estimates. For
\(c_i=1+\delta p_i/X_i\) the derivative costs \(Cp_i\) before hit, and
\(C(b_i|p_i'|+|b_i'|)\) afterwards, integrable by (K.14) and the product
bound. Atoms cost bounded multiples of their masses. Since
\(D_i(d_i-s_i^*)=X_i x_i\), addition in (K.14) gives
\(X_i'=2X_i(l-x_i)+O(F)\). Differentiating (K.24) therefore yields \[
 dx_i=2D_i(l-x_i)\,dt+dE_i,\qquad \|dE_i\|_{\rm TV}\lesssim1 .
 \tag{K.25}
\] Indeed the remaining terms use bounded factors times \(dc_i,ds_i^*\)
and the integrable errors, with the jump differences included directly.

Write \(S_T=\sum X_i\). Let \(\bar l(0)=l(0)\) and
\(\bar l'=4\sum X_i(x_i-\bar l)\). Between jumps \[
 (l-\bar l)'=-4S_T(l-\bar l)+4kn_o(c_o-l)+O(kF).
 \tag{K.26}
\] The signed complement equation gives
\(\int n_o(c_o+l_-)\le n_o(0)/2+\int n_o(l_++F)\) since deletions are
downward. By \(S_T\gtrsim k\), Appendix H Lemma 4 and the tiny total
jumps, \(\int|l-\bar l|\lesssim1\) and \(\sup|l-\bar l|=o(1)\), the
latter by the vanishing suprema in the forcing divided by \(k\). Replace
\(l\) by \(\bar l\) in (K.25) at bounded additional variation cost on
each line.

We claim \[
 \int k^{-1}\sum_i|x_i-\bar l|\lesssim1 .
 \tag{K.27}
\] Fix the realized coefficient functions. In the homogeneous system
each \(x_i\) tracks the centre \(\bar l\) at rate
\(\lambda_i^*=2D_i\in[c,C]\), and the centre tracks the \(x_i\) at rates
\(4X_i\in[c,C]\) per line. The scalar integral equations give
nonnegative evolution matrices preserving constants. Over one time unit
every row has at least \(c'/k\) in each line column. Indeed a unit
initial value on line \(j\) remains at least \(e^{-C}\) there, hence the
centre is at least \(c''/k\) during the second half by its scalar
equation. Integration gives the assertion for every line at the end.
Removing these common weights contracts maximum minus minimum by a fixed
factor below one. Oscillation cannot increase on shorter intervals.

For a unit initial centre impulse use elapsed time \(t\) and let
\(M(t)\) be the running maximum of all line values. The centre is at
most \(e^{-ckt}+M(t)\) and \(M(t)\le C\int_0^t(e^{-ckv}+M(v))\,dv\).
Hence \(M(1)\lesssim1/k\) and both the integral and terminal value of
the centre on the first unit are \(O(1/k)\). Oscillation contraction
sums the subsequent mean absolute disagreement at the same cost. For a
unit impulse on line \(j\), subtract the isolated solution supported
there of value \(\exp(-\int\lambda_j^*)\) from the impulse time. It
contributes \(O(1/k)\) directly to (K.27) and forces only the centre of
the remaining system by at most \(Ce^{-ct}\). Variation of constants
proves the same integrated bound. These arguments apply also on
truncated intervals. Superpose the bounded initial data and the measures
of total norm \(O(k)\), including atoms. This proves (K.27).

It follows that \(\sum{\rm TV}\,x_i\lesssim k\). The input
\(v=\sum X_ix_i/S_T\) to the centre has bounded variation. The \(x_i\)
terms cost \(C/k\) times their total variation. The normalized weights
have derivatives bounded by \(C/k\) which sum to zero. Subtract
\(\bar l\) in this term and apply (K.27). Weight jumps cost
\(C\sum|\Delta X_i|/k\) per jump. For a scalar filter
\(dy=\lambda(v-y)dt+dE\), \(\lambda\ge0\), integrating the absolute
difference inequality gives
\(\int\lambda|v-y|\le|v(0)-y(0)|+{\rm TV}\,v+\|dE\|_{\rm TV}\). Thus
\(\bar l\) has bounded variation, then so does each \(x_i\) by (K.25).
By \(X_i=a_i+s_i^*+x_i/c_i\) the same holds for \(X_i\). Use increasing
\(p_i\) before hit and the post-hit variation of \(b_i\) just proved to
separate the two terms.

For \(w_i=\bar l-d_i\) we have \[
 w_i'=\bar l'-2X_i w_i-2\delta p_i(a_i-p_i)+O(F+|l-\bar l|).
 \tag{K.28}
\] The adverse part of the pole term is bounded by \(C\max_j(Z_j)_+\)
since \(g(p_i-a_i)=Z_i-b_i\). Convolve positive parts with a common
exponential of rate one, using the maximum initial value and the sum of
adverse cut masses. Integration uses Appendix H (H.22), bounded
variation of \(\bar l\) and (K.26). Restoring \(l\) and bounding the
complement by \(l_+\) proves the first integral for \(D_+\). While
waiting and at hit \(p_i\le.1+o(1)\) and \(Z_i\le.01-\delta(a_i-2p_i)\)
by Appendix H (H.16), so \(\bar l-Z_i>0\). After hit \[
 (\bar l-Z_i)'=\bar l'-b_i'-2gp_i(\bar l-Z_i)+O(F+|l-\bar l|).
 \tag{K.29}
\] Here \(2gp_i\ge.2g\) and \((b_i')_+\lesssim D_++F\). Convolve
negative parts from zero at each hit. They are all bounded by the same
convolution from reset with all adverse pole atoms included. Restore
\(l\) using (K.26). This bounds the integral of the simultaneous maximum
and proves (K.23). \(\square\)

\subsection{The interval for the odd response}

For ReLU stop provisionally from reset at
\(|\Omega|=d^{-H_{\rm stop}}\), with the exponent chosen so that twice
this bound plus the normalized direct error is strictly below
\(e^{-30A}\) on both pieces. Thus Lemma 4 applies through contact. In
fact \(\|T_z\|\le2|z|\), so the odd velocity and the direct error
together meet the allowance. The following estimates are made on the
learning part of any such prefix. For a prefix ending during autonomous
evolution use the whole preceding learning history.

\textbf{Lemma 6 (shortening the interval).} If the prefix ends before
the first crossing, take \(u_f\) to be its endpoint. Otherwise in (I)
take \(u_f\) to be the prefix endpoint in the large range, and truncate
at \(t_L\) in the intermediate range. In (II) retain the prefix through
\(s\). Truncate the part from \(s\) at the first
\(B\le K_{\rm end}D^2\), for a sufficiently large fixed \(K_{\rm end}\),
and remove up to \(10\Delta_t\) from the end of that part. Call the
resulting endpoint \(u_f\). Then \(u_f=O(k)\) and the omitted learning
duration is \(O(D)\). Up to \(u_f\) only a leader can cap, and on every
sample before the lift cutoff \[
 |y_i|\le C(|q_i|+e^{-.9A})\quad(q_i^2/2\le.95D)
 \tag{K.30}
\] with the normalized small-square bound after cutoff. The integral of
the maximum nonleader direction square is bounded. Here and below a lift
cutoff is the first time its norm reaches the large polynomial bound of
Appendix H (H.43),(H.44a) or Appendix I Lemma 6, including a jump across
that bound.

\textbf{Proof.} In (I) use Appendix H Lemmas 11, 18 and 19 and Appendix
H (H.37),(H.63a), including \(D T_+/W_e=O(H^{-.02})\) in the large
range. In (II) the new endpoint lies within (K.20) and Appendix I
(I.34), so \(\lambda(u_f)=O(1/D)\) and \(B\le2Rk\) gives the duration
bound. After crossing \(K_{\rm end}D^2\) forward comparison bounds \(B\)
by \(C K_{\rm end}D^2\). On a waiter \(C_i'\ge.7/B\), so the \(.8D\) bin
in Appendix I (I.33) gives at most \(O_{K_{\rm end}}(D)\) more time
including its delay. These arguments concern only durations already
available.

Continue with (II). On each waiting line through \(u_f\) we have
\(a_i^2 x\le1.52D\). Before \(s\) use Appendix H (H.57) with delay as in
Appendix I Lemma 4. From \(s\) use Appendix I (I.33) with bin
\(\lfloor(1-\varepsilon)D\rfloor\) and slack \(\epsilon_1\) chosen so
\(1.5(1+\epsilon_1)/(1-\varepsilon)<1.51\). By (K.22) the replacement of
\(D^2 C_i\) by \(a_i^2 x\) costs \(o(D)\). The remaining delay adds at
most \(C D/K_{\rm end}\), absorbed by choosing \(K_{\rm end}\) last. If
already above threshold at \(s\), use the old bound there with this same
remaining delay. By (K.20),(K.22), before hit and then with the absolute
post-hit integral from Appendix H (H.21),(H.22) and Appendix I Lemma 3,
\[
 D^2\int_0^v(\alpha_i)_+\,dt/L_q\le1.52D+o(D)\qquad(v\le u_f).
 \tag{K.31}
\] The post-hit cost is \(O(D^2(1+H)/N_s+1+\log D)\). During a lower
excursion the loss in (K.18) is \(o(1)\) by the floor in (K.20), hence
\(Z^2\ge(1-o(1))L_q\) up to cutoff. At a proposed large multiple in
(K.30), the cubic comparison of Appendix H (H.44b) with the additive
floor loses at most \(1.9(1.52)/3+o(1)<1\) of the initial inverse
square. This improves the multiple on every row. Use Appendix I (I.29a)
after cutoff. Finally \(D\int dt/L_q=O(1)\) by (K.20) in (II), or by
Appendix H (H.39),(H.63a) and the extension duration in (I). This
integrates the maximum on each row, including the negligible normalized
bound. Even for a maximum over draws one can use a common lower bound
for \(L_q\). On the first interval use \(c_3B\) and on the large
extension of (I) a fixed multiple of \(W_e\). On the new interval of
(II) in the intermediate range use a fixed multiple of
\(B(t+8\Delta_t)\) by (K.21), the floor and \(\int l_+\lesssim1\). In
the large range use the translated \(B\) of Appendix I (I.65) away from
the transition strips and the floor of order \(D^{2.006}\) on strips of
total length \(O(D^{1.002})\) by (I.67a) there. The translated integrals
cost \(O(1/D)\) by the clock bound and the strips cost
\(O(D^{-1.004})\). \(\square\)

Write \(H_Y\) for the Hessian of \(-|Y|^2\mathcal H(\widehat Y)\) with
the reference history fixed, and \(P_Y(t,v)\) for the propagator of
\(X'=H_Y X\) from \(v\) to \(t\) along a specified base path \(Y\). Put
\(A_{\min}=\min A\) over the learning scales in use.

\textbf{Lemma 7 (relative propagation and pair difference).} For actual
base rows and retained transported rows through \(u_f\), \[
 \|P_Y(t,v)\|\,|Y(v)|/|Y(t)|\le k^{C_0}\qquad(0\le v\le t\le u_f)
 \tag{K.32}
\] on the portion where that base is used. From a waiting cap to hit the
bound is constant. For physical partners \(z,z'\) take \[
 Y=\sqrt2 z,\qquad x_{\rm pair}=(z+z')/\sqrt2,\qquad
 U_0=\int_0^{u_f}|\Omega|,\qquad E_1=E+U_0 ,
 \tag{K.33}
\] where \(E\le d^{-J}\) bounds normalized direct errors, the
coefficient offset and maximum relative pair discrepancy at reset.
Either member can be chosen as base. Then
\(\sup|x_{\rm pair}|/|Y|\le k^C E_1\). For any required fixed \(N'\) the
response with zero initial data \[
 X'=H_Y X-T_Y\Omega
 \tag{K.34}
\] represents the pair difference up to error in relative units at most
\(k^C E+k^{-N'}U_0\). The same error bound holds for the row sum in
\(\mu^2\Omega\), using \(T_Y X\) for a pair and keeping \(2\beta_b\)
separately. One may use the prescribed-field trajectory from the
base\textquotesingle s own reset state or, while retained, the
transported sample. These precision assertions hold by taking
\(P,H_{\rm stop},J\) sufficiently large in that order.

\textbf{Proof.} The quadratic part has upper curvature \(D_+\). The sum
of the higher teacher terms in the row Hessian has norm at most
\(C\max_i (|a_i-p_i|u_i^2)\). Indeed use \(J_4''(v)=O(v^2)\) near zero,
bound the vector of first derivatives by the same maximum times \(C\),
and on \(|u_i|>1/2\) use \(\xi_i^2\le1-u_i^2\) for a unit tangent
\(\xi\). The radial blocks then have the stated bound. For \(-V\) drop
its nonpositive projected ambient Hessian and use Appendix H (H.40) for
the other blocks, costing \(O(F)\). On retained labels the maximum
square is \(O(F)\) and radius ratios are polynomial by Appendix H (H.40)
and the norm and support cuts, or Appendix I (I.24),(I.25). This proves
(K.32) there.

On actual rows continue the scalar \(Z\) equation even beyond cutoff.
From (K.18) the lower log rate of \(|y|\) is at least
\(-C(F+\max_i(Z_i)_+)-k^C e^{-2A}\). Factor jumps increase \(|y|\) and
leave \(Z\) fixed. The polynomial factor bounds in (K.17) imply
\(Z(t)/Z(v)\ge k^{-C}\). Before its cap or hit a leader stays above
\(c\sqrt D\) in lift modulus and below a power of \(k\), since the
transverse squared norm is polynomial by (K.30) and the complement
estimate \(O(c_o(d-k+D)+e^{-A})\) from (K.18), and the cap gap is fixed.
The cutoff cannot precede this cap or hit. Its lower log derivative
\(.9u_i^2/6-CF-k^C e^{-A}\) gives \(\int u_i^2\lesssim1+H\) there. After
hit use \(\int|a_i-p_i|\lesssim1+H\). Together with Lemma 6 these
estimates integrate the higher curvature and the absolute right side of
the second identity in (K.18) outside the waiting cap interval. Using
the lower \(Z\) ratio in that identity pays for dividing by the radius.

From cap to hit subtract the actual log radius rate from the homogeneous
matrix. At the pole the radial and mixed blocks vanish in this relative
equation up to field errors, and the transverse upper bound by Appendix
H (H.70) is \[
 d_i+\max_j(d_j)_--b_0(a_i-p_i)+O(F)
 \le .02+.1\delta-.9b_0+O(F)<0 .
 \tag{K.35}
\] At distance \(\rho\) the change costs \(C\rho+O(F)\) by the single
large teacher block, Appendix A (A.4) and the small transverse blocks,
dropping the favourable projected term of \(-V\). Contraction Appendix H
(H.45) or Appendix I (I.21a) integrates \(\rho\) to a constant. This
proves (K.32), including a bounded passage into a narrower cap.

The physical pair contributes
\(|z|z+|z'|z'=T_Yx_{\rm pair}+O(|x_{\rm pair}|^2)\). The common even
velocity is odd in the row. Expand it between \(z\) and \(-z'\). The odd
velocity in the sum is \(-(T_z+T_{z'})\Omega/\sqrt2\). By (K.9),
Appendix A (A.4) and Lipschitz continuity of \(T\), the difference from
(K.34) divided by \(|Y|\) is at most \[
 C(E+\sqrt k e^{-A}\Delta+k\Delta^2+|\Omega|\Delta),
 \qquad \Delta=|x_{\rm pair}|/|Y|.
 \tag{K.36}
\] In particular field replacement multiplies the difference. Variation
of constants and (K.32) give for the running maximum \(d_x\) of
\(\Delta\) \[
 d_x\le k^{C_1}\{E_1+(e^{-A_{\min}}+d_x+U_0)d_x\}.
 \tag{K.37}
\] Stop at \(k^{-L_{\rm rel}}\) with \(L_{\rm rel}>C_1+10\). Since
\(U_0\lesssim k d^{-H_{\rm stop}}\), absorption improves this stop and
proves proximity. This precedes any use of common assignments.

The actual base follows the prescribed field up to relative error
\(O(e^{-2A})\). The same Taylor argument from equal initial data gives
relative discrepancy \(k^C e^{-2A_{\min}}\). For a retained transported
sample use Lemma 4 instead. If \(\bar Y\) denotes either replacement,
then \[
 P_{\bar Y}(t,v)-P_Y(t,v)=
 \int_v^t P_Y(t,w)(H_{\bar Y(w)}-H_{Y(w)})P_{\bar Y}(w,v)\,dw .
 \tag{K.38}
\] The Hessian difference costs \(Ck\) times relative discrepancy. In
radius units its integrated coefficient times (K.32) is negligible, so
(K.38) gives polynomial propagation and difference \(k^C e^{-A_{\min}}\)
in those units. Changes of \(T\) have the same relative control. All
coefficient changes thus multiply \(U_0\) or the actual difference.
Initial data and direct forces cost \(k^CE\). Summing Taylor errors
costs \(Ck d_x^2\) by the mass bound. Using \(E_1^2=E_1 E+E_1 U_0\)
proves the assertions with arbitrarily small polynomial coefficient of
\(U_0\). \(\square\)

\subsection{A transverse impulse}

Fix a large constant \(L_0\). Let \(s_i\) be the first observed time
\(p_i\ge k^{-L_0}\) through \(u_f\), called the switch of line \(i\).
Use \(+\infty\) for an unobserved switch. By the injection bound we can
require \(p_i(s_i)=k^{-L_0}+o(k^{-L_0})\) by taking \(P\) large. In
particular the line waits at its switch. Positive growth leaves at most
\(C_{L_0}H\) time before hit or the endpoint. Call switches in the first
interval early and the others late.

\textbf{Lemma 8.} Take a base assigned to \(i\) by \(s_i\) and an
impulse \(-T_{Y(v)} e_j\) at \(s_j\le v<s_i\), \(j\ne i\). Measure the
response at \(s_i\) divided by \(|Y(s_i)|\). For an early target it is
bounded by \[
 C\sqrt{B(s_j)/B(s_i)} .
 \tag{K.39}
\] For two late switches in the large range it is bounded by \(D^C\).
For two late switches in the intermediate range of (II) it is bounded by
\[
 C\sqrt{(1+H)B(s_j)/B(s_i)}
 \tag{K.40}
\] on bases whose own cap occurred by \(s_i-8\Delta_t\). All other bases
in this last case together have mass at switch at most \(Ce^{-.8D}\)
with probability \(1-o(1)\). The constants in the impulse bounds can be
taken independent of fixed sufficiently large \(L_0\) eventually.

\textbf{Proof.} Freeze all times, cuts and prescribed masses. We detail
the weighted calculation corresponding to Appendix F (F.50) to (F.52).
Use \(M=B\) for (K.39), \(M=L_q\) along the given row for (K.40),
including its early history. In either calculation \[
 M(t)\lesssim M(v)\ (v\le t),\quad D\int dt/M\lesssim1,\quad
 M\lesssim(1+H)B,\qquad D(1+H)^2/\inf M=o(1).
 \tag{K.41}
\] For (K.39) use Appendix H (H.39),(H.59) or Appendix I (I.16),(I.17),
so \(L_q\asymp B\) and \(B\gtrsim N\) or \(N_s\). In the large range of
(I) the last ratio is \(O(H^{.9}/D^2)\). For (K.40) use Appendix H
(H.21), (K.20) and \(H\le(\log D)^{40}\). Integrating the arbitrary
subset bound of Appendix H Lemma 8(b) over the layers of \(b_i\) gives
\(L_q\le C((1+H)B+D)\), sufficient by the lower bound on \(B\).

Before this base\textquotesingle s own cap on \(i\) write \(\xi=u_i^2\),
\(P_i=3/y_i^2\) in (K.17). Then \[
 Z^2\asymp M,\quad |n_p|\lesssim\sqrt{D b_p}\ (p\ne i,\ p\le k),\quad
 b_i\asymp1,\quad |y_i|\gtrsim\sqrt D .
 \tag{K.42}
\] Indeed \(i\) must be the unique leader. Use the excursion lower
estimate and (K.30) for the transverse sum, then divide by \(1-\xi\)
bounded below by the cap gap. The complement costs \(O(kn_o+Dc_o)\) up
to negligible error by the norm cut and (K.18). This is \(O(B)\) before
the early cap exclusion time \(c k/D\) by Appendix H Lemma 11, and
\(O(D)\) later by Appendix H (H.21). The same estimates hold up to the
physical cap time for the unforced prescribed test of Lemma 7. Its log
\(Z\) changes negligibly by integration of the scalar equation for
\(Z'/Z\) just before (K.18) using the direction error and the Lipschitz
bound for the ambient first derivatives on the sphere from the arcsine
formula. Allow half the fixed gap in this comparison.

We record the regularity needed to differentiate. Let \(W_s=B\) except
on the large extension in (I), where \(W_s=W_e\). On retained labels
Appendix H (H.40) or Appendix I (I.25) and the density lower bound give
\(\int w_p^2 w_j^2\,d\nu\lesssim1/W_s\) by Gaussian fourth moments,
including complement indices. Smooth \(J_4\) only in \(V\) outside
\([-1/2,1/2]\), with an even extension of bounded derivatives through
order four. The discrepancy in spherical value, gradient and Hessian is
\(\le Ck e^{-c/Q_b}\), where \(Q_b\) bounds retained direction squares,
by the sign tail of Appendix H (H.13) and bounded projected kernel
derivatives of Appendix A (A.4). Here \(1/Q_b\gg H\) by Appendix H Lemma
10 or Appendix I (I.24),(I.25). Thus the error beats every required
power of \(k\). For the smooth quotient \(A_p=V_p/u_p\) pairing sign
\(p\) gives an integral of \[
 \frac{w_p^2}{2}\int_{-1}^1 J_{4,\rm sm}''\left(\sum_{j\ne p}u_jw_j+t u_pw_p\right)\,dt .
 \tag{K.43}
\] Reflection makes the first derivative in \(u_j\) vanish at zero, and
the second is bounded by \(Cw_p^2w_j^2\) before integration over
magnitudes, also for \(j=p\). Hence
\(|A_p|+|\partial_{u_j^2}A_p|\lesssim1/W_s\), using the small argument
second derivative and sign averaging for the value as in Appendix H
(H.13). The matrix beyond the diagonal in the ambient Hessian has
entries bounded by \(C|u_pu_j|/W_s\), so its norm costs \(C/W_s\)
without a dimension factor. This proves a two-sided row Hessian bound
\(C/W_s\) for the contribution of the original \(V\) by the radial block
formula. In the impulse calculation smooth only the test field, keeping
moment paths fixed. The velocity and derivative errors in radius units
are negligible by the spherical estimates. Lemma 7\textquotesingle s
comparison and (K.38), using the original Hessian for changes of
direction, therefore change the response by a negligible coefficient
times the impulse. The lift scale has the same log comparison as above.

On this test \(Y_1=y_i^2\exp(C\int_0^t dt/B)\) has \(Y_1'\ge c\xi Y_1\)
by (K.18), with favourable jumps. For \(w\le t\),
\(\xi(w)\lesssim Y_1(w)/M(t)\) by (K.41),(K.42). Thus
\(\int^t \xi^2\lesssim Y_1(t)/M(t)\lesssim1\). We also have
\(\int\xi\lesssim1+H\) by the log estimate in Lemma 7.

Use dots for derivatives in impulse amplitude on the unforced test with
smoothed \(V\). In (K.18) for this test there is no additive error and
the moment rates are fixed. The impulse changes the direction by
\(-e_j+u_j u\) and the physical log length by \(-2u_j\). Choose the
initial variation of the auxiliary scale to be \(\dot Z/Z=-u_j\) at
\(v\). Then \(\dot n=-Z(v)e_j\) gives the required direction change and
\(\dot P_i=0\) since \(j\ne i\). The initial variation of
\(\log(\sqrt r/Z)\) is \(-u_j\). The unprojected equation is
\(n_p'=[d_p^*+(a_p-p_p)G_4(u_p)-A_p]n_p\), with no teacher term off
span. All coefficients are differentiable on the tested angular region
with bounded derivatives for fixed dimension. The variational equations
follow by subtraction of integral equations and
Gronwall\textquotesingle s inequality on each piece. Put
\(L_\perp=\sum_{p\ne i}|n_p\dot n_p|\) including the complement. Then \[
\begin{aligned}
 (|\dot P_i|)'&\le C(F+1/B)|\dot P_i|+C L_\perp/M^2,\\
 L_\perp(t)&\le C\sqrt{M(v)D}\,b_j(t)/\sqrt{b_j(v)}
 +CM(t)D\int_v^t (L_\perp/M^2+\xi^2|\dot P_i|)\,dw .
\end{aligned}\tag{K.44}
\] To see the first bound, \(n_i^2=3b_i/P_i\) gives \[
 \sum_p|\dot{(u_p^2)}|+|\dot Z/Z|\lesssim L_\perp/M+M\xi^2|\dot P_i|.
 \tag{K.45}
\] The main term of \(P_i'\) is
\(-6 b_i(a_i-p_i)(1-\xi)G_4(\sqrt\xi)/(\xi\sum_{p\ne i} n_p^2)\). Its
derivative in \(P_i\) at fixed transverse norm is nonpositive. Indeed
the coefficients \(\binom{2r}{r}4^{-r}/(2r+1)\) for powers
\(\xi^{r-1}\), \(r\ge1\), of \(G_4(\sqrt\xi)/\xi\) decrease, so
multiplication by \(1-\xi\) gives a decreasing function, and \(\xi\)
decreases with \(P_i\). The derivative in transverse squared norm costs
\(C/M^2\). The remaining term \(2P_i(A_i+f_i)\) uses (K.45) times
\(CP_i/B\), with \(P_i\lesssim1/D\), \(P_i\xi\lesssim1/M\) and
\(M/B\lesssim1+H\lesssim D\). At a cut \(\dot P_i\) is multiplied by
\(b_i^+/b_i^-\le1\).

For a transverse teacher the derivative of \(G_4\) as a function of its
squared argument is bounded there. The diagonal variation of the
numerator adds a homogeneous rate \(O(D/M)\), of bounded integral. All
remaining log rate variations are at most \[
 C(D/M+1/B)(L_\perp/M+M\xi^2|\dot P_i|)
 \le CD(L_\perp/M^2+\xi^2|\dot P_i|).
 \tag{K.46}
\] The complement uses only \(A_p\). Integrating the scalar equation
bounds the inhomogeneous contribution by the current \(C|n_p(t)|\) times
the integral of (K.46), also at zeros by the linear equation. The
homogeneous impulse in coordinate \(j\) propagates by at most
\(C\sqrt{b_j(t)/b_j(v)}\) by (K.14),(K.18) and the bounded cumulative
log losses. Multiply by \(|n_j(t)|\) and sum the other terms using
(K.42). This proves (K.44).

For \(I(t)=\int_v^t L_\perp/M^2\), (K.44) gives \(|\dot P_i|\le CI\) and
\(\int_v^t\xi^2 I\le CI(t)\). Gronwall in \(D\,dt/M\) yields \[
 I(t)\lesssim\sqrt{M(v)D}\int_v^t\frac{b_j(w)}{\sqrt{b_j(v)}M(w)^2}\,dw
 \lesssim\sqrt{M(v)}M(t)^{-3/2}.
 \tag{K.47}
\] Before hit the cost relative to the last bound is at most
\(C_{L_0}H\sqrt{D/M(t)}=o(1)\) and \(b_j(v)\asymp1\) if this portion
occurs. After hit \(b_j(w)\lesssim\min(b_j(v),(1+w-\sigma_j)^{-1})\).
Splitting at age \(1/b_j(v)\) bounds the square integral by \(Cb_j(v)\).
Also \(\int M^{-4}\lesssim1/(D M(t)^3)\) by (K.41). Cauchy-Schwarz
proves (K.47).

The leader log variation costs \(CM(t)\xi(t)I(t)\), the transverse norm
variation divided by \(Z\) at most \(C(\sqrt{M(v)/M(t)}+DI(t))\) by the
scalar integration. In (K.18) the derivative of \(2J_4(u)-uJ_4'(u)\) in
\(u^2\) is \(O(u^2)\) below the fixed cap gap. The varied log ratio rate
thus costs \[
 C(\xi+D/M)(L_\perp/M+M\xi^2 I).
 \tag{K.48}
\] For \(\int\xi L_\perp/M\) the direct part in (K.44) costs at most
\(C\sqrt{M(v)D(1+C_{L_0}H)}/M(t)\) by the square integrals. The rest
costs \(CDI(t)(1+H)\). The term with \(DL_\perp/M^2\) integrates to
\(DI(t)\). For the other terms apply (K.47) at each integration point
and \(\int\xi^2\lesssim1\). By (K.41) these bounds, (K.45) and the
initial log variation together cost \(C\sqrt{M(v)/M(t)}\), with the
factors depending on \(L_0\) absorbed eventually. From cap to switch use
(K.35), also for impulses occurring there. Forward comparison proves
(K.39).

For (K.40) let \(t_c\) be the base row\textquotesingle s cap time. If
\(t_c\le s\) use \(L_q(t_c)\asymp B(t_c)\). Otherwise for
\(t_c+8\Delta_t\le s_i\) use (K.21),(K.20) and forward comparison to
obtain \(B(s_i)\lesssim L_q(t_c)\). Since \(M(v)\lesssim(1+H)B(s_j)\)
this proves (K.40). The ignored late caps all require leaders. In the
intermediate range \(H=o(D)\), so by Markov\textquotesingle s inequality
at most \(m e^{-.9D}\) draws have a leader with probability \(1-o(1)\).
The mass per copy at cap is at most \(k^C/m\) by (K.18),(K.30),(K.42)
and the integrated leader bound. The next \(8\Delta_t=o(D)\) time costs
\(o(D)\) in log mass by (K.11). This proves the exceptional mass
assertion.

Finally on a large late interval before cap the transverse squared norm
is polynomial in \(D\) by Appendix H (H.59) or Appendix I (I.16) at
crossing, forward comparison, (K.30) and the complement bound. The fixed
gap gives the same upper bound for \(Z^2\) and the lower bound comes
from Appendix H (H.63a) or (K.20). The waiting leader lift therefore has
log range \(O(1+\log D)\) and its direction square integrates to that
order. In (K.32) use (K.23) for the quadratic upper cost and (K.18) with
these endpoint bounds to pay for radius division. The total log cost is
\(O(1+\log D)\) until cap and bounded afterwards. This proves the large
late assertion. \(\square\)

\subsection{Separation of the odd output}

We use the decomposition of Appendix F (F.53) to (F.56) with the
weighted pole rates and the coefficient metric of Lemma 2. In this
section \(X\) denotes a response state.

\textbf{Lemma 9 (response equation).} Put \(U_i=\int_0^{u_f}|\Omega_i|\)
where \(\Omega_i=e_i^T\Omega\). There are scalar sources
\(f_i^{\rm sw}\), zero before \(s_i\) and identically zero for missing
switches, and a response in a fixed Hilbert space satisfying \[
 X'=\mathcal A X-\mathcal V\Omega,\qquad X(0)=0,\qquad
 \mu^2\Omega=\mathcal V^*X+\sum_i f_i^{\rm sw}e_i+r_0 .
 \tag{K.49}
\] For each switched line there is an initial radial average
\(c_i^{\rm sw}\) with \[
 \sup|f_i^{\rm sw}|+{\rm TV}\,f_i^{\rm sw}\le C J_i,\qquad
 J_i=|c_i^{\rm sw}|+U_i,\qquad
 \sup|r_0|\le k^{C(L_0)}E+k^{-N_r}U_0 .
 \tag{K.50}
\] The vector \(r_0\) collects the errors of the representation. Here
\(N_r\) can be prescribed before \(L_0\) and the precision choices. For
fixed realized coefficients the output response to each coordinate
source is supported on that coordinate. The response \(\Omega^{(0)}\) to
\(r_0\) alone satisfies
\(\sup|\Omega^{(0)}|+\int|\Omega^{(0)}|\le k^C\sup|r_0|\) with exponent
independent of \(L_0\).

\textbf{Proof.} At \(s_i\) take each pair once if a member is assigned
to \(i\) by then. Choose such a member for \(Y\) over its entire past.
By Lemma 7 and the continuing chord test two assigned members cannot
belong to distinct lines. One may still be unassigned. Both leave the
sampled background together, since cuts depend only on the common draw.
Charge an unassigned partner by the current unassigned budget or the
entire pair to the assigned member within a fixed factor. Before switch
the omitted mass assigned to unswitched lines totals at most
\(k^{1-L_0}\). At switch the group mass is comparable to \(k^{-L_0}\) by
the injection and omission bounds. Subsequent assignments on that line
from outside the group cost at most \(k^{C(L_0)}e^{-10A_{\min}}\) in
mass at any time. Indeed the pre-hit duration is at most \(C_{L_0}H\)
and after hit the absolute pole log integral is \(O(1+H)\) by Appendix H
(H.21),(H.22) and (H.14). These estimates also cover truncated
histories. A pair\textquotesingle s odd output is bounded by its mass
times \(Ck^C E_1\). Changing the base used for its expansion costs
\(O(|x_{\rm pair}|^2)\).

At switch put each base on its signed pole at its current length and
evolve with exact prescribed pole log length rate \(l-Z_i-2V(e_i)\). Let
\(\tilde p_i\) be the sum of these squared lengths, zero before switch.
The assigned log discrepancy is bounded by \(k^C e^{-A/2}\) by the chord
and field tests. Twice the chosen member\textquotesingle s mass differs
from the physical pair total by \(O(k^CE_1)\) relatively. Accounting
also for partners still unassigned and later outside assignments gives
\[
 \sup_{t\ge s_i}|\tilde p_i-p_i|\le k^{C(L_0)}e^{-A_{\min}/2}+k^CE_1,
 \qquad {\rm TV}\,\tilde p_i\lesssim1 .
 \tag{K.51}
\] Indeed the continuous derivative difference costs a constant times
the displayed error plus \(k^C e^{-A_{\min}/2}\), integrable over
\(O(k)\) time. Add the jumps and use (K.23), including the switch atom.

By reflection the pole Hessian is diagonal. Its transverse rate on
coordinate \(p\ne i\) is \[
 d_p^*-(b_0-\delta)(a_i-p_i)+O(F).
 \tag{K.52}
\] The higher axial contribution is \((2J_4(1)-J_4'(1))(a_i-p_i)\) and
the two-sided \(V\) bound follows from (K.43). The positive part is
integrable uniformly by (K.23) and \((p_i-a_i)_+\le(Z_i)_+/g\). Discard
the initial transverse differences in absolute norm. Their summed
squared norm at switches is at most \(k^{C+1-L_0}E_1^2\) by Lemma 7 and
group mass. Their propagation is bounded and the output operator norm is
\(O(\sqrt k)\). Thus this costs \(k^{C-L_0/2}E_1\) with \(C\)
independent of \(L_0\).

The radial homogeneous rate equals the log length rate. Hence in (K.34)
the fixed-coordinate quotient \(\langle e_i,X\rangle/|Y|\) has
derivative \(-2\Omega_i\) at either sign. Its output is twice this
quotient times the base squared length. With \(\ell\) indexing group
members at the switch, define \[
 c_i^{\rm sw}=\frac{\sum_\ell |Y_\ell|\langle e_i,x_{{\rm pair},\ell}\rangle}
                        {\sum_\ell |Y_\ell|^2}\bigg|_{s_i},\qquad
 f_i^{\rm sw}(t)=2\tilde p_i(t)\left(c_i^{\rm sw}-2\int_{s_i}^t\Omega_i\right)
 \quad(t\ge s_i).
 \tag{K.53}
\] The proportions are constant after switch. Equation (K.51) gives the
variation bound in (K.50), with the atom at switch. In estimating the
average for (K.40) one may omit late caps from its numerator at cost
\(k^{C+L_0}e^{-.8D}E_1\) by Lemma 8, retaining the full denominator and
all later forcing.

For the background response sample the operator \[
 {\bf1}_{\{\text{retained at }t\}}\, T_{Y(t)} P_Y(t,v) T_{Y(v)},\qquad v\le t ,
 \tag{K.54}
\] on unscaled continuum labels. Retention at \(t\) implies retention
throughout the impulse interval. Before deletion use the whole response.
After deletion freeze the continuum state, with zero homogeneous block
and coupling. A physical pair subsequently used in (K.53) retains its
entire past through Lemma 7. A transported sampled pair gives exactly
(K.54) divided by \(m\), since \(Y=\sqrt2 z\), \(T\) has degree one and
the propagator has degree zero under constant rescaling.

Here are the additional sampling details for (K.54). Use the cells of
(K.15) with both impulse endpoints and cut sides specified. Restrict
representatives to histories with the bounds of Lemma 7 for the
continuum. On surviving labels the kernel and its endpoint Lipschitz
bounds within pieces are \(k^C\) by (K.32), the norm cuts and Appendix H
(H.40). For two histories in a cell the integrated Hessian discrepancy
is \(M_0^C\Delta_F\). Indeed the individual relative errors and
integrated pole discrepancy have this bound by Appendix H (H.69a) or
Appendix I (I.26a). Integrate the jointly Lipschitz transported Hessian
of Appendix A (A.4) over the common labels, paying for the change in
radial blocks by the rotation angle times mass. Use (K.38), splitting at
the switch and aligning elapsed grids. Unmatched fragments cost
polynomial times their length. The terminal retained set agrees within
the cell, so no interpolation across a jump of the indicator is needed.
Two \(1/4\)-nets of the unit sphere add \(O(d)\) to the logarithm in
(K.15). For fixed representatives and net vectors
Hoeffding\textquotesingle s inequality at \(e^{-D/5}/10\) gives negative
log failure \(\gtrsim e^{.6D}/k^C\). This dominates (K.15) plus \(O(d)\)
for large \(P\). The operator norm is at most twice the net supremum by
approximation on both sides. Interpolation gives precision \(e^{-D/5}\)
simultaneously. Integration against the realized input costs
\(e^{-D/5}U_0\).

The space in (K.49) is the orthogonal sum of vector \(L^2\) on the
original Gaussian label law, one \(e_i^\perp\) for each line and a
Euclidean coefficient space. The blocks of \(\mathcal A\) are \(H_Y\) on
retained labels, (K.52) with its exact Hessian on switched transverse
spaces, and zero on the coefficient. Those of \(\mathcal V\) are
\(T_Y\), \(\sqrt{\tilde p_i}(I-e_i e_i^T)\) and \(2I/\sqrt{a_*}\).
Inactive blocks are zero. The group transverse equations combine with
these factors because lengths have fixed proportions and the forced
solution per initial length is common. The coefficient state starts at
zero, so the offset at reset and integrated direct coefficient error
enter \(r_0\) with fixed factors.

Define \(r_0\) by the algebraic equation at each time, using both limits
at changes of representation. By (K.36) to (K.38), (K.51) and the
omissions, \[
 \sup |r_0|\le k^{C(L_0)}E+
 \left[k^{C+1-L_0}+k^{C-L_0/2}
 +k^{C(L_0)}(e^{-cA_{\min}}+e^{-D/5}+E_1)\right]U_0 .
 \tag{K.55}
\] In detail, replace switched coefficients against the actual
difference. Relative errors after integration cost
\(k^C[E+(e^{-cA_{\min}}+E_1)E_1]\) before radius conversions. Radial
propagation cancels in relative units. For transverse propagation
conversion between pole radii costs \(k^{C(L_0)}\) by the switch to hit
duration and the post-hit log integral. Such conversions apply only to
direct and replacement errors. The pre-switch omission and discarded
transverse data used no such conversion. Summing uses total mass
\(O(k)\) and \(E_1^2=E_1 E+E_1 U_0\). This gives (K.55) and hence (K.50)
by choosing \(L_0\) after \(N_r\), then the precisions. No variation of
\(r_0\) is required.

Fix all realized coefficients and sources. Substituting the output
equation gives a bounded linear integral equation with unique absolutely
continuous state by iteration. Each coordinate reflection \(R_e\) acts
on label states by \(X(q)\mapsto R_e X(R_e q)\) and on finite blocks by
\(R_e\). All cuts are invariant. The homogeneous operator commutes with
these actions and the coupling intertwines them. Uniqueness forces the
response to \(f_i^{\rm sw}e_i\) to have output only on coordinate \(i\).
This uses no permutation of teachers. On retained labels the positive
upper bound for \(\mathcal A\) is \(D_++CF\) by the small squares, and
on poles add \(C\max(Z_j)_+\) by (K.52). The integral is bounded by
(K.23) and Appendix H (H.22). For residual input alone drop the
nonpositive feedback \(-\mathcal V\mathcal V^*/\mu^2\) in the state
energy and use \(\|\mathcal V\|\lesssim\sqrt k\), duration \(O(k)\).
This gives the last bound of the lemma. \(\square\)

\subsection{Damping and summation}

\textbf{Lemma 10 (gain at one line).} With the sources and coefficients
of Lemma 9 fixed, the output \(\Omega^{(i)}\) due to \(f_i^{\rm sw}e_i\)
alone satisfies \[
 \int_0^{u_f}|\Omega_i^{(i)}|\le C(1+H)J_i/k .
 \tag{K.56}
\] The constant is independent of fixed sufficiently large \(L_0\)
eventually.

\textbf{Proof.} We prove the weighted form of Appendix F (F.57) to
(F.59). Work from \(s_i\) including its initial atom. Put
\(v=\mathcal V e_i\), \(a=\|v\|^2\). Since \((I+uu^T)^2=I+3uu^T\), \[
 a=4/a_*+B+kn_o+3b_i+\sum_{j\ne i}\tilde p_j
   =\sum_j a_j+O(1)\asymp k .
 \tag{K.57}
\] Use (K.10),(K.51) and the unswitched mass bound. Let \(Q\) be
diagonal with entries \((-d_p^*)_+\) on retained background coordinates
\(p\), the same with \((b_0-\delta)(a_j-p_j)_+\) added on switched
transverse pole \(j\), and zero on unused blocks and the coefficient.
Then \[
 \mathcal A=-Q+\mathcal A_1,\qquad
 \int\|\mathcal A_1\|\lesssim1,\qquad
 \int\|Q^{1/2}v\|^2\lesssim k(1+H).
 \tag{K.58}
\] The remainder uses (K.23), the retained small squares, (K.43),(K.52)
and \(\int\max_j(p_j-a_j)_+\lesssim1\). For the last integral the
principal direction costs \(Ck\int|d_i^*|\). The background term
\(|Y|uu^Te_i\) costs \(C\int b_i\lesssim k\) by bounded rates and
duration. Additional pole terms cost
\(C\sum_j\int_{s_j}^{u_f}\tilde p_j|a_j-p_j|\) over observed switches.
Apply (K.51), the bounded waiting integral up to hit or endpoint, and
Appendix H (H.22) after hit.

We next show \[
 {\rm TV}\,a\lesssim k,\qquad dv=d\mathfrak m+w\,dt,\qquad
 \|d\mathfrak m\|_{\rm TV}\lesssim\sqrt k,\qquad
 \int\|Q^{-1/2}w\|^2\lesssim k(1+H) .
 \tag{K.59}
\] The inverse is used only on the range. For \(a\) use
(K.57),(K.23),(K.51) and bounded positive variation of \(n_o\) by (K.14)
and \(\int(l_++F)\lesssim1\), with only downward cuts. Switch jumps of
\(v\) cost \(O(k^{1-L_0/2})\). Deletions cost at most twice the sum of
square roots of deleted continuum masses. This is negligible by the
separate score cost \(O(k e^{-.8s_c})\) and Cauchy-Schwarz with the
\(1+k^8\) grid cuts and their total budget in (II).

The log derivative of \(\sqrt{\tilde p_j}\) after switch is
\(l-Z_j-2V(e_j)\). Its negative part costs \(O(\sqrt k)\) in combined
variation by (K.23) and the \(V\) bound. For \(j\ne i\) put in \(w\) on
coordinate \(i\) of that pole the term \[
 \sqrt{\tilde p_j}\min\{(l-Z_j)_+,g(a_j-p_j)_+\}.
 \tag{K.60}
\] Since \(l-Z_j=l-b_j+g(a_j-p_j)\) the rest costs \(O(\sqrt k)\) by
\(\int(l_++F)\lesssim1\). The inverse square cost of (K.60) is at most
\(C\tilde p_j(a_j-p_j)_+\) since \(b_0>\delta\). This was integrated in
(K.58).

For the retained background part \(Y_i u\) the derivative in label norm
costs \(C\sqrt{b_i}\) by Appendix H (H.12),(H.40) and bounded angular
speed. Before hit from \(s_i\) this integrates to
\(O_{L_0}(H)=o(\sqrt k)\) and subsequently to \(O(\sqrt k)\) by the
square root of the age bound Appendix H (H.21). For \(|Y|e_i\) the
derivative norm is at most \[
 C\sqrt k F+C W_s^{-1/2}
 \left(\sum_j b_j|d_j^*|+kn_o|l-c_o|\right).
 \tag{K.61}
\] Indeed differentiate the norm, use the lower squared density
\(c W_s\) and \(\|Y_j^2\|_{L^2}\lesssim b_j\) from Appendix H (H.40) and
Gaussian fourth moments, likewise off span. Between cuts the teacher sum
is \(\le-B'/2+CB(D_++F)\) by (K.14). With \(W_s=B\) the integral costs
\(O(\sqrt k)\) because downward jumps reduce the continuous drop
available for \(\sqrt B\). The complement uses the same calculation with
\(\sqrt{kn_o}\) since \(kn_o\lesssim B\) before the early cap exclusion
time and \(kn_o\lesssim D\) subsequently on these intervals, where
\(B\gtrsim D^2\). On the large extension in (I) the constant denominator
\(\sqrt{W_e}\) and \(B\lesssim N\) give cost
\(O((N+D)/\sqrt{W_e})=o(\sqrt k)\) since \(k\) exceeds every fixed power
of \(D\). This proves (K.59).

Write \(f=f_i^{\rm sw}\), \(X\) for the single-source state and
\(y=X+vf/a\). By diagonality \(\mu^2\Omega_i^{(i)}=\langle v,y\rangle\).
Its state equation is \[
 dy=(\mathcal A-vv^*/\mu^2)y\,dt+d(vf/a)-\mathcal A vf\,dt/a .
 \tag{K.62}
\] By (K.50),(K.57),(K.59) we have
\(\operatorname{TV}(1/a)\lesssim1/k\). The forcing in (K.62) is a
measure of variation \(O(J_i/\sqrt k)\) plus \(Q^{1/2}g_1\,dt\), where
\(g_1=(Q^{-1/2}w+Q^{1/2}v)f/a\) and
\(\int\|g_1\|^2\lesssim J_i^2(1+H)/k\). This follows by the product
rule, charging jumps of the product by suprema times variations, and
using (K.58) for \(\mathcal A_1\). Pair with \(2y\), drop the negative
feedback and absorb half the \(Q\) dissipation by
Young\textquotesingle s inequality. Each squared norm jump costs at most
twice the supremum norm times the jump size, including the initial
shift. An integrating factor for \(2\|\mathcal A_1\|\) thus bounds the
supremum square plus integrated dissipation by
\(C\sup\|y\|J_i/\sqrt k+C J_i^2(1+H)/k\). Absorb the first term and
subtract the shift using (K.58) to obtain \[
 \sup\|X\|^2+\int\|Q^{1/2}X\|^2\lesssim J_i^2(1+H)/k .
 \tag{K.63}
\] Differentiate \(\langle v,X\rangle+f\). The state is continuous. The
damping is \(-a\Omega_i^{(i)}\,dt\) and the remaining variation is at
most \[
 C(J_i+\sqrt k\sup\|X\|)+
 (\|Q^{-1/2}w\|_{L^2}+\|Q^{1/2}v\|_{L^2})\|Q^{1/2}X\|_{L^2}
 \lesssim(1+H)J_i .
 \tag{K.64}
\] Integrate the absolute value inequality starting at zero before the
source atom. Since \(a\gtrsim k\), this proves (K.56). \(\square\)

\textbf{Lemma 11 (sum and final interval).} The provisional odd stop
cannot occur for sufficiently accurate inputs. At the end of Lemma 4
both models have original loss \(o(1)\).

\textbf{Proof.} Freeze all functions on the current response prefix. A
source at \(s_j\) gives no response earlier and no impulse to a
continuous state at \(s_j\). Hence in computing \(c_i^{\rm sw}\) only
strictly earlier sources enter in addition to the residual response and
Lemma 7\textquotesingle s error. No ordering of ties is needed. By
Lemmas 9 and 10 \[
 U_i\le k^C\sup|r_0|+C(1+H)J_i/k .
 \tag{K.65}
\] Absorb the self term in \(J_i\). For a fixed precision \(N'\) use
Lemma 7 with additional powers to spare and put \[
 D_0=E+\sup|r_0|+k^{-N'}U_0,\qquad Z_i^{\rm sw}=\sqrt{B(s_i)}J_i .
 \tag{K.66}
\] For early switches, integrating each impulse in (K.39) against (K.56)
and averaging with the fixed proportions of (K.53) gives \[
 Z_i^{\rm sw}\le k^C D_0+\frac{C(1+H)}k\sum_{s_j<s_i}Z_j^{\rm sw}.
 \tag{K.67}
\] Here residual impulses use (K.32), and \(\sqrt{B(s_i)}\) cancels the
target denominator. Iterating over at most \(k\) switches costs at most
\(\exp(C(1+H))=k^{O(1)}\). All powers in this estimate are independent
of \(L_0\).

For late targets charge earlier first-interval sources once using (K.32)
and (K.67). In the large range at most \(O(N)\) or \(O(D^{50})\) late
switches remain since every unswitched line waits at crossing. By Lemma
8 the coefficient on the maximum late \(J_i\) from all late sources is
at most \(D^C(1+H)/k=o(1)\) including their count. In the intermediate
range only (II) has late switches. Use (K.40) and the full denominator
in (K.53), charging the exceptional numerator within \(k^C D_0\) by its
exponential mass and \(H=o(D)\). The coefficient on the maximum late
\(Z_i^{\rm sw}\) is at most \[
 C(1+H)^{3/2}D^{2.96}/k=o(1)
 \tag{K.68}
\] by \(H\le(\log D)^{40}\) and (K.1). Thus all observed
\(J_i\le k^C D_0\). By the triangle inequality, (K.56) and the residual
bound, \(U_0\le k^{C_3}D_0\) for \(C_3\) independent of \(L_0,N',N_r\).
Choose \(N',N_r>C_3+5\), then \(L_0\) to absorb the first two small
coefficients in (K.55), then the exponential and direct precisions.
Substitution of (K.50) in (K.66) and absorption give \[
 U_0+\sup|\Omega|+\max_{\rm pairs}\sup |x_{\rm pair}|/|Y|\le k^{C(L_0)}E .
 \tag{K.69}
\] Indeed Lemma 7 gives the pair bound, and (K.5) with the integrated
coefficient equation and mass \(O(k)\) gives the supremum. All losses
depending on radius conversions in (K.55) multiply \(E\) or coefficients
still adjustable after \(L_0\).

The bound in (K.69) retains the input accuracy because all errors from
sampling or replacing the even field multiply the odd input or the pair
discrepancy. The even allowance alone need not be smaller than
\(d^{-J}\).

At \(u_f\) compare the physical trajectory with its image under negation
and interchange of partners and negation of the coefficient offset. This
is an isometry preserving (K.6), so the image satisfies the same
gradient equation with isometrically transformed direct errors. The
distance and maximum relative error are \(\le k^{C(L_0)}E\) by (K.69).
During the remaining \(O(D)\) learning time the absolute reference
potential and global upper negative row Hessian are bounded by a
constant. Use (K.11), Appendix H (H.16), the teacher block calculation
of Lemma 7 and covariance Cauchy-Schwarz for \(V\) and its gradient,
dropping the nonpositive projected Hessian of \(-V\). By (K.9) the
actual field adds \(O(e^{-2A}+\sqrt k e^{-A}+|\Omega|)\). Thus (K.8)
costs \(e^{O(D)}\) times a polynomial in \(d\). During autonomous
evolution the reference integral is \(O(1+H)\) by Lemma 4, and with
\(\xi=C(\sqrt k e^{-A}+e^{-D/5})\) the added integral is bounded by \[
 C k^{100}(\xi+\sqrt{k\xi}+d^{-H_{\rm stop}})=o(1).
 \tag{K.70}
\] The cost of (K.8) is again polynomial. By (K.5) the odd vector is at
most \(C(1+\sqrt k)\) times the symmetry distance, since the reflected
output changes sign. Choosing \(J\) and then \(H_{\rm err}\) large
excludes the proposed contact strictly. This reasoning applies even if
the prefix ends before any switch or within the removed strip, since
Lemma 4 held through that endpoint under the provisional bound. For
absolute values Lemma 4 applies directly. Equation (K.6) and the final
bound of Lemma 4 give the assertion. \(\square\)

\subsection{Accuracy and training observations}

Return to original units throughout this section, with \(X\) again
denoting a Gaussian observation.

\textbf{Lemma 12 (last unit).} For fixed \(q_{\rm acc}>0\) take \[
 T>\max\{101,1+3(1+q_{\rm acc})/2\},\qquad
 2H_{\rm err}>T+5,\qquad H_{\rm err}>2+3(1+q_{\rm acc})/4 ,
 \tag{K.71}
\] in addition to the entry precisions. Then conclusion (b) holds.

\textbf{Proof.} The theorem of Appendix G with
\(\kappa=\max(1,c_+,1/c_-)\) gives constants \(c,c'>0\) such that
\(\|\nabla L\|\ge c' k^{-3/4}L^{3/4}\) for \(L\le c\) in either model,
weakening the absolute exponent \(1/4\). The ReLU coefficient is trained
as required. By Lemma 11 entry below \(c/2\) occurs within
\(O(\log d+k^{100})\) including the bounded unit changes. Put
\(a=d^{-q_{\rm acc}}/2\). On \(a\le L\le c\), (K.7),(K.71) give \[
 |\mathfrak e|\le d^{-H_{\rm err}}\sqrt{S_{\rm real}+1}
 \le\tfrac12 c'd^{-3/4}a^{3/4},\qquad
 L'\le-\tfrac12\|\nabla L\|^2\le-c_1 d^{-3(1+q_{\rm acc})/2}.
 \tag{K.72}
\] Pair directly with the gradient for this inequality. If needed the
lower level is reached in \(O(d^{3(1+q_{\rm acc})/2})\). Integrating
from the left endpoint of any proposed upward excursion above \(a\), up
to first contact with \(c\) or any earlier point, excludes the
excursion. More than one unit remains by (K.71). \(\square\)

\textbf{Lemma 13 (empirical flows).} For every finite sample both
empirical inclusions admit global solutions.

\textbf{Proof.} Ignore zero observations. On open cells of the finite
arrangement of preactivation hyperplanes the gradient extends
continuously to each closure, since the row derivative tends to zero at
a zero row. At a differentiability point on a face all incident limits
equal the gradient by testing directions in open cones entering the
cells. Thus the smaller inclusion has the convex hull of finitely many
incident values, is locally bounded and upper semicontinuous, and has
nonempty compact convex values. The same holds for the larger by closed
slope graphs, bounded slopes, affinity in slopes and the zero row bound.
It contains the smaller by limits and convexity.

On a ball of bounded speeds, Euler polygons for either inclusion have a
uniformly convergent subsequence on a common short interval. Near each
limit point all velocities lie in the convex closed enlargement of the
velocity set there by any prescribed positive ball, by upper
semicontinuity. Passing to difference quotients on short intervals and
differentiating the Lipschitz limit proves the inclusion almost
everywhere. Along a solution each scalar preactivation has derivative
zero almost everywhere on its zero set. Thus the derivative of the
empirical loss equals the pairing with every admissible gradient almost
everywhere, including at a whole zero row. Consequently
\(L_n'=-\|\dot\Theta\|^2\). Path length through time \(t\) is at most
\(\sqrt{tL_n(0)}\), giving a limit at any finite terminal time and
permitting continuation. \(\square\)

\textbf{Lemma 14 (all sample sizes and steps).} For a sufficiently large
fixed \(C_{\rm emp}\) conclusion (c) holds on the intersection of the
preceding initialization event with an event on the observations of
probability \(1-o(1)\).

\textbf{Proof.} Fix \(K_s>H_{\rm err}+10\) and
\(n_0=\lceil d^{2K_s+16}\rceil\). For unit \(a,v,w\) test \[
 F(a^TX)(w^TX)s(v^TX),
 \quad F(t)\in\{|t|,t_+,t\},\qquad
 s\in\{\operatorname{sign},{\bf1}_{(0,\infty)},1\},
 \tag{K.73}
\] where each function is chosen for the whole test and slopes at zero
may vary by observation as in (K.2). We claim uniform error
\(\le d^{-K_s}\) for all \(n\ge n_0\).

Truncate at \(|X|\le d\). For \(U=|X|^2{\bf1}_{|X|>d}\) the chi-square
exponential moment gives \(\mathbb E U+\mathbb E U^2\le e^{-c d^2}\).
For the centred sums through \(2^{j+1}n_0\) use the maximal second
moment inequality at threshold \(2^jn_0d^{-K_s-4}\). It follows by
stopping at the first crossing of either sign and bounding the expected
terminal square below by the stopped square on the crossing event, using
independence of subsequent increments. Summing over \(j\ge0\) costs at
most \(4d^{2K_s+8}\mathbb E U^2/n_0\) in failure probability.

Take sphere nets of mesh \(\eta_s=d^{-2K_s-12}\) and size at most
\((1+2/\eta_s)^d\) by packing. Use fixed slopes at zero on the nets.
Replacement on the truncated ball costs \(C\eta_s d^2\) plus \(2d^2\)
times the indicator of \(|v_{\rm net}^TX|\le d\eta_s\), covering all
kink choices. The band probability is \(O(d\eta_s)\).
Hoeffding\textquotesingle s inequality for products bounded by \(d^2\)
and for band indicators at tolerance \(d^{-K_s-4}\) gives total failure
at most \[
 C(1+2/\eta_s)^{3d}\sum_{n\ge n_0}\exp(-c n d^{-2K_s-12})=o(1).
 \tag{K.74}
\] The initial exponent has order \(d^4\). Empirical and mean
replacements including tails cost \(o(d^{-K_s})\). This proves the claim
without any restriction on how the directions are selected.

Combine linear terms first. The absolute coefficient sum of the residual
in unit features is at most \(S_{\rm real}+2c_+k+|b-b_{\rm in}|\). The
row derivative along unit \(w\) at \(z=|z|u\) is \[
 |z|[(u^Tw)F(u^TX)+(w^TX)s(u^TX)] .
 \tag{K.75}
\] Taking \(v=w=u\) for the second factor in (K.73) includes the radial
feature. The linear derivative uses \(s=1\). Expanding the empirical
gradient therefore gives error at most twice the coefficient sum times
\(d^{-K_s}|z|\) per row, and the same without the row factor for the
coefficient. At zero the row error vanishes. On
\(S_{\rm real}+|b-b_{\rm in}|\le d^M\) for any fixed \(M>0\) the
coefficient sum is \(O(d^M+d)\). With \(K_s>H_{\rm err}+M+6\) and the
corresponding sample threshold the errors are at most
\(d^{-H_{\rm err}-2}\) in relative row and absolute coefficient units,
independently of \(b_*\). For the flows and interpolation take \(M=4\)
with the choice of \(K_s\) above. The empirical flows satisfy (K.4) up
to exit from this region, which (K.7) excludes.

For interpolation write \(g=\nabla L\) in this section only. On this
same region there is a fixed \(p\) such that the full gradient and
empirical speeds, relative row speeds and absolute coefficient speeds
are bounded by \(d^p\) in their respective units. For configurations at
distance \(J_d\), \[
 |g_j-\tilde g_j|\le d^p(|z_j-\tilde z_j|+|\tilde z_j|J_d),\qquad
 |g_b-\tilde g_b|\le d^p J_d .
 \tag{K.76}
\] Indeed the residual is bounded by the coefficient sum times \(|X|\),
its difference by \(C(1+d^2)J_d|X|\) by Cauchy-Schwarz. In the
derivative difference pay \(C|X|\) times row distance plus \(C|X|\)
times the smaller length on sign disagreement. The smaller length times
chord is at most row distance. For nonzero rows the disagreement
probability is angle divided by \(\pi\), independent of \(|X|\), and
angle is at most \(\pi/2\) times chord. Integrating with
\(\mathbb E|X|^2=d\) proves (K.76), also at zero by (K.75). Summing
squares using the mass bound and applying the sampling estimate gives
the speed assertions.

Choose \[
 C_{\rm emp}>\max(2K_s+16,2p+H_{\rm err}+4).
 \tag{K.77}
\] Linearly interpolate each empirical step through the first grid point
at or beyond \(d^T\). Before exit the displacement from the starting
point of a step is at most \(d^{p-C_{\rm emp}}\) in array norm and this
times the starting length for each row. Lengths stay within a factor
two. Evaluating the population gradient at the moving point by (K.76)
adds \(O(d^{2p-C_{\rm emp}})\) in the same units. Together with the
empirical error this gives (K.4) through the horizon, since (K.7) again
excludes exit. The requested grid time satisfies
\(0\le d^T-d^{-C_{\rm emp}}\lfloor d^{C_{\rm emp}+T}\rfloor<d^{-C_{\rm emp}}\).
Lemma 12 covers it and the flow endpoint. All observation tests are
simultaneous and independent of the initialization. This proves Lemma 14
and Theorem 1. \(\square\)

\subsection{Order of constants}

All choices are fixed before taking the dimension large. In the table
\(C_A\) bounds \(A/D\) on all pieces. The powers used in (K.32), (K.56)
and (K.67) are independent of \(L_0\) for each fixed sufficiently large
\(L_0\) eventually.

\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.0800}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2800}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.6400}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Order
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Constants
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Choice
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & Fixed data and moment bounds & Fix \(B_0,c_-,c_+,R\) and any band
constant. Use Appendix H Lemmas 4 and 5, with integral allowance one and
small face tolerance, or Appendix I Lemmas 2 and 3 in (II). Reserve
fractions of the allowance for learning and continuation. \\
2 I & Cuts, clocks, envelopes, \(C_b,A_o\) & Use Appendix H Lemmas 6 to
22 in the order of the constants for Appendix H
(H.30),(H.37),(H.38),(H.45),(H.47),(H.57),(H.65),(H.71a). Choose norm
and subset constants, settling and clock slack, then large envelope
constants and small \(\eta_o\), the cutoff and delay, then small
\(\alpha_o\) with \(12\alpha_o<.4\eta_o\) and the budget slack. \\
2 II & Caps and score margins & Use Appendix I Lemmas 4 to 17. First
take \(\gamma,\mu_1\) as in Lemma 4 above and reserve the savings of
Appendix I (I.70) to (I.72). Choose \(b_{\rm low}\) small for the
leading cost in Appendix I (I.35), then the small score fractions for
Appendix I (I.55),(I.68) and the extended scalar truncation. \\
3 II & Tolerances, old and new scales & Take count slack \(\delta_0\)
smaller than the savings and score fractions. Choose bin slack
\(\delta_1,\epsilon_1,\varepsilon\) for Appendix I (I.33),(I.45),(I.70)
and Lemma 6, then the transverse tolerance, \(\rho_1\) and
\(R_{\rm test}\). Fix old cuts, settling, clocks, envelopes, delay and
\(\alpha_o\) as in Appendix I Lemma 4. Take \(\zeta\) for scale
separation and bin availability, \(c_0\) for Appendix I (I.12), large
envelope constant then small \(\eta\) for Appendix I (I.23). Fix the
time windows of Appendix I Lemmas 13 to 15, continuation constant and
lift cutoff, then small \(\alpha\) for Appendix I
(I.27),(I.35),(I.58),(I.70),(I.72). Take \(K_{\rm end}\) large for
(K.31). \\
4 & Propagation and summation & Fix the polynomial bounds of Lemmas 5 to
11, including \(C_1\) of (K.37) and \(C_3\) after (K.68). Take
\(L_{\rm rel}>C_1+10\) in (K.37), \(N',N_r>C_3+5\) with spare powers in
Lemma 7, then \(L_0\) large enough for both negative multiples in
(K.55). \\
5 & Width \(P\) & Take \(P\) large for all Gaussian unions,
(K.15),(K.54), and the fixed polynomial losses including (K.55),(K.70).
Old large errors multiplying \(d^C\) use \(A_o=\alpha_o D\). In the
intermediate range \(A_o/H\to\infty\). In (II)
\(S_1/H\ge\min(\sqrt H,\zeta P)-1/H\), so \(A_c/H\) can exceed every
required fixed bound. Only fixed small bounds on \(H/D\le1/P\) are
used. \\
6 & \(q_{\rm acc},T,H_{\rm stop},J\) & After fixing \(P\), take \(T\) by
(K.71). Choose \(H_{\rm stop}>30 C_A P+2\) large enough for the relative
and residual stops. Take \(J\) larger than \(H_{\rm stop}\) plus all
polynomial losses through entry, including \(e^{O(D)}=d^{O_P(1)}\) in
Lemma 11. Require also \(d^{-J}\le e^{-D}\) as in Lemma 4. \\
7 & \(H_{\rm err},K_s,p,C_{\rm emp}\) & Take \(H_{\rm err}\) for Lemma
3, \(E\le d^{-J}\) after all fixed unit changes and (K.71). Then take
\(K_s>H_{\rm err}+10\), the speed exponent \(p\) in (K.76) and
\(C_{\rm emp}\) by (K.77). \\
\end{longtable}
\endgroup

\section{Finite samples, \texorpdfstring{$(\log m)^2\le k<(\log m)^{2.99}$}{(log m)\string^2 <= k < (log m)\string^2.99}}\label{app:L}
\textbf{Overview.} We first compare the even output with a symmetric
distribution of rows and masses on the teacher lines. This comparison
tolerates small extra row velocities. For ReLU we must also control the
linear part produced when opposite rows separate. We estimate the
response to each coordinate of this part, allowing a larger bound on a
small set of destination lines. Summing in order of arrival keeps the
loss of precision polynomial. A local gradient inequality then gives the
accuracy on a whole time interval needed for discrete steps.

\subsection{Statement}

\textbf{Theorem 1.} Consider orthonormal teachers and the activations
\(|x|\) and ReLU. Fix \(B_0\ge1\) and \(0<c_-\le c_+<\infty\). For every
sufficiently large fixed \(P\) depending only on these bounds, put \[
 m=\lceil d^P\rceil,\qquad D=\log m,\qquad H=\log k,\qquad D^2\le k<D^{2.99}. \tag{L.1}
\] Logarithms are natural. Put \(R=c_+/c_-\). Take deterministic
orthonormal \(e_1,\ldots,e_k\) in \(\mathbb R^d\), any deterministic
list \(\omega_i\in[c_-,c_+]\), a deterministic
\(d^{-B_0}\le S_0\le B_0d\) and any deterministic \(b_*\in\mathbb R^d\).
Use independent standard Gaussian vectors \(q^1,\ldots,q^m\) and put
\(y_j^0=\sqrt{S_0/(md)}\,q^j\). Write \(v_\pm=\max(\pm v,0)\). The
student \(f\), teacher \(f_*\) and initial rows are \[
\begin{array}{c|c|c}
 f(X)&f_*(X)&\text{initial rows}\\ \hline
 \sum_{j=1}^m|z_j|\,|z_j^TX|&\sum_i\omega_i|e_i^TX|&z_j=y_j^0\\
 b^TX+\sum_{j=1}^{2m}|z_j|(z_j^TX)_+&
 b_*^TX+\sum_i\omega_i(e_i^TX)_+& z_j=-z_{m+j}=y_j^0/\sqrt2\quad(j\le m).
\end{array} \tag{L.2}
\] For ReLU start \(b\) at \(b_{\rm in}=b_*+\sum_i\omega_i e_i/2\).
Train all parameters \(\Theta\) freely in the Euclidean metric. Use
\(L=\mathbb E(f(X)-f_*(X))^2/2\) for standard Gaussian \(X\).
Independently of initialization, draw a sequence of independent copies
of \(X\) with their noiseless teacher outputs. Let \(L_n\) be half the
mean squared error on the first \(n\) observations.

Let \(\mathcal D_n\) consist of the gradients of the empirical formula
allowing separate slopes for each observation and row at zero, in
\([-1,1]\) for absolute values and \([0,1]\) for ReLU. The derivative at
a whole zero row is zero. Population gradient flow means
\(\dot\Theta=-\nabla L\). An empirical flow solves
\(\dot\Theta\in-\mathcal D_n\) almost everywhere and is absolutely
continuous on compact time intervals. We also consider the smaller
velocity set obtained by taking the negative of the closed convex hull
of limiting gradients at differentiability points. A full batch step of
size \(h\) subtracts \(h g_n\) for any \(g_n\in\mathcal D_n\).

\textbf{1.} With probability \(1-o(1)\) both population gradient flows
converge in parameters to exact fits. The absolute loss reaches
\(2^{-584}k^{-110}\) or less within \(O(\log d+k^{100})\) time. The ReLU
loss reaches one quarter of this level at four times the corresponding
absolute time.

\textbf{2.} \textbf{The width exponent \(P\) does not depend on the
accuracy.} For every fixed \(A>0\) there exist fixed
\(T,H_{\rm err},C_{\rm emp}>0\), allowed to depend also on \(P,A\), with
the following properties. On one initialization event of probability
\(1-o(1)\) every absolutely continuous trajectory of either model from
(L.2) on \([0,d^T]\) satisfying almost everywhere \[
 \dot\Theta=-\nabla L+\mathfrak e,\qquad
 |\mathfrak e_j|\le d^{-H_{\rm err}}|z_j|,\qquad
 |\mathfrak e_b|\le d^{-H_{\rm err}}\quad\text{when present} \tag{L.3}
\] has \(L\le d^{-A}\) throughout \([d^T-1,d^T]\). Errors may depend on
the samples and separate the partners.

\textbf{3.} Jointly over initialization and observations, with
probability \(1-o(1)\) simultaneously for both models and every integer
\(n\ge\lceil d^{C_{\rm emp}}\rceil\), all empirical flows from (L.2)
have this population accuracy at \(d^T\), and all full batch runs of
step \(d^{-C_{\rm emp}}\) at index \(\lfloor d^{C_{\rm emp}+T}\rfloor\).
Both inclusions admit global solutions for every finite sample. A
prescribed slope flow is covered whenever it exists.

Failure bounds are uniform over the deterministic data as
\(d\to\infty\). The events may depend on those data. The empirical
conclusions concern finite time and the indicated initialization.

\textbf{Corollary 1.} The same assertions hold for every integer
\(D^2\le k\le d\).

Indeed Appendix K Theorem 1(II) gives the upper interval with this ratio
bound. Take the larger threshold for \(P\) and choose common exponents
satisfying Appendix K (K.71), (K.77) and the bounds below. Both proofs
allow larger \(T\) followed by sufficiently accurate errors and steps.
We prove Theorem 1 on (L.1), where \(H\asymp\log D\) and \(d\) dominates
every fixed power of \(k\).

\subsection{Units and comparison up to reset}

Use Euclidean lengths, Frobenius norms on arrays, operator norms on
linear maps and Gaussian \(L^2\) norms on outputs. Primes denote
derivatives in the normalized time defined below. Constants in
\(\lesssim,\asymp,O(\cdot)\) may depend on the fixed bounds and earlier
choices. A power denoted by \(C\) may increase between occurrences. All
estimates on an elapsed interval apply also to shorter available
intervals, with both limits at jumps. Integrals without limits extend
over the interval under consideration. Differential inequalities for
norms and positive parts hold almost everywhere between jumps. A
deadline excludes continued waiting only if the stated time is
available.

Put \(a_*=\min_i\omega_i\), \(a_i=\omega_i/a_*\in[1,R]\),
\(\mu=\sqrt{2/\pi}\). Until we return to original units write
\(z=z^{\rm orig}/\sqrt{a_*}\), \(r=|z|^2\), \(u=\widehat z=z/|z|\) for a
nonzero row, \(\psi_u=|u^TX|/\mu\). Set \[
 G=\sum r\psi_u-\sum_i a_i\psi_{e_i},\quad
 \beta_b=(b-b_{\rm in})/a_*,\quad \mu^2\Omega=\sum |z|z+2\beta_b,\quad
 T_z=|z|(I+uu^T). \tag{L.4}
\] Zero rows contribute zero and \(T_0=0\). Omit the odd variables for
absolute values. Splitting the positive part gives ReLU residual
\(a_*(\mu G+\mu^2\Omega^TX)/2\). By parity and differentiation as in
Appendix K (K.5), (K.6), \[
\begin{array}{c|cc}
 &L&t\\ \hline
 \text{absolute}&\mu^2 a_*^2\|G\|^2/2&\mu^2a_*t_{\rm orig}\\
 \text{ReLU}&\mu^2a_*^2(\|G\|^2+\mu^2|\Omega|^2)/8&\mu^2a_*t_{\rm orig}/4 .
\end{array} \tag{L.5}
\] In normalized time the even velocity is the negative row gradient of
\(\|G\|^2/2\). Since \(D_z(|z|z)=T_z\), ReLU adds \(-T_z\Omega\) and
\(\beta_b'=-2\Omega/a_*\) up to direct errors. The Euclidean offset is
\(\sqrt{a_*}\beta_b\). The relative row errors in (L.3) acquire factors
\(1/(\mu^2a_*)\) or \(4/(\mu^2a_*)\), and the offset error in
\(\beta_b\) a factor \(4/(\mu^2a_*^2)\). Exact pairs stay opposite with
zero offset by uniqueness and give the absolute rows divided by
\(\sqrt2\) at quarter speed in original time. Part 1 follows directly
from Appendix J Theorem 1, whose (J.1) to (J.3) agree with our data and
models.

\textbf{Lemma 2 (finite runs and reset).} Suppose \(2H_{\rm err}>T+5\).
On an event of probability \(1-o(1)\) every prefix of (L.3) satisfies,
in original units with total squared row length \(S_{\rm real}\), \[
 S_{\rm real}+|b-b_{\rm in}|\lesssim k+\sqrt L=O(d),\qquad
 \dot L\le-\|\nabla L\|^2/2+d^{-2H_{\rm err}}(S_{\rm real}+1)/2. \tag{L.6}
\] At normalized time \(t_b=C_b\log d\) of Appendix J Lemma 6, for any
fixed \(J\) chosen after \(P\), the distance and maximum relative row
error from the exact finite flow are at most \(d^{-J}\) for sufficiently
large \(H_{\rm err}\).

\textbf{Proof.} The residual mean is \(\mu(S_{\rm real}-\sum\omega_i)\)
times one or one half. The odd coefficient has norm at most
\(\sqrt{2L}\). This proves the mass and offset estimate. Pair (L.3) with
the gradient. Initially the mass is \(O(d)\) by Gaussian concentration
and \(L=O(d^2)\). Before a rise of one the possible increase is
\(O(d^{T+1-2H_{\rm err}})=o(1)\). Relative speeds are bounded on finite
intervals by the row derivative bound \(2|z||X|\), so positive lengths
persist. For an even residual \(G\) its potential is
\(u\mapsto\langle G,\psi_u\rangle\). In curvature estimates we take the
Hessian of the negative squared length times the potential, with the
residual fixed.

We use the following rank independent calculation of Appendix K (K.8),
(K.9). For two finite runs let \(J_d\) be the normalized Euclidean
distance, \(\Delta_j\) the row distance divided by base length and
\(\epsilon\) a common bound for normalized direct errors in their
respective units. Put
\(\Phi(u)=\langle G_{\rm base},\psi_u\rangle+u^T\Omega_{\rm base}\),
omitting the last term when appropriate. For a nonnegative upper Hessian
bound \(a\) on \(-|z|^2\Phi(\widehat z)\) along joining segments, \[
\begin{aligned}
 (J_d^2)'/2&\le aJ_d^2+C(\sqrt d J_d^3+J_d^4)+C(1+\sqrt d)\epsilon J_d,\\
 \Delta_j'&\le(a+2|\Phi(\widehat z_j^{\rm base})|+C\epsilon)\Delta_j+
 C(1+\Delta_j)((1+\sqrt d)J_d+\epsilon).
\end{aligned} \tag{L.7}
\] Indeed the product output has components \(\sum r\psi_u\) and
\((\sum |z|z+2\beta_b)/\mu\). The difference minus its differential at
the moving array on the displacement has norm
\(O(d^{1/4}J_d^{3/2}+J_d^2)\) by Appendix J (J.40), the Lipschitz
derivative of \(|z|z\) and linearity in the offset. Pair minus the
output difference with that differential and complete the square. The
fixed field costs \(aJ_d^2\). For one row use the output difference
bound \(C(1+\sqrt d)J_d\) and differentiate the base denominator. For
even fields of mass including targets at most \(K_m\), discrepancy
\(\xi\) in value and spherical gradient costs at most \[
 C(\xi+\sqrt{K_m\xi}) \tag{L.8}
\] in row Hessian. Compare transported first differences of gradients at
distance \(\min(1,\sqrt{\xi/K_m})\) using the jointly Lipschitz
spherical Hessian in Appendix A (A.4), then the radial blocks in
Appendix J (J.41). Equality of fields handles \(\xi=0\). The odd term
costs \(C|\Omega|\).

Complete the frame to an orthonormal basis. Use this basis for all
coordinates. For a label \(q\) write \(s_i=q_i^2/2\) for its teacher
scores. Use the deterministic Gaussian background of Appendix J Lemma 6
with original probabilities on retained labels, without renormalizing
after cuts and starting unscaled rows at \(\sqrt{S_0/(a_*d)}q\). Its
cuts require \(q_j^2\le4D\), teacher square sum within \(.1k\) of \(k\),
complementary sum within a factor two of \(d-k\) and square sum at least
\(c_R k\) on every subset of at least \(k/(400R)\) teachers for
sufficiently small \(c_R>0\). These tests hold on all sampled labels
with high probability. The extra restriction \(s_i\le\eta_oD\) for all
teachers with fixed \(0<\eta_o<.05\) is for the background only. The
background rows follow the even velocity computed by integrating their
outputs against this label law. An excluded test still follows that
field. The coarse length and square estimates below concern the
background support and all sampled tests. The refined errors and the
reciprocal estimate concern sampled tests, including exclusions. Let
\(v_i\) be the background coordinate second moments, \(S\) their sum,
\(z^*\) the unscaled deterministic test at \(t_b\). By Appendix J (J.33)
to (J.39), for any fixed small \(\varepsilon_s>0\) and sufficiently
large fixed \(P\), \[
\begin{aligned}
 &|z^*|^2\asymp k,\quad (z_i^*)^2=v_i(t_b)q_i^2(1+O(\varepsilon_s)),\quad
 \Lambda_i=D^2\int_0^{t_b}a_i v_i/S\,dt\le\varepsilon_s D\quad(i\le k),\\
 &3D^2 v_i(t_b)/(z_i^*)^2=3D^2/(2s_i)-\Lambda_i+
 O_c(1+D^3 k^{-1}\sqrt{D/k})\qquad(s_i\ge cD).
\end{aligned} \tag{L.9}
\] The first square estimate in (L.9) includes complementary
coordinates. The relative square errors on samples are also
\(O((1+q_i^2)D/k)\) on teachers and \(O(D/k)\) elsewhere. The ordered
teacher squares satisfy \(q_{(j)}^2\lesssim\log(ek/j)+D/j\) by the
subset bound in the proof of Appendix J (J.34). In (L.9) the small
tolerance is fixed. The sign error \(CS e^{-ck/D}\) in Appendix J (J.35)
is \((S/k)O_N(k^{-N})\) for each fixed \(N\), even during the initial
mass transient. The integrated ratio error in (J.36) there and
\(t_b CD/k\) are at most \(C(C_b+1)/P+o(1)\). At \(k\sim D^2\),
\(D\log d/k\to1/P\). We choose \(P\) so that the log ratio error fits
the fixed tolerance, \(42R t_b(CD/k)<R/2\) with the rate constant of
that proof, and \(\Lambda_i\le\varepsilon_s D\). We keep the entire
deterministic shift.

On the deterministic tests, including exclusions, the absolute value of
the potential and the largest eigenvalue of the negative row Hessian
have a common upper bound with integral \(O(\log d)\) by Appendix J
(J.38), (J.41). The exact finite base differs in field value and
spherical gradient by at most \(d^C e^{-.4\eta_oD}\) by the sampling,
omitted fraction \(e^{-.7\eta_oD}\) and distance estimates in the proof
of Appendix J (J.42). Exact pairs have the same even field and zero odd
field. By (L.8) the curvature change integrates to \(o(1)\) for large
\(P\). Moving the direction costs at most \(Cd\) times relative error by
Appendix A (A.4), including the exact test error and segments stopped at
\(d^{-10}\). Stop \(J_d\) there too. In (L.7) the nonlinear square
coefficient integrates to \(o(1)\). Young\textquotesingle s inequality
with coefficient \((1+t_b)^{-1}\) and integration first of the square
and then of the relative inequalities cost \(d^{O(1)}\) on direct
precision. Initial differences are zero. Increasing \(H_{\rm err}\)
improves the stops and proves the assertion with any fixed factors to
spare. \(\square\)

Reset the clock to zero at \(t_b\). Each sampled comparison row has
divisor \(\sqrt m\) or, on the two signed copies, \(\sqrt{2m}\) with
labels \(q,-q\). The relative error on every test and aggregate error on
retained rows are \(O(e^{-.4\eta_oD}+d^{-J})\) by Lemma 2 and Appendix J
Lemma 6. We take \(J>P\).

\subsection{The even comparison with extra velocities}

Use the reference of Appendix J (J.4) to (J.8). Its background is the
transported Gaussian label law on survivors, weighted on directions by
unscaled squared radius, denoted by \(\nu\). It is invariant under
separate coordinate reflections and permutations off the span. All
background integrals use the original label probabilities, with zero
integrand on exclusions. Add masses \(p_i\) on the teacher lines, called
poles. Their paths may be prescribed, preserving these symmetries by
uniqueness. Write \(u_o\) for the complementary block. Unless indicated,
coordinate sums run over teachers. Put \[
\begin{gathered}
 b_i=\int w_i^2\,d\nu(w),\quad c_o=\int w_j^2\,d\nu(w)\ (j>k),\\
 kn_o=(d-k)c_o,\quad B=\sum b_i,\quad X_i=b_i+p_i,\quad d_i=X_i-a_i,\\
 l=2(\sum a_i-\sum X_i-kn_o),\quad
 J_4(v)=\sqrt{1-v^2}+v\arcsin v-1-v^2/2,\quad G_4(v)=J_4'(v)/v,\\
 \beta=J_4(1),\quad\delta=2\beta=\pi-3,\quad g=1+\delta,\quad b_0=\pi/2-1,\\
 Z_i=b_i+gp_i-ga_i,\quad\alpha_i=(a_i-p_i)b_i .
\end{gathered}\tag{L.10}
\] Off span use \(b_j=d_j=c_o\) in coordinate formulae and omit terms
involving teacher weights or poles. Quotients at zero use continuous
limits. For \(V(u)=\int J_4(u\cdot w)d\nu(w)\) and \(V_j=\partial_j V\)
the reference potential and coordinate rates are \[
\begin{aligned}
 \mathcal H(u)&=-l/2+\tfrac12\sum_{\rm all} d_j u_j^2-\sum_i(a_i-p_i)J_4(u_i)+V(u),\\
 C(u)&=\sum_i(a_i-p_i)(2J_4(u_i)-u_iJ_4'(u_i))-2V+u\cdot\nabla V,\\
 R_j(u)&=(a_j-p_j)G_4(u_j)-V_j/u_j+C(u),\qquad z_j'=(l-d_j+R_j)z_j .
\end{aligned} \tag{L.11}
\] Here \(z_j\) is a coordinate of a background row. The even field on
any row is the gradient of \(-|z|^2\mathcal H(\widehat z)\) with the
reference fixed. We use \(0\le J_4(v)\le\beta v^4\),
\(v^2/6\le G_4(v)\le b_0v^2\) and \(6G_4(v)/v^2=1+O(v^2)\) by Appendix H
(H.10) in the notation of Appendix J (J.5). In particular the direction
velocity is \(-\nabla_s\mathcal H\) and the log mass rate is
\(-4\mathcal H\), where \(\nabla_s\) is spherical differentiation. Let
\(f_j\) be the average of \(R_j\) weighted by \(w_j^2d\nu\) and divided
by \(b_j\), written \(f_o\) off span. Define \(f_i^p\) by the pole
equation when nonempty and use \(-2V(e_i)\) otherwise. Between events \[
 b_i'=2b_i(l-d_i+f_i),\quad n_o'=2n_o(l-c_o+f_o),\quad
 p_i'=2p_i(l-Z_i+f_i^p). \tag{L.12}
\]

Start with \(p_i=0\). A line waits until its first hit \(\sigma_i\) at
\(p_i\ge.1\), then remains learned. A missing hit has time infinity.
Waiting estimates include the incoming limit. Learning ends at the last
hit \(t_f\). Define \[
\begin{gathered}
 S_1=\lfloor H^{3/2}\rfloor,\quad s_c=\eta S_1,\quad A_c=\alpha s_c,\quad H_*=c_0 S_1 H^2,\quad
 n(t)=\inf_{[0,t]}B,\quad F=K s_c/n(t),\\
 \lambda(t)=\int_0^t ds/B(s),\quad x=D^2\lambda,\quad
 C_i(t)=\int_0^t\alpha_i\,d\lambda,\qquad L_q(t)=\sum b_i(t)q_i^2 .
\end{gathered} \tag{L.13}
\] Use a large fixed upper bound \(L_{\rm clk}/S_1\) for the clock
\(\lambda\). All constants here are fixed as in the final table. In
particular \(H=o(A_c)\) and \(A_c=o(D)\). At reset restrict the
background and sampled part further to scores \(<s_c\). Starting at
zero, every \(k^{-6}\) time units form
\(\widetilde b_i=k^{-6}\lfloor k^6 b_i\rfloor\) before deletion and
retain only \(\sum\widetilde b_i q_i^2\ge .8\sum\widetilde b_i\). Cuts
remove both copies of a draw. All excluded physical rows are called
tails. Assign each tail once on reaching chord distance \(\le e^{-A_c}\)
to a signed axis \(\pm e_i\), using its actual mass in \(p_i\)
thereafter. Assignments are separate for each physical row and precede
simultaneous cuts. At the last hit omit any further cut. A cap on \(i\)
means \(U_i=u_i^2\ge1-\gamma\) with fixed small \(\gamma>0\).

Let \(\mathcal E\) be the supremum discrepancy in value and spherical
gradient between \(\langle G,\psi_u\rangle\) and \(\mathcal H(u)\). Let
\(M_u\) be unassigned tail mass and \(J_0\) the joint Frobenius distance
on sampled survivors and assigned rows, the latter compared to their
signed axes at actual radii during learning.

\textbf{Lemma 3 (forced comparison).} On a single initialization event
of probability \(1-o(1)\) consider every absolutely continuous extension
of a reset array of Lemma 2 with any measurable additional row velocity
of norm at most \(\tau|z|\), \(\tau=e^{-30A_c}\), relative to the actual
even flow. Write \(\mathcal E_{\rm tot}=\mathcal E+\tau\). On every
available learning prefix, \[
\begin{gathered}
 t\le k^2,\quad \lambda\le L_{\rm clk}/S_1,\quad B\ge4H_*,\quad \int F\le1/2,\quad
 |R_j|_{\rm survivors},\ |f_j|,\ |f_i^p|\le F,\\
 M_u+\text{cumulative assignment mass}\le e^{-10A_c},\quad
 J_0\le k^C e^{-6A_c},\qquad \mathcal E\le e^{-5A_c}.
\end{gathered} \tag{L.14}
\] Individual retained errors relative to comparison lengths are at most
\(e^{-A_c}\) and assigned chords at most \(e^{-A_c/2}\). The last hit
occurs by \(k^2\) if this much time is available. For another
\(k^{100}\) time units freeze membership and evolve the reference
autonomously. At the end \(\|G\|=O(k^{-99})\).

\textbf{Proof.} We give the prefix argument in stages, recording the
estimates needed below.

\textbf{Moments and support.} Use the tests Appendix J (J.44) with
\(L_{\rm clk}\) for its clock constant. During the argument impose the
time, clock and rate tests of (L.14), but require only \(B\ge H_*\),
each mass budget separately, \(J_0\le e^{-3A_c}\),
\(\mathcal E\le e^{-2A_c}\) and the stated individual tests. These are
provisional bounds through first contact. Allow total grid loss in mass
and cumulative absolute log loss per background coordinate at most
\(k^{-1000}e^{-20A_c}\). Use the rate bounds for measurable errors
almost everywhere. At every time test the modulus of the pole error
without the extra velocity, increased by \(\tau\), since the actual
additional half log rate is the mass average of
\(\langle z,\mathrm{extra\ velocity}\rangle/|z|^2\) almost everywhere.
On pieces of constant membership the unforced part of this test is
continuous. The other equations in (L.12) are exact for the prescribed
history. A deletion decreases the background moments by total mass equal
to the deletion, and an injection increases the corresponding pole.
These change \(l\) by twice the deletion and minus twice the injection
respectively.

The score restriction costs \(O(k e^{-.8s_c})\) mass and
\(O(e^{-.8s_c})\) relatively in each moment by (L.9) and Gaussian
integration. Thus Appendix J Lemma 6 gives
\(|l|+\max_i|d_i|+n_o+c_o=o(1)\) initially and \(n_o(0)\asymp1/\log d\).
The grid starts after the score restriction. The tested envelope has
supremum \(O(H^{-2})\). Hence (L.12) meets Appendix J Lemmas 3 to 5,
which allow precisely these signed jumps and bounded errors. Their
proofs use differential inequalities almost everywhere and integrated
log rates, so measurable errors suffice. In particular, by (J.10),
(J.19), (J.23) to (J.26) there, \[
\begin{aligned}
 &c\le X_i\le C,\quad |l|\le C,\quad \int l_+\le C,\quad
 |\{t:|l|>h\}|\le C_h\quad(h>0),\\
 &b_i\ge c,\quad \alpha_i\ge c,\quad p_i(v)\le C e^{-c(t-v)}
       \quad(0\le v\le t\le\sigma_i,\ \text{waiting}),\\
 &p_i\ge c,\quad b_i(t)\lesssim(1+t-\sigma_i)^{-1}
       \quad(t\ge\sigma_i),\qquad b_i(t)\lesssim b_i(v)\quad(v\le t),\\
 &b_i,\ n_o/n_o(0)\gtrsim (1+t)^{-C},\quad kn_o=o(B),\quad
 \int(|l|+\max_i(d_i)_-)\lesssim1+H,\quad \int\max_i(Z_i)_+\lesssim1,\\
 &\int_{\sigma_i}^{\rm end}|a_i-p_i|+\int|\alpha_i-a_i^2{\bf1}_{t<\sigma_i}|\lesssim1+H,\\
 &\int_{\rm waiting}(d_i)_+\lesssim1,\quad
 \max_i(d_i)_-\le Ch_0+e(t),\quad \int e\le C_{h_0}.
\end{aligned}\tag{L.15}
\] Here \(h_0>0\) is any fixed small level, \(e\ge0\), and missing
intervals contribute zero. The backward estimate Appendix J (J.29) gives
\(B\ge4H_*\) for small \(c_0\) when \(B\le k^{1/4}\), and otherwise this
is automatic. Since \(B\lesssim n\), \(\int F\le CK\eta L_{\rm clk}\).

The support calculation Appendix J (J.45), (J.46) now applies. Indeed
subtract half the moment log rates in (L.12) from the coordinate log
rates in (L.11) and integrate using the errors and deletion logs. For
every fixed rounded vector the unrestricted Gaussian mass failing its
test is at most \(e^{-cH_*}\) by (J.46) there. Thus for the realized
vector the continuum loses at most \(Ce^{-cH_*/2}\) relatively per
coordinate by fourth moments. Even summing over \(1+k^8\) cuts improves
the grid budget. Rounding and interpolation cost \(O(k^{-5})\) by the
teacher norm cut and bounded speeds. On unscaled survivors this gives \[
 z_j^2\asymp b_j q_j^2,\quad L_q\ge .79B,\quad cB\le r\le Ck,\quad
 \max_j u_j^2\le C s_c/B=:Q_b,\qquad
 \int w_j^2w_h^2\,d\nu\lesssim b_j b_h/B . \tag{L.16}
\] The complement uses \(Dc_o=o(1)\). The last estimate integrates
\(z_j^2z_h^2/r\). By Appendix J Lemma 2 and the sixth moment calculation
of its Lemma 7, on arbitrary tests \[
 |V_j/u_j|+|V|+|u\cdot\nabla V|+|f_j|+|f_i^p|\lesssim1/B. \tag{L.17}
\] Indeed the sign tail is \(Ck e^{-cH^2}\), the averaged fourth sum
costs \(C\sum b_i^2/B^2\), and the pole error differs from \(-2V(e_i)\)
by at most \(k^C e^{-A_c/2}+\tau\). Individual \(R_j\) on support cost
\(Cs_c/B\). Large \(K\) then small \(\eta\) improve the rate and
integral tests.

\textbf{Sampling and distance.} Use the deterministic class in the proof
of Appendix J (J.50). It has a fixed start, lists of at most \(1+k^8\)
rounded cuts, nonnegative prescribed poles of polynomial variation and
polynomial upper and lower surviving lengths. Variation follows already
from bounded rates and total injections. Allow a final interval without
cuts with the deterministic bounds proved below. For identical cuts the
squared label distance of two backgrounds satisfies (J.50) there. Its
proof pairs the negative background output difference with its
differential as in (L.7), adding at most \(C\sqrt k\) times distance
times the sum of absolute pole differences. Common cuts decrease the
square. The upper curvature on diffuse relative segments is bounded by
\[
 G_0=C(|l|+\max_i(d_i)_-+\max_i(Z_i)_++F),\qquad \int G_0\lesssim1+H \tag{L.18}
\] by Appendix J (J.47), (L.15) and (L.16). At distance and relative
stops \(k^{-110}\) the nonlinear coefficient has negligible integral
even through \(2k^{100}\). Integrating the norm and then individual
distances gives a bound \(k^C\) times the integrated pole difference for
sufficiently close histories.

With mesh \(e^{-.3D}\) for times and pole values and matching cut lists
and endpoint sides, the integrated pole difference is
\(\le k^C e^{-.3D}\) by spacing times variation, rounding and endpoint
fragments. The log count is \(O(k^9\log k)+k^C e^{.3D}\). Use one
deterministic representative per occupied cell. As in Appendix J Lemma 7
the sampled output has expected norm error at most \(k^C/\sqrt m\) and
bounded differences \(k^C/m\). The negative log failure at
\(e^{-D/5}/4\) is at least \(e^{.6D}/k^C\), so interpolation gives
\(e^{-D/5}\) uniformly. The two retained sign copies give exactly the
original sampled even output. We sample independent draws, without
discretizing extra velocities.

Sampled mass is \(O(k)\) by the output mean. The assigned radial and
angular upper rates in the half squared distance derivative are
\(l-Z_i\) and \(d_i+\max_j(d_j)_--b_0(a_i-p_i)\) up to
\(O(F+k e^{-A_c/2})\) by Appendix J (J.48), (J.49). Their sum cancels
\(Z_i\) since \(d_i-b_0(a_i-p_i)=Z_i+(\delta-b_0)(a_i-p_i)\). Both the
sum and the angular rate alone are bounded above by (L.18) plus the
chord error, using \(g(p_i-a_i)_+\le(Z_i)_+\). In Appendix J (J.51) the
assigned differential is projected tangentially, removing a radial term
of size \(O(r|u-e|^2)\) for signed axis \(e\). The assigned term on the
displacement is \(rD\psi_u[(I-uu^T)(u-e)]\) for the output differential.
The total Taylor remainder is at most \(C(k^{1/4}J_0^{3/2}+J_0^2)\) by
the same estimate as in (L.7) with mass \(O(k)\). Pair the negative
output discrepancy with the sum of the retained and assigned
differentials. The remainder, sampling error and omitted mass enter
squared after completing the square. The radial field discrepancy costs
\(C\mathcal E J_0^2\), which fits the chord error coefficient. The
additional pairing, including the radial change of the chord weight,
costs \[
 C\tau(\sqrt k J_0+J_0^2)\le C k^{-100}J_0^2+C k^{101}\tau^2 \tag{L.19}
\] by Cauchy-Schwarz. Thus in \((J_0^2)'\) the other terms are bounded
by \(C(G_0+k e^{-A_c/2}+\sqrt k J_0+J_0^2)J_0^2+C(e^{-2D/5}+M_u^2)\).
Assignment square jumps sum to \(\le e^{-12A_c}\) and deletions help.
Integration gives \(J_0\le k^C e^{-6A_c}\) and
\(\mathcal E\lesssim\sqrt k J_0+M_u+e^{-D/5}\le e^{-5A_c}\). Integrate
individual retained absolute errors in unscaled units and divide by
polynomially bounded below lengths. Integrate assigned chords with the
angular rate alone from \(e^{-A_c}\). The forcing in either estimate is
at most \(k^C\mathcal E_{\rm tot}\), improving both tests.

\textbf{Caps and directions.} In the larger cap \(U_i\ge1-\gamma_0\) the
advantage over each transverse coordinate is at least \[
 .9(1-\gamma_0)/6-Rb_0\gamma_0-(d_i)_+-\max_j(d_j)_--C/B \tag{L.20}
\] while waiting, by Appendix J (J.52). Choose the constant part above
\(.12\). By (L.15) the costs integrate to at most \(.04a+C\) on any
waiting interval of length \(a\) for small \(h_0\). In the ratio of
transverse norm to axial modulus the projection cancels and the additive
error is at most \(C\mathcal E_{\rm tot}\). From entry at \(v\) the
ratio is therefore at most
\(Ce^{-.08(t-v)}\sqrt{(1-U_i(v))/U_i(v)}+C(e^{-2A_c}+\tau)\). Choose the
smaller cap \(\gamma\) to prevent exit. Chord has bounded integral to
hit, and assignment occurs within \(O(1+A_c)\) unless hit or truncation
intervenes, since retained rows are diffuse. The axis log mass rate is
\(2(l-d_i+\delta(a_i-p_i)-2V(e_i))\). The difference costs
\(C(1-U_i+1/B+\mathcal E_{\rm tot})\). By (L.15), (L.17) and Appendix J
(J.24) the gain to a waiting endpoint is \(4\beta a_i(t-v)+O(1+H)\),
including time after assignment.

On every physical row, even while retained, set \(\lambda_i=b_i\) on
teachers and \(\lambda_j=n_o(t)/n_o(0)\) off span. Use the scale of
Appendix J (J.54), \[
\begin{gathered}
 B_j^{\rm ang}=-d_j+(a_j-p_j)G_4(u_j)-V_j/u_j,\\
 Z(0)=|z^*|,\quad Z'/Z=l+\sum_{\rm all}U_jB_j^{\rm ang},\qquad
 n_j=Zu_j=\sqrt{\lambda_j}y_j .
\end{gathered}\tag{L.21}
\] Keep \(Z,n_j\) continuous at jumps. Write \(Z_o^2=\sum_{j>k}n_j^2\).
Write \(h_z\) for the additional physical velocity. Relative to the
reference, the angular error is \[
 -\nabla_s(\langle G,\psi_u\rangle-\mathcal H(u))+(I-uu^T)h_z/|z|
\] and the log length rate error is
\(-2(\langle G,\psi_u\rangle-\mathcal H(u))+u^Th_z/|z|\). The velocity
terms have norm at most \(\tau\) separately from the field terms, so
both errors are \(O(\mathcal E_{\rm tot})\). Substitution gives \[
\begin{aligned}
 y_j'&=[(a_j-p_j)G_4(u_j)-V_j/u_j-f_j]y_j+\zeta_j,\qquad
 |\zeta|\le k^C\mathcal E_{\rm tot}|y|,\\
 (\log(\sqrt r/Z))'&=C(u)+O(\mathcal E_{\rm tot}),\qquad
 |C(u)|\lesssim\sum_i U_i^2+1/B .
\end{aligned} \tag{L.22}
\] Indeed the angular error is multiplied by \(Z/\sqrt{\lambda_j}\) and
the factors and inverses cost powers of \(k\) by (L.15). The initial
additive error relative to the deterministic lift is
\(\le k^C(e^{-.4\eta_o D}+d^{-J})\) on teachers and in complementary
norm by Lemma 2, (L.9) and the initial factor floors. The score and grid
restrictions change the initial teacher moments by negligible relative
amounts.

Call the first time \(|y|\ge k^{L_{\rm cut}}\) the cutoff, with a large
fixed exponent. Before cutoff all integrated forcing costs even with
fixed polynomial factors are \(o(e^{-1.5A_c})\). The diagonal rates are
bounded below by \(-C(1/B+\max_i(Z_i)_+)\) and above on the complement
by \(C/B\). Cuts increase moduli with negligible total log change. Thus
\[
 |y_i|\ge c|q_i|-e^{-A_c}\ (i\le k),\qquad Z^2\gtrsim L_q,\qquad Z_o^2\le Ckn_o+e^{-A_c}. \tag{L.23}
\] Use the teacher norm cut and polynomial moment floors to absorb the
summed additive errors. On excursions below \(2|q_i|\) the relative
lower loss beyond reset is at most
\(C(\lambda+\sup_{s\le t}q_i^2/L_q(s))\) plus the same absolute
allowance, by integrating the adverse teacher term using (L.15). For
upper bounds \(h=|y_i|+e^{-A_c}\) satisfies
\(h'\le(C/B+k^{-110})h+Ch^3/L_q\). Removing the linear factor and log
jumps and integrating \(h^{-2}\) bounds \(|y_i|\) by
\(C(|q_i|+e^{-.9A_c})\) when \(s_i\int dt/L_q\) is sufficiently small. A
transverse raw sum with polynomial floor suffices as denominator.

After cutoff the ratio \(h=|y_i|/|y|\) or the corresponding block ratio
satisfies Appendix J (J.57) with \(\mathcal E_{\rm tot}\), by
subtracting the mean diagonal rate in (L.22). The direction square is
\(\le k^{C_1}h^2\), the cubic coefficient \(\le k^{C_2}\) and the
additive term \(\le k^{C_2}\mathcal E_{\rm tot}\) with exponents
independent of cutoff. At a large multiple of
\(k^{21-L_{\rm cut}}+e^{-A_c}\) the cubic coefficient times squared
modulus integrates negligibly for large \(L_{\rm cut}\) and the linear
coefficient has bounded integral. Indeed it suffices to make
\(k^{C_2+2}(k^{21-L_{\rm cut}}+e^{-A_c})^2=o(1)\) and
\(k^{C_1}(k^{21-L_{\rm cut}}+e^{-A_c})^2=o(k^{-20})\). Thus a modulus
\(\le k^{21}\) at cutoff gives square \(\le k^{-20}\) thereafter. Before
cutoff, for teacher moduli bounded below, differentiation gives \[
\begin{gathered}
 (3/y_i^2)'=-\alpha_i(6G_4(u_i)/U_i)/Z^2+O(1/B)(3/y_i^2)+O(k^{-100}),\\
 (\log|y_i|)'\ge .9 U_i/6-C/B-O(k^{-100})\quad\text{while waiting}.
\end{gathered}\tag{L.24}
\] The forcing in the reciprocal costs at most \(6|\zeta_i|/|y_i|^3\).
Throughout, including after cutoff, the log mass gain on any interval is
at most \[
 C(1+H)+4\int\sum_i(a_i-p_i)_+J_4(u_i) \tag{L.25}
\] by integrating \(-4\mathcal H+O(\mathcal E_{\rm tot})\) with (L.15).
Thus the estimates of Appendix J Lemma 9 used below hold with the total
trajectory error.

\textbf{Deadlines.} Fix small positive constants
\(\delta_0,\delta_1,\varepsilon,\epsilon_1,\rho_1\) with
\(\delta_1<.1\), \(\varepsilon<.05\), and a large \(R_{\rm test}\) as in
the final table. For a designated column \(i\), the transverse scores
and transverse raw sum refer to the other teachers and to
\(\sum_{j\ne i}b_j q_j^2\), respectively. All counts in Appendix J Lemma
10 are counts of the original draws. Its proof uses the score law, the
norm cuts, bounded moment speeds and negligible grid losses on
\(t\le k^2\), with a simultaneous mesh of bounded weights. These
hypotheses hold by (L.12) to (L.16). In particular the scores
\(\ge s_c\) on any draw sum to at most \((1+\delta_0)D\). For each
column and each integer \(s_c\le j\le(1-\delta_1)D\) at least
\(m e^{-j-O(H)}\) draws have designated score in \([j,j+1]\), transverse
scores \(\le10H\) and transverse raw sum within \(\varepsilon B\) of
\(B\) throughout. For a line waiting through \(t\ge v\) we obtain \[
 C_i(v)>(1+\epsilon_1)3/(2j)
 \quad\Longrightarrow\quad
 4\beta a_i(t-v)\le j+C_R(H+1/\rho_1+A_c+1). \tag{L.26}
\] Indeed in Appendix J (J.62) the transverse part of \(Z^2\) is
\((1+O(\varepsilon+\varepsilon_s)+o(1))B\) by (L.23), the excursion
bounds and \(H\lambda+H/H_*=o(1)\). Until \(U_i=\rho_1\) divide this by
\(1-\rho_1\) for an upper bound. In (L.24) the decrement factor
\(6G_4/U_i\ge1\) forces this crossing by \(v\) for small
\(\rho_1,\varepsilon,\varepsilon_s\). At crossing
\(y_i^2\gtrsim\rho_1 B_{\rm entry}\) with \(B_{\rm entry}\) the current
\(B\). Before cap \(Z^2\lesssim B_{\rm entry}\) by the fixed gap and
forward comparison in (L.15). At this point the reciprocal is
\(O(1/(\rho_1 B_{\rm entry}))\), and until cap its leading decrement
rate is at least \(c/B_{\rm entry}\) by (L.15). The integrating factor
costs \(1+o(1)\), so the cap must be reached within \(O_R(1/\rho_1)\)
time if still waiting. These bounds and (L.15) exclude cutoff before
cap. Up to cap (L.24) gives \(\int U_i\lesssim1+H\), and the transverse
fourth sum costs \(O(H\lambda)\). By (L.22) the cap mass is at least
\(k^{-C}/(2m)\) using just one copy per draw. Once the assignment delay
is available, summing the cap gains gives
\(C\ge p_i(t)\ge\tfrac12\exp(-j+4\beta a_i(t-v)-O_R(H+1/\rho_1+1))\).
The factor two costs only \(\log 2\). Shorter intervals fit the travel
and assignment allowances directly.

The consequences of Appendix J Lemma 11 now follow on any prefix by
taking a line waiting at its endpoint, possibly just incoming. At
\(\lambda=L_{\rm clk}/(2S_1)\) use \(j=S_1\) since \(C_i\ge c\lambda\).
The remaining \(O(S_1)\) time costs \(O(S_1/H_*)=o(1/S_1)\) in clock,
excluding both time limits since \(B\le Ck\). From
\(B\le R_{\rm test}w\) for \(w=O(D)\) take \(j=\lceil\sqrt w\rceil\) to
leave \(O_{R,R_{\rm test}}(\sqrt w)\) time, including the time to the
antecedent by forward comparison. Here \(w\gtrsim H_*\gg S_1^2\). For a
small fixed \(b_{\rm cut}>0\) truncate at the first
\(B\le b_{\rm cut}D^2\) or the current endpoint, calling the result
\(T_b\). Put \(\Delta=D^{.999}\) and \(T_b'=(T_b-10\Delta)_+\). Then \[
 B\gtrsim b_{\rm cut}D^2,\quad x\le C_{b_{\rm cut}}D\quad(t\le T_b),\qquad
 \text{duration after crossing}\le C_R\sqrt{b_{\rm cut}}D+o(D). \tag{L.27}
\] At \(\lambda=C/D\) use \(j=\lfloor.8D\rfloor\) to leave \(O(D)\)
time. At the small crossing use \(j=\lceil\sqrt{b_{\rm cut}}D\rceil\)
with \(C_i'\gtrsim1/(b_{\rm cut}D^2)\) forward, as in Appendix J (J.63).
The leading constant is independent of \(b_{\rm cut}\).

\textbf{Passages and translation.} In the remainder of this step
constants may depend on \(b_{\rm cut}\) and constants in vanishing
errors also on fixed \(P\). The rectangle and prefix estimates Appendix
J Lemma 12, (J.65) to (J.68), concern the raw squares with arbitrary
common coefficients. They use \(B\asymp n\), (L.27) and forward
comparison, all available here. In particular discard the worst
\(\lceil D^{1.99}\rceil\) draws at both ends of each halving block of
\(n\) and for the prefix integrals at block ends, using both limits at
jumps. This discards \(O(D^{1.99}\log D)\) draws. Call all remaining
draws good. For each of them \[
 L_q\asymp B,\qquad
 \int_0^{x(t)}|L_q/B-1|\,dx\lesssim D\sqrt{D/n(t)}+D^{.006}\quad(t\le T_b). \tag{L.28}
\] Both signs have the same \(L_q\). Call scores \(>.95D\) marks. Write
\(M_i\) for the maximum score in column \(i\), and call its maximizing
draw the winner. The same lemma gives at most one mark per draw and
\(M_i=D+O(\log D)\) with transverse scores \(O(\log D)\) on the winning
draws. Exclude from the prediction the winner columns of discarded draws
and \textbf{both possible assignment destinations} of each discarded
draw on this prefix. This still costs \(O(D^{1.99}\log D)\) columns.

Put \(Q_i(x)=a_i^2x+\Lambda_i\), \(\xi_i=3D^2/(2M_i)\) and
\(E_{\rm pass}(n)=D\sqrt{D/n}+D^{.006}+D^2(1+H)/n\). On good copies
through \(T_b\) count activation at the first waiting \(U_i\ge D^{-.1}\)
or \(|y_i|\ge k\) before or at cutoff. Use both sides of jumps. By
Appendix J Lemma 13, (J.70) to (J.75), with (L.22) to (L.24), activation
at \(z\) requires \(s_i\ge cD\) for small fixed \(c=c(b_{\rm cut})\) and
gives \[
\begin{aligned}
 Q_i(x(z))&\ge 3D^2/(2s_i)-O(E_{\rm pass}(n(z))+D^{2.1}/n(z)+D^2/k^2),\\
 3D^2/y_i^2&=3D^2/(2s_i)-Q_i(x)+O(E_{\rm pass}(n)).
\end{aligned} \tag{L.29}
\] The second line is for good winners and good bin draws with
designated score \(\ge cD\) and transverse scores \(O(\log^2D)\) until
cap or hit. To see the scope of this calculation, small scores are
excluded by the cubic estimate using (L.28), (L.27). On the other
entries (L.23) gives modulus \(\gtrsim\sqrt D\). The lower excursion
bound with the refined square error of (L.9) gives exactly Appendix J
(J.73), since all additional errors even after summation are
\(o(k^{-100})\). Its weighted fourth sum (J.74) uses only ordered
squares. The relative loss \(O((1+\log^2 D)/D)\) costs \(O(1+\log^2D)\)
in \(dx\), and (L.28) controls replacement of \(B/L_q\). The series
error in (L.24) and replacing \(\alpha_i\) by \(a_i^2\) cost
\(O(D^2(1+H)/n)\) by (L.24), (L.15). The terminal reciprocal is at most
\(C D^{2.1}/n+3D^2/k^2\) by the two activation tests. For the second
line the transverse upper estimate uses the same cubic inequality and
\(kn_o/B=O_P(1/D)\) by Appendix J (J.27), (J.28) and reset. The fixed
gap excludes cutoff. The deterministic shift in (L.9) is common to both
copies. With \(x'\gtrsim D^2/n(z)\) forward, the time error for passage
of \(Q_i=\xi_i\) after activation is at most \[
 C\left(\sqrt{n/D}+nD^{-1.994}+1+H+D^{.1}+n/k^2\right)=o(\Delta). \tag{L.30}
\] The first two terms are at most \(O(D^{.995}+D^{.996})\). Conversely
at passage a still waiting uncapped good winner has reciprocal
\(3D^2/y_i^2=O(E_{\rm pass}(n))\) and \(Z^2\lesssim n\) forward until
cap using \(n\) at passage. Equation (L.24) forces cap within the same
allowance if available.

Use Appendix J Lemma 14 with \(x\) rounded down to multiples of
\(D^{-3}\) at spacing \(D^{.998}\) through \(T_b\). Write \(x_w\) for
the record at time \(w\). Let \(\mathcal P(t)\) contain columns whose
proposed dates all exceed \(t\). These dates are the time of the first
record with \(Q_i(x_w)\ge\xi_i\) plus \(D/(4\beta a_i)\) and, at any
record \(w\) with \(r_i(w)=3D^2/(2Q_i(x_w))\le D-3D^{.96}\), the time
\(w+r_i(w)/(4\beta a_i)\). A zero denominator gives infinity. With
\(U(t)=\{i:\sigma_i>t\}\), off the exclusions, \[
 \mathcal P(t+\Delta)\subset U(t)\subset\mathcal P(t-\Delta)\quad(0\le t\le T_b). \tag{L.31}
\] For the first deadline a single winning copy suffices. By (L.30) it
caps by the record plus \(o(\Delta)\) if the line still waits. The mass
floor \(k^{-C}/(2m)\) follows from (L.22) as in (L.26), since the
integral of the transverse maximum square is \(O(\log^2 D/D)\). Waiting
until the proposed date plus \(\Delta\) would allow assignment and give
mass at least \(\exp(4\beta a_i(\Delta-o(\Delta))-O(1+H))\),
contradicting (L.15). For the second date use one copy per good draw in
bin \(\lceil r_i(w)+D^{.96}\rceil\). The binomial estimate in the proof
of Appendix J (J.76) leaves \(m e^{-j-O(\log D)}\) such draws with small
transverse scores after polynomial discards, since \(r_i(w)\gtrsim D\)
and \(j\le D-D^{.96}\). The threshold saving of order \(D^{.96}\)
exceeds \(E_{\rm pass}=O(D^{.51})\), forcing cap by the record if still
waiting. Summing the cap gains as in (L.26) forces hit by the date plus
\(O(D^{.96}+H+1+A_c)=o(\Delta)\). The factor two in mass fits this
slack.

Conversely every contributor at a nonexcluded hit, including an incoming
assignment, is good and activated on the destination. An unactivated
entry at cutoff cannot assign there while waiting. By the score sum
bound of Appendix J Lemma 10, competing scores are \(\le(1-c/2)D\) for
\(\delta_0<c/4\). For each competing activation on a waiting line \(j\),
the good bin at \(\lceil s_j+5D^{.96}\rceil\) has capped by then by
(L.29), even on an excluded competing column. The same lower mass sum
bounds the competing log gain from activation to hit or endpoint by
\(s_j+O(D^{.97})\). Smaller scores together cost \(O(D\lambda)\) by
their maximum square, and each of the bounded number of large scores
costs \(O(1+H)\) before activation and after hit by (L.24), (L.15). For
each specification of large scores use Appendix J (J.67) on draws.
Multiplying by at most two physical copies and by \(Ck/m\) for initial
mass, (L.25) gives the bound in Appendix J (J.77) with the maximum taken
over both signs, \[
 2\exp\{-\lfloor s_i\rfloor+\max_{\rm group}4\beta a_i(t-z)+O(D^{.97})\}. \tag{L.32}
\] Here \(z\) is the destination activation. Polynomially many groups
supply at least \(.1\), so some contributor has
\(4\beta a_i(t-z)\ge s_i-O(D^{.97})\) and \(t-z\gtrsim D\). For
\(s_i\ge D-10D^{.96}\) some record reaches the first threshold by
\(z+o(\Delta)\) by (L.30), allowing \(O(D^{-3}k/D^2)\) and two grid
steps. Otherwise at the next record \(r_i\le s_i+O(D^{.51})\) by (L.29),
giving the second date. These records are available. This proves (L.31)
also with ties by the slack.

Conditional only on the marks and absences, Appendix J Lemma 15, (J.78),
applies. The shifts are deterministic and the last \(LD\) time units
with one predecessor suffice for fixed \(L>1/(4\beta)+1\) since
qualification persists and delays are bounded. The log count remains
\(O(D^{.002}\log D+\log k)\). The arbitrary deletion allowance there
covers the enlarged exclusions, with no conditioning on paths or
assignments. In particular, for any predicted set \(I\) and the excluded
set \(E_{\rm col}\) we have
\(\sum_{i\in I\setminus E_{\rm col}}a_iq_i^2\ge\sum_{i\in I}a_i-o(|I|+D^2)\)
simultaneously on every draw. Consequently Appendix J Lemma 16, (J.79)
to (J.82), gives on \textbf{every} draw \[
\begin{gathered}
 L_q(t)\gtrsim D^2,\qquad \int_0^t ds/L_q(s)\le\lambda(t)+o(1/D)
 \quad(t\le T_b'),\\
 L_q(t)\gtrsim B(t+8\Delta)\quad(0\le t\le T_b',\ T_b\ge10\Delta).
\end{gathered}\tag{L.33}
\] Indeed off exclusions
\(U(t+5\Delta)\subset\mathcal P(t+3\Delta)\subset U(t+\Delta)\). At
\(t+8\Delta\) earlier hits cost \(O(k/\Delta)=O(D^{1.991})\). The common
waiting envelope Appendix J (J.24) and positive envelope for \(b_i-a_i\)
in (J.80) there give (J.81) there, with integrated envelope cost
\(O((1+H)/D^2)\). Translation costs at most \(C\Delta/D^2=o(1/D)\) on
each prefix. For \(T_b<10\Delta\) only zero occurs and the norm cut
suffices.

\textbf{Mass and events.} We apply the charge calculation Appendix J
Lemma 17, (J.83) to (J.89), to each physical tail through assignment or
endpoint. Here are the details of its dependence on the trajectory. A
draw is bad at integer level
\(\lceil s_c/2\rceil\le v\le\lfloor D/5\rfloor\) if
\(|L_q/B-1|>\varepsilon\) somewhere with \(B\ge R_{\rm test}v\). Those
bad at the highest level form a set of at most \(k^{20}\) draws by
Appendix J Lemma 10. Call the other tails regular and use level \(w\) of
Appendix J (J.61), the maximum of \(\lceil s_c/2\rceil\), the sum of
floors of scores \(\ge s_c\) and one plus the largest bad level (zero if
missing). There are at most \(m e^{-(1-2\delta_0)w}\) such draws of
level \(w\).

Work up to the first \(B\le R_{\rm test}w\), using the incoming limit if
a cut crosses the level and charging the remaining time from that cut.
On this part the lower excursions before cutoff give
\(Z^2\ge(1-O_R(\varepsilon+\varepsilon_s+1/R_{\rm test})-o(1))B\) by
Appendix J (J.83) since scores are \(\le w+1\) and
\(L_q\ge(1-\varepsilon)B\). Later time costs \(O(\sqrt w)\) by (L.26).
Count scores \(\ge s_c\). The smaller entries cost \(O(1)\) together in
(L.25) since \(s_c\lambda\le\eta L_{\rm clk}\) is small. On the highest
bad class instead work through \(T_b'\) and count scores \(\ge\omega D\)
for sufficiently small \(\omega\). Use (L.33) and (L.23) to get
\(Z^2\ge(1-O(\varepsilon_s)-o(1))L_q\) before cutoff. Smaller entries
cost \(O_{b_{\rm cut}}(1)\) together. Up to any waiting endpoint there,
\[
 \int\alpha_i(1/L_q-1/B)\,dt\le a_i^2 o(1/D)+O_{b_{\rm cut}}((1+H)/D^2) \tag{L.34}
\] by subtracting \(a_i^2\) and using (L.15), (L.27), (L.33) on the
remainder.

Fix \(\mu_1>0\) with \(R\mu_1<.01\). For this charge define activation
of a counted entry by the first waiting \(U_i\ge\rho_1\) or
\(|y_i|\ge k\) through cutoff, using both limits at jumps. If it is
still waiting and unactivated at cutoff, its later square is negligible
by the normalized estimate after (L.23). If activation occurs on the
part being charged, write \(z\) for its first time. Then (L.24) gives
\(C_i(z)\ge(1-\epsilon_1)3/(2s_i)\) as in Appendix J (J.85). Indeed the
series factor is \(\le1+C\rho_1\), the linear integral is \(o(1)\) and
the terminal reciprocal costs \(\le C/(\rho_1 B)+3/k^2\) or
\(\le C_{b_{\rm cut}}/(\rho_1D^2)+3/k^2\) respectively. The initial
relative error is \(O(\varepsilon_s)\) and (L.34) bounds the signed
excess. Take the small tolerances first, then \(R_{\rm test}\) large.
For a counted score \(s_i\le(1-\mu_1)D\) the bin
\(\lceil(1+4\epsilon_1)s_i\rceil\) is in range and satisfies the strict
test (L.26) since \((1+\epsilon_1)/(1+4\epsilon_1)<1-\epsilon_1\) for
small \(\epsilon_1\). Before cap \(J_4\le\beta(1-\gamma)^2\), yielding
total cost per such entry at most \[
 (1-\gamma)^2(1+4\epsilon_1)s_i+C_R(1+H+1/\rho_1+A_c). \tag{L.35}
\] This includes preactivation by (L.24), after hit by (L.15), and cap
to assignment or hit by (L.20).

There is at most one higher score. If it occurs on \(i\), pay the rate
\(4\beta R\) once on the union of the other counted waiting intervals
after activation, since \(\sum U_j^2\le1\). Their deadlines cost at most
\(R(1+4\epsilon_1)(\mu_1+\delta_0)D\) plus the per-entry errors. Outside
the union before the high cap or hit, Appendix J (J.87) follows by
subtracting the direction-square mean in (L.21). For
\(|u_i|\ge k^{-10}\) the own term in \((\log|u_i|)'\) is at least
\(.9\gamma U_i/6\), with costs bounded by
\(C_R((d_i)_++\max(d_j)_-+\sum_{j\ne i}(a_j-p_j)_+U_j^2+1/B+k^{10}\mathcal E_{\rm tot})\).
Clip at \(-10H\). Endpoints cost \(O(H)\) per component and ignored
fourth powers at most \(k^{-40}k^2\). The additional velocity costs
\(Ck^{12}\tau\) in total. The transverse terms here have only the
smaller-entry, preactivation and learned costs already bounded. This
leaves the union cost free of any inverse cap gap.

The sum of counted scores on the regular part is at most
\(w(1+1/(s_c-1))\) by restoring floors, and on the highest bad class it
is at most \((1+\delta_0)D\). Without a high score the leading
coefficient in (L.35) is strictly below one. With a high score the union
costs at most \(R(1+4\epsilon_1)(\mu_1+\delta_0)D\) to leading order,
with \(w\ge(1-\mu_1)D-1\) on the regular class. Thus the saving
\(\kappa_R\) in Appendix J (J.88), (J.89) applies since \(H=o(s_c)\) and
\(A_c=\alpha s_c\) with small \(\alpha\). This bounds the log gain by
\((1-\kappa_R)w\) on the regular class and by \((1-\kappa_R)D\) through
\(T_b'\) on the highest bad class. The last strip costs \(O(\Delta)\)
and (L.27) leaves half the saving for small \(b_{\rm cut}\). Counting
both copies gives a single upper bound \[
 2Ck\sum_{w\ge s_c/2}e^{-(\kappa_R-2\delta_0)w}
 +2Ck^{21}e^{-\kappa_R D/2}=o(e^{-10A_c}). \tag{L.36}
\] It includes past injections at their incoming radii, proposed
assignments, remaining tails and sampled survivors failing a proposed
cut on the incoming vector. Such failures already qualify by score or
bad level. All estimates start at reset even for later deletions.

At reset the counts and initial mass bound give the tests strictly, with
no caps. On a continuous prefix allow equality at first contact. The
preceding estimates improve all tests. At simultaneous events use (L.36)
before changing membership, treating a jump-caused hit as still waiting.
Inject first with the square cost above, leaving \(b_i\) unchanged, then
cut if still learning. Deletion decreases distance and newly removed
rows are diffuse. The improved field and rate bounds apply again with
the new masses. This is the closure of Appendix J Lemma 18 with at most
\(2m\) assignments, \(k\) first hits and \(1+k^8\) cuts. Equation (L.26)
excludes premature time stops.

\textbf{Autonomous interval.} Split each reference pole at \(t_f\) in
the current proportions with the assigned signs, without a distance
jump. The deterministic proof of Appendix J Lemma 19, (J.90) to (J.92),
uses just the initial bounds now obtained. In detail the envelope
\(K_+ Q_+/(1+.001v)\) at age \(v=t-t_f\), \(Q_+=s_c/B(t_f)\), has
integral \(O(K_+ Q_+H)=o(1)\). Equations (L.12), (L.15) continue with
exact poles. The reciprocal formula (J.91) there and (L.16) at \(t_f\)
bound the maximum surviving square by \(C Q_+\). Age gives
\(\max b_i+n_o+c_o+k^{-1}\sum p_i b_i\lesssim(1+v)^{-1}\). Successive
convolution in Appendix J (J.32), then (J.14) there, gives from bounded
initial data \[
 |l|+\max |d_i|+\max |a_i-p_i|+\max b_i+n_o+c_o\lesssim(1+v)^{-1}. \tag{L.37}
\] This improves the envelope by Appendix J (J.9) for large \(K_+\). The
global absolute potential and upper negative row Hessian have the same
decay by Appendix J (J.41) and the proof of its Lemma 19. These
deterministic estimates give polynomial lengths, pole variation and
integrated curvature \(O(1+H)\) as required for sampling above.

At distance and omitted mass stops \(e^{-A_c}\) the field discrepancy is
at most \(C(\sqrt k e^{-A_c}+e^{-D/5})\). Hence
\(M_u\le k^C e^{-10A_c}\) by the log mass rate including \(2\tau\). Now
all compared rows follow their respective fields up to the extra
physical force. The square calculation Appendix J (J.93) gains (L.19),
of bounded coefficient integral and integrated source
\(O(k^{201}\tau^2)\). Polynomial propagation improves both stops. At
\(v=k^{100}\) the reference norm is at most
\(C(\sum|a_i-p_i|+B+kn_o)=O(k^{-99})\) by (L.37), and sampling, distance
and omission cost \(o(k^{-100})\). This proves Lemma 3. \(\square\)

\subsection{Variation of the moments}

\textbf{Lemma 4.} On learning prefixes put \(d_j^*=l-d_j\),
\(D_+=\max_{\rm all}(d_j^*)_+\). Including atoms in total variation, \[
 \int D_++\int\max_i(Z_i-l)_+\lesssim1,\qquad
 \max_i({\rm TV}\,b_i+{\rm TV}\,p_i)\lesssim1,\qquad
 \max_{\rm all}\int |d_j^*|\lesssim1+H. \tag{L.38}
\]

\textbf{Proof.} The last assertion uses Appendix J (J.24) with waiting
endpoint at hit or truncation, backward decay in (L.15), then
\(d_i=b_i-(a_i-p_i)\) and (L.15) after hit. Off span
\(c_o\lesssim k/d\).

Use the variables of Appendix K (K.24), \[
 D_i=b_i+gp_i,\quad c_i=D_i/X_i,\quad s_i^*=\delta p_i b_i/D_i,\quad
 x_i=c_i(d_i-s_i^*)=d_i-\delta p_i(a_i-p_i)/X_i. \tag{L.39}
\] The denominators have fixed positive floors. By Appendix J (J.15) to
(J.22), \(\operatorname{TV}s_i^*\lesssim1\) and
\(\int_{\sigma_i}^{\rm end} b_i(|l|+|d_i|+b_i+F)\lesssim1\). Indeed the
product bound there is \(C(1+\int l_+^2)\), bounded by (L.15) here. Thus
\(b_i\) has bounded variation after hit. Before hit
\(\int|p_i'|\lesssim\int p_i\lesssim1\). The derivative of
\(c_i=1+\delta p_i/X_i\) costs \(Cp_i\) before hit and
\(C(b_i|p_i'|+|b_i'|)\) afterwards, integrable since
\(|p_i'|\lesssim |l|+|d_i|+b_i+F\). Jumps cost \(C\) times the component
jumps. Addition in (L.12) gives \(X_i'=2X_i(l-x_i)+O(F)\).
Differentiating (L.39) leaves \[
 dx_i=2D_i(l-x_i)\,dt+dE_i,\qquad \|dE_i\|_{\rm TV}\lesssim1 . \tag{L.40}
\] Here the remaining terms use bounded factors times \(dc_i,ds_i^*\),
the integrable errors and the jump differences.

Let \(\bar l(0)=l(0)\) and \(\bar l'=4\sum X_i(x_i-\bar l)\). Between
jumps \[
 (l-\bar l)'=-4\sum X_i(l-\bar l)+4kn_o(c_o-l)+O(kF). \tag{L.41}
\] The signed complement equation gives
\(\int n_o(c_o+l_-)\le n_o(0)/2+\int n_o(l_++F)\) since cuts decrease
\(n_o\). The damping is at least \(ck\) and total jumps are \(o(1)\).
Thus \(\int|l-\bar l|\lesssim1\) and \(\sup|l-\bar l|=o(1)\) by
\(n_o=o(1)\), bounded \(l\) and \(\sup F=o(1)\). Substitute \(\bar l\)
in (L.40) at bounded variation cost per line.

We use the argument of Appendix K (K.27). Freeze the coefficients
\(2D_i,4X_i\in[c,C]\). Scalar integration gives a positive
constant-preserving homogeneous evolution. Over one unit each line
column contributes \(\ge c'/k\) to every row. Indeed a unit input on
line \(j\) remains \(\ge e^{-C}\) there, forces the centre to at least
\(c''/k\) during the second half and hence every terminal line to at
least \(c'/k\). Removing these common weights contracts oscillation by a
fixed factor. For a unit centre impulse the centre is bounded by
\(e^{-ckt}+M(t)\) with running line maximum
\(M(t)\le C\int_0^t(e^{-ckv}+M(v))dv\). Thus both first-unit integrated
mean disagreement and terminal oscillation are \(O(1/k)\). Contraction
sums the tail. For a unit line impulse subtract the isolated decay
\(\exp(-\int 2D_j)\) on that line. It contributes \(O(1/k)\) directly to
integrated mean disagreement and forces only the centre by at most
\(Ce^{-ct}\). These bounds apply on truncated intervals. Superposing
data and measures of total size \(O(k)\) gives \[
 \int k^{-1}\sum|x_i-\bar l|\lesssim1,\qquad \sum{\rm TV}\,x_i\lesssim k. \tag{L.42}
\] The second bound uses (L.40). The centre input
\(\sum X_ix_i/\sum X_i\) has bounded variation since normalized weight
derivatives are \(O(1/k)\) and sum to zero, permitting subtraction of
\(\bar l\) there. Weight jumps cost \(C\sum|\Delta X_i|/k\). For
\(dy=\lambda_*(v-y)dt+dE\) with \(\lambda_*\ge0\), integration of the
absolute difference gives
\(\int\lambda_*|v-y|\le|v(0)-y(0)|+{\rm TV}\,v+\|dE\|_{\rm TV}\). Apply
first to the centre and then to each line. Recover
\(X_i=a_i+s_i^*+x_i/c_i\) and split using pre-hit variation of \(p_i\)
and post-hit variation of \(b_i\).

Finally for \(w_i=\bar l-d_i\) and \(h_i=(Z_i-\bar l)_+\), (L.12) gives
\[
\begin{aligned}
 w_i'&=\bar l'-2X_iw_i-2\delta p_i(a_i-p_i)+O(F+|l-\bar l|),\\
 h_i'&\le-2gp_i h_i+C(D_++F+|l-\bar l|+|\bar l'|).
\end{aligned} \tag{L.43}
\] In the first inequality for positive parts the adverse pole term
costs \(C\max_j(Z_j)_+\) since \(g(p_i-a_i)=Z_i-b_i\). Convolve with a
common exponential of rate \(2\inf X_i>0\), using the maximum initial
value and total deletions. Its integral is bounded by (L.15), (L.41) and
variation of \(\bar l\). Restore \(l\) and use \(l_+\) off span to
obtain \(\int D_+\lesssim1\).

The second line uses \((b_i')_+\lesssim D_++F\). On waiters
\(b_i-a_i\le E_+\) with a common bounded nonnegative envelope of bounded
integral, by damping at least two on its positive part and forcing
\(C(l_++F)\) with downward cuts. Hence \(Z_i\le E_+-\epsilon_0\) where
\(\epsilon_0=\delta-.1g>0\). Thus
\(h_i\le E_++|l-\bar l|+C{\bf1}_{l<-\epsilon_0}\) there, with bounded
integral by (L.15). Use a fixed damping below the learned floor of
\(2gp_i\) everywhere, adding that damping times this common waiting
envelope to the forcing. Positive jumps cost at most \(g\) times total
injections. A single convolution from reset and restoration of \(l\)
give the remaining maximum in (L.38). \(\square\)

\subsection{The interval for the odd response}

For ReLU provisionally stop after reset at
\(|\Omega|=d^{-H_{\rm stop}}\). Choose the precision so
\(2d^{-H_{\rm stop}}\) plus the normalized direct error is strictly
below \(\tau\). By (L.4) and Lemma 2 the initial odd vector is below the
stop for sufficiently large \(J\). Lemma 3 applies through contact since
\(\|T_z\|\le2|z|\). On the learning portion of this prefix truncate at
the first \(B\le K_{\rm end}D^2\), including a possible crossing at
reset. Denote the truncated endpoint by \(t_e\) and set
\(u_f=(t_e-10\Delta)_+\). Here \(K_{\rm end}\) is a large fixed
constant. The remaining learning duration is \(O_{K_{\rm end}}(D)\).
Indeed from a crossing \(B\lesssim K_{\rm end}D^2\) forward, so on a
line waiting at the tested endpoint it takes at most
\(O_{K_{\rm end}}(D)\) to the threshold of (L.26) with
\(j=\lfloor.8D\rfloor\), followed by \(O(D)\) waiting time. Trimming
costs at most \(10\Delta\). If \(u_f=0\) we use the symmetry argument of
Section 8 directly from reset.

\textbf{Lemma 5 (small coordinates).} Suppose \(u_f>0\). Then
\(u_f\le T_b'\), \(\lambda(u_f)=O(1/D)\) and \(u_f=O(k/D)\). Call a
teacher with \(s_i>.95D\) a leader of the draw. Only a leader can cap
through \(u_f\), and each draw has at most one. For every other teacher
\(|y_i|\le C(|q_i|+e^{-.9A_c})\) before cutoff, and the maximum
nonleader direction square, even over draws, has bounded integral.

\textbf{Proof.} The time bounds follow from (L.27) and \(B\le Ck\).
Through \(t_e\) we have \(B\gtrsim K_{\rm end}D^2\) including the
negligible crossing jump. For a line waiting through \(v\le u_f\) use
\(j=\lfloor(1-\varepsilon')D\rfloor\) with \(\delta_1<\varepsilon'\) and
\(1.5(1+\epsilon_1)/(1-\varepsilon')<1.51\). The threshold in (L.26)
scaled by \(D^2\) is below \(1.51D\). Once strictly exceeded, at most
\(O(D)\) waiting time remains, adding at most \(CD/K_{\rm end}\) by
bounded \(\alpha_i\). Take \(K_{\rm end}\) large and approach equality
by continuity. Thus \(D^2 C_i(v)\le1.52D\). For any \(v\le u_f\),
\(v_0=\min(v,\sigma_i)\), (L.15), (L.27), (L.33) give \[
 D^2\int_0^v(\alpha_i)_+\,dt/L_q
 \le D^2 C_i(v_0)+a_i^2D^2\int_0^{v_0}(1/L_q-1/B)\,dt+O(1+H)
 \le1.52D+o(D). \tag{L.44}
\] The remainder uses both floors after subtracting \(a_i^2\) while
waiting.

By the lower excursions after (L.23),
\(Z^2\ge(1-O(\varepsilon_s)-o(1))L_q\) before cutoff since
\(\max q_i^2/L_q=O(1/D)\). Stop a nonleader modulus at a fixed large
multiple of \(|q_i|+e^{-.9A_c}\). Until contact \(U_i=O(1/D)\), so for
\(w=|y_i|+e^{-A_c}\), \[
 w'\le(C/B+o(k^{-100}))w+(1+o(1))(\alpha_i)_+ w^3/(6Z^2). \tag{L.45}
\] The linear integral and cumulative log jumps are \(o(1)\). Removing
these factors, the relative decrement in \(w^{-2}\) is at most
\((1+O(\varepsilon_s)+o(1))\,1.9(1.52)/3\) by (L.9), (L.44). The
numerical factor is \(361/375\). Choose the fixed tolerance to keep this
strictly below one. This improves the multiple even at tiny moduli.
After cutoff the square is at most \(k^{-20}\) by Lemma 3. Thus the
maximum is bounded by \(CD/B(t+8\Delta)+k^{-20}\) using (L.33), with
bounded integral by (L.27). Uniqueness of a possible leader follows from
the mark event of Appendix J Lemma 12. \(\square\)

For a path \(Y\) let \(H_Y\) be the row Hessian of
\(-|Y|^2\mathcal H(\widehat Y)\) with the reference fixed, and
\(P_Y(t,v)\) the propagator of \(X'=H_Y X\). For partners \(z,z'\) take
either as base and put \[
 Y=\sqrt2 z,\qquad x_{\rm pair}=(z+z')/\sqrt2,\qquad U_0=\int_0^{u_f}|\Omega|,\qquad E_1=E+U_0 . \tag{L.46}
\] Here \(E\le d^{-J}\) bounds normalized direct errors, initial offset
and maximum relative pair discrepancy at reset, using the spare factors
in Lemma 2.

\textbf{Lemma 6 (relative propagation).} On physical bases and retained
comparisons while used, \[
 \|P_Y(t,v)\|\,|Y(v)|/|Y(t)|\le k^{C_0}\qquad(0\le v\le t\le u_f), \tag{L.47}
\] with a constant bound from waiting cap to hit. The maximum relative
discrepancy \(|x_{\rm pair}|/|Y|\) is at most \(k^C E_1\). For any fixed
\(N'\) the zero initial response \[
 X'=H_Y X-T_Y\Omega \tag{L.48}
\] represents \(x_{\rm pair}\) within \(k^CE+k^{-N'}U_0\) in relative
units. The same absolute error bound holds for the sum of pair outputs
in (L.4) using \(T_Y X\). One may use the prescribed even trajectory
from the physical base at reset or, while retained, the transported
sample.

\textbf{Proof.} In Appendix J (J.41) the quadratic part of the negative
row Hessian has upper bound \(D_+\). The higher teacher contribution has
norm at most \(C\max_i|a_i-p_i|U_i\). Indeed \(J_4''(v)=O(v^2)\) for
\(|v|\le1/2\), and on at most four larger entries a unit tangent \(\xi\)
has \(\xi_i^2\le1-u_i^2\). Values and gradients fit by the series bounds
after (L.11). Drop the nonpositive projected Hessian of \(-V\) and use
(L.17) for the other terms. On survivors this gives upper bound
\(D_++CF\) with polynomial radius ratios by (L.16).

On physical rows continue (L.21) beyond cutoff. The lower log rate of
\(|y|\) is at least \(-C(1/B+\max_i(Z_i)_+)-k^C e^{-2A_c}\) by (L.22),
with favourable jumps. The polynomial factor bounds give
\(Z(t)/Z(v)\ge k^{-C}\). Before its cap or hit a leader stays above
\(c\sqrt D\) in modulus. The cap gap bounds \(Z^2\) by the transverse
sum divided by \(\gamma\), polynomial by Lemma 5 and (L.23). Thus
\(|y|\) is polynomially bounded there with exponent independent of
\(L_{\rm cut}\), excluding cutoff for large \(L_{\rm cut}\). Equation
(L.24) gives \(\int U_i\lesssim1+H\) on this piece. After hit integrate
\(|a_i-p_i|\) by (L.15). Thus outside the waiting cap the higher teacher
maximum integrates to \(O(1+H)\). It controls also the absolute teacher
term in \(C(u)\) by (L.11). With (L.38), (L.22) and the lower \(Z\)
ratio this proves (L.47) outside the cap.

From cap to hit subtract the actual log radius rate. At the pole the
relative radial and mixed blocks vanish up to field errors. The
transverse upper bound by (L.21) is
\(d_i+\max_j(d_j)_--b_0(a_i-p_i)+O(F)\). Its positive part integrates to
a constant by (L.15), taking \(Ch_0<.9b_0\). At chord \(\rho\) the
change in this upper estimate costs \(C\rho+O(F+\mathcal E_{\rm tot})\)
by Appendix A (A.4) on the single large teacher term and the quadratic,
the \(O(\rho^2)\) transverse teacher bound and the upper estimate for
\(-V\). Lemma 3 bounds \(\int\rho\). This proves the constant bound, and
concatenation gives (L.47).

Taylor expansion gives
\(|z|z+|z'|z'=T_Yx_{\rm pair}+O(|x_{\rm pair}|^2)\). Expand the common
even velocity between \(z\) and \(-z'\) using oddness in the row. Its
field replacement error multiplies the discrepancy by (L.8). The odd
term is \(-(T_z+T_{z'})\Omega/\sqrt2\). Thus for running maximum
relative discrepancy \(d_x\), the error in (L.48) per base length and
the resulting integral bound are, as in Appendix K (K.36), (K.37), \[
 C(E+\sqrt k e^{-A_c}d_x+k d_x^2+|\Omega|d_x),\qquad
 d_x\le k^{C_1}\{E_1+(e^{-A_c}+d_x+U_0)d_x\}. \tag{L.49}
\] Here the quadratic remainder uses Appendix A (A.4) with total mass
\(O(k)\) and the odd term uses Lipschitz continuity of \(T_z\). Since
\(U_0\le Ck d^{-H_{\rm stop}}\), absorption at \(k^{-L_{\rm rel}}\),
\(L_{\rm rel}>C_1+10\), gives \(d_x\le k^CE_1\) before any grouping.
Substitute back, using \(E_1^2=E_1E+E_1U_0\) and \(k^C e^{-A_c}\to0\)
for every fixed \(C\). This gives the claimed precision with spare
powers for summing outputs of mass \(O(k)\).

The prescribed base from the same initial state differs relatively by
\(k^C e^{-2A_c}\) by the same stopping argument with additive velocity
error \(C\mathcal E_{\rm tot}\). Retained replacements have error
\(O(e^{-A_c})\) by Lemma 3. For either replacement \(\bar Y\) use \[
 P_{\bar Y}(t,v)-P_Y(t,v)=
 \int_v^t P_Y(t,w)(H_{\bar Y(w)}-H_{Y(w)})P_{\bar Y}(w,v)\,dw . \tag{L.50}
\] The Hessian change costs \(Ck\) times relative error. Its integral
times (L.47) is negligible, so absorption gives polynomial propagation
and difference \(k^C e^{-A_c}\) in relative units. The change in \(T_Y\)
has the same relative control. All replacement errors in the zero
initial response multiply \(U_0\). \(\square\)

\subsection{Transverse impulses}

Let \(t_i\) be the first time \(p_i\ge k^{-L_0}\) through \(u_f\),
called the switch, with \(t_i=\infty\) if missing. The fixed exponent
\(L_0\) will be large. By (L.14) the overshoot is \(o(k^{-L_0})\), so
the line waits at switch. Backward decay in (L.15) from any subsequent
waiting endpoint bounds the remaining waiting duration by \(C_{L_0}H\)
even if the pole later falls below its switch value.

Use the discarded draws of (L.28) through \(T_b\). Mark as exceptional
targets all their assignment destinations through \(u_f\) on either
copy. Put \(r_i^{\rm imp}=1\) on ordinary targets and
\(r_i^{\rm imp}=\sqrt{(1+H)k}/D\) on exceptional ones.

\textbf{Lemma 7.} For a base assigned to \(i\) by \(t_i\le u_f\) and
\(t_j\le v<t_i\), \(j\ne i\), \[
 \frac{|P_Y(t_i,v)T_{Y(v)}e_j|}{|Y(t_i)|}
 \le C r_i^{\rm imp}\sqrt{B(t_j)/B(t_i)},\qquad
 \sum_i r_i^{\rm imp}\lesssim k . \tag{L.51}
\] The constants are independent of fixed sufficiently large \(L_0\)
eventually.

\textbf{Proof.} The exceptional contribution divided by \(k\) is at most
\(C D^{1.99}\log D\sqrt{1+H}/(D\sqrt k)=o(1)\) by (L.1). Each discarded
draw supplies at most two destinations. The highest bad class in the
mass estimate plays no role here.

Use \(M=L_q\) along the entire history up to this row\textquotesingle s
cap, including any retained part. By (L.15), (L.27), (L.33) and the
ordered squares, \[
 M(t)\lesssim M(v)\ (v\le t),\quad D\int dt/M\lesssim1,\quad
 cD^2\le M\lesssim (1+H)B,\qquad D(1+H)^2/\inf M=o(1). \tag{L.52}
\] Indeed filling the largest squares first with bounded weights gives
\(M\lesssim (1+H)B+D(1+H)\). Ordinary targets have \(M\asymp B\) on each
contributing base by (L.28). Also \(kn_o\lesssim_P k/D=o(D^2)\) by
reset, (L.12) and \(\int(l_++F)\lesssim1\). The last ratio is
\(O_P(k/D^3)\).

The base has capped on \(i\) while waiting, so \(i\) is its unique
leader. Before cap, \(\xi=u_i^2\le1-\gamma\) and \[
 Z^2\asymp M,\qquad b_i\asymp1,\qquad |y_i|\gtrsim\sqrt D,\qquad
 |n_p|\lesssim\sqrt{D b_p}\quad(p\ne i,\ p\le k). \tag{L.53}
\] Use Lemma 5 and (L.23) on the transverse sum, the complement estimate
just obtained and the fixed gap for the upper bound. These estimates
hold also on the prescribed replacement of Lemma 6 with half the gap. In
(L.21) the background enters as \(u\cdot\nabla V\), so there is no
division by small coordinates. The ambient kernel first derivative is
Hölder of exponent \(1/2\) by the arcsine formula. A direction error
\(\epsilon\) therefore costs at most \(Ck(\epsilon+\sqrt\epsilon)\) per
time in log scale. Integration and the polynomial floors preserve
(L.53).

We need the two-sided row Hessian bound \(C/B\) for the contribution of
\(V\). Smooth only \(J_4\) in the test field \(V\) outside
\([-1/2,1/2]\) by an even extension with four bounded derivatives,
keeping \(f_j\), all moment paths and cuts fixed. By the sign tail in
Appendix J Lemma 2, (L.16) and Appendix A (A.4), the errors in value,
ambient first derivative and spherical derivatives through order two are
at most \(Ck e^{-c/Q_b}\). This beats every fixed inverse power of \(k\)
since \(B/s_c\gtrsim H^2\). For the smooth quotient \(A_p=V_p/u_p\) pair
sign \(p\) as in Appendix K (K.43) to obtain the integral against
\(\nu\) of \[
 \frac{w_p^2}{2}\int_{-1}^1 J_{4,\rm sm}''\left(\sum_{j\ne p}u_jw_j+s u_pw_p\right)\,ds . \tag{L.54}
\] Its value costs \(C/B\) by the quadratic bound for the second
derivative, sign averaging and (L.16). Its integrated second derivative
in \(u_j\) costs \(C\int w_p^2 w_j^2d\nu\le C/B\), including \(j=p\).
Evenness therefore gives \(|\partial_{u_j^2}A_p|\le C/B\) through zero.
The ambient Hessian beyond \(\operatorname{diag}A_p\) has entries
bounded by \(C|u_pu_j|/B\), giving the operator bound by Cauchy-Schwarz.
Transfer back by the spherical estimates and Appendix J (J.41). The
smoothed prescribed test changes the response by a negligible
coefficient times the impulse by Lemma 6 and (L.50), using the original
Hessian for changes of direction. The ambient first derivative estimate
also preserves the log scale comparison.

On this test \(Y_1=y_i^2\exp(C\int_0^t ds/B)\) satisfies
\(Y_1'\ge c\xi Y_1\) with favourable jumps by (L.22), (L.54). For
\(w\le t\), \(\xi(w)\lesssim Y_1(w)/M(t)\) by (L.52), (L.53). Thus
\(\int^t\xi^2\lesssim Y_1(t)/M(t)\lesssim1\) and log integration gives
\(\int^t\xi\lesssim1+H\).

For an impulse before cap use dots for variations in its amplitude,
freezing the times and coefficients. Put \(P_y=3/y_i^2\) and
\(L_\perp=\sum_{p\ne i}|n_p\dot n_p|\) including the complement. The
impulse \(-T_Ye_j\) changes direction by \(-e_j+u_ju\) and log length by
\(-2u_j\). Choose \(\dot n(v)=-Z(v)e_j\), giving precisely this
direction variation, \(\dot P_y(v)=0\) and initial variation \(-u_j\) of
\(\log(|Y|/Z)\). The unprojected equation is \[
 n_p'=[d_p^*+(a_p-p_p)G_4(u_p)-A_p]n_p . \tag{L.55}
\] The teacher term is absent off span. Differentiation follows by
subtracting the integral equations on each piece and using bounded
derivatives inside the gap for fixed dimension. Since
\(n_i^2=3b_i/P_y\), differentiating \(Z^2\) and the direction squares
gives \[
 |\dot Z/Z|+\sum_{\rm all}|\dot U_p|
 \lesssim L_\perp/M+M\xi^2|\dot P_y| . \tag{L.56}
\] We derive the inequalities of Appendix K (K.44) under (L.52), (L.53),
\[
\begin{aligned}
 (|\dot P_y|)'&\le C(F+1/B)|\dot P_y|+C L_\perp/M^2,\\
 L_\perp(t)&\le C\sqrt{M(v)D}\,b_j(t)/\sqrt{b_j(v)}
 +CM(t)D\int_v^t (L_\perp/M^2+\xi^2|\dot P_y|)\,dw .
\end{aligned} \tag{L.57}
\] For \(N=\sum_{p\ne i} n_p^2\asymp M\) the main reciprocal term is
\(-6b_i(a_i-p_i)(1-\xi)G_4(\sqrt\xi)/(\xi N)\). The coefficients
\(\binom{2r}r4^{-r}/(2r+1)\) for powers \(\xi^{r-1}\), \(r\ge1\), of
\(G_4(\sqrt\xi)/\xi\) decrease, so multiplication by \(1-\xi\) gives a
decreasing function. At fixed \(N\), \(\xi\) decreases with \(P_y\),
giving a nonpositive derivative of the main term since \(a_i-p_i>0\). At
fixed \(P_y\) its derivative in \(N\) costs \(C/M^2\). The remaining
term \(2P_y(A_i+f_i)\) uses (L.56) times \(CP_y/B\) and
\(P_y\lesssim1/D\), \(P_y\xi\lesssim1/M\), \(M/B\lesssim1+H\). In
particular \(P_y/(BM)\lesssim M^{-2}\). The cut multiplier on
\(\dot P_y\) is \(b_i^+/b_i^-\le1\), where the superscripts indicate
outgoing and incoming limits.

For transverse teachers variation of the numerator in \(G_4\) adds
homogeneous rate \(O(D/M)\) of bounded integral. The normalization and
\(A_p\) variations cost at most
\(C(D/M+1/B)(L_\perp/M+M\xi^2|\dot P_y|)\le CD(L_\perp/M^2+\xi^2|\dot P_y|)\)
in log rate. The complement uses only \(A_p\). Variation of constants
bounds the forced part by \(C|n_p(t)|\) times the last integrated bound,
valid at zeros by the linear equation. The homogeneous impulse in \(j\)
costs \(CZ(v)\sqrt{b_j(t)/b_j(v)}\) by (L.12), (L.55), integrable excess
and negligible log losses. Multiply by \(|n_p(t)|\) and sum using
(L.53). This proves (L.57).

For \(I(t)=\int_v^t L_\perp/M^2\) we have \(|\dot P_y|\le CI\) and
\(\int_v^t\xi^2 I\le CI(t)\). Gronwall\textquotesingle s inequality in
\(D\,dt/M\) gives \[
 I(t)\lesssim\sqrt{M(v)D}\int_v^t\frac{b_j(w)}{\sqrt{b_j(v)}M(w)^2}\,dw
 \lesssim\sqrt{M(v)}M(t)^{-3/2}. \tag{L.58}
\] Before source hit the relative cost is at most
\(C_{L_0}H\sqrt{D/M(t)}=o(1)\) since \(v\ge t_j\). On the learned part
\(\int b_j(w)^2dw\lesssim b_j(v)\) by integrating the squared minimum of
\(Cb_j(v)\) and \(C/(1+w-\sigma_j)\). Use
\(\int_v^t M^{-4}\lesssim1/(D M(t)^3)\) by (L.52) and Cauchy-Schwarz.

The leader log variation costs \(CM(t)\xi(t)I(t)\) by
\(n_i^2=3b_i/P_y\), and transverse variation divided by \(Z\) costs
\(C(\sqrt{M(v)/M(t)}+DI(t))\) by the scalar integration above. The
derivative of \(2J_4(u)-uJ_4'(u)\) in \(u^2\) is \(O(u^2)\) inside the
fixed gap. Thus (L.22), (L.54), (L.56) bound the varied log length ratio
rate by \[
 C(\xi+D/M)(L_\perp/M+M\xi^2 I). \tag{L.59}
\] The direct part of \(\int\xi L_\perp/M\) costs
\(C\sqrt{M(v)D(1+C_{L_0}H)}/M(t)\) by the two square integrals, its
remainder \(CDI(t)(1+H)\). The \(DL_\perp/M^2\) integral is \(DI(t)\).
The other terms use \(M(w)I(w)\lesssim\sqrt{M(v)/M(t)}\) and
\(\int\xi^2\lesssim1\). By (L.52) all these costs, including the initial
variation, are bounded by \(C\sqrt{M(v)/M(t)}\). This bounds the
relative response since \(Y=(|Y|/Z)n\).

Take \(t\) at cap. From cap to switch use the constant estimate (L.47),
also for impulses occurring there. Forward comparison gives (L.51) on
ordinary targets. Otherwise \(M(v)\lesssim(1+H)B(t_j)\) and
\(M(t)\gtrsim D^2\gtrsim B(t_i)D^2/k\). This proves (L.51) without any
lower bound on time since cap. \(\square\)

\subsection{Separation and damping of the odd output}

\textbf{Lemma 8 (response equation).} Put \(\Omega_i=e_i^T\Omega\),
\(W_i=\int_0^{u_f}|\Omega_i|\). The odd output admits the representation
(L.63) below by scalar sources on the switched coordinates and a
residual satisfying (L.64). For fixed realized coefficients each
coordinate source has output only on its own coordinate. The response
\(\Omega^{(0)}\) to the residual \(r_0\) alone satisfies
\(\sup|\Omega^{(0)}|+\int|\Omega^{(0)}|\le k^C\sup|r_0|\) with exponent
independent of \(L_0\).

\textbf{Proof.} At \(t_i\) form a group from the pairs with a member
assigned to line \(i\) by then. Include each such pair once. Use such a
member as base throughout its past. No pair can contribute to two
different groups since the assigned chords persist and Lemma 6 gives
relative proximity to opposites. Both members leave the sampled
background together. A later assignment of the other member creates no
new state. Group mass in \(Y\) units is comparable to \(k^{-L_0}\) by
the omission and injection budgets. The omitted assigned mass on
unswitched lines is \(\le k^{1-L_0}\) and omitted unassigned mass
\(\le e^{-10A_c}\). After switch outside assignments to that line cost
in total at most \(k^{C(L_0)}e^{-10A_c}\) even after growth. Indeed the
remaining waiting duration is \(\le C_{L_0}H\) and after hit the
absolute pole log integral is \(O(1+H)\) by (L.15),
\(Z_i=b_i-g(a_i-p_i)\) and the age bound. At switch place the bases on
their signed axes without changing lengths. Continue with prescribed log
length rate \(l-Z_i-2V(e_i)\), writing \(\tilde p_i\) for their summed
squared lengths, zero before switch. The actual assigned log rate
differs by \(\le k^C e^{-A_c/2}\) by the field and chord tests. Twice
one member\textquotesingle s mass differs relatively from pair total by
\(O(k^CE_1)\). Unassigned partners cost at most the unassigned budget.
This gives the estimate of Appendix K (K.51), \[
 \sup_{t\ge t_i}|\tilde p_i-p_i|\le k^{C(L_0)}e^{-A_c/2}+k^CE_1,\qquad
 {\rm TV}\,\tilde p_i\lesssim1 . \tag{L.60}
\] For variation, \(\tilde p_i\) is zero before the switch. From \(t_i\)
onwards the derivative difference between jumps is bounded by a constant
times the displayed error plus \(k^Ce^{-A_c/2}\). Its integral over
\(O(k)\) time is negligible. Add switch and injection jumps and use
(L.38).

By reflection the transverse pole Hessian is diagonal with entries
\(d_p^*-(b_0-\delta)(a_i-p_i)+O(1/B)\), \(p\ne i\), since the higher
axial contribution is \((2J_4(1)-J_4'(1))(a_i-p_i)\) and (L.54) gives
the two-sided background bound. The positive maximum has bounded
integral by (L.38) and \(g(p_i-a_i)=Z_i-b_i\). Initial transverse
discrepancies have summed squared norm \(\le k^{C+1-L_0}E_1^2\) by Lemma
6, hence discarding them costs \(\le k^{C-L_0/2}E_1\) in output by
bounded propagation and coupling norm \(O(\sqrt k)\). Here \(C\) is
independent of \(L_0\).

The radial rate equals the log length rate, so the fixed-coordinate
quotient \(\langle e_i,X\rangle/|Y|\) in (L.48) has derivative
\(-2\Omega_i\) at either sign since \(T_Ye_i=2|Y|e_i\). Its output is
twice the quotient times squared length, and the proportions stay fixed.
With the sum over group bases at switch set \[
 c_i^{\rm sw}=\frac{\sum |Y|\langle e_i,x_{\rm pair}\rangle}{\sum |Y|^2},\qquad
 f_i^{\rm sw}(t)=2\tilde p_i(t)\left(c_i^{\rm sw}-2\int_{t_i}^t\Omega_i\right)
 \quad(t\ge t_i),\qquad J_i=|c_i^{\rm sw}|+W_i . \tag{L.61}
\] Sources vanish earlier and for missing switches. Their supremum plus
variation including switch is \(\le CJ_i\) by (L.60) and the definition
of \(W_i\).

For the background use Appendix K (K.54), the operator on unscaled
labels \[
 {\bf1}_{\{\text{retained at }t\}}\, T_{Y(t)}P_Y(t,v)T_{Y(v)},\qquad v\le t. \tag{L.62}
\] Terminal retention implies retention throughout. In sample units the
two degree-one factors and degree-zero propagator give exactly \(1/m\).
The cells used in Lemma 3 with both endpoints and cut sides specified
work for this operator. Indeed (L.47) and the polynomial radii bound the
kernel and endpoint speeds within pieces by \(k^C\). On common survivors
the integrated pole discrepancy and supremum relative trajectory errors
are \(\le k^C e^{-.3D}\) by Appendix J (J.50) as applied in Lemma 3.
Integrating the jointly Lipschitz Hessian of Appendix A (A.4) over the
common label sets gives the same bound up to powers of \(k\) for the
integrated Hessian discrepancy. The radial blocks in Appendix J (J.41)
cost at most a constant times mass times rotation angle for the change
of frame. Apply (L.50) here to the propagator. Endpoint fragments cost
polynomial times length and terminal indicators agree. Use deterministic
representatives satisfying the retained bounds. Two \(1/4\) sphere nets
add \(O(d)\) in log count. Hoeffding\textquotesingle s inequality at
\(e^{-D/5}/10\) has exponent \(\gtrsim e^{.6D}/k^C\), beating this and
the cell count for large \(P\). The operator norm is at most twice the
bilinear net supremum. Interpolation gives error \(\le e^{-D/5}\)
simultaneously, hence output error \(\le e^{-D/5}U_0\) against the
realized input.

Take the orthogonal sum of vector \(L^2\) on the Gaussian labels,
\(e_i^\perp\) for each line and the Euclidean coefficient space. Use
homogeneous blocks \(\mathcal A\) equal to the retained Hessians, exact
switched transverse Hessians and zero, and coupling \(\mathcal V\) with
blocks \(T_Y,\sqrt{\tilde p_i}(I-e_i e_i^T),2I/\sqrt{a_*}\). Inactive
blocks are zero, freezing deleted states. The forced transverse
equations combine this way because the lengths have constant proportions
and the forced solution per initial length is common. A grouped pair
enters (L.61) with its physical difference, which includes the entire
earlier response. Thus with zero initial state \[
 \mathsf X'=\mathcal A \mathsf X-\mathcal V\Omega,\qquad
 \mu^2\Omega=\mathcal V^*\mathsf X+\sum f_i^{\rm sw}e_i+r_0 . \tag{L.63}
\] Solve the first equation for the actual input and define \(r_0\) by
the second, including both limits at changes of representation. We
obtain \[
 \sup |r_0|\le k^{C(L_0)}E+
 [k^{C+1-L_0}+k^{C-L_0/2}
 +k^{C(L_0)}(e^{-cA_c}+e^{-D/5}+E_1)]U_0 .
 \tag{L.64}
\] Indeed initial coefficient offset and integrated direct coefficient
error cost \(k^CE\). Each omitted pair costs its mass times \(Ck^CE_1\)
by Lemma 6. This and the discarded transverse cost above use no radius
conversion. For switched bases compare against the actual difference. By
(L.49) and the chord and log length comparisons the integrated relative
error before conversion is bounded by \(k^C[E+(e^{-cA_c}+E_1)E_1]\). The
Hessian error is \(k^C e^{-cA_c}\) by Appendix A (A.4) and multiplies
the actual difference, and the change in \(T_Y\) multiplies the input.
The Taylor remainder in the output is quadratic in the difference.
Radial propagation cancels in quotient units. Transverse conversions
between pole radii cost at most \(k^{C(L_0)}\) by the waiting duration
and learned log integral used for outside arrivals. Summing with mass
\(O(k)\), using \(E_1^2=E_1 E+E_1 U_0\) and adding the sampling error
proves (L.64). No conversion factor multiplies the two negative powers
from omissions and discarded data.

Freeze all coefficients and sources. Substitution gives a bounded linear
integral equation with unique absolutely continuous state by iteration.
A coordinate reflection \(R_e\) acts on label states by
\(\mathsf X(q)\mapsto R_e\mathsf X(R_e q)\) and on finite blocks by
\(R_e\). All cuts are invariant, \(\mathcal A\) commutes with these
actions and \(\mathcal V\) intertwines them. Uniqueness under
reflections fixing \(e_i\) forces a source on \(i\) to have output only
on \(i\). The upper bound for \(\mathcal A\) has positive part of
bounded integral by (L.38), (L.16) and the transverse estimate above.
For residual input alone drop the nonpositive feedback
\(-\mathcal V\mathcal V^*/\mu^2\) in the state energy and use
\(\|\mathcal V\|\lesssim\sqrt k\) and duration \(O(k)\). This gives the
residual bound independently of \(L_0\). \(\square\)

\textbf{Lemma 9 (gain at one line).} With the sources and coefficients
of Lemma 8 fixed, the output \(\Omega^{(i)}\) due to \(f_i^{\rm sw}e_i\)
alone satisfies \[
 \int_0^{u_f}|\Omega_i^{(i)}|\le C(1+H)J_i/k .
 \tag{L.65}
\] The constant is independent of fixed sufficiently large \(L_0\)
eventually.

\textbf{Proof.} We use the energy calculation of Appendix K (K.57) to
(K.64). Work from \(t_i\) including the initial atom. Put
\(v=\mathcal V e_i\), \(a=\|v\|^2\). Since \((I+uu^T)^2=I+3uu^T\), \[
 a=4/a_*+B+kn_o+3b_i+\sum_{j\ne i}\tilde p_j
   =\sum_j a_j+O(1)\asymp k .
 \tag{L.66}
\] Indeed the difference is
\(4/a_*+3b_i-l/2-p_i+\sum_{j\ne i}(\tilde p_j-p_j)\) with last sum
\(o(1)\) by (L.60) and the unswitched bound. Let \(Q\) be diagonal with
entries \((-d_p^*)_+\) on retained background coordinates \(p\), the
same with \((b_0-\delta)(a_j-p_j)_+\) added on switched transverse pole
\(j\), and zero on unused blocks and the coefficient. Then \[
 \mathcal A=-Q+\mathcal A_1,\qquad
 \int\|\mathcal A_1\|\lesssim1,\qquad
 \int\|Q^{1/2}v\|^2\lesssim k(1+H).
 \tag{L.67}
\] The remainder costs \(C(D_++F+1/B+\max_j(p_j-a_j)_+)\) by (L.16), the
two-sided estimate from (L.54) and the transverse pole formula,
integrable by (L.15), (L.38). The principal components in the square
integral cost \(Ck\int|d_i^*|\). The background term \(Y_i u\) costs
\(C\int b_i\lesssim k\) by bounded rates and duration. The additional
sum is bounded by \(C\sum_j\int_{t_j}^{u_f}\tilde p_j|a_j-p_j|\) over
observed switches. For each waiting portion use \(\int p_j\lesssim1\)
from backward decay and (L.60), including a missing hit. Afterwards use
(L.15). This gives \(O(k(1+H))\) regardless of switch spacing.

We next show \[
 {\rm TV}\,a\lesssim k,\qquad dv=d\mathfrak m+w\,dt,\qquad
 \|d\mathfrak m\|_{\rm TV}\lesssim\sqrt k,\qquad
 \int\|Q^{-1/2}w\|^2\lesssim k(1+H) .
 \tag{L.68}
\] The inverse is used only on the range. Variation of \(a\) uses the
first expression in (L.66), (L.38), (L.60) and bounded positive
variation of \(n_o\) by (L.12) and \(\int(l_++F)\lesssim1\), with only
downward cuts. Switch jumps of \(v\) cost \(O(k^{1-L_0/2})\). Deletion
jumps cost at most twice the sum of square roots of deleted masses,
negligible by the separate score cost and Cauchy-Schwarz over the grid.

The log derivative of \(\sqrt{\tilde p_j}\) after switch is
\(l-Z_j-2V(e_j)\). Its negative part costs \(O(\sqrt k)\) in combined
variation by (L.38) and the \(V\) bound. For \(j\ne i\) put in \(w\) on
coordinate \(i\) of that pole the term \[
 \sqrt{\tilde p_j}\min\{(l-Z_j)_+,g(a_j-p_j)_+\}.
 \tag{L.69}
\] Since \(l-Z_j=l-b_j+g(a_j-p_j)\) the rest costs \(O(\sqrt k)\) by
\(\int(l_++F)\lesssim1\). The inverse square cost of (L.69) is at most
\(C\tilde p_j(a_j-p_j)_+\) since \(b_0>\delta\). This was integrated in
(L.67).

On retained labels \(Y_i u\) has derivative in label norm
\(\lesssim\sqrt{b_i}\) by (L.11) and bounded angular speed. From \(t_i\)
the waiting cost is \(O_{L_0}(H)=o(\sqrt k)\) and the learned cost
\(O(\sqrt k)\) by age and duration. For \(|Y|e_i\) differentiate the
norm and use \(|Y|\gtrsim\sqrt B\) and \(\|Y_j^2\|_{L^2}\lesssim b_j\)
by (L.16) and Gaussian fourth moments. Its derivative norm is bounded by
\[
 C\sqrt k F+C B^{-1/2}
 \left(\sum_j b_j|d_j^*|+kn_o|l-c_o|\right).
 \tag{L.70}
\] Between cuts the teacher sum equals
\(-B'/2+2\sum b_j(d_j^*)_++O(BF)\) by (L.12). Dividing by \(\sqrt B\)
makes the first integral the continuous drop of \(\sqrt B\), bounded
above by its initial value since all jumps are down. The rest costs
\(C\sqrt k\int(D_++F)\). For the complement replace \(1/\sqrt B\) by the
larger \(C/\sqrt{kn_o}\) using (L.15) and repeat with \(l_+\). This
proves (L.68).

Write \(f=f_i^{\rm sw}\), \(\mathsf X\) for the single-source state and
\(y=\mathsf X+vf/a\). By diagonality
\(\mu^2\Omega_i^{(i)}=\langle v,y\rangle\). Its state equation is \[
 dy=(\mathcal A-vv^*/\mu^2)y\,dt+d(vf/a)-\mathcal A vf\,dt/a .
 \tag{L.71}
\] By (L.66), (L.68) we have
\(\operatorname{TV}(1/a)\le(\inf a)^{-2}\operatorname{TV}a\lesssim1/k\).
The forcing in (L.71) is a measure of variation \(O(J_i/\sqrt k)\) plus
\(Q^{1/2}g_1\,dt\), where \(g_1=(Q^{-1/2}w+Q^{1/2}v)f/a\) and
\(\int\|g_1\|^2\lesssim J_i^2(1+H)/k\). This follows by the product
rule, charging jumps of the product by suprema times variations, and
using (L.67) for \(\mathcal A_1\). Pair with \(2y\), drop the negative
feedback and absorb half the \(Q\) dissipation by
Young\textquotesingle s inequality. Each squared norm jump costs at most
twice the supremum norm times the jump size, including the initial
shift. An integrating factor for \(2\|\mathcal A_1\|\) thus bounds the
supremum square plus integrated dissipation by
\(C\sup\|y\|J_i/\sqrt k+C J_i^2(1+H)/k\). Absorb the first term and
subtract the shift using (L.67) to obtain \[
 \sup\|\mathsf X\|^2+\int\|Q^{1/2}\mathsf X\|^2\lesssim J_i^2(1+H)/k .
 \tag{L.72}
\] Differentiate \(\langle v,\mathsf X\rangle+f\). The state is
continuous. The damping is \(-a\Omega_i^{(i)}\,dt\) and the remaining
variation is at most \[
 C(J_i+\sqrt k\sup\|\mathsf X\|)+
 (\|Q^{-1/2}w\|_{L^2}+\|Q^{1/2}v\|_{L^2})\|Q^{1/2}\mathsf X\|_{L^2}
 \lesssim(1+H)J_i .
 \tag{L.73}
\] Integrate the absolute value inequality starting at zero before the
source atom. Since \(a\gtrsim k\), this proves (L.65). \(\square\)

\subsection{Summation and entry}

\textbf{Lemma 10.} For sufficiently accurate direct errors the
provisional odd stop cannot occur up to the end of Lemma 3. Both
original losses reach \(o(1)\) within \(O(\log d+k^{100})\) original
time.

\textbf{Proof.} Freeze all functions on the response prefix. For
observed switches put \[
 D_0=E+\sup|r_0|+k^{-N'}U_0,\qquad Z_i^{\rm sw}=\sqrt{B(t_i)}J_i. \tag{L.74}
\] In (L.61) the approximation of \(x_{\rm pair}(t_i)\) from Lemma 6 is
\[
 -\int_0^{t_i}P_Y(t_i,v)T_{Y(v)}\Omega(v)\,dv . \tag{L.75}
\] A source at \(t_i\) has zero output earlier by uniqueness, and its
endpoint value has zero Lebesgue integral. Thus only strictly earlier
sources enter, besides the residual and approximation error, even at
simultaneous switches. The realized sources may depend on the solution.
We use linearity only after fixing them. The residual contributes
\(\le k^C\sup|r_0|\) in relative units by (L.47) and Lemma 8. Integrate
(L.51) against (L.65) for the other inputs, using coordinate separation,
then take the convex average of the fixed-coordinate quotients in
(L.61). This loses no inverse group mass. Also
\(W_i\le k^C\sup|r_0|+C(1+H)J_i/k\). Absorb the last term into \(J_i\)
and multiply by \(\sqrt{B(t_i)}\) to get \[
 Z_i^{\rm sw}\le k^C D_0+\frac{C(1+H)}k r_i^{\rm imp}
 \sum_{t_j<t_i} Z_j^{\rm sw}. \tag{L.76}
\] Order by switch time, breaking ties arbitrarily. The running sum
increases by at most \(k^C D_0\) plus the previous sum times
\(C(1+H)r_i^{\rm imp}/k\). The product of the resulting factors is at
most \(\exp(C(1+H)\sum r_i^{\rm imp}/k)=k^{O(1)}\) by (L.51). The floor
on \(B\) gives \(J_i\le k^C D_0\). Summing all single-source norms and
the residual bound gives \(U_0\le k^{C_3}D_0\) also for an empty switch
set. The exponent is independent of \(L_0,N'\) by Lemmas 6 to 9.

Choose \(N',N_r>C_3+5\), reserving spare powers for summing and
weighting the errors of Lemma 6. Take \(L_0\) large enough that the
first two coefficients in brackets in (L.64) sum to at most
\(\tfrac12 k^{-N_r}\). For this fixed choice the rest fit the same bound
since \(A_c/H\to\infty\) and \(E_1\le d^{-J}+Ck d^{-H_{\rm stop}}\).
Therefore \[
 U_0\le k^{C_3}\big[(1+k^{C(L_0)})E+(k^{-N_r}+k^{-N'})U_0\big],\qquad
 U_0+\sup|\Omega|+\max_{\rm pairs}\sup |x_{\rm pair}|/|Y|\le k^{C(L_0)} E . \tag{L.77}
\] For the second inequality absorb the \(U_0\) term, use Lemma 6 and
then (L.4) with total mass \(O(k)\) and the integrated offset equation.
In particular sampling the response operator costs a multiple of the
input, allowing \(E\) arbitrarily small compared with the even
comparison tolerance.

From \(u_f\) compare the run with its image under negation and
interchange of partners and negation of the coefficient offset. This is
an isometry preserving (L.5) and the direct error bounds. Starting
distance and relative errors are \(\le k^{C(L_0)}E\) by (L.77) and the
offset equation, or by reset precision if \(u_f=0\). On the remaining
\(O(D)\) learning segment the global absolute reference potential and
upper negative row Hessian are \(O(1)\) by (L.11), (L.15), the teacher
estimate in Lemma 6 and (L.17) after dropping the favourable projected
term. The actual correction by (L.8) costs
\(O(e^{-2A_c}+\sqrt k e^{-A_c}+d^{-H_{\rm stop}})\). During continuation
the reference integral is \(O(1+H)\) by (L.37) and the correction
integrates to at most \[
 C k^{100}(\xi+\sqrt{k\xi}+d^{-H_{\rm stop}})=o(1),\qquad
 \xi=C(\sqrt k e^{-A_c}+e^{-D/5}). \tag{L.78}
\] Stop distance and maximum relative error at \(d^{-L_{\rm sym}}\) for
\(L_{\rm sym}>\max(T,H_{\rm stop})+10\). In (L.7) the nonlinear
coefficient then integrates to \(o(1)\). Young\textquotesingle s
inequality with coefficient reciprocal to one plus duration costs at
most one in integrated square coefficient. Integration first of distance
then of each relative inequality costs \(d^{O_P(1)}\) on initial errors
and direct precision, including \(\exp(O(D))\). By (L.4) the odd vector
is at most \(C(1+\sqrt k)\) times symmetry distance since it changes
sign under the isometry. Choose \(J\) and then \(H_{\rm err}\) large
enough to improve both stops and exclude contact strictly. The
truncation at \(t_e\) can be made anew for every proposed contact,
including during continuation. Hence Lemma 3 applies through entry. For
absolute values the direct precision alone suffices. At the final
comparison time both original losses are \(o(1)\) by (L.5). \(\square\)

\subsection{Accuracy and training observations}

\textbf{Lemma 11 (last unit).} In original units take \[
 T>\max\{101,1+3(1+A)/2\},\qquad
 2H_{\rm err}>T+5,\qquad H_{\rm err}>2+3(1+A)/4 \tag{L.79}
\] in addition to the entry precisions. Then part 2 of Theorem 1 holds.

\textbf{Proof.} The gradient inequality from the theorem of Appendix G,
used in Appendix K Lemma 12 before (K.72), holds for arbitrary finite
width and \(1\le k\le d\) with \(\kappa=\max(1,c_+,1/c_-)\). The
threshold theorem used there has exactly the models (L.2) with the
linear coefficient trained in the ReLU case. Weakening the absolute
exponent \(1/4\) to \(3/4\) gives \(\|\nabla L\|\ge c' k^{-3/4}L^{3/4}\)
for \(L\le c\) in both models. Entry below \(c/2\) occurs within
\(O(\log d+k^{100})\) by Lemma 10. On \(a=d^{-A}/2\le L\le c\), (L.6),
(L.79) give \[
 |\mathfrak e|\le C d^{1/2-H_{\rm err}}\le\tfrac12 c'd^{-3/4}a^{3/4},\qquad
 \dot L\le-\|\nabla L\|^2/2\le-c_1 d^{-3(1+A)/2}. \tag{L.80}
\] Pair directly with the gradient. If necessary the lower level is
reached in \(O(d^{3(1+A)/2})\) time. Integrating from the left endpoint
of any proposed upward excursion excludes it. More than one unit remains
by (L.79). \(\square\)

\textbf{Lemma 12 (observations and steps).} For sufficiently large fixed
\(C_{\rm emp}\) part 3 holds.

\textbf{Proof.} Apply Appendix K Lemma 13 to (L.2). Its proof is finite
dimensional for any sample and width. Both velocity sets are locally
bounded and upper semicontinuous with compact convex nonempty values, by
the incident cell gradients for the smaller inclusion and the closed
slope intervals and affinity in slopes for the larger. The row
derivative tends to zero at a zero row. Local solutions follow by limits
of Euler polygons. On the zero set of an absolutely continuous
preactivation its derivative vanishes almost everywhere, so every
admitted gradient gives the same chain-rule pairing. Thus
\(\dot L_n=-\|\dot\Theta\|^2\) and the path length through time \(t\) is
at most \(\sqrt{tL_n(0)}\), permitting continuation at every finite
endpoint.

The proof of Appendix K Lemma 14 uses only \(k\le d\), (L.6) and the
last unit. In detail take \(K_s>H_{\rm err}+10\),
\(n_0=\lceil d^{2K_s+16}\rceil\). By Appendix K (K.73), (K.74) on one
observation event the empirical means of \[
 F_1(a^TX)(w^TX)s(v^TX),\quad F_1(t)\in\{|t|,t_+,t\},\quad
 s\in\{\operatorname{sign},{\bf1}_{(0,\infty)},1\} \tag{L.81}
\] differ from expectations by at most \(d^{-K_s}\) simultaneously for
all unit \(a,v,w\), all \(n\ge n_0\) and all allowed slopes at zeros.
This estimate concerns only standard Gaussian inputs. Its truncation at
\(|X|\le d\) controls the tails on all dyadic prefixes by the maximal
second moment bound. Nets of mesh \(d^{-2K_s-12}\) include the band of
width \(d\) times mesh about each kink, so arbitrary choices there are
covered. The initial concentration exponent of order \(d^4\) dominates
the log net size \(O_{K_s}(d\log d)\) and the polynomial factor from
summing over sample sizes.

Combine linear terms first. The absolute coefficient sum in unit
features is at most \(S_{\rm real}+2c_+k+|b-b_{\rm in}|\), independently
of \(b_*\). The row derivative along unit \(w\) is
\(|z|[(u^Tw)F_1(u^TX)+(w^TX)s(u^TX)]\) for the corresponding activation
and slope. The radial feature uses equal slope and multiplier directions
\(u\) in (L.81) and the coefficient uses \(s=1\). Hence on
\(S_{\rm real}+|b-b_{\rm in}|\le d^4\) the gradient errors are
\(\le d^{-H_{\rm err}-2}\) in relative row or absolute coefficient
units. The zero row derivative vanishes.

On this region use the speed and Lipschitz exponent \(p\) of Appendix K
(K.76). For two configurations at distance \(J_d\) the row gradient
difference is at most \(d^p(|z_j-\tilde z_j|+|\tilde z_j|J_d)\) and the
coefficient difference at most \(d^p J_d\). Indeed the residual
difference is bounded by \(C(1+d^2)J_d|X|\). In the row derivative
difference the extra cost on sign disagreement is bounded by the smaller
length times \(C|X|\). The disagreement angle divided by \(\pi\) gives
its probability independently of \(|X|\), and smaller length times chord
is at most row distance. Integrate using \(\mathbb E|X|^2=d\) and sum
squares using the mass bound. These estimates give polynomial bounds
\(d^p\) also for full speeds, relative row speeds and absolute
coefficient speeds, including empirical speeds by the gradient
comparison.

Choose \[
 C_{\rm emp}>\max(2K_s+16,2p+H_{\rm err}+4). \tag{L.82}
\] Interpolate each step linearly through the first grid point at or
beyond \(d^T\). Before exit the displacement in array norm and relative
to each starting nonzero row is \(\le d^{p-C_{\rm emp}}\). Zero rows
stay zero and other lengths stay within a factor two. Evaluating the
population gradient at an interpolated point adds
\(O(d^{2p-C_{\rm emp}})\) in the required units. Thus flows and
interpolations obey (L.3) up to exit, excluded by (L.6). Since
\(0\le d^T-d^{-C_{\rm emp}}\lfloor d^{C_{\rm emp}+T}\rfloor<d^{-C_{\rm emp}}\),
Lemma 11 covers the step index and the flow endpoint. All observation
tests are simultaneous. This proves Lemma 12 and Theorem 1. \(\square\)

\subsection{Order of constants}

The probability event is the intersection of the simultaneous
initialization tests of Lemmas 2, 3 and 8 and, for part 3, the
independent observation event of Lemma 12. There is no union over force
paths. The table uses \(C,c\) for the fixed bounds in the respective
estimates.

\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.0800}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2800}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.6400}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Order
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Constants
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Choice
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & \(B_0,c_-,c_+,R\) & Fix the data bounds and ratio. \\
2 & Moment bounds, \(h_0,h\) & Use Appendix J Lemma 3, (J.10) to (J.22).
Fix the box and excursion floors first, then \(h_0\) for product damping
and (L.20) here, then \(h\) for absorption in (J.22) there. Fix (L.15)
and the backward estimate. \\
3 & \(\gamma_0,\gamma,L_{\rm clk},c_0\) & Use the \(.12\) and \(.04\)
margins in (L.20) and fit the entry cap inside the larger cap after
propagation. Take the clock constant large by (L.15), (L.26) with
\(\epsilon_1<.1\), then \(c_0\) small by Appendix J (J.29). \\
4 & \(K,\eta,L_{\rm cut}\) & Dominate (L.16), (L.17), take
\(CK\eta L_{\rm clk}<1/2\) and \(\eta L_{\rm clk}\) small for the cubic
estimate. Take the cutoff exponent large for (L.23) and Lemma 6 using
the polynomial factor floors and fixed cap gap. A factor two at reset
and fixed reserve in (L.45) suffice here. \\
5 & \(\eta_o,C_b\) & Choose the initial cuts and settling time under the
preliminary margins of Appendix J Lemma 6, (J.35) to (J.38). \\
6 & \(\mu_1,\epsilon_1,\delta_1,\varepsilon',\kappa_R\) & Take
\(R\mu_1<.01\), fit the bin of (L.35) and make its leading coefficient
less than one. Require \(\delta_1<\varepsilon'\) and
\(1.5(1+\epsilon_1)/(1-\varepsilon')<1.51\). Reserve a smaller saving
than both leading margins of Appendix J Lemma 17. \\
7 & \(\rho_1,\varepsilon,\varepsilon_s,R_{\rm test}\) & Take the first
three small for (L.26), (L.35) and the \(361/375\) margin. Take the last
large for the counts and reciprocal error. \\
8 & \(\alpha,b_{\rm cut},\omega,c(b_{\rm cut}),\delta_0\) & Take
\(\alpha\) small for per-entry costs and \(10\alpha<\kappa_R/5\). Take
\(b_{\rm cut}\) small for (L.27), then small score fractions for cubic
bounds and bins, then \(\delta_0<c(b_{\rm cut})/4\) with
\(2\delta_0<\kappa_R/2\). \\
9 & \(K_+,K_{\rm end}\) & Choose the autonomous envelope large by
(L.37), then \(K_{\rm end}\) large for (L.44). \\
10 & \(C_0,C_1,L_{\rm rel},C_3,N',N_r,L_0\) & Fix propagation exponents
and \(L_{\rm rel}>C_1+10\) in (L.49). Fix the summation exponent in
(L.77), take \(N',N_r>C_3+5\), then \(L_0\) large for (L.64). The
factors \(C_{L_0}H/\sqrt D\) and \(C_{L_0}H/\sqrt k\) vanish for each
fixed choice. \\
11 & \(P\) & Take any sufficiently large fixed width exponent for
Appendix J Lemma 6, including (J.36) there, the maximum test, shift,
Gaussian unions and start precision, and for (L.62) here. For Corollary
1 also impose Appendix K Theorem 1(II). The complementary ratios
\(O_P(1/D)\) and \(O_P(k/D^3)\) vanish for fixed \(P\). \\
12 & \(A,T,H_{\rm stop},L_{\rm sym},J\) & Only now specify accuracy and
take \(T\) as in (L.79). Take \(H_{\rm stop}>30P+2\) large enough for
(L.49), (L.64), then \(L_{\rm sym}>\max(T,H_{\rm stop})+10\). Choose
\(J>P\) large enough to cover the stops and the \(d^{O_P(1)}\) losses in
Lemma 10. \\
13 & \(H_{\rm err},K_s,p,C_{\rm emp}\) & Impose reset and direct
precision and (L.79), then \(K_s>H_{\rm err}+10\), the speed exponent
and (L.82). Take \(d\) large after all fixed choices. \\
\end{longtable}
\endgroup

\section{One or two teacher neurons with any weights}\label{app:M}
\subsection*{Overview}
\addcontentsline{toc}{subsection}{Overview}

The continuum starts uniformly in direction. In the plane the stationary
measures with the inherited reflections form a finite set. In large
dimension we project onto the teacher plane and bound the excess mass of
a stationary measure by its second moment outside that plane. A
comparison along selected initial directions turns this bound into a
time estimate, even when the most favourable teacher changes. A
comparison in the joint output space then gives polynomial width. A
local gradient inequality gives convergence and permits small errors
throughout training.

\subsection{Models and results}

Let \(1\le k\le d\), let \(e_1,\ldots,e_k\) be orthonormal in
\(\mathbb R^d\), and complete them to an orthonormal basis. Subscripts
on a direction denote its coordinates in this basis. Let \(a_i>0\) for
\(i\le k\), \(a_i=0\) otherwise, \(A=\sum_i a_i\) and
\(V=\sum_i a_i e_i\). Write \(|\,\cdot\,|\) for Euclidean length or
absolute value and \(x_+=\max(x,0)\). Write \(z_l\) for student rows and
\(\Theta\) for all student parameters, including a linear coefficient
\(b\) in ReLU. For \(X\sim N(0,I_d)\) the student and teacher are \[
\begin{array}{c|c|c}
 &f_\Theta(X)&f_*(X)\\ \hline
 \text{absolute values}&\sum_l |z_l|\,|z_l^TX|&\sum_i a_i|e_i^TX|\\
 \text{ReLU}& b^TX+\sum_l |z_l|(z_l^TX)_+&
 b_*^TX+\sum_i a_i(e_i^TX)_+
\end{array}                                                     \tag{M.1}
\] where \(b_*\) is arbitrary. Train all parameters \(\Theta\) freely
with the Euclidean metric, summing squared lengths over rows. In ReLU
put \(b(0)=b_0=b_*+V/2\). Terms involving this coefficient are omitted
for absolute values. With independent copies \(X_1,X_2,\ldots\) of
\(X\), put \[
 \mathcal L=\tfrac12\mathbb E(f_\Theta-f_*)^2,\qquad
 \mathcal L_n=\tfrac1{2n}\sum_{\nu=1}^n(f_\Theta(X_\nu)-f_*(X_\nu))^2.
                                                               \tag{M.2}
\] A fit means equality of the functions. Zero population loss implies
this by continuity and full Gaussian support. Physical time is \(s\),
and a dot means differentiation in \(s\). Population flow is
\(\dot\Theta=-\nabla\mathcal L\).

In the continuum replace the row sum by integration over uniform
probability on \(\mathbb S^{d-1}\), with the corresponding \(L^2\)
metric on rows and the Euclidean metric on \(b\) when present. We use
the continuous representative in the label variable for the uniform
start. For \(0<S_0<\infty\) start at \(z(0,\omega)=\sqrt{S_0}\,\omega\).
At finite width use independent \(y_l\sim N(0,S_0 I_d/(md))\),
\(1\le l\le m\), independent of the input sequence. Use these same draws
in both models. Absolute values start with the \(m\) rows \(y_l\). ReLU
starts with the \(2m\) rows \(\pm y_l/\sqrt2\).

Let \(\mathcal G_n(\Theta)\) consist of the vectors obtained by formally
differentiating \(\mathcal L_n\) in (M.2) with independent slope choices
for each row and observation at a kink, in \([-1,1]\) for absolute
values and \([0,1]\) for positive parts. A zero row has zero
differential for its entire output. Empirical flows are absolutely
continuous solutions of \(\dot\Theta\in-\mathcal G_n(\Theta)\) almost
everywhere. We also consider the inclusion with \(\mathcal G_n\)
replaced by the closed convex hull of limits of gradients at nearby
differentiability points. Full batch descent uses
\(\Theta_{j+1}=\Theta_j-h_{\rm step}g_j\) with any
\(g_j\in\mathcal G_n(\Theta_j)\). All runs start as specified above. The
ReLU pairs are imposed only at initialization.

Put \(\mu=\sqrt{2/\pi}\) and let \(\ell=1\) for absolute values and
\(\ell=1/2\) for ReLU. Use normalized time \(t=\ell^2\mu^2s\). A prime
on a trajectory means differentiation in \(t\), and a prime on a scalar
function means differentiation in its argument. For a row put
\(r=|z|^2\), \(u=z/|z|\) when nonzero. Let \(M\) be the direction
measure weighted by \(r\), omitting zero rows, and \(S\) its mass. Write
\(\|\cdot\|_2\) for Gaussian \(L^2\) norm. Define \[
 \psi_u=|u^TX|/\mu,\quad F=\int\psi_v\,dM(v),\quad F_*=\sum_i a_i\psi_{e_i},
 \quad E=\tfrac12\|F-F_*\|_2^2,\quad h(u)=\langle F-F_*,\psi_u\rangle .
                                                               \tag{M.3}
\] These definitions apply to every finite nonnegative measure,
including zero. For such a measure a fit means \(E=0\). The spherical
gradient and Hessian are denoted by \(\nabla_s\) and \(\nabla_s^2\). A
stationary measure satisfies \(h=\nabla_s h=0\) on its support. A
stationary non-fit has in addition \(E>0\). Independent sign symmetry
means invariance under every coordinate reflection in the adapted basis.

\textbf{Theorem 1 (polynomial width and samples).} Fix \(B,\kappa\ge1\).
Suppose \(1\le k\le2\), \(\kappa^{-1}\le a_i\le\kappa\) for \(i\le k\),
and \(d^{-B}\le S_0\le Bd\). As \(d\to\infty\) the following hold.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For each fixed \(\eta>0\) the continuum reaches \(E\le\eta\) within
  \(O_{B,\kappa,\eta}(\log d)\) normalized time. For all sufficiently
  large \(d\) its loss tends to zero.
\item
  There is \(P=P(B,\kappa)>0\) such that at \(m=\lceil d^P\rceil\), with
  probability \(1-o(1)\) both population flows converge in parameters to
  exact fits. They reach physical losses at most \(2^{-584}k^{-110}\)
  for absolute values and one quarter of this for ReLU in polynomial
  time.
\item
  Keep \(P\) and \(m=\lceil d^P\rceil\) from part 2. For each fixed
  \(q>0\) there are \(T,H,C>0\) depending only on \(B,\kappa,q\). On one
  initialization event of probability \(1-o(1)\), in both models every
  absolutely continuous trajectory on \([0,d^T]\) from the given start
  satisfying almost everywhere \[
   \dot\Theta=-\nabla\mathcal L+\mathfrak e,\qquad
   |\mathfrak e_l|\le d^{-H}|z_l|,\qquad |\mathfrak e_b|\le d^{-H}       \tag{M.4}
  \] has \(\mathcal L\le d^{-q}\) throughout \([d^T-1,d^T]\). Errors may
  depend on the whole trajectory. With joint probability \(1-o(1)\),
  simultaneously for both models and every prefix
  \(n\ge\lceil d^C\rceil\), every flow for either empirical inclusion
  has \(\mathcal L\le d^{-q}\) at \(d^T\), and every full batch descent
  with step \(d^{-C}\) has this accuracy at index
  \(\lfloor d^{C+T}\rfloor\). Both inclusions admit global solutions. A
  prescribed single-valued slope rule is covered for solutions that
  exist.
\end{enumerate}

The failure bounds are uniform over admissible fixed data. The
initialization event may depend on the population problem.

\textbf{Theorem 2 (all initial masses).} For two teachers of arbitrary
positive weights the continuum loss tends to zero in \(d=2\). For each
\(K\ge1\) there is \(d_0(K)\) such that the same holds for all
\(d\ge d_0(K)\), all weights with
\(\max_{i\le k}a_i/\min_{i\le k}a_i\le K\) and all \(0<S_0<\infty\). For
\(k=2\), each fixed \(\kappa\ge1\) and each fixed \(\eta>0\), there are
constants \(C_\eta,d_\eta\) depending only on \(\kappa,\eta\) such that
for every \(d\ge d_\eta\), all \(a_1,a_2\in[1/\kappa,\kappa]\) and all
\(0<S_0<\infty\) the continuum reaches \(E\le\eta\) by normalized time
\[
 C_\eta(\log d+|\log S_0|).                                      \tag{M.5}
\] One teacher gives continuum convergence in every dimension for every
positive weight and finite positive initial mass.

Put \(\alpha=\pi/2\), \(\beta=\alpha-1\) and \[
 J(q)=\sqrt{1-q^2}+q\arcsin q-1,\qquad
 G_i=2\beta a_i-2\int J(v_i)\,dM(v),\qquad G_*=\max_{i\le k}G_i .
                                                               \tag{M.6}
\]

\textbf{Theorem 3 (teacher poles).} For every \(k\) and arbitrary
positive teacher weights, at every independently sign-symmetric
stationary non-fit each teacher \(i\) attaining \(G_*\) satisfies \[
 \nabla_s h(e_i)=0,\qquad -2h(e_i)\ge4E/A,\qquad
 \nabla_s^2 h(e_i)\succeq \frac{2\beta E}{A(k+\beta)} I_{\rm tan}.     \tag{M.7}
\] Here \(I_{\rm tan}\) is the tangent identity. Thus the pole attracts
nearby directions and gives positive radial growth in this fixed field.
The opposite pole has the same properties. At fixed dimension the
uniform continuum has limiting loss zero if one fixed teacher satisfies
\(G_*-G_i\to0\).

\textbf{Scope.} The continuum conclusions concern loss. The time bound
(M.5) uses bounded absolute weights and a fixed positive tolerance. It
gives no rate uniform as the tolerance tends to zero. The finite ReLU
results in Theorem 1 use paired starts and a trained linear coefficient.
The arbitrary mass conclusion supplies no polynomial width assertion
outside the interval of Theorem 1. No convergence of empirical training
as time tends to infinity is asserted. For fixed teachers and
\(0<\eta<A^2/8\), the time to reach \(E\le\eta\) is unbounded as \(S_0\)
tends to zero. Indeed \(2E\ge(S-A)^2\) by the mean, and (M.9) gives
\(S(t)\le S_0\exp(4(A+\beta a_{\max})t)\). General unequal weights in
intermediate fixed dimensions for two teachers and general learning
claims for more teachers are outside the results. Instantaneous
maximization in (M.7) gives no persistence of a single maximizer.
Antipodal symmetry alone is insufficient for (M.7).

\subsection{Flow and teacher poles}

Upper constants denoted by \(C_0\) below may increase from line to line.
In uniform estimates they depend only on the indicated fixed bounds. All
logarithms are natural.

\textbf{Lemma 4 (field and mass).} The uniform continuum solution exists
uniquely for all forward times and retains the independent signs and all
rotations and reflections on the orthogonal complement of the teachers.
Its physical loss is \(\ell^2\mu^2 E\). Put
\(Q(u)=\int J(u\cdot v)\,dM(v)\). The even equations are \[
\begin{aligned}
 h(u)&=S-A+Q(u)-\sum_i a_i J(u_i),\\
 u'&=-\nabla_s h(u),\qquad r'=-4rh(u),\qquad S'=-4\int h\,dM,\\
 2E&=\int h\,dM-\sum_i a_i h(e_i),\qquad
 -E'=\mathcal D=\int(4h^2+|\nabla_s h|^2)\,dM .
\end{aligned}                                                    \tag{M.8}
\] For \(a_{\max}=\max_i a_i\), \[
 4S[A-(1+\beta)S]\le S'\le4S[A+\beta a_{\max}-S].                \tag{M.9}
\]

\emph{Proof.} By parity and the positive part formula, the normalized
loss \(\mathcal L/(\ell^2\mu^2)\) is half the squared norm of \[
 \left(F-F_*,\ \frac{\int r u+2(b-b_0)}{\mu}\right)              \tag{M.10}
\] in \(L^2\oplus\mathbb R^d\), omitting the second slot for absolute
values. Here \(\int r u\) denotes the row sum or label integral. For
\(\vartheta=\arccos(u\cdot v)\), the joint projections have the law of
\(R\cos x,R\cos(x-\vartheta)\) for a uniform angle independent of the
planar Gaussian radius \(R\), with \(\mathbb E R^2=2\). This
representation includes collinear directions. On \([-\alpha,\alpha]\)
the second cosine is nonpositive to the left of \(\vartheta-\alpha\) and
nonnegative to its right. Integrating
\([\cos\vartheta+\cos(2x-\vartheta)]/2\) with that sign and doubling
gives the full period integral of the absolute product as
\(2[\sin\vartheta+(\alpha-\vartheta)\cos\vartheta]\). Hence
\(\langle\psi_u,\psi_v\rangle=1+J(u\cdot v)\), with
\(0\le J(q)\le\beta q^2\) by Appendix A (A.1).

Differentiating \(rh(u)\) at fixed residual gives the even row gradient
\(\sqrt r(2hu+\nabla_s h)\). Separating its components gives (M.8),
using the residual paired with itself for the energy identity and the
squared gradient for dissipation. Bounding \(Q\) by \(\beta S\) and the
teacher sum by \(\beta a_{\max}\) proves (M.9).

By Appendix A (A.4), for \(q=u\cdot v\), \(w=v-qu\), the gradient and
Hessian of \(J(u\cdot v)\) on the sphere are \[
 (\arcsin q)w,\qquad ww^T/|w|-q\arcsin(q) I_{\rm tan}.           \tag{M.11}
\] The quotient extends by zero. The gradient is jointly Lipschitz and
the Hessian is Lipschitz under parallel transport, since
\(\arcsin q=\alpha-\operatorname{dist}(u,v)\) and \(ww^T/|w|\) is
Lipschitz by its bounded derivative off zero. Thus the field and its
first two spherical derivatives have bounds \(C_0(S+A)\), also for the
spatial Lipschitz constants. Multiplying a bounded Lipschitz angular
factor by the radius or its square gives a locally Lipschitz row
function through zero, by \(|y||\widehat z-\widehat y|\le2|z-y|\) for
unit normalizations of nonzero vectors. This covers the test and source
slots and the odd derivative \(|z|(I+uu^T)\), extended by zero. Hence
the row equations are locally Lipschitz also in the supremum norm on
continuous labels. Differentiation in Gaussian space is justified by
domination by a constant times \(|X|\) on bounded row sets and the
nullity of nonzero row hyperplanes.

For the \(L^2\) metric, write \(\|\cdot\|_{\rm lab}\) for the row norm
over labels. For two row functions \(z,\tilde z\), the integrated change
in each source term is bounded uniformly in the test direction by \[
 C_0\int (|z|+|\tilde z|)|z-\tilde z|
 \le C_0(\|z\|_{\rm lab}+\|\tilde z\|_{\rm lab})\|z-\tilde z\|_{\rm lab}.
\] The test factors grow at most linearly in the row length and are
Lipschitz. Thus the gradient field is locally Lipschitz in the product
metric as well. The loss is continuous there by the same source bound
with an extra factor \(|X|\) for the output. The identity expressing
loss differences as integrals of the gradient along segments therefore
extends from continuous rows to \(L^2\) rows by density, giving the
stated gradient in this metric.

Local existence and uniqueness follow by iteration. From (M.9), \[
 \min(S_0,A/(1+\beta))\le S(t)\le\max(S_0,A+\beta a_{\max}),\qquad
 \int_0^t S\le (A+\beta a_{\max})t+\tfrac14\log(S_0/S(t)).        \tag{M.12}
\] The last inequality integrates the upper logarithmic derivative.
Equation (M.8) bounds log lengths on finite intervals, so the even
solution continues globally. By uniqueness, applying any of the stated
symmetries to both labels and rows preserves the solution. Opposite
labels cancel the odd integral, so \(b=b_0\) solves the full system with
zero odd residual. The same cancellation holds for opposite finite pairs
under exact population flow, by uniqueness and the oddness of the even
row field in the test row.

For later use put \(H_0=\log(2d)+|\log S_0|\). At bounded rank and
compact positive weight bounds, \[
 S(t)=O(1)\ (t\ge1),\qquad |\log S(t)|=O(H_0),\qquad
 \int_0^t(1+A+S)\le C_0(H_0+t).                                 \tag{M.13}
\] Indeed above \(2(A+\beta a_{\max})\) we have \(S'\le-2S^2\), and the
other bounds follow from (M.12). \(\square\)

\textbf{Lemma 5 (growth and curvature).} Put \[
\begin{gathered}
 B_i=\int v_i^2\,dM,\quad F_i=a_i-B_i,\quad \Lambda=2(A-S),\\
 H_i=-2h(e_i)=\Lambda+G_i,\quad \bar H=\sum_i a_i H_i/A,\quad
 \Delta_i=G_*-G_i .
\end{gathered}
\] For an independently sign-symmetric measure with \(\bar H>0\), every
teacher satisfies \[
 G_*\ge\frac{\beta}{k+\beta}\bar H,\qquad H_i\ge\bar H-\Delta_i,\qquad
 \nabla_s^2h(e_i)\succeq
 \left(\tfrac12G_*-\frac{1+\beta}{2\beta}\Delta_i\right)I_{\rm tan}. \tag{M.14}
\]

\emph{Proof.} We have \(G_j\ge2\beta F_j\) and
\(\sum_{j\le k}F_j\ge A-S\), whence \(G_*\ge\beta\Lambda/k\) and
\(\bar H\le\Lambda+G_*\le(1+k/\beta)G_*\). For \(0<q<1\) put
\(D(q)=qJ'(q)/J(q)\). The series obtained by integrating the positive
series of \(\arcsin\) gives \(J(q)=\sum_{n\ge1}c_n q^{2n}\) with
\(c_n>0\). Thus \(D(q)\) is the mean of \(2n\) with weights proportional
to \(c_n q^{2n}\). Its derivative in \(\log q\) is their variance, so it
increases to \((1+\beta)/\beta\) at one. Therefore \[
 (1+\beta)a_i-\int v_i\arcsin(v_i)\,dM
 \ge \frac{1+\beta}{2\beta}G_i .
\] Reflections give zero tangent gradient and diagonal tangent Hessian.
By (M.11) its entry for \(j\ne i\) is the left side above plus
\(-a_j+\int v_j^2/\sqrt{1-v_i^2}\,dM\ge-F_j\), with quotient zero at the
poles. Use \(F_j\le G_* /(2\beta)\) for teachers and \(F_j\le0\)
otherwise. This proves (M.14). In dimension one the tangent assertions
are vacuous. \(\square\)

\textbf{Proof of Theorem 3.} Equation (M.8) gives \(A\bar H=4E+S'/2\)
along the flow, and \(A\bar H=4E\) at stationarity. This proves (M.7).
For fixed data the speeds of directions and log masses are bounded by
(M.8), (M.11), (M.12). Over a time increment \(\delta\) of magnitude at
most one the displacement of directions and relative change of masses
are \(O(|\delta|)\). Integrating the Lipschitz kernels in (M.8), (M.11)
gives the same order of change in \(h,\nabla_s h\) uniformly and hence
in \(\mathcal D\). Being integrable and uniformly continuous,
\(\mathcal D\) tends to zero. Also \(|S'|\le2\sqrt{S\mathcal D}\).

If the limiting energy is positive and \(\Delta_i\to0\) for a fixed
teacher, (M.14) gives eventual uniform positive lower bounds for \(H_i\)
and the tangent Hessian at that pole. By (M.11) these extend to \(-2h\)
and the Hessian on a fixed small geodesic ball. Along each outward
radius the first derivative starts at zero and increases, so angular
descent keeps the ball invariant. At the finite time from which the
bounds hold the pole label still lies at the pole. Continuity gives an
open set of labels inside, of positive mass. Their masses grow at least
exponentially by (M.8), contradicting (M.12). For a zero-dimensional
sphere the pole itself has positive initial probability.

For the limitation on symmetry, take \(d=k=2\), weights \((\sqrt3,2)\)
and equal masses at the antipodal angles \(x=\pi/6\) and \(x+\pi\).
Write \(f_0(t)=\sin t+(\alpha-t)\cos t\) on \([0,\pi]\). This is
\(1+J(\cos t)\). Choose total mass
\([\sqrt3 f_0(x)+2f_0(\alpha-x)]/\alpha\). Then \(h=0\) there and the
teacher derivative \(-\sqrt3(\alpha-x)\sin x+2x\cos x\) vanishes, as
does the student derivative. At either teacher the student derivative
has nonzero magnitude \(S|u_j\arcsin u_i|\) for \(u=(\cos x,\sin x)\),
\(j\ne i\), and the teacher derivative is zero. This proves non-fit and
excludes either teacher as an equilibrium. \(\square\)

\subsection{Stationarity in the plane}

\textbf{Lemma 6 (planar measures).} For two teachers in dimension two
there are only finitely many independently sign-symmetric stationary
measures. Every such non-fit has \(S<A\).

\emph{Proof.} Push the full student mass to angles modulo \(\pi\),
writing \(M_{\rm p}\) for the resulting measure. Independent signs
determine the lift uniquely since antipodal points have equal shares.
Put \(\sigma=M_{\rm p}-a_1\delta_0-a_2\delta_\alpha\). Then \(h\) is
convolution with the periodic extension of \(f_0\) above. On
\((0,\pi)\), \[
 f_0'=-(\alpha-x)\sin x,\qquad f_0''+f_0=2\sin x,\qquad
 f_0'''=2\cos x+(\alpha-x)\sin x .
\] The extension is \(C^2\) with third derivative jump four. Hence in
distributions \[
 (\partial_x^2+1)^2 h=4\sigma .                                  \tag{M.15}
\]

If the student support has two or more angles in \([0,\alpha]\), take
the least and greatest \(p<q\). Both \(h\) and \(h'\) vanish at them.
Restrict \(h\) to \([p,q]\) and extend by zero. This function belongs to
\(H^2\) since the first derivative is continuous across the endpoints
and its weak derivative is bounded. Periodic smoothing converges
uniformly and in \(H^2\), so it is a valid test in (M.15). Its measure
pairing vanishes by stationarity and the positions of the teacher atoms.
Thus \(\int_p^q(h''+h)^2=0\), giving \(h=0\) on \([p,q]\) by the initial
data. Equation (M.15) excludes mass in \((p,q)\).

If \(p>0\), the equation is homogeneous on \((0,p)\) with value and
first two derivatives zero at \(p\) and left third derivative
\(-4M_{\rm p}\{p\}\) by (M.15). The unique solution there is \[
 h(x)=2M_{\rm p}\{p\}\,[\sin(p-x)-(p-x)\cos(p-x)] .
\] It is nonnegative since \((\sin t-t\cos t)'=t\sin t\). If
\(q<\alpha\), the right third derivative at \(q\) is
\(4M_{\rm p}\{q\}\), giving the same expression with \(q\) in the mass
and \(x-q\) in the bracket. Hence \(h(0),h(\alpha)\ge0\), also when an
endpoint belongs to the support. Equation (M.8) gives
\(2E=-\sum_i a_i h(e_i)\le0\). A fit has \(h\equiv0\), so (M.15)
determines its projective measure uniquely.

Every nonempty orbit under signs meets \([0,\alpha]\) in exactly one
projective point. Thus, apart from the empty measure and the fit, it
remains to consider one orbit. On teacher axis \(i\) the unique possible
mass is \(a_i+a_j/\alpha<A\) for the other teacher \(j\). For an angle
\(0<x<\alpha\) the points \(x,-x\) have half the total mass each. Define
\[
 T_0(x)=a_1 f_0(x)+a_2 f_0(\alpha-x),\qquad C_{\rm p}(x)=(\alpha+f_0(2x))/2 .
\] Stationarity requires \[
 S C_{\rm p}=T_0,\qquad S C_{\rm p}'/2=T_0',                               \tag{M.16}
\] since the source at \(x\) has zero derivative and the reflected
source is fixed in taking the test derivative. The function
\(2T_0'C_{\rm p}-T_0 C_{\rm p}'\) extends analytically across both
endpoints by using the sine and cosine formula on this single interval.
If identically zero, \(T_0^2/C_{\rm p}\) would be constant since
\(C_{\rm p},T_0>0\). The endpoint values force \(a_1=a_2\). Then at zero
both first derivatives vanish but \(T_0''/T_0=(1-\alpha)/(1+\alpha)\)
and \(C_{\rm p}''/(2C_{\rm p})=-1\), a contradiction. Thus there are
finitely many roots on the compact interval and (M.16) determines the
mass.

To compare masses write \(y=\alpha-x\), \(s_x=\sin x\), \(t_x=\cos x\).
Then \(C_{\rm p}=s_xt_x+yt_x^2+xs_x^2\) and
\(C_{\rm p}'/2=(x-y)s_xt_x\). The system for \((a_1/S,a_2/S)\) has rows
\((s_x+yt_x,t_x+xs_x)\) and \((-ys_x,xt_x)\). Its determinant is
\(xy+\alpha s_xt_x\) and solving gives \[
 \frac{a_1}{S}=\frac{yt_x(x+s_xt_x)}{xy+\alpha s_xt_x},\qquad
 \frac{a_2}{S}=\frac{xs_x(y+s_xt_x)}{xy+\alpha s_xt_x}.
\] The numerator of \(A/S-1\) is
\(xy(s_x+t_x-1)-s_xt_x[y(1-t_x)+x(1-s_x)]\). It is positive because
\(x>s_x\), \(y>t_x\) and \[
 \frac{1-t_x}{x}+\frac{1-s_x}{y}
 <\frac{s_x}{1+t_x}+\frac{t_x}{1+s_x}
 =\frac{2}{1+s_x+t_x}=\frac{s_x+t_x-1}{s_xt_x}.
\] This proves the lemma, including the empty case. \(\square\)

\textbf{Corollary 7 (planar convergence).} The planar assertion of
Theorem 2 holds.

\emph{Proof.} By (M.12) the continuous measure trajectory lies in a
weakly compact metrizable space of positive measures of bounded mass on
the sphere. The intersection of the closures of its tails is nonempty,
compact and connected since these are nested compact connected sets.
Weak convergence gives uniform convergence of the fields and spherical
gradients by continuity of the kernels and equicontinuity on a compact
test sphere. Hence dissipation is continuous. Its decay proved in
Theorem 3 makes each limit stationary, since the nonnegative continuous
integrand must vanish on the support. Reflections also pass to limits.
Lemma 6 forces a singleton limit set, hence convergence of the measure
and all \(G_i\). A maximizer of the limiting vector satisfies Theorem 3.
\(\square\)

\subsection{A scalar inequality}

Use the exact constants \[
 c=0.214,\qquad \delta=0.268,\qquad
 d_1(P)=c-0.031P^2-0.020P^3 .
\] For \(|x|\le1\) let \(U(x)=\arcsin(x)/x\) with \(U(0)=1\). For
\(0\le X\le1\) set \(\mathcal U(X)=U(\sqrt X)\) and
\(g(X)=(1+c-\sqrt{1-X})/\mathcal U(X)\).

\textbf{Lemma 8 (series bound).} For \(0\le P\le X\le1\), \[
 Xg(P)-Pg(X)\le(X-P)d_1(P).                                    \tag{M.17}
\]

\emph{Proof.} For \(\theta=\arcsin\sqrt X\), integration gives \[
 g(X)=(1+c)\int_0^1\cos(t\theta)\,dt-\tfrac12\int_0^2\cos(t\theta)\,dt .
\] In \(z=\sqrt X\) the integrand \(f=\cos(t\arcsin z)\) satisfies
\((1-z^2)f''-zf'+t^2 f=0\). From the constant coefficient one, each
coefficient of \(z^{2j+2}\) is the preceding even coefficient times
\(((2j)^2-t^2)/((2j+2)(2j+1))\). Thus for \(n\ge1\) the coefficient of
\(X^n\) is a negative constant independent of \(t\) times \[
 p_n(t)=t^2\prod_{j=1}^{n-1}(1-t^2/(4j^2)).
\] The products are bounded by four including \(t^2\) on \([0,2]\), and
the absolute prefactors are bounded by the recurrence. This permits
integration term by term on compact subintervals of \(0\le X<1\).

The ratio \(\int_0^2 p_n/\int_0^1 p_n\) is nonincreasing because the
added factor on \([1,2]\) never exceeds any of its values on \([0,1]\).
For \(n\ge3\) the factors after the first two have product between
\(\prod_{j=3}^\infty(1-1/j^2)=2/3\) by telescoping and one. Since
\(\int_0^1 p_3=367/1344\) and \(\int_0^2 p_3=20/21\), the ratio is at
least \[
 1+\tfrac23\frac{20/21-367/1344}{367/1344}=\frac{2927}{1101}>2(1+c).
\] The earlier ratios obey the same bound. Thus all coefficients of
\(g\) are nonnegative. Division by
\(\mathcal U(X)=1+X/6+3X^2/40+5X^3/112+\cdots\) gives constant \(c\),
quadratic coefficient \(5681/180000>0.031\) and cubic coefficient
\(97231/7560000>0.010\). For \(P<X\) the linear term drops out of the
divided left side of (M.17), and a monomial of degree \(n\ge2\)
contributes \(-XP\sum_{j=0}^{n-2}X^{n-2-j}P^j\le-(n-1)P^n\). This proves
(M.17) in the interior, and continuity gives all endpoints and ties.
\(\square\)

\textbf{Lemma 9 (two coordinates).} Suppose \(x,y>0\), \(x^2+y^2<1\),
\(v,w\ge0\), \(v^2+w^2\le1\). With the source \((v,w)\) fixed put \[
 Q_0=\tfrac12[J(xv+yw)+J(xv-yw)],\quad
 R_x=\partial_x Q_0/\arcsin x,\qquad R_y=\partial_y Q_0/\arcsin y .
\] Then \[
 Q_0+(c-J(x))R_x+(c-J(y))R_y\ge c-\delta(1-v^2-w^2).            \tag{M.18}
\]

\emph{Proof.} By continuity in the source take \(v,w>0\) and
\(v^2+w^2<1\). In this calculation put
\(X=x^2,Y=y^2,V_1=v^2,V_2=w^2,D_0=1-V_1-V_2\). Define \[
 \lambda_1=\tfrac12[\arcsin(xv+yw)+\arcsin(xv-yw)],\qquad
 \lambda_2=\tfrac12[\arcsin(xv+yw)-\arcsin(xv-yw)] .
\] Both are positive and \(\lambda_1+\lambda_2<\alpha\). Write
\(\rho=\cos\lambda_1,\ \sigma=\cos\lambda_2,\ P=1-\rho^2,\ Q_1=1-\sigma^2\),
exchanging coordinates so \(\rho\le\sigma\). Thus \(P+Q_1\le1\).
Addition formulas give \(xv=\sigma\sin\lambda_1\),
\(yw=\rho\sin\lambda_2\), and \[
 XV_1=P\sigma^2,\quad YV_2=Q_1\rho^2,\qquad
 P\le V_1\le\sigma^2,\quad Q_1\le V_2\le\rho^2 .               \tag{M.19}
\] Indeed \(XV_1/V_1+YV_2/(1-V_1)\le1\) gives
\((V_1-P)(V_1-\sigma^2)\le0\) on clearing denominators. Interchanging
coordinates gives the other bound. Set \(r_1=V_1/\sigma^2=P/X\),
\(r_2=V_2/\rho^2=Q_1/Y\), both at most one.

We have \(1+Q_0=\rho\sigma+xv\lambda_1+yw\lambda_2\),
\(\partial_x Q_0=v\lambda_1\), \(\partial_y Q_0=w\lambda_2\). Using
\(x\arcsin x+c-J(x)=1+c-\sqrt{1-X}\) and
\(v\lambda_1/x=\sigma r_1\mathcal U(P)\), and the corresponding \(y\)
identities, the left side of (M.18) plus one equals \[
 \rho\sigma+\sigma r_1\mathcal U(P)g(X)+\rho r_2\mathcal U(Q_1)g(Y).
\] Replacing \(r_1g(X),r_2g(Y)\) by \(g(P),g(Q_1)\) gives
\((1+c)(\rho+\sigma)-\rho\sigma\). By (M.17) the replacement value
exceeds the original by at most \[
 h_1 d_1(P)R_1+h_2 d_1(Q_1)R_2,\quad
 h_1=\sigma^2-V_1,\quad h_2=\rho^2-V_2,\quad
 R_1=\mathcal U(P)/\sigma,\quad R_2=\mathcal U(Q_1)/\rho .
\] Indeed \(g(P)-r_1g(X)\le(1-r_1)d_1(P)\), and likewise for the second
term. Since \(t\cot t\) decreases on \((0,\alpha)\) by
\(\sin t\cos t<t\),
\(R_1/R_2=\lambda_1\cot\lambda_1/(\lambda_2\cot\lambda_2)\le1\). Both
\(R_i\ge1\). Write \(m_0=\rho^2+\sigma^2-1\). By (M.19),
\(0\le h_i\le m_0\) and \(h_1+h_2=m_0+D_0\), so \(0\le D_0\le m_0\). As
\(d_1\) is positive decreasing and \(P\ge Q_1\), assigning \(m_0\) to
the second coefficient and \(D_0\) to the first bounds the difference
above by \[
 m_0(c R_2-0.031 Q_1^2)+D_0 d_1(P)R_1 .                       \tag{M.20}
\]

For \(0\le u\le1\) the continuous function \(\arccos u/\sqrt{1-u^2}\)
with endpoint value one is convex. Indeed it equals \[
 \int_0^\infty\frac{dt}{u+\cosh t}
 =2\int_0^1\frac{dz}{1+u+(1-u)z^2}
\] by \(z=\tanh(t/2)\) and integration of the rational function. At
\(0,0.7,1\) upper bounds are \(1.571,1.12,1\). For the middle one the
alternating cosine sum through degree eight at \(0.796\) is less than
\(0.7\), and \(0.796<1.12\sqrt{0.51}\). Thus the chords and
\(\sigma\ge1/\sqrt2\) give \[
 \rho R_2\le1+0.4(1-\sigma),\qquad
 \sigma R_1\le L_0(\rho),\qquad
 L_0(u)=\begin{cases}1.571-0.64u&u<0.7,\\1.4-0.4u&u\ge0.7.\end{cases}
\] The first line of \(L_0\) gives \(1.123\) at the junction when
extended from below.

The replacement value minus \(1+c\) is
\(c(\rho+\sigma-1)-(1-\rho)(1-\sigma)\). Subtract (M.20), add
\(\delta D_0\) and multiply by \(\rho\). Using
\(\rho(\rho+\sigma-1)-m_0=(1-\sigma)(1+\sigma-\rho)\), the resulting
lower bound for \(\rho\) times the surplus in (M.18) is \[
 (1-\sigma)Z+0.031\rho m_0Q_1^2
 -\rho D_0[d_1(P)L_0(\rho)/\sigma-\delta],\qquad
 Z=c(1+\sigma-\rho-0.4m_0)-\rho(1-\rho).
\] Taking the worse endpoint of \(0\le D_0\le m_0\), it suffices to
prove \[
 Z>0,\qquad (1-\sigma)Z\ge
 \rho m_0[d_1(P)L_0(\rho)/\sigma-\delta-0.031Q_1^2]_+.          \tag{M.21}
\]

\paragraph{Integer bounds for (M.21)}

Cover \(0\le\rho\le\sigma\le1\) by closed squares of side \(1/N\),
\(N=1000\), with lower corner \((i/N,j/N)\), \(0\le i\le j<N\). Denote
lower and upper endpoints by subscripts \(-,+\). Skip a square only if
\(m_+=\rho_+^2+\sigma_+^2-1<0\). Every retained square has
\(\sigma_->0\). On it use the lower bound \(z\) for \(Z\) and upper
bound \(e\) for the expression inside the positive part, \[
 z=c(1+\sigma_- -\rho_+-0.4m_+)-\rho_+(1-\rho_-),\quad
 e=d_1(1-\rho_+^2)L_0(\rho_-)/\sigma_- -\delta-0.031(1-\sigma_+^2)^2 .
\] These follow by monotonicity of the separate factors, including the
downward jump in \(L_0\). For \(z>0\) and \(e\le0\) the second
inequality of (M.21) follows even at \(\sigma=1\). For \(e>0\) bound its
margin below by \((1-\sigma_+)z-\rho_+m_+e\).

Write \(I=i+1\), \(J_0=j+1\), \(p=N^2-I^2\), \(q=N^2-J_0^2\). Form \[
\begin{aligned}
 M_0&=I^2+J_0^2-N^2,\qquad
 R_0=\begin{cases}1571N-640i&i<700,\\1400N-400i&i\ge700,\end{cases}\\
 Z_0&=214[5N(N+j-I)-2M_0]-5NI(N-i),\\
 E_0&=(214N^6-31p^2N^2-20p^3)R_0-(268N^4+31q^2)N^3j,\\
 W_0&=(N-J_0)Z_0N^7j-5IM_0E_0 .
\end{aligned}                                                    \tag{M.22}
\] Here \(M_0=N^2m_+\), \(R_0=N^2 L_0(\rho_-)\), \(Z_0=5N^3z\),
\(E_0=N^8je\). The lower margin is \(W_0/(5N^{11}j)\). Enumerating the
indicated pairs, keeping \(M_0\ge0\) and comparing fractions by cross
multiplication, gives

\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2400}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.5500}}
  >{\centering\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2100}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Quantity
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Exact value
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Lower corner indices at minimum
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Retained squares & 107956 & \\*
Retained with \(M_0=0\) & 3 & \\*
Retained with \(E_0>0\) & 22654 & \\*
Minimum \(z\) & \(30233636/(5N^3)\) & \((706,707)\) \\*
Minimum lower margin for \(E_0>0\) &
\(3359255030424637273469905571200000/(5N^{11}\cdot740)\) &
\((740,740)\) \\
\end{longtable}
\endgroup

Both minima are positive. This proves (M.21) and hence (M.18).
\(\square\)

\subsection{Projection and time estimates}

For two teachers, let \(\nu\) be a positive finite measure on the closed
unit disk, invariant under both coordinate reflections. Its mass is
\(S\). Define \[
\begin{aligned}
 \Omega(\nu)&=\int(1-|v|^2)\,d\nu(v),\\
 h_\nu(x)&=S-A+\int J(x\cdot v)\,d\nu(v)-\sum_{i=1}^2 a_i J(x_i),\\
 2E_\nu&=\int h_\nu\,d\nu-\sum_{i=1}^2 a_i h_\nu(e_i),\\
 \mathcal D_\nu&=\int[4h_\nu^2+|\nabla h_\nu|^2-(x\cdot\nabla h_\nu)^2]\,d\nu(x).
\end{aligned}                                                    \tag{M.23}
\] Here \(e_i\) in the disk denotes the corresponding coordinate vector.
Use the ambient gradient given by \(J'=\arcsin\), extended continuously
to the boundary. Call \(\nu\) stationary if \(h_\nu=0\) on its support,
with gradient zero at interior support points and tangential derivative
zero at boundary support points. This is equivalent to
\(\mathcal D_\nu=0\) by nonnegativity and continuity of the integrand
and strict positivity of \(I-xx^T\) in the interior.

\textbf{Lemma 10 (stationary mass).} Every stationary disk measure
satisfies \[
 (1+c)(S-A)\le\delta \Omega(\nu).                                    \tag{M.24}
\] If \(\Omega(\nu)=0\) and \(E_\nu>0\), then \(S<A\).

\emph{Proof.} If \(\Omega(\nu)=0\), the support lies on the circle and
Lemma 6 applies, with equality of the two energies by (M.8). At a fit
\(S=A\) by the mean. Now suppose \(\Omega(\nu)>0\). This gives an
interior support point \((x,y)\) with \(x,y\ge0\) by symmetry. At the
origin \(h_\nu=0\) gives \(S=A\). On the open first axis, \[
 a_1=\int v_1\arcsin(xv_1)/\arcsin x\,d\nu,\qquad
 S-A=\int J(x|v_1|)\left(\frac{D(x|v_1|)}{D(x)}-1\right)\,d\nu\le0
\] by the value equation and Lemma 5\textquotesingle s increasing \(D\),
taking the integrand zero at \(v_1=0\). Exchanging coordinates covers
the second axis. For \(x,y>0\), averaging the student term over signs
gives \(Q_0\) of Lemma 9 with \(v,w\) the absolute source coordinates.
The gradient equations give \(\int R_x\,d\nu=a_1\),
\(\int R_y\,d\nu=a_2\). Thus the integral of the left side of (M.18) is
\(A-S+cA\) by the value equation. The right side integrates to
\(cS-\delta \Omega(\nu)\), proving (M.24). \(\square\)

For the rest of this section take \(k=2\), \(d\to\infty\) and weights in
\([1/\kappa,\kappa]\). Write \(n_\perp=d-2\), \(u_o\) for the orthogonal
complement component and \(\nu_t\) for the projection of \(M(t)\) onto
the teacher plane. For every unit vector \(w\) in the complement, \[
 \int (v\cdot w)^2\,dM(v)=\Omega(\nu_t)/n_\perp\le S/n_\perp          \tag{M.25}
\] by invariance and trace. In particular its absolute first moment is
at most \(S/\sqrt{n_\perp}\).

\textbf{Lemma 11 (direction ratios).} For a moving label with both
teacher coordinates and its complementary projection nonzero, set
\(y=|u_o|\), \(m_i=|u_i|\), \(p_i=m_i/y\). For each teacher \(j\), \[
 (\log p_j)'\le F_j+C_0 m_j^2+C_0 S/\sqrt{n_\perp}.             \tag{M.26}
\] For \(i\ne j\) and \(m_j\le d^{-2}\) put \(v_*=\log p_i\),
\(\chi(v)=e^v/\sqrt{1+e^{2v}}\),
\(f_1(v)=\int_0^v U(\chi(w))^{-1}\,dw\). Then \[
\begin{aligned}
 (f_1(v_*))'&\ge F_i-C_0(1+S)d^{-1/4},\\
 -2h(u)&\ge\Lambda+2J(\chi(v_*))F_i-C_0(1+S)d^{-1/4}.
\end{aligned}                                                    \tag{M.27}
\]

\emph{Proof.} The time dependent angular field is Lipschitz on finite
intervals. Reflections preserve coordinate hyperplanes and the subspace
\(u_o=0\), so uniqueness backwards prevents contact from outside. By
signs we can use positive teacher coordinates. Write \(w=u_o/y\) and
\(Q_i^{\rm der},Q_w^{\rm der}\) for the ambient derivatives of \(Q\)
along \(e_i,w\). The radial projection term cancels from the angular log
ratio, giving \[
 (\log p_i)'=a_i U(m_i)-Q_i^{\rm der}/m_i+Q_w^{\rm der}/y .     \tag{M.28}
\] In a reflected coordinate with test value \(x>0\) and absolute source
coordinate \(z\), let \(\tau\) be the dot product of the other
components. The paired quotient integrates \[
 \frac{z}{2x}\,[\arcsin(\tau+xz)-\arcsin(\tau-xz)].
\] This lies between \(z^2\) and \(\alpha z\). The first bound uses
\((\arcsin)'\ge1\) and the second uses the spherical distance between
the test and its reflection, \(2\arcsin x\), to bound the difference.
Apply this also to reflection in \(w^\perp\) and use (M.25). Thus
\(Q_i^{\rm der}/m_i\ge B_i\) and
\(0\le Q_w^{\rm der}/y\le\alpha S/\sqrt{n_\perp}\). Since
\(0\le U(x)-1\le\beta x^2\) by Appendix A (A.1), this gives (M.26).

For \(x=m_i\) omit the other products from \(u\cdot v\). The resulting
student quotient is \(\int v_i^2 U(xv_i)\,dM\le B_i U(x)\) by the
positive series of \(U\). The omitted part has magnitude at most
\(d^{-2}+|w\cdot v|\). For \(x\ge1/4\) restoration costs at most
\(C_0 S d^{-1/4}\), by (M.25), concavity of the square root and the
uniform Hölder estimate of exponent \(1/2\) for arcsine obtained by
integrating \((1-q^2)^{-1/2}\) at the endpoints. For \(x<1/4\) and
\(|w\cdot v|\le1/2\) use the paired formula. Its change from \(\tau=0\)
is bounded by \(C_0|\tau|\) by writing the difference as an integral
over \([-xz,xz]\) and using bounded second derivative of arcsine on
\([-0.8,0.8]\) for large \(d\). The exceptional mass is at most
\(4S/n_\perp\), and both quotients are bounded there by the reflection
estimate. Consequently \[
 Q_i^{\rm der}/m_i\le B_i U(x)+C_0 S d^{-1/4}.
\] Now \(\chi(v_*)=x/\sqrt{1-m_j^2}\) differs from \(x\) by
\(O(d^{-4})\). The corresponding \(U\) values differ by \(O(d^{-2})\) by
the series near zero and the arcsine estimate away from zero. Divide
(M.28) by \(U(\chi(v_*))\ge1\) to get the first bound of (M.27). For the
second, \(J(xv_i)\le v_i^2J(x)\) by the positive series. Restoring the
omitted products costs \(O(S(d^{-2}+n_\perp^{-1/2}))\) by Lipschitz
continuity of \(J\). Keep the teacher term at \(i\), discard the other
nonnegative contribution to \(-2h\) and replace \(x\) by \(\chi(v_*)\).
This proves (M.27). \(\square\)

\textbf{Lemma 12 (integrals from time zero).} Along any sequence of
horizons \(t_f\) with \(t_f/H_0\to\infty\) put \[
 L(t)=\int_0^t \Lambda,\qquad P_i(t)=\int_0^t F_i,\qquad
 C_{ji}(t)=\max_{0\le s\le t}\{P_j(s)-(P_i(s))_+\}.
\] For \(i\ne j\) uniformly on \(0\le t\le t_f\), \[
 2L(t)+4\beta P_i(t)\le C_{ji}(t)+o(t_f).                       \tag{M.29}
\]

\emph{Proof.} By (M.13), while \(m_j\le d^{-2}\) each integrated error
in (M.26), (M.27) is at most \(J_*=C_0(H_0+t_f)d^{-1/4}=o(t_f)\) with
sufficiently large fixed \(C_0\). Fix an end time \(t\le t_f\). Select
initial labels with positive \(u_i\) and \[
 d^{-1/2}\le p_i(0)\le2d^{-1/2},\qquad
 0<p_j(0)\le d^{-6}\exp(-C_{ji}(t)-3J_*).
\] Their probability is at least \(\exp(-C_{ji}(t)-3J_*-O(\log d))\).
Indeed normalize a standard Gaussian vector, restricting its complement
length to \([0.99,1.01]\sqrt d\), its \(i\)th normal to \([1.2,1.5]\)
and the absolute \(j\)th normal to the interval from zero to half the
indicated upper bound on \(p_j(0)\), excluding zero. The first event has
probability tending to one by the mean and variance of the squared
length, the second has fixed positive probability, and the density on
the last interval is bounded below. These restrictions are independent
and imply the ratios for large \(d\), since \(C_{ji}\ge0\). Selection
for a particular \(t\) leaves the full field unchanged.

Up to first contact with \(m_j=d^{-2}\) or time \(t\), use
\((v_*)_+\ge(f_1(v_*))_+\) and \(f_1(v_*(0))\ge-\log d\) since
\(0<f_1'\le1\). As \(y\le\min(1,1/p_i)\), at each such time \(s\), \[
 \log m_j(s)\le\log p_j(s)-(v_*(s))_+
 \le\log p_j(0)+P_j(s)-(P_i(s))_++\log d+2J_* .
\] The upper bound is at most \(-5\log d-J_*\), excluding contact.

Define \(W(0)=0\), \(W'(v)=2(\beta-J(\chi(v)))f_1'(v)\). This primitive
is increasing with bounded derivative and bounded above since
\(1-\chi(v)=O(e^{-2v})\) at positive infinity and \(J\) is Lipschitz.
Multiplying the first inequality of (M.27) by \(2(\beta-J(\chi(v_*)))\)
gives \[
 2J(\chi(v_*))F_i\ge2\beta F_i-(W(v_*))'-C_0(1+S)d^{-1/4}.
\] As \(W(v_*(0))\ge-O(\log d)\), the radial equation and the second
inequality of (M.27) yield \[
 \log(r(t)/S_0)\ge2L(t)+4\beta P_i(t)-O(\log d+J_*).
\] Integrate the exponential lower bound over the selected labels.
Comparing with \(S(t)\) and using \(|\log(S(t)/S_0)|=O(H_0)\) proves
(M.29) with error \(O(H_0+J_*)\) independent of \(t\). No inverse
polynomial lower bound on this probability is required. Lemma 15
estimates the output of the full continuum without requiring a draw in
the selected set. \(\square\)

\textbf{Proposition 13 (entry for two teachers).} Bound (M.5) holds.

\emph{Proof.} If the uniform bound fails, choose a sequence
\(d\to\infty\) on which the first entry time divided by \(H_0\) tends to
infinity, allowing infinite times. Choose finite \(t_f\) strictly before
entry with \(t_f/H_0\to\infty\), and pass to converging weights. Use
their positive limits in (M.23) for the limit argument.

After time one the projected measures lie in a fixed weakly compact
metrizable space of reflection invariant measures by (M.13). At a full
test direction with projection \(x\), dropping the complementary product
from \(Q\) costs \(O(S/\sqrt{n_\perp})\) by (M.25). In the ambient
gradient the cost in vector norm is \(O(S n_\perp^{-1/4})\) by the
arcsine estimate, since each source vector has length one. After the
omission the complementary gradient vanishes by reflection. The squared
norm of the tangent projection of \((\nabla h_\nu(x),0)\) is
\(|\nabla h_\nu(x)|^2-(x\cdot\nabla h_\nu(x))^2\). Thus, including the
vanishing change in teacher coefficients, \[
 E(t)=E_{\nu_t}+o(1),\qquad \mathcal D(t)=\mathcal D_{\nu_t}+o(1)    \tag{M.30}
\] uniformly for \(t\ge1\). Both disk functionals are continuous since
weak convergence gives uniform convergence of the fields and first
derivatives by joint continuity on compact sets.

Consider the probability laws of \(\nu_t\) for time uniform on
\([1,t_f]\). Pass to any weak limit of these laws. The energy at one is
bounded by (M.13) and (M.3), so \(\int_1^{t_f}\mathcal D\le E(1)=O(1)\).
By (M.30) the limiting law is supported on stationary measures with
\(E_\nu\ge\eta\), using also the vanishing mean of \((\eta-E_\nu)_+\).
Lemma 10 gives zero mean there for
\([(1+c)(S-A)-\delta \Omega(\nu)]_+\). Thus its time integral is
\(o(t_f)\), also with the varying weights by uniform convergence.
Nonnegativity bounds every shorter integral by the same \(o(t_f)\)
error, which need not be \(o(t)\) on a shorter interval ending at \(t\).
The first unit contributes \(O(H_0)\) by (M.13).

Write \(\Omega(t)=\Omega(\nu_t)\). From \(F_1+F_2=A-S+\Omega(t)\) we
obtain \[
 \int_0^t \Omega(s)\,ds=P_1(t)+P_2(t)-L(t)/2,\qquad
 L(t)\ge-\lambda(P_1(t)+P_2(t))-o(t_f),\quad
 \lambda=\frac{2\delta}{1+c-\delta}.                            \tag{M.31}
\] Indeed integration of (M.24) with the preceding error gives
\(-(1+c)L/2\le\delta\int \Omega+o(t_f)\). Here \(\lambda=268/473<\beta\)
and \(4\beta-2\lambda>1\) by \(\pi>3.14\).

Set \(D_*=\max(C_{12}(t_f),C_{21}(t_f))\). If positive, choose indices
and an attainment time with \(P_i-(P_j)_+=D_*\). Then \(P_i\ge D_*\) and
\(P_j\le P_i-D_*\). Applying (M.29) for \(i\) at that time, with
\(C_{ji}\le D_*\), and then (M.31), gives \[
 D_*+o(t_f)\ge(4\beta-4\lambda)P_i+2\lambda D_*
 \ge(4\beta-2\lambda)D_* .
\] It follows that \(D_*=o(t_f)\). At \(t_f\) put \(P_\Sigma=P_1+P_2\).
Summing (M.29) and using (M.31) gives
\((4\beta-4\lambda)P_\Sigma\le o(t_f)\). Nonnegativity of
\(\int \Omega\) and (M.31) give \((1+\lambda/2)P_\Sigma\ge-o(t_f)\).
Hence \(P_\Sigma=o(t_f)\), then \(L(t_f)=o(t_f)\) by the same two bounds
and \(\int_0^{t_f}\Omega=o(t_f)\).

Removing the first unit again costs \(O(H_0)\). Thus the limiting law is
supported on \(\Omega(\nu)=0\) and has mean \(A-S\) zero. But every
measure in its support has \(E_\nu\ge\eta\) and therefore \(A-S>0\) by
Lemma 10. This contradiction proves (M.5). \(\square\)

\subsection{From continuum entry to finite training}

In the rest of the proof \(k\le2\) and \(a_i\in[1/\kappa,\kappa]\) for
teacher indices. Write \(Z\) for the array of finite rows, \(\|Z\|\) for
its Frobenius norm and \(S_Z=\|Z\|^2\). All parameter and product space
norms below are the corresponding Hilbert norms.

\textbf{Lemma 14 (finite loss threshold).} There exist
\(\epsilon_*,\gamma>0\) depending only on \(\kappa\) such that in either
model \[
 \|\nabla\mathcal L\|\ge\gamma\mathcal L^{3/4}
 \quad\text{for }\mathcal L\le\epsilon_* .                       \tag{M.32}
\] The exact finite population flow is unique and global. From any
physical time \(s_0\) in this sublevel the parameters converge to a fit
and \[
 \mathcal L(s)\le
 [\mathcal L(s_0)^{-1/2}+\gamma^2(s-s_0)/2]^{-2}
 \quad(s\ge s_0),                                               \tag{M.33}
\] with value zero for zero starting loss.

\emph{Proof.} Write \(G=\sum_l |z_l||z_l^TX|\),
\(g=G-\sum_i a_i|e_i^TX|\), \(\delta_g=\|g\|_2\) and
\(L_{\rm abs}=\delta_g^2/2\). By Appendix G (G.1), for sufficiently
small positive \(\delta_g\) there is a row variation \(\Delta\) with
\(\|g-DG[\Delta]\|_2\le0.8\delta_g\) and
\(\|\Delta\|^2\le C_0\sqrt k\,\delta_g\). Pairing with \(g\) gives
\(\|\nabla L_{\rm abs}\|\|\Delta\|\ge0.2\delta_g^2\), proving (M.32) for
absolute values since \(k\le2\). At zero the bound is automatic.

In ReLU put \(\zeta=b-b_0+\tfrac12\sum_l|z_l|z_l\). We have
\(\mathcal L=L_{\rm abs}/4+|\zeta|^2/2\), \(\nabla_b\mathcal L=\zeta\),
and the odd row gradient norm is at most \(\sqrt{S_Z}|\zeta|\) by the
derivative in Lemma 4. In either model the mean residual is
\(\ell\mu(S_Z-A)\), giving \[
 S_Z+|b-b_0|\le C_0(A+\sqrt{\mathcal L})                         \tag{M.34}
\] by \(|b-b_0|\le|\zeta|+S_Z/2\) when present. For sufficiently small
\(\epsilon_*\), \(\delta_g\le\sqrt{8\epsilon_*}\) lies in the preceding
range and \(|\zeta|\le1\). Then
\(\|\nabla L_{\rm abs}\|/4\le(1+\sqrt{S_Z})\|\nabla\mathcal L\|\) and
\(\mathcal L^{3/4}\le L_{\rm abs}^{3/4}+|\zeta|\), giving (M.32).

Local Lipschitz continuity follows as in Lemma 4. Loss decreases by
\(\dot{\mathcal L}=-\|\nabla\mathcal L\|^2\), so (M.34) gives global
continuation. On the positive part of the sublevel, \[
 \frac{d}{ds}\mathcal L^{-1/2}\ge\gamma^2/2,\qquad
 -\frac{d}{ds}\mathcal L^{1/4}\ge(\gamma/4)\|\dot\Theta\|.
\] Integration gives (M.33) and finite remaining path length. At zero
the gradient vanishes. Completeness and continuity give convergence to a
fit. \(\square\)

\textbf{Lemma 15 (comparison at a deterministic time).} At fixed
\(d,S_0\) and each fixed finite time, exact population losses at the
specified Gaussian starts converge in probability to the continuum loss
as \(m\to\infty\). In the range of Theorem 1, for a deterministic
normalized time \(t_0\le C_1\log(2d)\) with fixed \(C_1\), there exist
powers \(P,H_1\) depending only on \(B,\kappa,C_1\) such that for
\(m=\lceil d^P\rceil\) and \(H\ge H_1\) the physical loss at
\(s=t_0/(\ell^2\mu^2)\) differs from the continuum loss by \(o(1)\) on
an event of probability \(1-o(1)\), uniformly for all trajectories (M.4)
up to that time and both models.

\emph{Proof.} Let \(\mathcal A(\Theta)\) be the student map with first
component \(F\) and second component \((\sum_l|z_l|z_l+2(b-b_0))/\mu\)
when present. Its target is \((F_*,0)\). Write \(\overline{\mathcal A}\)
for the continuum output in this convention, \(\mathcal R\) for its
residual, and \(S\) for continuum mass. Compare with the finite
parameters \(\Upsilon\) having the actual initial values and solving \[
 \Upsilon'=-D\mathcal A(\Upsilon)^*\mathcal R(t).
\] The coefficient stays at \(b_0\). Write \(\omega_l=y_l/|y_l|\) and
\(U_l=m|y_l|^2/S_0\). These are independent directions and mass factors,
with \(\omega_l\) uniform and \(U_l\) distributed as \(\chi_d^2/d\), of
mean one and second moment at most three. By homogeneity of the fixed
residual field each reference row in absolute values follows direction
\(u(t,\omega_l)\) with mass \(r(t,\omega_l)U_l/m\). Each ReLU pair
follows opposite directions with half this mass each. Thus the
independent contributions, counted by draws, have mean summing to
\(\overline{\mathcal A}\) and zero odd part.

Put \(I_0=\int_0^{t_0}(1+A+S)\,dt\) and
\(N(t)=\|\mathcal A(\Upsilon(t))-\overline{\mathcal A}(t)\|\). Equation
(M.8) gives \(r\le S_0\exp(C_0 I_0)\). Each draw contributes norm at
most \(C_0 r U_l/m\). Summing variances and integrating gives \[
 \mathbb E\left[N(t_0)^2+\int_0^{t_0}N^2\,dt\right]
 \le C_0(1+t_0) S_0^2 e^{C_0 I_0}/m .                           \tag{M.35}
\] The event \(\sum_l U_l/m\le2\) has failure probability at most
\(2/m\) by the variance bound. On this event \(S_Z(0)\le2S_0\) and
\(\mathcal L(0)\le C_0(S_0+A)^2\) by (M.10).

For (M.4) the physical loss satisfies \[
 \dot{\mathcal L}\le-\tfrac12\|\nabla\mathcal L\|^2
                 +\tfrac12d^{-2H}(S_Z+1).                       \tag{M.36}
\] On any interval up to \(d^T\) with \(2H>T+5\), (M.34) bounds
\(S_Z+|b-b_0|\) by \(O_{B,\kappa}(d)\) up to first contact with
\(\mathcal L(0)+1\). The possible increase \(O_{B,\kappa}(d^{T+1-2H})\)
excludes contact, so this bound holds throughout. For the logarithmic
comparison alone take a physical horizon at most \(d\) for large \(d\)
and \(H\ge4\). For fixed data and exact flow use (M.34) directly. Write
\(M_1\) for a bound on \(\|Z\|\), fixed in the latter case and
\(C_0\sqrt d\) in the polynomial case.

Set \(\Delta=\Theta-\Upsilon\) and \(D_1=\|\Delta\|\), including the
linear coefficient. For the fixed residual field
\(-D\mathcal A(\cdot)^*\mathcal R\) the Lipschitz constant is at most
\(C_0(S+A)\) by the test row formula in Lemma 4, uniformly over all rows
by summing squares. The odd residual is zero. Appendix A (A.16) gives
the target-independent bounds \[
 \|\mathcal A(\Theta)-\mathcal A(\Upsilon)-D\mathcal A(\Theta)\Delta\|
 \le C_0(\|Z\|^{1/2}D_1^{3/2}+D_1^2),\qquad
 \|D\mathcal A(\Theta)\|\le C_0(1+\|Z\|).                         \tag{M.37}
\] Subtract the two equations. Besides the fixed field difference and
the error, the pairing in \((D_1^2)'/2\) is
\(-\langle D\mathcal A(\Theta)\Delta,\mathcal A(\Theta)-\overline{\mathcal A}\rangle\).
For vectors \(a,b\) we have
\(-2\langle a,b\rangle=\|a-b\|^2-\|a\|^2-\|b\|^2\). Here the two vectors
differ by at most \(N\) plus the remainder in (M.37). Completing the
negative square bounds this term by \(C_0(N^2+M_1D_1^3+D_1^4)\). The
error in normalized time has norm at most \(C_0d^{-H}(1+M_1)\). Up to
\(D_1=1/(1+M_1)\) the last two powers are bounded by \(2D_1^2\). Using
the squared norm bound on the error and integrating the resulting linear
inequality from \(D_1(0)=0\) yields on every stopped interval \[
 \sup D_1^2\le C_0e^{C_0 I_0}
 \left(\int_0^{t_0}N^2\,dt+t_0(1+M_1)^2d^{-2H}\right).          \tag{M.38}
\] Omit the error term for exact flow. The negative square uses both
output components, so no pairing is required along the trajectory being
compared.

For fixed data (M.35) tends to zero, excluding the stop with probability
tending to one by (M.38). By (M.37) integrated along the final segment
the output error is at most \(N(t_0)+C_0(1+M_1)D_1(t_0)\), hence tends
to zero in probability. For logarithmic times
\(I_0=O_{B,\kappa,C_1}(\log(2d))\) by (M.13). By (M.35) and
Markov\textquotesingle s inequality, outside probability at most \(1/d\)
the left side inside its expectation is at most \(d^{p_1}/m\) for some
fixed \(p_1\). Thus (M.38) and \(N(t_0)^2\) are bounded by
\(d^{p_2}(m^{-1}+d^{-2H})\) for a fixed \(p_2\ge p_1\) independent of
\(P,H\). Choose \(P>p_2+10\), then \(H_1\ge4\) with \(2H_1>p_2+10\).
This excludes the stop and gives output error \(o(d^{-3})\). The
continuum residual norm is \(O(d)\) by (M.12), proving the loss
assertion. Intersect the two events for the models. The estimates use
the same reference for all errors. \(\square\)

\textbf{Corollary 16 (continuum convergence and exact finite training).}
Theorem 2 and parts 1 and 2 of Theorem 1 hold.

\emph{Proof.} If the continuum reaches physical loss strictly below
\(\epsilon_*\), apply Lemma 15 for fixed data at entry and any fixed
later time. The two convergences in probability hold jointly. Finite
loss at entry lies below \(\epsilon_*\) with probability tending to one,
so (M.33) passes to the two deterministic limits by continuity,
including at zero. This proves convergence of continuum loss.

Put \(\eta_*=\epsilon_*/8\). For two teachers take this tolerance in
Proposition 13. This puts both physical losses below \(\epsilon_*/4\)
since \(\ell^2\mu^2\le1\). The dimension cutoff is independent of
\(S_0\). To handle a ratio bound \(K\), let
\(a_{\min}=\min_{i\le k}a_i\). Divide weights and mass by \(a_{\min}\),
rows by \(\sqrt{a_{\min}}\) and energy by \(a_{\min}^2\), and multiply
normalized time by \(a_{\min}\). Indeed the field in (M.8) divides by
\(a_{\min}\), giving the scaled equations. The corresponding ReLU linear
start keeps the odd residual zero. The new weights lie in \([1,K]\), so
use the preceding threshold in scaled units. This proves the large
dimension part of Theorem 2, and Corollary 7 gives the plane. For one
teacher use this same scaling and Appendix A, Theorem I, for unit
weight. Its logarithmic estimate applies with an enlarged fixed \(B\) to
\(S_0/a_1\) for large \(d\) in Theorem 1. In the scaled absolute value
model use physical tolerance \(\min(1/2,\mu^2\eta/\kappa^2)\), which
ensures original \(E\le\eta\) in both models. Clock conversion costs a
bounded factor.

For the specified mass interval, (M.5) gives the logarithmic bound for
each fixed \(\eta\) in rank two. Use only \(\eta_*\) to choose the
deterministic first entry time \(t_0\) for Lemma 15, with \(C_1\)
depending only on \(B,\kappa\). Its width exponent therefore precedes
every choice of \(q\). On the event in that lemma both exact finite
flows reach \(\mathcal L\le\epsilon_*/2\). Lemma 14 gives parameter
convergence, and (M.33) gives the stated two loss levels within bounded
additional physical time for \(k\le2\). \(\square\)

\subsection{Perturbations and empirical training}

\textbf{Lemma 17 (accuracy after entry).} With \(P\) as in Corollary 16,
the assertion of Theorem 1 for (M.4) holds.

\emph{Proof.} Fix \(q>0\) and choose \(T>2+3q/2\). Choose \(H\ge H_1\)
with \(2H>T+5\) and \(H>2+3q/4\). On the event in Lemma 15 the loss is
at most \(\epsilon_*/2\) at physical time \(t_0/(\ell^2\mu^2)\) in each
model, where \(t_0\) is the deterministic entry time in Corollary 16. Up
to \(d^T\) the mass and coefficient bound following (M.36) holds. For
\(a=d^{-q}/2\) and \(a\le\mathcal L\le\epsilon_*\), (M.32) gives \[
 \|\mathfrak e\|\le d^{-H}\sqrt{S_Z+1}\le\tfrac12\gamma a^{3/4}
 \le\tfrac12\|\nabla\mathcal L\|,\qquad
 \dot{\mathcal L}\le-\tfrac12\gamma^2 a^{3/2}                     \tag{M.39}
\] almost everywhere for large \(d\). From above \(a\), integration
excludes the upper endpoint and forces contact with \(a\) within
\(O(a^{-3/2})\) additional time. From at or below \(a\), any excursion
above it would have a component starting at \(a\) on which integration
up to the upper endpoint or any earlier point contradicts increase. Thus
the loss stays at most \(a\) after reaching it. The physical comparison
time is \(O(\log d)\), so the whole last unit is covered. \(\square\)

\textbf{Lemma 18 (empirical velocities).} Both empirical inclusions
admit global solutions and the smaller velocity sets are contained in
the larger ones.

\emph{Proof.} For fixed data the empirical loss is locally Lipschitz.
The hyperplanes \(z_l^T X_\nu=0\) from nonzero observations partition
parameter space into finitely many cells. On each open full dimensional
cell the ordinary gradient extends continuously to its closure since the
whole row derivative vanishes at zero. At a differentiability point on a
face each incident full dimensional cell gives the same gradient by
testing directional derivatives in an open cone into the cell. Hence the
smaller gradient set is the convex hull of these finitely many incident
gradients and is upper semicontinuous by continuity on closed cells. The
larger set is locally bounded with closed graph by compactness of the
slope intervals, closed slope graphs and the derivative bound
\(2|z_l||X_\nu|\) at each observation. It is upper semicontinuous,
compact valued and convex by affinity in the slopes. It contains every
incident gradient and hence their convex hull. Zero observations
contribute zero.

For either negative gradient set, on a closed ball around the initial
point use a common speed bound and take Euler polygons with mesh tending
to zero on a short interval that keeps them in the ball. A subsequence
converges uniformly by equicontinuity. At a fixed time, upper
semicontinuity places all velocities from a neighbourhood of the
limiting point in the velocity set there enlarged by any given closed
ball of positive radius about zero. For sufficiently short time
intervals around that time and sufficiently fine polygons their starting
points for those steps lie in the neighbourhood. Convexity places the
corresponding difference quotients in the enlargement. Pass to the
uniform limit, differentiate where possible and let the enlargement
shrink to zero. This proves local existence.

Along an absolutely continuous solution each preactivation has
derivative zero almost everywhere on its zero set. Indeed at
differentiability points that are accumulation points of zeros this
follows by difference quotients, and isolated zeros are countable. A
zero row has zero output differential. The chain rule therefore gives
the same derivative of \(\mathcal L_n\) with every allowed gradient
almost everywhere, in particular
\(\dot{\mathcal L}_n=-\|\dot\Theta\|^2\). The length up to time \(s\) is
at most \(\sqrt{s\mathcal L_n(0)}\). A finite terminal time admits a
limit and local continuation. \(\square\)

\textbf{Lemma 19 (uniform sampling).} For fixed \(R,h_0>0\) there is
\(C_2\) depending only on \(R,h_0,\kappa\) such that, with probability
\(1-o(1)\) over the inputs, for both models, every
\(n\ge\lceil d^{C_2}\rceil\), all parameters with \(S_Z+|b-b_0|\le d^R\)
and every \(g_n\in\mathcal G_n(\Theta)\), \[
 |(g_n-\nabla\mathcal L)_l|\le d^{-h_0}|z_l|,\qquad
 |(g_n-\nabla\mathcal L)_b|\le d^{-h_0}.                          \tag{M.40}
\]

\emph{Proof.} For unit vectors \(a,v,w\) let \(F_a(X)\) be the absolute
value, positive part or identity applied to \(a\cdot X\). Let \(s_v(X)\)
be one, the sign or the positive argument indicator at \(v\cdot X\),
with arbitrary admissible slopes at zero separately at each observation.
We first control empirical means of \[
 F_a(X)(w\cdot X)s_v(X)                                         \tag{M.41}
\] to accuracy \(d^{-K_1}\) for fixed \(K_1>0\), simultaneously for
\(n\ge n_0=\lceil d^{2K_1+16}\rceil\). At the population level a fixed
choice at zero has no effect.

Truncate to \(|X|\le d\). For \(U_{\rm tail}=|X|^2{\bf1}_{|X|>d}\), the
sum of its first two moments is at most \(e^{-c_1d^2}\) for large \(d\)
and an absolute \(c_1>0\), by \(\mathbb E e^{|X|^2/4}=2^{d/2}\) and
absorption of polynomial factors into \(e^{|X|^2/8}\). For the centred
independent sums of this envelope, bound the probability of crossing
absolute level \(2^j n_0 d^{-K_1-4}\) by time \(2^{j+1}n_0\) by the
terminal variance divided by the squared level. Indeed conditioning on
the first crossing, the remaining increments have zero mean
independently of the past. Summing for \(j\ge0\) gives at most
\(4d^{2K_1+8}\mathbb E U_{\rm tail}^2/n_0=o(1)\). Thus all omitted
empirical and population tails cost \(O(d^{-K_1-4})\).

Use sphere nets of mesh \(\xi=d^{-2K_1-12}\) and size at most
\((1+2/\xi)^d\) by packing disjoint balls of radius \(\xi/2\) around a
maximal separated set. Fix one slope at zero on the nets. On the
truncated ball replacement by net points changes (M.41) by at most \[
 C_0\xi d^2+2d^2{\bf1}_{|v_{\rm net}\cdot X|\le d\xi}.
\] Indeed a slope change needs the displayed band, of probability at
most \(C_0d\xi\) by the one-dimensional Gaussian density. This also
covers all choices at a kink. For a variable \(Y\) bounded by \(d^2\) in
absolute value, the logarithm of
\(\mathbb E\exp(\lambda(Y-\mathbb E Y))\) has value and derivative zero
at zero. Its second derivative is the variance under the exponentially
tilted probability, at most \(d^4\). Thus the logarithm is at most
\(\lambda^2 d^4/2\). By independence and the exponential moment bound
with \(\lambda=\pm u/d^4\), the two-sided failure probability at
tolerance \(u\) for a mean of \(n\) copies is at most
\(2\exp(-nu^2/(2d^4))\). Apply this to the truncated net products and
the band indicators with \(u=d^{-K_1-4}\). The union bound over the
finitely many types, nets and all prefixes is at most \[
 C_0(1+2/\xi)^{3d}\sum_{n\ge n_0}
 \exp(-c_1 n d^{-2K_1-12})=o(1)
\] by the geometric sum and \(n_0 d^{-2K_1-12}\ge d^4\), decreasing
\(c_1\) if necessary. Thus population and empirical replacement costs
are \(o(d^{-K_1})\), giving the asserted product accuracy.

For a nonzero row \(z=|z|u\) the linear form obtained with the selected
slope, evaluated on a unit vector \(w\), is \[
 |z|[(u\cdot w) F_u(X)+(w\cdot X)s_u(X)]                         \tag{M.42}
\] with the matching feature and slope. For a fixed nonzero row this is
the output derivative in direction \(w\) almost surely under the
population law. The first feature in brackets has the form
\((u\cdot X)s_u(X)\) even at zero. The residual is a sum of features
with absolute coefficient sum at most \(S_Z+2A+|b-b_0|\) since
\(|b_0-b_*|\le A/2\). The coefficient derivative uses slope one.
Expanding the products and taking the supremum over \(w\) gives row
error at most \(2|z|(S_Z+2A+|b-b_0|)d^{-K_1}\) and coefficient error at
most \((S_Z+2A+|b-b_0|)d^{-K_1}\). Zero rows have zero error. Take
\(K_1>h_0+R+4\) and \(C_2=2K_1+16\). No union over parameters or widths
is required. \(\square\)

\textbf{Lemma 20 (population velocities and interpolation).} On
\(S_Z+|b-b_0|\le d^4\), write \(g_{\rm pop}=\nabla\mathcal L\). There is
a polynomial bound \(Q_2\) independent of width such that for two points
in this region at distance \(D_2\), denoting the second by tildes, \[
\begin{aligned}
 |(g_{\rm pop})_l|&\le Q_2|z_l|,\qquad |(g_{\rm pop})_b|\le Q_2,\\
 |(g_{\rm pop}-\widetilde g_{\rm pop})_l|
 &\le Q_2(|z_l-\widetilde z_l|+|\widetilde z_l|D_2),\qquad
 |(g_{\rm pop}-\widetilde g_{\rm pop})_b|\le Q_2 D_2 .
\end{aligned}                                                    \tag{M.43}
\] On the initialization event of Lemma 17 and the sampling event of
Lemma 19 with \(R=4,h_0=H+2\), for sufficiently large \(C\) and every
prefix \(n\ge\lceil d^C\rceil\), all flows for either empirical
inclusion and all linear interpolants of full batch descents with step
\(d^{-C}\) satisfy (M.4) up to physical time \(d^T\).

\emph{Proof.} The residual is bounded pointwise by
\((S_Z+2A+|b-b_0|)|X|\). Its change is bounded by \(C_0(1+d^2)D_2|X|\)
by the row difference bound \((|z|+|\widetilde z|)|z-\widetilde z||X|\)
and summation by the Cauchy-Schwarz inequality. For fixed rows, outside
the null hyperplanes of the nonzero rows, the derivative in (M.42) is
bounded by \(2|z||X|\). Its change is at most \[
 C_0|X|\left(|z-\widetilde z|+
 \min(|z|,|\widetilde z|){\bf1}_{\text{sign disagreement}}\right).
\] Indeed the smaller length times the chord between unit directions is
at most the row distance by the squared distance identity. Splitting the
length, direction and slope differences in (M.42) gives the bound, with
only the first term needed at a zero row. For nonzero rows the
disagreement has probability angle divided by \(\pi\) by rotational
invariance, independent of \(|X|\). The angle is at most \(\pi/2\) times
the chord. Integrating products with \(\mathbb E|X|^2=d\) therefore
gives (M.43), using the derivative difference against the first residual
and the row derivative (M.42) at the second point against the residual
difference. The linear coefficient uses simply \(w\cdot X\).

Take \(C\ge C_2\) from Lemma 19. Up to first exit from the region each
empirical flow satisfies (M.4) by (M.40) and Lemma 18. The bound
following (M.36) excludes exit by continuity, since the initial mass is
at most \(2Bd\) and the bound is \(O_{B,\kappa}(d)\).

For descent let \(h_{\rm step}=d^{-C}\). At any grid point in the region
the total speed and the row speed divided by row length for nonzero rows
are at most \(d^{p_3}\) for a fixed \(p_3\) by (M.40), (M.43) and
\(\sum_l |z_l|^2\le d^4\). Enlarge \(p_3\) so \(Q_2\le d^{p_3}\). A zero
row has zero step. On a linear segment, displacement is at most
\(h_{\rm step}d^{p_3}\), with this same bound times starting length per
row. Take \(C>2p_3+H+4\). Row lengths then remain within a factor two of
starting lengths. Up to first exit, (M.43) bounds the gradient change by
\(2h_{\rm step}d^{2p_3}\) times starting length per row and by
\(h_{\rm step}d^{2p_3}\) for the coefficient. Including the sampling
error at the grid point gives (M.4), since \[
 2d^{-H-2}+4h_{\rm step}d^{2p_3}\le d^{-H}
\] for large \(d\). Again (M.36) excludes exit. Interpolate through the
first grid point at or beyond the horizon, using only the part up to the
horizon. \(\square\)

\textbf{Conclusion of Theorem 1.} Choose \(P\) by Corollary 16, then
\(T,H\) by Lemma 17 and \(C\) by Lemmas 19 and 20. The intersection of
the initialization and input events has probability \(1-o(1)\) and is
common to both models, all indicated prefixes and all choices of
velocities. The estimates are uniform because the mass and weight bounds
control every constant, the starting directions are uniform, and the
linear target enters only through differences from \(b_0\). Lemma 17
applies to each flow and interpolant. Finally \[
 0\le d^T-d^{-C}\lfloor d^{C+T}\rfloor<d^{-C}\le1,
\] so the stated grid point lies in the last unit. This proves the
empirical assertion and completes the proof. \(\square\)

\section{Every fixed number of teacher neurons with fixed weights}\label{app:N}
\subsection*{Overview}
\addcontentsline{toc}{subsection}{Overview}

Measure each teacher coordinate relative to the length perpendicular to
the teachers. Its initial size is of order \(d^{-1/2}\) and its early
growth rate is the teacher weight. Around each predicted date we obtain
a limiting flow for the lines of that weight. Earlier directions are
fixed in this limit and later lines contribute a target mass at zero
projection. The new ratios enter with a Gaussian law.

The main difficulty is that stationarity alone allows mass away from the
desired lines. We compare the ratios with a scalar motion on one axis.
Expansion in the incoming radius limits the time that most such motions
can spend between zero and the pole. The Gaussian cost of large radii
then rules out persistent positive loss. To pass to the next date we
compare each direction with the direction obtained by setting the
waiting Gaussian coordinates to zero in the same field. This controls
the mass carried by rare labels and preserves independence at the start
of the next limiting flow. A comparison of outputs at one deterministic
time suffices for finite training.

\subsection{Models and conclusions}

Let \(e_1,\ldots,e_k\) be orthonormal in \(\mathbb R^d\), \(a_i>0\),
\(\Lambda=\sum_i a_i\), and \(X\sim N(0,I_d)\). Write \(v_i=e_i^Tv\) for
a teacher coordinate, \(|\cdot|\) for Euclidean length or absolute value
and \(x_+=\max(x,0)\). For student rows \(Z=(z_l)\) the two student and
teacher functions are \[
\begin{array}{c|c|c}
 & f_\Theta(X)& f_*(X)\\ \hline
 \text{absolute values}&\sum_l |z_l|\,|z_l^TX|&\sum_i a_i|e_i^TX|\\
 \text{ReLU}& b^TX+\sum_l |z_l|(z_l^TX)_+&
 b_*^TX+\sum_i a_i(e_i^TX)_+
\end{array}                                                       \tag{N.1}
\] where \(b_*\) is arbitrary. All student parameters \(\Theta\) are
trained in the Euclidean metric, with squared row lengths summed. In
ReLU start the linear coefficient at \(b_0=b_*+\tfrac12\sum_i a_i e_i\),
the best linear fit to the teacher by parity. Omit coefficient terms for
absolute values. For independent copies \(X_\nu\) of \(X\) labelled by
\(f_*\), write \[
 \mathcal L=\tfrac12\mathbb E(f_\Theta-f_*)^2,\qquad
 \mathcal L_N=\tfrac1{2N}\sum_{\nu=1}^N(f_\Theta(X_\nu)-f_*(X_\nu))^2.
                                                                    \tag{N.2}
\] A dot denotes differentiation in physical time \(s\). Population flow
is \(\dot\Theta=-\nabla\mathcal L\). Use \(\mu=\sqrt{2/\pi}\) and
\(\ell=1\) for absolute values, \(\ell=1/2\) for ReLU. A prime on a
trajectory denotes differentiation in normalized time
\(t=\ell^2\mu^2s\), also after a translation of this clock.

The uniform continuum replaces summation over rows by integration over
uniform probability on \(\mathbb S^{d-1}\), with the corresponding
\(L^2\) metric on rows. Start at \(z(0,\omega)=\sqrt{S_0}\,\omega\). At
finite width draw independent \(y_l\sim N(0,S_0 I_d/(md))\),
\(1\le l\le m\), independently of the observations. Use the rows \(y_l\)
for absolute values and the \(2m\) rows \(\pm y_l/\sqrt2\) for ReLU. The
pairs are imposed only initially.

Write \(r=|z|^2\), \(u=z/|z|\) for nonzero rows. The direction measure
\(M\) sums or integrates \(r\delta_u\) over such rows and \(S\) denotes
its mass. Write \(x=(u_i)_{i\le k}\), \(y=\sqrt{1-|x|^2}\) and call
\((x,y)\) the lifted projection. In a projected measure \(\delta_0\)
means mass at \(x=0\), thus \(y=1\). Put
\(\pi_i=(\delta_{e_i}+\delta_{-e_i})/2\), using the corresponding
coordinate vectors in the projection. Set \[
 \psi_u=|u^TX|/\mu,\qquad
 \mathcal F=\int\psi_u\,dM,\quad \mathcal F_*=\sum_i a_i\psi_{e_i},
 \qquad E=\tfrac12\|\mathcal F-\mathcal F_*\|_2^2,                 \tag{N.3}
\] with Gaussian \(L^2\) norm. Along the population flows from these
starts \(\mathcal L=\ell^2\mu^2 E\).

For empirical training let \(\mathcal G_N(\Theta)\) be the set of formal
gradients of \(\mathcal L_N\) in (N.2), choosing slopes independently
for each row and observation at zero, in \([-1,1]\) for absolute values
and \([0,1]\) for ReLU. A zero row has zero differential. Empirical
flows are absolutely continuous solutions of
\(\dot\Theta\in-\mathcal G_N(\Theta)\) almost everywhere. We also allow
the differential inclusion using the closed convex hull of limits of
gradients at nearby differentiability points. Full batch gradient
descent takes \(\Theta_{j+1}=\Theta_j-h_{\rm step}g_j\) with any
\(g_j\in\mathcal G_N(\Theta_j)\).

\textbf{Theorem 1.} Consider orthonormal teachers and either of the
activations \(|x|\) and ReLU in (N.1). Fix \(k\ge1\), \(\kappa\ge1\),
\(c_1,c_2>0\) and a gap \(\Delta_0>0\). Suppose \[
 c_1/d\le S_0\le c_2d,\qquad
 \kappa^{-1}\le a_i\le\kappa,\qquad
 a_i\ne a_j\ \Longrightarrow\ |a_i-a_j|\ge\Delta_0 .
                                                                    \tag{N.4}
\] All conclusions as \(d\to\infty\) are uniform over these data in both
models. The probability bounds are uniform even though the events may
depend on the data. Order groups of equal weights by decreasing weight.
With natural logarithms put \[
 t_a=\frac{\log d}{2a},\qquad t_0=(\kappa+1)\log d,\qquad
 \alpha=\pi/2,\qquad \beta=\alpha-1 .                              \tag{N.5}
\]

\textbf{(A)} In the continuum, for fixed \(1/2<q<1\), \(0<\theta<1\),
the first time at which \(M\{u_i^2\ge q\}\ge\theta a_i\) is
\(t_{a_i}+O(1)\). The same estimate holds for simultaneous attainment
within a group. At times with diverging delay after a date and diverging
time remaining before the next date, let \(I\) consist of exactly the
lines through that date. After the last date require only the diverging
delay. Then the projected measure and energy satisfy \[
 M_{\rm proj}=\sum_{i\in I}a_i\pi_i+\sum_{j\notin I}a_j\delta_0+o(1),
 \qquad E=\frac{\beta}{2}\sum_{j\notin I}a_j^2+o(1),             \tag{N.6}
\] where measure errors are weak. In particular \(\mathcal L=o(1)\) at
normalized time \(t_0\). For each sufficiently large \(d\) the continuum
loss tends to zero as time tends to infinity.

\textbf{(B)} There is \(P=P(k,\kappa)\) such that for
\(m\ge\lceil d^P\rceil\) both population flows have loss \(o(1)\) in
probability at \(t_0\) and, with probability \(1-o(1)\), converge in
parameters to exact fits.

\textbf{(C)} Take \(m=\lceil d^P\rceil\). For every fixed \(A>0\) there
are \(T,C_{\rm s}>0\) depending only on \(k,\kappa,A\) such that with
joint probability \(1-o(1)\), simultaneously for both models and every
prefix \(N\ge\lceil d^{C_{\rm s}}\rceil\), all empirical flows have
population loss at most \(d^{-A}\) at physical time \(d^T\). Both
inclusions admit global solutions. Every full batch descent with
constant step \(d^{-C_{\rm s}}\) has this accuracy at index
\(\lfloor d^{C_{\rm s}+T}\rfloor\).

Every fixed positive list is covered by choosing bounds and a gap. The
offsets and the dimension required may depend on the gap. The dates
concern fixed cap and mass thresholds. They do not assert finite time
formation of atoms or convergence in continuum parameter norm.

\subsection{Field and projected limits}

We use \(M\) also for its projected measure when working on the
hemisphere. In estimates \(C\) denotes a finite positive bound which can
increase between occurrences. Until the finite training argument it may
depend on the fixed data in (N.4), unless more restricted dependence is
specified. We use spherical derivatives \(\nabla_s,\nabla_s^2\). Define
\[
\begin{gathered}
 J(z)=\sqrt{1-z^2}+z\arcsin z-1,\qquad
 U(z)=\arcsin(z)/z,\quad U(0)=1,\\
 Q(u)=\int J(u\cdot v)\,dM(v).
\end{gathered}\tag{N.7}
\]

\textbf{Lemma 2 (population field).} The continuum is unique and global.
It retains all teacher reflections, permutations within equal groups and
orthogonal symmetries of the complement. With
\(h(u)=\langle\mathcal F-\mathcal F_*,\psi_u\rangle\), \[
\begin{aligned}
 h(u)&=S-\Lambda+Q(u)-\sum_i a_iJ(u_i),\\
 u'&=-\nabla_s h,\qquad (\log r)'=-4h,\qquad S'=-4\int h\,dM,\\
 2E&=\int h\,dM-\sum_i a_i h(e_i),\qquad
 -E'=\int(4h^2+|\nabla_s h|^2)\,dM .
\end{aligned}                                                       \tag{N.8}
\] The field and its first two spherical derivatives have norms and
spatial Lipschitz constants at most \(C(S+\Lambda)\). For
\(a_{\max}=\max_i a_i\), \[
\begin{aligned}
 \min(S_0,\Lambda/\alpha)&\le S(t)\le\max(S_0,\Lambda+\beta a_{\max}),\\
 \int_0^t S&\le(\Lambda+\beta a_{\max})t+\tfrac14\log(S_0/S(t)),
 \qquad \sup_{t\ge1} S(t)\le C .
\end{aligned}                                                       \tag{N.9}
\]

\emph{Proof.} Apply Appendix M, Lemma 4, (M.8) to (M.13), valid at every
fixed rank. In particular, the normalized ReLU loss is half the squared
norm of the even residual in (N.3) together with the vector
\((\int r u+2(b-b_0))/\mu\) in a second orthogonal slot. Here the
integral denotes the row sum or label integral. Opposite directions
cancel the vector at \(b=b_0\) and the even row field is odd in the test
row. Uniqueness preserves this solution, also for the exact finite
pairs. Permutations follow by the same uniqueness. The kernel is
\(1+J(u\cdot v)\). For \(z=u\cdot v\), \(w=v-zu\), its spherical Hessian
is \[
 ww^T/|w|-z\arcsin(z)I_{\rm tan},                                \tag{N.10}
\] with zero quotient at \(w=0\). The quotient is Lipschitz by its
bounded derivative off zero and continuity along segments through zero.
Also \(\arcsin z=\alpha-\operatorname{dist}(u,v)\) in spherical
distance. These facts give joint Lipschitz control in the source and
test, with parallel transport for the test. The mass estimates follow
from \(4S(\Lambda-\alpha S)\le S'\le4S(\Lambda+\beta a_{\max}-S)\).
\(\square\)

The series argument for Appendix A, (A.1), gives \[
\begin{gathered}
 J(z)=\sum_{j\ge1}\eta_j z^{2j},\qquad
 \eta_j>0,\quad\sum \eta_j=\beta,\quad\sum 2j \eta_j=\alpha,\\
 J(z)\le\beta z^2,\quad 0\le U(z)-1\le\beta z^2 .
\end{gathered}\tag{N.11}
\] Indeed \(J'=\arcsin\) gives
\(\eta_j=\binom{2j-2}{j-1}/[4^{j-1}(2j-1)2j]\) by integration. The
endpoint sums follow by monotone convergence.

\textbf{Lemma 3 (projected flow).} On compact translated time intervals
with bounded masses and converging weights, the lifted measures of the
uniform continuum have subsequential limits as \(d\to\infty\). These
solve (N.8) on the hemisphere with \(Q(x)=\int J(x\cdot v)\,dM(v)\),
using only teacher coordinates in the product. The energies converge to
\[
 2E=(S-\Lambda)^2+
 \sum_{j\ge1}\eta_j\left\|\int x^{\otimes 2j}dM-\sum_i a_i e_i^{\otimes 2j}\right\|^2 .
                                                                    \tag{N.12}
\] Tensor norms are Euclidean. Constant marks on labels can be retained
if their mass weighted laws are tight on each compact interval.

\emph{Proof.} Put \(D_\perp=d-k\). Complementary invariance gives second
moment at most \(S/D_\perp\) on every unit complementary direction.
Omitting the complementary dot product costs at most
\(\alpha S/\sqrt{D_\perp}\) in potential and \(CS D_\perp^{-1/4}\) in
ambient gradient, by the second moment bound and the square root modulus
of arcsine. After omission the complementary gradient vanishes by
reflection. Before omission it is parallel to the test complement by
rotations. The direction of the test complement is therefore fixed along
each trajectory with \(y>0\). The lifted motion on a fixed meridian
describes \(y\) exactly, with reflection across \(y=0\). For the
limiting kernel lift the test to \((x,y,0)\) and the source to
\((v,0,\sqrt{1-|v|^2})\). This gives the regularity of (N.10) even at
the equator.

Bounded velocities and log mass rates give a common time Lipschitz bound
against tests of bounded Lipschitz norm one. Extract on a countable
dense family on the compact hemisphere and on increasing compact
intervals. With marks use compact exhaustion and tightness. Joint
continuity and finite spatial nets give uniform convergence of the
fields and first derivatives, using the omission estimates. The uniform
Lipschitz bounds give convergence of characteristic maps and
multiplicative weights on each fixed interval by Gronwall's inequality.
Transporting the measure from one time identifies the limit, also
backwards since the maps are invertible and the weights positive.
Differentiating the symmetric energy integral gives (N.8) in the limit.
Expansion by (N.11) gives (N.12), also valid before projection with full
directions. This proves energy convergence by the omission bound.
\(\square\)

In a projected problem the target may include an additional mass
\(\tau\ge0\) at zero projection. Include it in \(\Lambda\) and subtract
\(\tau h(0)\) in the pairing for \(2E\) in (N.8). It contributes no
positive order tensor. If (N.12) vanishes, equality of the second and
fourth diagonal moments gives \(\int x_i^2(1-x_i^2)dM=0\) for every
coordinate. The ball constraint, the second moments and total mass then
force the indicated poles and zero, with the stated split under
reflections.

\subsection{One group with a Gaussian incoming law}

Consider the projected equations with a set \(\mathcal O\) of old lines
of weights \(a_i>a\), a block of \(n\ge1\) new lines of equal weight
\(a\), and target mass \(\tau\ge0\) at zero. Thus
\(\Lambda=\sum_{\mathcal O}a_i+na+\tau\). The student consists of masses
\(m_i\pi_i\) on old lines and a measure \(\nu\) on the new ball,
invariant under signs and permutations there. These supports are
invariant by reflection. In Sections 3 and 4 coordinates in the ball are
local to the block. Put \[
\begin{aligned}
 R&=\int d\nu,\qquad c=S-\Lambda,\qquad
 f(x)=a\sum_{j=1}^n J(x_j)-Q(x),\qquad Q(x)=\int J(x\cdot v)d\nu(v),\\
 D&=f(e_1),\qquad B=\int v_1^2d\nu,\qquad F=a-B,\qquad
 H=\alpha a-\int v_1\arcsin(v_1)d\nu .
\end{aligned}                                                       \tag{N.13}
\] Then \(h=c-f\) on the ball and \(h(e_i)=c+\beta(m_i-a_i)\) on each
old line. Where \(y>0\) put \(p=x/y\), a signed vector. The equations
are \[
 x'=(I-xx^T)\nabla f,\qquad y'=-y\,x\cdot\nabla f,\qquad
 p'=\nabla f/y,\qquad m_i'=-4m_i[c+\beta(m_i-a_i)] .            \tag{N.14}
\]

An entire solution here is defined at every real normalized time, with
bounded total mass, positive old masses, and limit
\(\sum_{\mathcal O}a_i\pi_i+(na+\tau)\delta_0\) at \(-\infty\). Require
\(|c|+B=O(e^{\gamma t})\) there for some \(\gamma>0\). By the Gaussian
incoming law we mean that \(\nu\) is the image under \(g\mapsto x(t,g)\)
of \(w(t,g)d\mathbb P(g)\), where \(g\sim N(0,I_n)\),
\(t\mapsto x(t,g)\) follows (N.14) with \(y>0\) for almost every \(g\),
and \[
 e^{-at}p(t,g)\longrightarrow g\quad(t\to-\infty),\qquad
 w(t,g)=(na+\tau)\exp\left(4\int_{-\infty}^t
                    [f(x(s,g))-c(s)]\,ds\right).                 \tag{N.15}
\] Fields along trajectories are evaluated at the time of integration.

\textbf{Lemma 4 (ratio bounds).} Define for \(0\le z\le1\) \[
 \varphi_t(z)=a-\int v_1^2\,\frac{U(zv_1)}{U(z)}\,d\nu(v). \tag{N.16}
\] For each nonzero coordinate, \[
 (\log|p_i|)'=aU(x_i)-\partial_i Q/x_i
 \le U(x_i)\varphi_t(|x_i|),\qquad
 \varphi_t(0)=F\le D/\beta\le H/\alpha=\varphi_t(1).              \tag{N.17}
\] The rate inequality is an equality on axis \(i\). The function
\(\varphi_t\) is nondecreasing. Its derivative in the open interval is
positive and both middle comparisons are strict if
\(\nu\{0<|v_1|<1\}>0\).

\emph{Proof.} Expand \(\arcsin(x\cdot v)\) in the derivative of \(Q\)
and average over signs. After multiplication by \(v_i\) and division by
\(x_i\) only even powers with nonnegative coefficients remain. The pure
terms give \(\int v_i^2 U(x_iv_i)d\nu\). The expansion is justified by
absolute convergence since \(\sum |x_jv_j|\le1\). Permutations give the
same function (N.16) for each coordinate in (N.17). For a power series
with positive coefficients the derivative of its logarithm in \(\log z\)
is the mean exponent under its series weights, with derivative the
variance. Thus \(U(zv)/U(z)\) has strictly negative derivative for
\(0<|v|<1\) and \(0<z<1\). Applied to \(J\) this gives
\(zJ'(z)/J(z)<\alpha/\beta\) there, as in Appendix M, Lemma 5. Integrate
this inequality and \(J(z)\le\beta z^2\), strict for \(0<|z|<1\), to get
(N.17). \(\square\)

\textbf{Lemma 5 (incoming trajectories and uniqueness).} For a
prescribed field of this class each incoming vector specifies a unique
trajectory. Every neighbourhood of zero and of each pole has positive
block mass at every finite time under (N.15). There is at most one
entire solution with the stated incoming law and old masses.

\emph{Proof.} Near zero, signs and (N.11) give \(p'=ap+\mathcal R(t,p)\)
with \(\mathcal R(t,0)=0\) and \(\|D_p\mathcal R\|\le C(B+|p|^2)\),
since the linear student term is \(Bp\). In \(e^{-at}p\) the integral
equation from \(-\infty\) with initial value \(g\) has Lipschitz
coefficient at most \(C(B+(1+|g|)^2e^{2at})\) on the ball of radius
\(2(1+|g|)\). Up to \[
 t_g=-C_0-a^{-1}\log(1+|g|)
                                                                    \tag{N.18}
\] choose \(C_0\) so its integral is below \(1/4\). The integral map
preserves this ball in supremum norm and contracts there. Every solution
with that limit agrees sufficiently far back and hence everywhere by
ordinary uniqueness. On bounded label sets take a common cutoff. The
linearized integral equation is a contraction with the same bound and
constant term the identity matrix. Difference quotients converge to its
solution by continuity of the derivative and dominated convergence with
the integrable coefficient above. This gives continuous dependence and
differentiation in \(g\), with derivative of \(e^{-at}p\) tending to the
identity. Forward continuation follows on the sphere, since \(y\) stays
positive by (N.14).

Up to (N.18), \(|p|\le2|g|e^{at}\) by the integral bound, and
\(|f|\le C|p|^2\). Thereafter up to any fixed time the interval has
length at most \(C+C\log(1+|g|)\) if nonempty. The log mass rate and the
logarithmic rates of nonzero ratios are bounded, the latter because each
reflected velocity component vanishes on its coordinate face and is
Lipschitz, including the component in \(y\). Thus \(w,w^{-1},y^{-1}\)
are bounded by a polynomial in \(1+|g|\) up to any fixed time. Also
\(|x(t,g)|\le P_g e^{at}\), where \(P_g\) denotes such a polynomial
bound which may increase. The zero label stays at zero. For a positive
scalar argument \(r\) define \[
 W(r)=\log r+\int_0^r\left(\frac1{U(v/\sqrt{1+v^2})}-1\right)\frac{dv}{v}
 \quad(r>0).
                                                                    \tag{N.19}
\] It is increasing onto \(\mathbb R\) since \(1\le U\le\alpha\). On a
coordinate axis (N.17) gives
\(\frac{d}{dt}W(|p|)=\varphi_t(|x|)\ge a-B\). Thus
\(W(|p(t)|)\ge\log|g|+at-\int_{-\infty}^t B\) on a nonzero axis.
Arbitrarily large axis amplitudes reach arbitrarily small pole
neighbourhoods at that time. Continuity, Gaussian support and positive
weights prove the mass assertions.

For uniqueness of the field compare two solutions on the same Gaussian
labels. Write \(X_g=(x,y)\) for the lift, tildes for the second solution
and \(\delta\) for differences. Choose
\(0<\eta<\min(a,\gamma,\widetilde\gamma)\) and put \[
 N_t=\sup_{s\le t}e^{-\eta s}
 \left(\sum_{\mathcal O}|\delta m_i|+
 \mathbb E[|\delta w|+(w+\widetilde w)|\delta X_g|]\right)(s).
                                                                    \tag{N.20}
\] For negative times \(|w-(na+\tau)|\le P_g(e^{\gamma s}+e^{2as})\) by
(N.15) and the polynomial bounds. Also \(m_i-a_i=O(e^{\gamma s})\) by
solving (N.14) with coefficient \(-4\beta m_i\) from the bounded past.
The analogous estimates for the second solution show \(N_t<\infty\).

For \(s\le t\) sufficiently negative the spherical \(C^2\) field
difference at the same point is at most \(CN_t e^{\eta s}\) by (N.10) in
the source variable. The difference \(\delta f\) and its gradient vanish
at zero. Near zero, \(x\) is a regular chart on the lift, so the same
difference bound holds for the first two derivatives in \(x\). Hence the
forcing difference in the rescaled ratio equation up to a common cutoff
(N.18) is at most \(C(1+|g|)N_t e^{\eta s}\), by the first order bound
on the gradient in \(|x|\). Integrating with the preceding Lipschitz
coefficient gives \[
 |\delta X_g(s)|\le P_g N_t e^{(a+\eta)s},\qquad
 |f(x(s,g))-\widetilde f(\widetilde x(s,g))|
       \le P_g N_t e^{(2a+\eta)s}.                               \tag{N.21}
\] For the first bound beyond the cutoff, the spherical velocity
difference is bounded by \(C|\delta X_g|+CN_t e^{\eta s}\). The factor
in Gronwall's inequality over this interval is at most \(P_g\) and
\(e^{-as}\le e^{-at_g}\le P_g\). For the second, the field difference at
the same point costs \(CN_t e^{\eta s}|x|^2\) and the motion costs
\(C(|x|+|\widetilde x|)|\delta X_g|\) by the vanishing gradient near
zero and bounded derivatives elsewhere.

First use \(|\delta c|\le N_t e^{\eta s}\) in (N.15). This gives
\(|\delta w|\le P_g N_t e^{\eta s}\) by bounding the exponential
difference by the larger weight times the log difference. Consequently
\(|\delta\mathbb E(wf)|\le CN_t e^{(2a+\eta)s}\). Now
\(R'=-4Rc+4\mathbb E(wf)\). For
\(v=((\delta m_i)_{i\in\mathcal O},\delta R)\) and
\(D_0=\operatorname{diag}((a_i)_{i\in\mathcal O},na+\tau)\), subtraction
gives \[
 v'=\left[-4D_0\big(\mathbf1\mathbf1^T+
       \operatorname{diag}(\beta,\ldots,\beta,0)\big)+o(1)\right]v
       +O(N_t e^{(2a+\eta)s}).                                   \tag{N.22}
\] Here \(\mathbf1\) has every entry one. The symmetric matrix after
\(D_0\) is positive definite, since its quadratic form controls the old
components and the sum of all components. Hence the homogeneous equation
contracts exponentially in the norm from \(D_0^{-1}\) sufficiently far
back, by differentiation of the squared norm. Integrating from the
bounded past gives \(|v|+|\delta c|\le CN_t e^{(2a+\eta)s}\). Reinsert
this in (N.15) to get \(|\delta w|\le P_g N_t e^{(2a+\eta)s}\). All
Gaussian polynomial moments are finite, so (N.20) gives
\(N_t\le C e^{at}N_t\). The solutions agree for sufficiently negative
\(t\). On finite intervals the quantity in parentheses in (N.20) has
upper derivative at most a constant times itself, by (N.10), (N.14),
bounded rates and bounded integrated weights. This proves forward
uniqueness. \(\square\)

\subsection{Excluding positive limiting energy}

\textbf{Lemma 6 (stationary alternatives).} If an entire solution with
(N.15) has \(E\downarrow E_\infty>0\) at \(+\infty\), then \(\tau>0\).
At every limiting measure \[
 m_i=a_i-c/\beta,\qquad R=na+\tau+Lc,\qquad
 L=1+|\mathcal O|/\beta,\qquad
 2E_\infty=na(D-c)-\tau c .                                     \tag{N.23}
\] There are \(\epsilon,\delta>0\) such that at all sufficiently late
times \(\nu\{\epsilon\le|v_1|\le1-\epsilon\}\ge\delta\).

\emph{Proof.} The intersection of the nested compact connected weak tail
closures is compact and connected. Dissipation in (N.8) is continuous on
the compact space of measures of bounded mass and uniformly continuous
along the trajectory by the time modulus of Lemma 3. It is integrable,
so tends to zero. At each limit both \(h\) and its spherical gradient
vanish on the support. If the block is nonempty then \(c=f\le\beta a\)
there. Otherwise, summing the surviving old masses \(a_i-c/\beta\) gives
\(c<0\) since \(na+\tau>0\). Thus \(\limsup c\le\beta a\). As \(a_i>a\),
each old log mass rate is uniformly positive below a sufficiently small
positive mass at late times. It must reach that level if below and
cannot cross down. All old masses therefore survive. Summation and the
energy pairing (N.8) give (N.23).

Consider limits with block supported on zero and poles. If empty,
\(c<0\) and \(f\ge0\) throughout the block, excluding nearby nonempty
stationary supports. If only zero occurs, \(c=0\) and \(f=a\sum J(x_j)\)
vanishes only at zero, where the Hessian of \(h\) is \(-aI\). If both
types occur, \(c=D=0\) gives a fit. If only poles occur,
\(R/n=a-c/\beta\) by permutations and stationarity, whence
\(c=-\tau/(L+n/\beta)<0\) in the non-fit case. Then
\(f=(c/\beta)\sum J(x_j)\) takes value \(c\) only at poles, by (N.11)
and strictness off the endpoints. There the Hessian of \(h\) on the
block has entries \(c\) towards other teachers and \(\alpha c/\beta\)
towards the extra coordinate by (N.10).

In each nonempty non-fit case the value equation confines nearby
stationary supports to small neighbourhoods of the stated points. These
centres stay critical by reflections, including reflection of the lifted
coordinate. Fields converge in spherical \(C^2\) by joint continuity on
compact sets. Uniform definiteness and integration on geodesic radii
exclude other critical points there. The masses are fixed by (N.23) and
symmetry. Thus each of these alternatives, including the empty one, is
isolated among the limits and by connectedness would be the whole limit.

For an empty limiting block the eventual log growth is uniformly
positive throughout the block. For a limit only at zero, a pole has log
growth \(4\beta a\) and Hessian entries of \(h\) equal to \(\beta a\)
towards other teachers and \(\alpha a\) towards the extra coordinate.
For a limit only on poles, zero has growth \(-4c\) and Hessian
\(-(c/\beta)I\). In the last two cases a sufficiently small cap around
the indicated critical point is eventually invariant with uniformly
positive growth. Indeed the positive Hessian integrated on radii makes
\(-\nabla_s h\) point inwards. By Lemma 5 each cap has positive mass at
the start of this regime. All cases contradict bounded mass.

Failure of the claimed band bound would give a sequence of late times
with mass tending to zero in \(1/j\le |v_1|\le1-1/j\) as \(j\to\infty\).
Passing to a limit on open interior intervals and using permutations
leaves only zero and poles. This proves the bound. It makes both strict
gaps in (N.17) uniform and bounds \(\varphi_t'\) below by a positive
constant on each compact subinterval of \((0,1)\), by the strict
integrand estimates on the band.

If \(\tau=0\), (N.23) gives \(D-c>0\). For \(c\ge0\) this gives \(D>0\),
and for \(c<0\) use \(D\ge\beta(a-R/n)>0\) from (N.11) and
\(\int v_1^2d\nu\le R/n\). By compactness the positivity at limits is
uniform. At a pole the Hessian entries by (N.10) are \(H\) towards the
extra coordinate and \[
 H-a+\int \frac{v_j^2}{\sqrt{1-v_1^2}}\,d\nu\ \ge H-F\qquad(j\ne1) \tag{N.24}
\] towards other teachers, with zero quotient at poles. Both bounds are
positive by (N.17) and \(D>0\). The pole growth \(4(D-c)\) is also
uniformly positive. The same invariant cap argument proves the
contradiction. \(\square\)

\textbf{Lemma 7 (axis comparison).} For the same incoming radius the
trajectory on a coordinate axis dominates the ratio norm of any block
trajectory.

\emph{Proof.} For \(p\ne0\) let \(P(s)\) solve the auxiliary equation \[
 \frac{dP_i}{ds}=-P_i U(P_i/\sqrt{1+|P|^2}),\qquad P(0)=p . \tag{N.25}
\] Write \(L_1(p)=\sum_i p_i^2 U(x_i)/|p|^2\) with
\(x=p/\sqrt{1+|p|^2}\). Define \[
 V(p)=\lim_{s\to\infty}(\log|P(s)|+s)
     =\log|p|-\int_0^\infty (L_1(P(s))-1)\,ds .                  \tag{N.26}
\] Indeed \(|P(s)|\le e^{-s}|p|\) and \(L_1-1=O(|p|^2)\) near zero.
There \(DL_1=O(|p|)\) and the equation has derivative \(-I+O(|p|^2)\),
so the derivative of the solution map is \(O(e^{-s})\) locally uniformly
on compact initial sets as \(s\) grows. Differentiated integration gives
\(V\in C^1\) off zero. In the positive orthant the off-diagonal
derivatives of the auxiliary field are nonnegative by monotonicity of
\(U\). Its variational equation preserves the positive cone by adding a
bounded scalar diagonal on each finite interval, solving by iteration
and removing the scalar factor. Hence \(V\) is nondecreasing in each
modulus, by (N.26) and symmetry. Time translation in (N.26) gives \[
 p_i\partial_i V\ge0,\qquad \sum_i p_i\partial_i V\,U(x_i)=1 . \tag{N.27}
\] On an axis \(V(re_1)=W(r)\) by this identity and the asymptotic
\(\log r+O(r^2)\) at zero. Since \(L_1(p)\le U(|p|/\sqrt{1+|p|^2})\),
radial decay in the auxiliary equation is fastest on the axis at a given
norm. Scalar comparison and (N.26) give \(W(|p|)\le V(p)\le\log|p|\).

Put \(\chi(r)=r/\sqrt{1+r^2}\). Along the actual motion, (N.17) and the
nonnegative weights above give \[
 V'\le\varphi_t(\max_i |x_i|)\le
 \varphi_t\big(\chi(W^{-1}(V))\big).                              \tag{N.28}
\] Equality holds on an axis. The last scalar right hand side has
derivative \(\varphi_t'(z)z(1-z^2)U(z)\) at \(z=\chi(W^{-1}(V))\), of
order \(O(z^2)\) near zero by (N.11). The two scalar values for a label
and its axis comparison differ by \(o(1)\) at \(-\infty\) by (N.15), and
the intervening Lipschitz bound is \(O_g(e^{2at})\) there. Comparison
from finite negative times and passage to the limit prove dominance in
\(V\), hence in norm by the lower bound on \(V\). Coordinate faces
follow by restriction and the zero label separately by (N.14).
\(\square\)

Assume still \(E_\infty>0\). Translate the clock so the band and gaps of
Lemma 6 hold for \(t\ge0\). Keep the original Gaussian labels, so the
incoming coefficient in this clock is a fixed positive multiple of
\(g\). The polynomial bounds through time zero in Lemma 5 still hold.
Put \[
 I(t)=\int_0^t H/\alpha,\qquad Z_D(t)=\int_0^t D,\qquad
 G(t)=4\int_0^t(D-c). \tag{N.29}
\] For some \(\epsilon_1>0\), uniformly for \(0\le t\le T\) as
\(T\to\infty\), \[
 Z_D(t)\le\beta I(t)-\epsilon_1 t,\qquad
 G(t)=\frac4{na+\tau}\big(2E_\infty t+\tau Z_D(t)\big)+o(T).
                                                                    \tag{N.30}
\] The first follows from (N.17). In the second the pointwise error in
the integrand tends to zero by (N.23) at every limit. The integral of
its absolute value up to \(T\) is \(o(T)\).

Choose \(\rho>0\) with mass bounded below at \(|p|\ge\rho\) throughout
\(t\ge0\) by Lemma 6. Let \(q_*(t)\) be the positive Gaussian label
radius whose first axis trajectory has \(p_1(t)=\rho\). The axis
equation for \(W\) has nondecreasing right hand side in \(W\), so
differences are at least the initial log radius differences. Continuity
and the limits at zero and infinity from Lemma 5 give a unique
continuous \(q_*\). Define the running maximum \[
 M_*(T)=\max_{0\le t\le T} q_*(t)^2/2 .                           \tag{N.31}
\] By Lemma 7 the mass at \(|p|\ge\rho\) requires \(|g|\ge q_*(t)\). By
(N.15), the polynomial bound at clock zero and bounded subsequent rates
it is at most \(C e^{Ct}(1+q_*)^C e^{-q_*^2/2}\). For this estimate and
those below, a polynomial times the radial Gaussian density integrates
above \(r\) to at most \(C(1+r)^C e^{-r^2/2}\) by integration by parts.
Absorbing the logarithm of the polynomial into \(q_*^2/4+C\) gives
\(M_*(T)=O(1+T)\).

\textbf{Lemma 8 (occupation and Gaussian cost).} Under the positive
energy assumption, \[
 G(T)\le M_*(T)+o(T).                                             \tag{N.32}
\] On any sequence with \(M_*(T)/T\to m_*>0\), for each fixed
\(0<\lambda_1<\lambda_2<m_*\) there are \(w_*\in[0,T]\) with \[
 I(w_*)=o(T),\qquad G(w_*)\ge\lambda_1 T-o(T).                    \tag{N.33}
\]

\emph{Proof.} Consider positive first axis labels of radius
\(\sqrt{2\lambda T}\) with \(\lambda\) in a compact subinterval of
\((0,\infty)\). For any fixed compact interval of positive finite ratios
and \(\delta>0\), the length of the set of \(\lambda\) spending at least
\(\delta T\) time there in \([0,T]\) tends to zero. Indeed put
\(J_{\rm ax}(t)=\partial W(p_1(t))/\partial\log|g|\). It tends to one at
\(-\infty\) by Lemma 5 and (N.19). The scalar variational equation
preserves positivity and gives
\((\log J_{\rm ax})'=\varphi_t'(x_1)x_1(1-x_1^2)U(x_1)\) by (N.28). This
is nonnegative, and bounded below by a positive constant on the
indicated interval for \(t\ge0\). At a point in the interval when half
the occupation has accumulated, move to a grid time in \([0,T]\) within
one unit, using integers and the endpoints. Bounded log speed enlarges
the ratio interval by a fixed factor and the derivative is then at least
\(\exp(c_\delta T-O(1))\) for some \(c_\delta>0\). At each grid time the
integral of the derivative over the preimage of the enlarged interval in
log radius is at most its bounded \(W\) length by monotonicity. Since
\(d\log |g|=d\lambda/(2\lambda)\), summing over the grid gives
exceptional length \(O((1+T)e^{-c_\delta T})\). Taking intervals
\([1/j,j]\) and tolerances \(1/j\) for a sufficiently slowly increasing
number of integers \(j\) makes their total exceptional length \(o(1)\).
Thus in any interval of \(\lambda\) of fixed positive length within the
compact range, even a moving interval, we can select labels spending
\(o(T)\) time in every fixed compact ratio interval.

For (N.32) fix \(\delta>0\) and select such a label with \[
 M_*(T)/T+\delta\le\lambda\le M_*(T)/T+2\delta . \tag{N.34}
\] Its axis stays above \(\rho\) by (N.31) and monotonicity in the label
radius. Write \(l=\log p_1\) on this axis. By boundedness and uniform
continuity at the pole, \[
 \int_0^T\big(|f-D|+|l'-H|+\min(1,e^{-l})\big)=o(T).             \tag{N.35}
\] Indeed the time in \([\rho,K]\) is \(o(T)\) for each fixed \(K\), and
the errors above \(K\) tend uniformly to zero as \(K\) grows by (N.17)
and the kernel bounds. Also \(|l(0)|=O(\log T)\) by the polynomial bound
of Lemma 5 and \(p_1(0)\ge\rho\). Every prefix therefore satisfies
\(\int_0^s H\ge-o(T)\), and \[
 \int_0^s(F-H)\le(1/\alpha-1)\int_0^s H\le o(T)
 \qquad(0\le s\le T).                                           \tag{N.36}
\]

To transfer the gain to positive probability, write
\(\widetilde l=\log\widetilde p_1\) and
\(z_j=\widetilde p_j/\widetilde p_1\) for \(j>1\) on a neighbouring
trajectory with \(\widetilde p_1>0\). While
\(|\widetilde l-l|+|z|\le1/2\), \[
\begin{aligned}
 |\widetilde l'-l'|&\le C_\rho |z|+
           C_\rho\min(1,e^{-l})|\widetilde l-l|,\\
 (\log|z_j|)'&\le F-H+C_\rho(|z|+|\widetilde l-l|)+|l'-H|.
\end{aligned}                                                       \tag{N.37}
\] For the first bound \(x_1\) stays bounded below on both trajectories.
The ambient arcsines in the first quotient in (N.17) are Lipschitz in
lifted spherical distance by (N.10) and its proof. Varying the
transverse ratios costs \(C|z|\) by normalization, and the axis angle
\(\arctan(e^l)\) has derivative \(e^l/(1+e^{2l})\). For the second, the
first series term gives \((\log|\widetilde p_j|)'\le F+C|z|^2\).
Subtract the first rate. Zero transverse coordinates remain zero.

Fix \(\xi>0\). In the incoming Euclidean ball of radius \(e^{-\xi T}\)
about the chosen axis label the errors at clock zero are bounded by a
polynomial in \(T\) times this radius. Indeed the incoming contraction
works to a common cutoff (N.18) adjusted for the translation. Spherical
dependence over the remaining \(O(\log T)\) time costs a polynomial, as
does conversion to the ratios by the bound on \(y^{-1}\) and
\(p_1(0)\ge\rho\). Stop at error \(T^{-2}\). Up to the stop (N.35) to
(N.37) bound transverse amplification from zero by \(\exp(o(T))\) on
every prefix. The first inequality of (N.37) then costs at most another
\((1+T)\exp(o(T))\) by Gronwall's inequality. Thus the stop is
impossible for large \(T\). This uses only prefix integrals in (N.36),
and the transverse estimate is vacuous for \(n=1\).

The log mass gain from time zero to \(T\) is \(G(T)+o(T)\) throughout
this ball by (N.35) and Lipschitz continuity. The Gaussian density on
the ball is at least
\((2\pi)^{-n/2}\exp(-(\sqrt{2\lambda T}+e^{-\xi T})^2/2)\). Its volume
is the unit ball volume times \(e^{-n\xi T}\). Thus its probability is
at least \(\exp(-\lambda T-n\xi T-o(T))\), and the multiplier through
zero loses at most a polynomial. Bounded total mass gives
\(G(T)\le M_*(T)+(2\delta+n\xi)T+o(T)\). Let \(T\) grow before
decreasing \(\delta,\xi\) to zero. This proves (N.32).

For (N.33) select a label with the same occupation property in
\([\lambda_1,\lambda_2]\). It starts above \(\rho\) since \(q_*(0)\) is
fixed. The running maximum ensures a first contact \(w_*\) with
\(\rho\). Up to contact the occupation argument gives
\(\int_0^{w_*}|W(p_1)'-H/\alpha|=o(T)\) by (N.17). Hence
\(I(w_*)=W(\rho)-W(p_1(0))+o(T)=o(T)\).

At contact consider all the mass with \(|p|\ge\rho\). Discard
\(|g|>C_1\sqrt T\) at exponentially small mass cost by the tail estimate
following (N.31) with \(C_1\) large. Each remaining label has
\(|g|\ge\sqrt{2\lambda_1T}\) by Lemma 7 and \(V(p(0))\le O(\log T)\) by
Lemma 5. Since \(V(p(w_*))\ge W(\rho)\), (N.28) yields uniformly \[
 0\le\int_0^{w_*}\big[H/\alpha-\varphi_t(\max_i |x_i|)\big]\,dt
 \le I(w_*)+V(p(0))-W(\rho)\le o(T).                              \tag{N.38}
\] The integrand is uniformly positive outside every fixed neighbourhood
of the pole set, by integrating the lower bound on \(\varphi_t'\) on an
interior interval. These labels therefore spend \(o(T)\) time outside
each such neighbourhood. The value of \(f\) at every pole is \(D\) by
symmetry. Uniform continuity gives log gains \(G(w_*)+o(T)\) uniformly.
Their total mass is bounded below, whereas the Gaussian tail with the
polynomial initial multipliers gives an upper bound
\(\exp(G(w_*)-\lambda_1 T+o(T))\). This proves (N.33). \(\square\)

\textbf{Proposition 9 (convergence of a group).} Every entire solution
with (N.15) has \(E\to0\) as \(t\to+\infty\).

\emph{Proof.} Otherwise Lemma 6 gives \(\tau>0\). Extract limits of
\(M_*(T)/T\) and \(Z_D(T)/T\) along any sequence tending to infinity. If
the first limit is zero, (N.30) and (N.32) give
\(\tau Z_D(T)\le-2E_\infty T+o(T)\). For a positive limit \(m_*\),
subtract (N.30) at \(w_*\) from (N.30) at \(T\) and use (N.32), (N.33)
and \(Z_D(w_*)\le-\epsilon_1 w_*+o(T)\). This gives \[
 \tau Z_D(T)\le-\tau\epsilon_1 w_*-2E_\infty(T-w_*)
       +\tfrac{na+\tau}{4}(m_*-\lambda_1)T+o(T).                 \tag{N.39}
\] The negative terms sum to at most
\(-\min(\tau\epsilon_1,2E_\infty)T\). Choose \(\lambda_1\) sufficiently
close to \(m_*\) and \(\lambda_2\) between them. Thus
\(\limsup Z_D(T)/T<0\). By (N.17) and the limiting relation (N.23), both
\(\int_0^t F\) and \(\int_0^t c=(na Z_D(t)-2E_\infty t)/(na+\tau)+o(t)\)
are bounded above by \(C_2-\epsilon_2 t\) for some \(\epsilon_2>0\) and
all \(t\ge0\).

Near zero \((\log |p|)'\le F+C|p|^2\) by the series bound in Lemma 4.
While \(\int_0^t C|p|^2\le1\) we have
\(|p(t)|\le|p(0)|e^{C_2+1-\epsilon_2t}\). Choosing the starting ball
small keeps the integral strictly below one forever and the motion in
that neighbourhood. This ball has positive mass by Lemma 5. On it
\(\int_0^t |f|\) stays bounded, so the negative integral of \(c\) forces
unbounded mass by (N.15). This contradiction proves the proposition.
\(\square\)

\subsection{Estimates before a group arrives}

Take any sequence satisfying (N.4) with \(d\to\infty\). Pass to a fixed
ordering and tie pattern and converging weights. Unequal limiting
weights remain distinct and successive dates are separated by at least a
positive multiple of \(\log d\). In every estimate before passage to a
limit use the actual weights, in particular \(e^{at_a}=\sqrt d\). The
same symbols in limiting equations denote limits.

For a group of weight \(a\) let \(\mathcal O\) be the earlier axes,
\(\mathcal N\) the present group and \(\mathcal W\) this and all later
groups. Put \[
 n=|\mathcal N|,\quad \tau=\sum_{\mathcal W\setminus\mathcal N}a_j,
 \quad t_*=t_a,\qquad E_{\mathcal J}=\frac{\beta}{2}\sum_{j\in\mathcal J}a_j^2
                                                                    \tag{N.40}
\] for any set \(\mathcal J\) of teacher indices. If there are old axes
let \(t_-\) be the immediately preceding date. Call an interval between
dates a plateau when considering sequences diverging in time from both
ends.

\textbf{Proposition 10 (transition windows).} After translation by
\(t_*\) every sequence has a subsequence converging on all compact time
intervals to the entire solution of Section 3 with these limiting data,
embedded with later coordinates zero. The full limiting energy is its
energy plus \(E_{\mathcal W\setminus\mathcal N}\). On the plateau
immediately before this date, if there is a preceding date, (N.6) holds
with \(I=\mathcal O\).

The induction is over groups in their order of arrival. Assume all
earlier windows and the plateaus ending at those earlier dates have been
proved. If \(\mathcal O\) is nonempty we may use \[
 \limsup (E(t)-E_{\mathcal W})\le0\qquad\text{when }t-t_-\to+\infty .
                                                                    \tag{N.41}
\] Indeed extract the preceding window along a subsequence realizing the
limsup. Compare by monotonicity to every fixed positive shift of
\(t_-\), then send the shift to infinity by Proposition 9. In particular
for every fixed tolerance the upper bound with that tolerance holds
after a fixed delay for all sufficiently large \(d\), by a diagonal
contradiction. This uses no concentration assumption on the interval
ending at \(t_*\).

Represent a uniform label by independent standard teacher normals
\(g_j\), independent complementary Gaussian length \(L_\perp\) with
\(L_\perp^2\sim\chi^2_{D_\perp}\), and an independent uniform
complementary direction. The initial signed ratios are
\(p_j=u_j/y=g_j/L_\perp\). Retain the rectangular set \[
 |g_{\mathcal O}|\le\log d,\qquad R_g=|g_{\mathcal W}|\le\log d,
 \qquad |L_\perp/\sqrt d-1|\le d^{-1/4}.                         \tag{N.42}
\] Through \((\kappa+2)\log d\), (N.8) and (N.9) bound \(r\), the mass
multiplier and its inverse by \(d^C\) with exponent depending only on
\(k,\kappa\) for sufficiently large \(d\). The discarded probability and
mass are smaller than every inverse power uniformly there. Indeed the
normal tails cost \(O(e^{-c'\log^2 d})\) for some \(c'>0\) and the
length tail costs \(O(e^{-c'\sqrt d})\) by applying the exponential
moment \((1-2s)^{-D_\perp/2}\) at \(s=\pm c''d^{-1/4}\) for a
sufficiently small \(c''>0\).

\textbf{Lemma 11 (small ratios).} Write \(B_j=\int v_j^2\,dM(v)\),
\(B_{\mathcal J}=\sum_{j\in\mathcal J}B_j\), and \(l_*=t_*-t\). Then for
nonzero ratios \[
 -C\sqrt{SB_j}\le(\log|p_j|)'-a_j U(u_j)
       \le CS/\sqrt{D_\perp}.                                   \tag{N.43}
\] For retained lengths and \(0\le t\le t_*\), \[
 |p_{\mathcal W}(t)|\le C R_g e^{-a l_*}
       \quad\text{if } R_g e^{-a l_*}\le c_0                    \tag{N.44}
\] for a sufficiently small constant \(c_0>0\). This also holds for a
single coordinate with its own weight and date.

\emph{Proof.} The reflection argument of Appendix M, Lemma 11, (M.28),
applies to every coordinate. By uniqueness backwards, nonzero
coordinates and \(y>0\) cannot reach their invariant zero sets in finite
time. In a reflected coordinate with positive test value \(x\) and
absolute source value \(v\), write \(z\) for the remaining dot product.
The paired ambient derivative divided by \(x\) has integrand \[
 \frac{v}{2x}[\arcsin(z+xv)-\arcsin(z-xv)]\in[v^2,\alpha v]. \tag{N.45}
\] The lower bound uses \((\arcsin)'\ge1\) and the upper uses the
distance \(2\arcsin x\) to the reflected test. The spherical projection
cancels in the log ratio, leaving the teacher term minus this quotient
for the teacher coordinate plus the quotient for the fixed complement
direction. The respective upper bounds are \(\alpha\sqrt{SB_j}\) and
\(\alpha S/\sqrt{D_\perp}\) by the second moments. This gives (N.43) for
both signs.

By (N.11) and (N.43), \[
 |p_j(t)|\le\frac{|g_j|e^{a_jt}}{L_\perp}
       \exp\left(C\int_0^t |p_{\mathcal W}|^2+
                 C\int_0^t S/\sqrt{D_\perp}\right)\quad(j\in\mathcal W). \tag{N.46}
\] The trial bound \(4R_g e^{at}/\sqrt d\) for the norm makes the first
integral at most \(8R_g^2 e^{-2a l_*}/a\) and the second is \(o(1)\) by
(N.9). Since \(a_j\le a\) the trial bound improves for small \(c_0\) and
thus holds by continuity. The same proof works for a single coordinate.
\(\square\)

Use a reference trajectory with \(g_{\mathcal W}\) set to zero before
normalizing the initial direction, starting with mass \(S_0\) and
evolving in the very same full field (N.8). Denote its direction and
mass by \(\bar u,\bar r\). They depend only on
\(g_{\mathcal O},L_\perp\) and the complementary direction. Equation
(N.43) holds for each nonzero reference coordinate. For
\(\mathcal I\subseteq\mathcal O\) project each trajectory to the span of
\(\mathcal I\) and the complement and normalize. Denote the spherical
distance of the two resulting directions by \(d_{\mathcal I}\) and the
supremum norm of the restricted spherical Hessian of \(h\) there by
\(K_{\mathcal I}\). We may work on the meridian of the common complement
direction. For empty \(\mathcal I\) the distance is zero.

\textbf{Lemma 12 (comparison through earlier dates).} If \(\mathcal O\)
is nonempty, at \(t_-\) on the set (N.42), \[
 d_{\mathcal O}+|\log(r/\bar r)|
 \le C R_g(\log d)^C e^{-a(t_*-t_-)} .                           \tag{N.47}
\] For the first group at time one the left hand side is at most
\(C R_g(1+\log d)^3/\sqrt d\).

\emph{Proof.} For small \(|p_{\mathcal W}|\) the normalized projection
onto the old and complementary subspace solves the restricted spherical
equation with velocity error at most \(C(\Lambda+S)|p_{\mathcal W}|\).
Indeed normalization has bounded derivative there, the subspace is
invariant, and the full velocity is Lipschitz. The initial projections
coincide. Comparing by parallel transport along a shortest geodesic
gives \[
\begin{aligned}
 d_{\mathcal O}'&\le K_{\mathcal O}d_{\mathcal O}
                     +C(\Lambda+S)|p_{\mathcal W}|,\\
 |(\log(r/\bar r))'|&\le C(\Lambda+S)(d_{\mathcal O}+|p_{\mathcal W}|).
\end{aligned}                                                       \tag{N.48}
\] The first bound integrates the covariant derivative of the restricted
velocity, and the second uses (N.8). Distance and maximum inequalities
may be read as upper differential inequalities.

On \([0,1]\) all retained teacher ratios are \(O(\log d/\sqrt d)\) by
(N.43), \(U\le\alpha\) and (N.9). The second moment operator of the
sources has norm at most \(CS\log^2 d/d+d^{-100}\) by reflections,
complementary isotropy and the discards. For any source measure of
second moment norm \(N_2\), its student Hessian has norm at most
\(CN_2\). In (N.10) the scalar term costs \(\alpha\int z^2dM\), the
quotient tested on a unit tangent \(v_0\) costs at most
\(2\int(v_0\cdot v)^2dM\) on \(|z|\le1/2\), and elsewhere its norm is at
most one with mass at most \(4\int z^2dM\). The potential and gradient
obey the same bound by (N.11) and \(|\arcsin z|\le\alpha |z|\). Thus
\(\int_0^1 K_{\mathcal O}=O(1)\) by (N.9). On this unit interval (N.44)
and (N.48) give \(d_{\mathcal O}\le CR_g(1+\log d)/\sqrt d\), and the
log mass difference costs at most one more logarithm.

We need a bound on log ratio differences even near faces. On the fixed
meridian a velocity component \(b_i^{\rm ang}\) vanishes on \(u_i=0\) by
reflection and is \(C^{1,1}\) with bound \(C(\Lambda+S)\) by (N.10). In
the chart \((u_i,\widehat u_{-i})\) for \(|u_i|\le3/4\), with the hat
denoting unit normalization, \(b_i^{\rm ang}/u_i\) is the integral from
zero to one of the first partial derivative at
\((\theta u_i,\widehat u_{-i})\) in the chart. Thus the quotient is
Lipschitz with the same order of bound. Away from the face use division
directly. Subtract the corresponding quotient for the signed complement
coordinate to obtain this Lipschitz bound for each log ratio rate.
Integration on \([0,1]\) using the distance estimate gives log
differences for all old coordinates bounded by
\(CR_g(1+\log d)^3/\sqrt d\). We omit null initial coordinate
hyperplanes.

On each previously established plateau with learned set \(\mathcal I\),
(N.6) implies, modulo constants, \[
 h=-\sum_{j\notin\mathcal I}a_j J(u_j)+o(1)
                  \quad\text{in spherical } C^2 .                \tag{N.49}
\] To see this on the varying spheres assign sources by nearest
projected signed learned pole or origin. Those assigned to poles
converge in mean full distance to them since \(|u_i|\to1\) there in
mass. Apply (N.10) in the source variable. The origin portion has
vanishing teacher trace and complementary second moment norm at most
\(S/D_\perp\) by symmetry. Use the preceding Hessian estimate for that
portion. Thus \(K_{\mathcal I}\to0\) since the displayed teacher terms
vanish identically on the restriction.

On such an interval put \(\mathcal J=\mathcal O\setminus\mathcal I\) and
let \(l_{\mathcal J}\) be the maximum absolute difference of
\(\log|p_j|\) and \(\log|\bar p_j|\) for \(j\in\mathcal J\), zero for
the empty set. Suppose both sets of intervening ratios have norm at most
\(\sigma\ll1\), as does \(p_{\mathcal W}\). From a normalized projection
\(z\) with complement length \(z_y\) reconstruct the full direction by
adjoining \(z_y\) times the signed omitted ratios and normalizing.
Corresponding intervening ratios differ by at most
\(\sigma l_{\mathcal J}\) since signs agree. Thus full distance is at
most \(C(d_{\mathcal I}+\sigma l_{\mathcal J}+|p_{\mathcal W}|)\). For
\(t\ge1\) and \(K_{\mathcal I}\le\delta\) this gives \[
\begin{aligned}
 l_{\mathcal J}'&\le C(d_{\mathcal I}+\sigma l_{\mathcal J}+|p_{\mathcal W}|),\\
 d_{\mathcal I}'&\le(\delta+C\sigma)d_{\mathcal I}
                        +C\sigma l_{\mathcal J}+C|p_{\mathcal W}|.
\end{aligned}                                                       \tag{N.50}
\] For the second inequality apply the derivative of normalized
projection to the velocity at the reconstructed point. As a function of
\(z\) and the omitted ratios this has bounded Lipschitz first derivative
since the projection length is bounded below. At zero ratios its
covariant derivative in \(z\) is bounded by the restricted Hessian.
Varying the ratios changes this derivative by \(O(\sigma)\), using
signed complement coordinate on the meridian. Compare first at equal
ratios by parallel transport and then vary the ratios. For empty
\(\mathcal I\) only the first inequality is needed. Consequently
\(d_{\mathcal I}+\sqrt\sigma l_{\mathcal J}\) has growth coefficient at
most \(\lambda=\delta+C\sqrt\sigma\) and forcing \(C|p_{\mathcal W}|\).

Choose \(\lambda<1/(4\kappa)\) by taking \(\delta,\sigma\) small.
Between time one and \(t_-\) remove strips of radius \(C_3\log\log d\)
about all dates through \(t_-\) with \(C_3>4\kappa\). Off the strips the
required small ratios on both trajectories are
\(O((\log d)^{1-C_3/\kappa})\) by (N.44) at their own dates. The
restricted Hessian is uniformly small by (N.49), since any contrary
sequence diverges from both endpoints. Before the first strip the
learned set is empty and the restriction to the complementary sphere is
constant by symmetry. Within a strip use \(d_{\mathcal O}\) and keep the
log differences for axes of \(\mathcal O\) still waiting after the
strip. These have bounded growth coefficient and forcing
\(C|p_{\mathcal W}|\) by (N.48) and the quotient bound. On entry
reconstruction gives
\(d_{\mathcal O}\le C(d_{\mathcal I}+\sigma l_{\mathcal J})\). On
leaving, project to the enlarged learned set, with projection length
bounded below by the small remaining ratios. The retained log
differences are already available. No learned coordinate has to be
recovered in logarithms from a distance estimate.

There are only finitely many changes, each at bounded cost for fixed
\(\sigma\), and the total strip length is \(O(\log\log d)\). Thus up to
a fixed power of \(\log d\) the error at \(1\le t\le t_-\) is bounded by
\[
 CR_g\left[d^{-1/2} e^{\lambda(t-1)}
       +\int_1^t e^{\lambda(t-s)}e^{-a(t_*-s)}\,ds\right]
 \le C'R_g e^{-a(t_*-t)} .                                       \tag{N.51}
\] Here \(a>\lambda\) and \(d^{-1/2}=e^{-at_*}\). The reconstructed
distance obeys this bound with the same allowance for logarithms.
Integrating the log mass inequality in (N.48) proves (N.47). \(\square\)

\textbf{Lemma 13 (relative moments and settling).} Let \(t_{\rm b}=t_-\)
if there are old lines and \(t_{\rm b}=1\) otherwise. Write
\(\bar S_{\rm ret}\) for \(\bar r\) integrated over the retained old
normals, complement length and orientation. For some sufficiently large
fixed \(L_0\), on \(t_{\rm b}\le t\le t_*-L_0\), \[
 \bar S_{\rm ret}\le CS,\qquad
 r\le C(1+R_g)^C\bar r\ \text{on (N.42)},\qquad
 B_{\mathcal W}\le CS e^{-2a l_*}+d^{-90}.                       \tag{N.52}
\] For the first group and fixed \(L\ge L_0\), at \(t_*-L\) we have \[
 |S-\Lambda|\le C e^{-2aL}+o(1).                                \tag{N.53}
\]

\emph{Proof.} With old lines, at any limiting measure with
\(B_{\mathcal W}=0\), (N.12) gives \(E\ge E_{\mathcal W}\) by
orthogonality of the waiting tensors. Equality forces the old poles and
all missing mass at zero by Lemma 3 and the moment argument following
it. Thus for sufficiently small energy tolerance in (N.41) and
sufficiently small positive threshold for \(B_{\mathcal W}\), the
restricted Hessian \(K_{\mathcal O}\) is at most \(a/4\) whenever the
two upper bounds hold for large \(d\). Otherwise take tolerances tending
to zero, extract a limit and apply the proof of (N.49). Use (N.41) after
a fixed delay from \(t_-\) and stop at first crossing of the moment
threshold. During the delay use bounded rates. No crossing occurs there
since (N.44) and the cutoffs already give \(o(1)\) by separation of
dates. For empty \(\mathcal O\) there is no stop.

On (N.42) until the stop, for \(t_{\rm b}\le t\le t_*\) and
\(R_g e^{-a l_*}\le c_0\), (N.47) and (N.48) give \[
 d_{\mathcal O}+|\log(r/\bar r)|
 \le C R_g e^{-a l_*}
 +C R_g(\log d)^C e^{-a(t_*-t_-)} e^{a(t-t_-)/4}.                \tag{N.54}
\] For empty \(\mathcal O\) replace the last term by
\(C R_g(1+\log d)^3/\sqrt d\). Indeed with old lines the distance
propagator from \(s\) to \(t\) is at most \(Ce^{a(t-s)/4}\) including
the fixed delay. Convolution against (N.44) gives the first term since
\(a-a/4>0\), and integration for log mass preserves both bounds. For
empty \(\mathcal O\) distance vanishes and only the log mass integral is
needed. The last term is \(o(1)\) uniformly even after time integration
by separation and (N.42).

For \(l_*\) sufficiently large and \(R_g\le1\), (N.54) gives
\(r\ge C^{-1}\bar r\). This event has fixed positive probability
independently of the retained reference labels, proving the first bound
of (N.52) before replacing \(S\) by any absolute upper bound. All
retained labels start in the range of (N.54) at \(t_{\rm b}\) for large
\(d\). If \(R_g e^{-a l_*}>c_0\), compare from the time of equality in
this condition. The subsequent log mass rates are bounded for both
trajectories and the elapsed time is \(a^{-1}\log(R_g e^{-a l_*}/c_0)\).
This proves the polynomial upper bound in (N.52). In both ranges
\(\sum_{\mathcal W}u_j^2\le C R_g^2 e^{-2a l_*}\), using (N.44) or the
bound one. Integrating with the independent Gaussian and adding the
discarded mass gives the last bound of (N.52). The constants work for
every sufficiently large \(L_0\). Increase \(L_0\) so the bound is
strictly below the threshold throughout, excluding the stop by
continuity. For later use, when old lines exist, on \([1,t_-]\) we have
directly \[
 B_{\mathcal W}\le C(\log d)^2e^{-2a l_*}+d^{-90}                \tag{N.55}
\] by (N.44) on (N.42) and bounded mass.

For the first group \(\mathcal W\) is the whole list. Put
\(T_{\rm teach}(u)=\sum_j a_j J(u_j)\). The exact identity is \[
 \frac{S'}{4S}=\Lambda-S+
 \frac1S\int T_{\rm teach}\,dM-\frac1S\iint J(u\cdot v)dM(u)dM(v).
                                                                    \tag{N.56}
\] The positive correction is bounded by \(C B_{\mathcal W}/S\). The
negative one has magnitude at most
\(C(B_{\mathcal W}+S/\sqrt{D_\perp})\) by omission of the complementary
product and (N.11). By (N.9), \(S\gtrsim d^{-1}\) and \(S=O(1)\) after
time one. Hence (N.52) bounds the combined error throughout
\([1,t_*-L]\) by \(C(e^{-2aL}+d^{-1/2})\). Compare with \(S'=4S(K-S)\)
for \(K=\Lambda\pm C(e^{-2aL}+d^{-1/2})\). The reciprocal solutions are
\[
 K^{-1}+(S(1)^{-1}-K^{-1})e^{-4K(t-1)} . \tag{N.57}
\] At \(t_*-L\) the transient is \(O_L(d^{1-2K/a})=o(1)\) since
\(\Lambda\ge a\) and \(L_0\) may be taken large enough for \(K/a\)
uniformly above \(1/2\). This gives (N.53). \(\square\)

\subsection{The incoming law and the induction}

With old lines, (N.52) gives \(B_{\mathcal W}\to0\) on the plateau
before \(t_*\). By (N.41) and the equality case used in Lemma 13 every
limit has the measure and energy in (N.6) for \(I=\mathcal O\). This
establishes the plateau part of Proposition 10.

Retain the original signed vector \(g_{\mathcal W}\) as a constant mark.
At \(t_*-L_0\) its mass tail above \(K\) is at most \[
 C\mathbb E[(1+R_g)^C{\bf1}_{R_g>K}]+d^{-90}
                                                                    \tag{N.58}
\] by (N.52) and independence, uniformly also back to \(t_{\rm b}\).
Bounded log rates propagate tightness in both directions on every fixed
shifted interval. Apply Lemma 3 by diagonal extraction on such
intervals, writing \(\sigma_*=t-t_*\) for shifted time. This gives a
marked solution on the whole real line.

\textbf{Lemma 14 (negative end of a window).} In this limit at
\(\sigma_*=-L\) for all sufficiently large \(L\), let \(E_{\rm old}\) be
the energy with only the old teacher tensors and the same total target
mass \(\Lambda\). Then \[
\begin{gathered}
 E_{\rm old}=E-E_{\mathcal W}+\sum_{j\in\mathcal W}a_j\int J(x_j)dM
                    \le C e^{-2aL},\qquad B_{\mathcal W}\le C e^{-2aL},\\
 |S-\Lambda|+\sum_{i\in\mathcal O}\left(
   \left|\int x_i^2dM-a_i\right|+\int x_i^2(1-x_i^2)dM\right)
                    \le C e^{-aL}.
\end{gathered}\tag{N.59}
\] The marked measure tends as \(L\to\infty\) to \[
 \left(\sum_{i\in\mathcal O}a_i\pi_i+(na+\tau)\delta_0\right)
                    \otimes N(0,I_{|\mathcal W|}).               \tag{N.60}
\] Later coordinates vanish throughout the window. For almost every
transported point with \(R_g\le K\) and all sufficiently large \(L\)
depending on \(K\), each \(j\in\mathcal N\) satisfies \[
 x_j=y\,g_j e^{-aL}\exp\{O_K(e^{-aL})\}.                         \tag{N.61}
\]

\emph{Proof.} The energy identity follows by expanding (N.12). With old
lines use (N.41), (N.52) and (N.11). Without them use (N.53) and
\(\iint J(x\cdot v)dM(x)dM(v)\le\beta S B_{\mathcal W}\) in the
projected limit. The constant term and second and fourth diagonal
moments in (N.12) then give the last line of (N.59) by subtraction. In
particular the unmarked measure has the limit in (N.60).

At finite \(d\) on (N.42) with \(R_g\le K\), (N.43) gives at \(t_*-L\)
\[
 p_j=\frac{g_j e^{a_j(t_*-L)}}{\sqrt d}
          \exp\{O_K(e^{-aL})+o(1)\}\quad (j\in\mathcal W).        \tag{N.62}
\] Indeed the integral of \(\sqrt{SB_j}\) through time one is
\(O(\log^2 d/\sqrt d)+o(1)\) by the second moment estimate on \([0,1]\)
in Lemma 12 and (N.9). Through the subsequent interval to \(t_-\) if
present, (N.55) costs \(O(\log d\, e^{-a(t_*-t_-)})+o(1)\) by
integration. On the final interval (N.52) costs \(O(e^{-aL})+o(1)\).
Also \(\int S/\sqrt{D_\perp}=o(1)\), \(\int(U(u_j)-1)\le C_K e^{-2aL}\)
by (N.44), and \(\log(L_\perp/\sqrt d)=o(1)\). These are two-sided
bounds, with zero coordinates preserved. For later \(j\) the factor
multiplying \(g_j\) before the error is \(d^{-(1-a_j/a)/2}e^{-a_j L}\),
which tends to zero. For present \(j\) it is \(e^{-aL}\). Multiply
(N.62) by \(y\) before taking limits. The closed bounds with the
matching signs pass to the marked law on bounded mark sets using
slightly larger cutoffs and negligible discards. They hold along almost
every characteristic simultaneously at rational shifted times by
invertible transport with positive weights, hence throughout the
negative tail by continuity. This proves (N.61), including at \(y=0\).
Later coordinates vanish for each bounded mark sufficiently far back,
hence at all times by invariance.

To prove (N.60), compare at \(t_*-L\) with the reference of Lemma 12
embedded with waiting coordinates zero. For bounded Lipschitz tests on
\(R_g\le K\), replacement of the direction and mass costs
\(O_K(e^{-aL})+o(1)\) by (N.44), (N.54) and bounded integrated reference
mass. On the rectangular truncation the reference integral factors
exactly against the Gaussian marks. More explicitly, for a test \(\phi\)
of direction and mark compare also the direction test
\(\int\phi(\,\cdot\,,g)d\mathbb P(g)\) with the reference. The two
reference integrals agree up to the omitted Gaussian tails. The actual
tails are bounded by (N.58), and the reference tails by independence and
(N.52). Take \(d\to\infty\), then \(L\to\infty\) for fixed \(K\), then
\(K\to\infty\). The unmarked limit now gives (N.60). \(\square\)

\textbf{Lemma 15 (fixed old directions).} Throughout the limiting window
the measure is supported on the old poles and the new ball. The old
masses are positive and the block has exactly the incoming law (N.15).

\emph{Proof.} At \(-L\) assign each source with \(x_i^2>1/2\) for some
old \(i\) to its signed pole and all others to the complementary pole
\((0,1)\) of the lift. The integral of squared chordal error is
\(O(e^{-aL})\). Indeed near an old pole the error is
\(2(1-|x_i|)\le4x_i^2(1-x_i^2)\), and elsewhere it is
\(2(1-y)\le2|x|^2\) with each old \(x_i^2\le2x_i^2(1-x_i^2)\). Use
(N.59). The assigned mass at each old line differs from its target by
\(O(e^{-aL})\), since \(|{\bf1}_{x_i^2>1/2}-x_i^2|\le2x_i^2(1-x_i^2)\).
The assigned origin contributes no projected interaction. On the old and
complementary sphere the waiting teacher terms vanish. Hence by (N.10),
(N.59) and the first moment bound from the squared errors, \[
 \|h|_{x_{\mathcal W}=0}\|_{C^2}\le C e^{-aL/2}.          \tag{N.63}
\] This holds on the whole negative tail with common constants.

Fix \(R_g\le K\). For sufficiently negative \(\sigma_*\) the omitted
ratios have size at most \(C_K e^{a\sigma_*}\) by (N.61). At \(y=0\) the
omitted coordinates vanish and we may use zero ratios there. The
normalized old and complementary projection is well defined. As in
(N.50), its velocity for given omitted ratios has covariant derivative
bounded by \(C_K e^{a\sigma_*/2}\) by (N.63) and the Lipschitz first
derivative of the reconstructed velocity. This velocity fixes the
complementary pole and every old pole for \textbf{each} allowed ratio
vector. At the complementary pole the old components have zero velocity
by reflections and normalization removes the complementary length
change. At old poles the reconstruction adds zero components and all
transverse velocities vanish. Thus distance of the normalized projection
to this finite set grows at most at rate \(C_K e^{a\sigma_*/2}\) times
the distance, without additive forcing. Also
\(|h|\le C_K e^{a\sigma_*/2}\) by (N.63) and reconstruction.

Both bounds are integrable at \(-\infty\). From \(-L\) to a fixed
sufficiently negative time the integral of squared distance over
\(R_g\le K\) therefore increases by at most a bounded factor, including
the mass multiplier. Its starting value tends to zero by the assignment
estimate, equivalence of spherical and chordal distances and the small
omitted coordinates. Hence the distance is zero almost everywhere at
that fixed time. Reconstruction gives either an old pole or a point of
the new ball. Invariance propagates this conclusion forward. Taking
arbitrarily negative starting times and increasing \(K\) proves the
support assertion. Old directions are fixed, while (N.14) governs their
masses. They are positive by (N.60) and transport.

The test \(1-\sum_{i\in\mathcal O}x_i^2\) now selects exactly the block.
On it \(y>0\) sufficiently far back for bounded marks by (N.61) and the
unit constraint, hence at every finite time by uniqueness. Its signed
incoming amplitude is \(g_{\mathcal N}\) by (N.61). We have
\(B=O(e^{2a\sigma_*})\) and \(|c|=O(e^{a\sigma_*})\) at the negative end
by (N.59). Thus Lemma 5 in the prescribed field identifies the block
trajectory of each mark almost surely. On compact mark sets the integral
of the log mass rate from \(-L\) to a fixed time converges uniformly as
\(L\to\infty\) by (N.63) and reconstruction. Indeed on the block the
bound \(|p|\le C_K e^{a\sigma_*}\) also follows directly for every label
in the compact set from (N.18), and
\(|f-c|\le C_K(e^{2a\sigma_*}+e^{a\sigma_*})\). The multipliers are
continuous functions of the mark by the incoming contraction and
continuous dependence on finite intervals. Transport the block mark
measure from \(-L\) to that time and test against continuous functions
of compact mark support. By (N.60) the resulting law is \((na+\tau)\)
times the Gaussian multiplied by the exponential in (N.15). Exhausting
mark space and integrating out the later marks gives (N.15), since the
trajectory depends only on \(g_{\mathcal N}\). \(\square\)

\emph{Conclusion of Proposition 10.} The compact limit has bounded mass
by (N.9) and the exact permutations within the group. With later
coordinates zero their terms vanish on the invariant subspace and their
tensors in (N.12) contribute exactly
\(E_{\mathcal W\setminus\mathcal N}\) beyond the block problem with
target mass \(\tau\) at zero. Lemmas 14 and 15 supply all incoming
hypotheses and Lemma 5 gives uniqueness. For the first group the
preceding interval comparison uses only time one and (N.53). At every
later group Lemma 12 uses only plateaus ending at or before \(t_-\), and
Lemma 13 uses (N.41) and its own moment stop. Proposition 9 now gives
(N.41) for the next step. This completes the induction. \(\square\)

\textbf{Corollary 16 (dates and loss).} The assertions in (A) as
\(d\to\infty\) hold.

\emph{Proof.} Between dates use Proposition 10. After the last date the
monotonicity argument for (N.41) gives zero limiting energy for every
diverging delay, even beyond the logarithmic horizon. Lemma 3 or its
fixed time projection estimate and (N.12) then give the full pole
pattern. In particular \(t_0-t_{a_{\min}}\to\infty\) for
\(a_{\min}=\min_i a_i\).

For a line in the present group the cap mass is at most \(B_j/q\). By
(N.52) this is below \(\theta a_j\) up to \(t_*-L\) from \(t_{\rm b}\)
for sufficiently large fixed \(L\). Use (N.55) at earlier times after
one. On \([0,1]\) all retained ratios are small, so only the negligible
discarded mass can enter the cap, even for large \(S_0\). For the other
direction, if a first attainment had unbounded positive delay on a
sequence, take a diverging delay smaller than that delay and at most
half the separation to the next date if present. At these times (N.6)
gives cap mass \(a_i+o(1)\) for every line of the group, since the
boundaries have zero limiting mass. This contradicts failure of
attainment, including simultaneous attainment. The same argument permits
an infinite first time, and the closed cap mass is upper semicontinuous
in time by weak continuity, so a finite first time is attained. All
arguments started with arbitrary sequences under (N.4) and used the
actual centres before passing to converging weights. A violating
sequence for uniformity would have the same subsequence conclusions,
proving uniformity. \(\square\)

\subsection{Finite width and empirical training}

We give the fixed rank forms of the finite training estimates. All
powers below are independent of \(\Delta_0\). Write \(\|\cdot\|\) for
the Hilbert norm on each output or parameter space, using the Frobenius
norm for row arrays. Put \(S_Z=\|Z\|^2\). In ReLU let
\(\zeta=b-b_0+\tfrac12\sum_l|z_l|z_l\). Define the joint output and
target by \[
 \mathcal A(\Theta)=(\mathcal F,2\zeta/\mu),\qquad
 \mathcal A_*=(\mathcal F_*,0),\qquad
 \mathcal L=\tfrac12\ell^2\mu^2\|\mathcal A-\mathcal A_*\|^2,      \tag{N.64}
\] omitting the second slot for absolute values. This is Appendix M,
(M.10). The mean residual is \(\ell\mu(S_Z-\Lambda)\), and
\(|b-b_0|\le|\zeta|+S_Z/2\). Consequently \[
 S_Z+|b-b_0|\le C(\Lambda+\sqrt{\mathcal L}).                     \tag{N.65}
\]

\textbf{Lemma 17 (local convergence).} There exist
\(\epsilon_*,\gamma_*>0\) depending only on \(k,\kappa\) such that in
either model \[
 \|\nabla\mathcal L\|\ge\gamma_*\mathcal L^{3/4}
                  \quad(\mathcal L\le\epsilon_*).                 \tag{N.66}
\] The exact finite population flow is unique and global. From any
physical time \(s_0\) in this sublevel it converges in parameters to an
exact fit and \[
 \mathcal L(s)\le
 [\mathcal L(s_0)^{-1/2}+\gamma_*^2(s-s_0)/2]^{-2}
                       \quad(s\ge s_0),                          \tag{N.67}
\] interpreted as zero at zero initial loss.

\emph{Proof.} This is the fixed \(k\) consequence of Appendix G, (G.1)
and the theorem proved there. Explicitly, for the even physical residual
\(g=\mu(\mathcal F-\mathcal F_*)\) of norm \(\delta_g\) small and
positive, (G.1) there supplies a variation of norm at most
\(C k^{1/4}\sqrt{\delta_g}\) approximating \(g\) by the output
differential within \(4\delta_g/5\). Pairing with \(g\) yields (N.66)
for \(L_{\rm abs}=\delta_g^2/2\). In ReLU
\(\mathcal L=L_{\rm abs}/4+|\zeta|^2/2\), \(\nabla_b\mathcal L=\zeta\)
and the odd row gradient norm is at most \(\sqrt{S_Z}|\zeta|\) since
\(D(|z|z)=|z|(I+uu^T)\) off zero and vanishes at zero. Thus
\(\|\nabla L_{\rm abs}\|/4\le(1+\sqrt{S_Z})\|\nabla\mathcal L\|\). Use
(N.65) and \(\mathcal L^{3/4}\le L_{\rm abs}^{3/4}+|\zeta|\) for
\(|\zeta|\le1\). This is the argument of Appendix M, Lemma 14, with
\(\Lambda\le k\kappa\) and the fixed factor \(k^{1/4}\) retained.

Local Lipschitz continuity follows from Appendix M, Lemma 4, (M.11),
including the radial extensions through zero, and (N.65) gives global
continuation by loss decrease. On the positive part of the sublevel
differentiate \(\mathcal L^{-1/2}\) and \(-\mathcal L^{1/4}\) using
\(\dot{\mathcal L}=-\|\nabla\mathcal L\|^2\). Their derivatives are at
least \(\gamma_*^2/2\) and \(\gamma_*\|\dot\Theta\|/4\) respectively.
This proves (N.67) and finite remaining length. At zero the gradient
vanishes. Completeness, continuity and full Gaussian support give
parameter convergence and equality of functions. \(\square\)

For the comparison allow arbitrary absolutely continuous paths from the
specified starts satisfying almost everywhere in physical time \[
 \dot\Theta=-\nabla\mathcal L+\mathfrak e,\qquad
 |\mathfrak e_l|\le d^{-H_0}|z_l|,\qquad |\mathfrak e_b|\le d^{-H_0}.
                                                                    \tag{N.68}
\]

\textbf{Lemma 18 (deterministic time comparison).} There are \(P,H_1\)
depending only on \(k,\kappa\) such that for \(m\ge\lceil d^P\rceil\)
and \(H_0\ge H_1\) the physical loss at normalized time \(t_0\) differs
from the continuum loss by \(o(1)\) on an event of probability
\(1-o(1)\) common to all paths (N.68) and both models. For fixed
\(d,S_0\) and each fixed finite time, exact finite losses converge in
probability to the continuum loss as \(m\to\infty\).

\emph{Proof.} In Appendix M, Lemma 15, (M.35) to (M.38), the teacher
enters through the zero odd continuum residual, the field bound
\(C(S+\Lambda)\) and its time integral, the target bound
\(\|\mathcal F_*\|_2\le\Lambda/\mu\) and (N.65), all available here for
fixed \(k\). We detail a comparison using the first moment of the output
error. Let \(\overline{\mathcal A}\) denote the continuum output and
\(\mathcal R_{\rm c}=\overline{\mathcal A}-\mathcal A_*\). Take the
reference array \(Y\) including its coefficient when present, with the
actual initial values and equation \[
 Y'=-D\mathcal A(Y)^*\mathcal R_{\rm c}. \tag{N.69}
\] The coefficient stays at \(b_0\). The directions
\(\omega_l=y_l/|y_l|\) are independent uniform directions, independent
of the factors \(\xi_l=m|y_l|^2/S_0\sim\chi_d^2/d\). The test row
gradient at fixed residual is homogeneous of degree one. Hence each
reference row follows the corresponding continuum direction with mass
\(\xi_l r(t,\omega_l)/m\), split equally between the two opposite
directions for a ReLU pair. Thus the independent contributions counted
by draws are unbiased in sum, and the odd output is zero.

By (N.8), (N.9) choose \(C_4=C_4(k,\kappa)\) so for large \(d\) \[
 \sup_{0\le t\le t_0,\,\omega}r(t,\omega)\le d^{C_4},
 \qquad \int_0^{t_0}(1+\Lambda+S)\le C_4\log d .                 \tag{N.70}
\] Fixed factors \(c_1,c_2\) in (N.4) are absorbed by increasing the
dimension threshold. Put
\(e(t)=\|\mathcal A(Y)-\overline{\mathcal A}\|\) and write \(S_Y\) for
the row mass of \(Y\). By \(\mathbb E\xi_l=1\), \(\mathbb E\xi_l^2\le3\)
and \(\|\psi_u\|_2=1/\mu\), summing variances as in Appendix M, (M.35),
gives \[
 \mathbb E e(t)^2\le 3d^{2C_4}/(m\mu^2),\qquad
 \mathbb E\left[e(t_0)+\int_0^{t_0}e\right]
       \le C(1+t_0)d^{C_4}/\sqrt m .                             \tag{N.71}
\] The mean test gives \(S_Y\le S+e\). On \(\sum_l\xi_l/m\le2\), of
failure probability at most \(2/(dm)\) by the variance, we also have
\(\sup S_Y\le2d^{C_4}\) and \(S_Z(0)\le2S_0\).

Write \(J_0=\|\Theta-Y\|\) including the coefficient. By Appendix A,
(A.16), \(\|D\mathcal A(\Theta)\|\le C(1+\sqrt{S_Z})\). Indeed the even
row derivative on \(v\) is
\(|z|\operatorname{sign}(z^TX)X^T(I+uu^T)v/\mu\) and the odd derivative
is bounded as in Lemma 17. Segment integration gives output difference
at most \(C(1+\sqrt{S_Y}+J_0)J_0\). The field with residual fixed to
\(\mathcal R_{\rm c}\) is Lipschitz with constant \(C(S+\Lambda)\) by
(N.10) and the radial extension of degree one, summed in squares over
rows. The remaining force has norm bounded by \[
 C(1+\sqrt{S_Y}+J_0)\big[e+C(1+\sqrt{S_Y}+J_0)J_0\big]. \tag{N.72}
\] The normalized error in (N.68) has norm at most
\(C d^{-H_0}(1+\sqrt{S_Y}+J_0)\). Therefore until \(J_0=1\), using an
upper derivative at zero, \[
 J_0'\le C(1+\Lambda+S+S_Y)J_0+
                     C(1+\sqrt{S_Y})(e+d^{-H_0}).              \tag{N.73}
\] In the exponential use \(\int S_Y\le\int S+\int e\). In the forcing
use the separate supremum estimate for \(S_Y\). Thus on the preceding
event with \(\int e\le1\), Gronwall's inequality gives up to the stop \[
 \sup J_0\le d^{C_5}\left(\int_0^{t_0}e+t_0 d^{-H_0}\right)       \tag{N.74}
\] for \(C_5=C_5(k,\kappa)\). This comparison does not impose any
pairing on the perturbed path.

By Markov's inequality in (N.71), \(e(t_0)+\int e\le d^{C_4+2-P/2}\)
with probability tending to one. Choose \[
 \min(P/2,H_1)> C_5+3C_4/2+6 .                                  \tag{N.75}
\] Then (N.74) excludes the stop and gives \(J_0=o(d^{-C_4/2})\). The
endpoint output error is at most \(e(t_0)+C(1+\sqrt{S_Y}+J_0)J_0=o(1)\).
The continuum residual is bounded at \(t_0\) by (N.9). This proves the
loss comparison, simultaneously since the events use only the draws. At
fixed data and on a fixed finite interval all deterministic bounds in
(N.70) are finite. The variance bound tends to zero as \(m\to\infty\)
and the exact equation has no error term, so the same stopped argument
proves the fixed data assertion. \(\square\)

By Corollary 16 and Lemma 18 both exact finite population losses are
below \(\epsilon_*/2\) at the indicated times with probability tending
to one. Lemma 17 proves (B). For each sufficiently large fixed \(d\) the
continuum loss is strictly below \(\epsilon_*\) at \(t_0\). Apply the
fixed data comparison at this and any fixed later time. Convergence in
probability holds jointly, so (N.67) passes to the two deterministic
limits by continuity, including at zero. Letting the later time tend to
infinity proves the remaining assertion of (A).

\textbf{Lemma 19 (accuracy with errors).} For fixed \(A>0\) choose \[
 T>2+3A/2,\qquad H_0\ge H_1,\qquad
 2H_0>T+5,\qquad H_0>2+3A/4 .                                   \tag{N.76}
\] On the event of Lemma 18, all paths (N.68) on \([0,d^T]\) have
\(\mathcal L\le d^{-A}\) throughout \([d^T-1,d^T]\) for large \(d\).

\emph{Proof.} Apply the argument of Appendix M, Lemma 17, using (M.36)
and (M.39) there. Use (N.66) in place of (M.32) there and use Corollary
16 above at the deterministic time (N.5) together with Lemma 18 for
entry, including the initial mass event in its proof. Indeed \[
 \dot{\mathcal L}\le-\tfrac12\|\nabla\mathcal L\|^2+
                       \tfrac12d^{-2H_0}(S_Z+1).                \tag{N.77}
\] Initially \(S_Z\le2S_0\) and \(\mathcal L(0)\le C(S_0+\Lambda)^2\) by
(N.64). Up to first contact with \(\mathcal L(0)+1\), (N.65) gives
\(S_Z+|b-b_0|=O(d)\). The possible increase \(O(d^{T+1-2H_0})\) excludes
contact, so this bound holds throughout, also on paths defined only up
to any earlier stopping time. At \(s=t_0/(\ell^2\mu^2)\) loss is at most
\(\epsilon_*/2\) by Lemma 18 and Corollary 16. For \(a_0=d^{-A}/2\) and
\(a_0\le\mathcal L\le\epsilon_*\), (N.66) and (N.76) give the following
bounds almost everywhere, using
\(\dot{\mathcal L}=-\|\nabla\mathcal L\|^2+\langle\nabla\mathcal L,\mathfrak e\rangle\)
directly. \[
 \|\mathfrak e\|\le d^{-H_0}\sqrt{S_Z+1}\le\gamma_*a_0^{3/4}/2,
 \qquad \dot{\mathcal L}\le-\gamma_*^2 a_0^{3/2}/2 . \tag{N.78}
\] Integration prevents exit above the sublevel and forces contact with
\(a_0\) from above within \(O(a_0^{-3/2})\) additional time. Any
excursion above \(a_0\) from below contradicts the same inequality
integrated from its left endpoint. This covers the last unit by (N.76).
\(\square\)

\textbf{Lemma 20 (empirical approximation).} For sufficiently large
\(C_{\rm s}=C_{\rm s}(k,\kappa,A)\) the empirical flows and the linear
interpolants of all descents in (C) satisfy (N.68) up to \(d^T\) on a
common event of probability \(1-o(1)\). Both empirical inclusions have
global solutions.

\emph{Proof.} Appendix M, Lemma 18, applies unchanged. Its finite cell
description of the incident gradients, compact convex slope sets, local
existence by Euler polygons and chain rule
\(\dot{\mathcal L}_N=-\|\dot\Theta\|^2\) use no teacher rank
restriction. In particular the smaller gradient set is contained in
\(\mathcal G_N\), and the length through time \(s\) is at most
\(\sqrt{s\mathcal L_N(0)}\), giving continuation.

Apply Appendix M, Lemma 19, (M.40) to (M.42), with region
\(S_Z+|b-b_0|\le d^4\) and tolerance exponent \(H_0+2\). Its uniform
estimate for products of a feature, a linear form and a slope ranges
over all unit vectors and all choices at kinks. The only teacher
dependence in passing to gradients is the sum of absolute feature
coefficients in the residual, at most \(S_Z+2\Lambda+|b-b_0|\) by (N.1).
Thus the same proof with \(\Lambda\le k\kappa\) gives, for any
\(K_1>H_0+10\) and \(C_{\rm s}\ge2K_1+16\), with probability \(1-o(1)\)
simultaneously on all indicated prefixes and both models, \[
 |(g_N-\nabla\mathcal L)_l|\le d^{-H_0-2}|z_l|,\qquad
 |(g_N-\nabla\mathcal L)_b|\le d^{-H_0-2}
                       \qquad(g_N\in\mathcal G_N).              \tag{N.79}
\] The coefficient bounds use only \(b-b_0\) and
\(|b_0-b_*|\le\Lambda/2\). There is no union over rows or parameter
choices.

Likewise Appendix M, Lemma 20, (M.43), uses the teacher only in the
pointwise residual bound \((S_Z+2\Lambda+|b-b_0|)|X|\). The difference
of two residuals cancels the teacher, and the angular disagreement
estimate for a row uses only Gaussian invariance. Thus there is a
polynomial \(Q_2\) independent of width such that for two parameters in
the region at distance \(D_2\), with gradients \(g,\widetilde g\) of the
population loss, \[
\begin{aligned}
 |g_l|&\le Q_2|z_l|,\qquad |g_b|\le Q_2,\\
 |g_l-\widetilde g_l|&\le Q_2(|z_l-\widetilde z_l|+|\widetilde z_l|D_2),
 \qquad |g_b-\widetilde g_b|\le Q_2 D_2 .
\end{aligned}                                                       \tag{N.80}
\] Thus the sampling and population gradient estimates (M.40) and (M.43)
of Appendix M hold for every fixed \(k\) with constants allowed to
depend on \(k\).

For the given population data intersect the event of Lemma 18 on the
independent starting draws with the single event (N.79) on the
observation sequence, which is independent of the start and covers both
models, every indicated prefix and all admissible slope choices. Up to
first exit from the region the flow satisfies (N.68) by (N.79). The
\(O(d)\) bound from (N.77) excludes exit by continuity. At a descent
grid point in the region, (N.79), (N.80) and \(S_Z\le d^4\) bound total
speed, row speed divided by nonzero starting row length and \(Q_2\) by
\(d^{p_0}\) for some fixed \(p_0\). Zero rows have zero step. With
\(C_{\rm s}>2p_0+H_0+4\), segment displacement is at most
\(h_{\rm step}d^{p_0}\) and row displacement at most this times starting
length. Row lengths stay within a factor two of starting lengths. Up to
first exit, (N.80) bounds the row gradient change by
\(2h_{\rm step}d^{2p_0}\) times starting length, and the coefficient
change in gradient by \(h_{\rm step}d^{2p_0}\). Combining with (N.79)
gives (N.68) since \[
 2d^{-H_0-2}+4h_{\rm step}d^{2p_0}\le d^{-H_0}. \tag{N.81}
\] Again (N.77) excludes exit. Interpolate through the first grid point
at or beyond \(d^T\) and restrict the interpolant to \([0,d^T]\).
\(\square\)

Lemma 19 applies simultaneously to all these paths. The time
corresponding to the index in (C) lies in the last unit since
\(0\le d^T-d^{-C_{\rm s}}\lfloor d^{C_{\rm s}+T}\rfloor<d^{-C_{\rm s}}\le1\).
This proves (C) and Theorem 1.

\subsection{Order of constants}

Fix \(k,\kappa\) and the bounds in (N.4). The mass and field estimates
on the logarithmic horizon give the powers in (N.70), (N.74) using only
\(k,\kappa\). Choose the local constants in Lemma 17 and \(P,H_1\) in
(N.75) before any choice of accuracy or use of a dimension threshold
depending on the gap.

For each transition use the preceding windows first. Choose \(c_0\) in
(N.44), then the small growth coefficient and strip width in Lemma 12.
Choose the moment threshold and energy tolerance jointly, then the delay
in (N.41), and finally \(L_0\) in Lemma 13. Extract the dimension limit
on compact shifted intervals before taking either end of the window. For
the incoming law take the negative time limit at fixed mark cutoff
before exhausting the marks. In a limiting group choose the incoming
cutoff and uniqueness exponent as in Lemma 5. Under the positive energy
hypothesis fix the mixed band, late time origin and \(\rho\) before the
occupation estimates. In (N.32) take the time limit before shrinking the
cost interval and the exponent of the radius of the label ball. In
(N.39) choose \(\lambda_1,\lambda_2\) after extracting the limiting
cost. No rate from this contradiction enters the width power. Fix cap
thresholds before choosing the offsets in Corollary 16.

For finite samples fix \(A\), choose \(T,H_0\) by (N.76), then
\(K_1,p_0\) from the sampling and velocity bounds and finally
\(C_{\rm s}\) in Lemma 20. Take \(d\) sufficiently large for all the
fixed data, including the prescribed gap.

\section{Every list of weights, nearly logarithmic \texorpdfstring{$k$}{k}}\label{app:O}
\textbf{Overview.} A row with an unusually large initial projection can
approach a teacher long before a typical row. We measure progress
separately on each line by following an inverse squared coordinate. A
group of rows with a given initial projection puts a deadline on the
time that line can still wait. This limits the mass that any one rare
row can acquire before it points almost exactly along a teacher.

For smaller ranks we first follow the entire Gaussian distribution. A
backward estimate keeps enough mass spread over the coordinates, even
when some lines have scarcely started to grow. A mass balance then
controls the integrated common growth rate. We sample this deterministic
flow only at the comparison stage. Near the upper endpoint we compare
with a distribution that also tracks the masses of the sampled rows
approaching individual lines. There a short record of the clock predicts
the lines still waiting, which lets us control projections even for
exceptional samples.

\subsection{Statement}

\textbf{Theorem 1.} The setting is orthonormal teachers and the
activations \(|x|\) and ReLU, with opposite student pairs for ReLU. Fix
\(B_0\ge1\) and \(0<c_-\le c_+<\infty\). For every sufficiently large
fixed \(P\) depending only on these bounds, take \[
 m=\lceil d^P\rceil,\quad D=\log m,\quad
 (\log d)(\log\log d)^{110}\le k\le D^2,\quad H=\log k . \tag{O.S1}
\] All logarithms are natural. Fix orthonormal \(e_1,\ldots,e_k\) in
\(\mathbb R^d\), weights \(\omega_i\in[c_-,c_+]\) and
\(d^{-B_0}\le S_0\le B_0d\). For a standard Gaussian input \(X\) train
all student parameters \(\Theta\) by
\(\dot\Theta=-\nabla_\Theta\mathcal L\) in Euclidean coordinates, with
\(\mathcal L=\tfrac12\mathbb E(F(X)-F_*(X))^2\). Draw independent
\(y_j^0\sim N(0,S_0 I_d/(md))\) for \(1\le j\le m\). Write
\(v_\pm=\max(\pm v,0)\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  With \[
   F(X)=\sum_{j=1}^m |z_j|\,|z_j^TX|,\quad
   F_*(X)=\sum_{i=1}^k\omega_i |e_i^TX|,\quad z_j(0)=y_j^0, \tag{O.S2}
  \] the loss reaches at most \(2^{-584}k^{-110}\) by time
  \(O(\log d+k^{100})\) with probability \(1-o(1)\). On this event the
  parameters converge to an exact fit.
\item
  With any fixed \(b_*\in\mathbb R^d\) take \[
   \begin{aligned}
   F(X)&=b^TX+\sum_{j=1}^{2m}|z_j|(z_j^TX)_+,&
   F_*(X)&=b_*^TX+\sum_i\omega_i(e_i^TX)_+,\\
   z_j(0)&=-z_{m+j}(0)=y_j^0/\sqrt2\quad(j\le m),&
   b(0)&=b_*+\tfrac12\sum_i\omega_i e_i .
   \end{aligned} \tag{O.S3}
  \] The same conclusion holds with one quarter of the loss level and
  four times the time.
\end{enumerate}

The supremum of the failure probabilities over deterministic choices
tends to zero for each such fixed \(P\). The event may depend on the
data. There is no spacing or multiplicity condition. The result concerns
the population flow with the specified starts.

\subsection{Units and field}

Set \(a_*=\min_i\omega_i\), \(a_i=\omega_i/a_*\), \(R=c_+/c_-\),
\(A=\sum_i a_i\). Until we return to physical units in the proof of
Theorem 1, divide absolute model rows by \(\sqrt{a_*}\) and use time
\(2a_*t_{\rm orig}/\pi\). For a single normalized row \(z\) write
\(r_z=|z|^2\), \(u=z/|z|\), \(\psi_u=|u^TX|/\sqrt{2/\pi}\) and
\(\Phi(z)=r_z\psi_u\) with value zero at zero. The normalized residual
is the student sum or label integral of \(\Phi\) minus
\(\sum a_i\psi_{e_i}\). Its Gaussian \(L^2\) inner product with
\(\psi_u\) is the potential \(\mathcal H(u)\). We use Euclidean lengths,
the Frobenius norm for arrays and the Gaussian \(L^2\) norm for outputs.
Constants \(C,c\) may change and depend on the data bounds and previous
fixed choices. A polynomial bound means a fixed power of \(k\) unless
specified otherwise. Empty sums and maxima of nonnegative quantities are
zero. Unqualified coordinate sums run over teachers.

\textbf{Lemma 2 (field).} With \(\nabla_s\) the spherical gradient, the
kernel and the motion in the current field are \[
\begin{gathered}
 \langle\psi_u,\psi_w\rangle=1+J_{\rm ker}(u\cdot w),\quad
 J_{\rm ker}(v)=\sqrt{1-v^2}+v\arcsin v-1,\\
 u'=-\nabla_s\mathcal H,\quad (\log r_z)'=-4\mathcal H.
\end{gathered}\tag{O.F4}
\] Put \[
\begin{gathered}
 J_4(v)=J_{\rm ker}(v)-v^2/2,\quad G(v)=J_4'(v)/v,\quad b_0=\pi/2-1,\\
 \beta=\pi/2-3/2,\quad\delta=2\beta,\quad g=1+\delta,\quad\theta=\delta/g,\\
 0\le J_4(v)\le\beta v^4,\quad vJ_4'(v)\ge4J_4(v),\quad
 v^2/6\le G(v)\le b_0v^2,\qquad 6G(v)/v^2=1+O(v^2).
 \end{gathered}\tag{O.F5}
\] Use continuous limits at zero. The flows of finite arrays and bounded
label functions on a probability space exist uniquely for all finite
forward times.

\textbf{Proof.} In the plane of the two directions at angle \(\varphi\),
the radial second moment is two. Integrating \(|\cos t\cos(t-\varphi)|\)
over a period, splitting at the zeros, gives
\(2(\sin\varphi+(\pi/2-\varphi)\cos\varphi)\). Dividing the Gaussian
expectation by \(2/\pi\) gives (O.F4). The derivative of \(J_{\rm ker}\)
is \(\arcsin\). Summing the positive series of \(\arcsin v-v\) and its
integral at one gives (O.F5), including the derivative inequality term
by term. The physical loss equals \(a_*^2/\pi\) times the squared
normalized residual norm. Thus in these units the flow differentiates
half that norm squared. With the residual fixed the row derivative is
the gradient of \(r_z\mathcal H(u)\), giving (O.F4).

At \(v=u\cdot w\) the spherical kernel Hessian is \[
 (w-vu)(w-vu)^T/|w-vu|-v\arcsin(v)I_{\rm tan}. \tag{O.F5a}
\] The first term extends by zero and is Lipschitz by bounded
derivatives away from zero and splitting segments there. The second uses
\(\arcsin v=\pi/2-\varphi\). Thus values and spherical derivatives
through order two are bounded and Lipschitz in the source direction
uniformly in dimension. The row gradient multiplies angular factors by
the length, so is locally Lipschitz through zero by
\(|\widehat z-\widehat y|\le2|z-y|/|y|\) for nonzero vectors. Sources
carry squared lengths, giving the same local argument in supremum norm
for bounded label functions. The differential of the loss along the
solution is minus the sum or integral of squared gradient lengths. The
mean residual bounds the difference of total student mass and \(A\), so
descent bounds the mass. Equation (O.F4) then gives continuation and
persistence of nonzero lengths. These arguments also give local
evolution with prescribed bounded pole masses between changes of
membership, and continuation under a mass bound. \(\square\)

Complete the frame to an orthonormal basis. Write \(u_o\) for the
complementary block and \(U_j=u_j^2\). Use a background direction
measure \(\mu\) weighted by squared lengths, invariant under separate
coordinate reflections and permutations off the span, and masses \(p_i\)
at teacher lines, called poles. Symmetries are preserved by uniqueness
whenever the restrictions respect them. Each axis is stationary in
angle. Define \[
\begin{gathered}
 b_i=\int w_i^2\,d\mu\ (i\le k),\quad b_j=c_o=\int w_j^2\,d\mu\ (j>k),\\
 M=(d-k)c_o,\quad n_o=M/k,\quad B=\sum_i b_i,\quad L=B+M,\\
 X_i=b_i+p_i,\quad d_i=X_i-a_i,\quad S=L+\sum_i p_i,\\
 l=2(A-S),\quad Z_i=b_i+g(p_i-a_i),\quad \alpha_i=(a_i-p_i)b_i .
 \end{gathered}\tag{O.F6}
\] Use \(d_j=c_o\) off span. Put \(V(u)=\int J_4(u\cdot w)d\mu(w)\),
\(V_j=\partial_j V\) using the ambient kernel. Diagonal covariance and
projection of the gradient in (O.F4) give \[
 \begin{aligned}
 \mathcal H(u)&=-l/2+\tfrac12\sum_{\rm all} d_j U_j-\sum_i(a_i-p_i)J_4(u_i)+V(u),\\
 \mathcal C(u)&=\sum_i(a_i-p_i)(2J_4(u_i)-u_iJ_4'(u_i))-2V+u\cdot\nabla V,\\
 B_j^{\rm ang}&=-d_j+(a_j-p_j)G(u_j)-V_j/u_j,\qquad
 R_j=B_j^{\rm ang}+d_j+\mathcal C(u),\\
 (\log |z_j|)'&=l-d_j+R_j,\qquad
 (\log |u_j|)'=B_j^{\rm ang}-\sum_{\rm all}U_h B_h^{\rm ang}.
 \end{aligned} \tag{O.F7}
\] Here \(z_j\) is a coordinate of the test row. Omit the teacher term
off span. Indeed its coordinate rate is
\(-2\mathcal H-\partial_j\mathcal H/u_j+u\cdot\nabla\mathcal H\),
cancelling the quadratic mean. At zero use the continuous multiplicative
equation.

For moving background rows and pole masses use errors \(f_i,f_o,f_i^p\)
defined by \[
 b_i'=2b_i(l-d_i+f_i),\quad M'=2M(l-c_o+f_o),\quad
 p_i'=2p_i(l-Z_i+f_i^p). \tag{O.F8}
\] For motion in this field average \(R_j\) with weights
\(w_j^2d\mu/b_j\), using \(f_o\) off span. At a pole
\(-2\mathcal H(e_i)=l-Z_i-2V(e_i)\), so \(f_i^p=-2V(e_i)\). When actual
rows are represented by a pole, average their actual half log mass rates
with their mass fractions, using the exact pole correction until
insertion. Include actual field differences in the errors whenever
appropriate. A line waits until its first hit \(\sigma_i\), the first
\(p_i\ge .1\), and is learned for ever afterwards. A missing hit has
time infinity. Waiting estimates include the incoming limit at a hit.
For jumps we use both sides. A deadline bounds the available waiting
duration, also on a truncated interval.

\textbf{Lemma 3 (reflection).} If all background direction squares are
at most \(Q_b\), on any unit test \[
 0\le V_i/u_i\le C\max_{1\le j\le d}\int w_i^2w_j^2\,d\mu+CS e^{-c/Q_b}
 \le C Q_b b_i+CS e^{-c/Q_b},\qquad u\cdot\nabla V\ge4V\ge0. \tag{O.F9}
\]

\textbf{Proof.} Condition on moduli and average independent signs.
Pairing sign \(i\) gives the difference of \(J_4'\) at the remaining sum
plus and minus \(|u_iw_i|\), times \(|w_i|/(2|u_i|)\). If both arguments
lie in \([-1/2,1/2]\), use \(J_4''(v)=O(v^2)\). Averaging gives at most
\(C w_i^2\sum_{j=1}^d u_j^2 w_j^2\). Otherwise the divided expression is
bounded since reflection of \(u\) moves it through angle
\(2\arcsin|u_i|\) and \(\arcsin(u\cdot w)\) is a constant minus
spherical distance. Write the two arguments in random order as
\(s+\epsilon t,s-\epsilon t\), where \(s\) is the remaining signed sum,
\(t=|u_iw_i|\) and \(\epsilon\) is an independent uniform sign. This
leaves the exceptional event unchanged. Each argument has exponential
moment at most \(\exp(\lambda^2 Q_b/2)\) at parameter \(\lambda\) by
\(\cosh x\le e^{x^2/2}\) and \(\sum_{j=1}^d u_j^2 w_j^2\le Q_b\). A
union bound gives the exceptional term. The quotient at zero uses the
continuous limit by spherical differentiation. Convexity gives the lower
sign in the divided estimate. Integrate (O.F5) for the radial
inequality. \(\square\)

\subsection{The full distribution and the initial interval}

For Sections 3 to 8 assume the lower bound in (O.S1) and
\(k\le C_0(\log d)^2\) for any fixed \(C_0\). Constants in the sampling
exponent will be independent of \(C_0\) and \(P\). The onset of the
estimates can depend on both. Use labels \(q\) of independent standard
normal coordinates in the completed frame. Start a continuum row in
direction \(q/|q|\) with common squared length \(S_0/a_*\). Equivalently
solve first for continuous labels on the unit sphere and pull back to
Gaussian labels. The entire distribution follows its own field
throughout. Every integral over a subset uses the original probability
without renormalization.

\textbf{Lemma A1 (initial interval).} At time one \(S\asymp k\),
\(|l|\le C\), and every full coordinate moment \(B_j=\mathbb E z_j^2\)
is comparable to \(k/d\). On \([0,1]\) one has
\(\int |l|\le C(1+\log d)\). Outside an exceptional set of probability
at most \(\exp(-c(\log d)^3)\), \[
 z_j(1)^2=B_j(1) q_j^2(1+O(d^{-1/9})). \tag{O.A0}
\]

\textbf{Proof.} Here all rows are in the background. The kernel lies
between one and \(\pi/2\) and the teacher sum is at most \(A+b_0R\) by
orthogonality. Hence \[
 4S(A-\pi S/2)\le S'\le4S(A+b_0R-S). \tag{O.A0a}
\] Above \(4A\) use \(S'\le-2S^2\), below \(A/4\) use
\((\log S)'\ge ck\). Entry into this invariant band takes
\(O((1+\log d)/k)\) and integrating above the band gives
\(\int_0^1 S\le C(k+\log d)\). Put \(N_{\rm full}=\max_j B_j\).
Reflections diagonalize the covariance. The ambient nonlinear student
derivative divided by the corresponding component has modulus at most
\(C\sqrt{S B_j}\) with \(B_j\) the full second moment on that
coordinate. Indeed pair signs as in (O.F9) and use the spherical
distance formula for arcsine to bound the difference by \(C|u_j|\), then
integrate \(|w_j|\). The same proof works for the full arcsine. Student
values above the constant kernel and the scalar projection corrections
are \(O(N_{\rm full})\) by the quadratic bound. Teacher analogues are
\(O_R(1)\). Test \(N_{\rm full}\le S d^{-1/2}\) through time one. Since
\(\int_0^1 S\le C(k+\log d)\) by the logistic bounds (or integrate above
\(4A\)), the student errors in coordinate log rates have integral
\(o(d^{-1/8})\). Thus all directions are within bounded multiplicative
factors coordinatewise of their starts, and all squared lengths are
comparable to \(S\), improving the test to \(N_{\rm full}\le CS/d\). The
logistic bounds put \(S\asymp k\) by time \(O((1+\log d)/k)=o(1)\), and
then \(S'=4S(A-S+O(1))\) gives \(|l(1)|\le C\). In fact damping in the
band acts at rate at least \(ck\). Throughout the initial interval
\((|\log(S/A)|)'\le-2|l|+C(1+S/d)\) almost everywhere by the mass
equation. The initial absolute log is \(O(1+\log d)\), giving the
asserted integral.

Call a label exceptional if \[
 \big||q|^2/d-1\big|>d^{-1/4},\quad\text{or}\quad
 \max_j q_j^2>(\log d)^3 . \tag{O.A0b}
\] Its probability is \(\le \exp(-c(\log d)^3)\) by Gaussian tails and
the chi-square generating function. The bounds before absorption into
the exponential are \(2d e^{-(\log d)^3/2}\) and \(2e^{-c\sqrt d}\).
These labels stay in the continuum. On the other labels all direction
squares are \(O((\log d)^3/d)\) throughout, so the teacher nonlinear
corrections in (O.F7) are \(o(d^{-1/8})\) on the first unit, so at time
one, writing \(z\) for the continuum row,
\(z_j^2=B_j q_j^2(1+O(d^{-1/9}))\). Indeed the common linear multipliers
are deterministic per coordinate, and integrating squares identifies
them, with the exceptional contribution negligible by the preceding
bounds. In particular \(B_i\asymp k/d\) on teachers. In identifying the
multipliers use \(d/|q|^2=1+O(d^{-1/4})\), \(\mathbb E q_j^4=3\) and
\(|z|^2\le CS\) even on the exceptional set. The moment lower bounds
follow from the two-sided direction and length comparisons with the
uniform start. \(\square\)

Reset elapsed time to zero here. Put \[
 T=C_T(\log d+\sqrt k),\qquad s=H^5,\qquad J=H^2,\qquad
 \Delta=k^{-6}. \tag{O.A0c}
\] \(C_T\) will be large and fixed. Thus \(2T\le k/H^{105}\) eventually.
Indeed for \(x_d=\log d\), \(h_d=\log x_d\), eventually \(H\le3h_d\) and
\(k/(x_d+\sqrt k)\ge\tfrac12\min(h_d^{110},\sqrt{x_d h_d^{110}})\gtrsim H^{110}\).
In the next sections work up to \(2T\), permitting truncation anywhere.
Use a grid of spacing \(\Delta\). The background starts with the
nonexceptional labels with \(s_i=q_i^2/2<s\) on all teachers. At grid
times including zero delete background labels failing \[
 .8L\le \sum_{i\le k} b_i q_i^2+c_o\sum_{j>k}q_j^2\le1.2L,
 \qquad L=M+\sum b_i,\quad M=(d-k)c_o.
 \tag{O.1}
\] Use incoming background moments. Also require the teacher sum alone
to be at least \(.8 B\) when \(B=\sum b_i\ge H^{40}\max b_i\). All cuts
preserve signs and complementary permutations. Other labels are called
tails. Some tails will be assigned to lines at grid times. Their actual
total masses are \(p_i\) and for field calculations we put these masses
at the poles, accounting for the difference as an error. Assignment is
permanent. No row is actually changed. Use \(S=L+\sum p_i\) in the
bookkeeping, omitting unassigned tails. This changes the true \(l\) by
at most twice their mass. Take \(X_i=b_i+p_i\), \(d_i=X_i-a_i\),
\(Z_i=b_i+g(p_i-a_i)\) as in (O.F6). The actual field uses all the rows
in their true directions. With its effect included in the errors,
averaging their log rates as in (O.F8) gives \[
 (\log b_i)'/2=l-d_i+f_i,\quad
 (\log M)'/2=l-c_o+f_o,\quad
 (\log p_i)'/2=l-Z_i+f_i^p .                              \tag{O.2}
\] Use the last equation only for positive mass. A line becomes active
at the first time \(b_i\ge .25\) and remains designated active. Assign
only on active lines. Activation and learning both persist. The rule
(O.19) uses a common positive rescaling of the direction and division by
the square roots of the moments, specified in Lemma A7. At a grid time
count continuous contacts on the incoming side, including activation at
that instant. Make all eligible incoming assignments together by (O.19)
below, then delete using the incoming tests. A hit by injection starts
its learned interval with the outgoing pole. A downward background jump
cannot activate a line. The assignment rule is invariant under the same
symmetries as the cuts, and ties for largest modulus never qualify. The
chord to a signed axis is the Euclidean distance of the direction to
that unit vector.

Here are the continuation tests. They are imposed up to first contact,
including incoming limits. Grid changes are justified below. * The sum
of past incoming assignment masses plus present unassigned tail mass is
at most \(e^{-10J}\). Assigned chords to signed poles are at most
\(e^{-J/2}\). Total background deleted mass and cumulative absolute log
loss per background moment \textbf{at grid cuts} are at most
\(e^{-20J}\) (start the counters after the initial score restriction). *
\(L\ge H^{98}\). The absolute errors in (O.2) and in individual
background half log-square coordinate rates relative to \(l-d_i\) or
\(l-c_o\) are \(\le H^{-10}\) and have integral at most \(H^{-10}\)
\textbf{separately} for each coordinate, using the supremum over current
background labels for that coordinate. For the individual bound take the
modulus of the error in the log of the coordinate modulus. * On every
line up to hit, \[
                  \int b_i/L\le H^{-25}.                         \tag{O.3}
\]

After the score cut the second moments satisfy the estimates above with
additional relative error \(O(e^{-s/2})\), by the Gaussian tail
integral. Below we repeatedly use the consequence
\(z_j^2=(1+O(H^{-10}))b_j q_j^2\) on the surviving background, with
\(b_j=c_o\) off span. Indeed the derivative of \(\log(z_j^2/b_j)\) is
bounded in absolute value by twice the sum of the individual and moment
errors. Integrate and include the log jump budget. At zero coordinates
use continuous multiplicative solutions by reflection. Between cuts the
moments have bounded log speeds as proved next, so (O.1) gives
\(|z|^2\asymp L\) throughout. The score exclusion costs at most
\(Ck(1+s)e^{-s}\) per relative moment by integration of the normal
density. In particular \(M(0)\asymp k\). For a proposed deletion the
length comparison is available from the preceding grid cell, or from
Lemma A1 at time zero. We work up to simultaneous first contact with any
of the tests.

\subsection{Mass and common growth during learning}

\textbf{Lemma A2 (bounds and floors).} On every tested prefix \[
 S\asymp k,\quad |l|+\max X_i\le C,\quad
 |\{l<-h\}|\le C_h\quad(h>0).                                    \tag{O.4}
\] Before activation \(\int b_i\le C\) and activation occurs by
\(C\log d\) if that time is available. Active lines have \(X_i\ge c\),
with \(b_i\ge c\) while waiting and at hit, and \(p_i\ge c\) after hit.
Before hit \(p_i(u)\le C e^{-c(v-u)}\) for \(u\le v\) through the
incoming endpoint.

\textbf{Proof.} Put \[
 Q=l^2/2+\sum_i[d_i^2+(g-1)(p_i-a_i)^2]+M c_o,\qquad
 W_0=\sum_i[b_i(l-d_i)^2+p_i(l-Z_i)^2]+M(l-c_o)^2. \tag{O.4a}
\] The partials of \(Q\) in \(b_i,p_i,M\) are
\(2(d_i-l),2(Z_i-l),2(c_o-l)\). In the estimate
\(Q'\le-2W_0+2\sum v f_v^2\) sum over the pairs
\((v,f_v)=(b_i,f_i),(p_i,f_i^p),(M,f_o)\), counting the last once. First
stop at \(Q\le C_{\rm en} k\) with twice an initial upper bound. Then
\(S=A+O(\sqrt k)\), \(\sum X_i^2\le Ck\) and \[
 l'/4=-Sl+\sum (b_i d_i+p_i Z_i)+Mc_o-\sum v f_v . \tag{O.4b}
\] The forcing is \(O(k)\) already by the pointwise tests, so damping
and the total jumps give \(|l|\le C\). Both rates are negative for large
\(X_i\), proving \(X_i\le C\) even allowing the total injections. Now
\(\int\sum v f_v^2\le CkH^{-20}\) by the separate bounds, counting \(M\)
once with \(M\le Ck\). A jump of mass variation \(j\) costs
\(C\sqrt k\,j+Cj^2\) in \(Q\). This improves the stop and gives
\(\int W_0\le Ck\).

On \(l\le-h\), \(W_0/k\) has a uniform positive lower bound. Otherwise
take a sequence tending to zero, extracting a limit of \(l\) and a weak
limit of the empirical laws of \((a_i,b_i,p_i)\) on their compact box.
The complementary term forces \(M/k\to0\), hence
\(\mathbb E(X_i-a_i)\to0\) in empirical mean by mass balance. The
limiting nonnegative teacher integrand vanishes on the support. With
only background present \(X_i=a_i+l\) there, with only pole present
\(X_i=a_i+l/g\), and both positive would require \(b_i=l<0\). Even at
zero mass the deficit is at least one. Thus the mean deficit is at least
\(\min(1,h/g)\), a contradiction. This proves (O.4).

Off bounded bad time use \(l\ge-1/8\). Before activation the log speed
of \(b_i\) exceeds one there. Bounded rates elsewhere and the deletion
budget give \(b_i(u)\le Cb_i(v)e^{-(v-u)}\) for preactivation
\(u\le v\). This proves the integral and activation claims. Below
\(.25\) on active waiting excursions subtract at most another \(.1\) in
the half rate. Both component rates have the same positive margin when
\(X_i\le .25\). Thus bounded bad time and log jumps give both active
floors. For \(0<p_i\le .1\),
\((\log(p_i/b_i))'=2\delta(a_i-p_i)+2(f_i^p-f_i)\ge c\) and jumps help.
Integrate backwards using the waiting floor at the terminal point and
the upper bound earlier. On learned excursions below \(.1\) the initial
ratio is bounded below, giving the pole floor from \(X_i\). \(\square\)

\textbf{Lemma A3 (learned moments).} For learned lines set
\(w_i=b_i p_i^{-1/g}\). Subtract (O.2) to get
\((\log w_i)'=2\theta(l-b_i)+2(f_i-f_i^p/g)\). On any learned interval
\([v,t]\) put \(\mathfrak r(u)=(M(u)/M(v))^\theta\). Then \[
 b_i(t)\asymp{\mathfrak r(t)\over 1/b_i(v)+\int_v^t \mathfrak r},\qquad
 \int_v^t b_i\le C\log(1+C b_i(v)\int_v^t \mathfrak r).
 \tag{O.5}
\]

\textbf{Proof.} Take \(F_i(v)=1\) and
\(d\log F_i=2(\theta l+f_i-f_i^p/g)\,dt+d_{\rm jump}\log w_i\). Equation
(O.2) gives \(F_i\asymp \mathfrak r\) since
\(\int c_o\le Ck(2T+k^{100})/(d-k)\), the separate error integrals are
small and pole log jumps cost at most injections divided by the floor.
The ratio \(F_i/w_i\) is continuous at jumps and satisfies \[
 F_i(t)/w_i(t)=1/w_i(v)+2\theta\int_v^t F_i p_i^{1/g}. \tag{O.5a}
\] Use \(p_i^{1/g}\asymp1\) and integrate the resulting upper bound to
obtain (O.5). \(\square\)

\textbf{Lemma A4 (backward estimate).} Let \(n_{\rm in}(t)\) count
inactive lines. Then \[
 L(t)\ge c k/((1+t)H),\qquad n_{\rm in}(t)\le C H L(t).                     \tag{O.6}
\]

\textbf{Proof.} Work backwards while \(M(u)\le K_{\rm rev} M(t)\) on
\([v,t]\), \(K_{\rm rev}\) a large fixed constant. For a line learned by
\(t\), start (O.5) at \(v\) or the hit, whichever is later, calling this
point \(v_i\). Divide (O.5a) by the terminal multiplier, comparing each
earlier multiplier directly with that one. This gives
\(b_i(v_i)/b_i(t)\le C K_{\rm rev}^\theta[1+(t-v)b_i(v_i)]\). If
\(C K_{\rm rev}^\theta(t-v)b_i(t)\le1/2\), the reciprocal formula,
multiplied out, gives \(b_i(v_i)\le C K_{\rm rev}^\theta b_i(t)\) by
absorption. Otherwise the ratio is at most \(C K_{\rm rev}^\theta(1+t)\)
by the same formula and the upper bound on \(b_i(v_i)\). At intervening
hits \(b_i(v)\le C b_i(v_i)\) by the hit floor. Active waiting lines at
\(t\) have ratio \(\le C\). Consequently summing over active lines at
\(t\), \[
 \sum \log (b_i(v)/b_i(t))
 \le Ck+\theta k\log K_{\rm rev}+C_{\rm rev}(t-v)L(t)H .                            \tag{O.7}
\] Indeed the second case has at most \(C K_{\rm rev}^\theta(t-v)L(t)\)
indices by summing \(b_i(t)\), and each costs at most an additional
\(\log(1+t)\). The constant in \(Ck\) is independent of \(K_{\rm rev}\).
For inactive lines at \(t\), \(\int_v^t(d_i-l)\le-c(t-v)+C\) by (O.4).
For the others use (O.2) and (O.7). In fact their integrals of
\(2(d_i-l)\) equal \(\log(b_i(v)/b_i(t))\) up to twice the integrated
errors and the log jumps. Summing and using
\(2\sum(d_i-l)=-2M-(2k+1)l\), put
\(R_M=2\int_v^t(f_o-c_o)+\sum\Delta\log M\). Then \[
 (k+1/2)\log(M(v)/M(t))
 =2\int_v^t M+\sum_i\int_v^t2(d_i-l)-(k+1/2)R_M . \tag{O.7a}
\] Consequently \[
 (k+1/2)\log(M(v)/M(t))
 \le Ck+\theta k\log K_{\rm rev}+(C_{\rm rev} H L(t)-c n_{\rm in}(t))(t-v).                  \tag{O.8}
\] Here \(C_{\rm rev}\) may depend on \(K_{\rm rev}\). We used
\(2\int M\le 2K_{\rm rev} M(t)(t-v)\), and errors in the log of \(M\)
cost \(O(k)\). Choose \(K_{\rm rev}\) so
\((1-\theta)\log K_{\rm rev}>C+3\). If the first bound of (O.6) fails
with constant \(\epsilon_0\), the extra positive term in (O.8) costs at
most \(C_{\rm rev}\epsilon_0 k\), less than \(k\) for small enough
\(\epsilon_0\). If the second fails with large constant the time term is
nonpositive. Neither permits first backward contact, even at a reverse
jump since the log overshoot is \(o(1)\). Thus
\(M(0)\le K_{\rm rev} M(t)\), impossible since either failure implies
\(L(t)=O(k/H)\) and \(M(0)\asymp k\). This improves the mass floor to
\(L\gtrsim H^{104}\).

For either horizon \(T_{\max}=2T\) or \(2T+k^{100}\) the following
consequence uses just Lemmas A2 and A3 and the small separate errors and
jumps. Below \(k/(1+T_{\max})\) start at its last downward crossing
\(v\). Then \(M(v)\ge e^{-o(1)}k/(1+T_{\max})\) and \(\int_v^t M\le k\).
From hit in (O.5), using \(M\le Ck\) throughout, every active line at
\(t\) satisfies \(b_i(t)\ge c(M(t)/(Ck))^\theta/(1+T_{\max})\), also
true while waiting by the floor. Each active log ratio is thus at most
\(C+\log(1+T_{\max})+\theta\log(Ck/M(t))\). Use (O.7a) with these bounds
and the inactive estimate. Since \(\log(1+T_{\max})=O(H)\) this gives
\((1-\theta)\log(k/M(t))\le CH\). Hence \(M\ge k^{-C}\). In particular
all active \(b_i\) are polynomially bounded below, and (O.5) gives
\(\int_{\rm learned} b_i\le CH\). For any set learned by \(v\),
\(\int_v^{T_{\max}}\max_{\rm set} b_i\le CH\) on available time, since
the same upper formula in (O.5) with initial value \(C\) bounds all of
them at once. \(\square\)

\textbf{Lemma A5 (integrated common rate and deviations).} For any
subinterval \([v,t]\) let \(I_v\) be the set already active at \(v\). We
prove, with the first three integrals over that interval, \[
 \int |l|+\int\max_{i\in I_v}(d_i)_-
 +\int\max_i(p_i-a_i)_+\le CH,\qquad
 \int_{\rm learned}|a_i-p_i|\le CH.                             \tag{O.9}
\]

\textbf{Proof.} Adding (O.2) gives the signed equation \[
 d_i'/2=X_i l-(b_i+gp_i)d_i+\delta p_i b_i+b_i f_i+p_i f_i^p . \tag{O.9a}
\] On active lines write \(h_i=1\) before hit, \(g\) thereafter. Then \[
 d_i'=2X_i(l-h_i d_i)+\mathfrak e_i,\qquad \sum_i\int |\mathfrak e_i|\le CkH.          \tag{O.10}
\] Apart from the rate errors with their masses, \(\mathfrak e_i/2\)
equals \(\delta p_i(a_i-p_i)\) before hit and \(\delta b_i(d_i+p_i)\)
afterwards, since \(gX_i-(b_i+gp_i)=\delta b_i\). Its modulus after hit
is at most \(Cb_i\). This proves (O.10) by Lemmas A2 and A4. Inactive
\(b_i\) have total variation \(O(k)\) in sum by their preactivation
integrals. First, \(\int M|l|\le CkH\). Differentiate
\(\sum_{\rm active}(d_i)_++l_+/2\). When \(l\le0\) the derivative is
bounded above by the absolute errors. When \(l>0\) rewrite it as
\(\sum_{\rm active}(d_i)_-+\sum_{\rm inactive}(a_i-b_i)-M\). The
negative parts have nonpositive main derivative, giving the additional
\(-2Ml\) up to the errors of (O.2) for \(M\) and inactive variation.
Activation adds no positive part and ordinary jumps cost bounded total
variation. More explicitly, writing \(Y_+\) for the differentiated
quantity, \[
 Y_+'\le\sum_{\rm active}|\mathfrak e_i|+\sum_{\rm inactive}|b_i'|
             +2M(c_o+|f_o|)-2M l_+ . \tag{O.10a}
\] This holds almost everywhere, including level sets. Hence
\(\int M l_+\le CkH\). Integrating the signed \(M\) equation gives
\(|\int Ml|\le Ck\), and so \(\int M|l|+\operatorname{Var}M\le CkH\).

Until there are at least \(c_1 k\) active lines for small fixed \(c_1\),
\(M\ge ck\) by (O.4), \(S=A+O(1)\) and the inactive upper bound. On the
remaining interval we show \[
 \int |l-\lambda_{\rm bal}|\le CH,\qquad
 \lambda_{\rm bal}={\sum_{\rm inactive}(a_i-b_i)-M\over
                       1/2+\sum_{\rm active}1/h_i}.               \tag{O.11}
\] Here \(|\lambda_{\rm bal}|\le C\) and its total variation is \(O(H)\)
by the numerator variation \(O(kH)\) and denominator variation \(O(k)\),
counting tied changes separately. Put \(x_0=(l-\lambda_{\rm bal})/2\)
and \(x_i=d_i-\lambda_{\rm bal}/h_i\) on active leaves and zero
elsewhere. The deviations sum to zero. On each open interval between
changes, \[
 x_i'=4X_i x_0-2X_i h_i x_i+\mathfrak e_i-(\lambda_{\rm bal}/h_i)',\qquad x_0'=-\sum_i x_i'. \tag{O.11a}
\] The homogeneous equations transport signed mass on a star, from the
centre to leaf \(i\) at rate \(4X_i\) and back at rate \(2X_i h_i\). The
forcing has zero sum and total variation in sum norm \(O(kH)\) by
(O.10), counting \(O(k\operatorname{Var}\lambda_{\rm bal}+k)\) for
centring. Insert each new leaf with zero homogeneous mass, charging its
initial deviation and the compensating central change together, and
include all jumps. The homogeneous transport is positive and preserves
sums, by the scalar integrating factor equations. On any unit interval
its transition matrix on existing starting states contracts zero-sum
vectors in sum norm by a fixed factor \(<1\). Indeed from a unit
starting mass the centre mass \(x_0\) satisfies
\(x_0'\ge c(1-x_0)-Ckx_0\), hence \(x_0\ge c'/k\) on the second half.
Each of the at least \(c_1 k\) original leaves then receives and retains
\(\ge c''/k\) at the endpoint. Subtract this common subprobability from
every column to obtain the contraction. It applies also with new zero
leaves added in the interval. For the inhomogeneous evolution the norms
at successive units satisfy \(r_{j+1}\le(1-c)r_j+\nu_j\) where \(\nu_j\)
is the forcing variation on that unit. On partial units use norm at most
one. Summing from initial norm \(O(k)\) gives \(\int\|x\|_1\le CkH\).
For the centre alone its absolute deviation has damping at least \(ck\),
input at most \(C\) times the leaf sum norm plus the charged forcing,
giving (O.11) upon integration.

Let \(N_{\rm in}=\sum_{\rm inactive} a_i\), a decreasing step function.
On \(M\ge N_{\rm in}\), \(\lambda_{\rm bal}\le0\), and on
\(M<N_{\rm in}\),
\((\lambda_{\rm bal})_-\le C\sum_{\rm inactive}b_i/k\). Before the first
\(c_1k\) activations use the bound for \(M|l|\) with \(M\ge ck\). Thus
\(\int_{M\ge N_{\rm in}} l_+\le CH\). On \(M<N_{\rm in}\), the integral
of \(l_-\) is at most \(CH\) by (O.11) and the inactive integrals,
including the early part handled with \(M\ge ck\). On this latter set
the signed integral of \(l\) is bounded above by \(CH\) using (O.2) and
\(\log\min(M,\max(N_{\rm in},k^{-C'}))\) with the floor below
\(\inf M\). Indeed its variation from the moving threshold at jumps
costs at most the total log decrease of the floored threshold, \(O(H)\),
and \(M\) jumps have negligible log cost. Equality intervals have zero
derivative there. This gives \(\int l_+\le CH\), and the signed log
\(M\) equation gives \(\int |l|\le CH\). Here off jumps the truncated
log derivative equals \(\mathbf1_{M<N_{\rm in}}(\log M)'\) almost
everywhere, and both endpoints have modulus \(O(H)\).

To justify the error cost for negative deviations without summing over
coordinates, the following more precise bounds will be used. Write
\(b_{\rm peak}=\max(\max b_i,c_o)\). With \(U_i=u_i^2\) the diffuse
fourth-order field satisfies \[
 0\le V_i/u_i\le C b_i b_{\rm peak}/L+k^{-200},\qquad
 |V|+|u\cdot\nabla V|\le C\sum_{\rm all} U_i b_i/L+k^{-200}.       \tag{O.12}
\] Use (O.F9) and the coordinate comparison following (O.3) together
with the length bound derived there from (O.1), with the bounded
Gaussian mixed fourth moments to bound \(\int w_i^2w_j^2d\mu\) by
\(C b_i b_j/L\). Indeed the mixed moment is the integral of
\(z_i^2z_j^2/|z|^2\) over retained labels, and
\(\mathbb E q_i^2q_j^2\le3\). The maximum diffuse square is \(O(s/L)\)
(the complementary bound is \(O(k(\log d)^3/(d L))\)), so the
exponential remainder is negligible. Nonnegativity follows by pairing
signs. Replacing assigned directions with poles and discarding
unassigned mass costs \(O(k e^{-J/2}+e^{-10J})\) in spherical \(C^2\) by
(O.F5a). For the ambient derivative divided by a component the same
order holds. In fact the spherical derivative component vanishes on the
corresponding equator by reflection, so use its Lipschitz bound for the
difference field. The radial derivative difference is
\(O(k e^{-J/2}+e^{-10J})\) by Lipschitz continuity of \(v\arcsin v\) in
angle for the ambient extension of (O.F4). Evaluating a true assigned
rate on its axis costs at most \(Ck e^{-J/2}\) by the global gradient
bound. In particular \(f_i^p=-2V(e_i)+O(k^{-200})\).

On the background \(U_i\le Cs b_i/L\) for teachers, so
\(\sum_i U_i^2\le Cs^2\sum_i b_i^2/L^2\). The common correction
\(\mathcal C(u)\) in (O.F7), and hence its contribution to the averaged
background errors in (O.2) as defined after (O.F8), has modulus at most
\[
 C s^2\,{\sum_{\rm all} b_i^2\over L^2}+O(k^{-200})               \tag{O.13}
\] using (O.12) and the coordinate and length comparisons following
(O.3), and absorbing the exponentially small complementary contributions
in the remainder. For the own teacher term the individual bound is
\(Cs b_i/L\) and the averaged bound \(C b_i/L\). By (O.3),(O.5),(O.6),
each \(\int b_i/L\le 2H^{-25}\). Also \[
              \int\sum_{\rm all} b_i^2/L^2=O(H^{-23}).            \tag{O.14}
\] Indeed on \(W\le L\le 2W\) start at the first such time (or a
limiting endpoint). There are at most \(CHW\) unhit lines by (O.6) and
the active waiting floor. Their integrated contribution is at most
\(CHW\cdot 2H^{-25} C/W\). For the previously learned use
\(\sum b_i^2/L^2\le\max_{\rm old} b_i/W\) for their part and (O.5). The
complementary copies have total squared moments \(M^2/(d-k)\). Summing
over \(O(H)\) dyadic ranges using \(W\gtrsim H^{98}\) gives (O.14). Thus
the common term costs \(O(H^{-13})\) in integral, the own term
\(O(H^{-20})\) and the divided background derivative \(O(H^{-25})\).
Pointwise even \(Cs^2/L=O(H^{-88})\). These estimates strictly improve
both rate tests (including the complement) and their integrals.

For the negative deviation estimate on a fixed set already active at an
interval start, there is a further point. The maximum over that set of
\(b_i/L\) need not integrate to a small quantity by separate bounds
alone. While any of those lines still waits, use the \textbf{last} one
to hit (or a survivor), with \(b_i\ge c\), to bound
\(\int 1/L\le C H^{-25}\) up to that time. Thereafter use (O.5) for the
entire set. For this fixed set (O.13) and (O.14) control the common
term. The preceding last-hit argument and (O.5) control the maximum of
the own terms. In (O.9a) discard the nonnegative source to bound the
negative part by an exponential convolution with
\(C(|l|+\max_{\rm set}|f|)\) and deletions, since \(2(b_i+gp_i)\ge c\).
Take the maximum under this common majorant. For \((p_i-a_i)_+\) the
damping on its positive set is at least \(2g\) and \(-b_i-2V(e_i)\le0\),
leaving \(Cl_+\), negligible errors and injections. The initial maxima
cost \(O(1)\). Finally integrate
\(|a_i-p_i|\le b_i+(d_i)_-+(p_i-a_i)_+\) from each hit. This proves
(O.9). The restriction to \(I_v\) matters since each new activation can
bring an order-one negative deviation. \(\square\)

\textbf{Lemma A6 (forward bounds).} On an interval starting at \(v\)
with \(L(v)\le W\), \[
 \int_v^u l\le C+ C H W(u-v)/k.                                  \tag{O.15}
\]

\textbf{Proof.} Use the mass identity. On each already active line
integrate \(d_i=l-
(\log b_i)'/2+f_i\) until hit and
\(d_i=l/g+\theta b_i-(\log p_i)'/(2g)+f_i^p/g\) after hit. The endpoint
log costs on the respective intervals are bounded by the floors.
Inactive-at-start lines cost at most \(C H W(u-v)\) in the mass balance.
With \(D_I=1/2+\sum_{i\in I_v}1/h_i\), this gives on every later
subinterval \([z,u]\) with the original set \[
 \int_z^u D_I l\le Ck+CHW(u-z)-\int_z^u M, \tag{O.15a}
\] dropping \(-\theta\int\sum_{i\in I_v,\ \sigma_i\le t} b_i\). If
\(HW\) is sufficiently small compared with \(k\), \(1/D_I\) is
nondecreasing and \(O(1/k)\). Multiply the full interval estimate by
\(1/D_I(v)\) and integrate the suffix estimates against \(d(1/D_I)\).
This gives (O.15), also on later subintervals. Otherwise use bounded
\(l\). By (O.5), old learned moments then stay \(\le C b_i(v)\) for
duration \(k/(HW)\). Other lines number \(\le CHW\) and \(M\) grows by
at most a constant factor. In particular \[
 L(u)\le C H W\quad(0\le u-v\le k/(H W)).
 \tag{O.16}
\]

\(\square\)

\subsection{Individual clocks and deadlines}

\textbf{Lemma A7 (lift and assignment).} For every nonexceptional label,
whether retained or not, lift its direction using \[
 Z^2=\sum_{i\le k} b_i y_i^2+M y_o^2,\quad
 u_i=\sqrt{b_i} y_i/Z,\quad |u_o|=\sqrt M y_o/Z . \tag{O.16a}
\] Here \(u_o\) denotes the complementary block. Use \(Z(0)=|z(0)|\) in
reset coordinates. Then \(|y_i(0)|=(1+o(H^{-20}))|q_i|\),
\(y_o(0)=1+o(H^{-20})\). Use continuous \(Z\) at cuts, rescaling the
moduli by the square root of the incoming to outgoing moment ratio. The
complementary estimate uses
\(\sum_{j>k}q_j^2/(d-k)=1+O(d^{-1/4}+k(\log d)^3/d)\). Choose
\(Z'/Z=l+\sum_{\rm all}U_j(B_j^{\rm ang}+\delta_j^{\rm ang})\), where
\(\delta_j^{\rm ang}\) is the negative divided ambient derivative of the
omitted field difference (true minus represented), of size
\(O(k^{-200})\) by the equator estimate following (O.12). Then \[
 (\log|y_i|)'=(a_i-p_i)G(u_i)+\epsilon_i,\qquad
 (\log y_o)'=\epsilon_o,\qquad
 (\log(|z|/Z))'=\mathcal C(u)+O(k^{-200}).                                \tag{O.17}
\]

\textbf{Proof.} Subtract (O.2) from the lifted angular equation in
(O.F7), and subtract the chosen log rate of \(Z\) from the radial rate.
The errors are \(\epsilon_i=-V_i/u_i-f_i+O(k^{-200})\) and the analogous
average \(\epsilon_o\) on the complement with weights \(U_j/|u_o|^2\),
so by (O.12) to (O.14) each has absolute integral \(O(H^{-10})\). All
formulas for zero coordinates use the multiplicative solution.
Consequently \[
 |y_i(t)|\ge k^{-C}|y_i(v)|\ (t\ge v),\quad
 y_o=1+O(H^{-10}),\qquad Z^2\gtrsim M\ge k^{-C}.                    \tag{O.18}
\] Use (O.9) for the first bound. The loss factor is only
\(1+O(H^{-10})\) on waiting intervals. On each learned interval the
upper factor is also polynomial by (O.9). In particular \(y_i\) stays
polynomial before activation. Indeed until \(b_i\ge k^{-C_{\rm pre}}\)
with \(C_{\rm pre}\) sufficiently large, the cubic upper bound
\((\log|y_i|)'\le C b_i y_i^2/M+|\epsilon_i|\) keeps it below twice its
initial modulus by integration, since \(T\le k\) and \(q_i^2\) is
polynomial. From first crossing to activation takes only \(O(H)\) by
(O.4). These facts do not require a projection test for this label.

At each grid time assign an unassigned nonexceptional tail on an active
line \(i\) if \[
 |y_i|\ge e^J,\qquad |y_i|\ge e^J\max(1,\max_{j\ne i}|y_j|).
 \tag{O.19}
\] Use the teacher indices in the maximum. Test all assignments on
incoming values, then rescale the lift at the cut. Such an assignment
stays within chord \(e^{-.8J}\). Indeed the dominant coordinate loses at
most a polynomial factor, and every initially smaller ratio stays below
\(e^{-.9J}\) by a first-contact argument. While below this level its
teacher square is at most \(k^C e^{-1.8J}\) by the active floor, so its
lifted modulus grows by at most \(1+o(1)\) by (O.17). The complement
satisfies (O.18). This proves the chord improvement. These inequalities
remain valid for assignments on learned lines. \(\square\)

\textbf{Lemma A8 (deadline).} Fix a small \(\xi>0\). Define \[
 \mathcal T_i(v)=\int_{\text{active waiting up to }v}
                       (a_i-p_i)b_i/L . \tag{O.19a}
\] For each integer \(H^5\le j\le k\) and any line still waiting up to
\(t\ge v\), we have \[
 \mathcal T_i(v)>(1+\xi)3/(2j)
 \quad\Longrightarrow\quad
 4\beta a_i(t-v)\le j+O_\xi(H^4).                                 \tag{O.20}
\]

\textbf{Proof.} Use incoming values at a hit. Consider labels with
\(s_i\in[j,j+1]\), all other scores \(\le10H\), nonexceptional, and
transverse weighted sum \(M+\sum_{h\ne i} b_h q_h^2=(1\pm\epsilon)L\)
throughout the prefix. Their probability is \(\ge e^{-j-O(H)}\) with
\(\epsilon\) arbitrarily small fixed. Indeed the moments on this
continuum path are deterministic. For \(0\le b_h\le C\) and small fixed
signed \(\tau\), \[
 \log\mathbb E\exp\{\tau\sum_{h\ne i} b_h(q_h^2-1)\}
 \le C\tau^2\sum_{h\ne i} b_h^2\le C'\tau^2 L \tag{O.20a}
\] by expanding \(-\tau b_h-\tfrac12\log(1-2\tau b_h)\). Thus the
failure probability at half tolerance is \(\le2e^{-c_\epsilon L}\),
since the omitted mean is bounded. Use both sides of \(O(1+k^7)\) grid
points and interpolate positive sums by \(e^{O(\Delta)}\). Conditional
on the bin the other score restrictions fail with probability at most
\(Ck e^{-10H}\). The designated square is at most
\(2(k+1)=o((\log d)^3)\) and the squared norm tolerance is \(d^{3/4}\),
so the exceptional set also has conditional probability \(o(1)\).
Integrate the score density \(e^{-s_i}/\sqrt{\pi s_i}\) to get the
claimed probability.

The transverse lift sum \(Z_{-i}^2=Z^2-b_i y_i^2\) is
\((1\pm 2\epsilon)L\). In fact as long as it exceeds \(L/2\), the
integrated nonlinear log changes on each transverse coordinate are
\(O(H\int b_h/L)=o(1)\) by testing twice the initial modulus and using
(O.3),(O.5),(O.6). This closes the lower test. For the designated
coordinate put \(U_i=u_i^2\). Directly from (O.17), \[
 (3/y_i^2)'=-(a_i-p_i){b_i\over Z^2}{6G(u_i)\over U_i}
                          -2\epsilon_i(3/y_i^2).                 \tag{O.21}
\] The formula follows by differentiating \(3/y_i^2\) and using
\(U_i=b_i y_i^2/Z^2\). The linear integrating factor including jumps
differs from one by \(O(H^{-10})\). By (O.F5), \(6G/U_i\ge1\) and equals
\(1+O(U_i)\). Start at activation if already at or above the small fixed
square \(\rho\). Otherwise up to the first subsequent crossing,
\(Z^2\le (1+2\epsilon)L/(1-\rho)\), so after removing the linear term
the decrement is at least \((1-o(1))(1-\rho)/(1+2\epsilon)\) times the
clock increment. Choose this coefficient above \(1/(1+\xi)\). During
inactivity the adjusted reciprocal can only decrease from its initial
value at most \((1+o(1))3/(2j)\). Thus crossing is forced by \(v\).

At that crossing let \(W=L\). Then \(y_i^2\ge c_\rho W\) and
subsequently \(Z_{-i}^2\le C H^4 W\) for the next \(C_\rho H^4\) units
if \(W\ge k/H^4\), by the global bound. If \(W<k/H^4\) use instead
\(C H W\) for the next \(C_\rho H^2\) units by (O.16). Until \(y_i^2\)
exceeds a sufficiently large constant times the respective upper bound,
(O.21) has decrement at least a constant divided by that upper bound by
the active floor. Thus it exceeds this level in \(O_\rho(H^4)\) or
\(O_\rho(H)\) respectively, with constants chosen to leave another
\(C J\) units in the same interval. It then has \(U_i\ge1/2\) and grows
in modulus at a fixed positive log speed up to the integrable error, so
(O.19) holds at a grid time in this extra duration. There can be no
earlier assignment elsewhere since transverse moduli remain small. These
labels were tails from the start.

Their mass per label at assignment while waiting is at least
\(e^{-C(J+H)}\). At the preceding eligible grid point the assignment
test must have failed, and transverse moduli are \(O(\sqrt H)\). For a
recent activation use the polynomial preactivation bound instead.
Bounded speeds and log jumps therefore give \(\log|y_i|\le C(J+H)\) up
to assignment, so \(\int U_i\le C(J+H)\) by (O.17) and
\(G(u_i)\ge U_i/6\). By (O.F9), \(u\cdot\nabla V-2V\ge2V\ge0\). Hence
\(\mathcal C(u)\ge-C\sum_i U_i^2\) by (O.F5) and (O.F7). The transverse
fourth powers integrate to \(O(H^2 H^{-23})\) by (O.14). Use
\(|z(0)|/Z(0)=1\), continuity of \(Z\), (O.17) and (O.18) for the
asserted mass lower bound. After assignment the squared mass gains
\(4\beta a_i\) per unit in logarithm up to integrated \(O(1)\) on active
waiting intervals. Subtract the \(b_i\) log equation from the rate of
this individual assigned row. The difference of log squared rates is
\(2(d_i-Z_i)-4V(e_i)-2f_i+O(k^{-200})
=4\beta(a_i-p_i)-4V(e_i)-2f_i+O(k^{-200})\) by chord accuracy. Use the
active waiting floor, \(\int p_i\le C\) before hit, (O.12) and (O.3).
The endpoint log change of \(b_i\) is bounded, the jumps cost \(o(1)\)
and \(\int V(e_i)\le C\int b_i/L+o(1)\). Thus the bin supplies at least
\(\exp(-j+4\beta a_i(t-v)-O_\xi(H^4+J+H))\) when the travel time is
available. Comparing with \(S\le Ck\) gives (O.20). If the time is
unavailable the delay alone suffices.

Taking \(j=\lceil H^{30}\rceil\) gives (O.3) strictly. The inactive part
costs \(O(H^{-98})\), the active part up to clock \(3/j\) costs
\(O(1/j)\), and the rest costs \(O(j/H^{98})\) by (O.20). Taking
\(j=\lceil\sqrt k\rceil\) forces every active waiting line to hit within
\(C\sqrt k\) after activation by \(L\le Ck\). Thus all hit by \(T\) for
\(C_T\) large independently of \(P\).

A further consequence used for exceptional projections is the following.
At any time with \(L\le W\), all lines \textbf{then active} hit within
\(o(W)\) if \(W\ge H^{98}\), in the sense that their remaining waiting
durations on the available interval have this bound. For \(W\ge k^{.6}\)
use the global \(\sqrt k\) bound. Otherwise use (O.16) with
\(j=\lceil\sqrt{H W}\rceil\) and the lower clock speed \(c/(HW)\), then
(O.20). The total duration \(O(\sqrt{HW}+H^4)\) fits inside \(k/(HW)\)
since \(H^{3/2} W^{3/2}=o(k)\). These statements hold also for \(W\) a
fixed multiple of the indicated scale. \(\square\)

\subsection{Mass of the tails}

\textbf{Lemma A9 (mass at assignment or truncation).} The total mass
ever entering assignments, plus unassigned mass at the endpoint, is
\(o(e^{-10J})\). This holds with the incoming values also for proposed
grid events. Charge each label once, at assignment or the endpoint,
whichever comes first.

\textbf{Proof.} First the true potential is bounded on these prefixes by
(O.F7), (O.4),(O.12) and the discrepancy bound, so all squared masses
are \(\le Ck e^{C T}\). The exceptional initial labels cost negligibly
even at their separate charge times, since \(T=O_{C_0}(\log d)\) and the
probability costs \(\exp(-c(\log d)^3)\). For other labels put
\(\mathcal I=\{i:s_i\ge s\}\),
\(N_q=\sum_{\mathcal I}\lfloor s_i\rfloor\). Choose small fixed
\(\epsilon>0\) and large \(R_0\). Declare a bad level \(v\) at an
integer \(v\ge\lceil s/2\rceil\) if somewhere \(L\ge R_0 v\) and \[
     |M+\sum b_i q_i^2-L|>\epsilon L . \tag{O.20b}
\] Let \(w\) be the maximum of \(\lceil s/2\rceil,N_q\) and one plus the
largest bad level (ignore a missing level). For any fixed small
\(\zeta>0\), the original probability of tail membership at each value
\(w\) is at most \(e^{-(1-\zeta)w}\) for large \(k\). Indeed
\(\mathbb E e^{(1-\zeta/4)N_q}\le
(1+C_\zeta e^{-\zeta s/4})^k\) by direct integration. Bad-level
probabilities are \(\le k^C e^{-c_\epsilon R_0 v}\) by the Gaussian
bound (O.20a) with all teachers included, using a half tolerance and
half threshold on the time grid. Multiplicative changes between grid
points are \(1+O(\Delta)\), with both sides of cuts included. Increase
\(R_0\) accordingly. Above the artificial floor take the union of
\(N_q\ge w\) and a bad level at \(w-1\). A tail from (O.1) without a
high score fails even at level \(\lceil s\rceil\) since \(L\ge H^{98}\)
and \(\sum_{j>k}q_j^2/(d-k)=1+o(1)\) on nonexceptional labels. For the
teacher-only cut the extra probability is at most \(k^C e^{-c H^{40}}\)
by the same generating function with weights divided by their maximum,
sufficient at the artificial floor. This proves the stated estimate also
there. The same calculation for each proposed cut bounds its mass by
\(Ck e^{-c H^{40}/2}\) and each relative moment loss by
\(C e^{-c H^{40}/2}\) using the incoming coordinate comparison and
Gaussian fourth moments. Indeed the relative loss on coordinate \(j\) is
bounded by
\(C\mathbb E[q_j^2{\bf1}_{\rm fail}]\le C\sqrt{3\Pr(\rm fail)}\). Sum
with the moment weights for the mass and use \(-\log(1-x)\le2x\) for
small losses. Summing over the grid improves the deletion tests without
a factor \(d\).

It suffices to bound the log squared-mass gain by \((1-\kappa_A)w\) for
some fixed \(\kappa_A>0\) before choosing \(\zeta<\kappa_A/2\). For
\(w\ge C' T\) this follows by the global potential bound with large
\(C'\). Thus assume \(w<C'T=o(k)\). Put \(W_q=R_0 H^2 w\). The factor
\(H^2\) allows an \(O(H)\) integral of pole excess in the projection
estimate below. Call the interval before the first \(L\le W_q\) regular
and the rest the final interval, allowing either to be empty. Use both
sides at jumps. On the regular part the raw weighted sum is within
\(\epsilon L\), and every score is \(\le 2w\) since \(s\le2w\). For
\(i\in\mathcal I\) we have the sharper \(s_i\le w+1\) by the definition
of \(N_q\). Define the cutoff as the first \(\max_i|y_i|\ge e^J\).
Before it, including its incoming endpoint, \(Z\le k^C e^J\). After it
at least one coordinate active at cutoff has \(|y_i|\ge k^{-C}e^J\) by
(O.18) and the preactivation bound. Every coordinate polynomially
bounded at cutoff stays negligible in direction square (\(\le e^{-J}\)),
by the same first-contact argument as for (O.19), comparing with this
coordinate. This applies in particular to all inactive lines then, and
to the complement. More precisely the witness gives
\(Z^2\ge k^{-C}e^{2J}\). Under a twice-cutoff-modulus test a
polynomially bounded competitor has square at most \(k^Ce^{-2J}\). Its
nonlinear log increase is negligible through \(2T\), closing the test.
Starting below \(e^{J/2}\) gives instead square at most
\(k^Ce^{-J}\le e^{-.8J}\). While a row is retained, \(U_i\le Cs b_i/L\),
so (O.17) limits its log modulus increase to \(O(sH^{-25}+H^{-10})\).
Hence a retained row cannot reach cutoff.

\textbf{Before cutoff.} At every endpoint \(v\) up to cutoff or earlier
charge, we claim \[
 \left(\log\frac{|z(v)|^2}{|z(0)|^2}\right)_+=o(w). \tag{O.21a}
\] Indeed \(2\log(Z(v)/Z(0))\le C(J+H)=o(w)\), including a possible
crossing jump. In (O.17) the positive part of \(\mathcal C(u)\) is
bounded by \[
 C\max_i(p_i-a_i)_++C\sum_{\rm all} U_i b_i/L+O(k^{-200}) \tag{O.21b}
\] since \(2J_4(v)-vJ_4'(v)\le0\). The first term integrates to
\(O(H)\). On the regular part \(Z^2\ge(1-2\epsilon)L\). Indeed on a
lower excursion with \(|y_i|\le |y_i(0)|\) the relative loss in modulus
is \(O(H^{-10}+H(w+1)/L_{\min})\) where \(L_{\min}\) is the running
regular minimum. Use (O.17), (O.9) for the pole excess, and
\(U_i\le C(w+1)/L_{\min}\) under the test \(Z^2\ge L/2\). This improves
that test for sufficiently large \(R_0\) and gives the stated precision
by the raw sum. For \(i\notin\mathcal I\), (O.17) and
\(\int b_i/L\le2H^{-25}\) then give \(|y_i|\le2|q_i|\) by the cubic
estimate. Their part of the second term integrates to \(o(1)\) by
(O.14). The complement is negligible. Each counted coordinate while
waiting costs \(O(J+H)\) even without the factor \(b_i/L\), since (O.17)
bounds \(\int U_i\) until cutoff by the log increase plus errors. Once
learned use \(\int b_i/L\le 2H^{-25}\). Since
\(|\mathcal I|\le w/(s-1)\) these costs total \(o(w)\).

If the final interval occurs, \(w\ge c H^{96}\). The previously learned
lines cost at most \(CH/H^{98}\) there by the maximum version of (O.5).
The others number \(O(H W_q)\) by (O.6) and the waiting floor, so even
summing \(\int b_i/L\) for each gives \(o(w)\). This proves the claim
without any lower projection bound on the final interval.

\textbf{After cutoff.} For the fixed set active at cutoff, (O.9) and
(O.F7) bound the log gain on any subsequent interval by \[
 CH+4\int\sum_{i\ {\rm active\ at\ cutoff}}
                        (a_i-p_i)_+ J_4(u_i).                    \tag{O.22}
\] Here we integrated \(-4\mathcal H\), discarding \(-4V\) and
favourable quadratic terms. The fixed set remains active at every later
left endpoint. All other squares are negligible. On the final interval
after cutoff use the short duration result following (O.20) starting at
the small crossing if cutoff preceded it. If cutoff comes later, we
include lines activated since that crossing. In this case apply (O.16)
and the global bound as follows. In fact \(L\le C H W_q\) \textbf{ever
after} this crossing. To see this put \(W=W_q\), fix the set already
active at crossing and suppose \(HW\le c k\) for sufficiently small
fixed \(c\) (otherwise the bound follows from \(S\le Ck\)). The proof of
(O.15) gives the same upper bound on every later subinterval with this
fixed set. Where \(M\ge C_{\rm high} HW\) throughout a subinterval it
gives \(\int l\le C\) by keeping the negative \(-\int M\) in the
weighted estimate, with \(C_{\rm high}\) large, again on suffixes. Thus
\(M\le C HW\) by upward excursions using (O.2). For the old learned
moments after the first \(k/(HW)\) units, apply (O.5) over the last
\(k/(HW)\) units. All suffix integrals of \(l\) are bounded above there,
so \(\mathfrak r(u)\gtrsim \mathfrak r(\text{end})\) and each such
moment is \(O(HW/k)\). The earlier part is (O.16) and the remaining
lines number \(O(HW)\). This proves the assertion.

Hence in either order start at the later time with \(W'=C H W_q\). For
\(W'\ge k^{.6}\) use \(O(\sqrt k)=o(w)\) since \(w\gtrsim k^{.6}/H^3\).
Otherwise use \(O(\sqrt{H W'}+H^4)=o(w)\). In both orders, after
\(o(w)\) additional time all relevant lines have hit if time is
available. Pay bounded rates until then and subsequently use
\((a_i-p_i)_+\le b_i+(d_i)_-\), (O.5) for the learned maximum and (O.9)
in (O.22). Thus the final interval costs \(o(w)\).

It remains to charge the regular part after cutoff. Only \(\mathcal I\)
need be counted by the small-score bound at cutoff. Learned intervals
cost \(O(H)\) per counted index by (O.9). For a waiting index count from
first \(U_i\ge\rho_A\) or \(|y_i|\ge e^{J/2}\) (whichever first), with
\(\rho_A\) a sufficiently small fixed constant. Below this modulus at
cutoff its future square is negligible by comparison with the cutoff
coordinate, using (O.18) and the cubic upper bound as before (with bound
\(e^{-.8J}\) on the square). Only activations up to and including cutoff
are needed.

Such a first threshold on the regular part while waiting, at time
\(z_{\rm th}\), satisfies \[
                 \mathcal T_i(z_{\rm th})\ge(1-\xi)3/(2s_i).                       \tag{O.23}
\] Integrate (O.21) with its factor to that contact, denoted by
\(z_{\rm th}\). Up to it \(6G/U_i\le1+C\rho_A\) and
\(Z^2\ge(1-2\epsilon)L\). The total adjusted decrement is at most \[
 \frac{(1+o(1))(1+C\rho_A)}{1-2\epsilon}
 \left(\mathcal T_i(z_{\rm th})+\frac{C}{R_0H^2w}\right) . \tag{O.23a}
\] Use the preactivation integral for the second summand. The initial
reciprocal is \((1+o(1))3/(2s_i)\) and the terminal value at most
\(C/(\rho_A R_0 H^2w)+3e^{-J}\) by the threshold and bounded \(b_i\).
Jumps are included in the factor. These errors fit (O.23) for small
\(\rho_A,\epsilon\) and then large \(R_0\) since \(s_i\le w+1\). In
particular the line is already active. Using
\(j=\lceil(1+4\xi)s_i\rceil\) in (O.20) (take \(\xi\) small) shows the
waiting duration from threshold costs at most \((1+4\xi)s_i+O_\xi(H^4)\)
at rate \(4\beta a_i\). Indeed \(s_i\ge s\), \(w=o(k)\) and
\((1-\xi)(1+4\xi)>1+\xi\) for \(0<\xi<1/2\).

We justify a strict saving on this rate even when several large
coordinates compete. Fix small \(\gamma_A>0\). While
\(U_i\le1-\gamma_A\), (O.F5) saves the factor \((1-\gamma_A)^2\). From
first \(U_i\ge1-\gamma_A\) at or after cutoff until hit, assignment or
truncation, the integral of \(U_i\) is \(O(J+H)\). Here it suffices to
consider the still waiting line \(i\), active at cutoff, and other lines
active at cutoff. At first such cap all other moduli of lines active at
cutoff and still waiting, divided by \(|y_i|\) are
\(\le C\sqrt{\gamma_A}\) by the active waiting floors. While both wait
these ratios remain \(\le 2C\sqrt{\gamma_A}\). Indeed
\(U_j/U_i\le C'(y_j/y_i)^2\), so under this test (O.17) gives \[
 (\log|y_j/y_i|)'\le(4R b_0 C'C^2\gamma_A-.9/6)U_i+|\epsilon_i|+|\epsilon_j|. \tag{O.23b}
\] Choose \(\gamma_A\) to make the coefficient strictly negative. The
integrated errors and jumps are \(o(1)\), closing the test even through
exits and returns to the cap. This also gives exponential decrease in
\(\int U_i\). If a competitor hits, its further modulus increase is at
most polynomial by (O.9). Competitors already learned at first cap have
at most polynomial initial ratio by the active moment lower bounds, then
the same upper estimate. Inactive at cutoff have negligible direction
square and polynomial modulus at cutoff, remaining within twice that
bound up to the small integrated errors by the cutoff argument. At first
cap \(|y_i|\ge k^{-C}e^J\) by (O.18) applied to the cutoff coordinate
and \(Z^2\ge k^{-C}e^{2J}\). Consequently all ratios, including
\(1/|y_i|\), are at most \(k^C e^{-c\int U_i}\) from first cap, using
(O.17) also for \(i\) itself. As soon as the integral exceeds a
sufficiently large multiple of \(J+H\), (O.19) holds at the next grid
point if still waiting, with slack for the intervening bounded speeds.
This proves the assertion, including a possible final partial grid step.
It implies the claimed cost bound also for \(U_i^2\).

Thus the regular contribution in (O.22) is at most \[
 (1-\gamma_A)^2(1+4\xi)\sum_{\mathcal I}s_i+
                     O_\xi((H^4+J)|\mathcal I|+H). \tag{O.23c}
\] Choose \(\gamma_A\) first and \(\xi\) so the coefficient is strictly
below one. The score sum is at most \(w+|\mathcal I|\) and \(H^4=o(s)\).
Combining all intervals leaves a fixed saving \(\kappa_A>0\). The charge
integral is at most \(Ck\sum_{w\ge s/2} e^{-\kappa_A w/2}\) plus the
negligible exceptional term, as required. \(\square\)

\textbf{Lemma A10 (continuation).} All tests hold through \(2T\) and all
lines hit by \(T\).

\textbf{Proof.} At reset the moment and coordinate estimates, score cost
and Gaussian grid estimates initialize the construction. There are no
active lines. On each tested prefix, (O.4) to (O.14) improve the mass
floor and rate tests, (O.17) to (O.21) improve chords and clocks, and
the charge estimate improves the tail test. All arguments used only
available times, also when a clock deadline is beyond the endpoint. At a
grid time include all proposed assignments at their incoming charge, and
include background labels failing proposed cuts at their incoming mass.
They obey the same trajectory estimates even while retained. Apply
assignments before cuts, testing (O.19) on the incoming values. The new
pole errors are bounded by the improved chords, and the jumps in the
moments and the lift are covered by the improved budgets. The field and
coordinate bounds follow on the outgoing side from (O.12) to (O.14) with
the new moments. No newly cut diffuse row requires immediate assignment
since the background coordinate comparison and (O.17) keep its lift
small (use (O.1), (O.3) and the cubic bound throughout retention).
Between grids the estimates extend by continuity, or by the uniform
bounds on the closure of the retained label set for suprema. There are
finitely many grid times. This closes all tests through \(2T\) and
proves all hits by \(T\). \(\square\)

\subsection{Evolution after all hits}

\textbf{Lemma A11 (deterministic endpoint).} There is a deterministic
time \(t_e\le2T+k^{100}\) from reset with normalized residual norm
\(O(H k^{-99})\).

\textbf{Proof.} Choose a deterministic grid time \(t_f\in[T,2T]\) at
which \(\max b_i\le C H/T\). This exists by (O.5) for the set learned by
\(T\) and bounded log speeds and jumps. There \[
                     B/\max b_i\ge H^{70}.                       \tag{O.24}
\] Average on the inner half and move to the next grid point, using
downward jumps. If \(B\ge L/2\), (O.6) gives ratio at least \(ck/H^2\).
Otherwise \(M\ge1\) and (O.5) from hit gives
\(b_i\ge c k^{-\theta}/(1+2T)\), so the ratio is at least
\(ck^{1-\theta}/H\). The incoming to outgoing moment factors are
uniformly \(1+o(1)\). Thus the teacher-only cut at this grid point gives
\(\sum b_i q_i^2\ge .79 B\) on all survivors. Freeze membership just
after this grid point. Continue the true continuum for \(k^{100}\) more
units.

Continue using (O.2) with the same field interpretation. Test unassigned
mass and assigned chords at \(e^{-J/3}\) and the rate errors of (O.2)
and the background at supremum and integral \(H^{-5}\) now taking the
\textbf{common maximum}. These tests concern the extension only. We
detail why the earlier moment estimates used on this longer horizon
remain valid. The \(Q\) argument proving (O.4) works from reset through
this horizon since the additional error cost is \(o(k)\) and there are
no further jumps. The excursion proofs give the same floors on
\(X_i,p_i\), and (O.5) continues, since \(k^{100} c_o=o(1)\) uniformly.
The running-minimum proof below (O.8), using horizon \(2T+k^{100}\) in
place of \(2T\), gives \(M\ge k^{-C}\) and \(b_i\ge k^{-C}\) (the
\(O(H)\) constant increases). In detail, use the last crossing of
\(k/(1+2T+k^{100})\), and
\(b_i(t)\ge c(M(t)/(Ck))^\theta/(1+2T+k^{100})\) from hit. The remaining
estimates through (O.11) and the subsequent truncated-log argument in
Lemma A5 require only these polynomial bounds, the floors and the
separate error integrals. Thus \(\int |l|\le CH\), and the learned
maximum bound from (O.5) gives \(\int\max b_i\le CH\) on the extension.
For signed deviations use (O.10) with all \(h_i=g\), common forcing
bounded by \(C(\max b_i+\max|f|)\) and damping at least \(c\). Here and
below \(\max|f|\) includes the pole errors. Thus
\((|d_i|)'\le-c|d_i|+C(|l|+\max b_i+\max|f|)\). Use the same exponential
majorant for every line, take the maximum and then integrate to obtain
\[
 \int_{t_f}^{t_f+k^{100}}
   (|l|+\max |d_i|+\max b_i+\max|a_i-p_i|+M/k)\le CH,              \tag{O.25}
\] using \(M=-l/2-\sum d_i\). The same integrand on the extension is
bounded pointwise by a constant.

The coordinate comparison with Gaussian squares persists by log
subtraction. Set \(\mathfrak r=(M/M(t_f))^\theta\),
\(u_{\rm int}=\int_{t_f}^t \mathfrak r\), \(b_{\max}=\max b_i(t_f)\).
Formula (O.5) bounds each teacher numerator on a survivor by
\(C s \mathfrak r b_{\max}/(1+b_{\max}u_{\rm int})\) and the sum below
by \(c \mathfrak r B(t_f)/(1+b_{\max}u_{\rm int})\). Complement
numerators are negligible by the polynomial floors and the initial cuts.
Thus every background square is \(\le C H^{-65}\). (O.F9) now bounds
each paired error by \(C H^{-65} b_i+k^{-200}\) (also off span). The
bounds in (O.F5) applied to (O.F7) bound the own and common higher
teacher terms by \(C H^{-65}\max|a_i-p_i|\). The pole and omission
discrepancies cost \(O(k e^{-J/3})\). By (O.25) this strictly improves
both rate tests, including their initial values. In detail the
integrated common bound is at most
\(CH^{-64}+Ck^{100}(k^{-200}+k e^{-J/3})=o(H^{-5})\).

The potential and its spherical derivatives through order two are
bounded globally by \[
 C(|l|+\max |d_i|+\max|a_i-p_i|+\max b_i+c_o+k e^{-J/3}).          \tag{O.26}
\] For an integrated student kernel above the constant, with covariance
norm \(N_{\rm cov}\), values and first derivatives are
\(O(N_{\rm cov})\) by \(|\arcsin v|\le(\pi/2)|v|\) for inner product
\(v\) and covariance Cauchy-Schwarz. In (O.F5a) on a unit tangent, use
twice the squared tangent component of the source for \(|v|\le1/2\), and
one otherwise for the quotient, the latter set having mass
\(\le4N_{\rm cov}\). The same argument applies to the absolute signed
pole differences. This proves (O.26). The axes are stationary in angle
by reflection, so the assigned chords grow by at most \(k^C\) by (O.25)
to (O.26) and the mean value bound in spherical distance. Unassigned
mass grows by at most \(k^C\) as well. This closes the tests, proving
(O.25).

There is a deterministic time \(t_e\) on the extension with the
integrand of (O.25) at most \(C H/k^{100}\). The normalized residual
norm there is \(O(H k^{-99})\) by summing absolute pole discrepancies,
\(L\), unassigned mass and chord errors, since the features have bounded
norm and are Lipschitz. \(\square\)

\subsection{Sampling the deterministic endpoint}

\textbf{Lemma A12 (width).} There exists \(C_6\) depending only on the
data bounds such that for \(D\ge C_6(\log d+\sqrt k)\) the normalized
actual residual at the same time is \(O(Hk^{-99})\) with probability
\(1-o(1)\).

\textbf{Proof.} Through the chosen endpoint the integral of a global
bound for the absolute potential, spherical gradient and Hessian of the
true continuum is at most \[
                     C_3(\log d+\sqrt k).                        \tag{O.27}
\] Before reset use Lemma A1 with \(|S-A|+N_{\rm full}+R\) and the
covariance argument of (O.26), during learning use (O.4) and the same
covariance argument for the Hessian, with (O.12) for the lower
derivatives, and on the extension use (O.25) to (O.26). \(C_3\) is
independent of the upper constant in \(k=O((\log d)^2)\). For a fixed
field the Hessian of \(r_z\mathcal H(\widehat z)\) in radial and tangent
coordinates is \[
 \begin{pmatrix}2\mathcal H&(\nabla_s\mathcal H)^T\\
 \nabla_s\mathcal H&2\mathcal H I+\nabla_s^2\mathcal H\end{pmatrix} . \tag{O.27a}
\] Differentiate \(|z|(2\mathcal H u+\nabla_s\mathcal H)\). Thus an
absolute curvature bound \(G_{\rm row}\) has the same integral estimate,
splitting segments at zero where the row gradient is continuous.

Here are details on sampling to specify the exponent. Write
\(U=\log d+\sqrt k\), and use time from initialization. Sample
independent continuum rows divided by \(\sqrt m\) and multiplied by
independent \(\sqrt{\chi_d^2/d}\), writing \(Y\) for this array. This
coupling gives the exact Gaussian initialization of the actual
normalized array \(Z_{\rm act}\), since the prescribed-field motion is
homogeneous. If \(e\) is the normalized sampled output error against the
continuum, variance in Gaussian \(L^2\) gives \[
 {\mathbb E}(e(1+t_e)+\int_0^{1+t_e} e)
      \le e^{C U}/\sqrt m . \tag{O.27a.i}
\] Indeed all unsampled squared lengths are bounded by \(e^{CU}\) by
(O.27) and (O.F4), the chi-square multiplier has second moment at most
three in mass, and the time factor is polynomial in \(k\) and
\(\log d\). By Markov and the mean of the multipliers, with probability
tending to one the bracket is at most \(e^{C_4 U}/\sqrt m\) and
\(\sup\|Y\|_F\le e^{C_4 U}\) with \(C_4\) enlarged. Indeed at time \(t\)
the expected squared norm error is at most \(e^{CU}/m\) by independence
and \(\mathbb E(\chi_d^2/d)^2=1+2/d\). Integrate the square root and use
Markov with extra factor \(e^U\). For the array norm use
\(\sup\|Y\|_F^2\le e^{CU}\) times the average of the mass multipliers.
This needs one time integral and the deterministic endpoint.

Write \(\Phi_\Sigma\) for the sum of row outputs. Its derivative has
norm at most \(C\|Z_{\rm act}\|_F\), and its remainder at displacement
of Frobenius length \(x_{\rm err}\) is at most \[
 C(\|Z_{\rm act}\|_F^{1/2} x_{\rm err}^{3/2}+x_{\rm err}^2). \tag{O.27b}
\] Indeed the derivative of a single feature changes by
\(O(\sqrt{|z||h|}+|h|)\) over displacement \(h\). For \(|h|\ge|z|/2\)
use the size bound. Otherwise the change of sign in the Gaussian
derivative occupies planar wedges of probability angle divided by
\(\pi\), independent of planar radius and orthogonal coordinates. Thus
the squared \(L^2\) cost on these wedges for any unit linear form is
\(O(|h|/|z|)\). The other factors vary by \(O(|h|)\) after multiplying
by length. Integrate and sum by Hölder\textquotesingle s inequality.

For \(x_{\rm err}=\|Z_{\rm act}-Y\|_F\) stop at \(e^{-(2C_4+2)U}\). The
differential of the normalized output has norm at most \(C(\|Y\|_F+1)\)
there. Split the gradient difference into test variation in the
continuum field and the remaining residual difference at the actual
array. Put \(\Delta Z=Z_{\rm act}-Y\),
\(n_{\rm diff}=\|D\Phi_\Sigma(Z_{\rm act})\Delta Z\|_2\). In
\((x_{\rm err}^2)'/2\) the fixed field costs at most
\(G_{\rm row}x_{\rm err}^2\). The remaining term is minus the pairing of
this differential with actual output minus continuum output. Linearize
at the actual array and insert the sampled error. By (O.27b) the term is
at most \[
 -n_{\rm diff}^2+C n_{\rm diff}((1+\|Y\|_F)^{1/2} x_{\rm err}^{3/2}+x_{\rm err}^2+e). \tag{O.27c}
\] Complete the square only on the nonlinear terms, keeping
\(n_{\rm diff}e\le C(1+\|Y\|_F)x_{\rm err}e\). Divide using
\(\sqrt{x_{\rm err}^2+\varepsilon^2}\) and let
\(\varepsilon\downarrow0\). This gives in the integrated sense \[
 x_{\rm err}'\le C[G_{\rm row}+(1+\|Y\|_F)x_{\rm err}+x_{\rm err}^2]x_{\rm err}+C(1+\|Y\|_F)e . \tag{O.27d}
\] On the stop the added coefficient integrates to at most
\(C(1+t_e)e^{-(C_4+2)U}=o(1)\). Since \(x_{\rm err}(0)=0\),
Gronwall\textquotesingle s inequality gives
\(\sup x_{\rm err}\le e^{C_5U-D/2}\) by (O.27), with \(C_5\ge C_4\)
independent of \(C_0\). Take \(C_6>2(C_5+2C_4+6)\). Under the stated
condition the stop improves and the endpoint output error is
\(o(k^{-100})\) by the derivative and sampling bounds. \(\square\)

Choose \(0<\eta_{\rm low}<1\) with \(C_6\sqrt{\eta_{\rm low}}\le1/2\).
For \(P\ge2C_6\) and \(k\le\eta_{\rm low}D^2\) one has \(D\ge C_6 U\).
For each fixed \(P\) we may use \(C_0=(P+1)^2\). Increasing \(P\) will
leave \(C_6\) and \(\eta_{\rm low}\) unchanged.

\subsection{Fixed-factor extension and moment estimates}

\textbf{Proposition B1.} For any fixed \(0<\eta_{\rm low}<1\), the
normalized actual absolute residual is \(O(k^{-99})\) by time
\(C_b\log d+k^2+k^{100}\) with probability \(1-o(1)\) if \[
 \eta_{\rm low}D^2\le k<D^{2.99}. \tag{O.B1}
\] Here \(P\) is sufficiently large depending only on the data bounds
and \(\eta_{\rm low}\).

We prove the proposition in Sections 9 to 17. This is the comparison of
Appendix J Lemmas 3 to 19, with the estimates below for the whole
interval (O.B1). We give the argument in full. Throughout,
\(H\asymp\log D\), \(D/k\le1/(\eta_{\rm low} D)\), \(k/D\to\infty\) and
\(d\) dominates every fixed power of \(k\). Constants in error bounds
may depend on \(\eta_{\rm low}\). Constants used to choose \(P\) are
independent of large \(P\).

Here we use the same moments (O.F6) and rates (O.F8) for a new
comparison starting from the original Gaussian initialization. We first
bring all teacher moments close to their targets. Then we transport a
restricted background and represent assigned sampled rows by pole
masses. For this comparison all lines are active from the start of the
waiting period. A passage of an individual row to a large square or
modulus will be called an entry, separately from the hit of a line. As
before, only the comparison changes at a cut or assignment.

\textbf{Lemma B3 (dissipation and the common rate).} In (O.F8) start
with positive background moments, \(p_i=0\) and
\(|l|+\max_i|d_i|+n_o+c_o=o(1)\). Through at most \(2k^{100}\) time let
the errors \(f_i,f_i^p,f_o\) have modulus at most a time envelope
\(\mathcal F\), with \(\sup \mathcal F=o(1)\) and
\(\int \mathcal F\le1\). Allow finitely many pole injections and
background deletions of total mass variation \(o(1)\), with cumulative
absolute log loss \(o(1)\) per background coordinate uniformly. Then \[
\begin{split}
 & |l|+\max X_i\le C,\quad \min X_i\ge c,\quad n_o+c_o=o(1),\\
 &\int l_+\le C,\qquad |\{t:|l|>h\}|\le C_h\quad(h>0),\\
 & b_i\ge c\text{ while waiting},\quad p_i\ge c\text{ after hit},\\
 &p_i(s)\le C e^{-c(t-s)}\quad (s\le t\le\sigma_i,\text{ left at hit}).
\end{split}\tag{O.B10}
\] The constants are independent of the horizon.

\textbf{Proof.} First test \(n_o\le .01\). Put \[
 Q=l^2/2+\sum(d_i^2+\delta(p_i-a_i)^2)+(d-k)c_o^2,\qquad
 W_0=\sum[b_i(l-d_i)^2+p_i(l-Z_i)^2]+kn_o(l-c_o)^2 . \tag{O.B11}
\] The partial derivatives of \(Q\) per coordinate mass are
\(2(d_i-l),2(Z_i-l),2(c_o-l)\) respectively, counting each complementary
copy. Thus \(Q'=-4W_0+O(4\sqrt{W_0 S}\mathcal F)\) with error constant
one, and \(Q'\le-2W_0+2S\mathcal F^2\). A jump of variation \(j\)
changes \(\sqrt Q\) by at most \(Cj\) by the triangle inequality, since
the complementary vector changes by at most \(j/\sqrt{d-k}\) in norm.
Initially \(Q\le C_R k\) and \(|S-A|\le\sqrt{Q/2}\). Stopping at twice
this initial upper bound on \(Q\), the continuous error costs
\(O(k\sup \mathcal F\int \mathcal F)=o(k)\) and total upward jump costs
are \(o(\sqrt k)\). Hence the bound improves and \(Q+\int W_0\le Ck\),
\(S\asymp k\). Now \[
 l'/4=-Sl+\sum (b_i d_i+p_i Z_i)+kn_o c_o+O(S\mathcal F). \tag{O.B12}
\] The forcing sum is \(O(k)\) since
\(\sum(X_i^2+p_i^2+Z_i^2)+(d-k)c_o^2\lesssim k\). Damping and
\(|\Delta l|\le2j\) give \(|l|\le C\). For \(X_i>2R+2\sup|l|+2\) both
component rates are negative. Allowing the total injection for overshoot
gives \(X_i\le C\).

For each fixed \(h>0\) the time with \(l<-h\) is bounded uniformly.
Indeed on this set \(W_0/k\) has a positive lower bound. Otherwise take
a sequence with \(k\to\infty\) and this ratio tending to zero, extract
limits of \(l,n_o\) and a weak limit of the empirical laws of
\((a_i,b_i,p_i)\) on their compact box. Write \((a,b,p)\) for the
limiting variables and \(X_{\rm lim}=b+p\). Then \(n_o\to0\) by the
complementary term and \(\int(X_{\rm lim}-a)=0\) since
\(k^{-1}\sum(X_i-a_i)=-n_o-l/(2k)\). The limiting expectation of the
continuous nonnegative teacher integrand in \(W_0\) is zero. On the
limiting support positive \(b\) requires \(X_{\rm lim}=a+l\) and
positive \(p\) requires \(b+gp=g a+l\). Both positive would give
\(p=a\), \(b=l<0\). Thus \(X_{\rm lim}\le a-\min(1,h/g)\), a
contradiction. The infimum is therefore positive uniformly for large
\(k\). Dividing the bound on \(\int W_0/k\) by it gives the time bound.

When \(X_i\le1/2\) both half log rates are at least
\(l+1/2-\mathcal F\). Thus excursions below \(1/2\) have bounded log
loss by the preceding estimate at \(h=1/4\) and the deletion log budget.
Indeed outside this set the rates are positive, inside they are bounded
below, and a downward jump costs at most its log loss on \(b_i\),
including a jump across the level. This gives \(X_i\ge c\).

Now the same compactness proof at \(l>h\) gives a contradiction since
\(c_o=o(1)\) under the test again forces \(n_o\to0\) along a violating
sequence, \(X_{\rm lim}>0\) and all possibilities have
\(X_{\rm lim}\ge a+h/g\) (in the mixed case \(p=a,b=l\)). This proves
the time estimate in (O.B10).

For \(p_i\le .1\) the log ratio \(p_i/b_i\) when positive grows at rate
at least \(2\delta(.9)-4\mathcal F\), and jumps help. If \(X_i\) has a
very small lower bound this alone need not bound the ratio at first hit.
To see the required pre-hit bounds, use \[
 b_i'/(2b_i)=l+a_i-b_i-p_i+f_i . \tag{O.B13}
\] Below \(.4\) before hit the same excursion proof gives \(b_i\ge c\),
also on the incoming side at hit. The terminal waiting ratio is at most
\(.1/\inf b_i\) on the waiting interval. Integration backwards gives
(O.B10), also when the earlier mass is zero. After hit, on each
excursion of \(p_i\) below \(.1\) its ratio to \(b_i\) starts bounded
below and increases, hence \(p_i\ge c\) by \(X_i\ge c\).

Write \(I=\int l_+\), \(D_i=b_i+gp_i\), \(s_i^*=\delta p_i b_i/D_i\),
\(E_i=d_i-s_i^*\) and fix \(D_*>0\) below the lower bound for \(X_i\).
Adding (O.F8) gives \[
 d_i'/2=X_i l-D_i d_i+\delta p_i b_i+b_i f_i+p_i f_i^p
       =X_i l-D_i E_i+O(X_i\mathcal F). \tag{O.B14}
\] For each small fixed \(h\), \(\int l_+^2\le hI+C_h\). For total
variation including jumps we claim \[
 \operatorname{Var}s_i^*\le C_h+C h I,                              \tag{O.B15}
\] with \(C\) independent of \(h\). Before hit use the backward decay,
\(|b_i'|\le C b_i\), \(|p_i'|\le C p_i\), and the partial derivatives
\(\delta g p_i^2/D_i^2,\delta b_i^2/D_i^2\). Thus the variation density
is at most \(Cp_i\), with bounded integral. Jumps cost \(O(j)\). After
hit subtract \(1/g\) times the pole log equation from the background log
equation to obtain \[
 w_i=b_i p_i^{-1/g}\asymp b_i,\qquad (\log w_i)'=2\theta(l-b_i)+2(f_i-f_i^p/g) .       \tag{O.B16}
\] Jumps decrease \(w_i\). Integrating its equation gives \[
 \int b_i^2+\int b_i l_-\le C+C\int b_i l_+, \tag{O.B17}
\] since \(w_i\asymp b_i\) and \(\int w_i\mathcal F\le C\). Absorbing a
small multiple of \(\int b_i^2\) gives
\(\int b_i(b_i+|l|)\le C(1+\int l_+^2)\). By (O.B14) \[
 ((d_i)_-)'\le-2D_i (d_i)_-+C(l_-+\mathcal F) \tag{O.B18}
\] with positive jumps bounded by deletions. For any fixed \(h_0>0\) a
common upper bound is \(Ch_0+e_{\rm maj}(t)\) where, for the cumulative
deleted mass \(J_-\), \[
 e_{\rm maj}(t)=C e^{-2D_*t}+C\int_{[0,t]} e^{-2D_*(t-s)}
 \left[(\mathcal F+l_-{\bf1}_{l_->h_0})\,ds+dJ_-(s)\right],\qquad \int e_{\rm maj}\le C_{h_0}.
 \tag{O.B19}
\] Choose \(h_0\) with \(2(1+C)h_0<D_*\). Splitting \(l_+\) at this
level too gives \(b_i'/b_i\le D_*+e_{\rm aux}\),
\(e_{\rm aux}=2(e_{\rm maj}+\mathcal F+l_+{\bf1}_{l_+>h_0})\) with
bounded integral. As \(b_i(d_i)_-\) is bounded, \[
 (b_i(d_i)_-)' \le -D_* b_i(d_i)_-+C e_{\rm aux}+Cb_i(l_-+\mathcal F). \tag{O.B20}
\] Positive jumps cost \(Cj\). Thus
\(\int b_i(d_i)_-\le C(1+\int l_+^2)\), and moving \(2b_i(d_i)_+\) to
the left in the signed \(b_i\) equation gives the same bound on
\(\int b_i(d_i)_+\). Since \(a_i-p_i=b_i-d_i\),
\(|p_i'|\le C(|l| +|d_i|+b_i+\mathcal F)\) and
\(|\partial_{p_i}s_i^*|\le Cb_i\), the variation density after hit is at
most \(Cb_i(|l| +|d_i|+b_i+\mathcal F)\). This proves (O.B15) by
splitting \(\int l_+^2\) at the independent level \(h\).

For \(L_E=\sum(E_i)_++l_+/2\) we have \[
 L_E'\le-cL_E+Ck\mathcal F+\sum|(s_i^*)'|,\qquad
 (l_+)'\le-ck l_++C(L_E+kn_o c_o+k\mathcal F). \tag{O.B21}
\] When \(l\le0\) differentiate the positive parts using (O.B14). When
\(l>0\), mass balance gives \(L_E=\sum(E_i)_--kn_o-\sum s_i^*\).
Negative parts have damping \(2D_*\) and favourable common term. The
extra damping on \(kn_o\) absorbs \(2kn_oc_o\) since \(c_o=o(1)\) under
the test. The derivatives of \(s_i^*\) cancel on negative parts and cost
at most one absolute derivative elsewhere.

The scalar bound uses \(b_i d_i+p_i Z_i=D_i E_i\) and
\(\sum D_i E_i\le C L_E\). These inequalities hold almost everywhere,
including level sets at zero. At jumps the costs are \(Cj\). Integrating
in order gives \[
 k^{-1}\int L_E\le C+C k^{-1}\sum_i {\rm Var}(s_i^*),\qquad
 I\le C+C k^{-1}\int L_E+C\int n_oc_o. \tag{O.B22}
\] The last integral is \(O(k^{101}/(d-k))=o(1)\). Hence
\(I\le C_h+C h I\). Choose \(h\) last with \(Ch<1/2\). Now
\(n_o(t)\le n_o(0)e^{2I+2}\) closes the test strictly. \(\square\)

\subsection{Consequences for the clock}

Put \(\lambda(t)=\int_0^t ds/B(s)\),
\(\mathcal R(t)=\exp(2\theta\int_0^t l)\), \(B_g=(\prod b_i)^{1/k}\) and
\(\nu=1+1/(2k)\).

\textbf{Lemma B4 (age and deviations).} Under Lemma B3,
\(b_i(t)\lesssim b_i(s)\) for \(s\le t\) and
\(b_i(t)\lesssim(1+t-s)^{-1}\) for \(\sigma_i\le s\le t\). We have \[
 \begin{aligned}
 &b_i(t),\ n_o(t)/n_o(0),\ \mathcal R(t)\gtrsim (1+t)^{-C},
 \quad n_o+c_o\lesssim(1+t)^{-1},\quad kn_o=o(B),\\
 &\int (|l|+\max_i(d_i)_-)\lesssim 1+H,\quad
 \int\max_i(Z_i)_+\lesssim1,\quad \int_{\sigma_i}^{\rm end}|a_i-p_i|\lesssim 1+H .
 \end{aligned}\tag{O.B23}
\] Integrals after a missing hit are zero. There is a common envelope
\(E_b\) with \[
 |b_i-a_i|\le E_b(t)+C\exp(-c(v-t))\quad(t\le v\le\sigma_i),\qquad
 \int E_b\lesssim1+H,\quad 0\le E_b\le C.                         \tag{O.B24}
\] Also \(\int_{\rm waiting}(d_i)_+\le C\) per line and \[
 \int|\alpha_i-a_i^2{\bf1}_{t<\sigma_i}|\lesssim1+H,\qquad
                       \alpha_i\ge c\text{ while waiting}.         \tag{O.B25}
\]

\textbf{Proof.} From a learned time \(s\), multiply \(\mathcal R\) by
the exponential of the accumulated error and log jumps of \(w\) in
(O.B16), calling the result \(\widetilde{\mathcal R}\). The factor is
bounded above and below since injections after hit cost at most their
mass divided by the pole floor in log units. Then
\(\widetilde{\mathcal R}/w\) is continuous with derivative
\(2\theta\widetilde{\mathcal R}p_i^{1/g}\). Thus \[
 b_i(t)\asymp\frac{\mathcal R(t)}{\mathcal R(s)/b_i(s)+\int_s^t\mathcal R}
 \lesssim(1+t-s)^{-1}. \tag{O.B26}
\] Indeed \(\mathcal R(t)\lesssim\mathcal R(v)\) for any \(v\le t\) by
(O.B10). The same formula gives forward comparison, which extends across
a hit by the waiting floor. Starting at hit gives
\(b_i(t)\gtrsim\mathcal R(t)/(1+t)\) since \(\mathcal R\) is bounded
above.

Averaging (O.F8) gives \((\log B_g)'=2(\nu l+n_o)+O(\mathcal F)\).
Subtract \(1/\nu\) times this equation from the log equation for
\(m_o=n_o+c_o\). The remaining drift is
\(-2\gamma_o m_o+O(\mathcal F)\),
\(\gamma_o=(c_o+n_o/\nu)/m_o\in[1/\nu,1]\) constant. With \(H_o\) equal
to \(B_g^{1/\nu}\) times the exponential of the integrated error and
jumps of \(\log(m_o/B_g^{1/\nu})\), we have \[
 m_o(t)=\frac{H_o(t)}{H_o(s)/m_o(s)+2\gamma_o\int_s^t H_o}. \tag{O.B27}
\] Forward comparison gives \(H_o(t)\lesssim H_o(v)\) for \(v\le t\), so
\(m_o(t)\lesssim(1+t)^{-1}\) and \(n_o\lesssim n_o(0) B_g^{1/\nu}\).
Integrating the mean equation now gives \[
 c\mathcal R/(1+t)\le B_g\le C\mathcal R^{\nu/\theta}(1+t)^C . \tag{O.B28}
\] As \(\nu/\theta-1\) is bounded away from zero,
\(\mathcal R\gtrsim(1+t)^{-C}\) and \(\int_0^t |l|\lesssim 1+\log(1+t)\)
by (O.B10). Log integration gives the relative complement lower bound.
Since \(B_g\ge k^{-C}\), \(B_g^{1/\nu-1}\le k^{C/(2k+1)}\) and
\(B_g\le B/k\), we get \(kn_o/B\lesssim n_o(0)\).

Convolve the negative deviation inequality with all of \(l_-\) to bound
the integral of \(\max_i(d_i)_-\). On \(Z_i>0\),
\(g d_i=Z_i+\delta b_i\) gives \(Z_i'/2\le D_i(l_++\mathcal F-Z_i/g)\).
A common exponential convolution with the injections multiplied by \(g\)
bounds the positive parts, giving their asserted integral. Since
\(g(p_i-a_i)=Z_i-b_i\), the excess has bounded integral. Integrate the
pole log equation from hit, with bounded endpoints and bounded log
jumps, and use \(\int b_i\lesssim1+H\) there to control the signed
deficit and hence its absolute integral.

While waiting, damp \(b_i-a_i\) at rate \(2b_i\ge c\) with forcing
\(2b_i(l-p_i+f_i)\). Convolution of \(p_i\) is at most \(C e^{-c(v-t)}\)
by (O.B10). The remaining convolution with \(|l|+\mathcal F\), maximum
initial error and deleted mass gives (O.B24), using the common lower
damping constant. It is uniformly bounded by the bounded inputs and
total jump budget. For an upper bound use just \(l_++\mathcal F\) and
favourable deletions, then add \(p_i\) to bound \((d_i)_+\). Expanding
\(\alpha_i-a_i^2=a_i(b_i-a_i)-p_i b_i\) before hit and using age after
hit proves (O.B25). \(\square\)

\textbf{Lemma B5 (a backward estimate).} Under Lemma B3, \[
 B(t)\le k^{1/4}\quad\Longrightarrow\quad B(t)\lambda(t)\gtrsim H^2 . \tag{O.B29}
\]

\textbf{Proof.} Summing the polynomial lower bound gives \(t\ge k^{c'}\)
for some \(c'>0\). For \(U_0=\min(t/2,k^{1/4})\) work backwards through
\([t-U_0,t]\), stopping \(r_v=\mathcal R(v)/\mathcal R(t)\) at a large
fixed maximum \(M\). Multiplying out (O.B26) yields \[
 b_i(v)\le C b_i(t)(r_v+M(t-v)b_i(v)). \tag{O.B30}
\] If the hit intervenes, start (O.B26) there and use (O.B10), including
\(\mathcal R(\sigma_i)\lesssim\mathcal R(v)\). If still waiting at
\(t\), use (O.B10) directly. Absorb the second term except for
\(O(MU_0 B(t))\) indices with \(CMU_0 b_i(t)>1/2\). Each exceptional
ratio is at most \(CM(1+U_0)\). The geometric mean equation and
\(\int_v^t n_o=O(1)\) give \[
 r_v^{\nu/\theta}\lesssim B_g(v)/B_g(t)
 \le C r_v[CM(1+U_0)]^{O(MU_0B(t)/k)} \tag{O.B31}
\] since \(r_v\gtrsim1\). The last factor has log
\(O_M(k^{-1/2}\log k)\), excluding contact for large fixed \(M\). Thus
\(b_i(t-u)\lesssim b_i(t)\) up to \(c/b_i(t)\) by absorption and is
bounded thereafter. Integrating with weight \((1+u)^{-2}\) costs
\(O(b_i(t))\) per line. Cauchy-Schwarz gives
\(\log^2(1+U_0)\lesssim B(t)\lambda(t)\) as required. \(\square\)

We record a further consequence of the algebra for intervals without
jumps. Suppose \(S\asymp k\), \(c_o=o(1)\), \(c\le X_i\le C\), and let
\(L_d=\sum(d_i)_++l_+/2\), \(m_b=k^{-1}\sum p_i b_i\). Then \[
 (L_d/k)'\le-c L_d/k+C(\mathcal F+m_b),\qquad
 (|l|)'\le-ck|l|+Ck(L_d/k+n_o+m_b+\mathcal F). \tag{O.B32}
\] Indeed on \(l\le0\) sum (O.B14) on positive parts, paying the source
\(2\delta p_i b_i\). On \(l>0\) use \(L_d=\sum(d_i)_--kn_o\) and absorb
the complement cost as for (O.B21). In the scalar equation use
\(\sum|d_i|\le2L_d+kn_o+|l|/2\), absorbing \(O(|l|)\) into damping of
order \(k\). Convolution with \(\lambda'e^{-\lambda' v}\),
\(\lambda'\ge c\), preserves a bound \(C/(1+v)\) by splitting at
\(v/2\).

\subsection{Initial interval}

Generate \(m\) independent labels \(q\) of independent standard normal
coordinates in the completed frame. The actual initial row in normalized
units is \(\sqrt{S_0/(a_*md)}q\). For continuum calculations use the
original Gaussian probability on retained labels, without renormalizing.
Transport the unscaled rows starting at \(\sqrt{S_0/(a_*d)}q\),
weighting the measure of directions by squared radius. Sampled
comparison rows have the extra divisor \(\sqrt m\). A test follows the
continuum field even when excluded. Write \(s_i=q_i^2/2\) for the
teacher scores.

Require \(q_j^2\le4D\) for all coordinates, the teacher square sum
within \(.1k\) of \(k\), the complementary square sum within a factor
two of \(d-k\), and square sum at least \(c_R k\) on every subset of at
least \(k/(400R)\) teachers. Use a sufficiently small \(c_R>0\). For the
initial background also require \(s_i\le\eta_o D\) for all teachers with
fixed \(0<\eta_o<.05\). These cuts preserve the symmetries in Section 2.
There are no poles during this interval.

\textbf{Lemma B6 (reset estimates).} Given any small fixed
\(\varepsilon_s>0\), there is \(t_b=C_b\log d\) with \(C_b\) independent
of large \(P\) such that the following hold for sufficiently large fixed
\(P\), with probability \(1-o(1)\). Write \(v_i=b_i\) on teachers and
\(v_i=c_o\) elsewhere in this interval. At \(t_b\),
\(|l|+\max_i|d_i|=O(1/\log d)\) on teachers. For the unscaled test
\(z^*\) at \(t_b\), \[
 \begin{split}
 & (z_i^*)^2=b_i q_i^2(1+O(\varepsilon_s)),\qquad
 |z^*|^2\asymp k,\qquad n_o\asymp1/\log d,\\
 & \Lambda_i=D^2\int_0^{t_b}a_i v_i/S\,dt\le C D^3/(Pk)\le C D/(\eta_{\rm low}P)\le\varepsilon_s D,\\
 & 3D^2 b_i/(z_i^*)^2=3D^2/(2s_i)-\Lambda_i+
 O_{\eta_{\rm low},c}(1+ D^3 k^{-1}\sqrt{D/k})\qquad (s_i\ge cD).
 \end{split} \tag{O.B33}
\] In the last line \(c>0\) is any fixed constant and we use sample
tests. The coordinate estimate includes complementary coordinates with
\(c_o\) in place of \(b_i\). The first line holds on the support and all
sampled tests. The Frobenius error on sampled background rows and the
individual relative errors on all sampled tests, comparing actual rows
with \(z^*/\sqrt m\), are at most \(e^{-.4\eta_oD}\).

\textbf{Proof.} All samples pass the norm, subset and coordinate
restrictions with high probability since \(P>1\), \(k/D\to\infty\) and
\(d/D\to\infty\). The maximum failure costs \(O(md e^{-2D})\), and the
norm tails are \(O(e^{-ck}+e^{-c(d-k)})\) per row. A failing subset
requires at least half the minimum size to have modulus below a small
fixed number, with probability \(e^{-c_R' k}\) by a binomial union.
Gaussian integration gives removed probability and relative initial
moment changes at most \(e^{-.8\eta_o D}\), using the normal tail with a
factor \(O(1+D)\) for a squared coordinate and Cauchy-Schwarz for the
norm and subset exclusions. The omitted sample fraction is at most
\(e^{-.7\eta_o D}\) with high probability by Markov\textquotesingle s
inequality. On all samples the \(j\)th largest teacher square is at most
\(C(\log(ek/j)+D/j)\), since the subset and sample union costs
\(\exp(D+j\log(ek/j))\) against \(\exp(-C'(j\log(ek/j)+D))\) for
arbitrarily large fixed \(C'\) by increasing \(C\). Thus \[
 \sum_{i\le k} q_i^4\lesssim k+D^2\le(1+\eta_{\rm low}^{-1})k . \tag{O.B34}
\]

Extend \(a_i\) by zeros, \(d_i=v_i-a_i\) and \(f_i=f_o\) off span. Test
\(\max v_i\le100RS/k\) and \(1/2\le z_i^2/(v_i q_i^2)\le2\) on the
support and sampled tests, using the multiplicative solution at zeros.
If teachers carry half the mass, at least \(k/(400R)\) have
\(v_i\ge S/(4k)\), since these carry at least \(S/4\). Otherwise use the
complement norm. Thus \(r=|z|^2\asymp S\) and the largest direction
square is \(O(D/k)\). In (O.F9) the tail is
\(CS e^{-ck/D}\le(S/k)O_{N_0}(k^{-N_0})\) for each fixed \(N_0\). Hence
(O.F7) gives \[
 |R_i|+|f_i|\le C(D/k)(1+S/k). \tag{O.B35}
\] Here and in the two tests the constants before time integration are
independent of \(C_b,P\).

The student kernel integral lies between \(S\) and \((\pi/2)S\), the
teacher one between \(A\) and \(A+b_0R\) by (O.F4) and the series. Thus
above \(4A\), \(S'\le-2S^2\), and below \(A/4\), \((\log S)'\gtrsim k\).
This proves entry and invariance in \([A/4,4A]\) within
\(O((1+\log d)/k)\) and \(\int_0^t S\lesssim kt+\log d\). Subtracting
the moment log rate from twice (O.F7) gives total absolute log ratio
change at most \[
 C\frac Dk(C_b\log d+\log d/k)\le C(C_b+1)/(\eta_{\rm low}P)+o(1). \tag{O.B36}
\] Indeed \(D\log d/k\le1/(\eta_{\rm low}P)\) by (O.B1). We impose a
fixed small margin on (O.B36), including the requested tolerance.

Through entry and another \(O(\log k/k)\) the same integration gives
\(o(1)\). The spread of log moments has upper derivative at most
\(2R+4\max|f_i|\) by damping of the extremal difference. It stays
\(o(1)\) through this short time, so \(v_i\asymp S/d\). After entry
\(l'=-4Sl+4\sum_{\rm all}v_i(d_i-f_i)\) gives \(|l|\le5R\) after the
additional time. Thereafter \(E_0=CD/k\) bounds \(|f_i|\). At a maximum
of \(l-2E_0\) and all \(d_i\), the former has negative drift if active,
the latter have derivative at most \(6v_iE_0\). Up to \(6R\) this costs
at most \(42R t_b E_0\), at most \(C C_b/(\eta_{\rm low}P)\) and made
less than \(R/2\) by \(P\). The lower face \(l=-6R\) points up. Thus
\(v_i\le7R\), \(S=A+O(1)\) and the maximum test improves. These
arguments apply simultaneously on every prefix.

At this stage put
\(\mathcal D=\sum_{\rm all}[v_i-a_i-a_i\log(v_i/a_i)]\), using \(v_i\)
at zero target, and \(\mathcal Q=l^2/2+\sum_{\rm all}d_i^2\). Initially
here \(\mathcal D=O(k\log d)\) since \(v_i\asymp k/d\). Direct
differentiation gives \[
 \mathcal D'=-2\mathcal Q+2\sum_{\rm all}d_i f_i\le-2\mathcal Q+Ck E_0,\qquad
 \mathcal Q'=4\sum_{\rm all} v_i(d_i-l)(l-d_i+f_i)\le S E_0^2. \tag{O.B37}
\] Within \(C'\log d\) one gets \(\mathcal Q/k\le C/C'+CE_0\) somewhere,
thereafter an increase at most
\(Ct_b E_0^2=O_{\eta_{\rm low}}(D^{-1})=o(1)\). The forcing average for
\(l\) is bounded by \((\max v_i\,\mathcal Q/S)^{1/2}+E_0\). Thus
\(|l|\le .1\) after one more unit for large \(C'\). Each teacher below
\(.5\) then has log speed at least \(.7\) and cannot cross back. Its log
deficit is at most \(C(1+C')\log d\) by the bounded rates since entry.
These times determine a finite \(C_b\) leaving half the interval. We
choose it under the fixed margins just used and then impose them by
\(P\).

On the last half \(B_g\asymp1\), so (O.B27) gives
\(n_o+c_o\lesssim(1+v)^{-1}\) in elapsed time \(v\), since
\(t_bE_0=O(1)\). For the reverse bound start (O.B27) at mass entry with
\(n_o\asymp1\). Divide numerator and denominator by the final \(H_o\).
Its earlier values relative to the final one are bounded by bounded
\(B_g\) and its final lower bound. Choose the error factor one at entry,
so the final \(H_o\) is bounded below. Thus
\(n_o(t_b)\gtrsim(1+t_b)^{-1}\). Convolving (O.B32) with no poles first
for \(L_d/k\), then \(|l|\), then (O.B14) for each teacher gives
\(O((1+v)^{-1}+E_0)\), as claimed. Also \[
 \int_0^{t_b}(|l|+\max_{\rm all}|d_i|+(D/k)(1+S/k))\,dt\lesssim\log d . \tag{O.B38}
\] Indeed during entry \((|\log(S/A)|)'\le-4|S-A|+O(1+S/k)\) by the mass
equation and maximum test. Thereafter the rates are bounded.

For precision, \(\int z_i^2z_j^2/r\) in label probability is
\(O(v_i v_j/S)\) by the ratio test. Thus (O.F9) costs \(O(S/k^2)\) and
the common teacher fourth sum on samples is \(O_{\eta_{\rm low}}(1/k)\)
by (O.B34). In a squared coordinate average the same bound follows by
Gaussian sixth moments, and the own \(G\) term costs \(O(1/k)\).
Consequently the log ratio error rate on samples is
\(O_{\eta_{\rm low}}((1+q_i^2)/k+S/k^2)\) on teachers, omitting
\(q_i^2\) off span. Integrating and using the coarse bound to
exponentiate gives relative square errors
\(O_{\eta_{\rm low}}((1+q_i^2)D/k)\) and \(O(D/k)\) respectively
throughout.

For each fixed time the deterministic weights \(v_i/S\) sum to one with
maximum \(100R/k\). The centred weighted square log moment is at most
\(C\tau^2/k\) for \(|\tau|\le ck\) by the normal integral. Thus the
weighted sum differs from one by \(O(\sqrt{D/k})\) on all samples
throughout. Indeed with a large fixed multiplier \(C'\) on the
deviation, use parameter of order \(C'\sqrt{Dk}=o(k)\) in exponential
Markov. The exponent \(c(C')^2D\) pays \(D+C\log d\) for the rows and a
sufficiently fine \(d^{-C}\) mesh. The normalized weights have speeds
bounded by \(d^C\) by (O.F8), (O.B35) and \(S\le Cd\), and the square
sums are \(O(d)\). Summing the relative errors with weights
\(v_i q_i^2/S\) costs \(O_{\eta_{\rm low}}(D/k)\) by (O.B34), so
\(r/S=1+O(\sqrt{D/k}+D/k)\).

For \(s_i\ge cD\), \(y=z_i/\sqrt{v_i}\) satisfies \(y^2\asymp_c D\).
Differentiation gives \[
 (3D^2/y^2)'=-D^2 a_i v_i/r\,(1+O(D/k))+O_{\eta_{\rm low},c}(D(1+S/k)/k). \tag{O.B39}
\] The additive error integrates to
\(O_{\eta_{\rm low},c}(D\log d/k)=O_{\eta_{\rm low},c}(1)\), the initial
moment change costs exponentially little and replacing \(r\) by \(S\)
and dropping the series error costs
\(O_{\eta_{\rm low},c}((D^3/k)\sqrt{D/k})\). This proves (O.B33),
keeping the full deterministic shift \(\Lambda_i\).

\textbf{Comparison with the actual start.} We give the distance
calculation also used later. For two arrays write \(J_{\rm row}\) for
their Frobenius distance and suppose the sum of squared lengths in each
is \(O(U_{\rm mass})\). For the sum of row outputs the derivative norm
is \(O(\sqrt U_{\rm mass})\) and the remainder using the derivative at
the first array is \[
 O(U_{\rm mass}^{1/4}J_{\rm row}^{3/2}+J_{\rm row}^2). \tag{O.B40}
\] This is the estimate (O.27b) in the proof of Lemma A12, which is
independent of the rank. Indeed the sign change for directions at angle
\(\vartheta\) restricts the Gaussian to wedges of probability
\(\vartheta/\pi\), independent of planar radius and orthogonal
coordinates. The derivative of \(\Phi\) therefore varies by
\(O(\sqrt{|z||h|}+|h|)\) over displacement \(h\), using the size bound
for \(|h|\ge |z|/2\). Integrate and use Hölder\textquotesingle s
inequality, equally for integrals over labels.

For a fixed comparison residual with potential \(\mathcal H\), the row
field is the gradient of \(-|z|^2\mathcal H(\widehat z)\). The Hessian
of \(|z|^2\mathcal H(\widehat z)\) in radial and tangent coordinates is
\[
 \begin{pmatrix}2\mathcal H&(\nabla_s\mathcal H)^T\\
 \nabla_s\mathcal H&2\mathcal H I+\nabla_s^2\mathcal H\end{pmatrix} . \tag{O.B41}
\] This follows by differentiating
\(|z|(2\mathcal H u+\nabla_s\mathcal H)\). On relative segments of size
\(d^{-10}\) about start tests the absolute potential and the upper
curvature of the negative expression are bounded by \(G_b\) equal to a
constant times the integrand of (O.B38). Indeed the quadratic is exact,
higher teacher terms have \(J_4''(v)=O(v^2)\) at small coordinates and
the projected ambient Hessian of \(-V\) is nonpositive. Bound the other
terms by (O.F9) including the projection correction. Thus segment
integration bounds the contribution of the fixed field to the derivative
of half the squared distance by \(G_b J_{\rm row}^2\).

For a fixed deterministic restriction and time the sampled output is an
average of independent Hilbert space variables bounded by \(d^C\), zero
on exclusions. Its expected norm error is at most \(d^C/\sqrt m\) by
variance. Changing one label costs \(2d^C/m\), so bounded differences at
tolerance \(e^{-D/4}/2\) gives failure at most \(\exp(-c e^{D/2}/d^C)\)
for large \(P\). Speeds bounded by \(d^C\) for both outputs, by (O.F4),
\(S\le Cd\) and the length comparison, and a mesh \(e^{-D}\) give error
\(\le e^{-D/4}\) throughout.

Stop background Frobenius error \(J_b\) and individual errors relative
to test lengths, including omitted tests, at \(d^{-10}\). Total sample
mass is \(O(U_{\rm mass})\) with \(U_{\rm mass}=S_0+k\) by the ratio and
norm tests and mass bounds. Omitted actual mass is at most
\(d^C e^{-.7\eta_o D}\). Put
\(\varepsilon_b=d^C e^{-.7\eta_o D}+e^{-D/4}\). Let \(Y_{\rm res}\) be
the actual output minus the reference output and \(T_b\) the output
differential at the actual background rows applied to the actual minus
comparison row vector. The contribution from changing fields in the half
derivative of \(J_b^2\) is \(-\langle Y_{\rm res},T_b\rangle\) by the
gradient equation. By (O.B40) this contributes at most
\(-N_b^2+CN_b(U_{\rm mass}^{1/4}J_b^{3/2}+J_b^2+\varepsilon_b)\), where
\(N_b=\|T_b\|_2\) since \(Y_{\rm res}-T_b\) consists of the remainder,
omission and sampling errors. Completing the square gives \[
 (J_b^2)'\le C(G_b+\sqrt U_{\rm mass} J_b+J_b^2)J_b^2+C\varepsilon_b^2 . \tag{O.B42}
\] For each relative distance \(h\) the fixed field bound and the log
speed of the comparison length give
\(h'\le C G_b h+C(1+h)(\sqrt U_{\rm mass} J_b+\varepsilon_b)\) by the
derivative size bound, including on omitted tests. The nonlinear
coefficient in (O.B42) integrates to \(o(1)\). Integrating first the
square and then the individual bounds gives \(d^C\varepsilon_b\) by
(O.B38). All powers of \(d\) here are independent of large \(P\), so
both stops improve and the asserted precision follows. \(\square\)

\subsection{Comparison during learning}

Reset time to zero at \(t_b\). Write \(\mathcal U(t)=\{i:\sigma_i>t\}\)
for the waiting lines and \(\mathcal H_{\rm act}\) for the actual
potential. The comparison potential \(\mathcal H\) uses the restricted
continuum and exact poles. Before the last hit the reference pole masses
are the actual masses assigned to the respective axes. The reference
background follows (O.F4) in its own comparison field. For positive
constants \(c_0,\eta,\alpha\) put \[
 S_1=\lfloor H^{3/2}\rfloor,\quad s_c=\eta S_1,\quad A_c=\alpha s_c,\quad H_*=c_0 S_1 H^2 . \tag{O.B43}
\] Restrict the deterministic background and its sampled part further to
scores \(<s_c\) on teachers. Make grid cuts from zero at spacing
\(k^{-6}\) with \(\widetilde b_i=k^{-6}\lfloor k^6 b_i\rfloor\) computed
before each cut, retaining
\(\sum \widetilde b_i q_i^2\ge .8\sum\widetilde b_i\). All discarded
samples, including the initial exclusions, are called tail rows. The
actual rows always follow the unmodified flow. Assign a tail row once at
first chord distance \(\le e^{-A_c}\) from a signed teacher, adding its
actual squared radius on that line to the reference and continuing to
use its actual radius. The learning interval ends at the last hit. At
simultaneous events take all assignments before the cut and omit the cut
if learning ends. Write \(U_j=u_j^2\) on any unit test. A cap on \(i\)
means \(U_i=u_i^2\ge1-\gamma\), with fixed \(\gamma>0\) sufficiently
small below. Use first entries while waiting.

Write \(n(t)=\inf_{[0,t]}B\). Let \(M_u\) be unassigned tail mass. At
each assignment count the incoming mass once towards cumulative
assignment mass. For a nonempty pole \(f_i^p\) is the mass-weighted
correction to the half log squared-radius rate in (O.F8), determined by
the actual flow. For an empty pole use \(-2V(e_i)\).

Until the last hit test \[
 t\le k^2,\qquad \lambda\le L_0/S_1,\qquad B\ge H_*,\qquad
 \mathcal F=K s_c/n(t),\qquad \int \mathcal F\le1/2 .                     \tag{O.B44}
\] Here \(L_0\) is sufficiently large depending on (O.B10), (O.B25).
Bound by \(\mathcal F\) the individual background \(R_i\) of (O.F7) and
all the errors in (O.F8). Both \(M_u\) and cumulative assignment mass
must be \(\le e^{-10A_c}\). Test the joint Frobenius error \(J_0\) of
sampled background and assigned rows at \(e^{-3A_c}\), individual
background errors relative to comparison radii at \(e^{-A_c}\), assigned
chords at \(e^{-A_c/2}\) and field discrepancy \(\mathcal E\) in
supremum norm of the differences of actual and reference potentials and
their spherical gradients at \(e^{-2A_c}\). Assigned comparison rows are
the signed axes with actual radii. Allow grid deletion losses in mass
and cumulative absolute log per coordinate up to
\(k^{-1000}e^{-20A_c}\). Apply the initial score restriction before
initializing (O.F8) at reset. Start the grid loss counters with the
first grid cut at time zero.

\textbf{Lemma B7 (background and distances).} On every prefix satisfying
these tests, the lower bound on \(B\), the error envelope and its
integral, deletion bounds, distance bounds and field bound improve
strictly, with probability \(1-o(1)\) simultaneously. On retained labels
and for the indicated field quantities one has \[
 \begin{gathered}
 z_i^2\asymp b_i q_i^2,\quad r\gtrsim B,\quad r\lesssim k,\quad
 L_q:=\sum b_i q_i^2\ge .79 B \quad\text{on retained labels},\\
 |V_i/u_i|+|V|+|u\cdot\nabla V|+|f_i|+|f_o|+|f_i^p|\lesssim1/B,
 \end{gathered} \tag{O.B45}
\] Here \(z\) is unscaled, \(r=|z|^2\), \(b_j=c_o\) off span in
coordinate estimates and the field estimates hold for arbitrary unit
tests. Define \(L_q\) by the same teacher sum on all samples.

\textbf{Proof.} The reset score restriction costs \(O(k e^{-.8s_c})\) in
mass, \(O(e^{-.8s_c})\) in relative moments by Gaussian integration and
the coarse bounds in (O.B33). Thus Lemma B3 starts with its required
small errors. Under (O.B44), \(\sup \mathcal F=O(K\eta/H^2)\) for fixed
\(c_0\). Lemmas B3 to B5 give \(B\ge4H_*\) by (O.B29) for sufficiently
small \(c_0\) given \(L_0\), automatically for \(B>k^{1/4}\). Since
\(B\lesssim n\), \(\int \mathcal F\le CK\eta L_0\).

Subtracting half the moment log equations from (O.F7) gives the
coordinate comparison in (O.B45) by (O.B33) and the integral and log
jump bounds.

At each grid time the probability under the unrestricted Gaussian of
failing the cut for any fixed realized weights is bounded, for small
fixed \(a>0\), by \[
 \exp(.8a\textstyle\sum\widetilde b_i)\prod(1+2a\widetilde b_i)^{-1/2}
 \le e^{-cH_*} \tag{O.B46}
\] since \(b_i\le C\) and \(\sum\widetilde b_i\ge H_*/2\). This bounds
the deletion integral over the original labels for every vector of
weights. The incoming coordinate comparison and Cauchy-Schwarz bound
each relative loss by \(Ce^{-cH_*/2}\). Even multiplied by \(Ck(1+k^8)\)
this is \(o(k^{-1000}e^{-20A_c})\). This argument applies first at zero
directly with (O.B33). Between cuts the bounded moment speeds, rounding,
teacher square sum \(\le2k\) and negligible jumps change the lower test
by \(O(k^{-5})\). Hence \(L_q\ge .79B\). The norm cuts give
\(cB\le r\le Ck\) and \(Q_b\le C s_c/B\) since \(Dc_o=o(1)\).

In (O.F9) the tail is \(Ck e^{-cH^2}\) and mixed moments are
\(O(b_i b_j/B)\) by integrating \(z_i^2 z_j^2/r\). In squared coordinate
averages the teacher fourth sum costs \(C\sum b_i^2/B^2\le C/B\) by
sixth moments, and the own \(G\) term costs \(C b_i/B\). The pole
correction is \(-2V(e_i)+O(k^C e^{-A_c/2})\) by the chord and field
bounds. These prove (O.B45) and the individual \(Cs_c/B\) bound in
(O.F7). Take \(K\) large and then \(\eta\) small.

\textbf{Curvature.} On relative segments of size \(k^{-10}\) about
diffuse comparisons the upper row curvature is bounded by \[
 G_0=C(|l|+\max(d_i)_-+\max(Z_i)_++\mathcal F),\qquad \int G_0\lesssim1+H. \tag{O.B47}
\] Indeed the quadratic costs only \(C(|l|+\max(d_i)_-)\) in an upper
bound. In (O.B41) the higher teacher terms cost \(C Q_b\) and the
remaining terms from \(-V\) cost \(C/B\) after dropping its nonpositive
projected Hessian, as at the start. Integrability follows from (O.B23),
(O.B44).

For assigned rows write \(e\) for the signed axis. In the half
derivative of \(r|u-e|^2\) up to errors of
\(O(\mathcal F+k e^{-A_c/2})\), the radial and angular contributions per
squared distance in the reference field are bounded above respectively
by \[
 l-Z_i,\qquad d_i+\max_j(d_j)_--b_0(a_i-p_i). \tag{O.B48}
\] The first is \(-2\mathcal H(e)\) up to these errors. For the second,
the angular equation multiplies each coordinate by \[
 B_j^{\rm ang}-\sum_{\rm all} U_h B_h^{\rm ang},\qquad
 B_j^{\rm ang}=-d_j+(a_j-p_j)G(u_j)-V_j/u_j, \tag{O.B49}
\] where \(d_j=c_o\) and the teacher term is absent off span.
Differentiating \(1-u\cdot e\) gives the transverse weighted advantage
over the axis times \((u\cdot e)(1+u\cdot e)/2\) per squared chord. Use
\(G(u_i)=b_0+O(|u-e|)\) and (O.B45). The angular coefficient and the sum
of both coefficients are bounded above by (O.B47) with the small chord
error since \(d_i-b_0(a_i-p_i)=Z_i+(\delta-b_0)(a_i-p_i)\),
\(\delta<b_0\) and \(g(p_i-a_i)_+\le (Z_i)_+\).

\textbf{Uniform sampling.} Consider deterministic histories with the
fixed start, a given list of rounded cuts and prescribed nonnegative
pole paths. Use common deterministic bounds on the prefix for all such
histories, including polynomial upper and lower lengths on every
surviving label, polynomial pole variation and integrated upper
curvature \(O(1+H)\) on the indicated relative segments. Allow a final
interval without cuts having the same bounds and global upper curvature
of the same integral order. Fix common bounds large enough for Section
17 below, which establishes them for the autonomous reference
independently of sampling. The variation during learning is polynomial
since \(|p_i'|\lesssim p_i\) and injections have bounded sum.

On the same list the distance \(J_F\) in label \(L^2\) between two
backgrounds satisfies \[
 (J_F^2)'/2\le G_0 J_F^2+C(\sqrt k J_F^3+J_F^4)
                 +C\sqrt k J_F\sum|\Delta p_i| . \tag{O.B50}
\] Use the curvature of the first history, with its global bound on the
final interval. Indeed the background difference gives the same negative
square as in the derivation of (O.B42) from (O.B40), and the pole
difference contributes the last term by the derivative bound. Common
cuts decrease the square. Up to \(k^{-110}\) aggregate and individual
relative stops, \(k^{100}(\sqrt k k^{-110}+k^{-220})=o(1)\). Divide by
the norm, regularizing it by \(\sqrt{J_F^2+\epsilon^2}\) and taking
\(\epsilon\downarrow0\). Integration bounds \(J_F\) by
\(k^C\int\sum|\Delta p_i|\). Each absolute row distance satisfies the
individual inequality with curvature coefficient and forcing
\(k^C(J_F+\sum|\Delta p_i|)\) by the derivative bound. Integrate and use
polynomial lower lengths to get the same polynomial estimate for
relative distances. Thus for exponentially close forcings in integrated
norm the stops improve, and both continuum and individual outputs differ
by at most a polynomial times that norm.

There are at most \(1+k^8\) rounded vectors, each with log count
\(O(k\log k)\). Include the last cut index and endpoint side so that no
unmatched deletion is crossed. Record pole values on time cells of
length \(h_F=e^{-.3D}\), rounding values and endpoints at this
precision. On full cells total variation times spacing plus
\(O(kt h_F)\) bounds the integrated path difference for matching
records. Partial cells and unmatched time at the endpoint cost
\(k^C h_F\) by bounded forces and polynomial speeds. Thus a
deterministic representative from each occupied class suffices with
interpolation error \(k^C h_F\). The log count is at most
\(O(k^9\log k)+k^C e^{.3D}\). For a fixed representative the sampled
background output, zero on exclusions, has expected norm error at most
\(k^C/\sqrt m\) and changing one label costs \(k^C/m\). Bounded
differences at \(e^{-D/5}/4\) gives negative log failure at least
\(e^{.6D}/k^C\). This beats the log count and \(k^C h_F=o(e^{-D/5})\).
Hence the sampled background output differs from its integral by at most
\(e^{-D/5}\) also on paths selected by the sample.

\textbf{Actual distance.} The mean of the sampled output bounds sampled
mass, giving total compared mass \(O(k)\) and
\(\mathcal E\lesssim\sqrt{k}J_0+M_u+e^{-D/5}\) by the derivative bound
and bounded feature value and spherical derivative in \(L^2\). Add to
the diffuse output differential the assigned terms
\(rD\psi_u[(I-uu^T)(u-e)]\). These pair with minus the output
discrepancy in the half derivative of the angular distance square. By
(O.B40) the total remainder is \(C(k^{1/4}J_0^{3/2}+J_0^2)\) since
removing the radial part costs \(O(r|u-e|^2)\) per assigned row.
Complete the negative square as in the derivation of (O.B42), adding
\(C\mathcal E J_0^2\) for the radial discrepancy. Thus \[
 (J_0^2)'\le C(G_0+k e^{-A_c/2})J_0^2+
 C(e^{-2D/5}+M_u^2+\sqrt k J_0^3+J_0^4). \tag{O.B51}
\] Assignments add at most \(e^{-2A_c}\) times injected mass to the
square, at most \(e^{-12A_c}\) in total, and cuts decrease it.
Integration from Lemma B6 gives \(J_0\le k^C e^{-6A_c}\) and
\(\mathcal E\le e^{-5A_c}\). For individual background rows integrate
the absolute distance inequality in unscaled coordinates with forcing
\(k^C\mathcal E\) and use polynomial lower lengths. For assigned chords
integrate the angular bound alone from \(e^{-A_c}\) with forcing
\(C\mathcal E\). All distance tests improve since \(A_c/H\to\infty\).
\(\square\)

\subsection{Directions and deadlines}

All results through Section 16 concern prefixes with the comparison
tests in force. We take the actual directions and masses on every
sample, including retained and assigned rows.

\textbf{Lemma B8 (persistence in a cap).} For fixed sufficiently small
\(\gamma>0\), entry into the cap \(U_i\ge1-\gamma\) on a waiting line
implies assignment within \(C(1+A_c)\) unless hit or truncation
intervenes. From first entry to any waiting endpoint the log mass gain
is \(4\beta a_i\) times duration up to \(O(1+H)\).

\textbf{Proof.} By (O.B49), while \(U_i\ge1-\gamma_0\) and \(i\) waits,
the advantage over every transverse direction is at least \[
 .9(1-\gamma_0)/6-R b_0\gamma_0-(d_i)_+-\max_j(d_j)_--C/B . \tag{O.B52}
\] Take \(\gamma_0\) so the first two terms give \(>.12\). On any
waiting interval of length \(a\) the integral of the negative costs is
\(\le .04a+C\). This follows from (O.B19) with a sufficiently small
fixed level, \(\int_{\rm waiting}(d_i)_+\le C\) and (O.B45). For the
transverse norm divided by axial modulus the common projection cancels.
Its upper derivative is at most minus the advantage times the ratio plus
\(C\mathcal E\) inside the larger cap. Hence the ratio, starting at time
\(v\), is bounded up to exit by \[
 C e^{-.08(t-v)}\sqrt{(1-U_i(v))/U_i(v)}+C e^{-2A_c}, \tag{O.B53}
\] using variation of constants with angular forcing \(O(\mathcal E)\).
Choose \(\gamma\) so entry to \(1-\gamma\) keeps the row in
\(1-\gamma_0\) until hit. Its angular distance has bounded integral
there and assignment occurs within \(C(A_c+1)\) unless hit intervenes.
Indeed a retained sampled row is diffuse by (O.B45) and the distance
bound, and a row assigned elsewhere cannot enter by the chord bound. By
(O.F7), (O.B10), (O.B24), (O.B45) the log mass gain from cap to any
waiting endpoint or hit is \(4\beta a_i\) times duration up to
\(O(1+H)\), including time after assignment. Indeed on the axis the rate
is \(2(l-d_i+\delta(a_i-p_i)-2V(e_i))\), and the change off axis is
bounded by \(C(1-U_i)+C/B+O(\mathcal E)\). The integrated error is
bounded as asserted by (O.B10), (O.B23), (O.B24), (O.B44) and the ratio
estimate. \(\square\)

\textbf{Lemma B9 (lifting the directions).} Write \(Z(0)=|z^*|\),
\(\lambda_i=b_i\) on teachers and \(\lambda_j=n_o(t)/n_o(0)\) on the
complementary block. Define \[
 Z'/Z=l+\sum_{\rm all} U_j B_j^{\rm ang},\qquad
 y_j=Z u_j/\sqrt{\lambda_j},\qquad Z^2=\sum_{\rm all}\lambda_j y_j^2 , \tag{O.B54}
\] keeping \(Z\) continuous at jumps. Let \(Z_o^2\) be the complementary
contribution and \(Z_{-i}^2=Z^2-b_i y_i^2\) for a teacher. Up to the
first \(|y|\ge k^{L_{\rm cut}}\), for a sufficiently large fixed
exponent, we have \[
 y_i'=[(a_i-p_i)G(u_i)-V_i/u_i-f_i]y_i+\zeta_i,\qquad |\zeta|\le k^C\mathcal E|y|,       \tag{O.B55}
\] with no teacher term and \(f_o\) off span. Moreover \[
 |y_i|\ge c|q_i|-e^{-A_c}\quad(i\le k),\qquad
 Z^2\gtrsim L_q,\qquad Z_o^2\le Ckn_o+e^{-A_c}=o(B). \tag{O.B56}
\] After cutoff every teacher with \(|y_i|\le k^{21}\) at cutoff has
\(U_i\le k^{-20}\) thereafter, and the same holds for the whole
complementary block with its norm.

\textbf{Proof.} Substitution of (O.B49) cancels the projected mean. The
tangent discrepancy is multiplied by \(Z/\sqrt{\lambda_j}\), giving
(O.B55) since the factors \(\lambda_j\) and inverses cost powers of
\(k\) by (O.B23). At cuts multiply each \(y_j\) by the square root of
the incoming to outgoing moment ratio. The total log cost is negligible.
By Lemma B6 the initial teacher moduli equal
\(|q_i|(1+O(\varepsilon_s))\) up to exponentially small additive error,
and the initial complementary norm squared is \(O(kn_o(0))\). By (O.B45)
and the bound on \((p_i-a_i)_+\), the diagonal rates are bounded below
by \(-C(1/B+\max_i(Z_i)_+)\), of bounded integral, and above on the
complement by \(C/B\). Before cutoff the forcing is at most
\(k^{C+L_{\rm cut}}\mathcal E\). Integrating the modulus inequalities
gives (O.B56), using the teacher norm cut and polynomial lower moments
to absorb the additive errors in the sum.

After cutoff divide by \(|y|\). For \(h=|y_i|/|y|\) or the analogous
block ratio, the corresponding direction square is \(\le k^{C_1}h^2\),
with \(C_1\) independent of \(L_{\rm cut}\). The normalized equation
subtracts the mean diagonal rate and the normalized radial forcing. Thus
\[
 h'\le C(1/B+\max_i(Z_i)_+)h+k^{C_2}h^3+k^{C_2}\mathcal E \tag{O.B57}
\] in upper derivative, with negligible cumulative multiplicative jumps.
Take \(L_{\rm cut}\) so large that
\(k^{C_2+2}(k^{21-L_{\rm cut}}+e^{-A_c})^2=o(1)\) and
\(k^{C_1}(k^{21-L_{\rm cut}}+e^{-A_c})^2=o(k^{-20})\). Testing at a
large constant times \(k^{21-L_{\rm cut}}+e^{-A_c}\) and integrating
proves the assertion. This applies also at a jump across cutoff.

Here are more precise consequences before cutoff. On a teacher excursion
\(|y_i|\le2|q_i|\) apply (O.B55) from reset or the last equality. The
negative teacher term integrates to at most
\(C\sup_{s\le t}q_i^2/L_q(s)\) by (O.B56) and
\(\int\max(p_i-a_i)_+\lesssim1\). Thus the relative lower loss against
\(|q_i|\) is at most the initial relative loss plus
\(C(\lambda+\sup_{s\le t}q_i^2/L_q(s))\), allowing a further absolute
error \(e^{-A_c}\). For an upper bound put \(h=|y_i|+e^{-A_c}\). Then
\(h'\le (C/B+k^{-110})h+Ch^3/L_q\). After removal of the linear factor
and log jumps integrate the inverse square. The resulting lower bound
for \(h(t)^{-2}\) is
\(e^{-O(\lambda)-o(k^{-100})}(h(0)^{-2}-C\int_0^t ds/L_q(s))\). This
gives \(|y_i|\le C(|q_i|+e^{-.9A_c})\) if \(s_i\int dt/L_q\) is
sufficiently small, and upper growth of order \(\lambda+s_i\int dt/L_q\)
relative to the initial modulus, with the same additive allowance.
Indeed \(L_q\ge k^{-C}\), so terms from the additive allowance are
negligible to any fixed polynomial order. A transverse raw sum with
polynomial lower bound can replace \(L_q\) in these arguments.

For teacher moduli bounded below by a fixed positive constant, (O.B55)
gives before cutoff \[
\begin{gathered}
 (3/y_i^2)'=-\alpha_i(6G(u_i)/U_i)/Z^2+O(1/B)(3/y_i^2)+O(k^{-100}),\\
 (\log|y_i|)'\ge .9 U_i/6-C/B-O(k^{-100})\quad\text{while waiting}.
\end{gathered}\tag{O.B58}
\] For the actual mass \(r\), subtract the log derivative of \(Z\) from
\(-2\mathcal H(u)\) to obtain \[
 (\log(\sqrt r/Z))'=\mathcal C(u)+O(\mathcal E),\qquad
 |\mathcal C(u)|\lesssim\sum_{i\le k} U_i^2+1/B. \tag{O.B59}
\] By dropping favourable terms in \(-4\mathcal H\) and integrating
\(2l_++2\max(d_i)_-\) and the discrepancy, the log gain on any interval,
also after cutoff, is at most \[
 C(1+H)+4\int\sum_i(a_i-p_i)_+J_4(u_i).                              \tag{O.B60}
\]

\(\square\)

Fix small positive \(\delta_0,\delta_1,\varepsilon\) with
\(\delta_1<.1\), \(\varepsilon<.05\), and large \(R_{\rm test}\). Write
\(\mathcal J_q=\{i:s_i\ge s_c\}\),
\(N_q=\sum_{\mathcal J_q}\lfloor s_i\rfloor\). A row is bad at integer
level \(\lceil s_c/2\rceil\le v\le\lfloor D/5\rfloor\) if
\(|L_q/B-1|>\varepsilon\) somewhere with \(B\ge R_{\rm test}v\). Call
rows bad at the highest level exceptional. For other tail rows put \[
 w=\max(\lceil s_c/2\rceil,N_q,1+\text{largest bad level}), \tag{O.B61}
\] using zero for a missing level. These rows are regular while
\(B\ge R_{\rm test}w\). Include among tail rows for counting purposes
those failing a proposed cut at the incoming vector.

\textbf{Lemma B10 (counts).} With probability \(1-o(1)\) simultaneously
on all such prefixes, the scores indexed by \(\mathcal J_q\) on each
sample sum to at most \((1+\delta_0)D\). There are at most \(k^{20}\)
exceptional rows and at most \(m e^{-(1-2\delta_0)w}\) nonexceptional
tail rows of level \(w\). For every teacher column \(i\) and integer
\(s_c\le j\le(1-\delta_1)D\) at least \(m\exp(-j-O(H))\) samples have
\(s_i\in[j,j+1]\), all other scores \(\le10H\) and
\(|\sum_{h\ne i}b_h q_h^2-B|\le\varepsilon B\) throughout.

\textbf{Proof.} The score density is \(e^{-s}/\sqrt{\pi s}\). For any
small fixed \(\delta_*>0\),
\(\mathbb E e^{(1-\delta_*/3)N_q}\le(1+C_{\delta_*}e^{-\delta_*s_c/3})^k\le2\).
Markov\textquotesingle s inequality and summation over integer
\(v\ge\lceil s_c/2\rceil\) bound counts with \(N_q\ge v\) by
\(m e^{-(1-\delta_*)v}\) with high probability. Use \(\delta_*\)
sufficiently small compared with \(\delta_0\) and restore at most
\(N_q/(s_c-1)\) floors to get the score sum bound.

Mesh weights in \([0,C]^k\) at spacing \(k^{-6}\). For any vector of sum
\(\ge R_{\rm test}v/2\) the half-tolerance failure probability is
\(\le2e^{-c_\varepsilon R_{\rm test}v/2}\) by the weighted square
exponential moment. With \(j'=\lceil m e^{-6v}\rceil+k^3\) the binomial
upper bound \((em\,{\rm Prob}({\rm fail})/j')^{j'}\) beats the
\(O(k\log k)\) log mesh count and level union for large
\(R_{\rm test}\). Now use a time mesh of spacing \(k^{-6}\) on any path.
Rounding and interpolation errors are negligible by bounded speeds,
negligible jumps and \(\sum q_i^2\le2k\) on teachers. Hence at most
\(C(1+k^8)j'\) rows are bad at level \(v\). At \(\lfloor D/5\rfloor\)
this is below \(k^{20}\). For \(w\) up to this level use the estimate at
\(w-1\) and the score count, absorbing polynomial factors since
\(w\gg H\) and \(w\le D/5\). Above it only the score count is needed.
The artificial floor adds no uncontrolled rows. Every sampled initial
exclusion has a large score on the norm event, and a deletion without
one fails the rounded test at \(B\ge H_*\), implying badness even at
\(\lceil s_c\rceil\). In particular every score on a nonexceptional tail
row is at most \(w+1\).

For each column and bin the candidate mean before the weighted test is
\(\gtrsim m e^{-j}/\sqrt D\) by independence and the transverse score
cut. Binomial lower tails give this order simultaneously. For a fixed
mesh vector of sum \(\ge H_*/2\), omitting the designated coordinate
changes the mean by \(O(1)\). Joint probability of bin membership and
transverse failure at half tolerance is \(\lesssim e^{-j-cH_*}\). Use
\(\lceil m e^{-j-c'H_*}\rceil+k^3\) with \(0<c'<c\) in the same binomial
upper bound and mesh union. Even after the time mesh this is negligible
relative to the candidate mean since \(H_*\gg H\) and
\(D-j\ge\delta_1D\). \(\square\)

Write \(\widehat{\mathcal T}_i(t)=\int_0^t\alpha_i\,d\lambda\),
\(x=D^2\lambda\) and fix small \(\epsilon_1>0\). Choose a small fixed
square \(\rho_1>0\) and \(\varepsilon,\varepsilon_s\) sufficiently small
in terms of \(\epsilon_1\).

\textbf{Lemma B11 (deadlines).} For any bin in Lemma B10 and a line
waiting through \(t\ge v\), \[
 \widehat{\mathcal T}_i(v)>(1+\epsilon_1)3/(2j)\quad\Longrightarrow\quad
 4\beta a_i(t-v)\le j+C_R(H+1/\rho_1+A_c+1),                        \tag{O.B62}
\]

\textbf{Proof.} On the preceding bin rows the transverse contribution to
\(Z^2\) is within any prescribed small fraction of \(B\) by Lemma B9
with the transverse raw sum alone, taking \(\varepsilon,\varepsilon_s\)
small and using \(H\lambda=o(1)\) and \(H/H_*=o(1)\). The initial
direction square is \(O(D/k)=o(1)\). Up to \(U_i=\rho_1\),
\(Z^2\le Z_{-i}^2/(1-\rho_1)\), so (O.B33), (O.B58) and \(6G/U_i\ge1\)
force that square by \(v\) for small \(\rho_1\). Indeed the initial
reciprocal is at most \((1+O(\varepsilon_s))3/(2j)\) up to negligible
error, while the decrement with the linear integrating factor removed is
at least
\((1-O(\rho_1+\varepsilon+\varepsilon_s)-o(1))\widehat{\mathcal T}_i(v)\)
since \(\lambda=o(1)\).

Write \(B_{\rm entry}\) for \(B\) at the crossing. There
\(y_i^2=\rho_1 Z^2/b_i\gtrsim\rho_1 B_{\rm entry}\) by (O.B10) and the
transverse bound. Before cap
\(Z^2\le Z_{-i}^2/\gamma\lesssim B_{\rm entry}\) by forward comparison.
The remaining inverse square is \(O(1/(\rho_1 B_{\rm entry}))\) and its
leading decrement rate is \(\gtrsim 1/B_{\rm entry}\), so (O.B25),
(O.B58) force cap in \(O_R(1/\rho_1)\) time. No cutoff or transverse
assignment can intervene since before cap the transverse teacher squares
are \(O(H/B)\), the block is small, and the waiting floor bounds
\(y_i^2\le C Z^2\), excluding cutoff.

Up to cap \(\int U_i\lesssim1+H\) by (O.B58) and the polynomial endpoint
modulus, and the transverse fourth sum integrates to \(O(H\lambda)\) by
its maximum square. Equation (O.B59) gives cap mass \(\ge k^{-C}/m\)
since \(r(0)/Z(0)^2\asymp1/m\) and \(Z^2\gtrsim B\) at cap. If
assignment time is available for all these rows, Lemma B8 gives
\(C\ge p_i(t)\ge\exp(-j+4\beta a_i(t-v)-O_R(H+1/\rho_1+1))\) by summing
their masses. Otherwise charge travel and assignment time directly. This
proves (O.B62).

On a line waiting at the tested endpoint or just incoming there,
\(\widehat{\mathcal T}_i\ge c\lambda\) by (O.B25). Thus use \(j=S_1\) at
\(\lambda=L_0/(2S_1)\) for large \(L_0\). This leaves \(O(S_1)\) time at
cost \(O(S_1/H_*)=o(1/S_1)\), excluding both time limits in (O.B44)
since \(B\le Ck\) gives \(\lambda(k^2)\gtrsim k\) if that time is
reached.

From the first time \(B\le R_{\rm test}w\) the remaining duration is
\(O_{R,R_{\rm test}}(\sqrt w)\) by taking \(j=\lceil\sqrt w\rceil\),
since then \(w\gtrsim H_*\gg S_1^2\) and \(B\lesssim R_{\rm test}w\)
forward. Thus the required clock increment costs
\(O_{R,R_{\rm test}}(w/\sqrt w)\) time and (O.B62) bounds the rest.

Choose a small \(\upsilon>0\) with \(\upsilon<c\eta_{\rm low}\), where
\(B(0)\ge 2ck\) by (O.B33) and the score restriction. Thus the initial
teacher mass exceeds \(\upsilon D^2\). Truncate the tested history at
the first time \(B\le \upsilon D^2\) or its endpoint, whichever is
earlier, calling this time \(T_{\rm cr}\). Then \[
 B\gtrsim \upsilon D^2,\qquad x\le C_{\upsilon}' D\quad\text{through }T_{\rm cr} .                \tag{O.B63}
\] Indeed at \(\lambda=C/D\) take \(j=\lfloor .8D\rfloor\) in (O.B62)
for sufficiently large \(C\) to leave \(O(D)\) time, at clock cost
\(O_{\upsilon}(1/D)\) before the small crossing. The crossing jump is
negligible. At an actual small crossing use
\(j=\lceil\sqrt \upsilon D\rceil\) and forward comparison to leave at
most \(C_R\sqrt \upsilon D+O_R(H+1/\rho_1+A_c+1)\) time, with leading
constant independent of \(\upsilon\). Indeed the increment needed in
\(\widehat{\mathcal T}_i\) is \(O(1/(\sqrt \upsilon D))\) at rate at
least \(c/(\upsilon D^2)\), followed by (O.B62). \(\square\)

\subsection{Projections and passages}

Set \(\Delta_{\rm tr}=D^{.999}\) and
\(T_{\rm cr}'=\max(0,T_{\rm cr}-10\Delta_{\rm tr})\). The estimate
needed on every sample is \[
 L_q\gtrsim_{\upsilon} D^2,\qquad
 \int_0^v dt/L_q\le\lambda(v)+o_{\upsilon}(1/D)\qquad (v\le T_{\rm cr}').              \tag{O.B64}
\] We first prove passage estimates on a large subset of samples, then
use a translated waiting set to prove (O.B64). In Sections 14 and 15
constants in vanishing errors may depend on fixed \(P\).

\textbf{Lemma B12 (Gaussian projections).} Let
\(a=\lceil D^{1.99}\rceil\). With probability \(1-o(1)\), for any \(a\)
selected rows and any common nonnegative coefficients \(b_i\le C\) of
sum \(B>0\), \[
 \frac1a\sum_{\rm selected}|L_q/B-1|
 \lesssim \sqrt{D/B}+D/B+\sqrt{\log D/a}+\log D/a+D^{-28}.        \tag{O.B65}
\] On each history through \(T_{\rm cr}\), outside \(O(a\log D)\) rows,
\[
 L_q\asymp B,\qquad
 \int_0^{x(t)} |L_q/B-1|\,dx
 \lesssim_{\upsilon} D\sqrt{D/n(t)}+D^{.006}\quad(0\le t\le T_{\rm cr}).             \tag{O.B66}
\]

\textbf{Proof.} Write \(M_i=\max_{\rm rows}s_i\) and call the maximizing
row the winner of column \(i\). The score density and row independence
give \(M_i=D+O(\log D)\) simultaneously. Indeed the upper tail costs
\(O(km e^{-D-C\log D})\), and the lower failure per column is at most
\(\exp(-cD^{C-1/2})\) by using one bin. A winner index depends only on
its column, so all winners have transverse scores \(O(\log D)\) by a
union over \(k(k-1)\) tests. For any fixed \(c>0\) used below, specify
all scores \(\ge cD\) by location and integer bin. On the score sum
event there are \(O_c(1)\) such scores per row, hence polynomially many
specifications. For each possible pattern of that bounded size with bin
indices at most \(2D\), let \(I_c\) be its set of specified columns. The
unconditional mean count is
\(\le\exp(D-\sum_{i\in I_c}\lfloor s_i\rfloor+O_c(1))\).
Markov\textquotesingle s inequality and a union give counts at most \[
 \exp(D-\textstyle\sum_{i\in I_c}\lfloor s_i\rfloor+O_c(D^{.1})). \tag{O.B67}
\]

Reveal only the locations and values of scores above \(.95D\) and
absence elsewhere, calling the revealed entries marks. All maxima are
then known on the stated event, and the probability of two marks in one
row is at most \(Cmk^2e^{-1.9D}\) over the whole array. Conditional on
the revelation alone, unmarked squares are independent truncated normal
squares. Their means differ from one by an exponentially small amount
and their centred log moments are at most \(C\tau^2\) for
\(|\tau|\le c'\) by the bounded exponential second moment near zero. We
impose the other events by intersection afterwards.

For a rectangle of \(a\) rows and \(z\) columns with arbitrary row signs
the signed centred sum omitting marks is bounded simultaneously by \[
 C(\sqrt{azT_0}+T_0),\qquad T_0=C'(aD+z\log D). \tag{O.B68}
\] Indeed exponential Markov with parameter a small constant times
\(\min(1,\sqrt{T_0/(az)})\) pays for row choices and signs of log count
\(\le a(D+\log 2)\), column choices of log count \(\le z\log(ek)\) and
the sizes. Choose the signs of the weighted row errors and integrate the
rectangle bounds over layers \(\{i:b_i\ge u\}\), \(0\le u\le C\). The
integrals of their sizes and square roots are \(B\) and at most
\(\sqrt{CB}\). Divide by \(aB\) and restore at most one mark costing
\(O(D/B)\) per row. This gives (O.B65) with the mean shift absorbed by
\(D^{-28}\).

Since \(B(t)\asymp n(t)\), split at successive halvings of \(n\) through
\(T_{\rm cr}\), including the endpoint. There are \(O(\log D)\) blocks
by (O.B63). At both ends of each block discard the worst \(a\) rows in
(O.B65), whose average error tends to zero. On all remaining rows use
forward comparison of each moment from the earlier end for an upper
bound and towards the later end for a lower bound. At each block end
also discard the worst \(a\) prefix integrals in (O.B66). Apply (O.B65)
to that same selection at every earlier time and integrate over
\(x\le C_{\upsilon}'D\). The column cost contributes
\(O_{\upsilon}(D^{.005}\sqrt{\log D})=O_{\upsilon}(D^{.006})\). The
other terms fit \(O_{\upsilon}(D\sqrt{D/n})\). Nonnegativity extends the
bound to interior times since \(n\) stays within a constant factor on
each block. Include both sides at jumps. \(\square\)

Call the remaining rows good. Exclude from the waiting set comparison
the winner columns of discarded rows and the actual assignment
destinations of discarded rows on the prefix. This costs \(O(a\log D)\)
columns since a row can win at most one column and be assigned once. The
exclusions may depend on the full sample.

Define \[
 Q_i(x)=a_i^2 x+\Lambda_i,\qquad \xi_i=3D^2/(2M_i),\qquad
 E(n)=D\sqrt{D/n}+D^{.006}+D^2(1+H)/n . \tag{O.B69}
\] Through \(T_{\rm cr}\), for a good row call the first pre-hit
occurrence of \(U_i\ge D^{-.1}\) or \(|y_i|\ge k\) an entry, using the
modulus before cutoff, testing both at jumps. A coordinate still waiting
at cutoff that has reached neither threshold by then stays negligible by
Lemma B9.

\textbf{Lemma B13 (passages).} Entry requires \(s_i\ge cD\) for a
sufficiently small fixed \(c=c(\upsilon)>0\). At entry time \(z\), \[
 Q_i(x(z))\ge 3D^2/(2s_i)-O_{\upsilon}(E(n(z))+D^{2.1}/n(z)+D^2/k^2).                    \tag{O.B70}
\] On good winners and good bin rows with designated score \(s_i\ge cD\)
and transverse scores \(O(\log^2D)\), until cap or hit, \[
 3D^2/y_i^2=3D^2/(2s_i)-Q_i(x)+O_{\upsilon}(E(n)).                         \tag{O.B71}
\]

\textbf{Proof.} By (O.B63), (O.B66), \(\int dt/L_q=O_{\upsilon}(1/D)\)
on good rows. For \(s_i<cD\) take \(c\) small in the cubic bound of
Lemma B9. Then \(|y_i|\le C(|q_i|+e^{-.9A_c})\) and
\(U_i=O_{\upsilon}(1/D)\) before cutoff, excluding entry. We can
decrease \(c\) further. For \(s_i\ge cD\) the modulus is bounded below
by \(c'\sqrt D\) before cutoff by (O.B56).

Up to entry the leading decrement of \(3D^2/y_i^2\) from (O.B58) is
\(\alpha_i(6G(u_i)/U_i)(B/Z^2)\,dx\). Its integral has magnitude at most
\[
 a_i^2 x+O_{\upsilon}(E(n)). \tag{O.B72}
\] Indeed the lower excursions, using the refined starting bound
\(O_{\eta_{\rm low}}((1+q_i^2)D/k)\) from the proof of (O.B33), give \[
 Z^2\ge L_q-C(\upsilon)\left[\frac Dk\sum b_j(q_j^2+q_j^4)
          +\lambda L_q+\frac{1}{n(t)}\sum b_j q_j^4\right]-k^{-100} \tag{O.B73}
\] at time \(t\) before cutoff. For each teacher coordinate integrate
(O.B55) from reset or last equality with \(2|q_j|\), using
\(L_q\gtrsim n(t)\) throughout the past, \(G\le b_0 U_j\) and
\(\int\max(p_j-a_j)_+\lesssim1\). Negative lower bounds are harmless,
and the negligible additive error follows by variation of constants on
lower excursions (or the lower linear inequality there).

For the fourth sum a sharper weighted bound than the global one is
useful. On every sample, for any bounded nonnegative weights of sum
\(B\gtrsim_{\upsilon} D^2\), \[
 \sum b_j q_j^4\lesssim B(1+\log^2(e+Ck/B))+D^2 \tag{O.B74}
\] by the ordered square estimate in Lemma B6. Fill the largest
\(\lceil B/C\rceil\) positions at the maximum allowed weight \(C\),
allowing one extra, and sum the squared order bounds from Lemma B6,
using \(\sum_{j\le h}\log^2(ek/j)\lesssim h(1+\log^2(ek/h))\) by
integral comparison. Since \(D/k\le1/(\eta_{\rm low}D)\),
\(D^2/B=O_{\upsilon}(1)\) and \(1/n=O_{\upsilon}(D^{-2})\), the relative
lower loss is \(O_{\upsilon}((1+\log^2 D)/D)\), with the \(\lambda\)
term included. This costs \(O_{\upsilon}(1+\log^2D)\) in \(dx\),
absorbed by \(D^{.006}\). Replace \(B/L_q\) by one using (O.B66) and
comparability.

The series correction costs \(O_{\upsilon}(D^2(1+H)/n)\) since (O.B58)
gives \(\int U_i\lesssim1+H\) up to entry on \(s_i\ge cD\) (the modulus
is bounded below by \(c'\sqrt D\) and above by a power of \(k\)).
Replacing \(\alpha_i\) costs the same by (O.B25). The linear term costs
\(O_{\upsilon}(1)\) by (O.B63) and the modulus lower bound. For
\(n\lesssim k\) the error in (O.B33) fits \(E(n)\) since \[
 \frac{(D^3/k)\sqrt{D/k}}{D\sqrt{D/n}}=\frac{D^2}k\sqrt{n/k}\le C/\eta_{\rm low},\qquad 1\le D^{.006} . \tag{O.B74a}
\] Finally the terminal reciprocal is
\(O_{\upsilon}(D^{2.1}/n+D^2/k^2)\) by (O.B63), (O.B66) and
\(Z^2\gtrsim L_q\) or the modulus stop. Rescalings cost less than any
fixed inverse power by the deletion estimate. This proves (O.B70).

For (O.B71), (O.B55), (O.B63), (O.B66) give transverse teacher squares
\(y_j^2=q_j^2(1+O_{\upsilon}((1+\log^2D)/D))+O(k^{-100})\) by upper and
lower integration, using the refined start. The complementary
contribution divided by \(B\) is \(O_P(1/D)\) by (O.B56) and Lemma B6
since \(n_o\lesssim n_o(0) B_g^{1/\nu}\) and \(B_g\le B/k\),
\(B_g\ge k^{-C}\). Removing the designated summand costs
\(O_{\upsilon}(D/B)\) in relative terms. Hence
\(Z_{-i}^2/B=L_q/B+O_{\upsilon,P}((1+\log^2D)/D)\), bounded above and
below by constants. No transverse cap or cutoff can intervene before the
designated cap, since \(Z^2\le Z_{-i}^2/\gamma\) and \(b_i\ge c'\) while
waiting. The difference between \(B/Z^2\) and \(B/Z_{-i}^2\) costs
\(O_{\upsilon}(D^2(1+H)/n)\) since the difference is \(U_i B/Z_{-i}^2\)
and \(\int U_i\lesssim1+H\) from (O.B58), also through cap. The other
errors are as in (O.B70), proving (O.B71). These rows have mass at cap
\(\ge k^{-C(\upsilon)}/m\) by (O.B59) as in the proof of (O.B62), since
the transverse maximum square integrates to
\(O_{\upsilon}(\log^2 D/D)\).

The crucial time error is \[
 \sup_{c_{\upsilon} D^2\le n\le Ck} \frac n{D^2} E(n)
 \lesssim_{\upsilon} D^{.995}+D^{.996}+1+H=o(\Delta_{\rm tr}).                       \tag{O.B75}
\] Indeed the first two terms after multiplication are \(\sqrt{n/D}\)
and \(nD^{-1.994}\), and \(n\lesssim k<D^{2.99}\). The extra terminal
cost in (O.B70) gives \(O_{\upsilon}(D^{.1}+n/k^2)=o(\Delta_{\rm tr})\)
in time. After any entry on a good row the continuous threshold
\(Q_i=\xi_i\) has already passed or must pass within this time error if
available through \(T_{\rm cr}\) by (O.B70), \(s_i\le M_i\),
monotonicity and \(x'\gtrsim D^2/n(z)\) forward. Conversely, at the
continuous passage a still waiting uncapped good winner has remaining
reciprocal \(O_{\upsilon}(E(n))\) by (O.B71). Until cap
\(Z^2\lesssim_{\upsilon} n\) using the scale at passage, so (O.B58),
(O.B25) with integrating factor force cap within
\(O_{\upsilon}(n E(n)/D^2)\) unless hit or truncation intervenes. This
argument uses only the history up to the test endpoint. \(\square\)

\subsection{Short records and translation}

Record \(x\) rounded down at spacing \(D^{-3}\) on a time grid from zero
of step \(D^{.998}\) through \(T_{\rm cr}\), writing \(x_w\) for a
record. Freeze the record at \(T_{\rm cr}\). Give each line the
following proposed dates using available records only.

\begin{itemize}
\tightlist
\item
  The time of the first recorded \(Q_i(x_w)\ge\xi_i\), plus
  \(D/(4\beta a_i)\) in time.
\item
  At any record \(w\) with \(r_i(w)=3D^2/(2Q_i(x_w))\le D-3D^{.96}\),
  the date \(w+r_i(w)/(4\beta a_i)\), taking zero denominator as
  infinite.
\end{itemize}

Let \(\mathcal P(t)\) consist of lines whose earliest date exceeds
\(t\), taking a missing date as infinity.

\textbf{Lemma B14 (prediction).} Off the common column exclusions, \[
                   \mathcal P(t+\Delta_{\rm tr})\subset \mathcal U(t)\subset \mathcal P(t-\Delta_{\rm tr})
                   \qquad(0\le t\le T_{\rm cr}).                              \tag{O.B76}
\]

\textbf{Proof.} If the first type of date is already past by
\(\Delta_{\rm tr}\) at time \(t\le T_{\rm cr}\), the unrounded passage
occurred by its record. The good winner has capped by the record plus
\(o(\Delta_{\rm tr})\) if still waiting by Lemma B13. Its mass at cap is
at least \(k^{-C}/m\). The assignment delay \(O(A_c+1)\) and Lemma B8
would give
\(p_i(t)\ge\exp(4\beta a_i(\Delta_{\rm tr}-o(\Delta_{\rm tr}))-O(1+H))\)
under continued waiting, a contradiction.

For the other dates take the bin \(j=\lceil r_i(w)+D^{.96}\rceil\). By
(O.B63), (O.B33) the relevant \(r_i(w)\gtrsim_{\upsilon} D\). Choose
\(c\) smaller than this lower coefficient. For every integer bin from
\(\lceil cD\rceil\) through \(D-D^{.96}\) there are at least
\(m\exp(-j-O(\log D))\) good rows per column with all transverse scores
\(O(\log^2 D)\). Indeed before discards this follows by independence in
a row, normal tails and a binomial lower tail with exponential mean,
then subtract polynomially many discards. Increasing the score by
\(D^{.96}\) lowers the reciprocal threshold by at least a constant times
\(D^{.96}\) since these scores are \(O(D)\). By (O.B71), since
\(E(n)=O_{\upsilon}(D^{.51})\), the bin rows have capped by \(w\) if
still waiting. Sum their cap gains using Lemma B8 and the good-row count
just proved, as in the proof of (O.B62). This forces hit by the proposed
date plus \(O_{\upsilon}(D^{.96}+H+A_c+1)\). Both arguments apply if the
deadline with slack is available.

For the other inclusion consider a hit at \(t\) on a nonexcluded column
\(i\), and its assigned contributors including incoming ones. Each is
good and has an entry on \(i\) by assignment, since otherwise it could
not reach assignment square. Every competing score is \(\le(1-c/2)D\) by
the large score sum with \(\delta_0<c/4\).

For each competing entry while its own line \(j\) waits, apply (O.B70)
to the contributor and (O.B71) to good rows on that line with bin
\(\lceil s_j+5D^{.96}\rceil\). This bin lies below \(D-D^{.96}\) for
large \(d\). Its good rows have capped by that entry, since increasing
the score decreases the threshold by \(\gtrsim D^{.96}\). Thus the
charge at rate \(4\beta a_j\) from entry through that
line\textquotesingle s hit or the contributor endpoint, whichever is
first, is at most \(s_j+O_{\upsilon}(D^{.97})\) in log mass. Indeed once
the assignment delay is available the count and Lemma B8 give
\(C\ge p_j\ge\exp(-\lceil s_j+5D^{.96}\rceil+4\beta a_j\,\text{duration}-O_{\upsilon}(1+H))\)
at the waiting endpoint. A shorter duration is covered by \(O(1+A_c)\).
This uses no winner on the competing column, so also applies there after
a column exclusion.

For scores below \(cD\), the lifted moduli are bounded by constant
multiples of \(|q_i|\) up to negligible errors before cutoff by Lemma B9
and (O.B63), (O.B66). Their direction squares are negligible afterwards
by the cutoff assertion of Lemma B9. Their total fourth-order cost in
(O.B60) is \(O_{\upsilon}(1)\) by \(O_{\upsilon}(D/B)\) for the maximum
square and (O.B63). Each of the bounded number of larger entries costs
\(O_{\upsilon}(1+H)\) while waiting before entry by (O.B58) and the
cutoff bound, and after its hit by the absolute pole deficit integral in
(O.B23). A waiting coordinate below both thresholds at cutoff remains
negligible.

On the destination pay the full rate \(4\beta a_i\) from entry \(z\)
through \(t\), including after assignment. Group contributors by the
score specifications in (O.B67). Multiplying the initial mass bound
\(Ck/m\) by the count cancels the competing charges up to
\(O_{\upsilon}(D^{.97})\) in the logarithm, since only \(O_c(1)\) floors
are restored. More explicitly each group contributes at most \[
 \exp\{-\lfloor s_i\rfloor+\max_{\rm group}4\beta a_i(t-z)+O_{\upsilon}(D^{.97})\}. \tag{O.B77}
\] The hit mass is at least \(.1\), so by the polynomial group count
some contributor satisfies
\(4\beta a_i(t-z)\ge s_i-O_{\upsilon}(D^{.97})\). In particular
\(t-z\gtrsim_{\upsilon} D\).

For \(s_i\ge D-10D^{.96}\) the first recorded passage occurs by
\(z+o(\Delta_{\rm tr})\) by the passage estimate following (O.B75),
since rounding down costs at most \(O(D^{-3} k/D^2)\) ordinary time plus
two grid steps. Since \(D-s_i\le10D^{.96}\) and
\(4\beta a_i(t-z)\ge s_i-O_{\upsilon}(D^{.97})\), the first date is at
most \(t+o(\Delta_{\rm tr})\). Otherwise at the next record after \(z\),
(O.B70) gives \(r_i(w)\le s_i+O_{\upsilon}(D^{.51})\le D-3D^{.96}\), so
the second date works. All records used here exist by the lower bound on
\(t-z\). Nesting extends the assertion to every later test time. At an
incoming endpoint use the same bounds with slack or take limits from
below. This proves (O.B76). \(\square\)

\textbf{Lemma B15 (size of the prediction family).} Consider revelations
with at least one mark per column, at most one per row and every marked
score at most \(2D\). Conditional only on such a revelation, all
possible prediction sets at test times through
\(T_{\rm cr}+10\Delta_{\rm tr}\) belong to a family of log count
\(O_{\upsilon}(D^{.002}\log D+\log k)\). With probability \(1-o(1)\) on
every sample, for every such set \(I\) and each of the two weight
vectors \(h=(1,\ldots,1)\) and \(h=(a_1,\ldots,a_k)\), \[
 \sum_{i\in I} h_i(q_i^2-1)=o(|I|+D^2),\qquad
 \sum_{i\in I\setminus E} h_i q_i^2\ge\sum_{i\in I}h_i-o(|I|+D^2) \tag{O.B78}
\] for arbitrary \(|E|\le C a\log D\).

\textbf{Proof.} The \(\xi_i\) are fixed on the revelation event and the
\(\Lambda_i\) are deterministic. For a test time \(\tau\) retain the
records in \([\tau-L_{\rm rec}D,\tau]\) and one immediately preceding
record if present, with fixed \(L_{\rm rec}>1/(4\beta)+1\). Truncate at
the last available index, also if \(\tau>T_{\rm cr}\). Both qualifying
conditions are monotone in recorded \(x\), and both delays are between
zero and \(D/(4\beta)\). If an earlier record qualified, the extra
preceding one qualifies and its date has already passed. If all records
are old, keep the last one. Thus trimming preserves membership,
including the first passage rule. Future records cannot change the set.
Negative tests give the full set.

There are polynomially many choices for the boundary and truncation
indices by \(t\le k^2\). There are at most \(C D^{.002}+2\) values to
retain, each with at most \(1+C_{\upsilon}'D^4\) possibilities. For each
segment take all its nested sets as the test time varies, at most
\(k+1\) including both sides of ties. This proves the claimed log count
without conditioning on the realized record.

For a fixed family given the marks, the exponential moments in Lemma B12
and a union over \(m\) rows and all sets give centred error
\(O(\sqrt{Dj}+D)\) at size \(j\), using parameter of order
\(\min(1,\sqrt{D/j})\) for \(j>0\). A further subset union with fixed
small exponential parameter bounds the square sum on any \(z\) of these
entries by \(O(z\log(ej/z)+D)\) for \(1\le z\le j\). Restoring marks
costs \(O(D)\). For \(z\le Ca\log D\) this bound is
\(O(D^{1.99}\log^2 D+D)=o(D^2)\), and \(\sqrt{Dj}+D=o(j+D^2)\)
uniformly. This proves (O.B78) even for deletions chosen afterwards.
\(\square\)

\textbf{Lemma B16 (translation).} Estimate (O.B64) holds on all samples
simultaneously.

\textbf{Proof.} If \(T_{\rm cr}<10\Delta_{\rm tr}\), \(T_{\rm cr}'=0\).
Use \(b_i(0)\gtrsim1\) and the teacher norm cut to get
\(L_q(0)\gtrsim k\ge\eta_{\rm low}D^2\). Both integrals vanish.
Otherwise all the following times are available. For
\(t\le T_{\rm cr}'\) put \(w=t+8\Delta_{\rm tr}\). By (O.B76), off the
exceptions \[
              \mathcal U(t+5\Delta_{\rm tr})\subset \mathcal P(t+3\Delta_{\rm tr})\subset \mathcal U(t+\Delta_{\rm tr}). \tag{O.B79}
\] All lines hit by \(t+5\Delta_{\rm tr}\) have age at least
\(3\Delta_{\rm tr}\) at \(w\) and contribute at most
\(Ck/\Delta_{\rm tr}\le CD^{1.991}=o(D^2)\) to \(B(w)\) by the age
bound. Excluded columns cost \(O(a\log D)=o(D^2)\) in \(B\). Other lines
have \(b_i(w)\le a_i+E_+(w)\) with \(\int E_+\lesssim1\),
\(0\le E_+\le C\). Indeed \(b_i-a_i\) on its positive part has damping
at least two and forcing \(C(l_++\mathcal F)\), with favourable
deletions. The lines in the prediction off exceptions have
\(b_i(t)\ge c'\) and \(b_i(t)\ge a_i-E_b(t)-C e^{-c'\Delta_{\rm tr}}\)
by (O.B10) and (O.B24), respectively. Thus with
\(\mathcal P_*=\mathcal P(t+3\Delta_{\rm tr})\), \[
 B(w)\le (1+E_+(w))\sum_{\mathcal P_*}a_i+o(D^2),\quad
 \sum_{\mathcal P_*}a_i\le (1+C E_b(t)+C e^{-c'\Delta_{\rm tr}}) L_q(t)+o(|\mathcal P_*|+D^2). \tag{O.B80}
\] The second bound uses
\(a_i/b_i(t)\le1+C(E_b(t)+e^{-c'\Delta_{\rm tr}})\) on the contributing
set and the lower estimate (O.B78) after removing the excluded columns.
As \(|\mathcal P_*|\le\sum_{\mathcal P_*}a_i\), absorb the relative loss
and then the additive error by \(B(w)\gtrsim_{\upsilon} D^2\). This
gives the floor in (O.B64) and \[
 1/L_q(t)\le [1+o_{\upsilon}(1)+C(E_b(t)+E_+(w))]/B(w). \tag{O.B81}
\] The extra integrated cost is
\(o_{\upsilon}(1/D)+O_{\upsilon}((1+H)/D^2)\) by (O.B63), bounding the
product of envelopes by a constant times their sum. Finally \[
 \int_0^v\frac{dt}{B(t+8\Delta_{\rm tr})}-\int_0^v\frac{dt}{B(t)}
 \le\int_v^{v+8\Delta_{\rm tr}}\frac{ds}{B(s)}
 \le C_{\upsilon}'\Delta_{\rm tr}/D^2=o_{\upsilon}(1/D). \tag{O.B82}
\] This proves (O.B64). \(\square\)

\subsection{Mass budgets and the last lines}

\textbf{Lemma B17 (assignment and omission).} The sum of cumulative
incoming mass at assignments and current unassigned tail mass is
\(o(e^{-10A_c})\). The same bound includes all sampled survivors failing
a proposed grid cut, evaluated on the incoming history.

\textbf{Proof.} Charge each tail row once from reset to its assignment
or the tested endpoint, using the incoming mass. Classify using the
entire available history, including for previously retained rows. Stop
every duration used in the charge at the earlier of the assignment and
the tested endpoint. On nonexceptional rows of level \(w\) first work up
to the first time \(B\le R_{\rm test}w\). Thereafter the log gain is at
most \(O_{R,R_{\rm test}}(\sqrt w)=o(w)\) by the duration estimate after
(O.B62) and bounded potential from (O.F7), (O.B10), (O.B45).

If the crossing occurs at a cut, use the incoming vector up to that cut
and charge the remaining time from there. On the first part
\(L_q\ge(1-\varepsilon)B\), all scores are \(\le w+1\), and the lower
excursion estimate gives \[
 Z^2\ge(1-O_R(\varepsilon+\varepsilon_s+1/R_{\rm test})-o(1))B \tag{O.B83}
\] before cutoff. Count the indices in \(\mathcal J_q\). Coordinates
with scores below \(s_c\) remain bounded multiples up to the additive
allowance by Lemma B9, \(s_c\lambda\le L_0\eta\), and after cutoff are
negligible. Together they cost \(O_R(1)\) in (O.B60) by the maximum
square bound \(C s_c/B\) before cutoff.

On exceptional rows work through \(T_{\rm cr}'\). By (O.B64), (O.B25),
at every waiting endpoint \(v\le T_{\rm cr}'\), \[
 \int_0^v\alpha_i(1/L_q-1/B)\,dt
 \le a_i^2 o_{\upsilon}(1/D)+O_{\upsilon}((1+H)/D^2)=o_{\upsilon}(1/D). \tag{O.B84}
\] Here subtract \(a_i^2\) before bounding the absolute errors. Count
scores \(\ge\omega D\) for sufficiently small fixed
\(\omega=\omega(\upsilon)>0\). All others stay bounded multiples plus
the additive allowance and together cost \(O_{\upsilon}(1)\) by Lemma
B9, (O.B63), (O.B64). Before cutoff
\(Z^2\ge (1-O(\varepsilon_s)-o_{\upsilon}(1))L_q\) by the lower
excursions. Indeed \(D\int_0^{T_{\rm cr}'}dt/L_q=O_{\upsilon}(1)\) and
\(\max_i q_i^2/L_q=O_{\upsilon}(1/D)\). This applies also to the
discarded rows of Lemma B12.

For the mass bound on either class, take the first time a counted
coordinate satisfies \(U_i\ge\rho_1\) or \(|y_i|\ge k\) before cutoff
while waiting. Call this its entry for the mass bound and use both sides
at a jump. Waiting coordinates below both thresholds at cutoff have
negligible square thereafter by Lemma B9. At such entry \(z\), \[
                         \widehat{\mathcal T}_i(z)\ge (1-\epsilon_1)3/(2s_i).          \tag{O.B85}
\] Indeed in (O.B58) use \(6G/U_i\le1+C\rho_1\) before entry, linear
integral \(o(1)\), starting reciprocal \((1+O(\varepsilon_s))3/(2s_i)\)
by (O.B33), and terminal reciprocal at most \(C/(\rho_1 B)+3/k^2\) on
the regular part or \(C(\upsilon)/(\rho_1D^2)+3/k^2\) on the exceptional
part. Relative to \(1/s_i\) these cost
\(O(1/(\rho_1 R_{\rm test}))+o(1)\) or \(o_{\upsilon}(1)\) respectively.
To bound the decrement in (O.B58), remove the linear term by its
integrating factor \(1+O(\lambda)\), using \(\alpha_i>0\) up to entry.

The lower norm estimates and the signed bound above for exceptional rows
control the leading integral by
\((1+O_R(\rho_1+\varepsilon_s+\varepsilon+1/R_{\rm test})+o_{\upsilon}(1))\widehat{\mathcal T}_i(z)+o_{\upsilon}(1/D)\),
with the last error needed only on exceptional rows apart from
negligible forcing and jumps. Take \(\rho_1,\varepsilon_s,\varepsilon\)
sufficiently small and then \(R_{\rm test}\) sufficiently large for the
losses to fit \(\epsilon_1\). This proves (O.B85).

Every counted entry costs \(O_R(1+H)\) while waiting before entry by
(O.B58), the polynomial modulus stop and the cutoff estimate, and after
hit by the learned integral of \(|a_i-p_i|\). From first waiting cap to
assignment or hit it costs \(O_R(1+A_c)\) by cap contraction. Fix
\(\mu_1>0\) with \(R\mu_1<.01\). A counted score \(s_i\le(1-\mu_1)D\)
permits \(j=\lceil(1+4\epsilon_1)s_i\rceil\) in (O.B62) if
\(\epsilon_1,\delta_1\) are small enough. By (O.B85) the strict
threshold holds at entry since
\((1+\epsilon_1)/(1+4\epsilon_1)<1-\epsilon_1\). Up to first cap,
\(J_4(u_i)\le\beta(1-\gamma)^2\), so the additional cost from entry to
cap, hit or endpoint is bounded by \[
 (1-\gamma)^2(1+4\epsilon_1)s_i+C_R(1+H+1/\rho_1+A_c).             \tag{O.B86}
\] This charge can be summed even over overlapping intervals.

At most one higher score is possible. If present on \(i\), pay the
entire fourth-order gain once at rate \(4\beta R\) on the union of the
other counted entries\textquotesingle{} waiting intervals after entry.
By (O.B62) this costs at most \(R(1+4\epsilon_1)(\mu_1+\delta_0)D\) plus
the same type of per-entry errors. Here \(\sum U_j^2\le1\) and the
remaining counted scores sum to at most \((\mu_1+\delta_0)D\).

On the complement up to the first cap or hit of \(i\), when
\(|u_i|\ge k^{-10}\) the angular equation gives \[
 (\log|u_i|)'\ge .9\gamma U_i/6-C_R\left((d_i)_++\max(d_j)_-
      +\sum_{j\ne i}(a_j-p_j)_+ U_j^2+1/B+k^{10}\mathcal E\right). \tag{O.B87}
\] Indeed subtract the direction-square mean in (O.B49). The own term is
at least \(.9(1-U_i)U_i/6\) before cap, the other nonlinear teacher
terms cost at most \(b_0\sum_{j\ne i}(a_j-p_j)_+U_j^2\), and the tangent
discrepancy divided by the modulus costs \(C k^{10}\mathcal E\). Use
(O.B45) for the background. Integrate the log clipped below at \(-10H\),
costing \(O(H)\) on each of at most \(1+\#\text{counted}\) intervals,
with the ignored fourth powers costing at most \(k^{-40}k^2\). The
transverse terms outside the union have only the small-score, pre-entry
and learned costs already bounded. The waiting integral of \((d_i)_+\)
is bounded, and \(\int\max(d_j)_-\lesssim1+H\). Thus the remaining cost
is \(O_R((1+\#\text{counted})(H+1)+1+A_c)\) plus the fixed small-entry
bound, paying the high cap separately. In particular the union cost has
no inverse factor of \(\gamma\).

Choose \(\epsilon_1,\delta_1\) sufficiently small relative to
\(\gamma,\mu_1\) that the bin fits with strict margin and
\(\chi=(1-\gamma)^2(1+4\epsilon_1)<1\). With no high score the leading
gain in (O.B86) is at most \(\chi\) times the sum of counted scores.
With a high score the leading union cost is
\(R(1+4\epsilon_1)(\mu_1+\delta_0)D\), while \(w\ge(1-\mu_1)D-1\) on
that nonexceptional class. Each counted score is at least \(s_c\)
eventually, \(H=o(s_c)\), \(A_c=\alpha s_c\) and \[
 \sum_{\mathcal J_q}s_i\le N_q+|\mathcal J_q|,\qquad
 |\mathcal J_q|\le N_q/(s_c-1). \tag{O.B88}
\] Thus the per-entry costs divided by the score are at most
\(o(1)+C_R\alpha\). On nonexceptional rows \(N_q\le w\) and
\(w\ge s_c/2\) absorbs fixed errors even with an empty counted set. On
exceptional rows use the total score bound \((1+\delta_0)D\) for large
scores. This leaves a fixed saving \(\kappa_R>0\), reserved first with
\(\alpha,\delta_0\) and lower order losses set to zero and then reduced
to allow sufficiently small positive \(\alpha,\delta_0\).

The gain is at most \((1-\kappa_R)w\) on nonexceptional rows and
\((1-\kappa_R)D\) through \(T_{\rm cr}'\) on exceptional rows. The last
strip through \(T_{\rm cr}\) costs \(O_R(\Delta_{\rm tr})=o(D)\), also
if \(T_{\rm cr}'=0\). After a small crossing it costs at most
\(C_R\sqrt \upsilon D+o(D)\) by Lemma B11 and the bounded global
potential. Choose \(\upsilon\) below both \(c\eta_{\rm low}\) from the
choice preceding (O.B63) and the bound giving
\(C_R\sqrt \upsilon<\kappa_R/2\), then choose
\(\omega,c(\upsilon),\delta_0\) as required above. The leading savings
are independent of \(\upsilon\).

With reset masses at most \(Ck/m\) the sum of all charges is bounded by
\[
 Ck\sum_{w\ge s_c/2} e^{-(\kappa_R-2\delta_0)w}+Ck^{21}e^{-\kappa_R D/2}
                    =o(e^{-10A_c}) \tag{O.B89}
\] for \(2\delta_0<\kappa_R/2\) and \(10\alpha<\kappa_R/5\). \(\square\)

\textbf{Lemma B18 (closure).} With probability \(1-o(1)\) the last hit
occurs at a time \(t_f\le k^2\) and all comparison bounds hold to that
time.

\textbf{Proof.} Intersect the simultaneous events above. At reset the
initial tail has negligible mass by Lemma B10, the initial grid test and
the reset mass bound. There are no caps since the sample squares in
direction are \(O(D/k)\). The restriction gives the initial moment
bounds and diffuse support directly. Sampling and initial distances give
the field bound. As in Lemma B7, (O.F9) then gives the rate bounds with
strict slack.

On every continuous prefix allow equality at first contact. Lemmas B3 to
B7 improve the moment, support, field and distance estimates under the
mass budgets. Lemmas B8 to B11 give the lifts and deadlines. Lemmas B12
to B15 give good-row projections, passages, predictions and
concentration. Lemma B16 then proves (O.B64) for all rows on the
shortened interval. Lemma B17 now improves both budgets, paying the last
strip for this endpoint. All the probability bounds cover the choices on
such prefixes without a union over stopping times.

At an assignment event include all candidate injections in the single
charge sum on the left along with past injections and remaining tails. A
hit caused by the jump need not yet be counted. On a simultaneous grid
event include sampled survivors failing the proposed test on the
incoming vector in that same sum. They qualify by their score or by a
bad level at the incoming vector, and their actual trajectories satisfy
the estimates from reset even while retained. Thus the budget is
available before changing membership.

Add the injections first, decreasing \(l\) by twice their total mass and
increasing \(J_0^2\) by at most \(e^{-2A_c}\) times that mass. These
leave \(b_i\) unchanged. Apply the grid cut if still learning, taking
its continuum loss from the incoming bound in Lemma B7. Newly removed
rows are diffuse, so none can require immediate assignment. The distance
square decreases on deletion. The field and rate bounds follow again
from the improved distances, mass and support, and the moment estimates
allow the jumps just bounded. At the last hit freeze membership after
any simultaneous assignments and before any further cut.

There are at most \(m\) assignments, \(k\) first hits and \(1+k^8\) grid
cuts. Thus no test can end learning prematurely, and the two time
exclusions of Lemma B11 force the last hit. In particular those
deadlines apply to a single remaining line regardless of whether its
winner was discarded. \(\square\)

\subsection{Autonomous evolution and exact convergence}

\textbf{Lemma B19 (final comparison).} At time \(t_f+k^{100}\) from
reset the normalized actual residual norm is \(O(k^{-99})\).

\textbf{Proof.} Freeze all memberships and evolve the reference
autonomously. Split each comparison pole among its assigned rows in the
current proportions with the assigned signs. There is no distance jump.
The exact poles remain on their axes by reflection symmetry and have
\(f_i^p=-2V(e_i)\). Put \(B_f=B(t_f)\), \(v=t-t_f\), \(Q_+=s_c/B_f\),
\(\varrho(v)=\mathcal R(t)/\mathcal R(t_f)\) and
\(u_+(v)=\int_0^v\varrho(s)\,ds\). Test individual background and moment
rate errors at \[
 \mathcal F_+(v)=K_+ Q_+/(1+.001v),\qquad 0\le v\le k^{100}. \tag{O.B90}
\] This has integral \(O(K_+ Q_+ H)=o(1)\) since \(B_f\gtrsim S_1 H^2\).
The full horizon fits \(2k^{100}\) and the total error integral is at
most one. Lemmas B3 and B4 continue from reset. The individual
coordinate comparison of (O.B45) continues by log integration. Formula
(O.B26) gives \[
 b_i(t)\asymp\frac{\varrho(v)}{1/b_i(t_f)+u_+(v)} . \tag{O.B91}
\] Thus the teacher squared norm on survivors is
\(\gtrsim B_f\varrho/(1+u_+)\) by the retained sum at \(t_f\) and
\(b_i(t_f)\le C\). Each teacher numerator is
\(\lesssim s_c\varrho/(1+u_+)\), and each complement numerator is
\(O(Dk/d)\) since \(c_o\lesssim k/d\). This is negligible since
\(\varrho\ge k^{-C}\) and \(d\) dominates every fixed power of \(k\).
The maximum direction square is \(O(Q_+)\).

By age and (O.B23), \(\max b_i+n_o+c_o+m_b\lesssim(1+v)^{-1}\) even for
\(m_b\) initially of order one. Apply (O.B32) first to \(L_d/k\), then
to \(|l|\), and finally apply (O.B14) to each \(d_i\) with
\(p_i b_i=O((1+v)^{-1})\). All initial values used are bounded. Also
\(\mathcal F_+\le(1+v)^{-1}\) eventually for each fixed \(K_+\). The
convolution bound after (O.B32) gives \[
 |l|+\max |d_i|+\max |a_i-p_i|+\max b_i+n_o+c_o\lesssim(1+v)^{-1}. \tag{O.B92}
\] By (O.F9) the paired terms are \(O(Q_+/(1+v))\) since
\(k e^{-c/Q_+}\) is smaller than every fixed inverse power of \(k\).
Higher teacher errors on support in (O.F7) have the same size by
(O.B92). All constants are independent of fixed \(K_+\) for sufficiently
large \(d\). This improves (O.B90) for large \(K_+\), including at the
initial time where (O.B45), the individual bound in its proof and the
bounded moments already give these estimates.

The absolute potential and the upper row curvature of
\(-|z|^2\mathcal H(\widehat z)\) are \(O((1+v)^{-1})\) globally. Indeed
for a unit tangent \(\xi\), \(\xi_i^2\le1-u_i^2\) controls the singular
second derivative on the at most four coordinates with \(|u_i|>1/2\). On
the rest sum bounded multiples of \(\xi_i^2\). Values and gradients of
the teacher terms are bounded using \(|J_4'(x)|\le C|x|\) and (O.B92).
For \(-V\) drop the nonpositive projected Hessian and bound values and
gradients by \(C(\max b_i+c_o)\) by covariance Cauchy-Schwarz with the
same derivative estimate. Use (O.B41), splitting segments at zero where
the row gradient is continuous. The integral of the bound is \(O(1+H)\),
preserving polynomial upper and lower surviving lengths.

The pole paths have polynomial variation by (O.F8), (O.B92). These
deterministic bounds supply the final portion of the sampling family in
Lemma B7.

Stop Frobenius distance \(J_0\) on all compared rows and omitted real
mass \(M_u\) at \(e^{-A_c}\) each. The field discrepancy is
\(O(k^C e^{-A_c})\) by sampling and the derivative bound, with
negligible integral through \(k^{100}\). Thus \(M_u\le k^C e^{-10A_c}\)
by (O.F4) and the global potential bound. All compared rows now follow
their respective fields. Apply the square calculation (O.B42) with
global curvature, no jumps and the sampling and omitted errors just
established. Since \(k^{100}(\sqrt k e^{-A_c}+e^{-2A_c})=o(1)\), \[
 J_0^2\le k^C[J_0(t_f)^2+k^{100}(e^{-2D/5}+k^C e^{-20A_c})]. \tag{O.B93}
\] Both stops improve. The reference residual norm at \(v=k^{100}\) is
at most \(C(\sum|a_i-p_i|+B+kn_o)=O(k^{-99})\) by (O.B92). Sampling,
distance and omitted mass add \(o(k^{-100})\). \(\square\)

Together with Lemmas B6 and B18 this proves Proposition B1. The bounds
for the sample counts and the vanishing errors hold for each fixed \(P\)
under (O.B1).

\subsection{Exact convergence}

\textbf{Proof of Theorem 1.} For \(k\le\eta_{\rm low}D^2\) use Lemmas
A11 and A12. Otherwise apply Proposition B1. The elapsed normalized time
is at most \(1+2T+k^{100}\) in the first case and
\(C_b\log d+k^2+k^{100}\) in the second. Returning to original units
multiplies time by \(\pi/(2a_*)\) and gives loss \(a_*^2/\pi\) times the
squared normalized residual norm. Thus by physical time
\(O(\log d+k^{100})\) the loss is \(O(H^2k^{-198})\). This is eventually
below both \(2^{-584}k^{-110}\) and the fixed local loss threshold for
the chosen weight bounds. For \(\kappa=\max(1,c_+,1/c_-)\) apply
Appendix G (G.1) to the original absolute residual \(g_{\rm res}\). This
estimate is for arbitrary finite width, orthonormal teachers and weights
in \([\kappa^{-1},\kappa]\). At small positive residual norm it supplies
a parameter direction with output differential within
\(.8\|g_{\rm res}\|_2\) of the residual and squared length
\(\le C\sqrt k\|g_{\rm res}\|_2\). Pairing with the residual gives \[
 \|\nabla \mathcal L\|\ge c' k^{-1/4}\mathcal L^{3/4}. \tag{O.S4}
\] While loss is positive, \((\mathcal L^{-1/2})'\ge(c')^2 k^{-1/2}/2\)
and \(-(\mathcal L^{1/4})'\ge c' k^{-1/4}\|\dot\Theta\|/4\) in original
time for parameter array \(\Theta\). Zero loss is stationary. Thus the
loss tends to zero and the remaining length is finite, giving parameter
convergence and exact fit everywhere by continuity and Gaussian full
support.

Return now to the linear parameter \(b\) of (O.S3). The odd residual is
linear with vector \(b-b_*+(\sum_j |z_j|z_j-\sum_i\omega_i e_i)/2\). It
vanishes on the paired subspace with \(b\) fixed at its initial value.
The even residual is half the absolute residual for \(y_j=\sqrt2 z_j\),
\(j\le m\). Parity kills the linear gradient. Differentiating one row
with its partner fixed gives
\(\nabla_{y_j} \mathcal L_{\rm abs}/(4\sqrt2)\) by homogeneity of the
row derivative, and the partner gradient is opposite. The derivative of
\(z\mapsto |z|z\) is locally Lipschitz, including at zero, by the length
and direction inequality in Section 2. Thus uniqueness preserves this
paired solution. We have
\(\dot y_j=-\nabla_{y_j}\mathcal L_{\rm abs}/4\) and
\(\mathcal L_{\rm ReLU}=\mathcal L_{\rm abs}/4\), proving the second
assertion. \(\square\)

The bounds on the list enter through \(R\), the scaling bounds on
\(a_*\) and compactness of the empirical laws on a common box. The start
uses \(|\log(S_0/a_*)|=O(1+\log d)\) and \(S_0/a_*\le Cd\). Orthogonal
changes of the completed frame preserve the label law. The probability
estimates therefore hold uniformly for deterministic choices in Theorem
1.

\subsection{Order of choice}

All choices of fixed constants are independent of \(k\). The exponents
in the tests are fixed. In the table \(C,c\) refer to the bounds in the
indicated arguments.

\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.0800}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2800}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.6400}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Order
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Constants
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Choice
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & \(B_0,c_-,c_+,R\) & Fix the data bounds. \\
2 & \(C_{\rm en},K_{\rm rev},c_1\) in Section 4 & Choose the energy
bound, then \((1-\theta)\log K_{\rm rev}>C+3\) in (O.8), then the small
active fraction for (O.11). Use the resulting floors and contraction
bounds. \\
3 & \(s,J,\Delta,\gamma_A,\xi\) in Sections 3 to 6 & Use
\(H^5,H^2,k^{-6}\). Take \(\gamma_A\) small in (O.23b), then
\(0<\xi<1/2\) with \((1-\gamma_A)^2(1+4\xi)<1\). \\
4 & \(\rho,\rho_A,\epsilon,R_0,C_T\) & Choose small squares and
tolerance for (O.20) and (O.23), then large \(R_0\). Take \(C_T\) large
for activation and (O.20). The preceding estimates need only
\(2T\le k/H^{105}\). \\
5 & \(\kappa_A,\zeta\) in Lemma A9 & Reserve a smaller saving than the
leading margin. Take \(0<\zeta<\kappa_A/2\) and enlarge \(R_0\) if
needed for the bad-level estimate in Lemma A9 obtained by applying
(O.20a) to (O.20b). \\
6 & \(C_3,C_4,C_5,C_6,\eta_{\rm low}\) & Use (O.27) through (O.27d),
\(C_6>2(C_5+2C_4+6)\), then \(C_6\sqrt{\eta_{\rm low}}\le1/2\). \\
7 & \(D_*,h_0,h\) & For Proposition B1 fix the box and excursion bounds
of Lemma B3. Require \(2(1+C)h_0<D_*\) just after (O.B19), then
\(Ch<1/2\) after (O.B22). Fix the bounds of Lemmas B4 and B5. \\
8 & \(\gamma_0,\gamma,L_0,c_0\) in Proposition B1 & Use the \(.12\) and
\(.04\) margins in Lemma B8 and fit the smaller cap inside the larger
one after propagation. Take \(L_0\) large by (O.B25), (O.B62) with
\(\epsilon_1<.1\), then \(c_0\) small by (O.B29). \\
9 & \(K,\eta,L_{\rm cut}\) in Proposition B1 & Dominate the individual
bound in Lemma B7. Take \(CK\eta L_0<1/2\) and \(\eta L_0\) small for
Lemma B9 on regular rows. Take \(L_{\rm cut}\) large as specified just
after (O.B57). \\
10 & \(\eta_o,C',C_b\) & Choose the initial restrictions. Under the
coarse ratio and maximum bounds use (O.B37) and teacher growth to leave
half the initial interval. \\
11 & \(\mu_1,\epsilon_1,\delta_1,\kappa_R\) & Take \(R\mu_1<.01\), fit
the bin chosen just before (O.B86) into the range of Lemma B10 and
ensure \(\chi<1\). Reserve a strictly smaller saving than both leading
margins in Lemma B17. \\
12 & \(\rho_1,\varepsilon,\varepsilon_s,R_{\rm test}\) in Proposition B1
& Take the first three small for (O.B62), (O.B85), then the last large
for (O.B85) and Lemma B10. \\
13 & \(\alpha,\upsilon,\omega,c(\upsilon),\delta_0\) & Take \(\alpha\)
small for per-entry costs and \(10\alpha<\kappa_R/5\). Take
\(\upsilon<c\eta_{\rm low}\) with \(C_R\sqrt\upsilon<\kappa_R/2\), then
\(\omega,c(\upsilon)\) small for cubic bounds and bins. Choose
\(\delta_0<c(\upsilon)/4\) small for counts and savings with
\(2\delta_0<\kappa_R/2\). \\
14 & \(K_+\) & Choose a large constant for (O.B90) using (O.B92). \\
15 & \(P\) & Choose any sufficiently large fixed \(P\ge2C_6\) imposing
(O.B36), \(42Rt_bE_0<R/2\), \(C/(\eta_{\rm low}P)\le\varepsilon_s\) in
(O.B33) and the sampling and distance bounds through (O.B42). Take \(d\)
sufficiently large for this fixed \(P\). \\
\end{longtable}
\endgroup

\section{Finite samples, nearly logarithmic \texorpdfstring{$k$}{k}}\label{app:P}
\textbf{Overview.} We compare all perturbed paths with a single
evolution of the even part of the output. At the lower ranks we sample a
deterministic distribution of rows. Near the upper endpoint the
amplification of sampling error could be too large. There we compare
directly with the exact finite flow. A bound on the time until every
teacher line has acquired a fixed amount of mass keeps the integrated
curvature along that flow logarithmic in the dimension. The comparison
uses the whole residual, so it allows opposite rows to separate. Once
the loss is small, a gradient inequality controls it on a full time
interval. A uniform estimate for Gaussian observations then covers both
empirical flows and the linear interpolation of gradient descent.

\subsection{Statement}

\textbf{Theorem 1.} Consider orthonormal teachers and the activations
\(|x|\) and ReLU. Fix \(B_0\ge1\) and \(0<c_-\le c_+<\infty\). For every
sufficiently large fixed \(P\) depending only on these bounds, take \[
\begin{gathered}
 m=\lceil d^P\rceil,\qquad D=\log m,\\
 (\log d)(\log\log d)^{110}\le k\le D^2,\qquad H=\log k .
\end{gathered}\tag{P.1}
\] Logarithms are natural and the rank \(k\) is an integer. Fix
deterministic orthonormal vectors \(e_1,\ldots,e_k\) in \(\mathbb R^d\),
any deterministic list \(\omega_i\in[c_-,c_+]\) including repetitions, a
deterministic \(d^{-B_0}\le S_0\le B_0d\) and any deterministic
\(b_*\in\mathbb R^d\). Take independent \(y_j\sim N(0,S_0 I_d/(md))\)
for \(1\le j\le m\). Write \(x_+=\max(x,0)\). For student parameters
\(\Theta\) the student, teacher and initial rows are \[
\begin{array}{c|c|c}
 f_\Theta(X)&f_*(X)&\text{initial rows}\\ \hline
 \sum_{j=1}^m |z_j|\,|z_j^TX| & \sum_{i=1}^k\omega_i|e_i^TX| & z_j=y_j\\
 b^TX+\sum_{j=1}^{2m}|z_j|(z_j^TX)_+ &
 b_*^TX+\sum_{i=1}^k\omega_i(e_i^TX)_+ & z_j=-z_{m+j}=y_j/\sqrt2\quad(j\le m).
\end{array} \tag{P.2}
\] For ReLU start \(b\) at \(b_{\rm in}=b_*+\frac12\sum_i\omega_i e_i\).
Train all parameters freely in the Euclidean metric. Write
\(L=\frac12\mathbb E(f_\Theta(X)-f_*(X))^2\) for \(X\sim N(0,I_d)\).
Independently of initialization draw an infinite sequence of independent
copies of \(X\) with noiseless teacher outputs. Let \(L_n\) be half the
mean squared error on the first \(n\) observations, kept fixed during a
run. A dot denotes differentiation in physical time \(s\).

Let \(\mathcal D_n\) be the set of gradients of the empirical formula
allowing separate slope choices at zero for every observation and row,
in \([-1,1]\) for absolute values and \([0,1]\) for ReLU. A whole zero
row has derivative zero. We consider two empirical inclusions,
\(\dot\Theta\in-\mathcal D_n\) and the inclusion obtained by replacing
\(\mathcal D_n\) by the closed convex hull of limiting gradients of
\(L_n\) at differentiability points approaching \(\Theta\). An empirical
flow is a locally absolutely continuous path satisfying either inclusion
almost everywhere. A full batch step of size \(h\) subtracts \(h g_n\)
for any \(g_n\in\mathcal D_n\).

For each fixed \(A>0\) there are positive fixed exponents
\(T,H_{\rm err},C_{\rm emp}\) depending only on the data bounds, \(P\)
and \(A\) with the following properties.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  On one initialization event of probability \(1-o(1)\), every
  absolutely continuous path of either model from (P.2) with the
  specified linear start when present, on \([0,d^T]\) satisfying almost
  everywhere \[
\begin{gathered}
 \dot\Theta=-\nabla L+\mathfrak e,\qquad
   |\mathfrak e_j|\le d^{-H_{\rm err}}|z_j|,\\
 |\mathfrak e_b|\le d^{-H_{\rm err}}\quad\text{when present},
\end{gathered}\tag{P.3}
\] has \(L\le d^{-A}\) throughout \([d^T-1,d^T]\). It reaches
  \(L\le 2^{-584}k^{-110}\) for absolute values or one quarter of this
  bound for ReLU within \(O(\log d+k^{100})\) time. Errors may depend on
  the path and separate the pairs. The exact population flows, with zero
  error, converge in parameters to functions agreeing with the teachers
  everywhere.
\item
  With joint probability \(1-o(1)\), simultaneously for both models and
  every integer \(n\ge\lceil d^{C_{\rm emp}}\rceil\), all empirical
  flows from (P.2) with the specified linear start when present have
  \(L\le d^{-A}\) at \(d^T\). Every full batch run from the same
  initialization with \(h=d^{-C_{\rm emp}}\) has this population
  accuracy at index \(\lfloor d^{C_{\rm emp}+T}\rfloor\), counting the
  initial point as index zero. For every finite sample of positive size
  both inclusions admit global solutions and allow continuation at
  finite endpoints. A prescribed single-valued slope flow is covered
  whenever it exists.
\end{enumerate}

For fixed \(P,A\) the supremum of failure probabilities over the stated
deterministic choices, including the rank, tends to zero as
\(d\to\infty\). Events may depend on those choices. Both models use the
same draws. The lower bound on \(P\) is independent of \(k\) and \(A\).

\subsection{Units and regularity}

Use Euclidean lengths, the Frobenius norm on row arrays and the
corresponding product norm on parameters. Sums over \(i\) run over the
teachers and sums over \(j\) over the student rows unless otherwise
specified. Use the Gaussian \(L^2\) norm on scalar outputs and the
Hilbert sum norm when a vector component is included. Operator norms are
induced by these norms. The letters \(C,c\) denote positive bounds which
may change and depend only on the data bounds and previously fixed
constants. Omit the linear parameter and odd component throughout for
absolute values.

Put \(\mu=\sqrt{2/\pi}\), \(\ell=1\) for absolute values and
\(\ell=1/2\) for ReLU, \(a_*=\min_i\omega_i\), \(a_i=\omega_i/a_*\) and
\(R=c_+/c_-\). Thus \(1\le a_i\le R\). For unit \(u\) put
\(\psi_u=|u^TX|/\mu\). Write \(\widehat z=z/|z|\) for \(z\ne0\), with
terms weighted by zero length omitted. Define \(\theta=(Z,\xi_b)\) by
\(Z_j=z_j/\sqrt{a_*}\) and \(\xi_b=(b-b_{\rm in})/\sqrt{a_*}\). Set \[
 \mathcal A(\theta)=\left(\sum_j |Z_j|^2\psi_{\widehat Z_j},
 \frac{\sum_j |Z_j|Z_j+2\xi_b/\sqrt{a_*}}{\mu}\right),\qquad
 \mathcal A_*=\left(\sum_i a_i\psi_{e_i},0\right). \tag{P.4}
\] Denote a differential by \(\mathrm d\) and its adjoint by a
superscript \(*\).

\textbf{Lemma 2 (row derivatives and exact motion).} The output map is
continuously differentiable. For normalized parameter arrays
\(\theta,Y\) let \(\Delta=\theta-Y\) and \(x=\|\Delta\|\). Then \[
 \begin{aligned}
 \|\mathrm d\mathcal A(\theta)\|&\le C(1+\|Z\|),\\
 \|\mathcal A(\theta)-\mathcal A(Y)-\mathrm d\mathcal A(\theta)\Delta\|
 &\le C(\|Z\|^{1/2}x^{3/2}+x^2).
 \end{aligned} \tag{P.5}
\] With a prime denoting differentiation in normalized time \(t\), (P.3)
becomes \[
 \begin{aligned}
 L&=\tfrac12\ell^2\mu^2a_*^2\|\mathcal A-\mathcal A_*\|^2,\qquad
 t=\ell^2\mu^2a_*s,\\
 \theta'&=-\mathrm d\mathcal A(\theta)^*(\mathcal A(\theta)-\mathcal A_*)+E,
 \qquad E=\mathfrak e/(\ell^2\mu^2 a_*^{3/2}).
 \end{aligned} \tag{P.6}
\] The exact flows exist uniquely for all forward times. In normalized
time the exact ReLU rows are the exact absolute rows multiplied by
\(\pm1/\sqrt2\) and \(\xi_b=0\).

\textbf{Proof.} The even feature of a normalized row \(Z_j\) is
\(|Z_j|\,|Z_j^TX|/\mu\). For \(Z_j\ne0\) its derivative along a unit
vector \(w\) is \[
 \mu^{-1}\big[(\widehat{Z_j}^Tw)|Z_j^TX|+|Z_j|\operatorname{sign}(Z_j^TX)w^TX\big]. \tag{P.7}
\] Indeed the pointwise remainder divided by displacement length tends
to zero off a Gaussian null hyperplane and is bounded locally by
\(C(1+|Z_j|)|X|\). Apply dominated convergence to its square. The
derivative norm is at most \(C|Z_j|\), and the feature norm is
\(|Z_j|^2/\mu\), giving derivative zero at zero.

For any nonzero vectors \(z,\tilde z\) one has \[
 |z-\tilde z|^2=(|z|-|\tilde z|)^2+|z||\tilde z|\,|\widehat z-\widehat{\tilde z}|^2 . \tag{P.8}
\] For a displacement \(v\) from \(z=Z_j\) to \(\tilde z=z+v\),
\(|v|<|z|/2\), changes of lengths and directions in (P.7) cost \(C|v|\)
in operator norm. A sign change occurs on planar wedges of angular
fraction equal to the angle divided by \(\pi\), at most half the chord
and hence \(O(|v|/|z|)\). The second moment of \(w^TX\) restricted to
these wedges is at most a constant times their fraction. Indeed the
squared planar projection is bounded by the squared planar radius of
mean two, independent of angle, and the orthogonal projection is
independent of the plane. Collinear directions in this case coincide.
Thus the derivative change costs at most \(C(|v|+\sqrt{|z||v|})\). For
larger displacements the two derivative sizes suffice. The derivative of
\(|z|z\) is \(|z|(I+\widehat z\widehat z^T)\), Lipschitz through zero by
(P.8), and the offset is linear. Integrate along the row segments and
use \(\sum_j |Z_j|^{1/2}|\Delta_j|^{3/2}\le\|Z\|^{1/2}x^{3/2}\). Summing
the derivative bounds by Cauchy-Schwarz proves (P.5).

For ReLU use \(v_+=(|v|+v)/2\). The linear part of the residual has
coefficient \(\zeta=b-b_{\rm in}+\frac12\sum_j|z_j|z_j\). Thus for
residual components \((r_e,r_o)=\mathcal A-\mathcal A_*\) the physical
residual is \(\ell\mu a_*(r_e+r_o^TX)\). Parity gives orthogonality and
the Gaussian linear map is an isometry. This proves the loss identity.
Each parameter scales by the same \(\sqrt{a_*}\), giving physical
gradient
\(\ell^2\mu^2a_*^{3/2}\mathrm d\mathcal A^*(\mathcal A-\mathcal A_*)\)
and hence (P.6).

For local Lipschitz continuity of the even loss gradient use the kernel
of Appendix O Lemma 2, (O.F4) and (O.F5a). For unit vectors \(u,w\) put
\(q=u^Tw\). The kernel is \[
 \langle\psi_u,\psi_w\rangle=1+J(q),\qquad J(q)=\sqrt{1-q^2}+q\arcsin q-1 . \tag{P.9}
\] The value and spherical gradient in \(u\) are bounded and Lipschitz
in both directions. Indeed \(\arcsin q\) is \(\pi/2\) minus spherical
distance, which is bounded by \(\pi/2\) times the chord between its
arguments. The gradient is \(\arcsin(q)(w-qu)\). Each source direction
carries squared length, and the row gradient at the test direction
carries one factor of length by differentiating \(|z|^2\) times the
kernel evaluated at \(\widehat z\). Thus (P.8) gives local Lipschitz
continuity even at zero rows, by paying the smaller length for a
direction change. The odd part has locally Lipschitz gradient by the
derivative formula above. This proves local existence and uniqueness.
Along exact solutions \(L\) decreases, and the residual mean
\(\ell\mu(\sum_j|z_j|^2-\sum_i\omega_i)\) bounds total squared length on
each sublevel. Also \(|\zeta|\le\sqrt{2L}\), bounding the offset there.
This gives global continuation.

At fixed even residual the row gradient is odd and positively
homogeneous of degree one. The proposed pairs reproduce the even output,
cancel in the odd component and have the indicated scaled velocities.
Substitution in (P.6) and uniqueness prove the assertion. The exact ReLU
loss at the corresponding time is divided by four and the physical time
multiplied by four. \(\square\)

\textbf{Lemma 3 (bounds on prefixes).} Write \(S_z=\sum_j|z_j|^2\). On
any available prefix of (P.3), \[
 S_z+|b-b_{\rm in}|\le C(k+\sqrt L),\qquad
 \dot L\le-\tfrac12\|\nabla L\|^2+\tfrac12d^{-2H_{\rm err}}(S_z+1). \tag{P.10}
\] If \(2H_{\rm err}>T+5\), on an initialization event of probability at
least \(1-2/(md)\), every such prefix through physical time at most
\(d^T\) satisfies \[
 S_z+|b-b_{\rm in}|\le Cd,\qquad \|Z\|\le C\sqrt d,\qquad
 \|E\|\le C d^{1/2-H_{\rm err}} . \tag{P.11}
\]

\textbf{Proof.} Use the residual mean and, for ReLU, the bound on
\(|\zeta|\) in Lemma 2, with \(|b-b_{\rm in}|\le|\zeta|+S_z/2\). Pair
(P.3) with the gradient and bound
\(2\langle\nabla L,\mathfrak e\rangle\) by
\(\|\nabla L\|^2+\|\mathfrak e\|^2\). Initially \(S_z/S_0\) in both
models is the same average of \(m\) independent \(\chi_d^2/d\)
variables, with mean one and variance \(2/(md)\) for the average. Take
the event \(S_z(0)\le2S_0\). Then \(L(0)\le Cd^2\) by (P.4) and (P.6).
Up to a first increase by one above \(L(0)\) the first bound of (P.10)
is \(O(d)\), so the possible rise is \(O(d^{T+1-2H_{\rm err}})=o(1)\).
This excludes contact and proves (P.11) by (P.6). \(\square\)

\subsection{Comparison with a prescribed residual}

Let \(\overline{\mathcal A}(t)\) be a reference output with even part a
finite positive mass integral of \(\psi_u\) and odd part zero. Set
\(R_t=\overline{\mathcal A}(t)-\mathcal A_*\). On \([0,t_*]\) let \(Y\)
start at \(\theta(0)\) and solve \(Y'=-\mathrm d\mathcal A(Y)^*R_t\).
Define \[
 N(t)=\|\mathcal A(Y)-\overline{\mathcal A}\|,\qquad
 \mathcal V_t(u)=\langle (R_t)_e,\psi_u\rangle . \tag{P.12}
\] Write \(\nabla_S,\nabla_S^2\) for the spherical gradient and Hessian.
For a twice continuously differentiable potential \(V\) put
\(\|V\|_{(2)}=\sup_u(|V(u)|+|\nabla_S V(u)|+\|\nabla_S^2 V(u)\|)\). Set
\(G(t)=4\|\mathcal V_t\|_{(2)}\). These derivatives exist by (P.9) and
Appendix O (O.F5a). In both uses the reference evolves continuously with
finite mass bounded on the time interval.

\textbf{Lemma 4 (distance estimate).} Suppose \(t_*\le d\) and the
corresponding physical time is at most \(d^T\). On (P.11) stop
\(x=\|\theta-Y\|\) at its first contact with \(d^{-4}\) or at \(t_*\) if
earlier. Then \[
 \sup_{\rm stopped} x^2\le C\exp\left(2\int_0^{t_*}G(t)\,dt\right)
 \left(\int_0^{t_*}N(t)^2\,dt+d^{3-2H_{\rm err}}\right). \tag{P.13}
\] If the right side is below \(d^{-8}\), the endpoint output differs
from \(\overline{\mathcal A}(t_*)\) by at most
\(N(t_*)+C\sqrt d\,\sup x\).

\textbf{Proof.} With \(R_t\) fixed, the row field is the negative
gradient of \(|z|^2\mathcal V_t(\widehat z)\) and the offset field
vanishes. In the radial and tangent splitting the Hessian of
\(|z|^2\mathcal V_t(\widehat z)\) is \[
 \begin{pmatrix}
 2\mathcal V_t&(\nabla_S\mathcal V_t)^T\\
 \nabla_S\mathcal V_t&2\mathcal V_t I+\nabla_S^2\mathcal V_t
 \end{pmatrix}. \tag{P.14}
\] This follows by differentiating
\(|z|(2\mathcal V_t\widehat z+\nabla_S\mathcal V_t)\) as in Appendix O
(O.27a). Integrate on each row segment, splitting at zero since the
gradient tends to zero there. A constant zero segment contributes zero.
The pairing of the prescribed field difference with \(\Delta\) is
therefore at most \(Gx^2\).

Insert the prescribed field at \(\theta\) in (P.6). In the derivative of
\(x^2/2\) the other terms are
\(\langle E,\Delta\rangle-\langle V_1,V_2\rangle\), where
\(V_1=\mathrm d\mathcal A(\theta)\Delta\) and
\(V_2=\mathcal A(\theta)-\overline{\mathcal A}\). Both include the full
odd component when present. Since
\(-2\langle V_1,V_2\rangle\le\|V_1-V_2\|^2\), (P.5) and (P.11) give \[
 (x^2)'\le [2G+(1+t_*)^{-1}+C(\sqrt d\,x+x^2)]x^2
       +CN^2+C(1+t_*)d^{1-2H_{\rm err}} . \tag{P.15}
\] Here \(2x\|E\|\le x^2/(1+t_*)+(1+t_*)\|E\|^2\). The integral of the
bracket apart from \(2G\) is at most
\(1+Cd(\sqrt d\,d^{-4}+d^{-8})\le2\). Integrating with the scalar
integrating factor from \(x(0)=0\) proves (P.13), extending the
nonnegative integrals to the whole reference. If contact is excluded,
the segment at the endpoint has row norm at most \(C\sqrt d+x\) by
(P.11). Integrate the derivative bound in (P.5) along it and add
\(N(t_*)\). \(\square\)

\subsection{Sampling the continuum}

Put \(U=\log d+\sqrt k\).

\textbf{Lemma 5 (lower ranks).} There is \(K\ge1\) depending only on the
data bounds such that, for fixed \(P\) in (P.1), a deterministic
reference and endpoint satisfy \[
 t_*\le1+2C_T U+k^{100},\qquad \|R_{t_*}\|\le C H k^{-99},\qquad
 \int_0^{t_*}G(t)\,dt\le C U . \tag{P.16}
\] Here \(C_T\) and the curvature constant are independent of \(P\).
Suppose \(T>101\) and \(2H_{\rm err}>T+5\). On the event of Lemma 3,
apart from a further exceptional set of probability at most \(1/d\), we
have \[
 \sup_{\rm stopped}x^2+N(t_*)^2\le e^{KU}(e^{-D}+d^{-2H_{\rm err}}) . \tag{P.17}
\]

\textbf{Proof.} Use the true continuum of Appendix O Lemmas A1, A10 and
A11. Its initial directions are uniform on the sphere and squared
lengths are \(S_0/a_*\). The entire distribution follows its own field,
including labels removed from auxiliary sets. Take its integral output
with zero odd part. The time in (P.6) for the absolute model agrees with
the units of Appendix O Lemma 2, (O.F4). Its (O.A0c) gives the time
scale \(C_T U\) after the initial unit. Appendix O Lemma A11 gives a
deterministic endpoint within \(2C_T U+k^{100}\) of that unit, with the
stated norm by averaging Appendix O (O.25) on the last interval.
Equation (O.27) of Appendix O in the proof of Appendix O Lemma A12
bounds the integral of the global potential and its first two spherical
derivatives through that endpoint. Its proof uses Appendix O Lemma A1
before reset, the moment bounds during learning and (O.25) and (O.26) of
that file on the extension. It is independent of the width condition for
the finite sample conclusion of Appendix O Lemma A12.

These estimates hold at or above the lower endpoint in (P.1) for
\(k\le C_0(\log d)^2\) with any fixed \(C_0\). In particular the
coefficient in Appendix O (O.27) is independent of \(C_0\). For the time
scale in (O.A0c), eventually \(H\le3\log\log d\) and \[
 \frac{k}{U}\ge\tfrac12\min(k/\log d,\sqrt k)\ge c H^{110}. \tag{P.18}
\] Thus the required \(2C_T U\le k/H^{105}\) holds for each fixed
\(C_T\) of the continuum argument. Take \(C_0=(P+1)^2\). The onset can
depend on \(P\). This gives (P.16) and \(t_*\le d\) eventually.

For each \(y_j\) take its direction and \(\rho_j=m|y_j|^2/S_0\). The
directions are independent and uniform, independent of the radial
factors, which are independent with law \(\chi_d^2/d\). In \(Y\)
multiply the transported continuum row for this direction by
\(\sqrt{\rho_j/m}\). For ReLU take its two copies with further factors
\(\pm1/\sqrt2\) and set \(\xi_b=0\). Homogeneity as in Lemma 2 gives the
prescribed equation and the same start as \(\theta\). The two copies
form one draw. Their even contributions sum to that of the original row
and their odd contributions cancel.

The derivative of the logarithm of the squared length of an unscaled row
is \(-4\mathcal V_t(u)\) by the radial gradient formula in Lemma 4. Its
squared length is bounded by
\((S_0/a_*)\allowbreak\exp(4\int_0^{t_*}\sup|\mathcal V_t|\,dt)\le e^{CU}\). The
sampled output is an average of independent even features weighted by
\(\rho_j\) with mean equal to the reference, since
\(\mathbb E\rho_j=1\). The second moment of each summand before
averaging is at most \(3e^{2CU}/\mu^2\) since
\(\mathbb E\rho_j^2=1+2/d\) and \(\|\psi_u\|=1/\mu\). Centred cross
terms vanish. Integrating the second moment and including the
deterministic endpoint gives \[
 \mathbb E\left[N(t_*)^2+\int_0^{t_*}N(t)^2\,dt\right]
 \le C(1+t_*)e^{CU}/m . \tag{P.19}
\] Markov\textquotesingle s inequality with factor \(d\) and (P.13) give
(P.17), absorbing fixed constants and powers of \(d\) using
\(U\ge\log d\). This choice of \(K\) uses no bound depending on \(P\).
\(\square\)

Set \[
 M=K+20,\qquad \eta=1/(4M^2),\qquad P\ge2M . \tag{P.20}
\] For \(k\le\eta D^2\), \(MU\le MD/P+M\sqrt\eta D\le D\). Also
\(U\le(P+2)\log d\) eventually. Thus if \(2H_{\rm err}>K(P+2)+20\), the
two terms in (P.17) are each at most \(d^{-20}\). This excludes contact
and the endpoint output error is \(O(d^{-19/2})=o(k^{-100})\) by Lemma
4.

\subsection{Curvature of the exact finite flow}

\textbf{Lemma 6 (two estimates for potentials).} For a positive
direction measure \(\nu\) of finite mass put \(Q=\int ww^T\,d\nu(w)\).
Then \[
 \left\|\int J(\,\cdot\,^Tw)\,d\nu(w)\right\|_{(2)}
 \le C\|Q\| . \tag{P.21}
\] For two even outputs that are positive mass integrals of \(\psi_w\),
let \(\epsilon\) be their Gaussian \(L^2\) distance and \(K_m\ge1\) an
upper bound on the sum of their masses. If their potentials against the
same target are \(V,\widetilde V\), then \[
 \|V-\widetilde V\|_{(2)}\le C(\epsilon+\sqrt{K_m\epsilon}). \tag{P.22}
\]

\textbf{Proof.} In (P.9), \(|J(q)|\le Cq^2\) and \(|J'(q)|\le C|q|\).
The value is bounded by \(Cu^TQu\) and the derivative on a unit tangent
\(\xi\) by \(C\sqrt{u^TQu\,\xi^TQ\xi}\). The second derivative on the
great circle with this initial tangent is \[
 \frac{(\xi^Tw)^2}{\sqrt{1-q^2}}-q\arcsin q,\qquad q=u^Tw . \tag{P.23}
\] Indeed \(q''=-q\) along the circle. The quotient tends to zero at the
poles since \((\xi^Tw)^2\le1-q^2\), giving the continuous second
derivative there. For \(|q|\le1/2\) bound the quotient by
\(2(\xi^Tw)^2\), and otherwise by one on a set of mass at most
\(4u^TQu\). The other term costs \(Cq^2\). This proves (P.21) by the
quadratic form characterization of the symmetric Hessian norm.

The potential difference and its tangent derivatives are bounded by
\(C\epsilon\) by testing with \(\psi_u\) and
\(\operatorname{sign}(u^TX)\xi^TX/\mu\). Along a unit speed great circle
(P.23) is Lipschitz with universal constant. Indeed its quotient is the
tangent quadratic form of \(vv^T/|v|\) for \(v=w-qu\). This matrix is
Lipschitz through zero by (P.8), and \(v\) and the tangent have bounded
speed. The other term uses the spherical distance formula for
\(\arcsin q\). The second derivative of the difference therefore has
Lipschitz constant \(CK_m\). The difference quotient of its first
derivative over length \(r\le1\) bounds the initial second derivative in
modulus by \(C(\epsilon/r+K_m r)\). Take
\(r=\min(1,\sqrt{\epsilon/K_m})\) for \(\epsilon>0\). For \(\epsilon=0\)
the two potentials coincide. This proves (P.22). \(\square\)

\textbf{Lemma 7 (upper ranks).} Fix \(\eta\) as in (P.20) and take \(P\)
sufficiently large in terms of \(\eta\) and the data bounds. Suppose
\(\eta D^2\le k\le D^2\). Use the exact finite flow as \(Y\) and set
\(\overline{\mathcal A}=\mathcal A(Y)\). With probability \(1-o(1)\)
there is an endpoint, possibly random, with \[
\begin{gathered}
 N\equiv0,\qquad t_*\le C_{\eta,P}\log d+k^{100}\le d,\\
 \|R_{t_*}\|\le Ck^{-99},\qquad \int_0^{t_*}G(t)\,dt\le C_{\eta,P}\log d .
\end{gathered}\tag{P.24}
\]

\textbf{Proof.} By Lemma 2 it suffices to study the exact absolute flow.
Use the joint event in the proof of Appendix O Proposition B1, with its
lower factor \(\eta_{\rm low}=\eta\). Its range (O.B1) includes this
entire interval since \(D^2<D^{2.99}\) eventually. The normalized initial rows are exactly those of Appendix
O Lemma B6, since \(\sqrt{md/S_0}\,y_j\) are independent standard
Gaussian vectors. We use the intermediate estimates of Appendix O Lemmas
B6, B7, B18 and B19 to control the curvature of this finite flow.

The auxiliary output used in those lemmas consists of a background
integral of \(\psi_w\) and masses \(p_i\) at the teacher lines, called
poles. The positive background measure \(\nu\) weights directions by
squared length and is invariant under coordinate reflections in a
completed teacher frame and permutations of the complementary
coordinates. This follows from the symmetric restrictions and evolution
of Appendix O Lemmas B6 and B7. Write \(\mathbb S^{d-1}\) for the unit
sphere. For the moments of (O.F6) put \[
 \begin{aligned}
 B_i&=\int(e_i^Tw)^2\,d\nu(w),\qquad B=\sum_i B_i,\qquad
 c_o=\frac{\nu(\mathbb S^{d-1})-B}{d-k},\\
 S&=\nu(\mathbb S^{d-1})+\sum_i p_i,\qquad
 \Lambda=2\left(\sum_i a_i-S\right).
 \end{aligned} \tag{P.25}
\] In (P.1) we have \(k<d\) eventually. The symbols \(B_i\) and
\(\Lambda\) denote respectively \(b_i\) and \(l\) of (O.F6). Let
\(\mathcal H\) be the inner product of the auxiliary output minus the
target with \(\psi_u\), as a function of \(u\). Its constant kernel
contribution is \(-\Lambda/2\). For the nonconstant kernel apply (P.21)
to the background and separately to the positive and negative parts of
the measure with masses \(p_i-a_i\) at \(e_i\). Each of the last two
second moment matrices has norm at most \(\max_i|p_i-a_i|\). All three
matrices are diagonal, so the triangle inequality gives \[
 \|\mathcal H\|_{(2)}\le
 C\left(|\Lambda|+\max_i B_i+c_o+\max_i|p_i-a_i|\right). \tag{P.26}
\] Keeping the constant contribution together avoids summing absolute
mass errors in that term. Let \(\epsilon\) be the norm of the difference
between the exact finite output and the auxiliary output. We apply
(P.22) to pass from (P.26) to \(\mathcal V_t\). This \(\epsilon\) enters
only the curvature estimate. The comparison in Lemma 4 has \(N=0\).

\textbf{Up to reset.} Appendix O Lemma B6 uses a restricted Gaussian
background with no poles until \(t_b=C_b\log d\). Its (O.B38) controls
the integral of \(|\Lambda|\) and the maximum of the absolute
deviations, which are \(B_i-a_i\) on the teachers and \(c_o\) on the
complement. Thus (P.26) integrates to \(O(\log d)\), adding at most
\(CRt_b\). The auxiliary mass is \(O(d)\) by the mass bound between
(O.B35) and (O.B36) in Appendix O Lemma B6, and the exact mass is
\(O(d)\) by (P.10) on the initial mass event. We intersect with that
event throughout.

For the initial score cutoff \(\eta_o>0\) of Appendix O Lemma B6,
throughout this interval \[
 \epsilon\le d^{C_1}\big(e^{-0.7\eta_o D}+e^{-D/4}\big) . \tag{P.27}
\] Indeed in the comparison proving (O.B42) in Appendix O Lemma B6, the
sampled background output differs from its integral by at most
\(e^{-D/4}\) uniformly in time. Omitted actual mass is at most
\(d^C e^{-0.7\eta_oD}\). The integrated distance estimate following
(O.B42) bounds the Frobenius distance on retained rows by \(d^C\) times
the sum of those errors. The sampled comparison mass is \(O(d)\) by its
output mean, since \(\mathbb E\psi_u=1\). Hence the row distance costs
at most \(C\sqrt d\) times that distance in output norm by (P.5), and
the omitted output costs at most its mass divided by \(\mu\). This gives
(P.27). The powers of \(d\) in the comparison of Appendix O Lemma B6 are
independent of large \(P\) for fixed lower factor, as required in
choosing \(C_1\). Impose \(P\min(0.7\eta_o,1/4)>C_1+7\). Then
\(\epsilon\le d^{-6}\) and (P.22) adds only \(O(d^{-5/2}\log d)\) to the
integrated bound.

\textbf{From reset to the last hit.} Measure elapsed time from \(t_b\)
by \(\tau\). The comparison of Appendix O Lemma B7, (O.B43) to (O.B45),
restricts the background further at reset and makes subsequent grid
deletions. The retained labels evolve in the auxiliary field. Let
\(A_c\) and \(s_c\) be the assignment exponent and score threshold of
(O.B43), both fixed positive multiples of \(\lfloor H^{3/2}\rfloor\).
The coefficient denoted by \(\eta\) in (O.B43) is chosen separately from
our \(\eta\), which stands for \(\eta_{\rm low}\) in (O.B1). An excluded
sampled row is assigned when its direction first has chord distance at
most \(e^{-A_c}\) from a signed teacher direction. Assigned comparison
rows point along the signed axes with their actual radii. Their total
squared lengths on each line give \(p_i\). A line waits until its first
hit, when \(p_i\ge1/10\) for the first time, as defined after (O.F8) and
used in Appendix O Lemma B3. Denote the last hit time from reset by
\(t_f\). Appendix O Lemma B18 gives \(t_f\le k^2\) and the comparison
bounds up to that time. They include incoming limits, simultaneous
assignments before a grid deletion and freezing after the last
assignments before any further deletion. The exact rows always follow
the original equation.

By Appendix O Lemma B3, (O.B10), \(|\Lambda|+\max_i(B_i+p_i)+c_o\le C\),
so (P.26) is bounded and \(S=O(k)\). The uniform sampling estimate
between (O.B50) and (O.B51) in Appendix O Lemma B7 bounds the sampled
background output error by \(e^{-D/5}\) even on the histories selected
by the sample. This includes the choice of endpoint side at a cut.
Adding the same poles leaves that bound unchanged. The mean of the
sampled output therefore bounds the total sampled comparison mass by
\(O(k)\). By the tests of Appendix O Lemma B7 following (O.B44), closed
in Appendix O Lemma B18, the joint Frobenius distance on compared rows
is at most \(e^{-3A_c}\) and the unassigned excluded mass at most
\(e^{-10A_c}\). Thus the actual mass is \(O(k)\) as well. Integration of
(P.5) on the compared segment gives \[
 \epsilon\le e^{-D/5}+C\sqrt k\,e^{-3A_c}+C e^{-10A_c}. \tag{P.28}
\] With \(K_m=O(k)\), (P.22) adds \(o(1)\) pointwise.

We need a shorter duration than \(k^2\). Define, for a line waiting
through \(v\), \[
 \mathcal T_i(v)=\int_0^v\frac{(a_i-p_i(\tau))B_i(\tau)}{B(\tau)}\,d\tau
 \ \ge\ c_{\rm w}v/k . \tag{P.29}
\] This is the clock in Appendix O Lemma B11, since the clock
\(\lambda\) defined before Appendix O Lemma B4 is \(\int d\tau/B\). Its
numerator is bounded below by a positive constant by (O.B25), and
\(B\le Ck\) by (O.B10). For the fixed bin margin \(0<\delta_1<0.1\) of
Appendix O Lemma B10 the index \(j_0=\lfloor 0.8D\rfloor\) lies between
\(s_c\) and \((1-\delta_1)D\) since \(s_c=o(D)\). Put \(v=C_2 k/D\). For
the fixed tolerance \(\epsilon_1\) and square threshold \(\rho_1>0\) of
Appendix O Lemma B11 take \(c_{\rm w}C_2>3(1+\epsilon_1)/(2\cdot0.79)\).
If \(t_f>v\), a last line satisfies
\(\mathcal T_i(v)>(1+\epsilon_1)3/(2j_0)\) eventually. By (O.B62), with
\(\beta=\pi/2-3/2>0\), \[
 4\beta a_i(\tau-v)\le j_0+C_R(H+1/\rho_1+A_c+1)
 \quad(v\le\tau<t_f). \tag{P.30}
\] Take the incoming limit, including when an assignment causes the hit.
Together with the case \(t_f\le v\) this yields \(t_f=O(k/D+D)=O(D)\)
since \(k\le D^2\). Thus the whole integral on this interval is
\(O(D)\).

\textbf{After the last hit.} Appendix O Lemma B19 freezes memberships
and evolves the auxiliary background and poles autonomously. Each pole
is split among its assigned rows in the current proportions with their
assigned signs. There is no jump in the distance, and subsequent
comparison radii may differ from actual radii. For elapsed time \(v\)
after the last hit, (O.B92) bounds (P.26) by \(C/(1+v)\) and gives
\(S=O(k)\). The sampling family of Appendix O Lemma B7 includes this
continuation by the curvature and variation estimates between (O.B92)
and (O.B93) in Appendix O Lemma B19. The two bounds proved at (O.B93)
keep the compared distance and omitted actual mass each at most
\(e^{-A_c}\). The mean and segment argument of (P.28) now gives \[
 K_m=O(k),\qquad \epsilon\le e^{-D/5}+C(1+\sqrt k)e^{-A_c},
 \qquad 0\le v\le k^{100}. \tag{P.31}
\] Since \(A_c/H\) and \(D/H\) both tend to infinity, even
\(k^{100}(\epsilon+\sqrt{k\epsilon})=o(1)\). The main integral is
\(O(1+H)\). Appendix O Lemma B19 gives the actual endpoint residual norm
\(O(k^{-99})\) at \(t_*=t_b+t_f+k^{100}\). Combining the three intervals
and using \(D\le(P+1)\log d\) eventually proves (P.24). \(\square\)

\textbf{Corollary 8 (entry).} For fixed \(P\) satisfying (P.20) and
Lemma 7, there is \(K_1\) depending only on the data bounds and previous
choices including \(P\) such that if \[
 T>101,\qquad 2H_{\rm err}>\max\{T+5,K(P+2)+20,K_1+20\}, \tag{P.32}
\] then on one initialization event of probability \(1-o(1)\) every path
of (P.3) from the stated start satisfies \(L\le C H^2 k^{-198}\) by
physical time \(O(\log d+k^{100})\).

\textbf{Proof.} For \(k\le\eta D^2\) use Lemma 5 and (P.20). Otherwise
use Lemma 7. Both normalized endpoints correspond to physical times
inside the horizon by (P.6). In the second case (P.13) is at most
\(d^{K_1-2H_{\rm err}}\), for example with \(K_1=4+2C_{\eta,P}\) using
the integral constant in (P.24). This excludes contact and costs
\(O(d^{-19/2})\) in output. In either case the normalized residual norm
is at most \(CHk^{-99}\) since \(k\le D^2\). Apply (P.6). The events
involve only the initial mass and the respective reference, and the
endpoint in normalized time is common to both models and all errors.
Since \(H^2 k^{-88}\to0\), this gives both entry levels of Theorem 1.
\(\square\)

\subsection{Accuracy in physical time}

\textbf{Lemma 9 (small loss).} There are \(c_*,c_g>0\) depending only on
the weight bounds such that for both models at any finite width and
\(1\le k\le d\), \[
 \|\nabla L\|\ge c_g k^{-3/4}L^{3/4}\qquad (L\le c_*). \tag{P.33}
\] Under (P.32), if also \[
 T>1+3(1+A)/2,\qquad H_{\rm err}>2+3(1+A)/4, \tag{P.34}
\] then on the event of Corollary 8 every path of Theorem 1 satisfying
(P.3) has loss at most \(d^{-A}/2\) throughout \([d^T-1,d^T]\). On this
event the exact flows from the stated starts converge in parameters to
exact fits.

\textbf{Proof.} Write \(L_e\) for the physical absolute loss on the
given rows and \(\delta=\sqrt{2L_e}\) for the norm of its output
residual \(g_e\). For \(\kappa=\max(1,c_+,1/c_-)\) the weights are in
\([\kappa^{-1},\kappa]\). By Appendix G (G.1), for \(0<\delta\le c_0\)
with \(c_0\) depending only on \(\kappa\), there is a row direction of
norm at most \(Ck^{1/4}\delta^{1/2}\) whose output differential differs
from \(g_e\) by at most \(0.8\delta\). Pairing with \(g_e\) gives at
least \(0.2\delta^2\), hence \(\|\nabla L_e\|\ge c k^{-1/4}L_e^{3/4}\),
also true at zero.

For ReLU, by parity and the coefficient \(\zeta\) in Lemma 2, \[
 L=L_e/4+|\zeta|^2/2,\qquad \nabla_b L=\zeta,\qquad
 \|\nabla L_e\|/4\le(1+\sqrt{S_z})\|\nabla L\| . \tag{P.35}
\] Indeed the row differential of \(|z|z/2\) has norm at most \(|z|\),
so the stacked odd gradient costs at most \(\sqrt{S_z}|\zeta|\). Take
\(c_*=\min(c_0^2/8,1/2)\). Then \(\delta\le c_0\), \(S_z\le Ck\) by
(P.10), and \(|\zeta|\le1\) when present. Subadditivity gives
\(L^{3/4}\le L_e^{3/4}+|\zeta|\) for ReLU, proving (P.33) by (P.35). For
absolute values weaken \(k^{-1/4}\) to \(k^{-3/4}\).

The entry bound is below \(c_*/2\) eventually. Put
\(a_{\rm acc}=d^{-A}/2\). On \(a_{\rm acc}\le L\le c_*\), (P.3), (P.10),
(P.33) and (P.34) imply \[
\begin{gathered}
 \|\mathfrak e\|\le Cd^{1/2-H_{\rm err}}
 \le \tfrac12 c_g d^{-3/4}a_{\rm acc}^{3/4}\le\tfrac12\|\nabla L\|,
 \\
 \dot L\le-\tfrac12\|\nabla L\|^2\le-c d^{-3(1+A)/2}.
\end{gathered}\tag{P.36}
\] Integration inside this band excludes escape through \(c_*\) and
gives descent to \(a_{\rm acc}\) within \(O(d^{3(1+A)/2})\) additional
time if needed. From a value at or below \(a_{\rm acc}\), an open
excursion above it would start at equality. Integration from that left
endpoint to an interior point before reaching \(c_*\) contradicts
(P.36). Entry and descent together take \(o(d^T)\) time by (P.32) and
(P.34).

For an exact flow the loss is nonincreasing. After entry, as long as
\(L>0\), \[
 \frac{d}{ds}L^{-1/2}\ge\tfrac12 c_g^2 k^{-3/2},\qquad
 -\frac{d}{ds}L^{1/4}\ge\tfrac14 c_g k^{-3/4}\|\dot\Theta\| . \tag{P.37}
\] These follow from \(\dot L=-\|\nabla L\|^2\) and (P.33). At zero loss
the flow is stationary by uniqueness. Thus the loss tends to zero and
the remaining length is finite, giving a parameter limit of zero loss by
continuity. The limiting function and teacher are continuous and the
Gaussian law has full support, so they agree everywhere. This proves
part 1. \(\square\)

\subsection{Empirical solutions and a common observation event}

\textbf{Lemma 10 (continuation).} For every finite sample of positive
size both empirical inclusions have global solutions from any starting
point. Every solution can be continued at any finite terminal time.

\textbf{Proof.} We give the argument of Appendix K Lemma 13 for the
present models. Discard zero inputs from the arrangement of
preactivation hyperplanes since they contribute zero loss and gradient,
keeping the divisor \(n\). On an open cell of this finite arrangement
all signs are fixed. Its gradient formula extends continuously to the
closure. For the row feature \(|z|F(z^TX)\) with either activation, take
\(z\ne0\), \(u=\widehat z\) and a unit vector \(w\). The derivative
along \(w\) when \(u^TX\ne0\), and the linear form evaluated on \(w\)
for a chosen slope when \(u^TX=0\), are given by \[
 |z|[(u^Tw)F(u^TX)+(w^TX)\sigma(u^TX)] , \tag{P.38}
\] where \(\sigma\) is the corresponding slope. Its modulus is bounded
by \(2|z||X|\) and the derivative at a whole zero row vanishes. At a
face the limiting formulas use the incident slopes. At a
differentiability point on the face each incident value agrees with the
gradient, since on an open cone of directions into that cell the
directional derivatives agree, determining a linear functional. Thus
every limiting gradient is incident by passage to a fixed cell
subsequence, and each incident value is approached from the interior.

The smaller gradient set is consequently the convex hull of finitely
many incident values. Incidence is closed for each cell, so limits of
convergent convex combinations lie in the set at the limit point by
compactness of the coefficient simplex. For \(\mathcal D_n\) the slope
graphs are closed and the slope values are bounded, and the gradient at
a given parameter is affine in the slopes. Taking subsequences of the
slopes and using (P.38) at vanishing rows gives closed graph here as
well. This set contains all incident values and their convex hull. Both
negative velocity sets are locally bounded, nonempty, compact and convex
valued, and upper semicontinuous by closed graph and local boundedness.

For either inclusion take a closed ball around the start and a uniform
bound on speeds there. Choose a positive time so short that the speed
bound times the duration is less than the radius. Form Euler polygons
with mesh tending to zero, choosing velocities at the left endpoints.
They stay in the ball and a subsequence converges uniformly by
equicontinuity. At each time of the limit path, upper semicontinuity
places all nearby polygon velocities for sufficiently fine meshes in the
velocity set there enlarged by any given closed ball of positive radius
about zero. This enlargement is closed and convex. It therefore contains
the averaged velocities and then the limit difference quotients over
sufficiently short intervals. Differentiate the Lipschitz limit almost
everywhere and shrink the enlargement to obtain a local solution.

Along a solution each scalar preactivation has derivative zero almost
everywhere on its zero set, by differentiability at almost every point
and the difference quotients along accumulating zeros. There are
finitely many preactivations. Thus the chain rule gives the same
derivative of \(L_n\) using every allowed slope almost everywhere,
including at zero rows by the quadratic size of their features. The loss
is locally absolutely continuous along the path by local Lipschitz
continuity. Pairing with the chosen velocity yields \[
 \dot L_n=-\|\dot\Theta\|^2,\qquad
 \int_{s_1}^{s_2}\|\dot\Theta\|\,ds\le\sqrt{(s_2-s_1)L_n(0)}
 \quad(0\le s_1\le s_2). \tag{P.39}
\] This gives a limit at a finite endpoint and hence continuation by
local existence. On any fixed finite horizon the length bound confines
the solution to a compact ball, so the local construction on a slightly
larger ball gives a common positive continuation time there. This yields
global solutions. \(\square\)

\textbf{Lemma 11 (all prefixes).} Fix \(K_s>H_{\rm err}+10\) and put
\(n_0=\lceil d^{2K_s+16}\rceil\). With probability \(1-o(1)\) over the
observations, for every \(n\ge n_0\) the empirical means of \[
 F(u^TX)(w^TX)\sigma(v^TX),\quad
 F(t)\in\{|t|,t_+,t\},\qquad
 \sigma\in\{\operatorname{sign},{\bf1}_{(0,\infty)},1\} \tag{P.40}
\] differ from expectations by at most \(d^{-K_s}\) simultaneously for
all unit \(u,v,w\) and all permitted choices at kinks. The functions are
fixed for a test, with kink slopes allowed to vary by observation.

\textbf{Proof.} We prove the estimate of Appendix K (K.73) and (K.74)
independently of rank. A fixed unit direction has zero population
probability of a kink. Truncate at \(|X|\le d\), using the common
discarded envelope \(U_X=|X|^2{\bf1}_{|X|>d}\). The moment generating
function \((1-2t)^{-d/2}\) of \(|X|^2\) and its first two derivatives at
\(t=1/4\), multiplied by \(e^{-d^2/4}\), give
\(\mathbb E U_X+\mathbb E U_X^2\le e^{-c d^2}\) eventually.

Set \(r_s=d^{-K_s-4}\). For each integer \(j\ge0\) consider the centred
partial sums of the envelope through \(2^{j+1}n_0\). The probability
that the absolute sum ever reaches \(2^jn_0 r_s\) is at most
\(2^{j+1}n_0\mathbb E U_X^2/(2^jn_0r_s)^2\). Indeed condition on each
first crossing, for which the future increments are independent and
centred, so the expected terminal square on the crossing event dominates
the squared threshold times its probability. Summing costs at most
\(4\mathbb E U_X^2/(n_0r_s^2)=o(1)\). On the complementary event every
discarded average for \(n\ge n_0\) is bounded in absolute value by
\(\mathbb E U_X+r_s\).

Take a Euclidean sphere net of mesh \(\delta_s=d^{-2K_s-12}\) with at
most \((1+2/\delta_s)^d\) points, by packing disjoint balls of radius
\(\delta_s/2\) about a maximal separated set. Use fixed slopes on the
net. On the truncated ball, replacing the three directions by nearest
net points costs at most \[
 C\delta_s d^2+2d^2{\bf1}_{|v_{\rm net}^TX|\le d\delta_s}. \tag{P.41}
\] The first two factors in (P.40) are Lipschitz in the projections. A
change of sign or a kink at the chosen direction requires the indicated
band, whose probability is \(O(d\delta_s)\) by the normal density. This
covers data dependent slope choices.

For truncated products bounded by \(d^2\) and band indicators,
Hoeffding\textquotesingle s inequality at tolerance \(r_s\) and a union
over all net tests and prefixes cost at most \[
 C(1+2/\delta_s)^{3d}
 \frac{\exp(-c n_0 d^{-2K_s-12})}{1-\exp(-c d^{-2K_s-12})}=o(1). \tag{P.42}
\] The initial exponent has order \(d^4\), the log net cost is
\(O_{K_s}(d\log d)\) and the reciprocal denominator is polynomial. The
sum of sampling, tail and replacement errors for empirical means and
expectations is bounded by
\(C(r_s+\mathbb E U_X+\delta_s d^2+d^2(d\delta_s+r_s))=o(d^{-K_s})\).
The countable tests above define one measurable event implying all the
claims. \(\square\)

\subsection{Transfer to empirical training}

\textbf{Lemma 12 (gradients and steps).} On the intersection of the
events of Corollary 8 and Lemma 11, under (P.32) and (P.34), part 2 of
Theorem 1 holds for \[
 p=10,\qquad C_{\rm emp}>\max\{2K_s+16,2p+H_{\rm err}+4\}. \tag{P.43}
\]

\textbf{Proof.} Work in the region \(S_z+|b-b_{\rm in}|\le d^4\). Write
\(g=\nabla L\). After combining the linear terms, the residual is a sum
of unit direction features of the types \(F\) in (P.40), with sum of
absolute coefficients bounded by \(S_z+2c_+k+|b-b_{\rm in}|\le Cd^4\).
Indeed \(b-b_*=(b-b_{\rm in})+\frac12\sum_i\omega_i e_i\), so this bound
is independent of \(b_*\). In (P.38) the radial feature satisfies
\(F(u^TX)=(u^TX)\sigma(u^TX)\) even at zero. Use (P.40) with \(v=w=u\)
for that term, \(v=u\) and arbitrary unit \(w\) for the other, and
\(\sigma=1\) for the linear parameter. Expanding the residual and taking
the supremum over variations shows that for all \(g_n\in\mathcal D_n\),
\(n\ge n_0\), \[
 |(g_n)_j-g_j|\le Cd^{4-K_s}|z_j|\le d^{-H_{\rm err}-2}|z_j|,
 \qquad |(g_n)_b-g_b|\le Cd^{4-K_s}\le d^{-H_{\rm err}-2}. \tag{P.44}
\] This includes zero rows by (P.38). By Lemma 10 the smaller set is
contained in the larger. Thus every empirical flow from the specified
start satisfies (P.3) up to first contact with the boundary. Initially
the defining quantity is \(O(d)\), and (P.11) keeps it \(O(d)\) on every
such prefix. This excludes contact through \(d^T\).

For interpolation consider two physical configurations in the region at
distance \(J_d=\|\Theta-\widetilde\Theta\|\). Their residuals have
modulus at most \(Cd^4|X|\) and their difference at most
\(C(1+d^2)J_d|X|\). Indeed a row feature changes by at most
\((|z|+|\tilde z|)|z-\tilde z||X|\) by the activation Lipschitz bound,
and summing uses Cauchy-Schwarz. For these two fixed configurations and
almost every \(X\) under the Gaussian law, the difference of the row
derivatives in (P.38) costs at most \[
 C|X|\left(|z-\tilde z|+\min(|z|,|\tilde z|)
 {\bf1}_{\text{different signs}}\right). \tag{P.45}
\] For the smooth factors use (P.8), paying the smaller radius for
direction changes, and use bounded slopes for the last term. If a row is
zero, omit the last term. For nonzero rows sign disagreement has
probability angle divided by \(\pi\), at most half the chord and
independent of \(|X|\). By (P.8) the smaller radius times the chord is
at most the row distance. Multiply (P.45) by the first residual, and
multiply the residual difference by the derivative at the second point.
Using \(\mathbb E|X|^2=d\) gives \[
 |g_j-\tilde g_j|\le C(d^5 |z_j-\tilde z_j|+d^3|\tilde z_j|J_d),
 \qquad |g_b-\tilde g_b|\le Cd^3J_d . \tag{P.46}
\] Also (P.38) bounds the row gradient by \(Cd^5|z_j|\) and the
coefficient gradient by \(Cd^5\). By (P.44) these bounds hold for
empirical speeds too, with full norm \(O(d^7)\) since
\(\sqrt{S_z}\le d^2\). Thus \(d^p\) bounds all the speed coefficients,
the full speed and both coefficients in (P.46) eventually.

Linearly interpolate the full batch steps of length
\(h=d^{-C_{\rm emp}}\) through \(d^T\), using the step ending at or just
beyond it. Until first contact with the boundary, displacement from a
step start is at most \(d^p h\) in full norm and \(d^p h\) times the
starting radius on each row. Zero rows remain zero. For positive
starting radii the ratio of current to starting radius lies between
\(1-d^p h\) and \(1+d^p h\). In (P.46) take the tilded point to be the
step start. The gradient change is bounded by \(Cd^{2p}h\) times the
starting radius per row and \(Cd^{2p}h\) on the coefficient. Combining
with (P.44) at the step start and converting to current lengths bounds
the relative row and absolute coefficient errors by \[
 2\big(d^{-H_{\rm err}-2}+Cd^{2p-C_{\rm emp}}\big)\le d^{-H_{\rm err}} . \tag{P.47}
\] Thus (P.3) holds almost everywhere through the proposed contact, even
on a partial step. Again (P.11) excludes contact. No continuity of the
empirical gradient along the interpolant is needed.

By (P.43) the stated sample sizes are at least \(n_0\), and \[
 0\le d^T-d^{-C_{\rm emp}}\lfloor d^{C_{\rm emp}+T}\rfloor
 <d^{-C_{\rm emp}}<1 . \tag{P.48}
\] Lemma 9 covers both this grid time and the continuous endpoint. This
proves the lemma. \(\square\)

\textbf{Conclusion of the proof of Theorem 1.} Intersect the mass event
of Lemma 3 with the sampling event of Lemma 5 for \(k\le\eta D^2\), or
the event of Lemma 7 otherwise. Intersect also with Lemma 11 for the
empirical conclusions. The lower range uses the deterministic bounds of
Appendix O Lemma A11 and (O.27), with failure probability at most
\(1/d\) for the sampling bound obtained from (P.19). In the upper range
the event of Appendix O Proposition B1 and Appendix O Lemmas B6 to B19
has uniform failure probability \(o(1)\). Adding the bounds of Lemmas 3
and 11 gives uniform failure probability \(o(1)\) for each fixed
\(P,A\). The same Gaussian rows supply the reference arrays for both
models, by the sampling construction in Lemma 5 or the exact pairing in
Lemma 2. The comparison and observation inequalities hold simultaneously
for all the allowed paths, slopes and steps, without taking a union over
choices of deterministic data. Lemmas 9, 10 and 12 give the conclusions.
\(\square\)

The result concerns the specified starts and deterministic data chosen
before initialization. The perturbation statement applies to paths
satisfying (P.3) and makes no existence assertion for arbitrary feedback
laws. The empirical conclusions concern finite time on a fixed prefix.
No limit in growing \(P\) or \(A\) is asserted. For \(D^2\le k\le d\),
Appendix L Corollary 1 gives exact population convergence and entry, the
perturbed final unit guarantee and the empirical conclusions for
sufficiently large fixed \(P\) as there.

\subsection{Order of choice of constants}

\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.0800}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2800}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.6400}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Order
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Constants
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Choice
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & \(B_0,c_-,c_+,R,\kappa\) & Fix the data bounds, \(R=c_+/c_-\) and
\(\kappa=\max(1,c_+,1/c_-)\). Take \(c_*,c_g\) from (P.33). \\
2 & \(C_T\), continuum curvature bound, \(K\) & Use Appendix O (O.A0c),
Appendix O Lemma A11 and (O.27) for (P.16). Take \(K\) from (P.13) and
(P.19) for (P.17), independently of the upper constant \(C_0\). \\
3 & \(M,\eta\) & Use (P.20) before any choice in the upper rank
comparison. \\
4 & Constants of Appendix O Proposition B1 & Use the fixed lower factor
\(\eta\) in (O.B1). Choose the moment and bin constants of Appendix O
Lemmas B3 to B11 and the strict savings of Appendix O Lemma B17, with
the crossing coefficient below both the initial mass margin and the
saving margin. Use the resulting \(\eta_o,C_b\) of Appendix O Lemma B6
and the final comparison of Appendix O Lemma B19. \\
5 & \(C_1,C_2,P\) & Take \(C_1\) from (P.27) and \(C_2\) from (P.29) to
(P.30). Fix any sufficiently large \(P\) for Appendix O Proposition B1,
\(P\ge2M\) and \(P\min(0.7\eta_o,1/4)>C_1+7\). \\
6 & \(K_1\) & Use \(4+2C_{\eta,P}\) from (P.24) and (P.13). \\
7 & \(A,T\) & Given any fixed \(A>0\), take
\(T>\max\{101,1+3(1+A)/2\}\). \\
8 & \(H_{\rm err}\) & Take
\(H_{\rm err}>\max\{(T+5)/2,2+3(1+A)/4,(K(P+2)+20)/2,(K_1+20)/2\}\). \\
9 & \(K_s,p,C_{\rm emp}\) & Take \(K_s>H_{\rm err}+10\), then \(p=10\)
and (P.43). Finally take \(d\) sufficiently large for all the fixed
choices. \\
\end{longtable}
\endgroup

\section{Limiting flows for one or two teacher neurons}\label{app:Q}
The energy decreases along the flow. If its limit were positive, the
incoming Gaussian law would force every new coordinate to occur in every
limit state, and would give at least one limit with nonnegative excess
mass. This settles the case of one line. For two lines the main
difficulty is that the limit states could form a continuum. We show that
each would have to admit a critical zero with singular Hessian. An
equation on the boundary circle then prevents the radial curvature at
either pole from passing through zero on this connected set. Both poles
would attract nearby directions, and their combined mass growth would
contradict bounded mass.

\subsection{Statement}

Let \(n\in\{1,2\}\) and let \(d\) be a nonnegative integer. Take
mutually orthogonal lines with unit representatives \(e_i\) for the new
lines (\(1\le i\le n\)) and \(e_l^{\mathrm o}\) for the old lines
(\(1\le l\le d\)). Identify their spans with coordinate spaces in their
orthogonal sum. Write \(\pi_i\) and \(\pi_l^{\mathrm o}\) for the
probability measures giving equal shares to the two poles of the
respective lines. The common new weight is \(a>0\), the old weights are
\(a_l\ge a\), and the reserve is any finite \(b\ge0\). Put \[
 N=na+b,\qquad
 M_*=\sum_l a_l\pi_l^{\mathrm o}+a\sum_i\pi_i+b\delta_0 .
 \tag{Q.1}
\] The point \(0\) denotes zero projection. The new closed unit ball is
identified with the hemisphere
\(\mathbb S^n_+=\{u=(x,y):x\in\mathbb R^n,\ |x|^2+y^2=1,\ y\ge0\}\).
Thus \(0\) lifts to \((0,1)\). Write \(\nabla_s\) for the spherical
gradient on the full unit sphere, extending functions of \(x\) evenly
across \(y=0\). Derivatives in \(x\) alone are Euclidean. At the
boundary, first derivatives in \(x\) mean their continuous limits from
the interior, using \(J'(\pm1)=\pm\alpha\).

For projected points \(X,V\) in the unit ball of the orthogonal sum use
the kernel \[
 \begin{split}
 \alpha&=\pi/2,\qquad \beta=\alpha-1,\qquad
 \mathsf K(X,V)=1+J(X\cdot V),\\
 J(q)&=\sqrt{1-q^2}+q\arcsin q-1,\qquad
 U(q)=\arcsin(q)/q,\quad U(0)=1 \qquad (|q|\le1).
 \end{split}\tag{Q.2}
\] Only projected coordinates enter the product, even for a point paired
with itself. For the numerical margins below, the inscribed and
circumscribed regular hexagons of the unit circle give
\(3<\pi<2\sqrt3<7/2\), using \(48<49\) for the last comparison. Thus
\(1/2<\beta<3/4\) and \(4\beta>2\).

At time \(t\) let \(m_l\) be the mass on old pair \(l\) and let the
student measure be \(M=\sum_l m_l\pi_l^{\mathrm o}+\nu\), where \(\nu\)
is a finite positive measure on the new ball invariant under each
coordinate reflection. Write \(R=\nu(1)\) for its mass,
\(S=R+\sum_l m_l\) and \(c=S-N-\sum_l a_l\). The energy and potential
are \[
 E=\tfrac12\iint \mathsf K(X,V)\,d(M-M_*)(X)\,d(M-M_*)(V),
 \qquad h(X)=\int\mathsf K(X,V)\,d(M-M_*)(V).
 \tag{Q.3}
\] We use \(h\) also for its lift. On the new ball and the old poles
respectively, \[
 \begin{aligned}
 Q(x)&=\int J(x\cdot v)\,d\nu(v),&
 f(x)&=a\sum_iJ(x_i)-Q(x),\\
 h(x)&=c-f(x),& h_l^{\mathrm o}&=c+\beta(m_l-a_l).
 \end{aligned}\tag{Q.4}
\] Here \(v\) denotes a new projected source. Define \[
 B_i=\int v_i^2\,d\nu,\qquad F_i=a-B_i,\qquad
 D_i=f(e_i),\qquad H_i=\alpha a-\int v_i\arcsin v_i\,d\nu .
 \tag{Q.5}
\] In particular the new pole values of \(h\) are \(c-D_i\).

Let \(g=(g_1,\ldots,g_n)\) have independent standard normal coordinates
with law \(\mathbb P\). Choose \(0<\lambda_i\le1\) with
\(\max_i\lambda_i=1\). An entire solution here consists of
differentiable positive old masses and measurable labelled
characteristics \(u(t,g)=(x(t,g),y(t,g))\in\mathbb S^n_+\),
\(w(t,g)>0\), defined for all real times, with \(\sup_t S(t)<\infty\).
At each time \(\nu(t)\) is the image of \(w(t,g)d\mathbb P(g)\) by
\(x(t,g)\) and has the reflection symmetries above. On a single set of
labels of full probability the paths are differentiable in time, \(y>0\)
and (Q.8) holds. With \(p=x/y\), the flow equations hold at every time
on this set \[
 \begin{aligned}
 \dot u&=-\nabla_s h,\qquad
 \dot x=(I-xx^T)\nabla f,\qquad \dot y=-y\,x\cdot\nabla f,\\
 \frac{d}{dt}\log w&=4(f(x)-c),\qquad
 \frac{d}{dt}\log m_l=-4h_l^{\mathrm o}.
 \end{aligned}\tag{Q.6}
\] A dot means a time derivative and \(I\) is the identity matrix. The
two component equations express the spherical equation. Fields are
evaluated at the current time. Require, as \(t\to-\infty\), for some
\(\gamma>0\), \[
 m_l\longrightarrow a_l,\qquad \nu\rightharpoonup N\delta_0,\qquad
 |c|+\max_i B_i=O(e^{\gamma t}).
 \tag{Q.7}
\] The arrow \(\rightharpoonup\) means weak convergence against
continuous tests. The incoming law for almost every label is \[
 \lim_{t\to-\infty}e^{-at}p_i(t,g)=\lambda_i g_i,\qquad
 w(t,g)=N\exp\left(4\int_{-\infty}^t
       [f(s,x(s,g))-c(s)]\,ds\right).
 \tag{Q.8}
\]

\textbf{Theorem 1.} For every choice of the data above, every such
entire solution satisfies, as \(t\to+\infty\), \[
 \begin{gathered}
 E(t)\to0,\qquad m_l(t)\to a_l,\qquad
 \nu(t)\rightharpoonup a\sum_i\pi_i+b\delta_0,\qquad M(t)\rightharpoonup M_*,\\
 \|h(t)\|_{C^2(\mathbb S^n_+)}+\|f(t)\|_{C^2(\mathbb S^n_+)}\to0,
 \qquad h_l^{\mathrm o}(t)\to0,\quad c(t)-D_i(t)\to0,\quad D_i(t)\to0 .
 \end{gathered}\tag{Q.9}
\] The \(C^2\) norms use the spherical lifts. In particular the lifted
\(Q\) converges in \(C^2\) to \(a\sum_i J(x_i)\). The assertion assumes
the entire solution and requires no symmetry interchanging the new
coordinates.

\subsection{Energy and limits}

Divide all weights, masses, \(w\) and potentials by \(a\), and energy by
\(a^2\). Replace time by \(at\). Equations (Q.1) to (Q.8) then have
\(a=1\), with the same incoming factors and decay exponent \(\gamma/a\).
We use these units until the end. Constants denoted by \(C\) may vary
and may depend on the fixed data and mass bound.

\textbf{Lemma 2.} On sets of bounded mass the lifted potential depends
continuously in \(C^2\) on the weak state \((\nu,(m_l)_l)\). Its
derivatives through order two are uniformly Lipschitz in smooth local
charts on compact subcharts. The energy is nonnegative and \[
 \begin{aligned}
 2E&=\int h\,d\nu+\sum_l(m_l-a_l)h_l^{\mathrm o}
       -\sum_i(c-D_i)-bc,\\
 \mathcal D:=-\dot E
    &=\int(4h^2+|\nabla_s h|^2)\,d\nu+4\sum_l m_l(h_l^{\mathrm o})^2 .
 \end{aligned}\tag{Q.10}
\]

\textbf{Proof.} As in Appendix N, (N.10) and Lemma 3, lift a test and
source to distinct extra coordinates, \((x,y,0)\) and
\((v,0,\sqrt{1-|v|^2})\). Their scalar product is \(q=x\cdot v\). If
\(\tau\) is the projection of the second vector on the tangent space at
the first in the larger sphere, the spherical gradient of the kernel
there is \(\arcsin(q)\tau\) and the Hessian is \[
 \tau\tau^T/|\tau|-q\arcsin(q) I_{\rm tan}.
 \tag{Q.11}
\] Indeed \(J'=\arcsin\), \(J''=1/\sqrt{1-q^2}\) in the open interval
and \(|\tau|=\sqrt{1-q^2}\). The quotient extends by zero and is
Lipschitz by its bounded derivative off zero and integration along
segments. Also \(\arcsin q\) is \(\alpha\) minus spherical distance. The
continuous derivative formulae extend through coincidence and antipodal
coincidence by integration along arcs. Restriction to the great test
sphere gives joint Lipschitz bounds through two test derivatives in the
lifted points. Finite nets in compact charts now give the asserted
uniform convergence from weak convergence. The same argument applies to
the lift on the full orthogonal sum.

Integration of the arcsine series gives, as in Appendix N, (N.11), \[
 J(q)=\sum_{k\ge1}\eta_k q^{2k},\quad
 \eta_k=\frac{\binom{2k-2}{k-1}}{4^{k-1}(2k-1)2k},\qquad
 \sum_k\eta_k=\beta,\quad\sum_k2k\eta_k=\alpha .
 \tag{Q.12}
\] The endpoint sums follow by monotone convergence. With
\(\Delta=\nu-\sum_i\pi_i\), orthogonality and (Q.3) give \[
 2E=c^2+\beta\sum_l(m_l-a_l)^2+
 \sum_{k\ge1}\eta_k\left\|\int x^{\otimes 2k}\,d\Delta\right\|^2 ,
 \tag{Q.13}
\] using Euclidean tensor norms. The reserve has only the constant
component. Pairing \(h\) with \(M-M_*\) gives the first identity in
(Q.10), since \(h(0)=c\). Differentiating (Q.3), the two variations
agree by symmetry. In one slot the mass derivative contributes \(-4h^2\)
per unit mass and the motion contributes \(-|\nabla_s h|^2\) on the new
sphere. The old poles are fixed. All rates of logarithmic mass change
and spherical speeds are bounded, so on compact time intervals a
constant times the initial mass density dominates the differentiated
integrands in each moving slot. This proves (Q.10). \(\square\)

Let \(E_\infty=\lim_{t\to\infty}E(t)\), and let \(\mathcal K\) consist
of all subsequential weak state limits at \(+\infty\). A
\textbf{critical zero} is any point of the new hemisphere where
\(h=\nabla_s h=0\), whether occupied or unoccupied. It is degenerate if
the full spherical Hessian is singular, using reflection at the equator.

\textbf{Lemma 3.} The set \(\mathcal K\) is nonempty, compact and
connected. At every state in it the support of \(\nu\) consists of
critical zeros, all old masses are positive and, putting
\(L=1+d/\beta\), \[
 m_l=a_l-c/\beta,\qquad R=N+Lc,\qquad
 2E_\infty=\sum_i D_i-Nc .
 \tag{Q.14}
\]

\textbf{Proof.} For weak limits allow nonnegative old masses and the
zero measure, retain the reflection symmetries and impose the bound
\(S\le C_*\) for a fixed \(C_*>\sup_t S(t)\). These conditions are
weakly closed, since reflections are continuous and mass is tested by
the constant one. Use the distance given by the supremum of differences
against tests with supremum norm and Lipschitz constant at most one on
the hemisphere, plus Euclidean distance of the old masses. On a bounded
mass set this metrizes weak convergence by finite uniform nets of these
tests and uniform approximation of continuous functions by Lipschitz
functions. For instance the infima of a continuous function plus
increasing multiples of distance from the test point give such
approximations. The closed bounded mass space is compact by diagonal
extraction on a countable dense set of continuous tests and
representation of the limiting positive functional by a measure (Riesz
representation theorem, \emph{Real and Complex Analysis}, third edition,
Theorem 2.14). Finite nets above follow by rounding values on finite
spatial nets, which also gives separability by taking all integer
Lipschitz and norm bounds.

The trajectory is Lipschitz in this metric by (Q.6) and bounded mass.
Each closed tail is the closure of a connected continuous image. Their
nested intersection is nonempty and compact, and connected since a
separation by disjoint open neighbourhoods would contain a whole late
tail by compactness, with that tail meeting both. This intersection
equals \(\mathcal K\) and the distance to it tends to zero. Thus a
continuous strict inequality throughout \(\mathcal K\) has uniform slack
eventually.

By Lemma 2 both \(E\) and \(\mathcal D\) are continuous on this compact
state space. Along the trajectory \(\mathcal D\) is uniformly continuous
and has finite integral on \([0,\infty)\) by (Q.10), hence tends to
zero. Otherwise disjoint intervals of fixed length would each contribute
a fixed positive amount. At every limit \(E=E_\infty\), and (Q.10) gives
the support assertion and \(h_l^{\mathrm o}=0\) for surviving old
masses.

By (Q.12), \(J(q)\le\beta q^2\) with strict inequality for \(0<|q|<1\).
On nonempty support \(c=f(x)\le\beta |x|^2\). Equality at value
\(\beta\) would require a pole with \(Q=0\), whereas a neighbourhood of
a support pole contributes strictly positively to \(Q\) there. For empty
support, if \(\mathcal I\) indexes the surviving old masses then
\((1+|\mathcal I|/\beta)c=-N-\sum_{l\notin\mathcal I}a_l\). Thus
eventually \(c\le\beta-\epsilon\) for some \(\epsilon>0\). From then on,
whenever \(m_l\le\epsilon/(2\beta)\), \(h_l^{\mathrm o}\le-\epsilon/2\)
even for \(a_l=1\). Any mass below the threshold grows at logarithmic
rate at least \(2\epsilon\) until it reaches the threshold, and no mass
can cross down through it. All survive. Their value equations, the
definition of \(c\) and (Q.10) give (Q.14). \(\square\)

By (Q.13), zero energy forces every old mass to equal its weight,
\(c=0\) and the diagonal second and fourth moments of each new
coordinate both to equal one. Thus \(\int x_i^2(1-x_i^2)\,d\nu=0\) for
every \(i\). The ball constraint leaves only poles and zero. The second
moments give unit mass per new pair and the total mass leaves \(b\) at
zero. Reflections fix the two shares. We call this state the fit.

\subsection{Coordinate estimates and the incoming law}

For each new index \(i\) and \(0\le z\le1\) define \(\varphi_i\) below.
When \(j\ne i\) is another new index also define \(K_{ji}\). \[
 K_{ji}=1-\int\frac{v_j^2}{\sqrt{1-v_i^2}}\,d\nu,\qquad
 \varphi_i(z)=1-\int v_i^2\frac{U(zv_i)}{U(z)}\,d\nu .
 \tag{Q.15}
\] The quotient in \(K_{ji}\) is extended by zero at \(|v_i|=1\), since
it is at most \(\sqrt{1-v_i^2}\). In particular \(K_{ji}\le F_j\). We
call \(0<|v_i|<1\) intermediate in coordinate \(i\).

\textbf{Lemma 4.} For \(x_i\ne0\) the following bounds hold. The
logarithmic rate is taken where \(y>0\). \[
 \begin{aligned}
 F_i=\varphi_i(0)&\le D_i/\beta\le H_i/\alpha=\varphi_i(1),\\
 \frac{d}{dt}\log|p_i|=\frac{\partial_i f}{x_i}
 &\le U(x_i)\varphi_i(|x_i|)\le U(x_i)H_i/\alpha,\\
 \frac{\partial_i f}{x_i}&\le F_i+\beta x_i^2,\qquad
 0\le\frac{\partial_i Q}{x_i}\le\alpha\sqrt{RB_i}.
 \end{aligned}\tag{Q.16}
\] The first bound on the derivative quotient of \(f\) is exact on its
axis. If there is positive mass intermediate in \(i\), both comparisons
in the first line are strict and \(\varphi_i'>0\) on \((0,1)\).
Otherwise \(\varphi_i\) is constant. At pole \(i\) the spherical Hessian
of \(h\) is diagonal, with entries \(H_i\) in the lift direction and
\(H_i-K_{ji}\) in direction \(j\).

\textbf{Proof.} We give the coordinate argument of Appendix N, Lemma 4
and (N.45). Equation (Q.6) gives \(\dot p=\nabla f/y\). Expand
\(\partial_i Q=\int v_i\arcsin(x\cdot v)\,d\nu\) and average over
independent signs. The absolute series converges since
\(\sum_j|x_jv_j|\le1\). After division by \(x_i\) only even powers with
nonnegative coefficients remain. The pure terms are
\(\int v_i^2 U(x_iv_i)\,d\nu\). This gives the first rate bound and,
since \(1\le U(q)\le1+\beta q^2\) by (Q.12), the bound by
\(F_i+\beta x_i^2\). Reflecting the test in coordinate \(i\) changes
\(\arcsin(x\cdot v)\) by at most the spherical distance
\(2\arcsin|x_i|\) between the tests, by (Q.11) and its distance formula.
Half the difference times \(v_i\) integrates to \(\partial_i Q\) by
symmetry. Use \(U\le\alpha\) and Cauchy-Schwarz to get the last bound.

For a series with positive coefficients, the derivative of its logarithm
with respect to the logarithm of its positive argument is the mean
degree under the normalized series terms. Another such derivative gives
their variance, strictly positive for more than one degree. Thus
\(U(zv_i)/U(z)\) has strictly negative derivative for intermediate
\(v_i\) and \(0<z<1\). Differentiation is uniform on compact
subintervals. Applied to \(J\) and using (Q.12) at one, the same
computation gives \[
 qJ'(q)/\alpha\le J(q)/\beta\le q^2,
 \tag{Q.17}
\] strict in both places for intermediate absolute argument. Integration
gives the first line of (Q.16). At pole \(i\) the scalar term of (Q.11)
in the Hessian of \(h\) gives \(H_i I_{\rm tan}\). The quotient term is
zero in the lift direction. In direction \(j\) it gives
\(\int v_j^2/\sqrt{1-v_i^2}\,d\nu-1=-K_{ji}\), with the zero convention
of (Q.11), since teacher \(j\) contributes \(-1\). Reflection removes
all cross terms. \(\square\)

An open axis is the part of an axis with \(0<|x_i|<1\). On its positive
half \[
 \frac{d}{dz}f(ze_i)=\arcsin(z)\varphi_i(z).
 \tag{Q.18}
\] If an open axis contains a support point at a limit, there is
intermediate mass by the support property. Stationarity gives a root of
\(\varphi_i\) at that radius. By Lemma 4 this is the unique radius of an
axial minimum, with positive second derivative. Integrating (Q.18) on
either side and using \(f(0)=0\) yields \[
 H_i>0,\quad F_i<0,\quad c<0,\quad D_i>c .
 \tag{Q.19}
\] In particular that axis cannot also carry a pole.

\textbf{Lemma 5.} Every neighbourhood of each new pole has positive mass
at each finite time. At time zero, for some \(\kappa_0>0\) and all
sufficiently small \(r_0>0\), the mass with \(|p|\le r_0\) is at least
\(\kappa_0 r_0^n\).

\textbf{Proof.} Fix the field of the given solution. On any compact set
of labels one can use a version of \(p\) Lipschitz in \(g\) at each
finite time, including on coordinate faces. Indeed near \(p=0\),
substituting \(x=p/\sqrt{1+|p|^2}\) in \(\dot p\) gives linear part
\((I-\operatorname{diag}(B_i))p\) and a remainder with derivative
\(O(|p|^2)\) by (Q.12) and sign symmetry. In \(\widehat p=e^{-t}p\)
write the equation as \(\dot{\widehat p}=\mathcal R(t,\widehat p)\). On
a ball of radius twice the largest incoming norm plus one,
\(\mathcal R(t,0)=0\) and its Lipschitz coefficient is at most
\(C(\max_i B_i+e^{2t})\) for sufficiently negative \(t\). By (Q.7) take
a common cutoff so the integral of this bound up to the cutoff is below
\(1/4\). The map \[
 \widehat p\longmapsto(\lambda_i g_i)_i+
          \int_{-\infty}^{\,\cdot}\mathcal R(s,\widehat p(s))\,ds
 \tag{Q.20}
\] preserves the closed ball of bounded continuous paths of that radius
in supremum norm. Its iterates converge by geometric summation to a
unique fixed point, Lipschitz in the incoming vector by subtracting the
two equations. Any given incoming path agrees sufficiently far back by
the same uniqueness. Continuation gives agreement at all finite times.
Indeed the spherical velocity is uniformly Lipschitz, so distances grow
at most exponentially on finite intervals by the differential inequality
for distance. The bounded rate \(\dot y/y\) keeps \(y\) uniformly
positive on these intervals for the compact label set. Reflections,
uniqueness forwards and backwards and the incoming limits preserve faces
and signs. Formula (Q.8) bounds weights above and below by positive
constants there through any fixed time, since \(|f|\le C|p|^2\) near
zero and (Q.7) holds.

Define \(W\) on \((0,\infty)\) by
\(dW/d\log r_0=1/U(r_0/\sqrt{1+r_0^2})\) and \(W(r_0)-\log r_0\to0\) at
zero. This normalization exists by (Q.12), and \(W\) increases to
infinity. On the \(i\) axis (Q.16) gives
\(\dot W=\varphi_i(|x_i|)\ge1-B_i\), so \[
 W(|p_i(t,g)|)\ge\log|\lambda_i g_i|+t-\int_{-\infty}^t B_i(s)\,ds .
 \tag{Q.21}
\] Arbitrarily large finite labels on either half of the axis therefore
reach any chosen cap at the specified time. Continuity and positive
Gaussian density give positive weighted mass there. At time zero the
zero label has \(p=0\) and nearby \(|p|\le C|g|\). The weight and
density lower bounds give the second assertion. \(\square\)

\subsection{Restrictions on the limit set}

For the rest of the proof until the final contradiction suppose
\(E_\infty>0\). Say that pole \(i\) is strictly stable at a state if
\(H_i>0\) and \(H_i>K_{ji}\) for every \(j\ne i\).

\textbf{Lemma 6.} If pole \(i\) is strictly stable throughout
\(\mathcal K\), then \[
 \limsup_{t\to\infty}\frac1t\int_0^t(D_i-c)\,ds\le0 .
 \tag{Q.22}
\] Moreover \(B_j>0\) for every \(j\) at every state of \(\mathcal K\).

\textbf{Proof.} The pole is critical at all times by reflections. Lemmas
2 to 4 give a common cap and time \(t_0\) after which the Hessian there
is bounded below by \(\kappa I\) for some \(\kappa>0\). Integrating
along geodesic radii gives
\(\dot{\mathrm{dist}}\le-\kappa\,\mathrm{dist}\) for distance to the
pole under (Q.6). The cap is invariant, and by the spatial Lipschitz
bound and exponential contraction the integral of the absolute
difference between the potential on such a path and at the pole is
uniformly bounded. Its mass at \(t_0\) is some \(M_0>0\) by Lemma 5.
Thus \[
 R(t)\ge M_0\exp\left(4\int_{t_0}^t(D_i-c)\,ds-C\right)
 \qquad(t\ge t_0).
 \tag{Q.23}
\] Bounded mass proves (Q.22).

At a limit put \(B_\Sigma=\sum_i B_i\). The quadratic term of \(Q\) in
(Q.12), with signs cancelling off-diagonal second moments, gives \[
 Rc=\int f\,d\nu\le\beta B_\Sigma-\tfrac12\sum_i B_i^2
       \le\beta B_\Sigma-B_\Sigma^2/(2n)\le n\beta^2/2 .
 \tag{Q.24}
\] For \(c\ge0\), (Q.14) gives \(R\ge n\), hence always
\(c\le\beta^2/2\). Write \(\chi=x\cdot\nabla f\). On support, \[
 \chi\le 2c+\alpha-2\beta
 \le\beta^2+\alpha-2\beta=1-\beta(1-\beta)<13/16<1 .
 \tag{Q.25}
\] The rational bound follows from
\(\beta(1-\beta)=1/4-(\beta-1/2)^2>3/16\). In \(\chi-2f\) the student
term is nonpositive by \(qJ'(q)\ge2J(q)\), and the teacher sum is at
most \((\alpha-2\beta)|x|^2\) by (Q.12). For \(x_j\ne0\) on support,
stationarity requires \(\chi=\partial_j f/x_j\ge1-\alpha\sqrt{RB_j}\) by
(Q.16). Thus sufficiently small \(B_j\) forces \(B_j=0\). The vanishing
set is relatively open and closed, so if nonempty it is all of
\(\mathcal K\). Then \(H_j=\alpha>1\ge K_{ij}\) and \(D_j=\beta>c\)
throughout, contradicting (Q.22). \(\square\)

For \(T\ge2\) set \[
 P_i(t)=\int_0^t F_i(s)\,ds,\qquad
 \mathcal C(t)=\int_0^t c(s)\,ds,\qquad
 \mathcal A_T=\max_{i,\,0\le t\le T} P_i(t)\ge0 .
 \tag{Q.26}
\]

\textbf{Lemma 7.} Some state in \(\mathcal K\) has \(c\ge0\), and
\(\mathcal K\) cannot be a singleton.

\textbf{Proof.} First, the two bounds \(\mathcal C(t)\le C_0-\eta t\)
for all \(t\ge0\) with \(\eta>0\), and \(\mathcal A_T=o(T)\), are
incompatible. Choose \(0<\delta<4\eta/n\). Start at time zero with
\(|p(0)|\le e^{-\delta T}\). Until first contact with \(|p|=1/T\),
integrate (Q.16) coordinatewise. For every \(0\le t\le T\) up to
contact, \[
 |p(t)|\le\exp(-\delta T+\mathcal A_T+\beta/T).
 \tag{Q.27}
\] This excludes contact for large \(T\). Then
\(\int_0^T|f|\,dt\le C/T\). By Lemma 5 and (Q.6) the final log mass of
these labels is at least \((4\eta-n\delta)T-O(1)\), a contradiction.

We next show that the bound on \(\mathcal C\) alone forces
\(\mathcal A_T=o(T)\). For fixed \(i\) take \[
 1\le g_i\le2,\qquad |g_j|\le T^{-6}e^{-\mathcal A_T}\quad(j\ne i).
 \tag{Q.28}
\] Their time-zero mass is at least a fixed positive multiple of
\((T^{-6}e^{-\mathcal A_T})^{n-1}\) by independence, the Gaussian
density and the weight bounds in Lemma 5. There \(p_i\) starts in a
compact positive interval and the other ratios are
\(O(T^{-6}e^{-\mathcal A_T})\) by Lipschitz dependence and face
invariance. Stop when any transverse magnitude reaches \(T^{-3}\). Its
growth factor up to that time and \(T\) is at most
\(\exp(\mathcal A_T+\beta T^{-5})\) by (Q.16). Thus no stop occurs for
large \(T\), and the transverse ratios remain \(O(T^{-6})\).

Put \(\xi=\log p_i\) and \(z(\xi)=e^\xi/\sqrt{1+e^{2\xi}}\). Deleting
the transverse ratios moves the normalized vector
\((p,1)/\sqrt{1+|p|^2}\) by \(O(T^{-3})\) uniformly, since the norm
before normalization is at least one. This costs \(O(T^{-3})\) also in
\(f\) and \(\dot\xi\). For the latter,
\(\dot\xi=\dot x_i/x_i-\dot y/y\). Each quotient extends to a uniformly
Lipschitz function on the sphere. Near its zero face use the
corresponding coordinate as a chart variable. The velocity component
vanishes on that face, so its quotient is the average of its first
derivative on the coordinate segment from the face. This derivative is
Lipschitz by Lemma 2. Away from the face division is regular. Now use
(Q.16) on the axis and \(J(zv_i)\le v_i^2J(z)\) from (Q.12) to obtain \[
 \dot\xi/U(z)\ge F_i-O(T^{-3}),\qquad f\ge J(z)F_i-O(T^{-3}).
 \tag{Q.29}
\] Take a primitive \(\mathcal V'(\xi)=(\beta-J(z(\xi)))/U(z(\xi))\). It
is nondecreasing and bounded above since its derivative is
\(O(e^{-2\xi})\) at \(+\infty\) by bounded \(J'\) and
\(1-z=O(e^{-2\xi})\). Its initial values are bounded below. Multiply the
first inequality by \(\beta-J(z)\ge0\) and add the second. Integrating
\(f+\dot{\mathcal V}\ge\beta F_i-O(T^{-3})\) in (Q.6) and comparing the
resulting mass with the total bound gives, for every \(0\le t\le T\), \[
 4\beta P_i(t)-4\mathcal C(t)
 \le(n-1)\mathcal A_T+6(n-1)\log T+O(1).
 \tag{Q.30}
\] At a maximizing index and time in (Q.26),
\(\mathcal C(t)\le C_0-\eta t\) therefore yields
\(\mathcal A_T=O(1+\log T)\) since \(4\beta>2\ge n-1\). If all limits
had \(c<0\), compactness would give just this bound on \(\mathcal C\),
contradicting (Q.27).

For a singleton the state would converge. At that limit a positive
maximum \(D_i\) would give
\(H_i\ge\alpha D_i/\beta>D_i/\beta\ge F_j\ge K_{ji}\) for every
\(j\ne i\), and \(H_i>0\). Also \(Nc\le nD_i-2E_\infty\) implies
\(D_i>c\), contrary to (Q.22). For a nonpositive maximum, (Q.14) gives
\(c<0\) and (Q.16) gives all \(F_i\le0\) at the limit. Then
\(\mathcal C(t)\le C_0-\eta t\) and for every \(\epsilon>0\),
\(\mathcal A_T\le C_\epsilon+\epsilon T\) by convergence. Again (Q.27)
gives a contradiction. \(\square\)

\textbf{Corollary 8.} For \(n=1\) the limiting energy is zero. For
\(n=2\) under the positive energy supposition, every limit with
\(c\ge0\) has a support point with both coordinates nonzero.

\textbf{Proof.} Take a limit with \(c\ge0\), available by Lemma 7. If
all support lies on the axes, (Q.19) excludes open axes and Lemma 6
requires every pole pair. Each pair has mass \(1-c/\beta\) by its value
equation. Support at zero implies \(c=0\) directly. Otherwise
\(n(1-c/\beta)=n+b+Lc\) by (Q.14), again forcing \(c=0\). The remaining
mass is \(b\) at zero, a fit. This contradicts positive limiting energy
and exhausts the possibilities for one line. \(\square\)

\subsection{A finite-dimensional power estimate}

We give the analytic estimate needed for a finite collection of rows.
The preliminary decomposition uses only local analytic functions. For
local level coordinates we use the implicit function theorem
(\emph{Principles of Mathematical Analysis}, third edition, Theorem
9.28). For the classical complex variable facts used here, see
\emph{Complex Analysis}, third edition, McGraw-Hill, 1979, Chapters 4
and 8, on the argument principle, removable singularities and analytic
continuation along paths.

\textbf{Lemma 9.} Let \(\mathscr A\) be real analytic near a point
\(\zeta_*\) of a finite-dimensional Euclidean space. For some
\(1/2\le\vartheta<1\) and \(C<\infty\) one has near that point \[
 |\mathscr A(\zeta)-\mathscr A(\zeta_*)|^\vartheta
       \le C\|\nabla\mathscr A(\zeta)\| .
 \tag{Q.31}
\]

\textbf{Proof.} We first prove a local fact about finitely many real
analytic functions near \((0,\zeta_0)\) in the variables \((s,\zeta)\).
In a neighbourhood on the side \(0<s<\epsilon\) there is a finite
decomposition into smooth pieces with constant signs for these
functions, allowing zero as a sign. Each piece projects submersively
onto \((0,\epsilon)\), has fibres connected by piecewise smooth paths
and admits a section given by convergent power series in \(s^{1/m}\) for
a positive integer \(m\). It suffices that the pieces cover a smaller
neighbourhood on that side.

Induct on the number of spatial variables. For \(s\) alone the first
nonzero Taylor coefficient determines each nonzero
germ\textquotesingle s sign. In the induction step centre the spatial
variables at \(\zeta_0\), omit identically zero germs and divide each
remaining germ by the highest power of \(s\) dividing it. Its
restriction to \(s=0\) is now a nonzero germ. Choose a last spatial
direction on which all the leading homogeneous parts of these
restrictions are nonzero. Their product is a nonzero polynomial. Denote
the last coordinate by \(\zeta_{\rm last}\) and call the other
variables, including \(s\), the base.

A germ nonzero at the centre stays nonzero locally. For each of the
others, complexify the convergent series and choose a common small
circle in \(\zeta_{\rm last}\) centred at zero so that at the base
centre the only enclosed zero is zero and the contour is free of zeros.
The contour remains free of zeros for nearby base parameters. The
argument principle fixes the number of enclosed zeros with multiplicity.
For a germ \(\mathscr B\), the contour integrals \[
 \frac{1}{2\pi\mathrm i}\oint
 \zeta_{\rm last}^{\,k}\frac{\partial_{\zeta_{\rm last}}\mathscr B}{\mathscr B}
 \,d\zeta_{\rm last}
 \tag{Q.32}
\] are their power sums, analytic in the base. Hence the monic
polynomial with these roots has analytic coefficients, real for real
parameters by conjugation. Indeed the elementary symmetric coefficients
are obtained successively by comparing coefficients in the logarithmic
derivative of the product of the linear factors. Shrink the base so all
roots lie within half the circle radius, using the same count on a
smaller circle. Use the open real interval of the original radius in the
last coordinate.

For the product polynomial \(\mathscr P\) of positive degree take as
base functions all minors of the Sylvester matrix of
\(\mathscr P,\mathscr P'\) in the last coordinate. Its nullity is the
degree of their greatest common divisor. In fact in a relation
\(U_1\mathscr P+U_2\mathscr P'=0\) with degrees respectively less than
\(\deg\mathscr P'\) and \(\deg\mathscr P\), cancellation of the common
divisor leaves relatively prime factors. The two coefficients are then
multiples of the opposite reduced factors with opposite signs, with
common multiplier of degree less than the cancelled degree. Thus on each
base piece from the induction the number of distinct complex roots, the
degree minus this nullity, is fixed.

Locally separate those roots by small disjoint circles. Each retains its
multiplicity count, and none can split since their distinct number is
fixed. Each is smooth on the piece by its contour mean from (Q.32). Real
branches remain real by conjugation. Membership in each factor is
locally constant by the same contour counts. The base piece is path
connected by its section and fibre paths. Thus the ordered real roots
give global graphs there. Cut the last interval into those graphs and
the intervening open strips, using its endpoints as outer bounds. When
there are no polynomials use just the interval. Graph and interval
parametrizations preserve submersion and the fibre path property. On
each graph each germ either vanishes throughout or is nowhere zero by
membership in the corresponding polynomial. On strips every retained
germ is nonzero. Connectedness thus gives constant signs.

Over a base section the coefficients are analytic in one parameter after
the fractional power substitution. In a sufficiently small punctured
complex disc the distinct count is again constant. Indeed minors
vanishing identically on the positive section vanish as germs, and the
other analytic germs have no zeros sufficiently near zero except
possibly at zero. The contour means now give local holomorphic roots.
Continuation around the puncture permutes finitely many branches. A
further power substitution of degree the order of this permutation gives
single-valued branches, since loops in the punctured disc are generated
up to homotopy by one circuit. These roots are bounded and extend
holomorphically at zero. On the positive interval the ordered real roots
therefore give sections in convergent fractional powers, and midpoints
give sections of the strips. This completes the induction.

Now write \(\mathscr F=\mathscr A-\mathscr A(\zeta_*)\),
\(\mathscr G=\|\nabla\mathscr A\|^2\). Minimize \(\mathscr G\) on each
nonempty level \(\mathscr F=\pm s\), \(s>0\), in a small closed ball
about \(\zeta_*\) contained in the analytic domain. Each minimizer meets
one of two analytic sign conditions including the level equation. In the
interior \(d\mathscr F,d\mathscr G\) have rank at most one. On the
boundary their restrictions to the tangent sphere have rank at most one,
expressed by adjoining the radial normal and imposing rank at most two.
Indeed when the restricted level differential is nonzero, the derivative
of \(\mathscr G\) must vanish along its kernel by local level
coordinates. When it vanishes the rank condition is automatic. The ranks
are expressed by minors.

Apply the decomposition to these necessary conditions near each point at
\(s=0\) of the compact zero level in the ball. Finitely many such
neighbourhoods suffice, and by compactness they contain all minimizers
for sufficiently small \(s\). Retain the pieces satisfying the
conditions. On each, the level differential in space, restricted to the
boundary sphere for a boundary piece, is nonzero because projection to
\(s\) is submersive and \(\mathscr F=\pm s\). The rank condition
therefore makes \(d\mathscr G\) vanish along every fibre tangent. Fibre
paths give constancy of \(\mathscr G\) on each fibre. In particular its
value at any minimizer there equals its value on the section
\(\zeta(s)\).

Convergent fractional powers give \(\|\zeta'(s)\|\le Cs^{\delta_*-1}\)
for some \(\delta_*>0\). Differentiation of the level equation gives \[
 1\le\sqrt{\mathscr G(\zeta(s))}\,Cs^{\delta_*-1}.
 \tag{Q.33}
\] Take the minimum of the finitely many positive exponents and \(1/2\),
for both signs. The resulting bound holds for the minimum on every
occurring small level, giving (Q.31) with exponent one minus this
minimum. The zero level is immediate, as is the case of no small nonzero
levels. \(\square\)

\subsection{Reduction to finite rows}

\textbf{Lemma 10.} If at a limit state all critical zeros are
nondegenerate, then in a weak neighbourhood of that state \[
 |E-E_\infty|^\vartheta\le C\sqrt{\mathcal D},
       \qquad 1/2\le\vartheta<1.
 \tag{Q.34}
\] Consequently, under the positive energy supposition every state in
\(\mathcal K\) has a degenerate critical zero.

\textbf{Proof.} We first describe the gradient in row variables. Let \[
 \mathcal H=L^2(\mathbb P;\mathbb R^{n+1})\oplus\mathbb R^d,\qquad
 Z_{\rm row}=\big((\sqrt w\,u)(g),(\sqrt{m_l})_l\big).
 \tag{Q.35}
\] Allow unrestricted new rows \(\mathbf z\) and old lengths \(\mu_l\).
For a nonzero row use \(u=\mathbf z/|\mathbf z|\) on the full sphere
with projected coordinate \(x\). In the Hilbert sum of a constant
coordinate, the Euclidean tensor spaces of (Q.13) and \(d\) old
coordinates, put \[
 \Phi(u)=(1,(\sqrt{\eta_k}x^{\otimes 2k})_{k\ge1},0).
 \tag{Q.36}
\] The old feature \(\Phi_l^{\mathrm o}\) has constant entry one, zero
tensors and \(\sqrt\beta\) in old slot \(l\) only. The output is the
integral of \(|\mathbf z|^2\Phi(u)\), taken as zero at a zero row, plus
\(\sum_l\mu_l^2\Phi_l^{\mathrm o}\). Subtract the fixed target output
formed with (Q.1), including \(b\Phi((0,1))\), to get the residual. Its
half squared norm is \(E\) by (Q.13), and pairing it with features gives
the potentials. The same description applies to finite rows with
counting measure.

The feature is Lipschitz on the sphere. Its squared difference at two
points is the rectangular mixed difference of \(\mathsf K\) since
feature products equal the kernel. Integrate the test derivative
difference along a shortest arc between the points. The source Lipschitz
bound in Lemma 2 bounds this difference by \(C\) times the same arc
length, giving the square bound. For two nonzero rows with directions
\(u,\widetilde u\), \[
 \min(|\mathbf z|,|\widetilde{\mathbf z}|)\,|u-\widetilde u|
       \le2|\mathbf z-\widetilde{\mathbf z}|.
 \tag{Q.37}
\] This follows by subtracting the lengths first. Spherical distance is
at most \(\alpha\) times chord length. Splitting the weighted feature
difference into length change and direction change at the smaller mass,
then integrating by Cauchy-Schwarz, bounds the output change by
\(C(\|Z_{\rm row}\|+\|\Delta Z_{\rm row}\|)\|\Delta Z_{\rm row}\|\),
also for zero rows and old lengths.

For a fixed residual the row pairing is \(|\mathbf z|^2h(u)\), with
gradient \[
 |\mathbf z|\big(2h(u)u+\nabla_s h(u)\big)
 \tag{Q.38}
\] and zero gradient at zero. Its derivative off zero is bounded on
bounded mass sets by Lemma 2, since the directional derivative of
normalization costs at most \(1/|\mathbf z|\). Integration along
segments, splitting at zero if necessary, gives a Lipschitz gradient and
a quadratic Taylor remainder. The old gradient is
\(2\mu_l h_l^{\mathrm o}\). Integrate the remainders and add half the
squared output change to obtain a quadratic remainder in \(\mathcal H\).
This proves Fréchet differentiability. The gradient is continuous by
(Q.37) and the same estimate for the kernel and its test gradient in the
source, which controls field changes in \(C^1\) on bounded sets.
Equation (Q.6) gives negative gradient flow in (Q.35), with squared
speed \(\mathcal D\) by (Q.10). Differentiation in \(L^2\) follows by
domination on each compact time interval by a constant times the row
lengths at its start.

Fix the stated limit. Invertibility of the Hessian isolates each
critical zero on the reflected sphere, so the closed set of zeros of
\(h,\nabla_s h\) is finite by compactness. About all such points on the
hemisphere take disjoint small convex coordinate balls, using half balls
with \(y\) as a coordinate at the equator. For all weakly nearby states
the coordinate Hessian in each ball differs from the central limiting
matrix by less than half its least singular value by Lemma 2. Thus for
chart coordinates \(\varsigma,\widetilde\varsigma\) in that ball, \[
 |\varsigma-\widetilde\varsigma|\le C|\partial h(\varsigma)-\partial h(\widetilde\varsigma)|.
 \tag{Q.39}
\] Indeed subtract the central matrix times the displacement from the
gradient difference and integrate the matrix error along the segment.
This also covers indefinite matrices. On the compact complement
\(4h^2+|\nabla_s h|^2\) has a uniform positive lower bound. Discarding
that part costs \(O(\mathcal D)\) mass.

For each ball of mass \(M_{\rm ball}>0\) use one row of length
\(\sqrt{M_{\rm ball}}\) at the chart mean \(\bar\varsigma\). Use a zero
row for an empty ball and keep the old lengths. Within the ball, \[
 \int|\varsigma-\bar\varsigma|^2\,d\nu
 =\frac{1}{2M_{\rm ball}}\iint|\varsigma-\widetilde\varsigma|^2\,d\nu\,d\nu
 \le C\int|\nabla_s h|^2\,d\nu
 \tag{Q.40}
\] by expanding the square and using (Q.39) and equivalence of chart and
spherical norms. There is no lower mass requirement. The resulting
finite array need have no symmetry. Its energy \(E_{\rm fin}\) satisfies
\[
 |E_{\rm fin}-E|\le C\mathcal D,\qquad
 \|\nabla E_{\rm fin}\|\le C\sqrt{\mathcal D}.
 \tag{Q.41}
\] In detail, the output change in feature norm and the field change in
\(C^1\) are \(O(\sqrt{\mathcal D})\) by (Q.40), Cauchy-Schwarz and the
source Lipschitz bounds, including the discarded mass since
\(\mathcal D\) is bounded. Pairing the output change with the original
residual integrates \(h(\bar\varsigma)-h(\varsigma)\) in each ball. The
linear Taylor terms at the mean cancel, and (Q.40) and bounded \(h\) on
the discarded set give \(O(\mathcal D)\). Adding half the squared output
change proves the energy bound. At each mean the magnitude of the finite
field and its gradient is bounded by the original magnitudes at a point
in the ball plus \(C(|\varsigma-\bar\varsigma|+\sqrt{\mathcal D})\).
Square and integrate over the ball, then sum and use (Q.10), (Q.38) and
(Q.40). The old values change by \(O(\sqrt{\mathcal D})\) as well,
proving the gradient bound.

As the state tends weakly to the limit the finite rows converge to the
corresponding limiting array of energy \(E_\infty\). Indeed ball
boundaries relative to the hemisphere have no limiting mass, so masses
and chart first moments converge by continuous cutoffs. Vanishing masses
give rows tending to zero regardless of direction. The limiting law is
supported on the centres by Lemma 3.

We apply Lemma 9 to an analytic function of additional variables. Write
each finite new row as a signed length times a sphere direction in local
analytic coordinates, retaining the old length variables. For every
occurrence of \(J(q)\) in the finite energy, including self pairs, take
a separate real angle \(\psi\) and replace that occurrence by \[
 \cos\psi+\psi q-1 .
 \tag{Q.42}
\] The resulting function is real analytic. On the graph
\(\psi=\arcsin q\) its value agrees with the original, its angle
derivatives vanish and the derivative of (Q.42) in \(q\) is \(J'(q)\),
including at the endpoints. Hence the analytic gradient there has norm
at most \(C\|\nabla E_{\rm fin}\|\) by the bounded differential of the
map from lengths and directions to rows on smaller charts. This uses
only the first derivative of \(J\) and no derivative of inverse sine. At
zero radius the squared length makes the first variations in radius and
direction zero.

The graph above a small closed array ball, with bounded signed lengths
and all directions allowed at zero, is compact before choosing charts.
The fibre over the limiting array has value \(E_\infty\). Cover it by
finitely many chart neighbourhoods from Lemma 9 and take the largest
exponent, restricting energy differences to at most one. All lifts of
sufficiently close arrays belong to the cover by compactness. Thus
\(|E_{\rm fin}-E_\infty|^\vartheta\le C\|\nabla E_{\rm fin}\|\). Using
(Q.41) and \(\vartheta\ge1/2\) proves (Q.34).

Finally on any stay in this neighbourhood with \(E>E_\infty\), \[
 -\frac{d}{dt}(E-E_\infty)^{1-\vartheta}
 \ge (1-\vartheta)\sqrt{\mathcal D}/C .
 \tag{Q.43}
\] Equality of \(E\) with its limit gives a constant tail by (Q.10) and
the speed formula. Otherwise the remaining length during the stay from
time \(t\) is at most \(C(E(t)-E_\infty)^{1-\vartheta}/(1-\vartheta)\).
The weak metric of Lemma 3 is bounded by a constant times row distance
on bounded sets by (Q.37) applied to bounded Lipschitz tests and by the
old length squares. Choose a metric ball of radius \(\epsilon_*\) about
the limit inside the neighbourhood. At a sufficiently late return within
\(\epsilon_*/3\) the distance cost before any exit is below
\(\epsilon_*/3\). Continuity precludes exit. Finite length and
completeness of \(\mathcal H\) give a row limit and hence a singleton
weak limit, contradicting Lemma 7. This proves the last assertion of the
lemma. \(\square\)

\subsection{Geometry of the disc}

We now have \(n=2\). Use reflections to describe points in the closed
positive quadrant. A mixed point has both coordinates positive there.
Interior and circle refer to \(|x|<1\) and \(|x|=1\) respectively. At
any mixed critical point both quotients \(\partial_i f/x_i\) equal
\(\chi=x\cdot\nabla f\) by (Q.6), and in the interior they vanish since
\(I-xx^T\) is invertible.

\textbf{Lemma 11.} For \(x_j>0\) and the other index \(i\), \[
 \frac{\partial_j f}{x_j}\ge U(x_j)K_{ji}.
 \tag{Q.44}
\] At a limit with mixed support, \(H_i>0\) implies strict stability of
pole \(i\). Mixed interior support implies both \(H_i>0\).

\textbf{Proof.} Take nonnegative source coordinates by sign averaging.
Let \(A_+\) and \(A_-\) be respectively the half sum and half difference
of \(\arcsin(x_iv_i+x_jv_j)\) and \(\arcsin(x_iv_i-x_jv_j)\). Both are
nonnegative. The half sum increases weakly in both products by
differentiation, since the first argument has greater or equal absolute
value, and by continuity at the boundary. Raise \(x_i,v_j\) to
\(\sqrt{1-x_j^2},\sqrt{1-v_i^2}\) with \(x_j,v_i\) fixed. Writing
\(v_i=\sin\omega\), \(x_j=\sin\upsilon\) with angles in \([0,\alpha]\),
the arguments become \(\sin(\omega+\upsilon)\) and
\(\sin(\omega-\upsilon)\). Their inverse sines are at most
\(\omega+\upsilon\) and exactly \(\omega-\upsilon\) respectively. Hence
\(A_+\le\arcsin v_i\). Since \(\cos A_+\sin A_-=x_jv_j\) and
\(0\le A_-\le\alpha\), convexity of arcsine on \([0,1]\) gives \[
 A_-\le \arcsin\left(\frac{x_jv_j}{\sqrt{1-v_i^2}}\right)
       \le \frac{v_j}{\sqrt{1-v_i^2}}\arcsin x_j
 \quad(v_i<1).
 \tag{Q.45}
\] For \(v_i=1\) the product \(v_j A_-\) is zero. Its integral is
\(\partial_j Q\), proving (Q.44).

At a mixed support point with \(H_i>0\) we have
\(\chi\le U(x_i)H_i/\alpha<H_i\) by (Q.16) and \(x_i<1\). If
\(K_{ji}\ge0\), (Q.44) gives \(\chi\ge K_{ji}\), and for negative
\(K_{ji}\) the conclusion is immediate. At a mixed interior support
point \(\chi=0\), and mixed mass makes \(\varphi_i(|x_i|)<\varphi_i(1)\)
for each coordinate. Equation (Q.16) therefore gives both \(H_i>0\).
\(\square\)

\textbf{Lemma 12.} At a limit with mixed circle support and no mixed
interior support, \(D_j\ge c\) for each pole, with equality only at a
critical zero.

\textbf{Proof.} Measure angle \(\theta\) from pole \(j\) towards pole
\(i\), so \((x_j,x_i)=(\cos\theta,\sin\theta)\),
\(0\le\theta\le\alpha\). Write \(h_\circ\) for this restriction. An open
\(j\) axis source already gives \(D_j>c\) by (Q.19). Otherwise the only
possible sources away from the circle are zero and a single radius \(r\)
on the open \(i\) axis by (Q.18). Its total mass is denoted by
\(m_{\rm ax}\), with \(m_{\rm ax}=0\) and \(r=1/2\) if absent. This
radius, if present, is isolated in the folded support and carries an
atom.

Push the full circle restriction of \(\nu\) to angles modulo \(\pi\),
obtaining \(\sigma\). Fold \(\sigma\) by reflection to \([0,\alpha]\),
obtaining \(\rho\). Thus \(\rho=2\sigma\) in the open quadrant and the
folded atom at either endpoint equals the full projective atom there.
The support of the circle restriction is contained in the full support.
Here the possible interior sources form a finite set away from the
circle, so all circle support points occur in this restriction.

If \(h_\circ(0)=0\) the pole is critical by reflection. Otherwise there
is no pole source there. The first folded circle support angle
\(\theta_*\) exists by compactness, belongs to \((0,\alpha)\) by mixed
support, and \(h_\circ(\theta_*)=h_\circ'(\theta_*)=0\). Define the
periodic circle kernel of period \(\pi\) by \[
 \mathsf K_\circ(\theta)=1+J(\cos\theta)
       =\sin\theta+(\alpha-\theta)\cos\theta\quad(0\le\theta\le\pi).
 \tag{Q.46}
\] For \(0\le\theta\le\phi\le\alpha\) the average of
\(\mathsf K_\circ(\phi-\theta)\) and \(\mathsf K_\circ(\phi+\theta)\) is
\(\sin\phi(\cos\theta+\theta\sin\theta)+(\alpha-\phi)\cos\phi\cos\theta\)
by angle addition, also at endpoint sources. Integrate against \(\rho\),
subtract both teachers
\(\mathsf K_\circ(\theta)+\mathsf K_\circ(\alpha-\theta)\) and collect
the constants. For \(0\le\theta\le\theta_*\) this gives \[
 \begin{aligned}
 h_\circ(\theta)&=A_\circ(\cos\theta+\theta\sin\theta)-H_j\cos\theta
 -(\sin\theta-\theta\cos\theta)+d_\circ+m_{\rm ax}J(r\sin\theta),\\
 A_\circ&=\int\sin\phi\,d\rho(\phi)-1\ge-1,\qquad
 d_\circ=c+2-\rho([0,\alpha]).
 \end{aligned}\tag{Q.47}
\] Indeed the remaining cosine coefficient is
\(\int(\alpha-\phi)\cos\phi\,d\rho-\alpha=-H_j\). In this gap without a
starting pole source, for \(0<\theta\le\theta_*\), \[
 q_\circ(\theta):=\frac{h_\circ'(\theta)}{\sin\theta}
 =A_\circ\theta\cot\theta+H_j-\theta+
 m_{\rm ax}r\cot\theta\,\arcsin(r\sin\theta).
 \tag{Q.48}
\] The last term is nonincreasing. The factor \(\theta\cot\theta\)
decreases since \(\sin\theta\cos\theta<\theta\). The factor
\(\arcsin(r\sin\theta)/\theta\) is nonincreasing by concavity of its
numerator, whose second derivative is
\(-r(1-r^2)\sin\theta/(1-r^2\sin^2\theta)^{3/2}\).

Subtract \(q_\circ(\theta_*)=0\) and integrate against \(\sin\theta\).
Since \(A_\circ\ge-1\), \[
 \begin{aligned}
 -h_\circ(0)&\ge
 \int_0^{\theta_*}\sin\theta\,
   [\theta_*-\theta-\theta\cot\theta+\theta_*\cot\theta_*]\,d\theta\\
 &=(1-\tan(\theta_*/2))(\theta_*-\sin\theta_*)>0 .
 \end{aligned}\tag{Q.49}
\] The three contributions are \(\theta_*-\sin\theta_*\),
\(1-\cos\theta_*-\theta_*\sin\theta_*\) and
\(\theta_*\cot\theta_*(1-\cos\theta_*)\). Both final factors are
positive for \(0<\theta_*<\alpha\). Since \(h_\circ(0)=c-D_j\), this
proves the inequality. Either index can be the starting pole for this
same law. \(\square\)

\subsection{The circle equation and its gaps}

Keep the angular convention and measures of Lemma 12. For the next two
lemmas assume there is no mass at zero, no open \(j\) axis source and no
mixed interior support. The remaining sources are the circle and the
possible open \(i\) axis pair of mass \(m_{\rm ax}\).

\textbf{Lemma 13.} On \((0,\alpha)\) in distributions, \[
 \begin{aligned}
 (\partial_\theta^2+1)^2 h_\circ&=\mathfrak g(\theta)+4\sigma,\\
 \mathfrak g(\theta)&=c+2-R+
 m_{\rm ax}\frac{(1-r^2)^2(1+2r^2\sin^2\theta)}
                  {(1-r^2\sin^2\theta)^{5/2}} .
 \end{aligned}\tag{Q.50}
\] The forcing \(\mathfrak g\) is constant for \(m_{\rm ax}=0\) and
strictly increasing otherwise. The third derivative has one-sided traces
with nonnegative jumps inside, and \[
 h_\circ'''(0+)=2(\sigma\{0\}-1).
 \tag{Q.51}
\]

\textbf{Proof.} Here \(\sigma\) is the student measure on angles modulo
\(\pi\). The signed measure in Appendix M, (M.15), corresponds for the
circle terms to \(\sigma-\delta_0-\delta_\alpha\). By (Q.46), on
\((0,\pi)\) one has \((\partial_\theta^2+1)\mathsf K_\circ=2\sin\theta\)
and \(\mathsf K_\circ'''=2\cos\theta+(\alpha-\theta)\sin\theta\). The
periodic extension is \(C^2\) with third derivative jump four at zero.
Thus its convolution with the circle measure contributes \(4\sigma\),
and the teachers contribute \(-4\delta_0-4\delta_\alpha\) on the
projective circle. The constant outside the kernels \(1+J\) is
\(c+2-R\).

For the axial kernel put \(q=r\sin\theta\), \(s_r=\sqrt{1-q^2}\),
\(d_r=1-r^2\) and \(\mathcal L=\partial_\theta^2+1\). From \(q''=-q\),
\((q')^2=r^2-q^2\) one obtains \[
 \begin{aligned}
 \mathcal L(1+J(q))&=2s_r-d_r/s_r,\qquad
 \mathcal L s_r=d_r/s_r^3,\\
 \mathcal L(1/s_r)&=[1+r^2+(2r^2-4)q^2]/s_r^5 .
 \end{aligned}\tag{Q.52}
\] Substitution gives \(d_r^2(1+2q^2)/s_r^5\) after two applications,
proving (Q.50) and the monotonicity. The fourth derivative is a finite
measure locally also across the poles by the full equation. Hence the
third derivative has a representative of bounded variation, obtained by
integrating this measure and adding a constant. Its jumps are the atoms.
At zero the jump is twice the right trace by reflection, giving (Q.51).
\(\square\)

Define the closed set of double zeros \[
 Z_\circ=\{\theta\in[0,\alpha]:h_\circ(\theta)=h_\circ'(\theta)=0\}.
 \tag{Q.53}
\] It contains all folded circle support angles. A gap between
consecutive members has no circle mass inside. We refer to the zero
value and zero first derivative at both ends as clamped conditions.

\textbf{Lemma 14.} On a clamped gap \((\theta_0,\theta_1)\) of length
\(\ell=\theta_1-\theta_0\), the curvature \(h_\circ''\) at either
endpoint is a positive linear functional of the forcing on the gap. For
unit forcing its value is \[
 \mathcal B(\ell)=\frac{\ell-\sin\ell}{\ell+\sin\ell},
 \tag{Q.54}
\] strictly increasing for \(0<\ell\le\alpha\). If \(\mathfrak g\) is
strictly increasing and either curvature is zero, then
\(\mathfrak g(\theta_0)<0<\mathfrak g(\theta_1)\). If the right
curvature is zero in this case, \(h_\circ'''(\theta_1-)>0\).

\textbf{Proof.} Use inward distance \(\varpi\) from the chosen endpoint
and denote the restriction and forcing in this coordinate by
\(\widetilde h_\circ,\widetilde{\mathfrak g}\). Let \(K_2\) be the
endpoint second derivative and \(T_3\) the inward third trace. Set \[
 G(\varpi)=\tfrac12(\sin\varpi-\varpi\cos\varpi),\qquad
 P(\varpi)=G'(\varpi)=\tfrac12\varpi\sin\varpi .
 \tag{Q.55}
\] Both solve the homogeneous fourth order equation with zero value and
first derivative at zero. Their second and third derivatives there are
respectively \((0,1)\) and \((1,0)\). Thus \[
 \widetilde h_\circ(\varpi)=K_2P(\varpi)+T_3G(\varpi)
       +\int_0^\varpi G(\varpi-s)\widetilde{\mathfrak g}(s)\,ds .
 \tag{Q.56}
\] Differentiation verifies the equation and initial data. Uniqueness
follows by solving the homogeneous second order equation twice with zero
data. On intervals with interior mass, add the convolution with
\(4\sigma\) restricted to the interior in the same coordinate. Indeed
\(G\) extended by zero to negative arguments has third derivative jump
one at zero, so applying the fourth order operator to this convolution
gives exactly the measure. The added term has zero initial data,
including the inward third trace since there is no initial atom in the
restriction.

For \(0<\varpi\le\alpha\), \(G>0\) since \(P>0\), and \(k_\circ=G'/G\)
strictly decreases since \(4(G''G-G'^2)=\sin^2\varpi-\varpi^2<0\).
Subtract \(k_\circ(\ell)\) times the value condition from the derivative
condition at \(\ell\). This gives \[
 \int_0^\ell G(\ell-s)[k_\circ(\ell-s)-k_\circ(\ell)]
                \widetilde{\mathfrak g}(s)\,ds
 = K_2[P(\ell)k_\circ(\ell)-P'(\ell)] .
 \tag{Q.57}
\] The bracket on the right is \(-G(\ell)k_\circ'(\ell)>0\). The
integral weight is strictly positive in the interior, proving positivity
and the sign change assertion. For unit forcing
\(\int_0^\ell G=1-\cos\ell-\ell\sin\ell/2\). Solving (Q.57) gives, with
functions evaluated at \(\ell\), \[
 K_2=\frac{G^2-P\int_0^\ell G}{P^2-GP'}
     =\frac{(\ell-\sin\ell)^2}{\ell^2-\sin^2\ell}=\mathcal B(\ell).
 \tag{Q.58}
\] This increases strictly since \(\sin\ell/\ell\) decreases, as seen
from \(G(\ell)>0\).

If the right curvature vanishes and \(\mathfrak g\) strictly increases,
measure inward from the right. Then \(\widetilde{\mathfrak g}\) strictly
decreases while \(k_\circ(\ell-s)-k_\circ(\ell)\) strictly increases
with \(s\). Under the probability density proportional to \(G(\ell-s)\)
their covariance is strictly negative. Indeed it is half the integral
over two independent draws of the product of the two differences,
negative off the diagonal. All integrals exist since \(Gk_\circ=G'\).
Equation (Q.57) gives zero mean product and the increasing factor has
positive mean. Hence the mean forcing is strictly positive. In (Q.56) at
\(\ell\) this forces \(T_3<0\), that is, \(h_\circ'''(\theta_1-)>0\).
\(\square\)

\subsection{A pole with zero radial curvature}

\textbf{Lemma 15.} At a state of \(\mathcal K\) with \(H_j=0\) and
\(H_i\ge0\), there is mixed circle support. Every critical zero is
nondegenerate except possibly at poles with vanishing \(H\). At each
such pole which is a critical zero, the angular second derivative is
nonzero.

\textbf{Proof.} There must be mass intermediate in \(j\). Otherwise
\(H_j=0\) gives unit mass at pole pair \(j\), whence \(D_j=c=0\). All
other sources lie on the \(i\) axis. By (Q.19) and Lemma 6 there must be
a second pole pair, of unit mass by its value equation, giving a fit by
(Q.14). With intermediate mass, (Q.16) gives \(F_j<0\), \(D_j<0\) and \[
 \partial_j f/x_j<0\qquad (0<|x_j|<1).
 \tag{Q.59}
\] This excludes open \(j\) axis and mixed interior support.
Intermediate mass therefore requires mixed circle support. By Lemma 12,
\(c\le D_j<0\), excluding zero. Lemmas 13 and 14 apply.

In the interior, (Q.59) restricts every critical zero to the open \(i\)
axis. The axial second derivative of \(f\) there is positive by (Q.18)
and strict increase with positive derivative of \(\varphi_i\) from mixed
mass. Its transverse second derivative is at most \(F_j<0\) by passage
to the face in (Q.16), and the cross derivative vanishes by reflection.
The projected coordinates are a smooth chart in the interior, and at a
critical point the ordinary coordinate Hessian represents the spherical
Hessian in that basis. At a mixed circle critical zero the lift
curvature of \(h\) is \(\chi<0\) by (Q.59), as follows by replacing
\(x\) by \(\sqrt{1-y^2}\,x\) in \(c-f\). The cross term vanishes by
reflection in \(y\). Poles with positive \(H\) are strictly stable by
Lemma 11. It remains to study angular curvature on \(Z_\circ\).

First, the constant forcing in (Q.50) when \(m_{\rm ax}=0\) cannot be
zero here. If it were and there were at least two double zeros, the
field would vanish between the extreme double zeros. Indeed it vanishes
on \(Z_\circ\) and on each complementary gap the homogeneous clamped
equation gives \(\int(h_\circ''+h_\circ)^2=0\) by two integrations by
parts, hence zero solution by the initial data. At both extremes the
curvature is then zero by continuity. Any remaining outer interval from
an extreme to a pole has solution \(T_3G\) in distance from the extreme
by (Q.56). The pole derivative is zero by reflection and \(G'>0\) at
positive distance, forcing \(T_3=0\). Vanishing on the whole quadrant
excludes mixed circle mass by (Q.50). If there is only one double zero,
it must be mixed and all the mass folds to this angle \(\theta_*\). Zero
forcing would imply \(R=2+c<2\). Yet (Q.47) and (Q.48) with
\(H_j=m_{\rm ax}=0\) give \[
 R\sin\theta_*-1=A_\circ=\tan\theta_*,
 \qquad R=1/\sin\theta_*+1/\cos\theta_*>2 .
 \tag{Q.60}
\] This proves the exclusion.

If \(0\in Z_\circ\), double zeros cannot accumulate there from the
right. The one-sided Taylor expansion through order three, obtained by
integrating the third derivative with its right trace, would give
\(h_\circ''(0)=h_\circ'''(0+)=0\). By (Q.51) the pole would have unit
mass, which together with mixed mass makes \(H_j<0\). Hence a next
double zero exists by closedness and mixed support. When
\(m_{\rm ax}>0\), the angular curvature at zero is \(-K_{ij}>0\) by
\(K_{ij}\le F_i<0\) from (Q.19). Otherwise the constant nonzero forcing
gives nonzero curvature by Lemma 14 on this first gap. The same
reasoning applies from the other pole if \(H_i=0\) and
\(\alpha\in Z_\circ\), since then (Q.19) excludes either open axis.

If \(0\notin Z_\circ\), the least double zero \(\theta_{\min}\) is mixed
and at or before the first circle source. Formula (Q.48) applies up to
it, and \[
 \frac{q_\circ(\theta)}{\theta\cot\theta}
 =A_\circ-\tan\theta+
      m_{\rm ax}r\,\frac{\arcsin(r\sin\theta)}{\theta}.
 \tag{Q.61}
\] Its derivative is at most \(-\sec^2\theta\) by the concavity used in
Lemma 12. Since \(q_\circ(\theta_{\min})=0\), this gives
\(h_\circ''(\theta_{\min})=\sin\theta_{\min}\,q_\circ'(\theta_{\min})<0\),
using left derivatives and \(C^2\) continuity even at an atom.

Suppose some mixed double zero has zero curvature. There is a first such
angle \(\theta_z\), by restricting to the closed interval up to any
candidate and using the nonzero curvature at \(\min Z_\circ\). If there
is an immediate predecessor in \(Z_\circ\), Lemma 14 and exclusion of
constant zero forcing show that \(\mathfrak g\) strictly increases,
\(\mathfrak g(\theta_z)>0\) and \(h_\circ'''(\theta_z-)>0\). The jump is
nonnegative. Starting at \(\theta_z\) with zero value, slope and
curvature, formula (Q.56) to the right gives a strictly positive field
all the way to \(\alpha\). Indeed the right trace multiplies \(G>0\),
the forcing is positive and the interior mass convolution is
nonnegative. An atom at the final endpoint contributes zero to its
value. This contradicts \(h_\circ(\alpha)=c-D_i\le0\) by Lemma 12.

It remains possible that \(\theta_z\) is accumulated from the left.
Every earlier double zero is isolated, since an accumulation of double
zeros forces zero curvature by differentiating \(h_\circ'\) along them.
Starting at the least double zero, take successive next zeros by
closedness and isolation. They form an infinite sequence tending to
\(\theta_z\), since an earlier accumulation and an immediate predecessor
are both excluded. If \(\mathfrak g(\theta_z)>0\), then \[
 h_\circ''''=\mathfrak g-2h_\circ''-h_\circ+4\sigma
 \tag{Q.62}
\] dominates a strictly positive constant times Lebesgue measure nearby
by continuity. Integrating shows \(h_\circ''\) is strictly convex there.
This precludes the infinitely many zeros of \(h_\circ''\) obtained
between successive zeros of \(h_\circ'\) by Rolle\textquotesingle s
theorem (\emph{Principles of Mathematical Analysis}, third edition,
Theorem 5.10). Otherwise \(\mathfrak g<0\) immediately to the left by
monotonicity and exclusion of constant zero. At a shared endpoint
\(\theta_v\) of two successive gaps there, of lengths \(\ell_1,\ell_2\)
in increasing angular order, Lemma 14 gives \[
 \mathfrak g(\theta_v)\mathcal B(\ell_2)
 \le h_\circ''(\theta_v)
 \le\mathfrak g(\theta_v)\mathcal B(\ell_1).
 \tag{Q.63}
\] The forcing is at least the endpoint value on the right and at most
that value on the left. Its negative sign and (Q.54) give
\(\ell_2\ge\ell_1\). Infinitely many such positive nondecreasing lengths
cannot fit in a finite interval. This finishes the angular argument and
proves the lemma. \(\square\)

\subsection{Connectedness and convergence}

\textbf{Lemma 16.} Under the positive energy supposition both \(H_i\)
are positive throughout \(\mathcal K\).

\textbf{Proof.} By Lemma 7 there is a limit with \(c\ge0\). At every
such limit there is mixed support by Corollary 8. Mixed interior support
suffices by Lemma 11. Otherwise Lemma 12 gives \(D_i\ge c\) for each
index and the strict comparisons in (Q.16) give \(H_i>0\) for both.

Thus the relatively open subset of \(\mathcal K\) where both \(H_i\) are
positive is nonempty. If proper, it has a relative boundary point by
connectedness, approached by a sequence from the subset. At that point
\(\min_i H_i=0\) by continuity. Lemma 15 gives mixed support there, so
mixed mass persists along the sequence by testing with a nonnegative
continuous function supported where both coordinates are nonzero and
having positive limiting integral.

At each approximating state Lemma 10 gives a degenerate critical zero.
Indeed absence of such a zero would give (Q.34), confinement on a late
return by (Q.43) and a singleton limit, excluded by Lemma 7. A
subsequence of the chosen zeros converges on the compact hemisphere. By
\(C^2\) convergence it gives a degenerate critical zero at the boundary
state. Lemma 15 leaves only a pole with vanishing \(H\), say pole \(j\),
with nonzero angular second derivative.

Use the other coordinate \(x_i\) and the lift coordinate \(y\) as a
chart about that pole. The \(x_i\) second derivative at the pole is the
angular curvature, so it stays bounded away from zero with fixed sign in
a common neighbourhood for the late approximants. The \(x_i\) derivative
vanishes on \(x_i=0\) by reflection. Integrating across this face shows
that nearby critical points must lie on it. At the pole itself both
Hessian entries are positive for the approximants by Lemma 11. Elsewhere
on the face near the pole the axial radius \(\sqrt{1-y^2}\) has nonzero
derivative in \(y\). At a critical point the axial derivative vanishes,
and (Q.18) with intermediate mass gives strictly positive second
derivative of \(f\) in the radius. At this root the second derivative of
\(h\) in \(y\) is the negative axial second derivative of \(f\)
multiplied by the square of the radius derivative, hence is nonzero.
Reflection in \(x_i\) removes the cross term. This contradicts
degeneracy along the sequence and proves the lemma. \(\square\)

\textbf{Lemma 17.} At every state in \(\mathcal K\) under the same
supposition both poles are strictly stable and \[
 D_1+D_2-2c>0 .
 \tag{Q.64}
\]

\textbf{Proof.} With mixed support, strict stability follows from Lemmas
11 and 16. Without mixed support, \(c<0\) by Corollary 8 and both axes
occur by Lemma 6. A pole on axis \(i\) would exclude an open source
there by (Q.19), so its pair mass would be \(1-c/\beta\) and
\(H_i=\alpha c/\beta<0\). Thus both open axes occur, giving \(F_i<0\)
and \(D_i>c\) by (Q.19). Since \(K_{ji}\le F_j\), both poles are
strictly stable and (Q.64) holds in this case.

For \(c\ge0\), (Q.14) gives \(D_1+D_2-2c=2E_\infty+bc>0\). For \(c<0\)
and mixed interior support choose such a point \(x\) in the positive
quadrant. Its two derivative quotients vanish. Removing the nonnegative
mixed terms of the student derivative series in Lemma 4 gives
nonnegative axial derivatives at the separate radii \(x_i\). By (Q.18)
and monotonicity of \(\varphi_i\), \(D_i\ge f(x_i e_i)\). Likewise sign
averaging (Q.12) leaves nonnegative mixed terms in \(Q\), so \[
 D_1+D_2\ge f(x_1e_1)+f(x_2e_2)\ge f(x)=c>2c.
 \tag{Q.65}
\]

In the remaining case \(c<0\) with mixed circle support and no mixed
interior support, Lemma 12 suffices unless both poles are double zeros.
Then (Q.19) excludes both open axes and \(c<0\) excludes zero. Equation
(Q.50) has constant forcing \(\mathfrak g=c+2-R\). Both endpoint
curvatures are positive by strict stability. Hence zero is isolated in
\(Z_\circ\) and a first clamped gap exists. Its far endpoint is mixed
because mixed circle support exists. The starting curvature equals
\(\mathfrak g\mathcal B(\ell)\) by Lemma 14, so \(\mathfrak g>0\). Its
end curvature is positive as well. This isolates that endpoint and gives
a next gap since \(\alpha\in Z_\circ\). On both gaps, at either end the
inward third trace is strictly negative. Indeed (Q.56) at the opposite
endpoint has zero left side and strictly positive contributions from the
curvature and the forcing. At the shared endpoint the left third trace
is therefore positive and the right trace negative, a negative jump
contrary to Lemma 13. This proves (Q.64). \(\square\)

\textbf{Proof of Theorem 1.} By compactness, (Q.64) has a uniform
positive lower bound at all sufficiently late times. Its time average
therefore has positive lower limit. Adding (Q.22) for the two strictly
stable poles gives upper limit at most zero. This contradiction proves
\(E_\infty=0\) for two lines, and Corollary 8 gives the same conclusion
for one line. The moment argument following Lemma 3 identifies every
limit with the fit. Compactness gives weak convergence of the whole
trajectory and convergence of old masses. Lemma 2 gives \(C^2\)
convergence of the lifted potential to zero, and (Q.4) and (Q.5) give
the remaining field and pole limits. Restoring the original units proves
(Q.9). \(\square\)

\section{Every fixed number of teacher neurons with unequal weights}\label{app:R}
\subsection*{Overview}
\addcontentsline{toc}{subsection}{Overview}

A teacher coordinate starts at scale \(d^{-1/2}\) and grows initially at
a rate given by its weight. Lines whose predicted arrival times stay a
bounded distance apart enter one limiting flow. Their time differences
become factors multiplying independent Gaussian coordinates. We control
the mass carried by these coordinates through all earlier arrivals, even
when the intervening times diverge arbitrarily slowly.

Equal factors give a symmetric flow. A positive lower bound on the final
energy of any unsuccessful flow extends this conclusion to a small
positive spread of arrival times. We then separate groups by a fixed
gap. If no such gap worked, a sequence of unsuccessful flows would split
in the limit into successful ones. We implement this argument by
realizing the flows in increasing dimensions. Finally, comparison at one
deterministic time transfers small loss to finite training.

\subsection{Setting and conclusions}

Let \(k\ge1\) be an integer. Let \(e_1,\ldots,e_k\) be orthonormal in
\(\mathbb R^d\), let \(X\) have the standard Gaussian law there and put
\(\Lambda=\sum_i a_i\) for positive weights \(a_i\). Write \(|\cdot|\)
for Euclidean length or absolute value and \(\|\cdot\|\) for the norm of
the indicated Hilbert space. Use the Euclidean metric on the parameters
\(\Theta\), summing squared lengths over the rows \(z_l\) of \(Z\). With
\(v_+=\max(v,0)\) for a scalar \(v\), the student and teacher are \[
\begin{array}{c|c|c}
 & f_\Theta(X)& f_*(X)\\ \hline
 |x|&\sum_l |z_l|\,|z_l^TX|&\sum_i a_i|e_i^TX|\\
 \mathrm{ReLU}&\mathbf b^TX+\sum_l |z_l|(z_l^TX)_+
 &\mathbf b_*^TX+\sum_i a_i(e_i^TX)_+
\end{array} \tag{R.1}
\] where \(\mathbf b_*\) is arbitrary. Train all parameters. Start the
linear coefficient at \(\mathbf b_0=\mathbf b_*+\tfrac12\sum_i a_i e_i\)
and omit it in the absolute value model. Draw independent
\(Y_l\sim N(0,S_0 I_d/(md))\), \(1\le l\le m\). Start with the \(m\)
rows \(Y_l\) for absolute values and the \(2m\) rows \(\pm Y_l/\sqrt2\)
for ReLU. There are no subsequent constraints. In the uniform continuum
replace sums by integrals over uniform spherical probability with the
corresponding \(L^2\) metric and start at \(\sqrt{S_0}\,\omega\) for
label \(\omega\).

For an independent sequence of copies \(X_j\) labelled by \(f_*\),
define \[
 \mathcal L=\tfrac12\mathbb E(f_\Theta-f_*)^2,\qquad
 \mathcal L_N=\tfrac1{2N}\sum_{j=1}^N(f_\Theta(X_j)-f_*(X_j))^2 .
 \tag{R.2}
\] Population flow is \(\dot\Theta=-\nabla\mathcal L\) in physical time
\(s\). In empirical flow take any absolutely continuous solution of
\(\dot\Theta\in-\mathcal G_N(\Theta)\) almost everywhere. Here
\(\mathcal G_N\) consists of the formal gradients of (R.2) with
independent choices of slope at each kink for each row and observation,
in \([-1,1]\) for absolute values and \([0,1]\) for ReLU. The
differential at a zero row is zero. We also use the smaller inclusion
with the closed convex hull of limits of ordinary gradients at nearby
differentiability points. Full batch descent subtracts the step size
times any element of \(\mathcal G_N\) at the current iterate.

Write \(\mu=\sqrt{2/\pi}\) and let \(\ell=1\) for absolute values and
\(\ell=1/2\) for ReLU. Use primes for differentiation in normalized
time, including translations of that time. For a weight bound
\(\kappa\ge1\) define \[
 t=\ell^2\mu^2s,\qquad t_i=\frac{\log d}{2a_i},\qquad
 t_0=(\kappa+1)\log d,\qquad \alpha=\pi/2,\qquad\beta=\alpha-1
 \tag{R.3}
\] with natural logarithms. For a nonzero row put \(r=|z|^2\),
\(u=z/|z|\). The direction measure \(M\) sums or integrates
\(r\delta_u\) and has mass \(S\). Write \(u_i=e_i^Tu\),
\(x=(u_i)_{i\le k}\), \(y=\sqrt{1-|x|^2}\) and \(p=x/y\) for \(y>0\).
Denote the projection to \(x\) by \(M_{\rm proj}\), identifying the ball
with its lift \((x,y)\) to the unit hemisphere. Write
\(\pi_i=(\delta_{e_i}+\delta_{-e_i})/2\) also in teacher coordinates.
With Gaussian \(L^2\) norm set \[
 \psi_u=|u^TX|/\mu,\qquad \mathcal F=\int\psi_u\,dM,\qquad
 \mathcal F_*=\sum_i a_i\psi_{e_i},\qquad
 E=\tfrac12\|\mathcal F-\mathcal F_*\|_2^2 .
 \tag{R.4}
\]

\textbf{Theorem 1.} Consider orthonormal teachers and either of the
activations \(|x|\) and ReLU in (R.1). For each fixed integer \(k\ge1\)
and \(\kappa\ge1\) there exist \(0<\rho<G<\infty\) and \(0<P<\infty\)
depending only on \(k,\kappa\) with the following property. Fix
\(c_1,c_2>0\). Allow deterministic data depending on \(d\) with \[
 1/\kappa\le a_i\le\kappa,\qquad c_1/d\le S_0\le c_2d .
 \tag{R.5}
\] Order the lines by increasing date \(t_i\). Split at every adjacent
gap strictly greater than \(G\). Each resulting part must have at most
two members or have last date minus first date at most \(\rho\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Population flow.} For every \(m\ge\lceil d^P\rceil\) the loss
  at normalized time \(t_0\) is \(o(1)\) in probability. With
  probability \(1-o(1)\) the parameters converge to an exact fit. In the
  uniform continuum the loss at \(t_0\) is \(o(1)\) and for each
  sufficiently large \(d\) it tends to zero as time tends to infinity.
\item
  \textbf{Finite samples and full batch descent.} Take
  \(m=\lceil d^P\rceil\). For fixed \(A>0\) there are \(T,C_{\rm s}>0\)
  depending only on \(k,\kappa,A\) such that with joint probability
  \(1-o(1)\), simultaneously for both models and every prefix
  \(N\ge\lceil d^{C_{\rm s}}\rceil\), all empirical flows have
  \textbf{population loss} at most \(d^{-A}\) at physical time \(d^T\).
  Both inclusions admit global solutions. Every full batch descent with
  step \(d^{-C_{\rm s}}\) has this accuracy at index
  \(\lfloor d^{C_{\rm s}+T}\rfloor\).
\item
  \textbf{Learning times.} In the uniform continuum, for fixed
  \(1/2<q<1\) and \(0<\theta<1\), the first normalized time with
  \(M\{u_i^2\ge q\}\ge\theta a_i\) is \(t_i+O(1)\). The same estimate
  holds for first simultaneous attainment within an exact tie. For a cut
  after a distinct date let \(I\) contain all lines through that date.
  At times with diverging delay after it and diverging time remaining to
  the next distinct date, requiring only the delay for the last date, \[
   M_{\rm proj}=\sum_{i\in I}a_i\pi_i+\sum_{j\notin I}a_j\delta_0+o(1),
   \qquad E=\frac{\beta}{2}\sum_{j\notin I}a_j^2+o(1).
   \tag{R.6}
  \] The measure error is weak.
\end{enumerate}

The asymptotics are uniform over the indicated deterministic data and
population widths. Events may depend on the data. Dimension thresholds
may depend on \(c_1,c_2\), and the time offsets may also depend on
\(q,\theta\). The empirical conclusions concern the specified finite
times.

\textbf{Corollary 2.} For \(k=1,2\) no further condition on (R.5) is
needed. For \(k\ge3\) every list excluded by the date condition has a
part of at least three lines with spread greater than \(\rho\) and
adjacent gaps at most \(G\). All weights in this part lie within
\(2\kappa^2(k-1)G/\log d\) of one another.

\textbf{Proof.} The split gives exactly these alternatives, and \[
 |a_i-a_j|=2a_i a_j|t_i-t_j|/\log d .
 \tag{R.7}
\] Sum the at most \(k-1\) adjacent gaps in the part. \(\square\)

\subsection{Population equations and limiting blocks}

Throughout, \(C\) denotes a positive upper bound which can increase. A
subscript on a generic bound records allowed dependence, in particular
\(C_{\rm cap}(n)\) depends only on \(n\). In subsequence estimates it
may depend on the extracted data unless specified otherwise. Write
\(\mathrm{Id}\) for the identity operator when the space is implicit. We
use spherical derivatives \(\nabla_{\!s}\) and \(\nabla_{\!s}^2\). Set
\[
 J(z)=\sqrt{1-z^2}+z\arcsin z-1,\qquad U(z)=\arcsin(z)/z,\quad U(0)=1,
 \qquad c=S-\Lambda .
 \tag{R.8}
\]

\textbf{Lemma 3 (field and projection).} The continuum is global and
unique. It preserves reflections in teacher coordinates and orthogonal
symmetries of their complement. On this flow and on the exact finite
population flows from the stated starts, \(\mathcal L=\ell^2\mu^2 E\).
The field and evolution are \[
\begin{aligned}
 h(u)&=c+\int J(u\cdot v)dM(v)-\sum_i a_i J(u_i),\\
 u'&=-\nabla_{\!s} h,\qquad (\log r)'=-4h,\qquad S'=-4\int h\,dM,\\
 2E&=\int h\,dM-\sum_i a_i h(e_i),\qquad
 -E'=\int(4h^2+|\nabla_{\!s}h|^2)dM .
\end{aligned}\tag{R.9}
\] In the continuum \[
 \min(S_0,\Lambda/\alpha)\le S,\quad
 \int_0^t S\le(\Lambda+\beta\kappa)t+\tfrac14\log(S_0/S(t)),
 \qquad \sup_{t\ge1} S\le C(k,\kappa).
 \tag{R.10}
\] Along sequences with \(d\to\infty\), fixed \(k\), converging weights
and bounded masses on compact translated intervals, the lifted continuum
measures have subsequential limits there. One can retain fixed label
marks whose weighted laws are tight there. The limits obey (R.9) on the
lift using teacher coordinates alone in every dot product in \(J\).
Their energy is \[
 2E=c^2+\sum_{j\ge1}\eta_j
 \left\|\int x^{\otimes 2j}dM-\sum_i a_i e_i^{\otimes 2j}\right\|^2,
 \qquad J(z)=\sum_{j\ge1}\eta_j z^{2j}.
 \tag{R.11}
\] Here and below \(M\) in a projected problem denotes the lifted
measure and tensor norms are Euclidean. A target mass \(b\ge0\) at zero
projection adds \(b\) to \(\Lambda\) and \(-bc\) to the pairing in
(R.9), with no tensor term.

\textbf{Proof.} These are Appendix N Lemmas 2 and 3, equations (N.8) to
(N.12). We detail the uniformity used here. The kernel of the features
in (R.4) is \(1+J\). The odd residual in ReLU vanishes at the paired
start and stays zero by oddness of the even row gradient and uniqueness.
The radial bounds follow from
\(4S(\Lambda-\alpha S)\le S'\le4S(\Lambda+\beta\kappa-S)\). The series
has positive coefficients with \(\eta_1=1/2\), \(\eta_2=1/24\),
\(\sum\eta_j=\beta\), \(\sum 2j\eta_j=\alpha\). In particular
\(J(z)\le\beta z^2\) and \(0\le U(z)-1\le\beta z^2\).

For \(z=u\cdot v\) and \(v^\perp=v-zu\) the spherical Hessian of
\(J(u\cdot v)\) is \[
 \frac{v^\perp(v^\perp)^T}{|v^\perp|}-z\arcsin(z)I_{\rm tan},
 \tag{R.12}
\] with zero quotient at the poles. The quotient is Lipschitz by its
bounded derivative off zero, and \(\arcsin z\) is \(\alpha\) minus
spherical distance. Thus the kernel through two spherical derivatives is
jointly Lipschitz, using parallel transport in the test variable. The
integral term in \(h\) has \(C^2\) norm at most \(C N_2\), where
\(N_2=\|\int vv^T dM\|_{\rm op}\). For the gradient use
\(|\arcsin z|\le\alpha|z|\) and the Cauchy-Schwarz inequality. In (R.12)
the quotient on a unit tangent costs at most twice its source second
moment for \(|z|\le1/2\), and elsewhere has norm at most one on mass at
most \(4N_2\).

The complement has second moment at most \(S/(d-k)\) on any unit vector
there. Omitting its dot product costs at most \(\alpha S/\sqrt{d-k}\) in
potential and \(CS(d-k)^{-1/4}\) in gradient by the square root modulus
of arcsine and reflection. The complement direction stays fixed. The
projected kernel has the same regularity by placing the extra
coordinates of test and source on orthogonal axes. Bounded speeds and
log mass rates give compactness against bounded Lipschitz tests, using
tightness for marks. Finite spatial nets give uniform convergence of the
fields and gradients, hence convergence of transport and multipliers on
compact intervals by the Lipschitz bounds. Transport is invertible there
and multipliers are positive. Expanding the kernel gives (R.11), also at
individual times with bounded masses. None of these bounds uses weight
separation. Zero energy in (R.11) forces \(\int x_i^2(1-x_i^2)dM=0\) by
the second and fourth moments. These and total mass determine the pole
masses and the mass at zero, with equal splitting at opposite poles
under reflections. \(\square\)

\textbf{Definition 4 (incoming block).} In the projected equations take
old lines \(\mathcal O\) with weights \(a_l\ge a>0\) and positive masses
\(m_l\pi_l\), \(n\ge1\) new lines of weight \(a\), and reserve \(b\ge0\)
at zero. Put \(M_0=na+b\). On the ball of the new coordinates let
\(\nu\) be the remaining student measure, invariant under individual
coordinate reflections, of mass \(R\). Thus \(S=\sum_{\mathcal O}m_l+R\)
and \(\Lambda=\sum_{\mathcal O}a_l+M_0\). Index the new coordinates
locally by \(1,\ldots,n\). Set \[
\begin{aligned}
 f(x)&=a\sum_i J(x_i)-\int J(x\cdot v)d\nu(v),\qquad h=c-f,\\
 B_i&=\int v_i^2d\nu,\qquad F_i=a-B_i,\qquad D_i=f(e_i).
\end{aligned}\tag{R.13}
\] With mass \(w\) per new label, the equations are \[
\begin{gathered}
 x'=(\mathrm{Id}-xx^T)\nabla f,\quad y'=-y\,x\cdot\nabla f,\\
 p'=\nabla f/y,\quad (\log w)'=4(f-c),\\
 (\log m_l)'=-4[c+\beta(m_l-a_l)] .
\end{gathered}\tag{R.14}
\] An incoming block is a solution for all real times with bounded mass,
tending at \(-\infty\) to \(\sum_{\mathcal O}a_l\pi_l+M_0\delta_0\),
with \(|c|+\max_i B_i=O(e^{\gamma t})\) there for some \(\gamma>0\). For
standard independent Gaussian labels \(g_i\) and factors
\(0<\lambda_i\le1\), \(\max_i\lambda_i=1\), take measurable labelled
paths, identified up to a single null set of labels. On a common set of
full Gaussian probability require differentiable paths with \(y,w>0\)
satisfying (R.14) at every finite time and impose \[
\begin{gathered}
 e^{-at}p_i(t,g)\longrightarrow\lambda_i g_i\quad(t\to-\infty),\\
 w(t,g)=M_0\exp\left(4\int_{-\infty}^t(f(x(v,g))-c(v))\,dv\right),
 \\
 \nu_t=x(t,\cdot)_\#(w(t,\cdot)d\mathbb P).
\end{gathered}\tag{R.15}
\] The fields in time integrals are evaluated at the integration time.
Call a block successful if \(E_\infty=\lim_{t\to\infty}E(t)=0\), with
energy (R.11). By Appendix Q Theorem 1 every such block with \(n=1,2\)
is successful.

\textbf{Lemma 5 (uniqueness).} For a prescribed block field the incoming
vector determines a unique trajectory. Every neighbourhood of zero has
positive mass at each finite time. The entire block is unique for given
data. Equal factors imply permutation symmetry of the new coordinates.

\textbf{Proof.} We give the extension of Appendix N Lemmas 4 and 5,
equations (N.16) to (N.22). Sign averaging in
\(\partial_i\int J(x\cdot v)d\nu\) and division by \(x_i\) leave
nonnegative terms in the arcsine series, with first term \(B_i\). The
expansion is absolutely convergent since \(\sum_j |x_jv_j|\le1\). Hence
\[
 (\log|p_i|)'\le F_i+\beta a x_i^2\quad(p_i\ne0),\qquad F_i\le D_i/\beta ,
 \tag{R.16}
\] where the second inequality uses \(J(v_i)\le\beta v_i^2\). No
equality of the \(B_i\) is needed.

Near zero the equation for \(p\) has linear part
\((a\mathrm{Id}-\operatorname{diag}(B_i))p\) and the remaining
derivative is \(O(|p|^2)\) by the series. In the equation for
\(e^{-at}p\) on the ball of radius \(2(1+|g|)\) the Lipschitz bound is
\(C(\max_i B_i+(1+|g|)^2e^{2at})\). Up to \[
 t_g=-C_{\rm in}-a^{-1}\log(1+|g|)
 \tag{R.17}
\] its integral from the past is less than \(1/4\) for large
\(C_{\rm in}\). The integral map with constant vector
\((\lambda_i g_i)_i\) preserves this supremum ball and contracts it. Any
trajectory with that limit agrees sufficiently far back, hence
everywhere. We obtain \(|p|\le2|g|e^{at}\) up to (R.17) and continuous
dependence on bounded labels by a common cutoff. The spherical velocity
is Lipschitz and each component vanishes on its coordinate face,
including \(y=0\). Thus nonzero components retain sign and log ratio
rates are bounded. The remaining interval through any fixed time has
length at most \(C+C\log(1+|g|)\) when nonempty. Consequently
\(w,w^{-1},y^{-1}\) and \(e^{-at}|x|\) are bounded through that time by
a polynomial \(P_g\) in \(1+|g|\), allowed to increase. Here we used
\(|f|\le C|x|^2\) before the cutoff and bounded log mass rate
afterwards. The zero label stays zero, proving the mass assertion by
continuity.

For two solutions use tildes for the second and \(\delta\) for
differences. Write \(X_g^{\rm lift}=(x,y)\) along a trajectory. Take
\(0<\zeta<\min(a,\gamma,\widetilde\gamma)\) and put \[
 \mathcal D_t=\sup_{v\le t}e^{-\zeta v}
 \left(\sum_{\mathcal O}|\delta m_l|+
 \mathbb E[|\delta w|+(w+\widetilde w)|\delta X_g^{\rm lift}|]\right)(v).
 \tag{R.18}
\] This is finite. Indeed (R.15) gives
\(|w-M_0|\le P_g(e^{\gamma v}+e^{2av})\) for negative \(v\), and
\(m_l-a_l=O(e^{\gamma v})\) by solving its linear equation with damping
\(4\beta m_l\) from the bounded past.

For \(v\le t\) sufficiently negative the field difference at the same
point in spherical \(C^2\) is at most \(C\mathcal D_t e^{\zeta v}\) by
(R.12). The difference of the two functions \(f\) and its gradient
vanish at zero. Thus in the rescaled ratio equation through a common
(R.17) the forcing difference is at most
\(C(1+|g|)\mathcal D_t e^{\zeta v}\). Integrating by the contraction
estimate and converting back gives \[
 |\delta X_g^{\rm lift}(v)|\le P_g\mathcal D_t e^{(a+\zeta)v},
 \qquad |\delta(f(x(v,g)))|\le P_g\mathcal D_t e^{(2a+\zeta)v}.
 \tag{R.19}
\] Beyond the cutoff the velocity difference costs
\(C(|\delta X_g^{\rm lift}|+\mathcal D_t e^{\zeta v})\), and both the
exponential amplification and \(e^{-av}\) cost only polynomials there.
For the second estimate use the quadratic vanishing of the same point
difference and the gradient bound \(C|x|\).

First \(|\delta c|\le\mathcal D_t e^{\zeta v}\) in (R.15) gives
\(|\delta w|\le P_g\mathcal D_t e^{\zeta v}\) by multiplying the log
difference by the larger weight. Hence
\(|\delta\mathbb E(wf)|\le C\mathcal D_t e^{(2a+\zeta)v}\). Since
\(R'=-4Rc+4\mathbb E(wf)\), the vector of old mass differences and
\(\delta R\) has forcing of this last order and coefficient matrix \[
 -4D_0\big(\mathbf1\mathbf1^T+\operatorname{diag}(\beta,\ldots,\beta,0)\big)+o(1),
 \qquad D_0=\operatorname{diag}((a_l)_{l\in\mathcal O},M_0).
 \tag{R.20}
\] The bracket controls the old components and the sum, so it is
positive definite. Differentiating the squared norm from \(D_0^{-1}\)
gives exponential contraction sufficiently far back. Integration from
the bounded past improves the mass differences and \(|\delta c|\) to
\(O(\mathcal D_t e^{(2a+\zeta)v})\). Substitution in (R.15) improves
\(|\delta w|\) to that order times \(P_g\). Gaussian moments in (R.18)
now give \(\mathcal D_t\le C e^{at}\mathcal D_t\), hence equality of the
solutions far back. On finite intervals the quantity in parentheses in
(R.18) has upper derivative at most a constant times itself by (R.12),
(R.14) and bounded integrated weights. This proves uniqueness.
Relabelling equal factors proves the symmetry. \(\square\)

\textbf{Lemma 6 (stationary limits and equal factors).} At every weak
limit at \(+\infty\) the field and its spherical gradient vanish on the
support. All old lines survive and \[
 m_l=a_l-c/\beta,\qquad R=M_0+L_{\rm old}c,\qquad
 L_{\rm old}=1+|\mathcal O|/\beta,\qquad
 2E_\infty=a\sum_i D_i-M_0c .
 \tag{R.21}
\] Every block with equal incoming factors is successful.

\textbf{Proof.} Dissipation in (R.9) is integrable and uniformly
continuous by bounded speeds, bounded log mass rates and compactness of
the lift. It tends to zero, giving stationarity by continuity. If the
limiting block measure is nonempty then at a support point
\(c=f\le\beta a|x|^2\le\beta a\). Equality would require a pole by
strictness of \(J(z)<\beta z^2\) for \(0<|z|<1\) and zero student
interaction there, impossible by positivity near that support point.
With empty block, writing \(\mathcal V\) for the surviving old indices,
stationarity gives \[
 (1+|\mathcal V|/\beta)c=-M_0-\sum_{\mathcal O\setminus\mathcal V}a_l<0 .
 \tag{R.22}
\] Compactness therefore gives \(\limsup c<\beta a\). Even when
\(a_l=a\), its log mass rate is eventually uniformly positive below a
sufficiently small positive mass. It reaches that level if below and
cannot cross down. Summation and (R.9), including \(-bc\), give (R.21).

If the factors coincide, their maximum forces them all to be one. We
apply the proof of Appendix N Proposition 9 with reserve \(b\). We
specify why its old weight hypothesis can be relaxed. Lemma 5 gives the
required permutation symmetry and (R.15) is exactly Appendix N (N.15).
In Appendix N Lemma 6 the strict comparison of weights is used to get
survival. The argument above gives survival and Appendix N (N.23) by
(R.21), since all \(D_i\) coincide. The isolation and invariant
neighbourhood arguments of that lemma involve only the block field,
Appendix N (N.23), compact connected limiting set and positive mass in
the indicated neighbourhoods. The latter follows from Appendix N Lemma
5, equation (N.19), since the axis rate and the prescribed field
argument there use only (R.13) to (R.15) and integrability of \(B_i\) at
the negative end. Thus positive limiting energy gives \(b>0\) and the
interior mass bound of Appendix N Lemma 6. The next two lemmas there use
only the new trajectories, that bound, the Gaussian law and Appendix N
(N.23) at limits. The first inequality in Appendix N (N.30) follows from
the uniform strict gap in Appendix N (N.17) on using the interior mass
bound. For the second relation, (R.21) gives
\(M_0(D_1-c)=2E_\infty+bD_1+o(1)\) along the trajectory since the
identity holds at every limit. The integrated error is \(o(T)\)
uniformly over prefixes of \([0,T]\). For precision, in the notation of
Appendix N (N.29) to (N.33), the running maximum divided by the time
horizon stays bounded. Along a subsequence where this quotient tends to
zero, Appendix N (N.30) and (N.32) give an upper time average of \(D_1\)
at most \(-2E_\infty/b\). If the quotient tends to a positive limit,
Appendix N (N.33) gives the contact time used in Appendix N (N.39). The
two negative terms there sum to at most minus the horizon times
\(\min(b\epsilon_1,2E_\infty)\), where \(\epsilon_1>0\) is the strict
gap in Appendix N (N.30). The remaining linear error can be made smaller
than half this amount by taking the lower label parameter in Appendix N
(N.33) sufficiently close to the positive limit. This proves a strictly
negative upper time average of \(D_1\) in all cases.

By (R.16) and (R.21) the integrals of \(F_1\) and \(c\) from zero are
therefore bounded above by \(C-\epsilon t\) for some \(\epsilon>0\).
Until \(\beta a\int_0^t |p|^2=1\), (R.16) gives
\(|p(t)|\le |p(0)|e^{C+1-\epsilon t}\). A small fixed starting ball
prevents contact forever. It has positive mass and bounded
\(\int_0^\infty|f|\) along its trajectories, contradicting bounded mass
by (R.15). \(\square\)

\subsection{A lower bound on the energy of failure}

We first give the estimate needed when the new ball is considered on its
own. The scalar term in its target can have either sign.

\textbf{Lemma 7 (constant term).} In any finite dimension with \(n\)
orthonormal axes, put \(\phi(v)=|v^TX|\), \(G_Z=\sum_l |z_l|\phi(z_l)\),
\(G_*=\sum_{i=1}^n\phi(e_i)\), and \(S_Z=\sum_l|z_l|^2\). Suppose the
direction measure is invariant under the coordinate reflections in an
orthonormal basis extending the axes. For \(b'\in\mathbb R\) let \[
 g_{\rm res}=G_Z-G_*-\mu b',\qquad \delta_{\rm res}=\|g_{\rm res}\|_2,\qquad
 c_Z=S_Z-n-b'.
 \tag{R.23}
\] There exist constants \(\delta_n,\sigma_{\rm cap}(n)>0\) depending
only on \(n\) such that for \(\delta_{\rm res}\le\delta_n\), \[
 \sigma_{\rm cap}(n)\delta_{\rm res}^2+\mu^2 b'c_Z
 \le C_{\rm cap}(n)\sqrt{S_Z}\,\|\nabla_Z(\delta_{\rm res}^2/2)\|.
 \tag{R.24}
\]

\textbf{Proof.} Omit zero rows. The kernel expansion (R.11) in full
directions gives \(|c_Z|\le\delta_{\rm res}/\mu\) and bounds the second
and fourth moment tensor errors by \(C\delta_{\rm res}\). In particular
\[
 \left|\sum_l r_l u_{li}^2-1\right|
 +\sum_l r_l u_{li}^2(1-u_{li}^2)\le C\delta_{\rm res},
 \qquad u_{li}=u_l\cdot e_i .
 \tag{R.25}
\] Use disjoint caps \(\mathcal I_i\) of rows with
\(u_{li}^2\ge(1+h_0^2)^{-1}\), \(h_0=1/16\), and denote the remainder by
\(\mathcal I_*\). Reverse rows in each cap to point towards \(e_i\), an
isometry preserving \(G_Z\). Write \[
 u_l=(e_i+v_l)/\sqrt{1+s_l^2},\qquad v_l\perp e_i,\qquad
 s_l=|v_l|,\qquad d_l=r_l/\sqrt{1+s_l^2},\qquad
 P_i^{\rm cap}=\sum_{\mathcal I_i}d_l .
 \tag{R.26}
\] Then
\(|P_i^{\rm cap}-1|+\sum_{\mathcal I_i}r_ls_l^2\le C\delta_{\rm res}\).
Indeed (R.25) bounds the second moment outside each cap and the squared
slopes inside, and \(|d_l-r_l u_{li}^2|\le C r_ls_l^2\). For the
remaining rows put \(S_*=\sum_{\mathcal I_*}r_l\). We have \[
 |S_*-b'|\le C_{\rm cap}(n)\delta_{\rm res},\qquad
 \left\|\sum_{\mathcal I_*}r_l u_lu_l^T\right\|_{\rm op}\le C_{\rm cap}(n)\delta_{\rm res}.
 \tag{R.27}
\] The first follows by total mass and the bound on squared slopes. For
the second, the trace on teacher coordinates is bounded by (R.25)
outside the caps and the restriction to their complement by the second
moment error. The cross terms vanish by reflections. Also
\(\sum d_l v_l=0\) in each cap and in each concentric subcap by the same
symmetry.

For \(v\perp e_i\) write \[
 q_i(v)=\phi(e_i+v)-\phi(e_i)-D\phi(e_i)v,\qquad
 w_i^{\rm cap}(v)=q_i(v)-\tfrac12 Dq_i(v)v ,
 \tag{R.28}
\] where \(D\phi(u)v=\operatorname{sign}(u^TX)v^TX\) for \(u\ne0\), by
dominated convergence. Fix \(0<h_{\rm cap}\le h_0/2\) to be chosen. On
\(\mathcal J_i=\{l\in\mathcal I_i:s_l\le h_{\rm cap}\}\) sum
\(q_i(v_l),w_i^{\rm cap}(v_l),1,s_l^2\) with weights \(d_l\) to obtain
\(Q_i,W_i,R_i^{\rm cap},A_i^{\rm cap}\) respectively. Write
\(Q_\Sigma=\sum_i Q_i\) and \(U_\Sigma^2=\sum_i\|Q_i\|_2^2\). We use the
first inequality of Appendix G (G.5), \[
 \|W_i\|_2\le \tfrac{51}{100}\|Q_i\|_2 .
 \tag{R.29}
\] It is a two test estimate on a single cap with positive weights and
slopes at most \(1/32\), independent of the target.

Here are bounds for summing and testing these functions. On a sign
change between \(e_i\) and \(e_i+v\), the two functions in (R.28) equal
\(2(|v^TX|-|e_i^TX|)\) and \(|v^TX|-2|e_i^TX|\) almost surely, and
elsewhere vanish. In particular \(q_i\ge0\). For
\(s_v=|v|\le h_{\rm cap}\), \[
 \mathbb E q_i(v)\le C s_v^2,\quad
 \mathbb E[q_i(v)\mathbf1_{\{|e_i^TX|\le h_{\rm cap}\}}]\ge C^{-1}s_v^2,\quad
 \langle q_i(v),\phi(e_j)\rangle\le C s_v^2 .
 \tag{R.30}
\] Integrate first in \(e_i^TX\) on the interval of sign change of
length \(|v^TX|\), bounding the density above, and below for the second
bound on \(s_v/2\le|v^TX|\le s_v\) for nonzero \(v\). For the last bound
use the third absolute moment if \(j=i\), and the Cauchy-Schwarz
inequality on \(|v^TX|^2|e_j^TX|\) otherwise. Thus \[
 \sum_i A_i^{\rm cap}\le C_{\rm cap}(n)\sqrt{h_{\rm cap}}\,U_\Sigma .
 \tag{R.31}
\] For tests on different axes with slopes \(v,\widetilde v\), any
product of the functions in (R.28) has absolute expectation at most
\(C |v|^2|\widetilde v|^2\). Indeed condition on all coordinates but
these two, writing their values as \(\xi,\widetilde\xi\) and the
remaining contributions to the two linear forms as
\(|v|\xi_1^{\rm rest},|\widetilde v|\xi_2^{\rm rest}\) with Gaussian
variances at most one for \(\xi_1^{\rm rest},\xi_2^{\rm rest}\). Zero
slopes give zero. On simultaneous sign changes,
\(|\xi|\le |v|(|\widetilde\xi|+|\xi_1^{\rm rest}|)\) and
\(|\widetilde\xi|\le|\widetilde v|(|\xi|+|\xi_2^{\rm rest}|)\).
Substitution bounds the two interval widths and the two test magnitudes
respectively by \(C|v|(|\xi_1^{\rm rest}|+|\xi_2^{\rm rest}|)\) and
\(C|\widetilde v|(|\xi_1^{\rm rest}|+|\xi_2^{\rm rest}|)\). Use the
bounded joint density and the fourth moments. Consequently (R.29) and
(R.31) give \[
 \|Q_\Sigma\|_2^2\le(1+C_{\rm cap}(n) h_{\rm cap})U_\Sigma^2,\qquad
 \left\|\sum_i W_i/R_i^{\rm cap}\right\|_2^2
 \le\frac{(51/100)^2+C_{\rm cap}(n) h_{\rm cap}}{(\min_i R_i^{\rm cap})^2}U_\Sigma^2 .
 \tag{R.32}
\] Here \(|R_i^{\rm cap}-1|\le C(1+h_{\rm cap}^{-2})\delta_{\rm res}\)
by (R.25) and (R.26), so the denominators are positive for sufficiently
small residual at fixed scale.

Expand the cap sums in \(G_Z\) by (R.28). Their linear terms cancel,
their coefficients of \(\phi(e_i)\) are \(P_i^{\rm cap}\), and all their
remainders are nonnegative. For each nonzero near slope \(v\) let
\(\Pi\) project onto the plane of \(e_i,v\). Conditional on \(\Pi X\)
the expected value of \(\phi(u)\) for a unit vector \(u\) is at least
\(\mu\sqrt{1-|\Pi u|^2}\), by convexity and symmetry in the shift. By
(R.27) the conditional expectation of
\(\sum_{\mathcal I_*} r_l\phi(u_l)-\mu b'\) is at least
\(-C_{\rm cap}(n)\delta_{\rm res}\), using \(\sqrt{1-z}\ge1-z\) and the
trace on this plane. Multiply by \(q_i(v)\) and use (R.30) also for the
coefficient errors. It follows that \[
 U_\Sigma^2\le \|Q_\Sigma\|_2^2
 \le \langle Q_\Sigma,g_{\rm res}\rangle+C_{\rm cap}(n)\delta_{\rm res}\sum_i A_i^{\rm cap}
 \le (1+C_{\rm cap}(n)\sqrt{h_{\rm cap}})\delta_{\rm res} U_\Sigma .
 \tag{R.33}
\] All constants here are independent of \(h_{\rm cap}\).

Define \[
 H_{\rm cap}=\sum_i\sum_{l\in\mathcal J_i}\frac{d_l}{R_i^{\rm cap}}
 \left[\phi(e_i+v_l)-\tfrac12D\phi(e_i+v_l)v_l\right].
 \tag{R.34}
\] By reflection \(H_{\rm cap}-G_*=\sum_i W_i/R_i^{\rm cap}\). Equations
(R.32) and (R.33) give
\(\|H_{\rm cap}-G_*\|_2\le(1-\sigma_{\rm cap}(n))\delta_{\rm res}\) for
some \(\sigma_{\rm cap}(n)>0\) by choosing \(h_{\rm cap}\) small and
then \(\delta_n\) small.

The derivative of \(z\mapsto |z|z\) is \(|z|(\mathrm{Id}+uu^T)\) off
zero. Apply its inverse row by row to \(|z_l|z_l\) minus
\((d_l/R_i^{\rm cap})(e_i+v_l/2)\) on near rows, subtracting zero
elsewhere. The resulting variation has norm at most
\(C_{\rm cap}(n)\sqrt{S_Z}\) since each input to the inverse is
\(O(r_l)\). Its output derivative is \(G_Z-H_{\rm cap}\) by homogeneity.
Pairing with \(g_{\rm res}\) gives at least
\(\sigma_{\rm cap}(n)\delta_{\rm res}^2+\mu^2 b'c_Z\), since
\(\mathbb E g_{\rm res}=\mu c_Z\). This proves (R.24). \(\square\)

\textbf{Proposition 8 (energy gap).} There is
\(\varepsilon_{\rm gap}(n)>0\) depending only on the number of new lines
such that for any incoming block \[
 E_\infty>0\quad\Longrightarrow\quad E_\infty\ge \varepsilon_{\rm gap}(n) a^2 .
 \tag{R.35}
\]

\textbf{Proof.} Divide masses and weights by \(a\), energy by \(a^2\)
and multiply time by \(a\). Equations (R.14) and (R.15) now have \(a=1\)
and the same factors. At any limiting measure take just the new ball,
with scalar target \[
 b'=R-n-c=b+(L_{\rm old}-1)c,\qquad
 s_*^2=c^2+\sum_{j\ge1}\eta_j
 \left\|\int x^{\otimes 2j}d\nu-\sum_{i=1}^n e_i^{\otimes 2j}\right\|^2 .
 \tag{R.36}
\] This preserves \(h\) there. By orthogonality
\(2E_\infty=s_*^2+\beta\sum_{\mathcal O}(m_l-a_l)^2\), so \(s_*=0\)
forces a fit by (R.21).

For \(\mu s_*<\delta_n\) we claim \[
 b'c\le-\sigma_{\rm cap}(n) s_*^2 .
 \tag{R.37}
\] Approximate \(\nu\) by finite atomic measures of equal mass on the
compact lift, using partitions of vanishing mesh and averaging over
signs. Replace each atom \((x,y)\) by equal shares at
\((x,\pm y e_j^{\rm extra})\) on \(m_{\rm ext}\) common extra
orthonormal axes, with row lengths the square roots of the shares. This
gives all the reflections in Lemma 7. Only fraction \(1/m_{\rm ext}\) of
source mass changes dot product for a given test copy. Boundedness of
\(J,J'\) gives potential and teacher gradient errors
\(O(R/m_{\rm ext})\), and each extra gradient component is bounded by
\(\alpha R/m_{\rm ext}\). Projecting the teacher gradient onto the test
tangent realizes the lifted gradient at that copy. Thus as
\(m_{\rm ext}\to\infty\) and then the atoms are refined,
\(\delta_{\rm res}^2\to\mu^2 s_*^2\) and \(c_Z=c\). The squared gradient
in (R.24) tends to zero. Indeed differentiation of the row potential
\(\mu^2|z|^2 h(u)\) with residual fixed gives squared gradient sum
\(\mu^4\int(4h^2+|\nabla_{\!s}h|^2)dM\) for the array field. The errors
just bounded vanish in norm, and continuity on the compact lift gives
the stationary integral zero. With \(S_Z=R\) fixed, (R.24) proves
(R.37).

Suppose \(s_*>0\) is sufficiently small depending only on \(n\). Then
\(c<0\) and \(b'>0\) by (R.36), (R.37) and \(b\ge0\). The second and
fourth moments give \[
 |B_i-1|+\int x_i^2(1-x_i^2)d\nu\le Cs_* .
 \tag{R.38}
\] Assign \(x_i^2>1/2\) to line \(i\). Assigned masses are \(1+O(s_*)\)
since \(|\mathbf1_{\{z>1/2\}}-z|\le2z(1-z)\) on \([0,1]\). The remaining
mass is \(b'+O_n(s_*)\) and its integrated \(|x|^2\) is at most
\(C_{\rm cap}(n) s_*\). If \(b'>C'_n s_*\) for a sufficiently large
\(C'_n\), a support point has \(|x|^2\le C_{\rm cap}(n) s_*/b'\le1/4\).
Here \(h=\nabla_x h=0\) by interior stationarity. Cancelling the
quadratic term in (R.11) gives \[
 |h-c-\tfrac12x\cdot\nabla_x h|
 \le s_*\left(\sum_{j\ge2}\eta_j(j-1)^2|x|^{4j}\right)^{1/2}
 \le C s_* |x|^4 .
 \tag{R.39}
\] Thus
\(\sigma_{\rm cap}(n) s_*^2\le b'|c|\le C_{\rm cap}(n) s_*^3/b'\). In
either case \(b'\le C_{\rm cap}(n) s_*\) and \(c\le-c_{\rm neg}(n) s_*\)
for some \(c_{\rm neg}(n)>0\) by (R.37).

On each assigned set the integrated squared spherical distance to the
nearer signed pole is \(O(s_*)\) by (R.38). The remainder has mass
\(O_n(s_*)\). By (R.12) in the source variable and the Cauchy-Schwarz
inequality, \(\|h\|_{C^2}\le C_{\rm cap}(n)\sqrt{s_*}\) on the lift. The
poles are critical by reflections, and for each line there is a support
point within squared distance \(O(s_*)\) of a signed pole. Taylor
integration from that pole yields
\(|c-D_i|\le C_{\rm cap}(n) s_*^{3/2}\). Decreasing the smallness
threshold gives \(F_i\le D_i/\beta\le-c_{\rm neg}(n) s_* /(2\beta)\) by
(R.16).

If \(0<E_\infty<\varepsilon_{\rm gap}(n)\) for sufficiently small
\(\varepsilon_{\rm gap}(n)\), every limit satisfies these estimates
since \(s_*^2\le2E_\infty\). On the compact limit set of this flow
\(s_*\) has a positive minimum. Thus \(c,F_i\) are eventually uniformly
negative. By (R.16) and \(|f|\le C|p|^2\), a sufficiently small fixed
ratio ball is invariant from then on and has uniformly positive log mass
rate. It has positive mass by Lemma 5, a contradiction. Restoring units
proves (R.35). \(\square\)

\subsection{Passage between dates}

For this section assume only (R.5), with any fixed rank and bounds.
Given a sequence \(d\to\infty\), extract a fixed ordering and tie
pattern, limits of all weights and limits of all date differences in the
extended real line. Finiteness of the limiting difference is an
equivalence relation by addition. Its consecutive classes
\(\mathcal N_j\) have bounded date spread on this sequence, and gaps
between classes diverge. Within each class the weights have a common
limit by (R.7). Limits in successive classes may coincide.

Write \(\tau_j\) for the first date in class \(j\), \(\mathcal W_j\) for
that class and all later lines. At the current class write
\(t_*=\tau_j\), \(\mathcal N=\mathcal N_j\),
\(\mathcal W=\mathcal W_j\), with \(\mathcal O\) the earlier lines and
\(t_-\) the preceding first date when present. Put \[
 a=\max_{i\in\mathcal W} a_i,\qquad \Delta_*=t_*-t,\qquad
 E_{\mathcal I}=\tfrac{\beta}{2}\sum_{i\in\mathcal I}a_i^2
 \tag{R.40}
\] for any index set \(\mathcal I\). Before passage to a limit use the
actual weights, so \(e^{at_*}=\sqrt d\). In limiting equations use their
limits.

\textbf{Proposition 9 (arrival of a class).} Suppose all previous
classes have successful limiting blocks. After translation by \(t_*\)
every subsequence has a further subsequence converging on all compact
time intervals to an incoming block with the old lines \(\mathcal O\),
new lines \(\mathcal N\), and \[
 b=\sum_{\mathcal W\setminus\mathcal N}a_i,\qquad
 \lambda_i=\exp\{-a\lim(t_i-t_*)\}\quad(i\in\mathcal N).
 \tag{R.41}
\] Later coordinates are zero in this limit and the full limiting energy
is the block energy plus \(E_{\mathcal W\setminus\mathcal N}\). If there
are old lines, (R.6) holds with \(I=\mathcal O\) whenever
\(t-t_-\to\infty\) and \(t_*-t\to\infty\).

We prove the proposition by induction, including a weighted tail
estimate at each step. With old lines, success at the preceding step
already gives \[
 \limsup (E(t)-E_{\mathcal W})\le0\qquad (t-t_-\to\infty).
 \tag{R.42}
\] Indeed extract the preceding translated limit on a subsequence
realizing the upper limit. Use monotonicity at each fixed positive shift
of \(t_-\) and then let that shift tend to infinity. Thus for any fixed
tolerance the upper estimate with that tolerance holds after a fixed
delay for all sufficiently large dimensions. Otherwise increasing delays
and dimensions would violate (R.42). This uses no information about the
interval now to be treated.

\paragraph{4.1. Labels and ratios}

Represent the initial direction by normalizing independent standard
Gaussian teacher labels \(g_i\) and a complementary Gaussian vector of
length \(L_\perp\sim\chi_{d-k}\) and independent uniform direction.
Initially \(p_i=g_i/L_\perp\). Throughout the induction use the same
product set \[
 \mathcal T=\{|g_{\mathcal N_j}|\le\log d\ \text{for all }j,\quad
 |L_\perp/\sqrt d-1|\le d^{-1/4}\}.
 \tag{R.43}
\] Restrictions on labels are only in integrals and comparisons. The
field always uses the entire law. By Gaussian tails and the exponential
moment of the squared length at \(\pm c_{\rm tail}d^{-1/4}\) for a
sufficiently small \(c_{\rm tail}>0\), the excluded probability is
\(O_k(e^{-c_{\rm tail}'\log^2 d}+e^{-c_{\rm tail}'\sqrt d})\) for some
\(c_{\rm tail}'>0\). Equations (R.9) and (R.10) bound \(r\), its
multiplier and the inverse multiplier by powers of \(d\) through
\((\kappa+2)\log d\). Thus excluded mass is smaller than every inverse
power throughout this interval.

Choose fixed large \(L_j\) at the successive steps and set
\(\sigma_j=\tau_j-L_j\), with \(\sigma_0=1\). The additional inductive
assertion is that for some \(C_{\rm tail}(j),\epsilon_{\rm tail}(j)>0\)
\[
 \int_{\mathcal T}\mathbf1_{\{|g_{\mathcal W_j}|>u_0\}}r(t)\,d\mathbb P
 \le C_{\rm tail}(j) e^{-\epsilon_{\rm tail}(j) u_0^2}\quad
 (\sigma_{j-1}\le t\le\sigma_j,\ u_0\ge0).
 \tag{R.44}
\] There is no additive error inside this set.

For finite dimensions write \(B_i=\int u_i^2dM\) and
\(B_{\mathcal I}=\sum_{i\in\mathcal I}B_i\). Let
\(R_g=|g_{\mathcal W}|\). The following bounds hold up to \(t_*\). The
first concerns nonzero ratios and the last two use lengths in (R.43). \[
\begin{aligned}
 -C\sqrt{SB_i}&\le(\log|p_i|)'-a_i U(x_i)\le CS/\sqrt{d-k},\\
 |p_{\mathcal W}|&\le C R_g e^{-a \Delta_*}\quad (R_g e^{-a \Delta_*}\le c_0),\\
 |x_{\mathcal W}|^2&\le C R_g^2 e^{-2a \Delta_*}.
\end{aligned}\tag{R.45}
\] Here \(c_0>0\) is sufficiently small. For the first bound, nonzero
components retain sign by invariance and uniqueness. The radial
projection cancels in the log ratio. In a reflected coordinate with
absolute test and source values \(\xi,v_0\) and remaining product
\(z_0\), the paired derivative quotient has integrand \[
 \frac{v_0}{2\xi}\big[\arcsin(z_0+\xi v_0)-\arcsin(z_0-\xi v_0)\big]
 \in[v_0^2,\alpha v_0].
 \tag{R.46}
\] Use the derivative lower bound one and the reflected test distance
\(2\arcsin\xi\). The complement quotient enters positively, giving
(R.45) by second moments as in Appendix N Lemma 11. For the norm
integrate with \(U-1\le\beta |p_{\mathcal W}|^2\) on waiting coordinates
and \(e^{a_i t}/\sqrt d\le e^{-a \Delta_*}\). The trial bound
\(4R_g e^{-a \Delta_*}\) has integrated square at most
\(8R_g^2e^{-2a \Delta_*}/a\) and \(\int_0^{t_*} S/\sqrt{d-k}=o(1)\).
Thus it improves itself for small \(c_0\) and holds by continuity, with
the zero vector handled by invariance. Use \(|x_{\mathcal W}|\le1\)
beyond the cutoff. The same proof applies to any class alone with its
own maximum weight and first date.

On every earlier interval \(\mathcal W\) is contained in the waiting set
for that step. Integration of (R.44) against \(2u_0\,du_0\) and (R.45)
therefore give \[
 B_{\mathcal W}\le C e^{-2a \Delta_*}+d^{-90}
 \tag{R.47}
\] from one through the last earlier endpoint. The inverse power here
comes only from outside (R.43).

\paragraph{4.2. Comparing trajectories through earlier arrivals}

With old classes set \(\Delta_j=t_*-\tau_j\) for each such class and
\(\Delta=t_*-t_-\). Denote the last earlier endpoint by
\(\sigma_-=t_--L_-\) with \(L_-\) its offset. For the comparison impose
in addition to (R.43) \[
 |g_{\mathcal N_j}|\le\Delta_j^2\quad(j\text{ earlier}),\qquad R_g\le\Delta .
 \tag{R.48}
\] Call the resulting labels retained. In the first class retain just
(R.43). On \([\sigma_-,t_*]\) the additional exclusions inside (R.43)
cost at most \[
 \sum_{j\ {\rm earlier}} C e^{-\epsilon\Delta_j^4+C(\Delta_j+L_j)}
       + C e^{-\epsilon\Delta^2+C(\Delta+L_-)}
 \tag{R.49}
\] for some \(\epsilon>0\). Indeed apply (R.44) separately at
\(\sigma_j\) to each earlier class and at \(\sigma_-\) to the waiting
set, propagating only forwards at bounded log mass rates. The endpoints
are eventually ordered.

Set \(g_{\mathcal W}=0\) before normalization and start at mass \(S_0\)
in the same actual field. Denote this reference by bars. For
\(\mathcal I\subseteq\mathcal O\) project onto the span of
\(\mathcal I\) and the complement and normalize. Write
\(d_{\mathcal I}\) for the spherical distance between the resulting
directions and \(K_{\mathcal I}\) for the supremum norm of the spherical
Hessian of the restricted \(h\). Both trajectories use the same
complementary meridian. For empty \(\mathcal I\) the distance is zero.

\textbf{Lemma 10.} On the retained labels with old classes, throughout
\([\sigma_-,t_-]\), \[
 d_{\mathcal O}+|\log(r/\bar r)|\le C R_g(2+\Delta)^C e^{-a\Delta}.
 \tag{R.50}
\]

\textbf{Proof.} We develop the comparison in Appendix N (N.48) to (N.50)
with lengths depending on the individual spacings. For small waiting
ratios the normalized old projection has velocity error at most
\(C(\Lambda+S)|p_{\mathcal W}|\) relative to the restricted velocity,
since the subspace is invariant and normalization has bounded derivative
there. Comparison along a shortest geodesic gives \[
 d_{\mathcal O}'\le K_{\mathcal O}d_{\mathcal O}+C(\Lambda+S)|p_{\mathcal W}|,
 \qquad |(\log(r/\bar r))'|\le C(\Lambda+S)(d_{\mathcal O}+|p_{\mathcal W}|).
 \tag{R.51}
\] Distance and maximum inequalities use upper derivatives. The initial
projections coincide. Through time one all retained teacher ratios on
both paths are \(O(\log d/\sqrt d)\) by (R.45). Thus (R.43), reflections
and isotropy give \(N_2\le CS\log^2 d/d+d^{-100}\). Lemma 3 implies
\(\int_0^1 K_{\mathcal O}=O(1)\) even for the largest starts. By (R.45),
(R.51) the distance through one is at most \(C R_g(1+\log d)/\sqrt d\),
and the log mass difference costs one further logarithm.

Each angular velocity component divided by its signed coordinate is
Lipschitz with bound \(C(\Lambda+S)\) on the meridian. Near its face use
the signed coordinate and the unit remaining vector as a chart. If the
component in this chart is \(V(\xi,\omega_{\rm rest})\), the quotient
equals
\(\int_0^1\partial_\xi V(\lambda\xi,\omega_{\rm rest})\,d\lambda\) since
the component vanishes on the face. Use the Lipschitz derivative from
(R.12), and direct division away from the face. Subtract the quotient
for the signed complement to obtain the log ratio rate. Integration
through one bounds all the old log ratio differences and the previous
two errors by \(C R_g(1+\log d)^3/\sqrt d\). Null initial faces may be
omitted.

Whenever (R.6) holds with learned set \(\mathcal I\),
\(K_{\mathcal I}=o(1)\). Indeed assign sources by nearest projected
learned signed pole or origin. Pole assignments converge in integrated
full distance to their poles, by convergence of \(|u_i|\) to one there.
Apply (R.12) in the source variable. On the origin part the teacher
trace tends to zero and the complementary second moment norm is at most
\(S/(d-k)\) by isotropy. Lemma 3 bounds its Hessian. Unlearned teacher
terms vanish identically on the restriction.

Put \(\mathcal J=\mathcal O\setminus\mathcal I\) and let
\(l_{\mathcal J}\) be the maximum absolute difference of \(\log|p_i|\)
and \(\log|\bar p_i|\) over \(\mathcal J\), zero for the empty set.
Suppose both intervening ratio vectors on \(\mathcal J\) and the waiting
vector have norms at most \(\sigma\ll1\). Reconstruct from a normalized
projection by adjoining its complement coordinate times the omitted
ratios and normalizing. Intervening ratios differ by at most
\(C\sigma l_{\mathcal J}\) by agreement of signs. Thus full distance is
bounded by \(C(d_{\mathcal I}+\sigma l_{\mathcal J}+|p_{\mathcal W}|)\).
For \(t\ge1\) and \(K_{\mathcal I}\le\delta\) we have \[
\begin{aligned}
 l_{\mathcal J}'&\le C(d_{\mathcal I}+\sigma l_{\mathcal J}+|p_{\mathcal W}|),\\
 d_{\mathcal I}'&\le(\delta+C\sigma)d_{\mathcal I}
                  +C\sigma l_{\mathcal J}+C|p_{\mathcal W}|.
\end{aligned}\tag{R.52}
\] The first bound uses the quotient estimate. For the second apply the
derivative of normalized projection to the velocity at the reconstructed
point. The resulting function of the projected direction and omitted
ratios has bounded Lipschitz derivative since the projection length is
bounded below. At zero ratios its covariant derivative in the direction
variable is bounded by \(K_{\mathcal I}\). At fixed small ratios that
derivative changes by \(O(\sigma)\). Compare directions first and vary
ratios separately. Choose \(\delta,\sigma\) so the growth coefficient of
\(d_{\mathcal I}+\sqrt\sigma l_{\mathcal J}\) is at most
\(\eta=\delta+C\sqrt\sigma<1/(4\kappa)\), with forcing
\(C|p_{\mathcal W}|\).

Up to \(t_-\) take strips around all earlier \(\tau_j\) of radii
\(C_0(1+\log(2+\Delta_j))\), \(C_0>4\kappa\), merging overlaps. Outside
the strips take \(\mathcal I\) to consist of classes already passed. For
both trajectories each intervening class has small ratios by its own
(R.45), since \(\Delta_j^2(2+\Delta_j)^{-C_0/\kappa}\to0\). Also
\(\Delta e^{-a\Delta}\to0\). For nonempty \(\mathcal I\) the previous
instances of (R.6) give the required uniform Hessian bound there, since
any contrary subsequence has distances diverging from both neighbouring
dates. Before the first strip only the log comparison is needed.

Within a merged strip use \(d_{\mathcal O}\) plus the maximum log
difference for old classes still to come after the strip. Equation
(R.51) and the quotient bound give a bounded growth coefficient with
forcing \(C R_g e^{-a \Delta_*}\). At entry reconstruct the old
projection from the small omitted old ratios. At exit project to the
enlarged learned set, with length bounded below because the remaining
ratios are small. The log differences still needed are carried through
the strip. These changes cost bounded factors at finitely many
endpoints.

For \(1\le v\le t\le t_-\) each individual strip meeting \([v,t]\)
satisfies \[
 \Delta_j\le t_*-v+C_0(1+\log(2+\Delta_j))\le t_*-v+\Delta_j/2+C .
 \tag{R.53}
\] Thus the total intersected length is \(O(1+\log(2+t_*-v))\). The
amplification from \(v\) to \(t\) is at most
\(C(2+t_*-v)^C e^{\eta(t-v)}\). The integrated forcing costs at most \[
 C R_g(2+\Delta_*)^C e^{-a \Delta_*}
 \int_0^\infty(1+z)^C e^{-(a-\eta)z}dz .
 \tag{R.54}
\] The initial term satisfies the same bound since
\(d^{-1/2}=e^{-at_*}\), \(1+\log d\le C(2+\Delta_*)(1+t)\) and the
exponential slack absorbs powers of \(1+t\). Reconstruction bounds
\(d_{\mathcal O}\) everywhere by this order, and integration in (R.51)
preserves it for the log mass. On the final fixed length interval this
gives (R.50). \(\square\)

\paragraph{4.3. The last interval before arrival}

\textbf{Lemma 11.} The current step satisfies (R.44), (R.47) up to its
endpoint and, with old lines, the assertion of Proposition 9 about
(R.6). In the first class, for fixed sufficiently large \(L\), \[
 |S(t_*-L)-\Lambda|\le C e^{-2aL}+o(1).
 \tag{R.55}
\]

\textbf{Proof.} With old lines, at any projected limit with
\(B_{\mathcal W}=0\) the energy (R.11) is at least \(E_{\mathcal W}\) by
orthogonality. Equality gives exactly the pattern (R.6) by Lemma 3,
hence \(K_{\mathcal O}\to0\) as in Lemma 10. Consequently for large
dimensions and times after one there are fixed positive tolerances on
\(B_{\mathcal W}\) and on \(E-E_{\mathcal W}\) from above which together
give \(K_{\mathcal O}\le a/4\). Otherwise send both tolerances to zero
and extract a bounded mass limit. Apply (R.42) after a fixed delay from
\(t_-\). Through this delay from \(\sigma_-\), (R.44) at \(\sigma_-\),
bounded log rates and (R.45) give \(B_{\mathcal W}=o(1)\). Stop
subsequently at first contact with the moment tolerance, working at most
to \(t_*\).

On retained labels with \(R_g e^{-a \Delta_*}\le c_0\), (R.50), (R.51)
give up to the stop \[
 d_{\mathcal O}+|\log(r/\bar r)|
 \le C R_g e^{-a \Delta_*}
 + C R_g(2+\Delta)^C e^{-a\Delta+(a/4)(t-t_-)} .
 \tag{R.56}
\] Indeed use bounded coefficients through the fixed delay, then
integrate the forcing with exponential rate difference \(3a/4\), and
integrate once more for the log mass. Constants cover the interval back
to \(\sigma_-\). The second term and its time integral are uniformly
\(o(1)\) by \(R_g\le\Delta\). For the first class start at one with zero
distance and no stop. The initial comparison in Lemma 10 and (R.51) give
(R.56) with second term \(C R_g(1+\log d)^3/\sqrt d\).

Work first with \(\Delta_*\) sufficiently large. On \(R_g\le1\), (R.56)
gives \(r\ge C^{-1}\bar r\). The reference depends only on the old
labels, length and complementary direction. The waiting event has fixed
positive probability independent of those variables and satisfies all
waiting cuts. Thus the integral of \(\bar r\) over the restricted old
labels and lengths, including the complementary direction, is at most
\(CS\). Every retained label starts the interval below the cutoff in
(R.56). If it passes the cutoff, the time since crossing is
\(a^{-1}\log(R_g e^{-a \Delta_*}/c_0)\), so bounded log rates give \[
 r\le C(1+R_g)^C\bar r
 \tag{R.57}
\] on the retained set. Integrating over the independent waiting
Gaussian, with finite exponential moment at squared norm coefficient
\(1/4\), bounds the retained tail by \(CS e^{-\epsilon' u_0^2}\) for
some \(\epsilon'>0\).

For old classes and \(u_0\le\Delta\), add (R.49), bounded by
\(C e^{-\epsilon'' u_0^2}\) for some \(\epsilon''>0\) since
\(\Delta_j\ge\Delta\to\infty\). For \(u_0>\Delta\) propagate (R.44)
directly from \(\sigma_-\), absorbing \(e^{C(\Delta+L_-)}\) into a
weakened Gaussian. This proves (R.44) up to the stop for sufficiently
large \(\Delta_*\). Only the true mass was propagated on the additional
exclusions. Integration with (R.45) gives (R.47). Now choose \(L_j\)
large enough to keep this bound strictly below the moment tolerance up
to \(\tau_j-L_j\), excluding contact. For diverging distances from both
dates (R.42), (R.47) and the equality case at the start of the proof
yield (R.6).

In the first class there are no additional exclusions, so we have the
stronger \(B_{\mathcal W}\le CS e^{-2a \Delta_*}+d^{-90}\) from one to
the endpoint. Divide the mass equation by \(4S\). The teacher correction
to \(\Lambda-S\) lies between zero and \(CB_{\mathcal W}/S\). The
subtracted student correction is at most
\(C(B_{\mathcal W}+S/\sqrt{d-k})\) by omission and \(J(z)\le\beta z^2\).
Thus on \([1,t_*-L]\) compare with the two logistic equations of rate
\(4S(K-S)\), \(K=\Lambda\pm C(e^{-2aL}+d^{-1/2})\), using (R.10) and
\(S\gtrsim d^{-1}\). Their reciprocals are \[
 K^{-1}+(S(1)^{-1}-K^{-1})e^{-4K(t-1)} .
 \tag{R.58}
\] At \(t_*-L\) the transient is \(O_L(d^{1-2K/a})=o(1)\) since
\(\Lambda\ge a\) and \(K/a\) stays strictly above \(1/2\) for large
fixed \(L\). This proves (R.55). \(\square\)

\paragraph{4.4. The law at the negative end}

\textbf{Proof of Proposition 9.} Keep \(g_{\mathcal W}\) as a constant
signed mark. Equation (R.44) at the current endpoint and bounded
subsequent and backward log rates on compact shifted intervals give
tightness, including the negligible discarded mass. Apply Lemma 3 on
increasing compact intervals in the time \(\tau=t-t_*\). At \(\tau=-L\)
for large fixed \(L\) in the limit let \(E_{\rm old}\) be (R.11) with
just the old target tensors but the original total target mass.
Expansion gives \[
 E_{\rm old}=E-E_{\mathcal W}+\sum_{i\in\mathcal W}a_i\int J(x_i)dM
 \le C e^{-2aL},\qquad B_{\mathcal W}\le C e^{-2aL}.
 \tag{R.59}
\] Use (R.42), (R.47) with old lines. Without them use (R.55) and
\(\iint J(x\cdot x')dM(x)dM(x')\le\beta S B_{\mathcal W}\). Hence \[
 |c|+\sum_{i\in\mathcal O}\left(
 |\int x_i^2dM-a_i|+\int x_i^2(1-x_i^2)dM\right)\le C e^{-aL}.
 \tag{R.60}
\]

On (R.43) with \(R_g\le K_g\) fixed, integrate the first line of (R.45)
for each waiting coordinate. Through time one the integral of
\(\sqrt{SB_i}\) is \(O((1+\log d)^2/\sqrt d)+o(1)\) by the initial
second moment estimate of Lemma 10. From one through \(\sigma_-\) it is
\(O(e^{-a\Delta})+o(1)\) by (R.47) integrated over all earlier
intervals. On the final interval to \(t_*-L\) it is \(O(e^{-aL})+o(1)\).
For the first class use just the last estimate from one. The complement
cost is \(o(1)\) and the integral of \(U(x_i)-1\) is
\(O_{K_g}(e^{-2aL})\) by (R.45). Thus at finite dimension \[
 p_i(t_*-L)=g_i e^{-a_i(t_i-t_*)}e^{-a_i L}
       \exp\{O_{K_g}(e^{-aL})+o(1)\}.
 \tag{R.61}
\] Here the initial length error is \(o(1)\). The date factor tends to
zero on later lines and to (R.41) on current lines. Multiplication by
\(y\) gives closed signed bounds in the lift that pass to the limit on
bounded marks, using slightly larger mark cutoffs. By invertible
transport intersect these full measure assertions at rational
sufficiently negative times and use continuity. Later coordinates vanish
sufficiently far back on every bounded mark set and hence always by face
invariance.

We next show weak convergence as \(L\to\infty\) of the marked measure at
\(-L\) to \[
 \left(\sum_{i\in\mathcal O}a_i\pi_i+M_0\delta_0\right)
 \otimes N(0,I_{|\mathcal W|}),\qquad M_0=\sum_{\mathcal W}a_i .
 \tag{R.62}
\] The unmarked limit follows from (R.59) and Lemma 3. For a bounded
Lipschitz test of the projection and marks compare its true integral
with the integral of its Gaussian average in the mark variable. For
both, restrict to retained labels and \(R_g\le K_g\). The true tails are
bounded by (R.44), (R.49) and the discards in (R.43). In each integral
replace the direction and mass by the reference with waiting coordinates
zero. Equations (R.45), (R.56) give distance and log mass error
\(O_{K_g}(e^{-aL})+o(1)\), with bounded restricted reference integral.
The reference factors over the product cuts, so the two reference
integrals agree up to the Gaussian tails of the waiting cuts and
\(K_g\). Take dimension first, then \(L\to\infty\) at fixed \(K_g\), and
finally \(K_g\to\infty\). This proves (R.62) for the mass weighted law.

It remains to show that trajectories coming from the old poles cannot
leave them. At \(-L\) assign \(x_i^2>1/2\) for each old \(i\) to its
signed pole and the remainder to the complementary pole \((0,1)\). The
integrated squared chordal error is \(O(e^{-aL})\) by (R.59), (R.60). On
the assigned caps use \(2(1-|x_i|)\le4x_i^2(1-x_i^2)\) and on the
remainder use \(2(1-y)\le2|x|^2\) and \(x_i^2\le2x_i^2(1-x_i^2)\) for
old coordinates there. The assigned masses have errors \(O(e^{-aL})\) by
the indicator estimate after (R.38). By source Lipschitz continuity and
the Cauchy-Schwarz inequality this gives \[
 \|h|_{x_{\mathcal W}=0}\|_{C^2}\le C e^{-aL/2}.
 \tag{R.63}
\]

For bounded marks, (R.61) in the limit bounds omitted ratios by
\(C_{K_g}e^{a\tau}\) sufficiently far back, with zero used if \(y=0\)
since then \(x_{\mathcal W}=0\). Project to old coordinates and the
complementary coordinate and normalize. As in (R.52), at fixed omitted
ratios the projected velocity has covariant derivative bounded by
\(C_{K_g}e^{a\tau/2}\) by (R.63). It fixes every old pole and the
complementary pole. At an old pole reconstruction adds zero, while at
the complementary pole reflections kill old velocities and normalization
removes length change. Distance to this finite set thus grows at most
multiplicatively at this integrable rate. The absolute log mass rate has
the same bound by (R.63) and reconstruction. At any fixed sufficiently
negative time the integral on bounded marks of squared projected
distance is therefore at most a fixed multiple of its value at \(-L\).
This tends to zero by the assignment estimate, since normalization has
bounded derivative here and the assigned poles project to themselves.
Exhausting the marks and using invariance gives support at all finite
times on the old poles and the new ball.

Old masses are positive by (R.62) and transport, since on this support
\(x_i^2\) selects precisely the pole pair of an old line \(i\). The test
\(1-\sum_{\mathcal O} x_i^2\) selects the ball on this support. There
\(y>0\) far back by (R.61) and the unit constraint, hence always.
Restriction of (R.9) gives exactly (R.13), (R.14), and (R.59), (R.60)
give the required negative time decay. On the ball (R.61) identifies the
incoming vector, so the prescribed field argument of Lemma 5 determines
each trajectory from its current class marks alone. On compact marks
\(|f|\le C|p|^2\) far back and the integral of \(4(f-c)\) from the past
converges uniformly. Its exponential is continuous in the marks by the
contraction and finite time dependence. Transport compactly supported
mark tests on the ball from \(-L\) using (R.62) and this multiplier,
then exhaust the marks. Integrating out the independent later normals
gives (R.15). Reflections follow from those of the finite continuum. The
bound (R.10) gives bounded mass on the whole real line in the limit. The
later teachers contribute just their sum to the reserve and their
separate tensor energy \(E_{\mathcal W\setminus\mathcal N}\) by
orthogonality. This proves the proposition and the inductive assertions
without using success of the current block. \(\square\)

\subsection{Choosing the two date tolerances}

For a fixed positive integer \(K_{\rm lines}\) consider blocks in the
ranges \[
 n,|\mathcal O|\le K_{\rm lines},\qquad
 a\in[1/\kappa,\kappa],\qquad a\le a_l\le\kappa\ (l\in\mathcal O),\qquad b\in\{0\}\cup[1/\kappa,K_{\rm lines}\kappa].
 \tag{R.64}
\] Order their offsets \[
 u_i^{\rm date}=-a^{-1}\log\lambda_i,\qquad
 0=u_1^{\rm date}\le\cdots\le u_n^{\rm date}<\infty .
 \tag{R.65}
\] They need not stay bounded along sequences.

\textbf{Lemma 12 (compactness of failing blocks).} Consider a sequence
of unsuccessful incoming blocks in (R.64). Pass to fixed counts and
reserve regime, converging weights and reserve, and all extended limits
of offset differences. Group new lines by finite limiting difference. At
least one resulting class must be unsuccessful with the following
induced data. Its old list consists of the original old lines and all
earlier classes, its reserve is the limiting reserve plus the limiting
weights of all later classes, and its factors are obtained from its
limiting offsets relative to the first in the class by (R.41).

\textbf{Proof.} First realize one fixed block. In auxiliary dimension
\(d\) take new dates \((\log d)/(2a)+u_i^{\rm date}\). Order the old
weights nonincreasingly and give the old lines dates
\((\log d)/(2a_l)-j_l\sqrt{\log d}\) with distinct positive integers
\(j_l\) decreasing in that order. When \(b>0\) take a fixed integer
\(m_{\rm aux}>2K_{\rm lines}\kappa^2\) and add \(m_{\rm aux}\) later
lines with nominal weights \(b/m_{\rm aux}\) and distinct positive
integer multiples of \(\sqrt{\log d}\) added to their nominal dates.
When \(b=0\) add none. The actual weight at each date is \(\log d\)
divided by twice that date. Each nominal auxiliary weight when present
lies between \(1/(\kappa m_{\rm aux})\) and \(1/(2\kappa)\). The actual
weights tend to their nominal values, so for each fixed realization all
actual weights eventually lie in \([1/(2\kappa m_{\rm aux}),2\kappa]\),
taking the same integer \(m_{\rm aux}\) also when no auxiliary lines are
added. Use \(S_0=1\).

All old dates are eventually separated singletons with diverging gaps,
even for equal nominal weights. They succeed by Appendix Q Theorem 1.
Proposition 9 therefore reaches the new class. Its limit is the
prescribed block by Lemma 5 and (R.41). In particular at every fixed
shift from the first new date the full energy converges to the given
block energy plus the nominal auxiliary energy, since every subsequence
admits that further limit.

For the \(j\)th failing block choose an increasing dimension \(d_j\) in
its own realization so large that

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  all actual weights are within \(1/j\) of their nominal values and the
  actual auxiliary energy within \(1/j\) of its nominal value,
\item
  the old singletons are separated from one another and the first new
  date by more than \(j^2\), and the auxiliary dates, if present, are
  separated from one another and the last new date by more than \(j^2\),
\item
  at shift \(u_n^{\rm date}+j\) from the first new date the full energy
  differs by less than \(1/j\) from that block\textquotesingle s energy
  at this shift plus the nominal auxiliary energy.
\end{enumerate}

This shift is fixed while choosing the dimension for that block. By
(R.35) and monotonicity the excess over the actual auxiliary energy at
observation is at least \(\varepsilon_{\rm gap}(n)/\kappa^2-o(1)\).

Apply Proposition 9 again along these dimensions, with the enlarged
fixed rank and bounds. The new date differences are exactly the
prescribed offset differences. By the spacings and convergence of the
actual weights, the successive new classes have precisely the data in
the statement. If all succeed, induction reaches the last new class. The
observation follows its first date by a diverging delay. By the
monotonicity argument of (R.42), first comparing to any fixed positive
shift from that date and then sending the shift to infinity, the excess
over the auxiliary energy has upper limit at most zero. This contradicts
the lower bound. \(\square\)

\textbf{Lemma 13 (small positive spread and fixed gap).} There exist
\(0<\rho<G<\infty\), depending only on \(k,\kappa\), such that the
following hold.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  In (R.64) with \(K_{\rm lines}=2k\), every block of offset spread at
  most \(\rho\) is successful.
\item
  In (R.64) with \(K_{\rm lines}=k\), a block is successful if its
  offsets admit a partition into consecutive pieces of size at most two
  or spread at most \(\rho\), with gaps \textbf{at least} \(G\) between
  pieces.
\end{enumerate}

\textbf{Proof.} If the first assertion were false, take failing blocks
of spread tending to zero. Extract as in Lemma 12. There is only one new
class, with all factors one. It succeeds by Lemma 6, contradicting Lemma
12. This gives a uniform strictly positive \(\rho\).

Fix this \(\rho\). If the second assertion fails for every finite
\(G>\rho\), take failing blocks with such partitions for gaps tending to
infinity. Extract fixed counts, partition and types of pieces along with
the limits in Lemma 12. Each class of finite limiting differences lies
inside a single piece. A piece of spread at most \(\rho\) remains
together and its limiting spread is at most \(\rho\). A pair may remain
together or split into singletons. The induced old weights are at least
the new weight. There are at most \(2k\) old and new lines in total and
the induced reserve is zero or between \(1/\kappa\) and \(2k\kappa\).
Thus every induced class succeeds by the first assertion or Appendix Q
Theorem 1. This contradicts Lemma 12 and proves the second assertion.
\(\square\)

\textbf{Proposition 14 (continuum dates and loss).} Under the cut of
Theorem 1, (R.6) and all the learning time assertions hold. The
continuum loss at \(t_0\) is \(o(1)\).

\textbf{Proof.} Start with any sequence of the stated data and extract
as for Proposition 9, also fixing the partition and types of parts from
the strict cut. One class of finite limiting differences can contain
several parts. Intersect the partition with that class. Parts of size at
most two can be truncated and small spreads stay at most \(\rho\).
Between successive nonempty intersections the limiting gap is at least
\(G\), including equality. The class offsets (R.65) are exactly the
limiting date differences from its first date by (R.41), and its old
weights and reserve are in (R.64) with \(K_{\rm lines}=k\). Thus Lemma
13 applies to the whole class. Induction in Proposition 9 now gives
success at every step.

A cut with both delays diverging cannot split a class. At such a cut
Proposition 9 gives (R.6). After the last class every diverging delay
gives \(E\to0\) by (R.42) with no remaining lines. Even beyond the
logarithmic comparison horizon the single time projection statement of
Lemma 3 and (R.11) then give (R.6). In particular
\(t_i\le(\kappa/2)\log d\) gives the assertion at \(t_0\).

For a line in the current class, consider times from one until a
sufficiently large fixed time before the class centre. The cap mass is
at most \(B_i/q<\theta a_i\) by (R.47) over the successive intervals.
Through time one all ratios on (R.43) vanish uniformly and the omitted
mass is negligible. Conversely if attainment is absent or delayed by a
diverging amount, take a smaller diverging delay from the class centre,
at most half the gap to the next centre when present. Equation (R.6)
gives the desired masses simultaneously since the boundaries have zero
limiting mass. This contradicts the delay, also for simultaneous
attainment within an exact tie. The mass of a closed cap is upper
semicontinuous in time by weak continuity, so first attainment exists.
Offsets from dates within the class are bounded on this subsequence.

Any failure of uniformity would give a sequence retaining its violation
on every subsequence, using unbounded offsets for the time bounds. The
extraction just proved rules this out. \(\square\)

\subsection{Finite training and long times}

We give the dependencies in the finite training argument explicitly. In
(R.1) write \(S_Z=\|Z\|^2\) and
\(\mathbf z_{\rm odd}=\mathbf b-\mathbf b_0+\tfrac12\sum_l |z_l|z_l\),
omitting vector terms in the absolute value model. By parity and the
mean test, as in Appendix N (N.64), (N.65), \[
 \mathcal A=(\mathcal F,2\mathbf z_{\rm odd}/\mu),\qquad
 \mathcal A_*=(\mathcal F_*,0),\qquad
 \mathcal L=\tfrac12\ell^2\mu^2\|\mathcal A-\mathcal A_*\|^2,\qquad
 S_Z+|\mathbf b-\mathbf b_0|\le C(\Lambda+\sqrt{\mathcal L}).
 \tag{R.66}
\] In fact the mean residual is \(\ell\mu(S_Z-\Lambda)\) and
\(|\mathbf b-\mathbf b_0|\le|\mathbf z_{\rm odd}|+S_Z/2\).

\textbf{Lemma 15 (comparison at a deterministic time).} There are
\(P,H_1>0\) depending only on \(k,\kappa\) such that for
\(m\ge\lceil d^P\rceil\) and \(H_0\ge H_1\) the loss at \(t_0\) differs
from its continuum value by \(o(1)\) on an event of probability
\(1-o(1)\) common to both models and all absolutely continuous paths
from the prescribed starts satisfying almost everywhere \[
 \dot\Theta=-\nabla\mathcal L+\mathfrak e,\qquad
 |\mathfrak e_l|\le d^{-H_0}|z_l|,\qquad
 |\mathfrak e_{\mathbf b}|\le d^{-H_0}.
 \tag{R.67}
\] At fixed data and each fixed finite time exact finite losses converge
in probability to the continuum value as \(m\to\infty\).

\textbf{Proof.} We use the comparison of Appendix N Lemma 18. By (R.9),
(R.10) one can choose \(C_4=C_4(k,\kappa)\ge1\) with \[
 \sup_{0\le t\le t_0,\,\omega}r(t,\omega)\le d^{C_4},\qquad
 \int_0^{t_0}(1+\Lambda+S)\le C_4\log d .
 \tag{R.68}
\] Indeed the integral of \(|h|\) on any path is bounded by
\(C\int(S+\Lambda)\) and fixed starting factors can be absorbed in the
dimension threshold. Denote the continuum output by
\(\overline{\mathcal A}\). Let \(\Theta_{\rm ref}\) start at the actual
draw and evolve by
\(-D\mathcal A(\Theta_{\rm ref})^*(\overline{\mathcal A}-\mathcal A_*)\)
in normalized time. The odd residual is zero. Homogeneity of the row
gradient gives reference mass \(\xi_l r(t,\omega_l)/m\) per draw, split
equally between the opposite rows in ReLU, where \(\omega_l=Y_l/|Y_l|\)
and \(\xi_l=m|Y_l|^2/S_0\) are independent uniform directions and
independent \(\chi_d^2/d\) factors.

Put
\(e_{\rm ref}=\|\mathcal A(\Theta_{\rm ref})-\overline{\mathcal A}\|\)
and let \(S_{\rm ref}\) be the reference row mass. Independent
contributions are unbiased in sum. Using \(\mathbb E\xi_l^2\le3\) and
\(\|\psi_u\|_2=1/\mu\) gives \[
 \mathbb E e_{\rm ref}(t)^2\le3d^{2C_4}/(m\mu^2),\qquad
 \mathbb E\left[e_{\rm ref}(t_0)+\int_0^{t_0} e_{\rm ref}\right]
 \le C(1+t_0)d^{C_4}/\sqrt m .
 \tag{R.69}
\] With failure probability at most \(2/(dm)\) by variance,
\(\sum_l\xi_l/m\le2\), so \(S_Z(0)\le2S_0\) and
\(\sup S_{\rm ref}\le2d^{C_4}\). Also \(S_{\rm ref}\le S+e_{\rm ref}\)
by the mean. By Markov\textquotesingle s inequality the random sum in
the second expectation in (R.69) is at most \(d^{C_4+2-P/2}\) with
probability tending to one.

Let \(J_0=\|\Theta-\Theta_{\rm ref}\|\). By Appendix A (A.16) and
differentiation of \(|z|z\), \(\|D\mathcal A\|\le C(1+\sqrt{S_Z})\).
Segment integration bounds the output difference by
\(C(1+\sqrt{S_{\rm ref}}+J_0)J_0\). With the continuum residual fixed,
the row field is Lipschitz with constant \(C(S+\Lambda)\) by (R.12) and
degree one radial extension through zero. The remaining force is bounded
by the derivative norm times the sum of the output difference and
\(e_{\rm ref}\). Thus until \(J_0=1\), including the upper derivative at
zero, \[
 J_0'\le C(1+\Lambda+S+S_{\rm ref})J_0+
 C(1+\sqrt{S_{\rm ref}})(e_{\rm ref}+d^{-H_0}).
 \tag{R.70}
\] The clock change costs a fixed factor. Use
\(\int S_{\rm ref}\le\int S+\int e_{\rm ref}\) in the exponential and
the supremum bound only in the forcing. For \(\int e_{\rm ref}\le1\)
integration gives \[
 \sup J_0\le d^{C_5}\left(\int_0^{t_0}e_{\rm ref}+t_0 d^{-H_0}\right),
 \qquad C_5=C_5(k,\kappa).
 \tag{R.71}
\] Choose \(\min(P/2,H_1)>C_5+3C_4/2+6\). This excludes contact and
gives \(J_0=o(d^{-C_4/2})\). The endpoint output error tends to zero and
the continuum residual there is bounded. The event involves only the
initial draws and imposes no pairing on perturbed paths. For fixed data
on a fixed interval the bounds in (R.68) are finite, and (R.69) tends to
zero with width. The same stopped comparison with zero error proves the
last assertion. \(\square\)

\textbf{Proposition 16 (population convergence).} The population
conclusions of Theorem 1 hold.

\textbf{Proof.} By Appendix N Lemma 17, equations (N.66), (N.67), exact
finite population flows are global and unique. There are
\(\epsilon_*,\gamma_*>0\) depending only on \(k,\kappa\) such that \[
 \|\nabla\mathcal L\|\ge\gamma_*\mathcal L^{3/4}
 \quad(\mathcal L\le\epsilon_*).
 \tag{R.72}
\] This uses the theorem of Appendix G, proved through its (G.1), for
the actual unshifted absolute target at weights in (R.5), without a
separation condition. For ReLU, \(\mathcal L\) is one quarter of the
absolute loss plus \(|\mathbf z_{\rm odd}|^2/2\). The coefficient
gradient is \(\mathbf z_{\rm odd}\) and the odd row gradient norm is at
most \(\sqrt{S_Z}|\mathbf z_{\rm odd}|\), so (R.66) gives the same fixed
rank conclusion.

By Proposition 14 and Lemma 15 the loss at \(t_0\) tends to zero in
probability, hence is below \(\epsilon_*/2\) with probability tending to
one. From any physical time \(s_0\) in the sublevel differentiate
\(\mathcal L^{-1/2}\) and \(-\mathcal L^{1/4}\) while the loss is
positive. Their derivatives are at least \(\gamma_*^2/2\) and
\(\gamma_*\|\dot\Theta\|/4\), respectively. Thus the remaining length is
finite and \[
 \mathcal L(s)\le
 [\mathcal L(s_0)^{-1/2}+\gamma_*^2(s-s_0)/2]^{-2}\quad(s\ge s_0),
 \tag{R.73}
\] with zero continued at zero. Completeness, continuity and full
Gaussian support give parameter convergence to an exact fit. For
sufficiently large fixed \(d\) the continuum loss is strictly below
threshold at \(t_0\). Use Lemma 15 at this and any fixed later time as
width tends to infinity. Joint convergence in probability passes (R.73)
to the deterministic continuum values by continuity. Now let the later
time tend to infinity. \(\square\)

\textbf{Proposition 17 (empirical training).} The finite sample and full
batch conclusions of Theorem 1 hold.

\textbf{Proof.} Take \(m=\lceil d^P\rceil\) and choose \[
 T>2+3A/2,\qquad H_0\ge H_1,\qquad 2H_0>T+5,\qquad H_0>2+3A/4 .
 \tag{R.74}
\] First consider (R.67) through \(d^T\) on the event in Lemma 15. As in
Appendix N Lemma 19, \[
 \dot{\mathcal L}\le-\tfrac12\|\nabla\mathcal L\|^2
                      +\tfrac12 d^{-2H_0}(S_Z+1).
 \tag{R.75}
\] Initially \(\mathcal L(0)\le C(S_0+\Lambda)^2\) by (R.66) and the
initial mass bound. Up to first contact with \(\mathcal L(0)+1\), (R.66)
gives \(S_Z+|\mathbf b-\mathbf b_0|=O(d)\). The possible increase
\(O(d^{T+1-2H_0})\) excludes contact, also on paths defined only up to
any earlier stopping time. At \(s=t_0/(\ell^2\mu^2)\) the loss is at
most \(\epsilon_*/2\) by Proposition 14 and Lemma 15. Put
\(a_0=d^{-A}/2\). On \(a_0\le\mathcal L\le\epsilon_*\), (R.72), (R.74)
give \(\|\mathfrak e\|\le\gamma_*a_0^{3/4}/2\) and therefore
\(\dot{\mathcal L}\le-\gamma_*^2 a_0^{3/2}/2\). Integration prevents
upward excursions and forces the lower level within \(O(a_0^{-3/2})\)
additional time. Thus the loss is at most \(a_0\) throughout
\([d^T-1,d^T]\).

Both empirical inclusions have global solutions by Appendix M Lemma 18.
Its argument uses only finite data and the model form. The finitely many
cells of preactivation signs have incident gradients extending to the
boundary, with zero row derivatives at zero. Their convex hull lies in
the compact convex formal slope set by affinity in slopes. Both sets
have closed graphs and are locally bounded, so the local existence
argument by Euler polygons applies. Along absolutely continuous paths
each preactivation derivative vanishes almost everywhere on its zero
set. Thus all allowed slopes give the chain rule
\(\dot{\mathcal L}_N=-\|\dot\Theta\|^2\) along solutions, bounding
length through \(s\) by \(\sqrt{s\mathcal L_N(0)}\) and giving
continuation.

For clarity we record the uniformity of Appendix N Lemma 20, equations
(N.79) to (N.81). In the region \(S_Z+|\mathbf b-\mathbf b_0|\le d^4\)
the sum of absolute feature coefficients in the residual is at most
\(S_Z+2\Lambda+|\mathbf b-\mathbf b_0|\) after combining the linear
terms. Take \(K_1>H_0+10\). The product estimate of Appendix M Lemma 19,
equations (M.40) to (M.42), gives empirical errors at most \(d^{-K_1}\)
for products of a unit absolute, positive part or linear feature, a unit
linear form and an allowed slope in any unit direction, including
constant slope one. This event has probability \(1-o(1)\) for all
prefixes starting at \(\lceil d^{2K_1+16}\rceil\) simultaneously. It
concerns only the Gaussian observations and includes independent legal
choices at zeros. A row derivative against a unit increment \(v\) is \[
 |z|\big[(u\cdot v)\Phi(u^TX)+(v^TX)\Phi'(u^TX)\big],
 \tag{R.76}
\] where \(\Phi\) is the activation and \(\Phi'\) the chosen slope.
Since \(\Phi(u^TX)=(u^TX)\Phi'(u^TX)\) even at zero, the product
estimate gives for every \(g_N\in\mathcal G_N\) \[
 |(g_N-\nabla\mathcal L)_l|\le d^{-H_0-2}|z_l|,\qquad
 |(g_N-\nabla\mathcal L)_{\mathbf b}|\le d^{-H_0-2}.
 \tag{R.77}
\] Only \(\Lambda\le k\kappa\) enters this step, with no union over
parameters or widths.

For two parameters in the region at distance \(D_2\), with population
gradients \(g_{\rm pop},\widetilde g_{\rm pop}\), there is a width
independent polynomial \(Q_2\) in \(d\) such that \[
\begin{aligned}
 |(g_{\rm pop})_l|&\le Q_2|z_l|,\qquad |(g_{\rm pop})_{\mathbf b}|\le Q_2,\\
 |(g_{\rm pop}-\widetilde g_{\rm pop})_l|
 &\le Q_2(|z_l-\widetilde z_l|+|\widetilde z_l|D_2),\qquad
 |(g_{\rm pop}-\widetilde g_{\rm pop})_{\mathbf b}|\le Q_2 D_2 .
\end{aligned}\tag{R.78}
\] Indeed the pointwise residual is bounded by the coefficient sum above
times \(|X|\) and its change by \(C(1+d^2)D_2|X|\) by the Cauchy-Schwarz
inequality. In (R.76) the derivative change costs \(C|X|\) times row
distance plus \(C|X|\) times the smaller length on sign disagreement.
For nonzero rows disagreement has probability the angle divided by
\(\pi\), independently of \(|X|\), and the smaller length times the
chord is at most the row distance. Integrate with \(\mathbb E|X|^2=d\)
to get (R.78), as in Appendix M Lemma 20, equation (M.43).

Intersect the observation event with the event of Lemma 15. Up to first
exit from the region every empirical flow satisfies (R.67) by (R.77),
and the \(O(d)\) bound from (R.75) prevents exit. At grid points (R.77),
(R.78) and \(S_Z\le d^4\) bound \(Q_2\), total speed and row speed
divided by nonzero starting row length by \(d^{p_0}\) for some fixed
\(p_0\). Zero rows have zero step. Choose \[
 C_{\rm s}\ge2K_1+16,\qquad C_{\rm s}>2p_0+H_0+4 .
 \tag{R.79}
\] On a linear interpolation segment the displacement is at most
\(d^{-C_{\rm s}+p_0}\) and per row at most this times starting length.
Row lengths stay within a factor two. Up to exit, (R.78) bounds the
change in gradient by \(2d^{-C_{\rm s}+2p_0}\) times starting length for
rows and \(d^{-C_{\rm s}+2p_0}\) for the coefficient. Since
\(2d^{-H_0-2}+4d^{-C_{\rm s}+2p_0}\le d^{-H_0}\), (R.67) holds and again
(R.75) excludes exit. Interpolate through the first grid point at or
beyond \(d^T\) and restrict to the horizon. The floor index in Theorem 1
is within the final unit of physical time. The event covers both models
and all stated prefixes and choices. This proves Proposition 17 and
completes Theorem 1. \(\square\)

\subsection{Order of constants}

\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.0800}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2800}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.6400}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Order
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Constants
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Choice and dependence
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & \(k,\kappa\) & Fix the rank and weight bound. The starting factors
\(c_1,c_2\) in (R.5) may affect dimension thresholds. \\
2 & \(C_4,C_5,P,H_1,\epsilon_*,\gamma_*\) & Use (R.68), (R.71), then
\(\min(P/2,H_1)>C_5+3C_4/2+6\) and (R.72). Only \(k,\kappa\) enter. \\
3 &
\(h_{\rm cap},\delta_n,\sigma_{\rm cap}(n),\varepsilon_{\rm gap}(n)\) &
At each new count choose the scale in (R.32), (R.33), then the residual
tolerance and positive margin. Decrease the energy threshold in (R.35)
using (R.37) to (R.39). \\
4 & \(c_0,\delta,\sigma,\eta,C_0,L_j\) & In each extracted passage
choose the ratio cutoff, the growth bound in (R.52) and strip
coefficient \(C_0>4\kappa\). Choose the moment and energy tolerances,
then the delay in (R.42), then \(L_j\) in Lemma 11. These local choices
may depend on the sequence. \\
5 & \(m_{\rm aux},\rho,G\) & Use \(m_{\rm aux}>2K_{\rm lines}\kappa^2\)
in Lemma 12. Choose \(\rho\) for \(2k\) and then \(G>\rho\) for \(k\) by
Lemma 13. Both depend only on \(k,\kappa\). \\
6 & \(q,\theta\) & Fixed cap parameters enter the offsets in Proposition
14. \\
7 & \(A,T,H_0,K_1,p_0,C_{\rm s}\) & Given \(A\) use (R.74), then
\(K_1>H_0+10\), the speed bound after (R.78) and (R.79). These powers
depend only on \(k,\kappa,A\). \\
\end{longtable}
\endgroup

\section{Separated weights, small and large groups}\label{app:S}
A row starts with a small projection on each teacher. Larger weights
amplify their projections faster. Rows with an unusually large initial
projection set a deadline for the others by acquiring mass near the
corresponding teacher line. We first prove this for a continuous
distribution of rows. When few lines remain, we separate their angular
motion from the adjustment of the total mass on the earlier lines. Two
different estimates for this adjustment allow us to start again at the
next weight. Finally we sample the continuous distribution and control
errors in both parts of the output, including the linear part of ReLU.

\subsection{Theorem 1}

Consider orthonormal teachers and the activations \(|x|\) and ReLU. Fix
\(\kappa\ge1\), \(\Delta>0\) and \(c_1,c_2>0\). Allow any nonempty
finite \(\mathcal A\subset[\kappa^{-1},\kappa]\) with distinct elements
at distance at least \(\Delta\), varying with \(d\). Call \(\mathcal A\)
the alphabet. We may take it to consist of the occupied weights. Write
\(q\) for their number. Summing consecutive gaps gives
\(q\le|\mathcal A|\le Q_{\max}=1+\lfloor(\kappa-\kappa^{-1})/\Delta\rfloor\).
The alphabet bounds are the interval, separation and this upper bound on
the number of values. There exist finite positive \(C_*,P_0\) uniform
over these alphabets. \(C_*\) may depend on the four bounds, \(P_0\)
only on \(\kappa,c_1,c_2\). The dimension required for a given tolerance
may depend also on \(\Delta\). For each fixed \(P\ge P_0\) put
\(m=\lceil d^P\rceil\). Take deterministic orthonormal
\(e_1,\ldots,e_k\in\mathbb R^d\), \(1\le k\le d\) integral,
deterministic \(\omega_i\in\mathcal A\), \(c_1/d\le S_0\le c_2d\) and
\(b_*\in\mathbb R^d\), also deterministic. List only occupied weights in
decreasing order, with positive multiplicities \(n_1,\ldots,n_q\)
summing to \(k\). With natural logarithms put \(x=\log d\),
\(H=\log k\). Assume \[
 x\ge kH^{C_*}\quad\text{or}\quad
 \max_{\,\max(1,q-1)\le i\le q} n_i\ge H^{100}
 \quad\text{or}\quad k\ge x(\log x)^{110}. \tag{S.1}
\] Thus the excluded patterns for growing rank have both last groups
smaller than \(H^{100}\), \(k<x(\log x)^{110}\) and \(x<kH^{C_*}\).

Take independent \(y_j\sim N(0,S_0 I_d/(md))\), shared by the models.
Write \(v_+=\max(v,0)\). Use

\[
\begin{array}{c|c|c}
 f_\Theta(X)&f_*(X)&\text{initial rows}\\ \hline
 \sum_{j=1}^m |z_j|\,|z_j^TX| & \sum_{i=1}^k\omega_i|e_i^TX| & z_j=y_j\\
 b^TX+\sum_{j=1}^{2m}|z_j|(z_j^TX)_+ &
 b_*^TX+\sum_{i=1}^k\omega_i(e_i^TX)_+ & z_j=-z_{m+j}=y_j/\sqrt2\quad(j\le m).
\end{array} \tag{S.2}
\] For ReLU start \(b\) at \(b_{\rm in}=b_*+\frac12\sum_i\omega_i e_i\).
Train all parameters freely in the Euclidean metric. Write
\(L=\frac12\mathbb E(f_\Theta(X)-f_*(X))^2\) for \(X\sim N(0,I_d)\).
Independently of initialization draw an infinite sequence of independent
copies of \(X\) with noiseless teacher outputs. Let \(L_n\) be half the
mean squared error on the first \(n\) observations, kept fixed during a
run. A dot denotes differentiation in physical time \(s\).

Let \(\mathcal D_n\) be the set of gradients of the empirical formula
allowing separate slope choices at zero for every observation and row,
in \([-1,1]\) for absolute values and \([0,1]\) for ReLU. A whole zero
row has derivative zero. We consider two empirical inclusions,
\(\dot\Theta\in-\mathcal D_n\) and the inclusion obtained by replacing
\(\mathcal D_n\) by the closed convex hull of limiting gradients of
\(L_n\) at differentiability points approaching \(\Theta\). An empirical
flow is a locally absolutely continuous path satisfying either inclusion
almost everywhere. A full batch step of size \(h\) subtracts \(h g_n\)
for any \(g_n\in\mathcal D_n\).

As \(d\to\infty\) the following conclusions hold.

\begin{itemize}
\tightlist
\item
  With probability \(1-o(1)\) both population flows
  \(\dot\Theta=-\nabla L\) converge in parameters to functions agreeing
  with their teachers everywhere. Within physical time \(O(x+k^{100})\)
  they reach \(L\le2^{-584}k^{-110}\) for absolute values and one
  quarter of this bound for ReLU.
\item
  For each fixed \(A_{\rm acc}>0\) there exist positive fixed
  \(T,H_{\rm err},C_{\rm emp}\) depending only on
  \(\kappa,c_1,c_2,P,A_{\rm acc}\). With probability \(1-o(1)\) over
  initialization, every absolutely continuous path from the stated start
  of either model on \([0,d^T]\) satisfying a.e. \[
   \dot\Theta=-\nabla L+\mathfrak e,\qquad
   |\mathfrak e_j|\le d^{-H_{\rm err}}|z_j|,\qquad
   |\mathfrak e_b|\le d^{-H_{\rm err}}\quad\text{when present} \tag{S.3}
  \] has \(L\le d^{-A_{\rm acc}}\) throughout \([d^T-1,d^T]\). Errors
  may separate partners. For \(k<x(\log x)^{110}\) the early entry
  bounds above apply to these paths as well. The exact flows satisfy
  \(L_{\rm ReLU}(4s)=L_{\rm abs}(s)/4\).
\item
  With joint probability \(1-o(1)\), simultaneously for both models and
  every prefix \(n\ge\lceil d^{C_{\rm emp}}\rceil\), all empirical flows
  have \textbf{population} loss \(L\le d^{-A_{\rm acc}}\) at \(d^T\),
  and every full batch run with \(h=d^{-C_{\rm emp}}\) has this accuracy
  at index \(\lfloor d^{C_{\rm emp}+T}\rfloor\) starting at zero. Both
  inclusions admit global solutions and continuation at finite endpoints
  for every positive finite sample size. A prescribed slope flow is
  covered whenever it exists. These empirical assertions concern finite
  time.
\end{itemize}

For fixed \(\kappa,c_1,c_2,\Delta,P,A_{\rm acc}\) the supremum of
failure probabilities over the indicated deterministic data tends to
zero. The constant in the early time bound may depend on
\(\kappa,c_1,c_2,\Delta,P\). Events may depend on the data. In
particular \(P_0\) is independent of rank and accuracy. The order of
choice is \(C_*,P_0\), then \(P\), then \(A_{\rm acc}\), then the time,
error and sample exponents.

\textbf{Continuum conclusions.} Divide weights by
\(a_*=\min_i\omega_i\), giving \(a_i=\omega_i/a_*\). Start the absolute
model with uniform sphere labels of squared length \(S_0/a_*\). Use the
units below and call \(x/(2a)\) the date of weight \(a\). Reduced energy
is half squared Gaussian residual norm with later features replaced by
their means. For \(k\to\infty\) we also obtain the following statements.
The powers in these statements may depend on the alphabet and start
bounds and on any prescribed exponents in the respective assertion.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For each prescribed \(V>0\) there is \(B(V)\) such that \(x>k^{B(V)}\)
  gives reduced energy at most \(k^{-V}\) at some time from each date to
  \(2x^{3/4}\) after it.
\item
  Call a group large if its count is at least \(H^{100}\). For any fixed
  sufficiently large \(B\), when \(k<x(\log x)^{110}\) and \(x\le k^B\),
  the first group after the last large one, if present, gives reduced
  energy \(o(1)\) within \(H^{O(1)}\) of its date, even with further
  groups and without (S.1).
\item
  For the fixed \(B\) chosen in the proof, when
  \(kH^{C_*}\le x\le k^B\), each group after the last large one gives
  reduced norm at most \(H^{-L_i}\) within \(H^{O(1)}\) of its date,
  with the successive powers chosen backwards in the proof, ending at
  \(L_s=200\). Prescribing stronger intermediate powers can require a
  larger \(C_*\).
\end{enumerate}

\subsection{Units and equations}

Put \(\mu=\sqrt{2/\pi}\), \(\ell=1\) for absolute values and
\(\ell=1/2\) for ReLU. Divide rows and linear displacement from
\(b_{\rm in}\) by \(\sqrt{a_*}\). Use normalized time
\(t=a_*\ell^2\mu^2 s\) for physical time \(s\). In the exact paired
evolution the odd residual vanishes and each pair is the corresponding
absolute row multiplied by \(\pm1/\sqrt2\) in these units. Indeed
splitting \(v_+=(|v|+v)/2\) cancels the odd terms, the gradient in a
fixed even residual is homogeneous of degree one and uniqueness
preserves the pairing. Thus \(L=a_*^2\ell^2\mu^2 E\) with \(E\) half
squared normalized even residual. We return to freely moving parameters
at the end.

Write \(R=R_0=\kappa^2\) for the weight bound (we use a separate large
constant in the tail estimates), \(A_{\rm tot}=\sum_i a_i\). Write
\(t_i=x/(2a_i)\) for the date of axis \(i\), also using date indices for
groups when working by group. Distinct normalized values differ by at
least \(\Delta/\kappa\), and distinct dates by at least \(\epsilon x\)
with \(\epsilon=\Delta/(2\kappa^3)\), since
\(|t_i-t_j|/x=a_*|\omega_i-\omega_j|/(2\omega_i\omega_j)\). Use the
actual weights, sums and dates throughout. In particular
\(e^{a_i t_i}=\sqrt d\) exactly, and for \(a_j\le a\) and \(t\ge0\) we
have \(e^{a_jt}/\sqrt d\le e^{-a(t_a-t)}\), where \(t_a=x/(2a)\). The
grid \(\Delta\) in (S.16) and the auxiliary \(\kappa\) in the cap proof
are local symbols. By a pattern for choosing powers we mean \(q\) and
the ordered flags for groups and remaining suffixes having count at
least \(H^{100}\). There are at most \(\sum_{j=1}^{Q_{\max}}4^j\) such
patterns. In each backward construction take powers for these flags
using the displayed bounds, with maxima over these finite choices
whenever a common bound is needed. Complete the frame orthonormally and
take a standard Gaussian label \(q\) in it, reusing \(q\) for marks when
the number of groups is clear.

Start in direction \(q/|q|\). Denote squared length by \(r\) or \(r_z\),
direction by \(u\), the full measure weighted by \(r\) by \(M_f\) and
its total by \(S_f\). Integrals over label subsets always use original
probability without renormalization. Put \(\psi_u=|u^TX|/\mu\). The
potential \(\mathcal H(u)\) is the Gaussian inner product of \(\psi_u\)
with \(\int\psi_v\,dM_f(v)-\sum_i a_i\psi_{e_i}\). We use Euclidean
lengths, the Frobenius norm on arrays, and Gaussian \(L^2\) on outputs.
Unless specified otherwise, bounds \(C,c>0\) may change and depend on
the alphabet and start bounds and earlier choices. We indicate
separately any dependence on bounds obtained along a subsequence. Empty
nonnegative maxima and sums are zero.

\textbf{Lemma 1 (field).} With \(\nabla_s\) the spherical gradient, the
kernel and the motion in the current field are \[
\begin{gathered}
 \langle\psi_u,\psi_w\rangle=1+J_{\rm ker}(u\cdot w),\\
 J_{\rm ker}(v)=\sqrt{1-v^2}+v\arcsin v-1,\\
 u'=-\nabla_s\mathcal H,\quad (\log r_z)'=-4\mathcal H.
\end{gathered}\tag{S.4}
\] Put \[
\begin{gathered}
 J_4(v)=J_{\rm ker}(v)-v^2/2,\quad G(v)=J_4'(v)/v,\\
 b_0=\pi/2-1,\quad
 \beta=\pi/2-3/2,\quad\delta=2\beta,\quad g=1+\delta,\quad\theta=\delta/g,\\
 0\le J_4(v)\le\beta v^4,\quad vJ_4'(v)\ge4J_4(v),\\
 v^2/6\le G(v)\le b_0v^2,\qquad 6G(v)/v^2=1+O(v^2).
 \end{gathered}\tag{S.5}
\] Use continuous limits at zero. The flows of finite arrays and bounded
label functions on a probability space exist uniquely for all finite
forward times.

\textbf{Proof.} In the plane of the two directions at angle \(\varphi\),
the radial second moment is two. Integrating \(|\cos t\cos(t-\varphi)|\)
over a period, splitting at the zeros, gives
\(2(\sin\varphi+(\pi/2-\varphi)\cos\varphi)\). Dividing the Gaussian
expectation by \(2/\pi\) gives (S.4). The derivative of \(J_{\rm ker}\)
is \(\arcsin\). Summing the positive series of \(\arcsin v-v\) and its
integral at one gives (S.5), including the derivative inequality term by
term. For absolute values the physical loss equals \(a_*^2/\pi\) times
the squared normalized residual norm. Thus in these units the flow
differentiates half that norm squared. With the residual fixed the row
derivative is the gradient of \(r_z\mathcal H(u)\), giving (S.4).

At \(v=u\cdot w\) the spherical kernel Hessian is \[
 (w-vu)(w-vu)^T/|w-vu|-v\arcsin(v)I_{\rm tan}. \tag{S.6}
\] The first term extends by zero and is Lipschitz by bounded
derivatives away from zero and splitting segments there. The second uses
\(\arcsin v=\pi/2-\varphi\). Thus values and spherical derivatives
through order two are bounded and Lipschitz in the source direction
uniformly in dimension. The row gradient multiplies angular factors by
the length, so is locally Lipschitz through zero by
\(|\widehat z-\widehat y|\le2|z-y|/|y|\) for nonzero vectors.

Sources carry squared lengths, giving the same local argument in
supremum norm for bounded label functions. The differential of the loss
along the solution is minus the sum or integral of squared gradient
lengths. The mean residual bounds the difference of total student mass
and \(A_{\rm tot}\), so descent bounds the mass. Equation (S.4) then
gives continuation and persistence of nonzero lengths. These arguments
also give local evolution with prescribed bounded pole masses between
changes of membership, and continuation under a mass bound. \(\square\)

Write \(J(v)=J_{\rm ker}(v)\), \(b=b_0\), \(\alpha=\pi/2\), and
\(U_{\rm W}(v)=\arcsin(v)/v\) with value one at zero. In clock estimates
\(J\) without argument denotes an assignment threshold. The covariance
of a measure here means its uncentred second moment matrix. A positive
measure of covariance norm \(N\) contributes at most \(CN\) to the
centred potential through spherical order two. Indeed the value and
gradient use \(J(v)\le bv^2\) and \(|J'(v)|\le\alpha|v|\).

In (S.6) test on a unit tangent, using bounded \(J''\) for \(|v|\le1/2\)
and mass at most \(4N\) elsewhere. The same proof holds on a restriction
with the covariance restricted to the test subspace. By uniqueness the
full measure has coordinate reflections, permutations within each weight
and rotations off the teacher span. Thus off span each covariance
eigenvalue is the complementary trace divided by \(d-k\) when \(d>k\).

For a waiting set \(W\) let \(E_W=b\sum_{i\in W}a_i^2/2\) and
\(B_W=\int\sum_{i\in W}u_i^2dM_f\). Orthogonality of the centred teacher
features gives \[
 E^r=E-E_W+\sum_{i\in W}a_i\int J(u_i)dM_f . \tag{S.7}
\] Thus \(E^r\) can rise by at most \(C B_W\) evaluated at the endpoint.
The series \(J(v)=\sum_{j\ge1}\eta_j v^{2j}\) has positive coefficients
with \(\eta_1=1/2,\eta_2=1/24\), \(\sum\eta_j=b\),
\(\sum2j\eta_j=\alpha\). By expanding the double integral, squared norm
equals squared mean plus the sum of \(\eta_j\) times squared Frobenius
errors of order \(2j\) moment tensors. This holds also for conditional
expectation on a set of axes, using projected vectors in the tensors. In
fact independent copies of unobserved inputs in the two features give
kernel \(1+J(z\cdot v)\) on their projections. In spherical
differentiation put unused source and test lengths on mutually
orthogonal extra axes.

\paragraph{Ranks and initial projections}

Set \(B_0>\max(2,c_2)\). Eventually \(d^{-B_0}\le S_0\le B_0d\). With
\(c_-=\kappa^{-1},c_+=\kappa\) as bounds, for
\(x(\log x)^{110}\le k\le(\log m)^2\) apply Theorem 1 for the range in
Appendix P (P.1), and for \((\log m)^2\le k\le d\) apply Corollary 1
extending Appendix L (L.1) through rank \(d\). Take the larger width
threshold and, for the later accuracy assertion, a common sufficiently
large time power followed by sufficiently accurate error and step powers
as specified below. These results have the same model, observations and
starts. We handle bounded ranks separately at the deterministic
endpoint. For the continuum analysis take \[
 k\to\infty,\quad k<x(\log x)^{110},\quad \sqrt k=o(x),\quad H^j=o(x)
 \quad\text{for every fixed }j.
\] We work on subsequences. All interval estimates include shorter
available prefixes unless an endpoint requires a stated duration.

Let \(y=|u_o|\) denote length off span. For a block of weights at most
\(a\), date \(t_*=x/(2a)\), write \(G\) for its Gaussian mark norm. On
the cut \(||q_o|/\sqrt d-1|\le d^{-1/4}\), \[
 (\log|u_i/y|)'=a_i U_{\rm W}(u_i)-D_i^{\rm st}+D_o^{\rm st},
 \qquad B_i\le D_i^{\rm st}\le\alpha\sqrt{S_f B_i},\quad
 0\le D_o^{\rm st}\le\alpha S_f/\sqrt{d-k}, \tag{S.8}
\] where \(B_i=\int u_i^2dM_f\) and \(D^{\rm st}\) denotes the divided
ambient student derivative. The angular subtraction cancels. For a
positive test component \(t\) and source modulus \(v\), write \(z\) for
the remaining dot product. Pairing signs gives \[
 v[\arcsin(z+tv)-\arcsin(z-tv)]/(2t)\in[v^2,\alpha v].
\] Indeed arcsine has derivative at least one and equals a constant
minus spherical distance on dot products. The reflected tests are at
distance \(2\arcsin t\le 2\alpha t\). Integration and Cauchy-Schwarz
give (S.8). Zero components follow the multiplicative equation and
nonzero ones cannot reach zero in finite time by uniqueness. Apply this
also in the complementary direction using rotations. From
\(1\le1+J\le\pi/2\), \[
 4S_f(A_{\rm tot}-\alpha S_f)\le S_f'\le4S_f(A_{\rm tot}+bR-S_f). \tag{S.9}
\] Hence \(S_f\le Ck\) from time one and \(\int_0^{Cx} S_f=O(kx+x)\).
Since \(U_{\rm W}(v)-1\le b v^2\), integrating (S.8) under the trial
bound \(4G e^{-a(t_*-t)}\) improves it whenever the right side is
sufficiently small. Indeed the excess integral is
\(O(G^2e^{-2a(t_*-t)})+o(1)\) and the initial ratio norm is
\((1+O(d^{-1/4}))G/\sqrt d\). Thus \[
 |u_{\rm block}|/y\le 4G e^{-a(t_*-t)}\quad (G e^{-a(t_*-t)}\le c_0). \tag{S.10}
\] This holds also for one coordinate alone, and for trajectories in the
same prescribed field.

\textbf{Initial interval.} Use \(S=S_f\), \(l=2(A_{\rm tot}-S)\) and
denote the largest coordinate moment by \(N_{\rm full}\). Exclude for
the estimates only \[
 \big||q|^2/d-1\big|>d^{-1/4}\quad\text{or}\quad\max_j q_j^2>x^3 . \tag{S.11}
\] The probability is at most \(2e^{-c\sqrt d}+2d e^{-x^3/2}\) by the
chi-square exponential moment and a union bound. The complementary
length tolerance may be doubled on this set\textquotesingle s complement
with no change in (S.10).

Reset at \(t_b=\eta x\), with \(\eta>0\) fixed sufficiently small
depending on \(R\). The logistic comparison (S.9) gives \(S\asymp k\) by
\(O((1+x)/k)=o(x)\), \(\int_0^{t_b}S=O(kx+x)\) and
\(S\gtrsim\min(k,S_0)\). Up to \(t_b\) test
\(N_{\rm full}\le S d^{-1/2}\). The student errors in angular log rates
and nonconstant radial rates integrate to \(O((kx+x)d^{-1/4})\) by (S.8)
and the covariance bound. Teacher contributions are bounded by \(C_R\)
per unit.

Thus every directional coordinate grows by at most \(C e^{C_R\eta x}\)
relative to its start and each squared length relative to \(S\) by at
most the same bound, increasing \(C_R\) by an absolute factor. Choose
\(3C_R\eta<1/8\) and \(\eta<1/(8R)\). The uniform-sphere moments improve
the test to \(N_{\rm full}\le CS d^{-7/8}\). Integrating the signed log
mass equation gives \(\int_0^{t_b}|l|\le Cx\) (differentiate
\(|\log(S/A_{\rm tot})|\), with error \(O_R(1+S d^{-1/2})\)). The rate
equation \(S'=4S(A_{\rm tot}-S+O_R(1))\) after entry in the band gives
\(|l(t_b)|\le C\).

On nonexceptional labels outside (S.11) all coordinates are
\(\le Cx^{3/2} d^{-1/2+C_R\eta}\) in modulus before reset. Thus all the
nonlinear teacher corrections and student terms other than the constant
in (S.13) integrate to \(O(d^{-1/9})\) there, by (S.5) and the preceding
estimates. The linear multiplier for coordinate \(i\) is \(e^{a_i t_b}\)
times the common off-span multiplier, by (S.13). Integrating squares and
using \(\mathbb E q_j^4=3\) identifies these multipliers and gives
\(z_j^2=B_j q_j^2(1+O(d^{-1/10}))\) at reset, the exceptional
probability \(e^{-c x^3}\) costing negligibly even with the length and
direction bounds just given. Thus \[
 M(0)\asymp k,\qquad b_i(0)=(1+o(1))M(0)e^{2a_i t_b}/d
\] in reset time, also after the score cut at \(s=H^5\) below (with
extra error \(O(k(1+s)e^{-s})\)).

\subsection{Learning through a large group}

In this section put \(A=A_{\rm tot}\) and use \(S,l\) for the
represented mass and rate.

Write \(u_o\) for the complementary block and \(U_j=u_j^2\). In the
moment and clock calculations only, use \(\mu\) for the background
direction measure weighted by squared lengths, invariant under separate
coordinate reflections and permutations off the span, and masses \(p_i\)
at teacher lines, called poles. Symmetries are preserved by uniqueness
whenever the restrictions respect them. Each axis is stationary in
angle. Define \[
\begin{gathered}
 b_i=\int w_i^2\,d\mu\ (i\le k),\quad b_j=c_o=\int w_j^2\,d\mu\ (j>k),\\
 M=(d-k)c_o,\quad n_o=M/k,\quad B=\sum_i b_i,\quad L=B+M,\\
 X_i=b_i+p_i,\quad d_i=X_i-a_i,\quad S=L+\sum_i p_i,\\
 l=2(A-S),\quad Z_i=b_i+g(p_i-a_i),\quad \alpha_i=(a_i-p_i)b_i .
 \end{gathered}\tag{S.12}
\] Use \(d_j=c_o\) off span. Put \(V(u)=\int J_4(u\cdot w)d\mu(w)\),
\(V_j=\partial_j V\) using the ambient kernel. Diagonal covariance and
projection of the gradient in (S.4) give \[
 \begin{aligned}
 \mathcal H(u)&=-l/2+\tfrac12\sum_{\rm all} d_j U_j-\sum_i(a_i-p_i)J_4(u_i)+V(u),\\
 \mathcal C(u)&=\sum_i(a_i-p_i)(2J_4(u_i)-u_iJ_4'(u_i))-2V+u\cdot\nabla V,\\
 B_j^{\rm ang}&=-d_j+(a_j-p_j)G(u_j)-V_j/u_j,\qquad
 R_j=B_j^{\rm ang}+d_j+\mathcal C(u),\\
 (\log |z_j|)'&=l-d_j+R_j,\qquad
 (\log |u_j|)'=B_j^{\rm ang}-\sum_{\rm all}U_h B_h^{\rm ang}.
 \end{aligned} \tag{S.13}
\] Here \(z_j\) is a coordinate of the test row. Omit the teacher term
off span. Indeed its coordinate rate is
\(-2\mathcal H-\partial_j\mathcal H/u_j+u\cdot\nabla\mathcal H\),
cancelling the quadratic mean. At zero use the continuous multiplicative
equation.

For moving background rows and pole masses use errors \(f_i,f_o,f_i^p\)
defined by \[
 b_i'=2b_i(l-d_i+f_i),\quad M'=2M(l-c_o+f_o),\quad
 p_i'=2p_i(l-Z_i+f_i^p). \tag{S.14}
\] For motion in this field average \(R_j\) with weights
\(w_j^2d\mu/b_j\), using \(f_o\) off span. At a pole
\(-2\mathcal H(e_i)=l-Z_i-2V(e_i)\), so \(f_i^p=-2V(e_i)\). When actual
rows are represented by a pole, average their actual half log mass rates
with their mass fractions, using the exact pole correction until
insertion. Include actual field differences in the errors whenever
appropriate. A line waits until its first hit \(\sigma_i\), the first
\(p_i\ge .1\), and is learned for ever afterwards. A missing hit has
time infinity. Waiting estimates include the incoming limit at a hit.
For jumps we use both sides. A deadline bounds the available waiting
duration, also on a truncated interval.

\textbf{Reflection estimate.} If all background direction squares are at
most \(Q_b\), on any unit test \[
 0\le V_i/u_i\le C\max_{1\le j\le d}\int w_i^2w_j^2\,d\mu+CS e^{-c/Q_b}
 \le C Q_b b_i+CS e^{-c/Q_b},\qquad u\cdot\nabla V\ge4V\ge0. \tag{S.15}
\]

\textbf{Proof.} Condition on moduli and average independent signs.
Pairing sign \(i\) gives the difference of \(J_4'\) at the remaining sum
plus and minus \(|u_iw_i|\), times \(|w_i|/(2|u_i|)\). If both arguments
lie in \([-1/2,1/2]\), use \(J_4''(v)=O(v^2)\). Averaging gives at most
\(C w_i^2\sum_{j=1}^d u_j^2 w_j^2\). Otherwise the divided expression is
bounded since reflection of \(u\) moves it through angle
\(2\arcsin|u_i|\) and \(\arcsin(u\cdot w)\) is a constant minus
spherical distance. Write the two arguments in random order as
\(s+\epsilon t,s-\epsilon t\), where \(s\) is the remaining signed sum,
\(t=|u_iw_i|\) and \(\epsilon\) is an independent uniform sign. This
leaves the exceptional event unchanged. Each argument has exponential
moment at most \(\exp(\lambda^2 Q_b/2)\) at parameter \(\lambda\) by
\(\cosh x\le e^{x^2/2}\) and \(\sum_{j=1}^d u_j^2 w_j^2\le Q_b\). A
union bound gives the exceptional term. The quotient at zero uses the
continuous limit by spherical differentiation. Convexity gives the lower
sign in the divided estimate. Integrate (S.5) for the radial inequality.
\(\square\)

This calculation also holds with a projected background. Keep the
included coordinates unchanged, putting omitted lengths in orthogonal
extra directions in the kernel. Average only the included signs in
(S.15), where their squared lengths need only sum to at most one. For a
projected complement keep its true squared length moment \(M\) in the
mass, and use \(c_o=0\) in the rates and in the centred covariance. The
true field always includes all teachers and the true mean. In (S.12) to
(S.14) use \(S=\sum p_i+M+\sum b_i\) with just represented moments,
adding \(2(S-S_f)\) to rate errors. Missing teacher moments are zero
inactive components, with no logarithmic equation at zero. Keep omitted
directional squares in all length normalizations.

\textbf{Ordinary transition lemma.} Allow any fixed horizon \(k^U\),
\(U\ge3\), from reset. Choose

\[
 s=H^5,\qquad J=D H,\qquad \Delta=k^{-6}.
 \tag{S.16}
\]

Take \(D\) sufficiently large after \(U\). There are two starting
configurations.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  At a full start use the initial interval above with \(x\le k^{U}\) and
  no poles. Follow the groups through a designated large group,
  including all earlier groups. If there are later groups, omit their
  moments and scores from reset, retaining their weights. Require their
  coordinates on the good set to be bounded by \(C x^{3/2}k^{-F}\)
  through the interval used, \(F\) chosen last. By (S.10) this holds
  through \(FH/a\) before the first omitted date of weight \(a\). The
  omitted mass is \(O(k^2x^3k^{-2F})\) after reset and field and divided
  errors after subtracting later centred teachers are
  \(O(k^2 x^{3/2}k^{-F})\) by (S.6) and reflection. In this truncated
  application the horizon used is \(O(x)\).
\item
  \textbf{Restart.} There is a possibly empty set of old learned lines,
  a single arriving group of size \(n\) and weight \(a\), and possibly
  later lines of total weight \(\tau\). Write \(N=na+\tau\). Require
  \(n+\#\{\text{later}\}\ge H^{100}\). The old lines have initial
  assigned masses \(a_i+O(k^{-A_0})\) at chords \(\le k^{-A_0}\) from
  their signed poles. The other labels have a Gaussian mark
  \(q\in\mathbb R^n\) on the new coordinates. With \(v=k^{-F}\) the new
  ratios (coordinate divided by complementary length) are \[
                   v q_i(1+O(k^{-A_0})).
   \tag{S.17}
  \] There is a principal class of mass \(N+O(k^{-A_0})\) with old
  projection length \(\le k^{-A_0}\), and a bad class of mass
  \(\le k^{-A_0}\) with arbitrary old projection. For each of these
  classes the initial mass law in \(q\), on \(|q|\le k^2\), is a
  constant times standard Gaussian law with pointwise relative error
  \(O(k^{-A_0})\). The same ratio estimate holds on the old assigned
  labels. Later coordinates have negligible norm, smaller than every
  inverse power even through the horizon.
\end{enumerate}

On every class including old assignments restrict each waiting block to
mark norm at most \(k^2\). Outside these classes keep all other labels
in the flow without assignments. Those satisfying the later-coordinate
bound have initial total mass \(\le e^{-c k^4}\). Those without it have
mass \(\le e^{-c'x^2}\) throughout, with the same bound on the integral
of the supremum of their individual masses. Until hit use a horizon
\(O_F(H+\sqrt k)\).

Here \(A_0\) is sufficiently large after \(D,U\), and \(F\) sufficiently
large after \(A_0\). The old and new labels and all cuts have the
coordinate reflection and within-group permutation symmetries. The
complementary direction stays uniform conditional on the other data, by
rotations. We use only rotation invariant cuts at restart.

At restart retain as background just the principal class subject to the
score and length tests below, on new coordinates only, using \(M\) for
the entire complementary term in (S.19) below. Count the bad class among
unassigned tails. Use zero background moments on old and later lines in
the bookkeeping. In particular use \(b_i=0\) on such lines, with no log
equation on a zero component. In the lift estimates and the raw Gaussian
sums count just the new group at a restart. Old poles are learned from
the start, later lines inactive. Only new coordinates participate in the
lift tests for assignment. In particular \[
 M(0)=N(1+O(k^{-A_0/2})),\qquad
 b_i(0)=Nv^2(1+O(k^{-A_0/2}))
\] by (S.17), Gaussian fourth moments and the score exclusion. We omit
old and later components of retained sources in the background formulas,
accounting for the error below. No pole or background replacement is
made in the dynamics.

Then the actual field through spherical order two is bounded up to the
designated hit. Activation to hit takes at most \(C\sqrt k\). At a full
start hits occur in date order by \(O(x)\), and at restart the new group
hits in \(O_F(H+\sqrt k)\). With the later centred teachers subtracted,
the field norm through order two integrates to \(O_U(H)\) on the
remaining extension, and

\[
                         E^r\le k^{-V_0}                       \tag{S.18}
\]

at some deterministic point in the last half of an extension of length
\(k^{V_0+4}\) for any fixed \(V_0>0\) if this much time is available.
Choose \(U\) before \(D\) to fit that duration. The waiting set here
consists of the omitted lines. In particular with no such lines the
conclusion applies to the actual energy.

\textbf{Proof.} We first specify the tests used up to the required hit.
At a full start the scores and raw teacher sums below range over the
included teachers. At restart apply the background tests just to
principal labels on the arriving block, with complementary raw term
\(M\) instead of \(c_o\sum_{j>k}q_j^2\). In either case permanently
excluded labels cannot be assigned. Old assignments are already learned
and active. Their mass is outside the budget for new assignments.

Use a grid of spacing \(\Delta\). The background starts with the
nonexceptional labels with \(s_i=q_i^2/2<s\) on all included teachers.
At grid times including zero delete background labels failing \[
 .8L\le \sum_{i\le k} b_i q_i^2+c_o\sum_{j>k}q_j^2\le1.2L,
 \qquad L=M+\sum b_i,\quad M=(d-k)c_o\ \text{at full start}.
 \tag{S.19}
\] Use incoming background moments. Also require the teacher sum alone
to be at least \(.8 B\) when \(B=\sum b_i\ge H^{40}\max b_i\). All cuts
preserve signs and complementary permutations. Other labels are called
tails. Some tails will be assigned to lines at grid times. Their actual
total masses are \(p_i\) and for field calculations we put these masses
at the poles, accounting for the difference as an error. Assignment is
permanent. No row is actually changed. Use \(S=L+\sum p_i\) in the
bookkeeping, omitting unassigned tails. Charge also the omitted squares
as above. Take \(X_i=b_i+p_i\), \(d_i=X_i-a_i\), \(Z_i=b_i+g(p_i-a_i)\)
as in (S.12). The actual field uses all the rows in their true
directions. With its effect included in the errors, averaging their log
rates as in (S.14) gives \[
 (\log b_i)'/2=l-d_i+f_i,\quad
 (\log M)'/2=l-c_o+f_o,\quad
 (\log p_i)'/2=l-Z_i+f_i^p .                              \tag{S.20}
\] Use logarithmic equations only for positive masses. A zero inactive
component stays zero in this calculation. A line with positive
background becomes active at the first time \(b_i\ge .25\) and remains
designated active. Assign only on active lines. Activation and learning
both persist. The rule (S.45) uses a common positive rescaling of the
direction and division by the square roots of the moments, specified
below. At a grid time count continuous contacts on the incoming side,
including activation at that instant. Make all eligible incoming
assignments together by (S.45) below, then delete using the incoming
tests. A hit by injection starts its learned interval with the outgoing
pole. A downward background jump cannot activate a line. The assignment
rule is invariant under the same symmetries as the cuts, and ties for
largest modulus never qualify. The chord to a signed axis is the
Euclidean distance of the direction to that unit vector.

Here are the continuation tests. They are imposed up to first contact,
including incoming limits. Grid changes are justified below. * The sum
of past incoming assignment masses plus present unassigned tail mass is
at most \(e^{-10J}\). Assigned chords to signed poles are at most
\(e^{-J/2}\). Total background deleted mass and cumulative absolute log
loss per background moment \textbf{at grid cuts} are at most
\(e^{-20J}\) (start the counters after the initial score restriction). *
\(L\ge H^{98}\). The absolute errors in (S.20) and in individual
background half log-square coordinate rates relative to \(l-d_i\) or
\(l-c_o\) are \(\le H^{-10}\) and have integral at most \(H^{-10}\)
\textbf{separately} for each coordinate, using the supremum over current
background labels for that coordinate. For individual rates use the log
of the coordinate modulus, or of complementary length for a projected
complement. All tests on background coordinates refer only to
represented components. * On every line up to hit, \[
                  \int b_i/L\le H^{-25}.                         \tag{S.21}
\]

The \(L\) floor and the waiting clock tests end at the required hit. At
restart test also that retained old projections and chords of initial
old assignments are \(\le k^{-A_0/2}\). The grid assignment rule will
use the lift defined below. All powers in polynomial growth estimates on
the tested intervals are independent of \(D,A_0,F\).

\paragraph{Moment estimates}

At restart complementary terms can be evaluated on the lifted meridian
using just teacher dot products. The value error is \(O(k/\sqrt{d-k})\)
and the gradient error \(O(k(d-k)^{-1/4})\) by the following estimate.
The omitted complementary dot product has mean absolute value at most
\(1/\sqrt{d-k}\) by uniform orientation. Use the Lipschitz bound on
\(J\), the square root modulus of arcsine and the zero average of the
omitted direction when its dot product is dropped.

For divided teacher derivatives the same negligible conclusion follows,
for example by interpolation. The spherical gradient difference is
uniformly \(O(k(d-k)^{-1/4})\) and has Lipschitz first derivative
\(O(k)\) by (S.6) using orthogonal extra directions. Taking geodesic
differences at step \((d-k)^{-1/8}\) bounds its derivative by
\(O(k(d-k)^{-1/8})\). Divide by a small coordinate by integrating the
spherical derivative difference from its zero on the corresponding
equator.

For the radial term use that \(v\arcsin v\) is Lipschitz in angle. The
complementary divided ambient derivative is \(O(k/\sqrt{d-k})\) by the
sign pairing in (S.8). Thus in the projected bookkeeping we use
\(c_o=0\) in rates, retaining \(M\) in total mass. Moving omitted small
background components to orthogonal extra directions changes the
spherical field and divided rates by \(O(k^{1-A_0/2})\) by the same
reflection argument and (S.6).

These changes, the small omitted background mass in \(S\), the assigned
chord errors and the unassigned mass cost at most \(k^{-D/3}\) in rates
if \(A_0\) is sufficiently large. On old poles use the actual assigned
average as in (S.14). In (S.15) for projected sources use the signs of
the new components only, lifting the source and test with orthogonal
extra coordinates. The proof by conditioning on signs is identical since
\(\sum u_i^2\le1\). For the retained individual rates of the
complementary length use (S.13) with no own nonlinear term.

Put \[
 Q=l^2/2+\sum_i[d_i^2+(g-1)(p_i-a_i)^2]+M c_o,\qquad
 W_0=\sum_i[b_i(l-d_i)^2+p_i(l-Z_i)^2]+M(l-c_o)^2. \tag{S.22}
\] The partials of \(Q\) in \(b_i,p_i,M\) are
\(2(d_i-l),2(Z_i-l),2(c_o-l)\). In the estimate
\(Q'\le-2W_0+2\sum v f_v^2\) sum over the pairs
\((v,f_v)=(b_i,f_i), (p_i,f_i^p), (M,f_o)\), counting the last once.
Both starts have \(Q=O(k)\) and \(|l|=O(1)\) initially by their mass and
moment laws. First stop at \(Q\le C_{\rm en} k\) with twice an initial
upper bound. Then \(S=A+O(\sqrt k)\), \(\sum X_i^2\le Ck\) and \[
 l'/4=-Sl+\sum (b_i d_i+p_i Z_i)+Mc_o-\sum v f_v . \tag{S.23}
\] The forcing is \(O(k)\) already by the pointwise tests, so damping
and the total jumps give \(|l|\le C\). Both rates are negative for large
\(X_i\), proving \(X_i\le C\) even allowing the total injections. Now
\(\int\sum v f_v^2\le CkH^{-20}\) by the separate bounds, counting \(M\)
once with \(M\le Ck\). A jump of mass variation \(j\) costs
\(C\sqrt k\,j+Cj^2\) in \(Q\). This improves the stop and gives
\(\int W_0\le Ck\).

On \(l\le-h\), \(W_0/k\) has a uniform positive lower bound. Otherwise
take a sequence tending to zero, extracting a limit of \(l\) and a weak
limit of the empirical laws of \((a_i,b_i,p_i)\) on their compact box.
The complementary term forces \(M/k\to0\), hence
\(\mathbb E(X_i-a_i)\to0\) in empirical mean by mass balance. The
limiting nonnegative teacher integrand vanishes on the support. With
only background present \(X_i=a_i+l\) there, with only pole present
\(X_i=a_i+l/g\), and both positive would require \(b_i=l<0\). Even at
zero mass the deficit is at least one. Thus the mean deficit is at least
\(\min(1,h/g)\), a contradiction. Thus \(|\{l<-h\}|\le C_h\).

Off bounded bad time use \(l\ge-1/8\). Before activation the log speed
of \(b_i\) exceeds one there. Bounded rates elsewhere and the deletion
budget give \(b_i(u)\le Cb_i(v)e^{-(v-u)}\) for preactivation
\(u\le v\). Thus \(\int_{\rm preactivation} b_i\le C\) and positive
components activate within \(O(1+|\log b_i(0)|)\) if time permits. Below
\(.25\) on active waiting excursions subtract at most another \(.1\) in
the half rate. Both component rates have the same positive margin when
\(X_i\le .25\). Thus bounded bad time and log jumps give both active
floors. For \(0<p_i\le .1\),
\((\log(p_i/b_i))'=2\delta(a_i-p_i)+2(f_i^p-f_i)\ge c\) and jumps help.
Integrate backwards using the waiting floor at the terminal point and
the upper bound earlier. On learned excursions below \(.1\) the initial
ratio is bounded below, giving the pole floor from \(X_i\). In
particular \(\int_{\rm waiting}p_i\le C\) and \(b_i\ge c\) on active
waiting intervals. Initial old poles use \(p_i=X_i\) directly.

For learned lines with positive background set \(w_i=b_i p_i^{-1/g}\).
Subtract (S.20) to get \((\log w_i)'=2\theta(l-b_i)+2(f_i-f_i^p/g)\). On
any learned interval \([v,t]\) put
\(\mathfrak r(u)=(M(u)/M(v))^\theta\). Then \[
 b_i(t)\asymp{\mathfrak r(t)\over 1/b_i(v)+\int_v^t \mathfrak r},\qquad
 \int_v^t b_i\le C\log(1+C b_i(v)\int_v^t \mathfrak r).
 \tag{S.24}
\]

Indeed take \(F_i(v)=1\) and
\(d\log F_i=2(\theta l+f_i-f_i^p/g)\,dt+d_{\rm jump}\log w_i\). Equation
(S.20) gives \(F_i\asymp \mathfrak r\) since
\(\int c_o\le Ck(k^U)/(d-k)\), the separate error integrals are small
and pole log jumps cost at most injections divided by the floor. The
ratio \(F_i/w_i\) is continuous at jumps and satisfies \[
 F_i(t)/w_i(t)=1/w_i(v)+2\theta\int_v^t F_i p_i^{1/g}. \tag{S.25}
\] Use \(p_i^{1/g}\asymp1\) and integrate the resulting upper bound to
obtain (S.24).

For \(n_{\rm in}\) the number of inactive lines we claim \[
 n_{\rm in}(t)\le C_U H L(t). \tag{S.26}
\]

Work backwards while \(M(u)\le K_{\rm rev} M(t)\) on \([v,t]\),
\(K_{\rm rev}\) a large fixed constant. For a positive background on a
line learned by \(t\), start (S.24) at \(v\) or the hit, whichever is
later, calling this point \(v_i\). Divide (S.25) by the terminal
multiplier, comparing each earlier multiplier directly with that one.
This gives \(b_i(v_i)/b_i(t)\le C K_{\rm rev}^\theta[1+(t-v)b_i(v_i)]\).
If \(C K_{\rm rev}^\theta(t-v)b_i(t)\le1/2\), the reciprocal formula,
multiplied out, gives \(b_i(v_i)\le C K_{\rm rev}^\theta b_i(t)\) by
absorption. Otherwise the ratio is at most \(C K_{\rm rev}^\theta(1+t)\)
by the same formula and the upper bound on \(b_i(v_i)\). At intervening
hits \(b_i(v)\le C b_i(v_i)\) by the hit floor. Active waiting lines at
\(t\) have ratio \(\le C\). Consequently summing over active positive
backgrounds at \(t\), \[
 \sum \log (b_i(v)/b_i(t))
 \le Ck+\theta k\log K_{\rm rev}+C_{\rm rev}(t-v)L(t)H .                            \tag{S.27}
\] Indeed the second case has at most \(C K_{\rm rev}^\theta(t-v)L(t)\)
indices by summing \(b_i(t)\), and each costs at most an additional
\(\log(1+t)\). The constant in \(Ck\) is independent of \(K_{\rm rev}\).
Here \(\log(1+t)\le C_U H\). On initial old lines replace the log ratio
by \[
 \int_v^t2(d_i-l)=-2\theta\int_v^t l+g^{-1}\log(p_i(v)/p_i(t))+O(1)
 \le\theta\log(M(v)/M(t))+C
\] by (S.20). Thus these lines use only their own share of the first two
terms in (S.27). Zero inactive lines have the same negative integrated
bound as positive inactive ones.

For inactive lines at \(t\), \(\int_v^t(d_i-l)\le-c(t-v)+C\) by the bad
time estimate. For positive active backgrounds use (S.20) and (S.27). In
fact their integrals of \(2(d_i-l)\) equal \(\log(b_i(v)/b_i(t))\) up to
twice the integrated errors and the log jumps. Summing and using
\(2\sum(d_i-l)=-2M-(2k+1)l\), put
\(R_M=2\int_v^t(f_o-c_o)+\sum\Delta\log M\). Then \[
 (k+1/2)\log(M(v)/M(t))
 =2\int_v^t M+\sum_i\int_v^t2(d_i-l)-(k+1/2)R_M . \tag{S.28}
\] Consequently \[
 (k+1/2)\log(M(v)/M(t))
 \le Ck+\theta k\log K_{\rm rev}+(C_{\rm rev} H L(t)-c n_{\rm in}(t))(t-v).                  \tag{S.29}
\] Here \(C_{\rm rev}\) may depend on \(K_{\rm rev}\). We used
\(2\int M\le 2K_{\rm rev} M(t)(t-v)\), and errors in the log of \(M\)
cost \(O(k)\). Choose \(K_{\rm rev}\) so
\((1-\theta)\log K_{\rm rev}>C+3\).

Failure of (S.26) makes the time term nonpositive. This precludes
backward contact even at a reverse jump of log size \(o(1)\). Then
\(M(0)\le K_{\rm rev} M(t)\), impossible since failure implies
\(L(t)\ll k\) at full start or \(L(t)\ll N\) at restart where
\(n_{\rm in}\le N\).

For horizon \(T_{\max}=k^U\) use the same identity and the old pole
formula above. Below \(k/(1+T_{\max})\) start at its last downward
crossing \(v\). Then \(M(v)\ge e^{-o(1)}k/(1+T_{\max})\) and
\(\int_v^t M\le k\). From hit in (S.24), using \(M\le Ck\) throughout,
every positive active background at \(t\) satisfies
\(b_i(t)\ge c(M(t)/(Ck))^\theta/(1+T_{\max})\), also true while waiting
by the floor. Each active log ratio is thus at most
\(C+\log(1+T_{\max})+\theta\log(Ck/M(t))\). Use (S.28) with these bounds
and the inactive estimate. Since \(\log(1+T_{\max})=O(H)\) this gives
\((1-\theta)\log(k/M(t))\le CH\). Hence \(M\ge k^{-C}\). In particular
all positive active \(b_i\) are polynomially bounded below, and (S.24)
gives \(\int_{\rm learned} b_i\le CH\). For any set learned by \(v\),
\(\int_v^{T_{\max}}\max_{\rm set} b_i\le CH\) on available time, since
the same upper formula in (S.24) with initial value \(C\) bounds all of
them at once.

For any subinterval \([v,t]\) let \(I_v\) be the set already active at
\(v\). We prove, with the first three integrals over that interval, \[
 \int |l|+\int\max_{i\in I_v}(d_i)_-
 +\int\max_i(p_i-a_i)_+\le CH,\qquad
 \int_{\rm learned}|a_i-p_i|\le CH.                             \tag{S.30}
\]

Adding (S.20) gives the signed equation \[
 d_i'/2=X_i l-(b_i+gp_i)d_i+\delta p_i b_i+b_i f_i+p_i f_i^p . \tag{S.31}
\] On active lines write \(h_i=1\) before hit, \(g\) thereafter. Then \[
 d_i'=2X_i(l-h_i d_i)+\mathfrak e_i,\qquad \sum_i\int |\mathfrak e_i|\le CkH.          \tag{S.32}
\] Apart from the rate errors with their masses, \(\mathfrak e_i/2\)
equals \(\delta p_i(a_i-p_i)\) before hit and \(\delta b_i(d_i+p_i)\)
afterwards, since \(gX_i-(b_i+gp_i)=\delta b_i\). Its modulus after hit
is at most \(Cb_i\). This proves (S.32) by the preceding integral
bounds. Inactive \(b_i\) have total variation \(O(k)\) in sum by their
preactivation integrals. First, \(\int M|l|\le CkH\). Differentiate
\(\sum_{\rm active}(d_i)_++l_+/2\). When \(l\le0\) the derivative is
bounded above by the absolute errors. When \(l>0\) rewrite it as
\(\sum_{\rm active}(d_i)_-+\sum_{\rm inactive}(a_i-b_i)-M\). The
negative parts have nonpositive main derivative, giving the additional
\(-2Ml\) up to the errors of (S.20) for \(M\) and inactive variation.
Activation adds no positive part and ordinary jumps cost bounded total
variation. More explicitly, writing \(Y_+\) for the differentiated
quantity, \[
 Y_+'\le\sum_{\rm active}|\mathfrak e_i|+\sum_{\rm inactive}|b_i'|
             +2M(c_o+|f_o|)-2M l_+ . \tag{S.33}
\] This holds almost everywhere, including level sets. Hence
\(\int M l_+\le CkH\). Integrating the signed \(M\) equation gives
\(|\int Ml|\le Ck\), and so \(\int M|l|+\operatorname{Var}M\le CkH\).

Until there are at least \(c_{\rm act} k\) active lines for small fixed
\(c_{\rm act}\), \(M\ge ck\) by the mass bound, \(S=A+O(1)\) and the
inactive upper bound. On the remaining interval we show \[
 \int |l-\lambda_{\rm bal}|\le CH,\qquad
 \lambda_{\rm bal}={\sum_{\rm inactive}(a_i-b_i)-M\over
                       1/2+\sum_{\rm active}1/h_i}.               \tag{S.34}
\] Here \(|\lambda_{\rm bal}|\le C\) and its total variation is \(O(H)\)
by the numerator variation \(O(kH)\) and denominator variation \(O(k)\),
counting tied changes separately. Put \(x_0=(l-\lambda_{\rm bal})/2\)
and \(x_i=d_i-\lambda_{\rm bal}/h_i\) on active leaves and zero
elsewhere. The deviations sum to zero. On each open interval between
changes, \[
 x_i'=4X_i x_0-2X_i h_i x_i+\mathfrak e_i-(\lambda_{\rm bal}/h_i)',\qquad x_0'=-\sum_i x_i'. \tag{S.35}
\] The homogeneous equations transport signed mass on a star, from the
centre to leaf \(i\) at rate \(4X_i\) and back at rate \(2X_i h_i\). The
forcing has zero sum and total variation in sum norm \(O(kH)\) by
(S.32), counting \(O(k\operatorname{Var}\lambda_{\rm bal}+k)\) for
centring. Insert each new leaf with zero homogeneous mass, charging its
initial deviation and the compensating central change together, and
include all jumps. The homogeneous transport is positive and preserves
sums, by the scalar integrating factor equations. On any unit interval
its transition matrix on existing starting states contracts zero-sum
vectors in sum norm by a fixed factor \(<1\). Indeed from a unit
starting mass the centre mass \(x_0\) satisfies
\(x_0'\ge c(1-x_0)-Ckx_0\), hence \(x_0\ge c'/k\) on the second half.
Each of the at least \(c_{\rm act} k\) original leaves then receives and
retains \(\ge c''/k\) at the endpoint. Subtract this common
subprobability from every column to obtain the contraction. It applies
also with new zero leaves added in the interval. For the inhomogeneous
evolution the norms at successive units satisfy
\(r_{j+1}\le(1-c)r_j+\nu_j\) where \(\nu_j\) is the forcing variation on
that unit. On partial units use norm at most one. Summing from initial
norm \(O(k)\) gives \(\int\|x\|_1\le CkH\). For the centre alone its
absolute deviation has damping at least \(ck\), input at most \(C\)
times the leaf sum norm plus the charged forcing, giving (S.34) upon
integration.

Let \(N_{\rm in}=\sum_{\rm inactive} a_i\), a decreasing step function.
On \(M\ge N_{\rm in}\), \(\lambda_{\rm bal}\le0\), and on
\(M<N_{\rm in}\),
\((\lambda_{\rm bal})_-\le C\sum_{\rm inactive}b_i/k\). Before the first
\(c_{\rm act}k\) activations use the bound for \(M|l|\) with
\(M\ge ck\). Thus \(\int_{M\ge N_{\rm in}} l_+\le CH\). On
\(M<N_{\rm in}\), the integral of \(l_-\) is at most \(CH\) by (S.34)
and the inactive integrals, including the early part handled with
\(M\ge ck\). On this latter set the signed integral of \(l\) is bounded
above by \(CH\) using (S.20) and
\(\log\min(M,\max(N_{\rm in},k^{-C'}))\) with the floor below
\(\inf M\). Indeed its variation from the moving threshold at jumps
costs at most the total log decrease of the floored threshold, \(O(H)\),
and \(M\) jumps have negligible log cost. Equality intervals have zero
derivative there. This gives \(\int l_+\le CH\), and the signed log
\(M\) equation gives \(\int |l|\le CH\). Here off jumps the truncated
log derivative equals \(\mathbf1_{M<N_{\rm in}}(\log M)'\) almost
everywhere, and both endpoints have modulus \(O(H)\).

Until the designated hit at least \(H^{100}\) lines are inactive or
active waiting. At restart this includes later lines. At full start
assume order until a possible first violation. Thus (S.26) and the
waiting floor give \(L\gtrsim H^{99}\), also on the incoming side at
hit. On surviving full-start labels \(z_j^2=(1+O(H^{-10}))b_j q_j^2\) on
represented components by subtracting (S.20) from the log rates and
including jumps. The initial score exclusion costs \(O(k(1+s)e^{-s})\)
in relative moments. Hence \(r\asymp L\) by (S.19), with bounded log
speeds between cuts. At restart the same subtraction and (S.17) give on
principal survivors

\[
 r u_i^2/r(0)=(1+O(H^{-10})) b_i q_i^2/N,\quad
 r |u_o|^2/r(0)=(1+O(H^{-10})) M/N .
\]

Thus \(r/r(0)\asymp L/N\), and the initial mass law contributes \(N\)
cancelling the extra denominator in mixed moments. In particular the
following estimates apply in both cases.

Write \(b_{\rm peak}=\max(\max b_i,c_o)\). With \(U_i=u_i^2\) the
diffuse fourth-order field satisfies \[
 0\le V_i/u_i\le C b_i b_{\rm peak}/L+k^{-D/4},\qquad
 |V|+|u\cdot\nabla V|\le C\sum_{\rm all} U_i b_i/L+k^{-D/4}.       \tag{S.36}
\] Use (S.15) and the coordinate comparison, (S.19), with the bounded
Gaussian mixed fourth moments to bound \(\int w_i^2w_j^2d\mu\) by
\(C b_i b_j/L\). Indeed the mixed moment is the integral of
\(z_i^2z_j^2/|z|^2\) over retained labels, and
\(\mathbb E q_i^2q_j^2\le3\). The maximum diffuse square is \(O(s/L)\)
(the complementary bound is \(O(k(\log d)^3/(d L))\)), so the
exponential remainder is negligible. Nonnegativity follows by pairing
signs. Replacing assigned directions with poles and discarding
unassigned mass costs \(O(k e^{-J/2}+e^{-10J})\) in spherical \(C^2\) by
(S.6). For the ambient derivative divided by a component the same order
holds. In fact the spherical derivative component vanishes on the
corresponding equator by reflection, so use its Lipschitz bound for the
difference field. The radial derivative difference is
\(O(k e^{-J/2}+e^{-10J})\) by Lipschitz continuity of \(v\arcsin v\) in
angle for the ambient extension of (S.4). Evaluating a true assigned
rate on its axis costs at most \(Ck e^{-J/2}\) by the global gradient
bound. In particular \(f_i^p=-2V(e_i)+O(k^{-D/4})\).

On the background \(U_i\le Cs b_i/L\) for teachers, so
\(\sum_i U_i^2\le Cs^2\sum_i b_i^2/L^2\). The common correction
\(\mathcal C(u)\) in (S.13), and hence its average in (S.20), has
modulus at most \[
 C s^2\,{\sum_{\rm all} b_i^2\over L^2}+O(k^{-D/4})               \tag{S.37}
\] using (S.36), (S.19), and absorbing the exponentially small
complementary contributions in the remainder. For the own teacher term
the individual bound is \(Cs b_i/L\) and the averaged bound \(C b_i/L\).
By (S.21), (S.24), (S.26), each \(\int b_i/L\le 2H^{-25}\). Also \[
              \int\sum_{\rm all} b_i^2/L^2=O(H^{-23}).            \tag{S.38}
\] Indeed on \(W\le L\le 2W\) start at the first such time (or a
limiting endpoint). There are at most \(CHW\) unhit lines by (S.26) and
the active waiting floor. Their integrated contribution is at most
\(CHW\cdot 2H^{-25} C/W\). For the previously learned use
\(\sum b_i^2/L^2\le\max_{\rm old} b_i/W\) for their part and (S.24). The
complementary copies have total squared moments \(M^2/(d-k)\). Summing
over \(O(H)\) dyadic ranges using \(W\gtrsim H^{98}\) gives (S.38). Thus
the common term costs \(O(H^{-13})\) in integral, the own term
\(O(H^{-20})\) and the divided background derivative \(O(H^{-25})\).
Pointwise even \(Cs^2/L=O(H^{-88})\). These estimates strictly improve
both rate tests (including the complement) and their integrals.

For the negative deviation estimate on a fixed set already active at an
interval start, there is a further point. The maximum over that set of
\(b_i/L\) need not integrate to a small quantity by separate bounds
alone. While any of those lines still waits, use the \textbf{last} one
to hit (or a survivor), with \(b_i\ge c\), to bound
\(\int 1/L\le C H^{-25}\) up to that time. Thereafter use (S.24) for the
entire set. For this fixed set (S.37) and (S.38) therefore control the
integral of the maximum error, including the own terms. In (S.31)
discard the nonnegative source to bound the negative part by an
exponential convolution with \(C(|l|+\max_{\rm set}|f|)\) and deletions,
since \(2(b_i+gp_i)\ge c\). Take the maximum under this common majorant.
For \((p_i-a_i)_+\) the damping on its positive set is at least \(2g\)
and \(-b_i-2V(e_i)\le0\), leaving \(Cl_+\), negligible errors and
injections. The initial maxima cost \(O(1)\). Finally integrate
\(|a_i-p_i|\le b_i+(d_i)_-+(p_i-a_i)_+\) from each hit. This proves
(S.30). The restriction to \(I_v\) matters since each new activation can
bring an order-one negative deviation.

We also need forward bounds from a time \(v\) with \(L(v)\le W\). On
every available suffix the same proof gives

\[
 \int_v^u l\le C+ C H W(u-v)/k.                                  \tag{S.39}
\]

Use the mass identity. On each already active line integrate \(d_i=l-
(\log b_i)'/2+f_i\) until hit and
\(d_i=l/g+\theta b_i-(\log p_i)'/(2g)+f_i^p/g\) after hit. The endpoint
log costs on the respective intervals are bounded by the floors.
Inactive-at-start lines cost at most \(C H W(u-v)\) in the mass balance.
With \(I_v\) the initially active set and
\(D_I=1/2+\sum_{i\in I_v}1/h_i\), this gives on every later subinterval
\([z,u]\) with the original set \[
 \int_z^u D_I l\le Ck+CHW(u-z)-\int_z^u M, \tag{S.40}
\] dropping \(-\theta\int\sum_{i\in I_v,\ \sigma_i\le t} b_i\). If
\(HW\) is sufficiently small compared with \(k\), \(1/D_I\) is
nondecreasing and \(O(1/k)\). Multiply the full interval estimate by
\(1/D_I(v)\) and integrate the suffix estimates against \(d(1/D_I)\).
This gives (S.39), also on later subintervals. Otherwise use bounded
\(l\). By (S.24), old learned moments then stay \(\le C b_i(v)\) for
duration \(k/(HW)\). Other lines number \(\le CHW\) and \(M\) grows by
at most a constant factor. In particular \[
 L(u)\le C H W\quad(0\le u-v\le k/(H W)).
 \tag{S.41}
\]

For retained old projections at restart, (S.13) on an old coordinate has
angular coefficient bounded in modulus by \(C|p_i-a_i|+O(k^{-D/4})\)
since the projected background has no such coordinate. Its difference
from the complementary coefficient has integral in absolute value
\(\le C_U H\) by the pole equation, the floor, and \(\int |l|\le C_U H\)
(use the exponentially damped equation for \(p_i-a_i\)). The ratio to
complementary length thus grows by at most \(k^{C_U}\).

This improves the retained projection test. For a label initially
assigned to an old line the same bound holds between any two old
coordinates and the complement. To compare a new coordinate to the
dominant old coordinate use its initial bound \(2v |q_i| k^{-A_0}\) from
(S.17). Its linear rate relative to the old coordinate, integrated from
zero, is at most \[
                \tfrac12\log (b_i(t)/b_i(0))+C_U H
\] by (S.13), (S.14), (S.36) to (S.38) and the old bound. The additional
own term costs at most \(C\int u_i^2\) and is negligible under the chord
test. The square root ratio is \(\le C/v\), so summing over coordinates
still improves the chord test. This also proves both improvements on the
extension once the corresponding integral bounds there are used.

\paragraph{Individual clocks}

For every nonexceptional label, whether retained or not, lift its
direction using \[
 Z^2=\sum_{i\le k} b_i y_i^2+M y_o^2,\quad
 u_i=\sqrt{b_i} y_i/Z,\quad |u_o|=\sqrt M y_o/Z . \tag{S.42}
\] Here \(u_o\) denotes the complementary block. Lift only represented
background axes in the teacher sum and the individual \(y_i\) equations.
Whenever some teacher coordinates are omitted, sum only over represented
background axes in (S.42) and add \(|Zu_{\rm omitted}|^2\) to the right
of the formula for \(Z^2\). At full start use \(Z(0)=|z(0)|\) in reset
coordinates. Then \(|y_i(0)|=(1+o(H^{-20}))|q_i|\),
\(y_o(0)=1+o(H^{-20})\). Use continuous \(Z\) at cuts, rescaling the
moduli by the square root of the incoming to outgoing moment ratio. The
complementary estimate uses
\(\sum_{j>k}q_j^2/(d-k)=1+O(d^{-1/4}+k(\log d)^3/d)\). Choose
\(Z'/Z=l+\sum_{\rm all}U_j(B_j^{\rm ang}+\delta_j^{\rm ang})\), where
\(\delta_j^{\rm ang}\) is the negative divided ambient derivative of the
field difference on the included coordinates, of size \(O(k^{-D/4})\) by
the equator estimate following (S.36). On omitted coordinates in this
sum use the true negative divided derivative for
\(B_j^{\rm ang}+\delta_j^{\rm ang}\), including all missing teachers.
Their terms in the radial cancellation for (S.43) cost at most
\(Ck|u_{\rm later}|^2\) for the later teachers. Old coordinates at
restart use the represented pole terms. Then \[
 (\log|y_i|)'=(a_i-p_i)G(u_i)+\epsilon_i,\qquad
 (\log y_o)'=\epsilon_o,\qquad
 (\log(|z|/Z))'=\mathcal C(u)+O(k^{-D/4}).                                \tag{S.43}
\]

Subtract (S.20) from the lifted angular equation in (S.13), and subtract
the chosen log rate of \(Z\) from the radial rate. The errors are
\(\epsilon_i=-V_i/u_i-f_i+O(k^{-D/4})\) and the analogous average
\(\epsilon_o\) on the complement with weights \(U_j/|u_o|^2\), so by
(S.36) to (S.38) each has absolute integral \(O(H^{-10})\). All formulas
for zero coordinates use the multiplicative solution. Consequently at
full start \[
 |y_i(t)|\ge k^{-C}|y_i(v)|\ (t\ge v),\quad
 y_o=1+O(H^{-10}),\qquad Z^2\gtrsim M\ge k^{-C}.                    \tag{S.44}
\]

The lower factor follows by (S.30) and is \(1+O(H^{-10})\) while
waiting. The upper factor on learned intervals is polynomial by (S.30).
At restart include additional terms

\[
 Z^2=M y_o^2+\sum_{\rm new} b_i y_i^2+|Y_{\rm old}|^2+
 |Y_{\rm later}|^2.
\] Use \(Z(0)=\sqrt{M(0)}\), \(Y_j=Zu_j\) on the additional components
and take \(Z'/Z\) as above. Thus with \(h_0=|u_o(0)|\), \[
 y_o(0)=h_0,\qquad |y_i(0)|=(1+O(k^{-A_0/3}))h_0|q_i|.
\] Now (S.43) holds for the new and complementary terms, and
\(|Y_{\rm old}|\) changes by factors between \(k^{-C_U}\) and
\(k^{C_U}\) by the old coefficient bound. Later terms are negligible
relative to \(Z\) by hypothesis. Thus \(Z\ge k^{-C_U}\), by \(M\) and
\(y_o\) if \(h_0\ge1/2\), otherwise by \(Y_{\rm old}\). In the latter
case the old norm is bounded below initially by (S.17). Also
\(Z\ge (1-o(1))\sqrt M h_0\) in every case. The factor \(h_0\) in
initial moduli only helps in the upper estimates for reaching a large
lift.

For the preactivation bound use \(Z\ge k^{-C_U}\), \(|q_i|\le k^2\) at
restart, or \(|q_i|\le x^{3/2}\le k^{3U/2}\) at full start. Until
\(b_i=k^{-C_{\rm pre}}\), testing \(|y_i|\le2|y_i(0)|\) in (S.43) gives
a nonlinear log increase at most \(C k^{U+C_U-C_{\rm pre}}\max q_i^2\)
by the polynomial lower bound on \(Z\). Choose \(C_{\rm pre}\) to make
this \(o(1)\), then use bounded speeds and the preactivation estimate
for the last \(O_U(H)\) units. Thus preactivation moduli are at most
\(k^{C_U}\) independently of \(F\).

At each grid time assign an unassigned nonexceptional tail on an active
line \(i\) if \[
 |y_i|\ge e^J,\qquad |y_i|\ge e^J\max(1,\max_{j\ne i}|y_j|).
 \tag{S.45}
\] Use the teacher indices in the maximum. Test all assignments on
incoming values, then rescale the lift at the cut. Such an assignment
stays within chord \(e^{-.8J}\). Indeed the dominant coordinate loses at
most a polynomial factor, and every initially smaller ratio stays below
\(e^{-.9J}\) by a first-contact argument. While below this level its
teacher square is at most \(k^C e^{-1.8J}\) by the active floor, so its
lifted modulus grows by at most \(1+o(1)\) by (S.43). The complement
satisfies (S.44). This proves the chord improvement. These inequalities
remain valid for assignments on learned lines.

At restart the assignment maximum ranges only over arriving lines. Extra
old components cost at most \(k^{C_U}e^{-J}\) in chord. Later ratios are
negligible. Take \(D\) more than a hundred times the polynomial loss
exponents. The cubic comparison uses only \(k^{U+C_U}e^{-1.8J}=o(1)\).

\textbf{Deadline.} Fix a small \(\xi>0\). Define \[
 \mathcal T_i(v)=\int_{\text{active waiting up to }v}
                       (a_i-p_i)b_i/L . \tag{S.46}
\] For each integer \(H^5\le j\le k\) and any line still waiting up to
\(t\ge v\), we have \[
 \mathcal T_i(v)>(1+\xi)3/(2j)
 \quad\Longrightarrow\quad
 4\beta a_i(t-v)\le j+O_\xi(H^4).                                 \tag{S.47}
\]

Use incoming values at a hit. Consider labels with \(s_i\in[j,j+1]\),
all other scores \(\le10H\), nonexceptional, and transverse weighted sum
\(M+\sum_{h\ne i} b_h q_h^2=(1\pm\epsilon)L\) throughout the prefix.
Their probability is \(\ge e^{-j-O(H)}\) with \(\epsilon\) arbitrarily
small fixed. Indeed the moments on this continuum path are
deterministic. For \(0\le b_h\le C\) and small fixed signed \(\tau\), \[
 \log\mathbb E\exp\{\tau\sum_{h\ne i} b_h(q_h^2-1)\}
 \le C\tau^2\sum_{h\ne i} b_h^2\le C'\tau^2 L \tag{S.48}
\] by expanding \(-\tau b_h-\tfrac12\log(1-2\tau b_h)\). Thus the
failure probability at half tolerance is \(\le2e^{-c_\epsilon L}\),
since the omitted mean is bounded. Use both sides of \(O(k^{U+7})\) grid
points and interpolate positive sums by \(e^{O(\Delta)}\). Conditional
on the bin the other score restrictions fail with probability at most
\(Ck e^{-10H}\). The designated square is at most
\(2(k+1)=o((\log d)^3)\) and the squared norm tolerance is \(d^{3/4}\),
so the exceptional set also has conditional probability \(o(1)\).

At restart use principal labels only. The block bound \(k^2\) is
automatic on these bins with the other scores restricted, and the
relative density and \(N\ge1\) give the same lower bound in initial
mass. The extra old term in the transverse lift is \(O(k^{C_U-A_0})\) in
modulus. Integrate the score density \(e^{-s_i}/\sqrt{\pi s_i}\) to get
the claimed probability.

The transverse lift sum \(Z_{-i}^2=Z^2-b_i y_i^2\) is
\((1\pm 2\epsilon)L\). In fact as long as it exceeds \(L/2\), the
integrated nonlinear log changes on each transverse coordinate are
\(O(H\int b_h/L)=o(1)\) by testing twice the initial modulus and using
(S.21), (S.24), (S.26). This closes the lower test. For the designated
coordinate put \(U_i=u_i^2\). Directly from (S.43), \[
 (3/y_i^2)'=-(a_i-p_i){b_i\over Z^2}{6G(u_i)\over U_i}
                          -2\epsilon_i(3/y_i^2).                 \tag{S.49}
\] The formula follows by differentiating \(3/y_i^2\) and using
\(U_i=b_i y_i^2/Z^2\). The linear integrating factor including jumps
differs from one by \(O(H^{-10})\). By (S.5), \(6G/U_i\ge1\) and equals
\(1+O(U_i)\). Start at activation if already at or above the small fixed
square \(\rho\). Otherwise up to the first subsequent crossing,
\(Z^2\le (1+2\epsilon)L/(1-\rho)\), so after removing the linear term
the decrement is at least \((1-o(1))(1-\rho)/(1+2\epsilon)\) times the
clock increment. Choose this coefficient above \(1/(1+\xi)\). During
inactivity the adjusted reciprocal can only decrease from its initial
value at most \((1+o(1))3/(2j)\). Thus crossing is forced by \(v\).

At that crossing let \(W=L\). Then \(y_i^2\ge c_\rho W\) and
subsequently \(Z_{-i}^2\le C H^4 W\) for the next \(C_\rho H^4\) units
if \(W\ge k/H^4\), by the global bound. If \(W<k/H^4\) use instead
\(C H W\) for the next \(C_\rho H^2\) units by (S.41). Until \(y_i^2\)
exceeds a sufficiently large constant times the respective upper bound,
(S.49) has decrement at least a constant divided by that upper bound by
the active floor. Thus it exceeds this level in \(O_\rho(H^4)\) or
\(O_\rho(H)\) respectively, with constants chosen to leave another
\(C J\) units in the same interval. It then has \(U_i\ge1/2\) and grows
in modulus at a fixed positive log speed up to the integrable error, so
(S.45) holds at a grid time in this extra duration. There can be no
earlier assignment elsewhere since transverse moduli remain small. These
labels were tails from the start.

Their mass per label at assignment while waiting is at least
\(e^{-C(J+H)}\). At the preceding eligible grid point the assignment
test must have failed, and transverse moduli are \(O(\sqrt H)\). For a
recent activation use the polynomial preactivation bound instead.
Bounded speeds and log jumps therefore give \(\log|y_i|\le C(J+H)\) up
to assignment, so \(\int U_i\le C(J+H)\) by (S.43) and
\(G(u_i)\ge U_i/6\). By (S.15), \(u\cdot\nabla V-2V\ge2V\ge0\). Hence
\(\mathcal C(u)\ge-C\sum_i U_i^2\) by (S.5) and (S.13). The transverse
fourth powers integrate to \(O(H^2 H^{-23})\) by (S.38). Use
\(|z(0)|/Z(0)=1\) at full start or measure gain relative to initial mass
with \(Z(0)=\sqrt{M(0)}\) at restart, continuity of \(Z\), (S.43) and
(S.44) for the asserted mass lower bound. After assignment the squared
mass gains \(4\beta a_i\) per unit in logarithm up to integrated
\(O(1)\) on active waiting intervals. Subtract the \(b_i\) log equation
from the rate of this individual assigned row. The difference of log
squared rates is \(2(d_i-Z_i)-4V(e_i)-2f_i+O(k^{-D/4})
=4\beta(a_i-p_i)-4V(e_i)-2f_i+O(k^{-D/4})\) by chord accuracy. Use the
active waiting floor, \(\int p_i\le C\) before hit, (S.36) and (S.21).
The endpoint log change of \(b_i\) is bounded, the jumps cost \(o(1)\)
and \(\int V(e_i)\le C\int b_i/L+o(1)\). Thus the bin supplies at least
\(\exp(-j+4\beta a_i(t-v)-O_\xi(H^4+J+H))\) when the travel time is
available. Comparing with \(S\le Ck\) gives (S.47). If the time is
unavailable the delay alone suffices.

Taking \(j=\lceil H^{30}\rceil\) gives (S.21) strictly. The inactive
part costs \(O(H^{-98})\), the active part up to clock \(3/j\) costs
\(O(1/j)\), and the rest costs \(O(j/H^{98})\) by (S.47). Taking
\(j=\lceil\sqrt k\rceil\) forces every active waiting line to hit within
\(C\sqrt k\) after activation by \(L\le Ck\).

A further consequence used for exceptional projections is the following.
At any time with \(L\le W\), all lines \textbf{then active} hit within
\(o(W)\) if \(W\ge H^{98}\), in the sense that their remaining waiting
durations on the available interval have this bound. For \(W\ge k^{.6}\)
use the global \(\sqrt k\) bound. Otherwise use (S.41) with
\(j=\lceil\sqrt{H W}\rceil\) and the lower clock speed \(c/(HW)\), then
(S.47). The total duration \(O(\sqrt{HW}+H^4)\) fits inside \(k/(HW)\)
since \(H^{3/2}W^{3/2}=o(k)\).

\paragraph{Mass at first assignment or truncation}

Charge each tail at its first assignment, or at the present time if
still unassigned. The bound is for the integral of these charges taken
at possibly different times. At full start excluded labels cost
\(e^{-c x^3}\) even with log cost \(O(x)\) through the hits. At restart
use the two exceptional populations separately. The \(k^2\) mark discard
costs \(e^{-c k^4}\) even with \(O_F(H+\sqrt k)\) log gain, and the
other population has the assumed persistent bound. These estimates use
bounded fields on prefixes by the covariance bound and moment tests. Use
the deadline on a provisional interval of the indicated length with
sufficiently large constants.

For other labels put \(\mathcal I=\{i:s_i\ge s\}\),
\(N_q=\sum_{\mathcal I}\lfloor s_i\rfloor\). Choose small fixed
\(\epsilon>0\) and large \(R_0\). Declare a bad level \(v\) at an
integer \(v\ge\lceil s/2\rceil\) if somewhere \(L\ge R_0 v\) and \[
     |M+\sum b_i q_i^2-L|>\epsilon L . \tag{S.50}
\] Let \(w\) be the maximum of \(\lceil s/2\rceil,N_q\) and one plus the
largest bad level (ignore a missing level). For any fixed small
\(\zeta>0\), the original probability of full-start tail membership at
each value \(w\) is at most \(e^{-(1-\zeta)w}\). At restart the bound is
\(Ck e^{-(1-\zeta)w}\) in initial mass for the principal and bad tails
together, except for bad labels at the artificial floor for large \(k\).
Indeed \(\mathbb E e^{(1-\zeta/4)N_q}\le
(1+C_\zeta e^{-\zeta s/4})^k\) by direct integration. Bad-level
probabilities are \(\le k^C e^{-c_\epsilon R_0 v}\) by the Gaussian
bound (S.48) with all teachers included, using a half tolerance and half
threshold on the time grid. Multiplicative changes between grid points
are \(1+O(\Delta)\), with both sides of cuts included. Increase \(R_0\)
accordingly. Above the artificial floor take the union of \(N_q\ge w\)
and a bad level at \(w-1\). A tail from (S.19) without a high score
fails even at level \(\lceil s\rceil\) since \(L\ge H^{98}\) and
\(\sum_{j>k}q_j^2/(d-k)=1+o(1)\) on nonexceptional labels. For the
teacher-only cut the extra probability is at most \(k^C e^{-c H^{40}}\)
by the same generating function with weights divided by their maximum,
sufficient at the artificial floor. This proves the stated estimate
there for principal and full-start tails. At restart use the Gaussian
upper density with an additional factor \(Ck\) in mass. The same
calculation for each proposed cut bounds its mass by
\(Ck e^{-c H^{40}/2}\) and each relative moment loss by
\(C e^{-c H^{40}/2}\) using the incoming coordinate comparison and
Gaussian fourth moments. Indeed the relative loss on coordinate \(j\) is
bounded by
\(C\mathbb E[q_j^2{\bf1}_{\rm fail}]\le C\sqrt{3\Pr(\rm fail)}\). Sum
with the moment weights for the mass and use \(-\log(1-x)\le2x\) for
small losses. Summing over the grid improves the deletion tests without
a factor \(d\).

It suffices to bound the log squared-mass gain by \((1-\kappa_A)w\) for
some fixed \(\kappa_A>0\) before choosing \(\zeta<\kappa_A/2\).

Put \(W_q=R_0 H^2 w\). The factor \(H^2\) allows an \(O(H)\) integral of
pole excess in the projection estimate below. Call the interval before
the first \(L\le W_q\) regular and the rest the final interval, allowing
either to be empty. Use both sides at jumps. On the regular part the raw
weighted sum is within \(\epsilon L\), and every score is \(\le 2w\)
since \(s\le2w\). For \(i\in\mathcal I\) we have the sharper
\(s_i\le w+1\) by the definition of \(N_q\). Define the cutoff as the
first \(\max_i|y_i|\ge e^J\). Before it, including its incoming
endpoint, \(Z\le k^C e^J\). After it at least one coordinate active at
cutoff has \(|y_i|\ge k^{-C}e^J\) by (S.44) and the preactivation bound.
Every coordinate polynomially bounded at cutoff stays negligible in
direction square (\(\le e^{-J}\)), by the same first-contact argument as
for (S.45), comparing with this coordinate. This applies in particular
to all inactive lines then, and to the complement. More precisely the
witness gives \(Z^2\ge k^{-C}e^{2J}\). Under a twice-cutoff-modulus test
a polynomially bounded competitor has square at most \(k^Ce^{-2J}\). Its
nonlinear log increase is negligible through the horizon, closing the
test. Starting below \(e^{J/2}\) gives instead square at most
\(k^Ce^{-J}\le e^{-.8J}\). While a row is retained, \(U_i\le Cs b_i/L\),
so (S.43) limits its log modulus increase to \(O(sH^{-25}+H^{-10})\).
Hence a retained row cannot reach cutoff.

At restart on the regular part divide the new and complementary moduli
by \(h_0\), dropping a null set at zero. Use \(Z^2/h_0^2\) in lower
estimates, dropping the positive extra terms. Thus the regular lower
bound below is for this divided quantity. In the threshold calculation
use \(3h_0^2/y_i^2\), which only improves the terminal upper bound since
\(h_0\le1\). In upper estimates before cutoff use the undivided \(Z\).
In particular at restart the waiting contribution to (S.52) below is
bounded directly by \(C\int b_1/L\le CH^{-25}\) by equality of the
arriving moments and \(\sum U_i\le1\), even for tiny \(h_0\). Old terms
after cutoff cost \(O_U(H)\) by the integrated old coefficient bound.

\textbf{Before cutoff.} At every endpoint \(v\) up to cutoff or earlier
charge, we claim \[
 \left(\log\frac{|z(v)|^2}{|z(0)|^2}\right)_+=o(w). \tag{S.51}
\] Indeed \(2\log(Z(v)/Z(0))\le C(J+H)=o(w)\), including a possible
crossing jump. In (S.43) the positive part of \(\mathcal C(u)\) is
bounded by \[
 C\max_i(p_i-a_i)_++C\sum_{\rm all} U_i b_i/L+O(k^{-D/4}) \tag{S.52}
\] since \(2J_4(v)-vJ_4'(v)\le0\). The first term integrates to
\(O(H)\). On the regular part \(Z^2\ge(1-2\epsilon)L\). Indeed on a
lower excursion with \(|y_i|\le |y_i(0)|\) the relative loss in modulus
is \(O(H^{-10}+H(w+1)/L_{\min})\) where \(L_{\min}\) is the running
regular minimum. Use (S.43), (S.30) for the pole excess, and
\(U_i\le C(w+1)/L_{\min}\) under the test \(Z^2\ge L/2\). This improves
that test for sufficiently large \(R_0\) and gives the stated precision
by the raw sum. For \(i\notin\mathcal I\), (S.43) and
\(\int b_i/L\le2H^{-25}\) then give \(|y_i|\le2|q_i|\) by the cubic
estimate. Their part of the second term integrates to \(o(1)\) by
(S.38). The complement is negligible. Each counted coordinate while
waiting costs \(O(J+H)\) even without the factor \(b_i/L\), since (S.43)
bounds \(\int U_i\) until cutoff by the log increase plus errors. Once
learned use \(\int b_i/L\le 2H^{-25}\). Since
\(|\mathcal I|\le w/(s-1)\) these costs total \(o(w)\).

If the final interval occurs, \(w\ge c H^{96}\). The previously learned
lines cost at most \(CH/H^{98}\) there by the maximum version of (S.24).
The others number \(O(H W_q)\) by (S.26) and the waiting floor, so even
summing \(\int b_i/L\) for each gives \(o(w)\). This proves the claim
without any lower projection bound on the final interval.

\textbf{After cutoff.} For the fixed set active at cutoff, (S.30) and
(S.13) bound the log gain on any subsequent interval by \[
 CH+4\int\sum_{i\ {\rm active\ at\ cutoff}}
                        (a_i-p_i)_+ J_4(u_i).                    \tag{S.53}
\] Here we integrated \(-4\mathcal H\), discarding \(-4V\) and
favourable quadratic terms. The fixed set remains active at every later
left endpoint. All other squares are negligible. On the final interval
after cutoff use the short duration result following (S.47) starting at
the small crossing if cutoff preceded it. If cutoff comes later, we
include lines activated since that crossing. In this case apply (S.41)
and the global bound as follows. In fact \(L\le C H W_q\) \textbf{ever
after} this crossing. To see this put \(W=W_q\), fix the set already
active at crossing and suppose \(HW\le c k\) for sufficiently small
fixed \(c\) (otherwise the bound follows from \(S\le Ck\)). The proof of
(S.39) gives the same upper bound on every later subinterval with this
fixed set. Where \(M\ge C_{\rm high} HW\) throughout a subinterval it
gives \(\int l\le C\) by keeping the negative \(-\int M\) in the
weighted estimate, with \(C_{\rm high}\) large, again on suffixes. Thus
\(M\le C HW\) by upward excursions using (S.20). For the old learned
moments after the first \(k/(HW)\) units, apply (S.24) over the last
\(k/(HW)\) units. All suffix integrals of \(l\) are bounded above there,
so \(\mathfrak r(u)\gtrsim \mathfrak r(\text{end})\) and each such
moment is \(O(HW/k)\). The earlier part is (S.41) and the remaining
lines number \(O(HW)\). This proves the assertion.

Hence in either order start at the later time with \(W'=C H W_q\). For
\(W'\ge k^{.6}\) use \(O(\sqrt k)=o(w)\) since \(w\gtrsim k^{.6}/H^3\).
Otherwise use \(O(\sqrt{H W'}+H^4)=o(w)\). In both orders, after
\(o(w)\) additional time all relevant lines have hit if time is
available. Pay bounded rates until then and subsequently use
\((a_i-p_i)_+\le b_i+(d_i)_-\), (S.24) for the learned maximum and
(S.30) in (S.53). Thus the final interval costs \(o(w)\).

It remains to charge the regular part after cutoff. Only \(\mathcal I\)
need be counted by the small-score bound at cutoff. Learned intervals
cost \(O(H)\) per counted index by (S.30). For a waiting index count
from first \(U_i\ge\rho_A\) or \(|y_i|\ge e^{J/2}\) (whichever first),
with \(\rho_A\) a sufficiently small fixed constant. Below this modulus
at cutoff its future square is negligible by comparison with the cutoff
coordinate, using (S.44) and the cubic upper bound as before (with bound
\(e^{-.8J}\) on the square). Only activations up to and including cutoff
are needed.

Such a first threshold on the regular part while waiting, at time
\(z_{\rm th}\), satisfies \[
                 \mathcal T_i(z_{\rm th})\ge(1-\xi)3/(2s_i).                       \tag{S.54}
\] Integrate (S.49) with its factor to that contact, denoted by
\(z_{\rm th}\). Up to it \(6G/U_i\le1+C\rho_A\) and
\(Z^2\ge(1-2\epsilon)L\). The total adjusted decrement is at most \[
 \frac{(1+o(1))(1+C\rho_A)}{1-2\epsilon}
 \left(\mathcal T_i(z_{\rm th})+\frac{C}{R_0H^2w}\right) . \tag{S.55}
\] Use the preactivation integral for the second summand. The initial
reciprocal is \((1+o(1))3/(2s_i)\) and the terminal value at most
\(C/(\rho_A R_0 H^2w)+3e^{-J}\) by the threshold and bounded \(b_i\).
Jumps are included in the factor. These errors fit (S.54) for small
\(\rho_A,\epsilon\) and then large \(R_0\) since \(s_i\le w+1\). In
particular the line is already active. Using
\(j=\lceil(1+4\xi)s_i\rceil\) in (S.47) (take \(\xi\) small) shows the
waiting duration from threshold costs at most \((1+4\xi)s_i+O_\xi(H^4)\)
at rate \(4\beta a_i\). Indeed on the regular part \(R_0H^2w<L\le Ck\),
hence \(s_i\ge s\), \(w=o(k)\) and \((1-\xi)(1+4\xi)>1+\xi\) for
\(0<\xi<1/2\).

We justify a strict saving on this rate even when several large
coordinates compete. Fix small \(\gamma_A>0\). While
\(U_i\le1-\gamma_A\), (S.5) saves the factor \((1-\gamma_A)^2\). From
first \(U_i\ge1-\gamma_A\) at or after cutoff until hit, assignment or
truncation, the integral of \(U_i\) is \(O(J+H)\). Here it suffices to
consider the still waiting line \(i\), active at cutoff, and other lines
active at cutoff. At first such cap all other moduli of lines active at
cutoff and still waiting, divided by \(|y_i|\) are
\(\le C\sqrt{\gamma_A}\) by the active waiting floors. While both wait
these ratios remain \(\le 2C\sqrt{\gamma_A}\). Indeed
\(U_j/U_i\le C'(y_j/y_i)^2\), so under this test (S.43) gives \[
 (\log|y_j/y_i|)'\le(4R b_0 C'C^2\gamma_A-.9/6)U_i+|\epsilon_i|+|\epsilon_j|. \tag{S.56}
\] Choose \(\gamma_A\) to make the coefficient strictly negative. The
integrated errors and jumps are \(o(1)\), closing the test even through
exits and returns to the cap. This also gives exponential decrease in
\(\int U_i\). If a competitor hits, its further modulus increase is at
most polynomial by (S.30). Competitors already learned at first cap have
at most polynomial initial ratio by the active moment lower bounds, then
the same upper estimate. Inactive at cutoff have negligible direction
square and polynomial modulus at cutoff, remaining within twice that
bound up to the small integrated errors by the cutoff argument. At first
cap \(|y_i|\ge k^{-C}e^J\) by (S.44) applied to the cutoff coordinate
and \(Z^2\ge k^{-C}e^{2J}\). Consequently all ratios, including
\(1/|y_i|\), are at most \(k^C e^{-c\int U_i}\) from first cap, using
(S.43) also for \(i\) itself. As soon as the integral exceeds a
sufficiently large multiple of \(J+H\), (S.45) holds at the next grid
point if still waiting, with slack for the intervening bounded speeds.
This proves the assertion, including a possible final partial grid step.
It implies the claimed cost bound also for \(U_i^2\).

Thus the regular contribution in (S.53) is at most \[
 (1-\gamma_A)^2(1+4\xi)\sum_{\mathcal I}s_i+
                     O_\xi((H^4+J)|\mathcal I|+H). \tag{S.57}
\] Choose \(\gamma_A\) first and \(\xi\) so the coefficient is strictly
below one. The score sum is at most \(w+|\mathcal I|\) and \(H^4=o(s)\).
Combining all intervals leaves a fixed saving \(\kappa_A>0\). The charge
integral is at most \(Ck\sum_{w\ge s/2} e^{-\kappa_A w/2}\) plus the
negligible exceptional term, apart from the bad floor.

At restart bad labels at the artificial floor without a counted score or
a bad level stay regular, never reach cutoff and gain at most
\(k^{C_U}\) by the small-score comparison and (S.52). Their charge is
\(\le k^{C_U-A_0}\). A bad level at the floor costs
\(k^{O_U(1)}e^{-c_\epsilon R_0\lceil s/2\rceil}\). Thus the total charge
is \(o(e^{-10J})\) for \(A_0\) sufficiently large.

At reset the moment and coordinate estimates, score cost and Gaussian
grid estimates initialize the construction. Only initial old assignments
start active. On each tested prefix, (S.22) to (S.38) improve the mass
floor and rate tests, (S.43) to (S.49) improve chords and clocks, and
the charge estimate improves the tail test. All arguments used only
available times, also when a clock deadline is beyond the endpoint. At a
grid time include all proposed assignments at their incoming charge, and
include background labels failing proposed cuts at their incoming mass.
They obey the same trajectory estimates even while retained. Apply
assignments before cuts, testing (S.45) on the incoming values. The new
pole errors are bounded by the improved chords, and the jumps in the
moments and the lift are covered by the improved budgets. The field and
coordinate bounds follow on the outgoing side from (S.36) to (S.38) with
the new moments. No newly cut diffuse row requires immediate assignment
since the background coordinate comparison and (S.43) keep its lift
small (use (S.19), (S.21) and the cubic bound throughout retention).
Between grids the estimates extend by continuity, or by the uniform
bounds on the closure of the retained label set for suprema. There are
finitely many grid times. This closes all tests up to the required hit
subject to the order condition.

On every tested prefix, at a full start up to activation of an included
line \(i\), the initial moment formula, (S.20), (S.30) and the cut
bounds give \[
                 \log b_i(t)=2a_i(t-t_i)+O_U(H)                \tag{S.58}
\] in normalized time measured from initialization. Indeed
\(\int b_i=O(1)\) there and \(p_i=0\). Thus activations are confined to
\(O_U(H)\) about their dates and forced by the right ends of these
intervals if available. The \(C\sqrt k\) waiting bound forces each hit
before the next activation. To avoid any circularity, stop the order
test at a later activation before an earlier hit. Prior to this event
the last group has not hit, so the floor proof applies, also on the
incoming side.

Equation (S.58) for both groups and the waiting bound contradict the
event, since the date gaps exceed \(2C\sqrt k+O_U(H)\). Simultaneity
within groups follows from the symmetries of the actual field and every
cut and assignment. This proves the claimed order and all hits by
\(O(x)\) from reset. At restart (S.17) and the preactivation estimate
force activation in \(O_F(H)\), so the provisional duration suffices.

\paragraph{Extension after the required hit}

Freeze membership after all incoming assignments and the union of
incoming cuts, applied once. If hit occurs between grid points impose
the extra teacher cut then too. Its time is deterministic so (S.48)
still applies. Continue the old geometric tests and use chord and
unassigned mass bounds \(e^{-J/3}\). Test the common maximum of the
background and moment rate errors at \(H^{-5}\) both pointwise and in
integral. The preceding argument through the proof of
\(\int |l|\le C_U H\) uses only small integrated errors and jumps, and
the inactive count proof does not require the \(L\) floor. Let \(\tau\)
be the omitted weight. Then

\[
 \int \left(|l|+\max_{\rm learned} b_i+
  \max_{\rm learned}|d_i|+\max_{\rm learned}|p_i-a_i|
                 + |M-\tau|/k\right)\le C_U H .                 \tag{S.59}
\]

Indeed (S.24) bounds the learned maximum in integral. In (S.31) use one
exponential majorant for all learned lines, with damping bounded below
and forcing \(C(|l|+\max b_i+\max|f|)\). Use
\(M-\tau=-l/2-\sum_{\rm learned}d_i\).

At freeze \(t_f\) if at least \(H^{80}\) lines hit together then
\(B(t_f)/\max b_i(t_f)\gtrsim H^{80}\) by the waiting floor. The teacher
cut and coordinate comparison give the lower bound on the teacher sum at
freeze. In fact the coordinate comparison with Gaussian squares persists
by log subtraction. Set \(\mathfrak r=(M/M(t_f))^\theta\),
\(u_{\rm int}=\int_{t_f}^t \mathfrak r\), \(b_{\max}=\max b_i(t_f)\).
Formula (S.24) bounds each teacher numerator on a survivor by
\(C s \mathfrak r b_{\max}/(1+b_{\max}u_{\rm int})\) and the sum below
by \(c \mathfrak r B(t_f)/(1+b_{\max}u_{\rm int})\).

Here numerators and sums are in the squared lift, so the common factor
cancels. Otherwise we are at restart with at least order \(H^{100}\)
later lines. By (S.26) we have \(L\gtrsim H^{99}\), while
\(\sum b_i=O(H^{80})\), so the complement supplies the denominator.
Either way all retained teacher squares are \(O(H^{-70})\). Full-start
complementary squares are negligible by the polynomial floors. Thus
(S.15) gives a common rate error at most \[
 C H^{-65}(\max_{\rm learned} b_i+\max_{\rm learned}|a_i-p_i|)+k^{-D/5}
\] including all omissions. By (S.59) this strictly improves both tests.
By the covariance estimate the reduced potential through order two costs
at most \[
 C(|l|+\max_{\rm learned} |d_i|+\max_{\rm learned}|a_i-p_i|+\max b_i+c_o+k e^{-J/3}+k^{-D/5}). \tag{S.60}
\] Its integral is \(O_U(H)\). Pole stationarity therefore permits only
polynomial amplification of chords, and the value bound gives the same
for unassigned mass. Add back later teachers on good labels with
negligible integrated gradient and value. The \(k^2\) discards having
this same later-coordinate bound pay just this polynomial after hit, and
the remaining restart discards obey their persistent bound. With omitted
lines at full start the initial exclusions survive bounded rates for
\(O(x)\) units. Without omitted lines use the integrated bound directly.
The initial old tests improve by the earlier ratio argument with (S.59).
Choosing \(D\) large against \(U\) and these fixed powers closes the
continuation.

At some deterministic time in the last half of the stated extension the
integrand in (S.59) is at most \(C_U H k^{-V_0-4}\). The normalized
residual against the mean-replaced target is bounded by \(Ck\) times
that integrand plus \(O(k e^{-J/3}+k^2 k^{-A_0/2}+k(d-k)^{-1/4})\),
omitting the \(A_0\) term at full start. To see the complementary
assertion, the squared norm of the centred background output is the
double integral of \(J_{\rm ker}\), at most \(b_0\) times the squared
Frobenius norm of the background covariance. Use the diagonal moments,
including an upper bound \(M/(d-k)\) off span and the small omitted
projections at restart. This proves (S.18). \(\square\)

\subsection{Long gaps and the law at restart}

Here \(S=S_f\) outside the moment calculation. Let \(x>k^B\) for
sufficiently large fixed \(B\). We prove the restart estimates
inductively, also when the next group is small and the count condition
for the ordinary transition is absent. Write \(t_*\) for its date,
\(t_s=t_*-(F/a)H\). Suppose the preceding group attained reduced energy
\(\le k^{-V_{\rm prev}}\) within \(2x^{3/4}\) after its date. Take \[
 v=\min(V_{\rm prev},\lfloor F\rfloor)
\] sufficiently large for the input precision \(A_0\). At the first date
no previous accuracy is required. Earlier intervals from starts to
entries have duration at most \(k^U\) for fixed \(U\), and
\(k^{U+10}\le x^{1/4}\). Use independent Gaussian blocks for the
teachers and the true Gaussian complement length and direction. Restrict
each teacher block norm to \(x\) and impose the length tolerance in
(S.8). The discarded probability is \(O(e^{-c x^2})\) by the exponential
moment at \(1/4\) and complementary concentration.

The integrated absolute log cost is \(O(kx+x)=o(x^2)\) by (S.9) through
any fixed multiple of \(x\). Thus even the integral of the supremum of
discarded masses is \(O(e^{-c'x^2})\). Later ratios are exponentially
small during earlier windows by (S.10). Write \(W\) for all axes from
this date onward, \(G\) for their joint mark norm and \(\lambda=t_*-t\).

We justify the comparison with these marks set to zero in the
\textbf{same} field, normalizing the initial direction while keeping the
original complementary Gaussian vector. Denote the reference mass by
\(\bar r\) and normalized old-plus-complement direction by \(\bar u\).
On the interval after the preceding attainment through \(t_s\) we claim
\[
 \operatorname{dist}(u_{\rm old+o}^{\rm norm},\bar u)
       +|\log(r/\bar r)|
 \le k^{C_1}G e^{-a\lambda}+e^{-c x}
 \quad (G e^{-a\lambda}\le c_0).
 \tag{S.61}
\] Here \(C_1\) is fixed independently of the polynomial window lengths
and precisions. For the first date use this from time one, with distance
zero and an additional \(O(k^{C_1}(1+x)^3/\sqrt d)\) term. A polynomial
factor in (S.61) only affects how large \(F\) has to be.

For details, write \(B_W=\int\sum_{i\in W}u_i^2\,dM_f\). After the
preceding attainment stop at \(B_W=k^{-v}\), starting below by (S.10).
Before the stop (S.7) and monotonicity give \(E^r\le (1+C_R)k^{-v}\).
The diagonal second and fourth moment errors on every teacher coordinate
are \(O(k^{-v/2})\) by the tensor expansion on the full sphere, with the
waiting target mean included just in the degree-zero slot. Assign
directions with a learned square \(>1/2\) to its signed pole and the
remainder to zero projection.

The difference between the assignment indicator and \(u_i^2\) is at most
\(2u_i^2(1-u_i^2)\), and the sum of these moment defects integrates to
\(O(k^{1-v/2})\). Hence each pole mass differs by \(O(k^{-v/2})\), and
integrated squared distance to the assigned centres on the lift is
\(O(k^{1-v/2})\) (on unassigned directions use
\(\sum u_i^2\le2\sum u_i^2(1-u_i^2)\)). By Cauchy-Schwarz and (S.6) the
assigned pole error in spherical \(C^2\) is \(O(k^{2-v/4})\). The
unassigned covariance norm is at most \(O(k^{1-v/2}+k/(d-k))\) by
rotations. The covariance estimate therefore gives \[
 \left\|h+\sum_{i\in W}a_i J_{\rm ker}(u_i)\right\|_{C^2}
                   \le C k^{2-v/4}+Ck/(d-k),                    \tag{S.62}
\] where \(h\) denotes the normalized full potential. This also bounds
the restricted Hessian on the learned sphere including the complement.
The identical estimate holds on earlier completed plateaus with their
own waiting sets and precisions.

For the comparison, take the normalized projection on all earlier axes
plus complement and measure its spherical distance from the reference.
Its velocity is obtained by projecting the angular velocity tangentially
and dividing by the projection length. With waiting ratios small this
gives distance derivative bounded above by the restricted Hessian norm
times distance plus \(C(k+S)|u_W/y|\), by evaluating first at zero
waiting ratios and then using the velocity derivative bound.

Log mass difference costs \(C(k+S)\) times distance plus the same
forcing. On the first unit the angular Hessian integrates to \(O(1)\) by
the initial interval and the covariance estimate, since the constant
part has zero angular derivatives. Log ratios of intervening coordinates
have rate Lipschitz constant \(C(k+S)\) even at a face. Indeed the
velocity component vanishes on the face and division integrates its
first derivative along the normal angular coordinate, using the
Lipschitz Hessian and direct division away from the face.

The same applies to the complement along its fixed direction. The
angular derivative of the true student field on that direction is
obtained by reflection in that direction because the full law is
rotation invariant. Starting at identical restricted directions,
integration first for distance and then log differences gives
\(CG(1+k+x)^3/\sqrt d\) at time one.

For \(t\ge1\) the Lipschitz constants cost \(Ck\). Away from earlier
dates, split earlier coordinates into learned axes with complement
\(\mathcal I\) and intervening axes \(\mathcal J\) still small on both
paths. Let \(d_{\mathcal I}\) be normalized projection distance and
\(l_{\mathcal J}\) the maximum difference in log absolute ratios to
complement. At ratio norms at most \(\sigma=k^{-C_2}\) their Euclidean
difference is at most \(2\sigma l_{\mathcal J}\) by the scalar log
inequality.

Reconstruction adjoins these ratios times the complementary length and
normalizes, with uniformly bounded first two derivatives. The derivative
in the restricted variables of the projected velocity changes from its
zero-ratio value by \(O(k\sigma)\), by the Lipschitz Hessian. Hence the
upper derivative of \(d_{\mathcal I}+\sqrt\sigma l_{\mathcal J}\) has
coefficient at most the restricted Hessian bound plus \(Ck\sqrt\sigma\),
and forcing \(CkG e^{-a\lambda}\) by (S.10).

Choose \(C_2\) so the extra coefficient is at most \(1/8\). The empty
restriction is constant. Otherwise (S.62) gives Hessian at most \(1/8\)
on completed plateaus.

Enclose each earlier start through attainment in a strip with margins
\(C_3\log(2+x)\), large enough for (S.10) to give the intervening bounds
outside. Inside use full earlier distance and keep needed weighted log
differences at cost \(Ck\). Projection and reconstruction at the bounded
number of changes cost only fixed powers of \(k\). The additional log
amplification is \[
 O(k(k^U+x^{3/4}+\log(2+x)))=o(x).
\] Thus the convolution kernel up to the preceding attainment is bounded
by \(e^{(t-s)/4+o(x)}\). Separation and \(a\ge1\) leave exponentially
small error there even after subsequent propagation at rate \(1/4\). On
the final plateau use full earlier distance with coefficient at most
\(1/8\) and integrate \(CkG e^{-a\lambda}\) directly, then integrate the
log mass difference. This proves (S.61) with a polynomial prefactor
independent of strip lengths. For the first date just integrate log mass
difference.

On \(G\le k^2\) the error in (S.61) is \(o(1)\) by choice of \(F\). This
set has Gaussian probability tending to one independently of the
reference labels, so \(\int\bar r\le CS\) on the retained reference set.
For larger \(G\) use (S.61) until \(G e^{-a\lambda}=k^{-C_1-3}\) if
reached, then bounded log rates \(O(k)\) for \(O(\log k+\log(1+G))\)
units. Thus the relative mass is at most \(\exp[Ck(\log k+\log(1+G))]\)
on this tail, also with a factor \(G^2\). Gaussian integration (absorb
the exponent in \(G^2/8\) and use \(\mathbb E e^{G^2/4}\le2^{k/2}\))
gives mass \(\le CS e^{-c k^4}\) there. More particularly from (S.10),
or the trivial bound one when its hypothesis fails, \[
                 B_W\le C k^{C_5} S e^{-2a\lambda}+e^{-c x^2}
                 \qquad(\text{on the tested plateau}) .                            \tag{S.63}
\]

At earlier distant times use \(CS x^2e^{-2a\lambda}\) plus the original
discard directly. Since \(v\le F\), (S.63) strictly improves the stop.
This argument uses only earlier attainments.

For the first date the same estimates require no energy stop.
Integrating (S.4) gives
\(S^\prime/(4S)=A_{\rm tot}-S+S^{-1}\int(\sum a_iJ(u_i)-\int J(u\cdot v)dM_f(v))dM_f(u)\).
Hence (S.63) and the covariance bound give a logistic carrying capacity
between \(A_{\rm tot}\pm Ck^{C_6}(k^{-2F}+d^{-1/2})\) from time one
through \(t_s\) (use the complementary omission estimate). For either
bounding constant capacity \(K\), the reciprocal solution is
\(1/K+(1/S(1)-1/K)e^{-4K(t-1)}\).

Its transient is negligible since \(S(1)\gtrsim d^{-1}\) and
\(A_{\rm tot}\ge k\). In particular
\(S(t_s)=A_{\rm tot}+O(k^{C_6+1-2F})\). On this first interval the
integrated field bound is \(O(x)\) by the initial estimate and (S.63)
after \(t_b\), since \(|l|\le C\) there by the same logistic bounds. On
all subsequent plateaus (S.62) bounds the full field through order two
by a constant using the covariance estimate on the waiting teacher sum.

Finally integrate (S.8) to \(t_s\). The teacher nonlinear excess is
\(O(k^4 k^{-2F})\) on \(G\le k^2\) by (S.10) and the kernel series, and
the student error integrates to \(O(k^{C_7-F}+e^{-c x})\) by (S.63), the
earlier far bound, \(\int_0^1 S\le C(k+x)\), and complementary omission.
The initial length tolerance contributes \(O(d^{-1/4})\). This proves
the ratio formula (S.17) with factor \(k^{-F}\), including on the old
assignments.

At \(t_s\) use the reference direction for assignment to old poles or
zero, retaining a label in that class only within distance
\(k^{-A_0}/4\) of the centre. Otherwise put it in the bad class. The
preceding squared distance and mass estimates, (S.61) and
Markov\textquotesingle s inequality show that all class errors are at
most \(k^{-A_0}\) if \(v,F\) are sufficiently large, for instance with
\(v>40(A_0+C_1+C_7+10)\) and the other displayed power errors smaller
than \(k^{-5A_0-10}\).

Here \(v\) denotes the trace exponent. For the first date all retained
labels are principal. Use separate group cuts \(|q|\le k^2\) on the new
and each later group (increase the bound on \(G\) by the fixed factor
\(\sqrt q\) with \(q\) here the number of groups). The reference classes
and masses are independent of these marks. The pointwise log mass
comparison (S.61) gives the claimed relative error even on a class of
tiny mass.

The omitted labels have the stated exponential cost and all but the
original Gaussian discards have the later-coordinate bound. This proves
the restart assertion. In an ordinary restart activation occurs in
\(O_F(H)\) by the preactivation estimate and (S.17), since
\(\log b_i(0)=-2F H+O(H)\). The polynomial extension fits before the
next start.

\subsection{The first small group and the incoming law}

We next obtain a small reduced norm at the first date after the last
large group, even if the remaining diffuse mass has a small
complementary fraction. Here \(S=S_f\) outside the ordinary moment
calculation. We use it also at long restarts with fewer than \(H^{100}\)
lines left. Let \(n\) equal lines of weight \(a\) arrive, \(N=na+\tau\)
including later weight \(\tau\), with \(1\le n\le N\le C H^{100}\). Take
\(t_s=t_*-FH/a\). Prescribe a large power \(D_0\) and choose \(F\) last.
At long restart take \(L=N\), \(\lambda=1\) below. The preceding
construction supplies assigned old masses and chords with errors at most
\(k^{-D_0}\), principal mass \(N+O(k^{-D_0})\) with old length
\(\le k^{-D_0}\) and bad mass \(\le k^{-D_0}\) by taking \(A_0\)
sufficiently large. Cut all waiting marks as above.

\paragraph{\texorpdfstring{Preparation when
\(x\le k^B\)}{Preparation when x\textbackslash le k\^{}B}}

Use the full start through the last large group. Omit all later moments,
scores and assignment competitors from reset. Use \(U>B+10\), then \(D\)
large against \(U,D_0\), then \(F\) large against all these. The
extension to \(t_s\) with \(\tau\) in (S.59) replaced by \(N\) gives

\[
 \int (|l|+\max_{\rm old}(b_i+|d_i|+|p_i-a_i|)+|M-N|/k)\le C_B H .      \tag{S.64}
\]

The same bound holds using the true rate, since all omitted errors can
beat any prescribed polynomial here. Full rotations apply to the entire
distribution. Cut classes have sign and complementary permutation
symmetry, enough for each complementary covariance entry to be
\(\le S_f/(d-k)\).

At \(t_s\) put \(L=M+\sum_{\rm old}b_i\), \(\lambda=\sqrt{M/L}\). We
claim \[
 c/H\le L\le H^{120},\quad \lambda\ge k^{-C_B},\qquad
 |l|+\max_{\rm old}(b_i+|p_i-a_i|)\le H^{120}/k .              \tag{S.65}
\] The lower bounds follow from (S.26) with at least one inactive line
and the polynomial \(M\) floor. For the upper bounds take the last
\(k/H^{114}\) units, available since \(k<x(\log x)^{110}\). By (S.64) at
some point in their first half
\(M+\sum b_i+\sum|p_i-a_i|+k|l|\le C H^{115}\). On any subsequent
subinterval (S.40) with all old lines learned gives
\(\int l\le C+CN\,(\text{length})/k\) by charging the actual number of
inactive lines.

Thus \(M\le C H^{115}\), and (S.24) from that point gives
\(\sum b_i\le C H^{115}\) and \(\max b_i\le C H^{114}/k\) on the last
quarter (compare every multiplier directly to the terminal one). For
precision on \(l\), use the star proof (S.35) with \textbf{pole} leaves
\(p_i-a_i\), centre \(l/2\) and total \(N-L\) up to the omission.
Equivalently use actual total mass outside the poles \(R_*\), so the sum
is exactly \(N-R_*\). Its derivative is \(O(H^{115})\) by bounded rates.

Centre at \((N-R_*)/(1/2+\#\mathrm{old}/g)\) as in (S.34). The pole
forcing in (S.14) has sum \(O(H^{115})\) by \(V(e_i)\le C b_i\) and the
small chord and tail errors. Unit contraction in (S.35) gives sum norm
\(O(H^{115})\) after \(C H\) units from even \(O(k)\) initial norm, by
summing the geometric series. The centre has damping \(ck\) and forcing
\(O(H^{115})\) including the centring derivative. This gives
\(|l|\le C H^{115}/k\) after one more unit. The individual pole
equations with damping at least a constant give (S.65) after another
\(C H\) units.

We record the detailed label information needed here. Keep the assigned
classes of the extension, take retained labels as principal and all
other labels as bad. Their masses are respectively
\(p_i,L+O(k^{-D_0}),O(k^{-D_0})\) with the chord accuracy \(k^{-D_0}\).
Write \(y\) for true complement length. Except for mass
\(\le e^{-k^{c_2}}\) for some \(c_2>0\), one has at \(t_s\) \[
 \begin{array}{ll}
 y/\lambda=1+O(H^{-8}),\quad \max_{\rm old}|u_i|\le k^{-.4}
                                      &\text{on principal labels},\\
 y/\lambda\le1+O(H^{-8}) &\text{on all labels},\\
 u_j/y=k^{-F}q_j(1+O(k^{-D_0})) &\text{on all labels, new }j .
 \end{array}                                                       \tag{S.66}
\] The last comparison follows from (S.8) and (S.10) and the above
projection bounds on the whole preceding interval. Indeed
\(B_j\le CS x^3 k^{-2F}+e^{-c x^3}\) there (use probability times the
integrated growth bound on the exceptions, allowing \(d^C\) before
absorption), \(\int S=O(kx+x)\), and the nonlinear excess is
\(O(x^4 k^{-2F})\). Use (S.11) for the initial complementary length
tolerance, which is \(1+O(d^{-1/4}+kx^3/d)\) relative to \(\sqrt d\).

For the other comparisons use (S.42), (S.43) throughout, including the
extension, keeping a term \(|Z u_{\rm later}|^2\) in \(Z^2\) from reset.
It is a negligible fraction. On retained labels the old and
complementary moduli equal their initial values to relative
\(O(H^{-10}+H^{-5})\) by the integrated tests. In fact one can use
\(O(H^{-10})\) here since the extension improvement after (S.59) is
\(O(H^{-64})\) and the pre-hit costs are those after (S.38). The same
complementary estimate holds on \textbf{every} nonexceptional label, and
\[
 \log(|y_i(t_s)|/|q_i|)\ge -C H^{-10}-w_i,\quad
 w_i=C\int (p_i-a_i)_+ u_i^2,\qquad \sum_{\rm old} w_i\le C_B H
\] for its old lift moduli by (S.43), (S.30) and (S.64) above and the
uniform divided errors. Here use (S.36) to (S.38) before the hit and
(S.15) after it. The raw sum \(\sum b_i q_i^2\) differs from
\(\sum b_i\) by at most \(k^{-.2}\) except on probability
\(e^{-k^{c_2}}\), by (S.48) with (S.65) (take exponential parameter
\(k^{.3}\)), and one may require \(\max_{\rm old}q_i^2\le k^{.1}\).
These exclusions are valid \textbf{in mass} as justified just below.
Loss in the lower sum from the \(w_i\) is at most
\(2\max b_i\, k^{.1}\sum w_i\). Thus \(Z^2\ge(1-O(H^{-9}))L\) and on
retained labels also the reverse bound. Use \(y=\sqrt M y_o/Z\) and the
retained score cut for (S.66).

The raw Gaussian exclusions cannot simply be converted by a \(d^C\)
bound on the mass. For retained labels the coordinate comparison gives
\(r\le Ck^{C_B}\) directly. For other labels the following stronger
observation suffices. \textbf{Only the lower raw sum is needed} on them,
and this lower sum can be enforced in mass by the tail estimate. In
detail the lower-tail event has probability \(\le e^{-k^{c_3}}\) by the
preceding calculation (take \(c_3<.09\) to include the maximum
exclusion).

On unassigned tails at the hit, the proof of (S.57), with the levels
above, gives gain at most \(\exp((1-\kappa_A)w)\) and initial
probability at level \(w\) at most \(\exp(-(1-\zeta)w)\) with
\(\zeta<\kappa_A/2\). For \(w\le k^{c_3}/2\) use the raw probability
directly and for larger \(w\) sum the level estimate. Before reset the
mass costs only a polynomial on the complement of (S.11) by the initial
common multiplier comparison and the norm cut.

After hit the unassigned gain is polynomial by (S.64). Already assigned
labels satisfy the upper bound on \(y\) directly from their chord,
choosing \(D_0>C_B+10\). No raw exclusion on them is required. This
proves (S.66) with decreased \(c_2\).

Here and below discard a positive measure of total mass \(O(e^{-k^c})\)
for some \(c>0\), reducing \(c\) as necessary. For every measurable mark
set \(D'\) with standard Gaussian probability \(\gamma_n(D')\) the
retained measures satisfy \[
 \begin{aligned}
 (1-CH^{-8})L\gamma_n(D')-O(e^{-k^c})&\le M_{\rm principal}(D')
 \le (1+CH^{-8})L\gamma_n(D'),\\
 M_{\rm bad}(D')&\le k^{-D_0}\gamma_n(D').
 \end{aligned} \tag{S.67}
\] Apart from (S.11), the initial score and grid survival tests use only
old and complementary Gaussian data because the moments are
deterministic. Assignment decisions can depend on the arriving marks.

\begin{itemize}
\tightlist
\item
  On the principal set the initial mass at \(t_s\) in the new mark \(q\)
  is \(L(1+O(H^{-8}))\) times standard Gaussian law, up to removal of an
  exponentially small measure. Indeed \(r=Z^2(1+O(H^{-10}))\) there by
  (S.43), (S.37), (S.38) and the extension improvements, using
  \(Z(0)=|z(0)|\) at full reset. The old and complementary exclusions
  for principal membership cost \(o(H^{-10})\) in probability by (S.48),
  the score cut and the grid union bound. The (S.11) exclusion has
  exponentially small probability. One may impose its norm and maximum
  restrictions separately on old plus complement with half the tolerance
  and on new plus later with the remaining margin, discarding the
  difference at exponentially small cost.
\item
  On bad labels the mass marginal is dominated by \(k^{-D_0}\) times
  Gaussian law up to the same discards, increasing the original cut
  exponent. Indeed for any new mark set multiply the level probabilities
  in the preceding charge argument by its Gaussian probability. The
  witnessing events for the level and tail membership involve only old
  and complementary data, independently of this set. Assignment need not
  be independent since only an upper bound is used. At the artificial
  floor use the old score or raw cut failure as in the tail estimate.
  The pointwise gain bound holds wherever the label is still unassigned.
  This proves the assertion after the polynomial extension cost.
\end{itemize}

Here and subsequently ``up to removal'' can be implemented by keeping an
ideal density on the missing part and subtracting a measure of the
indicated total mass. For bins of probability \(\exp(-H^{O(1)})\) such
losses are negligible. No pointwise lower estimate conditioned on an
exceptionally large new mark is intended.

The long restart satisfies the same bounds directly by the relative
density and the block cuts. On its small window the original \(x\)
discard and the \(k^2\) discards stay negligible even with bounded rates
on any fixed power of \(H\). Assignments in this section are made only
on the good set.

\paragraph{Reduction during the arriving window}

For later use write \(P_i\) for the masses in the fixed old classes,
\(\eta_i=P_i-a_i\), \(l=2(A_{\rm tot}-S_f)\), \(R_{\rm disc}\) for
discarded mass and \(R_\nu\) for remaining mass outside the old classes.
With \(e_i\) now denoting the error in the average half log rate, pole
evaluation gives \[
 \eta_i'=2P_i(l-2b\eta_i+e_i),\qquad (l/2)'=-\sum\eta_i'-R_\nu'-R_{\rm disc}'. \tag{S.68}
\] The homogeneous matrix on \((\eta,l/2)\) has nonnegative
off-diagonals and column sums zero. Thus for \(P_i\asymp1\) on
\(k-O(H^{101})\) old lines, \(Y=\sum|\eta_i|+|l|/2\) satisfies \[
 Y'\le C\sum|e_i|+|R_\nu'|+|R_{\rm disc}'|,\qquad
 |l|'\le-ck|l|+C(Y+\sum|e_i|+|R_\nu'|+|R_{\rm disc}'|). \tag{S.69}
\] Individual errors satisfy \(|\eta_i|'\le-c|\eta_i|+C(|l|+|e_i|)\).

Write \(\nu\) for all good mass outside the original assigned poles,
\(R_\nu\) for its mass, \(z\) for the new block of a unit direction,
\(y_*=(1-|z|^2)^{1/2}\). Use the shifted clock \[
 s=t-t_*+a^{-1}\log\lambda,\qquad K=L+n+2 .
\] Thus the incoming projected ratios are of order \(q_j e^{as}\). We
prove that the centred problem \[
 h_n(z)=\int J(z\cdot v)d\nu(v)-a\sum J(z_i)                       \tag{S.70}
\] describes the angular log rates (including \(y_*\)) and potential of
\(\nu\) to inverse-power accuracy in \(k\) during the intervals used
below. The lifting direction of length \(y_*\) in tests is orthogonal to
the one in sources. The logarithm of mass has rate \(-4h_n\) in this
description. We retain all mass in the dynamics. In the following
estimates later coordinates on good labels are exponentially small since
all intervals here have length \(H^{O(1)}\) about the date, by (S.10).

Exceptional mass with no such guarantee stays negligible by the bounded
field estimate below. When using a projected log equation on a good
label the later part of the \(y_*\) average costs at most
\(C |u_{\rm later}|^2/y_*^2\), exponentially small since (S.10) bounds
even its ratio to the true complement. For other labels discard their
equations and charge their mass. All the scale exponents below are
fixed, so \(H^{O(1)}=k^{o(1)}\).

Here are the perturbation details, in particular for old projections
which need not be small in total. Put \(\rho\) equal to the largest
chord in the old assigned classes, \(\eta_i=p_i-a_i\) there, and \[
 m_o=\max_{\rm old}\int u_i^2d\nu .
\] At \(t_s\) the mean-replaced energy with only later lines omitted is
\(bna^2/2+o(1)\) by (S.65), (S.66) or the long start. Indeed the squared
norm of the centred contribution outside the poles is at most \(b\)
times the squared covariance Frobenius norm by (S.5), bounded by trace
times operator norm, with old entries \(\le k^{-.8}R_\nu+k^{-D_0}\) and
negligible new and off-span entries. Thus throughout the window
\(B_i\le C\) on new lines by (S.7), the quadratic tensor and permutation
symmetry. Test on a fixed polylogarithmic horizon \[
 R_\nu\le H^{C_{\rm win}},\quad m_o\le k^{-.5},\quad
 \rho\le k^{-30},\quad |l|+\max|\eta_i|\le k^{-.2}.               \tag{S.71}
\] Take the horizon \(H^{1100}\), which covers
\(K^8+O_{F_1}(\log K+\sqrt K+H)\) by (S.74) below and also the second
case below. Take \(C_{\rm win}=1500\). If the discarded mass at \(t_s\)
is at most \(e^{-k^c}\), test also \(R_{\rm disc}\le e^{-k^c/2}\). The
waiting trace for later axes on the product or initial cut is
exponentially small in \(x\) by (S.10), and the original exceptions have
negligible mass by (S.9) on the product cut or the preceding full-start
estimates through \(t_s\) followed by (S.9) on this window. In the
latter case the additional log cost is \(O(kH^{1100})=o(x^3)\). Thus the
bound on new moments used above holds on every prefix. On the
simultaneous tests the old covariance entries are bounded by
\(\max P_i+Ck\rho^2+m_o+R_{\rm disc}\) and the complementary entries by
\(S_f/(d-k)\). The covariance estimate gives a fixed bound on the
potential and spherical derivatives through order two. Hence
\(R_{\rm disc}\le\exp(-k^c+CH^{1100})\) and
\(|R_{\rm disc}'|\le C R_{\rm disc}\), strictly improving the extra
test. The centred old pole discrepancies have field and divided ambient
rates \(O(\max|\eta_i|+k\rho)\) by reflection as in (S.36). For \(\nu\)
the divided old student term is at most \(C\sqrt{R_\nu m_o}\) by the
sign pairing in (S.8), so on good labels the absolute log speeds between
old coordinates and true complement are \(O(k^{-.19})\). This controls
old components divided by \(y_*\) as well, using the later ratio bound.

To justify (S.70), project sources by moving all non-new length to an
extra direction orthogonal to tests. The potential difference is
\(O(\sqrt{R_\nu(m_o+S/(d-k)+B_W)})\) by covariance Cauchy-Schwarz and
Lipschitz continuity, where \(W\) now means later only. This holds
uniformly on true tests. Both fields have Lipschitz spherical Hessian
\(O(R_\nu)\) for the student terms by (S.6) (lift the source into a
larger space).

Great-circle first and second differences at step \(k^{-.06}\) therefore
give gradient and Hessian differences \(O(k^{-.05})\). The divided
spherical components obey this bound by reflection at the equator,
integrating the derivative for \(|u_j|\le1/2\) and using direct division
elsewhere. Thus the log-rate and value errors in (S.70) are
\(\le k^{-.04}\), including on tests from old classes for new angular
components. In norm the full residual with later teachers replaced
differs from the centred conditional new residual by at most \[
 C(|l|+\|\eta\|_2+k\rho)+O(k^{-.1}).                            \tag{S.72}
\] Indeed, the conditional-expectation loss squared on \(\nu\) is the
difference of two kernel double integrals, at most
\(C R_\nu^{3/2}\sqrt{m_o+S/(d-k)+B_W}\) by the preceding value estimate.
Old centred axes are orthogonal.

To improve the mass and pole tests, \(|R_\nu'|\le Cn+O(k^{-.03})\) by
(S.70), \(|h_n|\le C|z|^2\) and the new moment bound. (S.68) and (S.69)
apply with \(\sum|e_i|\le C(R_\nu+k^2\rho+kR_{\rm disc})\),
\(\max |e_i|\le C(m_o+k\rho+R_{\rm disc})\), using \(J(u_i)\le b u_i^2\)
at each pole. Hence \(Y=\sum|\eta_i|+|l|/2\le H^{O(1)}\) from (S.65) and
the initial bounds. The second inequality of (S.69) gives
\(|l|\le k^{-1+o(1)}\), and the scalar damped pole estimate then gives
\(\max|\eta_i|\le k^{-.49}\). In particular
\(\|\eta\|_2^2\le Y\max|\eta_i|=o(1)\). The principal contribution to
\(m_o\) is at most \(4 k^{-.8}R_\nu\) by the old ratio bound. We bound
the remaining bad mass and chord estimates simultaneously in the two
continuations below.

\paragraph{Incoming part}

For \(s\le s_0<0\) with \(e^{as_0}\) sufficiently small as specified
below, put \(G=|q|\). The nonnegative student derivative in (S.8), the
incoming law (S.66) and the complement comparison give \[
 |z|/y_*\le C G e^{as}\quad(G e^{as}\le c_0).
\] Indeed the initial ratio is at most \((1+O(H^{-8}))G e^{as(t_s)}\),
and the excess in its upper log rate over \(a\) is at most
\(C|z|^2+O(k^{-.19})\) by the kernel series, giving the bound by first
contact. The mass multiplier on \(\nu\) is at most \(C(1+G e^{as})^C\)
by integrating \(C|z|^2+O(k^{-.04})\) to that crossing and then the
constant bound. Before crossing its log is \(O(G^2 e^{2as}+k^{-.03})\).
Consequently for \(n e^{2as_0}\ll1\) the new trace on \(\nu\) is at most
\(C K^2 e^{2as}+e^{-k^{c_2}/2}\) (decrease \(c_2\) as needed), by
integrating the polynomial bound against (S.67) and using Gaussian
moments. On \(G e^{as_0}\le c_0\) the lower log-ratio estimate follows
from the paired derivative \(\le C\int v_i^2d\nu\) when \(|z|\le1/2\).
Integrating yields on principal labels \[
 z_i/y_*=q_i e^{as_0}\exp O(H^{-8}+(G^2+K^2)e^{2as_0}+k^{-.03}).       \tag{S.73}
\] For a projected source \(v\), sign pairing still gives the lower
bound \(v_i^2\) on the divided derivative by adjoining orthogonal extra
coordinates. When \(|z|\le1/2\) the paired upper bound is \(Cv_i^2\)
directly since \(J''\) is bounded on this interval. On bad labels
multiply the right side by
\(f=y(t_s)/(\lambda y_*(t_s))\le1+O(H^{-8})\). Indeed this is the
initial factor for the ratio to \(y_*\) and the integrated upper and
lower log bounds are independent of its size.

A zero factor stays zero. Their mass is \(O(k^{-D_0})\) by the marginal
domination. Old assigned chords here grow in old and complementary
ratios by \(1+o(1)\), and for new coordinates by at most
\(2e^{a(t-t_s)}\) relative to an old axis by the kernel series, (S.8)
and (S.71). Their initial new ratios to the axis are at most
\(C k^{-D_0-F}|q_i|\). Use \(|q|\le k^2\) at long restart,
\(|q|\le C\sqrt k x^{3/2}\) at short restart, and
\(\lambda^{-1}\le k^{C_B}\).

Thus at the short start \(\rho\le k^{-D_0+C_B+3B+10}\) and at the long
start \(\rho\le k^{-D_0+10}\), choosing \(D_0\) sufficiently large in
each case. These are strict improvements of (S.71). For the long start
the exponentially discarded labels are outside the assigned classes.

\paragraph{Two exits from the centred problem}

We supply details because the background mass \(L\) need not equal
\(na\), and the true complement can be a small fraction of the incoming
background. Pass to subsequences. Fix \(\epsilon=10^{-5}\). Use the
first argument when \(K\to\infty\) and either \(L\ge1\) or
\(K\ge H^\epsilon\). Then \[
 K^{-C_0}\le L\le K,\qquad K\le 2H^{121}                       \tag{S.74}
\] for a fixed \(C_0\) by (S.65). In the remaining argument
\(K\le H^\epsilon\) and \(L\) is bounded above along the subsequence.
This covers all sequences by further extraction.

\paragraph{Diverging effective size}

Use the lift and charge argument above with size parameter \(K\) (round
it up in integer cutoffs), \(h=\log K\), \(s_{\rm cut}=h^5\), assignment
parameter \(J_c=D_c h\), grid \(K^{-6}\). The start in (S.73) is
\(s_0=-F_1 h/a\). Take \(D_c\) large depending on \(C_0\) and the
extension exponent 8, then \(F_1\) sufficiently large. Use marks
\(G\le K^2\). The loss outside is \(O(e^{-c K^4})\) by the polynomial
tilt, negligible through hit by bounded log rates. We now derive the
clock estimates at this scale.

Use just the \(n\) coordinates, complementary length \(y_*\),
complementary divided ambient derivative zero and common rate zero. Use
background \(M_c\) for the \(y_*\) moment, \(b_i=b_1=b_c\) for new
moments and \(L_c=M_c+nb_c\). The represented poles have common mass
\(p\). Errors of (S.70) are added to (S.13), (S.14). In (S.15) use signs
on new coordinates only, since the extra directions are orthogonal.
Initially \(M_c=(1+O(h^{-20}))L\) and \(b_c=(1+O(h^{-20}))LK^{-2F_1}\)
on principal survivors by (S.73) and the Gaussian law.

The errors \(H^{-8}\) are \(o(h^{-j})\) for each fixed \(j\). One need
not test the length on a grid here. If \(n\ge K/4\), cut once also at
\(|\sum q_i^2-n|>n h^{-12}\), of probability \(\le 2\exp(-c n h^{-24})\)
by (S.48). If \(n<K/4\), \(L=K-n-2\asymp K\), so \(M_c\asymp K\) on the
rate tests below since (S.14) gives \((\log M_c)'=2f_o\) in the centred
problem, and one may use the grid length cut (S.19) with raw sum
\(M_c+b_c\sum q_i^2\). Equivalently cut once at
\(|\sum q_i^2-n|>K h^{-12}\) in this case, costing
\(\le 2\exp(-c K h^{-24})\) by the same generating function.

Use the latter convention. All such discards may be charged even at
bounded log rates for \(O(\sqrt K+F_1 h)\) units. Use the score cut and
assign tails by (S.45), including the bad class among tails. Retain the
incoming Gaussian normalization for each coordinate, with
\(y_o(0)=y_*(0)\) and \(Z(0)=\sqrt{M_c(0)}\) in (S.42). Bad initial
lifted moduli are at most \((1+o(h^{-20}))|q_i|\) and
\(y_o(0)=1+o(h^{-20})\).

We give the rate and moment bounds. Use the assignment and mass tests
with \(J_c\) in place of \(J\), stopping new assignments at hit. Test
the separate integrated and supremum errors in both the individual
background and the moment equations at \(h^{-10}\) up to hit and
\(\int b_c/L_c\le h^{-25}\), chord and unassigned mass as in the
ordinary transition. On the extension use \(h^{-5}\) and \(e^{-J_c/3}\)
as in the ordinary extension. Then \(M_c\asymp L\) by direct
integration. The upper moment and waiting and learned floors follow by
the positive-rate excursions above with \(l=0\) (for the waiting
background use \(a-p-b_c\)).

Activation occurs in \(O_{F_1}(h)\),
\(\int_{\rm preactivation} b_c\le C\), and \(\int_{\rm waiting}p\le C\)
by the ratio argument there. The preactivation contribution to
\(\int b_c/L_c\) is \(O_{F_1}(h/K)\), using \(1/n\) if \(n\ge K/4\) and
\(M_c\) otherwise. From activation through hit \(L_c\asymp K\). At all
times \(b_c/L_c\le C/K\). By equality of the moments \[
 \int n b_c^2/L_c^2\le\int b_c/L_c .
\] Thus the proof of (S.36) to (S.38) works with the mixed bound
\(C b_c^2/L_c\), complementary nonlinear derivatives absent, and no
length jumps. In detail the retained squared coordinates are bounded by
\(C s_{\rm cut} b_c/L_c\) by the raw length comparison and subtraction
of the moment log equations. The sum of the common errors integrates to
\(O(h^{10}h^{-25})\), the own term to \(O(h^5 h^{-25})\) and the paired
correction to \(O(h^{-25})\), plus negligible chord, tail and (S.70)
errors.

These also give the strict pointwise improvements by \(b_c/L_c\le C/K\).
For the subtraction one can test individual log errors at \(h^{-10}\) as
well as their averages. The raw comparison uses \(r/r(0)\asymp L_c/L\)
and \(r u_i^2/r(0)\le C b_c q_i^2/L\) as above, so that the initial mass
\(L\) cancels. The negative deviation from activation and pole excess
integrate to \(O(h)\) by (S.31) with the nonnegative source discarded
for the former and the pole equation for the latter, as in (S.30).

We detail the deadlines and charges here to deal with small \(M_c\). Use
a provisional horizon through \(C_{F_1}h+C'\sqrt K\). The lift equations
(S.43) have errors of absolute integral \(O(h^{-10})\) by the preceding
bounds. Before activation the moduli are polynomial in \(K\) with
exponent \textbf{independent of \(F_1\)}. Until \(b_c=K^{-C_{\rm pre}}\)
use \(Z^2\gtrsim M_c\gtrsim K^{-C_0}\) and the cubic test above,
choosing \(C_{\rm pre}>C_0+12\).

From there to activation takes \(O_{C_0}(h)\) by the positive rate. Thus
(S.44), (S.45) and the cutoff persistence estimates hold, with only
polynomial losses depending on \(C_0\) and the horizon power. Assignment
is tested only from activation. The bins
\(s_i^{\rm score}=q_i^2/2\in[j,j+1]\) for \(h^5\le j\le 3K^{2/3}\) have
principal mass \(\ge e^{-j-O_{C_0}(h)}\) with the other scores
\(\le10h\) and the transverse sum within relative fixed tolerance of
\(L_c\).

Indeed apply the same chi-square bound to the other \(n-1\) coordinates,
since the omitted mean \(b_c/L_c=O(1/K)\). Impose half the sum tolerance
on the other coordinates. The designated contribution \(O(K^{2/3})\)
fits the remaining margin since the tolerance is \(\gtrsim Kh^{-12}\).
Thus these bins pass the whole-sum cut and are assignable by the score
exclusion. Keep every failure of the mark or sum cut unassigned through
hit and freeze.

The transverse \(Z_{-i}^2\) comparison follows by
\(O(h\int b_c/L_c)=o(1)\) under the half-size test. At crossing in
(S.49) the active \(L_c\asymp K\) and the global upper bound \(CK\)
suffice for the travel estimate through assignment. The mass gain lower
bound in the deadline proof uses only \(Z\gtrsim K^{-C_0/2}\),
\(Z(0)\le C\sqrt K\), and the same integrated fourth-power bound. The
pole versus background gain after assignment is \(4\beta a\) up to
bounded integrated error by (S.14) and \(\int p\le C\).

Thus (S.47) holds with error \(O_\xi(h^4)\). Taking
\(j=\lceil h^{30}\rceil\) improves the clock test as after (S.49) since
\(L_c\asymp K\) on the active interval. Taking \(j=\lceil\sqrt K\rceil\)
forces hit with the chosen large \(C'\).

For the upper charge bound, in the case \(n\ge K/4\) count as
exceptional also the bad-class marks failing the same chi-square cut,
and likewise in the other case. Their cost is negligible as above. For
the other marks use
\(w=\max(\lceil h^5/2\rceil,\sum_{q_i^2/2\ge h^5}\lfloor q_i^2/2\rfloor)\)
as above. For \(w\ge K^{2/3}\) bounded rates alone cost \(o(w)\) in log
gain. Otherwise the lower raw comparison for \textbf{principal} initial
moduli follows from the chi-square cut.

For bad moduli it requires care. They can all be smaller by a common
factor \(f=y(t_s)/(\lambda y_*(t_s))\le1+O(H^{-8})\). On \(G\le K^2\)
the integration proving (S.73) gives precisely this factor with the same
relative error, by using \(z_i/y_*\) throughout. Divide all new moduli
by \(f\) for the lower comparison and use \(Z^2/f^2\), whose
complementary contribution is at least \((1-o(1))M_c\). Zero factors
give no new growth.

Up to hit the new lifted moduli divided by their initial values never
fall below \(1-o(1)\) by (S.43) since \(a-p>0\). Thus
\(Z^2/f^2\ge(1-o(1))L_c\), with \(f=1\) on principal labels in this
comparison. Small scores stay within twice their initial upper bound by
the cubic test and \(\int b_c/L_c\). For a counted coordinate reaching
the regular threshold \textbf{after activation}, (S.55) applies to
\(3f^2/y_i^2\) with preactivation decrement \(O_{F_1}(h/K)\), negligible
relative to \(1/w\) for \(w\le cK/h^2\).

Neither threshold can occur earlier, by the same decrement bound,
\(b_c/L_c\le C/K\) and \(J_c=D_c h\). The terminal reciprocal is at most
\(C/K+Ce^{-J_c}\). Consequently (S.54) holds.

Before cutoff (S.51) follows from \(Z\le K^C e^{J_c}\),
\(Z(0)\gtrsim K^{-C_0/2}\) and the positive common correction in (S.52)
bounded in integral by \(C\int b_c/L_c+o(1)\), since the moments are
equal. After cutoff apply (S.53) and (S.56), (S.57) with only
simultaneously waiting lines. In particular (S.56) compares actual
moduli, so the factor \(f\) cancels. The cutoff witness bounds the
complementary square and small competitors as above.

The travel delay and the assignment delay cost \(O_\xi(h^4+J_c)\) per
counted index, \(o(w)\) in sum. Choosing \(\gamma_A\) then \(\xi\) this
gives gain \(\le(1-\kappa_A)w\) in logarithm for some fixed
\(\kappa_A>0\). The Gaussian level bound following (S.50), with (S.67),
now sums to \(o(e^{-10J_c})\). Indeed the level probability costs
\(\exp(-(1-\zeta)w)\) up to polynomial factors with
\(\zeta<\kappa_A/2\). Bad labels at the artificial floor with no counted
index stay below cutoff with polynomial gain by (S.51)\textquotesingle s
proof, so their cost is \(k^{-D_0}K^{O(1)}\). \textbf{For the old
covariance test one needs a stronger estimate on bad labels} than
\(o(e^{-10J_c})\).

Their entire charge is \(\le k^{-D_0}K^{O(1)}\) by keeping their
marginal prefactor in every level, including the chi-square and
\(G>K^2\) discards. For \(G>K^2\) the polynomial tilt at entry is
absorbed by the Gaussian tail. This bounds bad mass also at every
truncated endpoint before assignment. After assignment an old square is
bounded by the squared chord, which alone is insufficient on the \(k\)
scale. We therefore follow the old row coordinates themselves.

Freeze after hit for \(K^8\) units. By (S.24), (S.25) with the common
multiplier comparable to one, \(b_c\asymp(1+t)^{-1}\) in elapsed time
from hit and \(\int b_c=O(h)\). (S.31) and damping give
\(\int (|d_i|+|p-a|)=O(h)\) with identical moments. Retained squares
stay \(\le C h^5/K\) by the same raw comparison (when \(n\ge K/4\) use
the teacher sum alone). Thus the common rate improvements hold, the
bound being \(C h^5 K^{-1}\int(b_c+|p-a|)+o(h^{-10})\).

Equation (S.60) with zero mean term for (S.70) has integral \(O(h)\), so
chords and unassigned mass grow by only polynomial factors in \(K\),
closing the extension tests. At some time the integrand \(b_c+|p-a|\) is
\(O(h/K^8)\). Summing pole errors, the \(nb_c\) bound for the centred
background norm by the kernel square estimate, and the chord and
unassigned errors gives centred norm \(o(1)\).

For bad labels already assigned use \textbf{mass times squared off-axis
length}, or directly the old-coordinate squared row equation. By (S.13)
with \(l=0\) for (S.70), an off-block coordinate of the row has log rate
\(\mathcal C(u)\) up to \(O(k^{-.04})\). Its positive part is bounded by
the right side of (S.52) through hit by (S.15) and the represented field
error, with integral \(O(1)\) as above. On the extension the integral is
\(O(h)\) by the same formula or the divided bound from (S.60).

This estimate in fact applies to every bad label and is sufficient by
itself for \(m_o\). For a true old coordinate the extra divided rate is
\(O(k^{-.19})\) on (S.71), by the divided bounds above. Thus their
contribution is \(\le k^{-D_0}K^{O(1)}\) and (S.71) strictly improves.
The initially assigned old chords use the upper new log speed relative
to an old axis \[
 a-b_c-p+(a-p)G(z_i)+O(k^{-.04}+K^{-D_c/5}),
\] discarding the nonpositive divided higher student term by (S.15). The
integral of \(a-b_c-p\) is bounded above by
\(\frac12\log(C/b_c(s_0))+O(1)\) by (S.14). The own term is negligible
under (S.71). Thus the extra factor is \(K^{O(F_1+C_0)}=k^{o(1)}\). This
completes the simultaneous continuation by the incoming grid argument.
In particular the \(K\)-scale chord error is never multiplied by \(k\)
in the actual old pole equations. By (S.72) we have \(E^r=o(1)\).

\paragraph{Small effective size with bounded incoming mass}

Let \(r=H^\epsilon\), so \(n\le r\), \(L\le C\) and \(L\gtrsim 1/H\).
Use (S.73) first at \(s_b=-1000\log r/a\). Continue (S.71) to
\(T=r^{400}\) in shifted time. All bad mass stays \(\le k^{-D_0+o(1)}\)
by the bounded field, and the old assigned chords grow by at most
\(\exp(O(T+\log r))=k^{o(1)}\) after \(s_b\) by the fixed-axis property.
This closes (S.71) on the proposed interval. Write \(E_n\) for half
squared centred conditional new residual on \(\nu\), \(D_p=-h_n(e_1)\),
\(F_p=a-\int v_1^2d\nu\), and \(H_p=\alpha a-\int v_1\arcsin v_1d\nu\).

The last notation uses \(v_1\arcsin(v_1)\). The inequalities
\(J(t)\le bt^2\) and \(tJ^\prime(t)/J(t)\le\alpha/b\) give the following
bounds. The latter follows since the logarithmic derivative is a
weighted mean of degrees with derivative in \(\log t\) equal to their
variance for \(0<t<1\). \[
 F_p\le D_p/b\le H_p/\alpha.
\] No bounded total mass uniform in \(H\) is needed for this comparison.
The following prefix estimate replaces a compactness argument. Suppose
that \(E_n\ge r^{-1}\) throughout \([s_c,T]\) with \(s_c=-10\log r/a\).
By expanding the squared norm one has the algebraic identity
\(2E_n=\int h_n d\nu+naD_p\). By (S.70), (S.71), \[
 \int_{s_c}^s D_p
 =\frac{2}{na}\int_{s_c}^s E_n+
   \frac{R_\nu(s)-R_\nu(s_c)}{4na}+o(1)
 \ \ge\ c_3(s-s_c)/r^2-C.                                    \tag{S.75}
\] Indeed \(R_\nu(s_c)\le C\) by the incoming bound, applied also at
\(s_c\) since \(n r^{-20}=o(1)\). Errors are uniform by
\(k^{-.04}H^{O(1)}=o(1)\). Both \(\int H_p\) and \(\int(H_p-F_p)\) have
this lower bound with changed constants, since
\(H_p-F_p\ge(1-1/\alpha)H_p\).

There is principal mass at least \(\exp(-r^{120})\) at \(s_c\) within
\(y_*+\sum_{j>1}|z_j|\le r^{-20}\) of the positive first pole. To see it
use \(r^{50}\le q_1\le 2r^{50}\) and \(|q_j|\le r^{-200}\) otherwise.
The probability is at least \(\exp(-r^{110})\) by direct normal density
bounds and \(n\le r\), and the marginal and multiplier bounds at \(s_b\)
apply. Through \(s_c\),
\(\int_{s_b}^{s_c}\int |z|^2d\nu\,ds\le C r^2 r^{-20}+o(1)\) by the
incoming estimate.

Thus the divided student cost for coordinate one in the log ratio to
\(y_*\) integrates to \(o(1)\) by the sign pairing in (S.8),
Cauchy-Schwarz and \(R_\nu\le C\). Its teacher rate is at least \(a\).
By (S.73) its terminal ratio is at least \(r^{40}/2\). For the other
ratios use the upper bound \(\alpha a+O(k^{-.04})\) up to \(s_c\) only
after time \(-60\log r/a\). Before that use the small-ratio estimate
since \(G r^{-60}=O(r^{-10})\). Hence those ratios are at most
\(C r^{-260+50\alpha}\) at \(s_c\). Bounded mass rates over
\(O(\log r)\) finish the claim.

On any such trajectory put \(w=y_*+\sum_{j>1}|z_j|\). While
\(w\le r^{-10}\) the log upper speeds are \[
 (\log y_*)'\le-H_p+C r w+O(k^{-.04}),\qquad
 (\log |z_j|)'\le F_p-H_p+C r w+O(k^{-.04})\quad(j>1).
\] Indeed the common angular subtraction is \(z\cdot\nabla(-h_n)\),
differing from \(H_p\) by at most \(Crw\). For sources with
\(|v|\ge1/2\) use angle Lipschitz continuity of \(v'\arcsin(v')\) in the
dot product \(v'\) on the lifted sphere and mass
\(\le4\int |v|^2d\nu=O(n)\). For the rest the derivative is bounded by
\(C|v|^2\). Teacher terms obey the same bound after summation. The
transverse divided growth uses the sign pairing in (S.8) and
\(U_{\rm W}(z_j)\le1+b z_j^2\).

Integrating from \(s_c\) using (S.75) gives
\(w(s)\le C r^{-20}\exp(-c_4(s-s_c)/r^2)\), strictly closing the test.
The potential differs from \(-D_p\) by \(O(rw)\) by the same kernel
bounds. Hence at \(T\) this mass has grown by a factor at least
\(\exp(c_5 T/r^2-C)\) by (S.75), contradicting (S.71). Thus at some time
\(E_n<r^{-1}\) and (S.72) gives \(E^r=o(1)\). This proof includes fixed
\(n\) and vanishing \(L\).

The exits above take place at distance \(H^{O(1)}\) from the date. If an
endpoint is slightly earlier than the date, (S.7) propagates the
estimate through the date. The potential and spherical derivatives
through order two are bounded by a fixed constant throughout by (S.71)
and the covariance bound, also after a small-energy exit by the
quadratic tensor and the same bound. Thus the first small group has the
stated reduced energy even with further groups.

\subsection{Local estimates for a constant target and for projected
outputs}

In this section \(g\) denotes a gradient norm. We use both the full
reduced residual and its conditional expectation. The distinction
matters for the cost of moving directions with very small learned
projection.

Use a finite measure of squared row lengths, with all coordinate
reflections, writing \(dM\) for this measure, \(S_f=\int dM\), \(u\) for
a direction. On rows the metric is the ordinary squared Euclidean metric
summed or integrated in labels. For a field \(h\) the gradient of its
linear output pairing has squared norm \(\int(4h^2+|\nabla_s h|^2)dM\)
by (S.4). The target for now is a set \(I\) of \(p\ge1\) axes with
weights in \([1/2,2R_0]\) and a constant \(T_0\) in the normalized
units. Throughout these lemmas condition the student output on the
Gaussian coordinates in \(I\), retaining the mean. Thus the kernel is
\(1+J(z\cdot v)\) with \(z,v\) the projections on \(I\), and derivatives
are taken on the lifted sphere using the orthogonal extra directions
described above. Let the residual norm be \(w\), mean \(c_0\), field
\(h\), gradient norm \(g\), and set \[
 B_i=\int u_i^2dM,\quad D_i=\int u_i^2(1-u_i^2)dM,\quad
 F(u)=1-\sum_I J(u_i)/b,\quad U=\int FdM,\quad
 Q=\sum_I D_i .
\] Here \(U\) is a scalar mass. The tensor expansion above, valid also
in full dimension, gives \(\|(B_i-a_i)_I\|_2+\|(D_i)_I\|_2\le Cw\).
Indeed diagonal restriction contracts Frobenius norm and subtracting the
fourth from the second diagonal gives \(D_i\). In particular
\(Q\le C\sqrt p\,w\).

We also use the \textbf{centred projected} version. Directions have
coordinates \(z\) on the \(p\ge1\) axes and an extra length
\(y_*=\sqrt{1-|z|^2}\). The pair kernel is \(J(z\cdot v)\) with just
these \(p\) coordinates. There is no mean slot. Take \(c_0=0\), use the
spherical gradient on the lift, and use \(z_i\) for \(u_i\). No bound on
the mass at \(z=0\) is needed.

\textbf{Lemma 2.} For sufficiently small \(w\) in either version, \[
 .2 w^2\le C\sqrt{Q+w^2}\,g+
 |c_0|\,(|c_0|+|T_0-U|+C Q).
\tag{S.76}
\] In the centred version omit the last term. In particular there
\(g\ge c p^{-1/4}w^{3/2}\). In both versions \[
 |h(e_i)|\le Cg+Cw^{1/3}D_i,\qquad
 a_i-B_i\le Cg+C|c_0|.
\tag{S.77}
\]

We also need the full reduced problem with learned weights in \([1,R]\),
unused constant \(\tau\), mean \(c=S_f-A_{\rm tot}\), norm \(e\) and
field \(h\). Let

\[
 D_r=\int(4h^2+|\nabla_s h|^2)\,dM_f,
\] and take \(e\le e_0\) sufficiently small. Then \[
 .2e^2+\tau c\le C\sqrt k\sqrt{D_r},\qquad
 a_i-B_i\le c/b+C\sqrt{D_r}\quad(i\in I),\qquad
 B_i=\int u_i^2\,dM_f.                                      \tag{S.78}
\]

\textbf{Proof of Lemma 2 and the full estimates.} We first construct a
direction approximating the centred residual. For a conditional problem
fix the finite mass and spread the unused length uniformly over an
auxiliary sphere of dimension \(D_{\rm aux}\), independently for each
source in a double integral. Full and projected centred potentials then
differ by at most \(\alpha S_f/\sqrt{D_{\rm aux}}\) by covariance.
Gradients differ by \(O(S_fD_{\rm aux}^{-1/4})\) by the square root
modulus of arcsine and cancellation of the omitted direction after
dropping the extra dot product. The norm squared costs one further mass
factor. Thus we can work in full dimension and pass to the limit at
fixed mass. For the full problem no such limit is needed.

\paragraph{A cap approximation}

Use temporarily unnormalized features \(\phi(x)=|x^TX|\),
\(F(x)=\overline{\phi(x)}\), with the bar denoting centring. Write \(a\)
for a learned axis index and \(\omega_a\) for its present normalized
target weight in \([\kappa^{-1},\kappa]\) for fixed \(\kappa\ge2R\).
Write \(i\) for a row of squared length \(r_i\) and direction \(u_i\).
Sums include integration against label probability. Write
\(\widehat x=x/|x|\) for nonzero vectors.

Use \(g\) just in this construction for the centred unnormalized
residual and \(\delta=\|g\|_2\). Thus \(\delta\le\mu e\) in the full
problem or \(\delta\le\mu(w+o(1))\) in auxiliary dimension. Constants
will be independent of total mass. One has
\(D\phi(x)v=\operatorname{sign}(x^TX)v^TX\) for \(x\ne0\) by dominated
convergence. Write
\(K(x,y)=\langle F(x),F(y)\rangle=\mu^2|x||y|J(\widehat x\cdot\widehat y)\).

For fixed unit \(y\) the Hessian of \(K(\cdot,y)\) is uniformly
Lipschitz in operator norm on \(1/2\le |x|\le2\). To see this, put
\(u=\widehat x\), \(q=u\cdot y\), \(v=y-qu\) and \(P=I-uu^T\). Since
\(Du=P/|x|\) and \(\nabla q=v/|x|\), differentiation gives \[
 \mu^{-2}\nabla_x K=uJ(q)+v\arcsin q,\qquad
 \mu^{-2}\nabla_x^2 K=|x|^{-1}\left[(|v|-1)P+\frac{vv^T}{|v|}\right].
\] Here \(J-qJ'=|v|-1\). The last quotient extends by zero at \(v=0\).
Its derivative off zero in direction \(z\) has operator norm at most
\(3|z|\), by the product rule. Integration on segments, splitting at
zero if necessary, proves Lipschitz continuity. All other factors are
bounded and Lipschitz on the annulus. The gradient extends continuously
to the poles by the first formula and differentiability of \(\phi\) away
from zero.

Integrating the Hessian formula for the gradient on short segments
across a pole gives the same derivative there by continuity. On a
segment of the annulus lying on the polar line the gradient is constant
and the displayed Hessian annihilates the radial direction. On unit
pairs the gradient is jointly Lipschitz since \(\arcsin q\) equals
\(\pi/2\) minus spherical distance, and spherical distance is at most
\(\pi/2\) times chord length.

Write \[
 \mathcal E_j=\sum_i r_i u_i^{\otimes j}-\sum_a\omega_a e_a^{\otimes j}.
\] The identity
\(\langle u^{\otimes j},v^{\otimes j}\rangle=(u\cdot v)^j\) and absolute
convergence give \[
 \delta^2=\mu^2\sum_{m\ge1}\eta_m\|\mathcal E_{2m}\|_F^2 .
\] Thus \(\|\mathcal E_2\|_F+\|\mathcal E_4\|_F\le C\delta\). With
\(u_{ia}=u_i\cdot e_a\) put \[
 D_a=\sum_i r_i u_{ia}^2(1-u_{ia}^2)
 =\langle\mathcal E_2,e_a^{\otimes2}\rangle-\langle\mathcal E_4,e_a^{\otimes4}\rangle .
\] The diagonal tensors are orthonormal at each order, so
\(\|D\|_2\le C\delta\).

Set \(h_0=1/16\) and \(I_a=\{i:u_{ia}^2\ge(1+h_0^2)^{-1}\}\). These caps
about the lines are disjoint since \((1+h_0^2)^{-1}>1/2\). Denote their
complement by \(I_*\). Orient each row in \(I_a\) towards \(e_a\) and
write \[
 u_i=c_i(e_a+v_i),\quad v_i\perp e_a,\quad s_i=|v_i|\le h_0,\quad
 c_i=(1+s_i^2)^{-1/2},\qquad p_i=r_i c_i .
\] Define \[
 (P_a,Z_a,E_a)=\sum_{i\in I_a}p_i(1,v_i,s_i^2),\quad
 V=\sum_a\sum_{i\in I_a}p_i v_i v_i^T,\quad V_*=\sum_{i\in I_*}r_i u_i u_i^T .
\] We claim that \[
 \|P-\omega\|_2+\|Z\|_2+\|E\|_2+\|V\|_F+\|V_*\|_F\le C\delta .       \tag{S.79}
\] Outside \(I_a\), \(1-u_{ia}^2\ge1/257\). Inside,
\(u_{ia}^2(1-u_{ia}^2)=s_i^2/(1+s_i^2)^2\). Hence \[
 \sum_{i\notin I_a}r_i u_{ia}^2+\sum_{i\in I_a}r_i s_i^2\le257D_a .
\] This bounds \(E_a\) and, since \(|c_i^j-c_i|\le Cs_i^2\) for
\(j=2,4\), bounds the difference between \(P_a-\omega_a\) and
\(e_a^T\mathcal E_2 e_a\) by \(CD_a\).

Reflection in each transverse coordinate gives \(Z_a=0\), and also zero
first moment on any smaller concentric cap.

Put \(\beta_a=\sum_{i\in I_a}r_i c_i^2-\omega_a\) and
\(\xi_a=\sum_{i\in I_a}r_i c_i^2 v_i\). The same coefficient comparison
gives \(\|\beta\|_2+\|\xi\|_2\le C\delta\). Now \[
 \mathcal E_2=\sum_a(\beta_a e_a e_a^T+e_a\xi_a^T+\xi_a e_a^T)
       +V_*+\sum_a\sum_{i\in I_a}r_i c_i^2 v_i v_i^T .
\] The three sums in parentheses have Frobenius norms
\(\|\beta\|_2,\|\xi\|_2,\|\xi\|_2\) separately. The remaining matrix
thus has Frobenius norm at most \(C\delta\) and dominates both \(V_*\)
and \(V/2\) in positive semidefinite order, since \(c_i\ge1/2\). This
proves (S.79), using \[
 0\preceq B\preceq A\quad\Longrightarrow\quad
 \|B\|_F^2\le\operatorname{tr}(AB)\le\|A\|_F\|B\|_F
\] by nonnegativity of \(\operatorname{tr}(B^{1/2}(A-B)B^{1/2})\).

\paragraph{A common scale}

For \(t=h_0 2^{-l}\), \(l=0,1,\ldots\), let \(m_a(t)\) be the sum of
\(p_i\) in \(I_a\) with \(t/2<s_i\le t\). We first prove \[
 \sum_{a,t} t^3m_a(t)^2\le C\delta^2 .                                 \tag{S.80}
\] Write \(\rho\) for the standard normal density and set
\(\chi(y)=16(y-1)^2(2-y)^2\) on \([1,2]\), zero elsewhere. With
\(x=e_a^TX\) use the tests \[
 \psi_{a,t}=t^{-2}\chi''(x/t)/\rho(x),\qquad
 \|\psi_{a,t}\|_2^2=t^{-3}\int_1^2\frac{\chi''(y)^2}{\rho(ty)}\,dy\le Ct^{-3}.
\] The second derivative is taken almost everywhere. Each test has mean
zero since \(\chi'\) vanishes at both endpoints. The tests are
orthogonal by disjoint interiors for one coordinate and by independence
for distinct coordinates.

Condition on \(Y=X-xe_a\). Each teacher summand is affine in \(x\) on
\([t,2t]\), and hence pairs to zero. Integration by parts twice,
splitting at the corner of the absolute value and using the vanishing
endpoint values of \(\chi,\chi'\), gives, for \(u_{ia}\ne0\), \[
 \langle r_i\phi(u_i),\psi_{a,t}\rangle
 =2r_i|u_{ia}|\,\mathbb E\chi\left(-\frac{u_i^TY}{tu_{ia}}\right).
\] For \(u_{ia}=0\) the pairing is zero. All contributions are
nonnegative. On the indicated shell the argument is normal with standard
deviation \(s_i/t\in(1/2,1]\). On \([5/4,7/4]\) its density is at least
\(\rho(7/2)\) and \(\chi\ge9/16\). Thus
\(\langle g,\psi_{a,t}\rangle\ge c_1 m_a(t)\) for an absolute \(c_1>0\).
Summing the squared pairings with the normalized tests gives (S.80) by
Bessel\textquotesingle s inequality.

Let \(0<\epsilon<1/4\). For a scale \(h\) in the same sequence with
\(h\le\min(\epsilon,1/32)\) define \[
 N_a=\{i\in I_a:s_i\le h\},\qquad
 (R_a,M_a,A_a)=\sum_{i\in N_a}p_i(1,v_i,s_i^2),\qquad B_a=P_a-R_a .
\] For sufficiently small \(\delta\) we can select one such \(h\) for
all axes with \[
 \frac{\|A\|_2}{\sqrt h}+\sqrt h\,\|M\|_2+h^{3/2}\|B\|_2\le\epsilon\delta,
 \qquad \max_a|R_a-\omega_a|\le\epsilon/\kappa .                         \tag{S.81}
\] Indeed, write \(d_a(t)=t^{3/2}m_a(t)\). The shell bounds and
\(M_a=Z_a-\sum_{i\in I_a\setminus N_a}p_i v_i\) give \[
\begin{aligned}
 A_a/\sqrt h&\le\sum_{t\le h}(t/h)^{1/2}d_a(t),\\
 \sqrt h\,|M_a|&\le\sqrt h\,|Z_a|+\sum_{t>h}(h/t)^{1/2}d_a(t),\\
 h^{3/2} B_a&=\sum_{t>h}(h/t)^{3/2}d_a(t).
\end{aligned}
\] Among \(R_a,M_a,A_a,B_a\), zero slopes contribute only to \(R_a\). In
the joint \(\ell^2(a,h)\) norm, each shift of the scale sequence
extended by zero has norm at most \(\|d\|_2\). The weights of these
shifts are geometric with ratios \(2^{-1/2}\) or \(2^{-3/2}\), and
\(\sum_h h\le2h_0\). By the triangle inequality, (S.79) and (S.80), the
sum over \(h\) of the squares of the left side of the first inequality
in (S.81) is at most \(C_1\delta^2\), with \(C_1\) independent of
\(\epsilon\). Among the first \(N>C_1/\epsilon^2\) eligible scales at
least one therefore satisfies the first inequality.

Let \(h_{\min}\) be the last of these \(N\) scales. For the selected
scale, (S.79) implies \[
 \|R-\omega\|_2\le(C_2+\epsilon h_{\min}^{-3/2})\delta .
\] For a threshold \(\delta\le c_0\) it suffices to impose
\((C_2+\epsilon h_{\min}^{-3/2})c_0\le\epsilon/\kappa\) and
\(0<c_0\le h_{\min}^2\). Then \(\delta\le h\) and \[
 (1-\epsilon)\omega_a\le R_a\le(1+\epsilon)\omega_a,\qquad
 1/R_a\le2\kappa,\qquad \omega_a/R_a\le(1-\epsilon)^{-1}.
\] We shall fix \(\epsilon\) after deriving estimates uniform in these
scales.

\paragraph{Two tests on a cap}

For \(v\perp e_a\), \(0<s=|v|\le h\), set \[
\begin{aligned}
 q_a(v)&=\phi(e_a+v)-\phi(e_a)-D\phi(e_a)v,\\
 \mathfrak w_a(v)&=q_a(v)-\tfrac12Dq_a(v)v,\\
 b_a(v)&=q_a(v)-(s/h)^2q_a(hv/s).
\end{aligned}
\] Set all three to zero at \(v=0\). Let \(Q_a,W_a,T_a\) be the
respective sums with weights \(p_i\) at \(v_i\) for \(i\in N_a\), and
put \(U^2=\sum_a\|Q_a\|_2^2\). We claim \[
 \|W_a\|_2\le 0.51\|Q_a\|_2,\qquad
 \|\bar T_a-Q_a\|_2\le C A_a/\sqrt h .                                  \tag{S.82}
\] Condition on \(Y=X-(e_a^TX)e_a\) and write \(\ell=|v^TY|\),
\(x=|e_a^TX|\). When \(e_a^TX\) has sign opposite to \(v^TY\) and
\(0<x<\ell\), the sign change gives \(q_a(v)=2(\ell-x)\) and
\(Dq_a(v)v=2\ell\), so \(\mathfrak w_a(v)=\ell-2x\). Elsewhere both
tests \(q_a(v),\mathfrak w_a(v)\) vanish almost surely.

For two intervals on the same side of zero with \(\ell\le\ell'\), the
unweighted product integrals are \[
\begin{aligned}
 I_w&=\int_0^\ell(\ell-2x)(\ell'-2x)\,dx=\ell^3/3,\\
 I_q&=4\int_0^\ell(\ell-x)(\ell'-x)\,dx=2\ell^2\ell'-2\ell^3/3 .
\end{aligned}
\] Thus \(I_w\le I_q/4\). Also
\(\int_0^\ell |(\ell-2x)(\ell'-2x)|\,dx\le\ell^2\ell'\le I_q\). Opposite
sides give zero product.

For nonzero slopes project \(Y\) onto their span, of dimension \(n=1\)
or \(2\). At fixed direction \(\sigma\) in this span write the
projection as \(R\sigma\) and set \(x=Ry\). The two lengths scale with
\(R\) and their order and sides are fixed. The product and differential
contribute \(R^3\). Integration of the radial factor gives \[
 \frac{\int_0^\infty R^{n+2}\exp(-(1+y^2)R^2/2)\,dR}
      {\int_0^\infty R^{n+2}\exp(-R^2/2)\,dR}
 =(1+y^2)^{-(n+3)/2}.
\] Thus the product integrals for the lengths at radius one acquire this
weight, up to a common positive factor. On the overlap \(0\le y\le h\)
the weight lies between \(1-\eta\) and \(1\), with \(\eta=5h^2/2\), by
convexity. The signed integral for \(\mathfrak w\) is at most
\(I_w+\eta I_q\) by the absolute product bound, and the integral for
\(q\) is at least \((1-\eta)I_q\). Since \(h\le1/32\), \[
 \frac{1/4+\eta}{1-\eta}\le\frac{512+5}{2048-5}
 =\frac{517}{2043}<0.253060<0.2601=0.51^2 .
\] Integrating over directions and summing over pairs with positive
weights proves the first inequality in (S.82).

The bounded coordinate density gives
\(\|q_a(v)\|_2^2\le C\mathbb E\ell^3\le Cs^3\) and
\(\mathbb E q_a(v)\le Cs^2\). In particular
\(\|T_a-Q_a\|_2\le C\sum_{i\in N_a}p_i(s_i/h)^2h^{3/2}=CA_a/\sqrt h\).
Since centring is a contraction and \(\mathbb E Q_a\le CA_a\), this
proves the second inequality in (S.82).

For \(y\perp e_a\) we also have \[
 \|Dq_a(v)y\|_2^2\le C\mathbb E[\ell(y^TY)^2]\le Cs|y|^2,\qquad
 |\langle\bar b_a(v),D\phi(e_a)y\rangle|\le Cs^2|y|.
\] The derivative difference is bounded by \(2|y^TY|\) on the sign
change interval and vanishes elsewhere. Also \(D\phi(e_a)y\) has mean
zero. The area of the triangle for \(q_a(v)\) is \(\ell^2\), giving a
pairing bounded by \(C\mathbb E[\ell^2|y^TY|]\le Cs^2|y|\). The rescaled
triangle satisfies the same bound. These expectation bounds follow from
Cauchy-Schwarz and \(\mathbb E(y^TY)^4=3|y|^4\).

\paragraph{Pairings on different lines}

Fix a centred test \(\bar b_a(v)\) or \(\overline{\mathfrak w_a(v)}\)
with \(v=sn\), \(s>0\), \(|n|=1\). Let \(\Pi\) project onto
\(\operatorname{span}(e_a,n)\). Its pairing \(f_a(y)\) with \(\phi(y)\)
is obtained by applying one of the following functionals to
\(f(t)=K(e_a+tn,y)\). \[
\begin{aligned}
 \mathcal B_s f&=f(s)-f(0)-sf'(0)-(s/h)^2[f(h)-f(0)-hf'(0)],\\
 \mathcal W_s f&=f(s)-f(0)-s(f'(s)+f'(0))/2 .
\end{aligned}
\] Here \(\mathcal B_s\) corresponds to \(b_a(v)\) and \(\mathcal W_s\)
to \(\mathfrak w_a(v)\). Both annihilate polynomials of degree at most
two. If \(f''\) has Lipschitz constant \(M\) on \([0,h]\), subtraction
of the quadratic Taylor polynomial at zero leaves value and derivative
bounded by \(Mt^3/6\) and \(Mt^2/2\) at \(t\). Thus \[
 |\mathcal B_s f|\le M(s^3+s^2h)/6,\qquad
 |\mathcal W_s f|\le M s^3(1/6+1/4).
\] The kernel Hessian bound and homogeneity in \(y\) give
\(|f_a(y)|\le Chs^2|y|\) even at collinearity.

Whenever \(1/2\le |y|\le2\) and the correlations for \(0\le t\le h\)
stay a fixed absolute distance from \(\pm1\), directional derivatives in
\(y\) satisfy \[
\begin{aligned}
 |f_a(y)|&\le Chs^2|\Pi y|^2,\\
 |\partial_z f_a(y)|&\le Chs^2(|\Pi y|\,|\Pi z|+|\Pi y|^2|z|),\\
 |\partial_z^2 f_a(y)|&\le Chs^2(|\Pi z|^2+|\Pi y|^2|z|^2).
\end{aligned}                                                             \tag{S.83}
\] Indeed \(J(q)=q^2 j(q)\) with \(j\) smooth on the compact correlation
interval. Write \(K(x,y)=\mu^2(x\cdot y)^2 j(q)/(|x||y|)\),
\(x=e_a+tn\). After three \(t\) derivatives each surviving numerator
factor from \((x\cdot y)^2\) is either \(x\cdot y\) or \(n\cdot y\),
bounded by \(2|\Pi y|\). Each \(y\) derivative may replace one by a
factor bounded by \(2|\Pi z|\). Derivatives of the remaining smooth
factor are bounded for unit increments by the chain rule for norms and
inner products, uniformly in dimension. Apply the functional bounds with
the supremum of the third \(t\) derivative and use \(2ab\le a^2+b^2\)
for the mixed product in the last estimate.

For two centred tests at distinct axes \(a,b\) with slopes \(sn,tm\) the
pairing is bounded in modulus by \[
 Ch^2s^2t^2\big((n\cdot e_b)^2+(m\cdot e_a)^2+(n\cdot m)^2\big).
\] Indeed the correlations are at most \(2h+h^2\) in modulus. Apply the
functional bounds successively to \(K(e_a+\xi n,e_b+\eta m)\), using its
derivative of order three in each variable. The two numerator factors
are copies of \[
 \xi(n\cdot e_b)+\eta(m\cdot e_a)+\xi\eta(n\cdot m).
\] Each copy and all its derivatives on \([0,h]^2\) are bounded by the
sum of the three absolute inner products. Squaring this bound gives the
claim.

Write \(\sum_{a,i\in N_a}\) for \(\sum_a\sum_{i\in N_a}\). Define \[
 V_N=\sum_{a,i\in N_a}p_i v_i v_i^T,\quad
 D_A=\sum_a A_a e_a e_a^T,\quad H_0=D_A+V_N=\sum_{a,i\in N_a}p_i s_i^2\Pi_i ,
\] where \(\Pi_i\) projects onto \(\operatorname{span}(e_a,v_i)\) for
\(s_i>0\) and zero slopes are omitted from the projection sum. By
(S.79), \(V_N\preceq V\) and \(A_a\le E_a\) give
\(\|H_0\|_F\le C\delta\). Summing the cross bound with weights
\(p_i p_j\) and extending the nonnegative sums to all pairs gives at
most \[
 Ch^2\big(2\operatorname{tr}(V_N D_A)+\operatorname{tr}(V_N^2)\big)
 \le Ch^2\delta^2 .
\] For example the first trace sums \(p_i(v_i\cdot e_b)^2 A_b\) over
near rows \(i\) and all \(b\). The bound also holds with extra factors
\(\omega_a/R_a,\omega_b/R_b\) by (S.81). The diagonal blocks for
\(\bar T_a\) have joint norm at most \(U+C\|A\|_2/\sqrt h\) by (S.82).
For \(\bar W_a\) use contraction under centring and (S.82). Taking
square roots gives \[
\begin{aligned}
 \left\|\sum_a\bar T_a\right\|_2&\le U+C(\epsilon+h)\delta,\\
 \left\|\sum_a\omega_a\bar W_a/R_a\right\|_2&\le 0.51 U/(1-\epsilon)+Ch\delta .
\end{aligned}                                                             \tag{S.84}
\]

We next prove \[
 \left|\sum_a\left\langle\bar T_a,\,
 g-\sum_{i\in I_a}p_i\phi(e_a+v_i)+\omega_a\phi(e_a)\right\rangle\right|
 \le Ch\delta^2 .                                                         \tag{S.85}
\] The rows in \(I_*\) have angular separation at least
\(\arctan h_0-\arctan(h_0/2)>0\) from both signs of each test direction
\(\widehat{e_a+tn}\), \(0\le t\le h\). By (S.83) their total
contribution is at most \(Ch\operatorname{tr}(H_0 V_*)\le Ch\delta^2\)
in modulus.

For each near test \(i\in N_a\) with \(s_i>0\) use \(f_a\) for its
pairing, and consider a cap \(b\ne a\). Expand \(f_a(e_b+v_j)\) at
\(e_b\) through degree one. The correlations along the segments are
bounded by \(h+h_0+hh_0\). After summing on \(I_b\) and subtracting the
teacher, the constant and linear terms are \[
 (P_b-\omega_b) f_a(e_b)+\partial_{Z_b} f_a(e_b).
\] Put \(d_b=e_b^TH_0 e_b\). The total constant term is bounded by
\(Ch\sum_b d_b|P_b-\omega_b|\). For each remainder, (S.83) and
\(|\Pi_i(e_b+\xi v_j)|^2\le2|\Pi_i e_b|^2+2|\Pi_i v_j|^2\) for
\(0\le\xi\le1\) give the bound \[
 Chs_i^2\left(|\Pi_i v_j|^2+|\Pi_i e_b|^2 s_j^2\right),
\] since \(s_j\le1\). Summation with weights \(p_i p_j\) gives at most
\[
 Ch\left(\operatorname{tr}(H_0 V)+\sum_b d_b E_b\right).
\] Both estimates are at most \(Ch\delta^2\) by (S.79) and
\(\|d\|_2\le\|H_0\|_F\).

The linear term vanishes by reflection. This proves (S.85).

\paragraph{Control of the triangles by the residual}

On its own cap the near sum minus teacher equals \[
 Q_a+(R_a-\omega_a)\phi(e_a)+D\phi(e_a)M_a .
\] In the pairing with \(\bar T_a\), the other rows in \(I_a\) and the
last two explicit terms contribute in total at most \[
 C\sum_a\left[h A_a(B_a+|R_a-\omega_a|)+A_a|M_a|\right]
 \le C(h+\epsilon^2)\delta^2 .
\] Indeed use \(|f_a(y)|\le Chs_i^2|y|\) and the derivative pairing
after (S.82). Then \(|R_a-\omega_a|\le |P_a-\omega_a|+B_a\), and
\(h\|A\|_2\|P-\omega\|_2\le Ch\delta^2\) by (S.79). The remaining
products pair \(\|A\|_2/\sqrt h\) with \(h^{3/2}\|B\|_2\) and
\(\sqrt h\|M\|_2\) in (S.81). Replacing \(\bar T_a\) by \(Q_a\) against
\(Q_a\) changes the sum by at most \(C\epsilon\delta U\) by (S.82).
Combining (S.84), (S.85) and Cauchy-Schwarz yields \[
 U^2\le\left\|\sum_a\bar T_a\right\|_2\delta+C\epsilon\delta U+C(h+\epsilon^2)\delta^2
 \le (1+C\epsilon)\delta U+C\epsilon\delta^2 .
\] If \(U>\delta\) divide by \(U\). In all cases
\(U\le(1+C\epsilon)\delta\).

Here all series of positive terms can be integrated by monotone
convergence. Other pairings are absolutely integrable by bounded slopes
and finite mass. We have used no constraint on the mean.

Set \(x_i=e_a+v_i\), \(\lambda_i=p_i/R_a\) on \(N_a\) and put \[
 H_a=\sum_{N_a}\lambda_i[\phi(x_i)-D\phi(x_i)v_i/2],
 \quad G_a=\sum_{N_a}\lambda_i\phi(x_i),\quad
 \gamma_a=(\mu-\mathbb E H_a)/\mathbb E G_a .
\] By reflection \(M_a=0\), so \(\bar H_a-F(e_a)=\bar W_a/R_a\)
directly. Since \(\mathbb E G_a\ge\mu\),
\(\mathbb E D\phi(x_i)v_i=\mu s_i^2/|x_i|\) and \(|x_i|-1\le s_i^2/2\),
we have \(|\gamma_a|\le C A_a/R_a\). Hence
\(\|\omega\gamma\|_2\le C\epsilon\delta\). The covariance of the near
directions weighted by \(\lambda_i\) has bounded operator norm by (S.79)
and the lower bound on \(R_a\). Using \(J(q)\le bq^2\) and twice a
product bounded by the sum of squares gives
\(\|\sum_a\omega_a\gamma_a\bar G_a\|_2\le C\|\omega\gamma\|_2\). Thus
\(H_{\rm app}=\sum\omega_a(H_a+\gamma_a G_a)\) has exactly the
axes\textquotesingle{} mean and by (S.84) differs from the axis target
by at most \[
 [0.51(1+C\epsilon)/(1-\epsilon)+C\epsilon]\delta\le .7\delta .
\] Choose \(\epsilon\) first, then the common scale range and the small
threshold on \(\delta\). These choices use only \(\kappa\).

For an oriented row put \(w_i=|z_i|z_i\), so its output is \(\phi(w_i)\)
and the derivative of \(z_i\mapsto w_i\) is
\(J_i=\sqrt{r_i}(I+u_i u_i^T)\). Use \[
 d_i=\omega_a\lambda_i[(1+\gamma_a)x_i-v_i/2]\quad(i\in N_a),\qquad
 \Delta_i=J_i^{-1}(w_i-d_i)
\] with \(d_i=0\) elsewhere, zero variation at zero and reversed signs
on reversing orientation. Since \(w_i=p_i x_i\) on near rows and
\(D\phi(x_i)x_i=\phi(x_i)\), this realizes student minus
\(H_{\rm app}\). The near squared cost is at most \[
 C\sum_{a,i\in N_a}r_i[(R_a-\omega_a)^2+\gamma_a^2+s_i^2]\le C(\delta^2+\sum_a A_a)
\] by \(\|J_i^{-1}\|\le r_i^{-1/2}\), \(\lambda_i\le C r_i\) and (S.81)
with \(h\) bounded below. Elsewhere \(\Delta_i=z_i/2\). For the full
estimate the total cost is therefore at most \(Ck\) by
\(S_f\le A_{\rm tot}+e\). Returning to normalized features and pairing
with the actual residual gives at least \(.3 e^2+\tau c\), proving the
first full estimate. With no learned axes take the radial direction on
every row.

\paragraph{Moving the small projections}

Return to the notation of Lemma 2. In auxiliary dimension the near cost
is \(C(w^2+Q)+o(1)\) since \(\sum A_i\le C Q\). The projection onto a
learned axis is unchanged by spreading. The finitely many possible
scales allow passage along a subsequence.

Off the caps but with \(|z|>\sigma\) (\(z\) the projection on \(I\)),
use the original radial direction giving the whole row. Its cost is at
most \(C_\sigma Q\), since outside the caps every \(1-z_i^2\) is bounded
below by a fixed constant by (S.81)\textquotesingle s \(h_{\min}\). On
\(|z|\le\sigma\), for a small fixed \(\sigma\), use the angular
direction changing \(z\) at speed \(z/2\) and the remaining coordinates
by \(-|z|^2 u_{I^\perp}/(2(1-|z|^2))\). Its squared cost is at most
\(C Q\). In the projected version this realizes exactly the quadratic
tensor there. At degree \(2j\ge4\) the error is \(1-j\) times the tensor
of these rows. Its norm before multiplication is at most
\(\sigma^{2j-2}(\sum_i(\int_{|z|\le\sigma}z_i^2dM)^2)^{1/2}
\le C\sigma^{2j-2}w\), by the double integral of \((z\cdot v)^{2j}\) and
reflections. Thus the error costs \(C\sigma^2 w\) by the kernel series.
Choose \(\sigma\) so this norm is at most \(.1w\). In the auxiliary
problem the centred residual pairs with the realized direction before
the angular change to at least \(.3\) times its squared norm. The
difference caused by the change converges to the projected pairing error
just bounded. The squared row cost after the change is at most
\(C_\sigma(Q+w^2)+o(1)\) and the gradient norm tends to \(g\) by the
auxiliary estimate. Cauchy-Schwarz gives (S.76) for the centred problem.

In the mean-retaining version use the same angular direction. The
omitted mean pairing is \(c_0\) times the mass of \(|z|\le\sigma\),
whereas the original pairing contains \(T_0 c_0\). Indeed pairing the
residual with student minus the axis approximation gives at least
\(.3w^2+T_0 c_0\) before the angular change. The same proof in the
auxiliary construction pairs the actual mean error separately and passes
to the limit by the convergence above. This mass differs from \(U\) by
\(\le C_\sigma Q\), since \(1-F\le |z|^2\) there, and elsewhere
\(F\le C\sum z_i^2(1-z_i^2)\) when \(|z|>\sigma\) (split at
\(\max z_i^2=1/2\)). This proves (S.76) for the mean-retaining
projection too.

For (S.77) and the remaining full estimate use the following argument
with \(w\) also denoting \(e\) and \(c_0\) denoting \(c\) in the full
case. The quadratic tensor gives bounded covariance and Cauchy-Schwarz
gives \(|h|\le Cw\). Along a great circle let \(v\) be the source dot
product. Since \(v''=-v\), differentiating three times on \(|v|\le1/2\)
costs \(C(v^2+v'^2)\). Elsewhere the Lipschitz Hessian formula (S.6)
gives that bound a.e. since \(v^2\ge1/4\).

Integration uses the two covariance quadratic forms, with the projected
sources tested only along the test subspace. Second differences bound
the spherical Hessian by \(C(w/s^2+s)\) at step \(s=w^{1/3}\) when
\(w>0\). At \(w=0\) the field vanishes identically. The cap pair above
square \(1/2\) has mass \(\ge B_i-2D_i\), and integrated squared angle
\(O(D_i)\). Pole stationarity and Cauchy-Schwarz give (S.77) with the
local cap gradient \(g_i\) in its first inequality. Indeed
\(bt^2-J(t)\ge(t^2-t^4)/24\), so the \(w^{1/3}D_i\) term absorbs and
\(a_i-B_i\le c_0/b+Cg_i\).

Here \(g_i\) uses only that cap pair in the gradient integral. Finally
\(\sqrt{Q+w^2}\le C p^{1/4}\sqrt w\) proves the centred rate.
\(\square\)

For the full dissipation \(D=-E'\) we will use

\[
 \sqrt{D_r}\le\sqrt D+C\sqrt{B_W}.                              \tag{S.86}
\] Indeed the omitted centred potential and gradient are bounded
pointwise by \(C|u_W|^2,C|u_W|\) by (S.5). Also \(E^r\) can increase
from any previous value by at most \(C B_W\) at the endpoint by (S.7).
In particular all these errors are exponentially small at distances
\(\gtrsim x\) from the next date. For use over a long plateau,
\(\int\sqrt{B_W}=O(1)\) up to the next start by (S.63) with sufficiently
large \(F\) and (S.10) far away. This use only concerns
\textbf{previously completed} transitions.

\subsection{Recovering polynomial accuracy on long gaps}

Fix a requested energy exponent \(V\). At date \(i\) require attainment
with \[
 V_i=\max(V+2,V_{\rm input}(i+1)),\qquad
 v_{i+1}=\min(V_i,\lfloor F_{i+1}\rfloor) . \tag{S.87}
\] Use zero for the missing final input and take both entries of each
minimum large enough for the next restart. At an ordinary date with at
least \(H^{100}\) lines remaining including the present group use (S.18)
with \(V_0=V_i\). Its last-half choice lies after the date. Otherwise
use the small transition above, with \(\lambda=1\). Increase its entry
time to the date if earlier, using (S.7) with exponentially small
waiting trace. Work inductively, enclosing previous windows through
their attainment times in the strips used for (S.61). Choose \(U\)
covering all start-to-entry lengths. In the next calculation \(V\)
denotes \(V_i\), and \(c=S_f-A_{\rm tot}\) denotes the signed mean
error.

For a small group measure from this entry for \(T_x=x^{3/4}\) units. All
later traces are \(O(e^{-c_6 x})\) there by (S.10), the product cut and
the persistent exceptional bound. Thus \(e\le e_0\) by (S.7) throughout.
If \(E^r>k^{-V}\) throughout, (S.78), (S.86) imply \[
 \tau\int_{\rm entry}^{\rm entry+T_x} c
 \le C k\sqrt x-c_7 k^{-V}T_x .                               \tag{S.88}
\] Indeed the integral of actual dissipation from \(t_b=\eta x\) onwards
is \(O(k)\) since \(S-A_{\rm tot}=O(1)\) there and the covariance bound
on the initial interval gives centred loss \(O(k)\) (student squared
norm \(\le b S N_{\rm full}\)). Use Cauchy-Schwarz on the interval. This
already rules out \(\tau=0\).

For \(\tau>0\) we give a lower bound on the same integral. On every
interval from an earlier entry until its next start, the reduced norm
stays below \(e_0\) by monotonicity and the waiting-trace estimate
above. In using (S.63) here it suffices to start that estimate after the
high accuracy time. Before that time use (S.10) with date separation.
The same smallness holds on the first plateau from \(t_b\) to the first
start.

At \(t_b\) the nonconstant forcing in the logistic carrying capacity is
exponentially small by (S.10) and the covariance bound, also throughout
\([t_b/2,t_b]\) after the initial band entry. Damping \(ck\) gives
exponentially small \(|S-A_{\rm tot}|\) there at \(t_b\). The student
centred norm squared is \(\le b S N_{\rm full}\). Now apply (S.7) and
(S.63). Thus by (S.78), (S.86), on the union of these plateaus and the
current interval, \[
 \int c_+ \le Ck\sqrt x,\qquad
 \int \max_{i\ {\rm learned}}(a_i-B_i)_+\le Ck\sqrt x .           \tag{S.89}
\] Each of these intervals has unused weight at least one. Up to and
including the present date there are at most \(q\) such intervals,
counting the initial plateau as well, since a further group remains.
Include the current entry even if it is later than the date. The
intervening start-to-entry intervals cost \(O(k^{U+1})\) in these bounds
by \(S=O(k)\).

Use initial labels with \textbf{every teacher mark} in
\([-e^{-Q},e^{-Q}]\), \(Q=C_8 k^2\sqrt x\) with \(C_8\) sufficiently
large, and complementary length within the tolerance in (S.8). Their
probability is at least \(\exp(-2kQ)\) by the normal density and
independence. At \(t_b\) their squared length is \(\gtrsim k\). Indeed
the initial angular and log multiplier comparison on small teacher marks
uses only the teacher projections and the covariance bound.

Equivalently integrate the log of length squared relative to \(S\),
whose student error is \(O(Sd^{-1/2})\) and teacher error bounded by
\(C(|u_{\rm teach}|^2+N_{\rm full}/S)\) times a constant depending only
on \(R\) with a factor \(k\) allowed in the last term. (S.10) makes the
first term exponentially small. The integrals are \(o(1)\) by the
initial estimates. Complementary orientation is immaterial.

Each teacher ratio to true complement stays \(\le e^{-Q/2}\) through the
endpoint. Up to its date use (S.10) with its own mark. After the date
use (S.8) in the form \[
 (\log |u_i/y|)'\le a_i-B_i+C|u_i|^2+CS/\sqrt{d-k}.
\] The positive linear part from its date on is bounded in integral by
(S.89) plus \(O(k^{U+1})\) (a coordinate whose date has passed but which
is not yet counted as learned lies in a start-to-entry interval). The
remaining integral is \(o(1)\) under the asserted bound. This proves the
bound by first contact. On these labels the full potential is
\(c+O(k^2e^{-Q}+k/(d-k))\) by diagonal covariance. Their total mass at
the endpoint is therefore at least \[
 c_9 k\exp\left(-2kQ-4\int_{t_b}^{\rm entry+T_x}c-o(1)\right).
\] It is at most \(Ck\). Apply (S.89) on the preceding portion to
conclude \[
 \int_{\rm entry}^{\rm entry+T_x}c\ge -C k^3\sqrt x .
\] This contradicts (S.88) for \(B>4(V+6)\) since \(\tau\le Ck\). The
small labels are used only in the continuum. Sampling them is
unnecessary.

Work backwards. For each required ordinary output choose its own horizon
exponent first and then its cut and input exponents, so its required
input fixes a preceding output. For small groups the mark bound \(k^2\)
and \(\lambda=1\) remove \(C_B+3B\) from the incoming chord estimate.
Thus choose all long input exponents before \(B\). Retain the choices
for each pattern until a common bound is needed. Take a common \(U\)
covering the durations from start to entry, counting the subsequent
\(x^{3/4}\) intervals separately. Choose \(B>4\max(U+10,\max_i V_i+6)\)
over the finitely many patterns. This proves the long continuum
assertion. For exact fit fix this construction with \(V=2\). From now on
use this fixed \(B\).

\subsection{Motion of the projection defect}

\textbf{Lemma 3 (motion of the defect).} In the projected problem with
mean, assume the hypotheses of Lemma 2 with \(w\le w_{\rm loc}\)
sufficiently small throughout. Then under the flow of \(h+\lambda F\)
with angular and log mass rate errors bounded by \(\epsilon_1\) (angular
error in norm), one has \[
 Q_*'\le C(g+|c_0|+|\lambda|)Q_*+C\epsilon_1 S_f .
\tag{S.90}
\] Here and in (S.90), \(g\) refers to \(h\) alone. The function \(Q_*\)
is obtained by integrating squared spherical distance to the nearest
signed pole or the set \(z=0\), truncated at \(\delta^2\) for a small
fixed angle \(\delta\). Indeed \(Q_*\asymp Q\) by splitting into the
caps, the region \(|z|\le\sin\delta\), and the rest. The estimate holds
a.e. in time.

\emph{Proof.} Write \(J_i=J(z_i)\), \(h_i=h(e_i)\),
\(A_i=\int J(v_i)dM/b\). Then \[
 h=c_0+\sum (h_i-c_0)J_i/b+W_*,\quad
 W_*=\int\left[\mathbb E_\pm J(\sum\pm z_i v_i)
                      -\sum J(z_i)J(v_i)/b\right]dM .
\tag{S.91}
\] Here and below \(\mathbb E_\pm\) averages independent signs. The
mixed terms in the power series are nonnegative. The pure difference
\(J(st)-J(s)J(t)/b\) is \(b\) times the covariance of \(s^{2j},t^{2j}\)
with probabilities \(\eta_j/b\) from the kernel series, for
\(0\le s,t\le1\). Keeping the pair \(1,2\) bounds it below by
\(c s^2(1-s^2)t^2(1-t^2)\). In particular
\(W_*\ge c\sum z_i^2(1-z_i^2)D_i\).

We record the derivative version. For \(s\) sufficiently small the
derivative in \(s\) of the pure difference is at least
\(c s t^2(1-t^2)\), since \(2j s^{2j-1}\) decreases with \(j\) and the
pair \(1,2\) suffices. For \(s\) sufficiently close to one it is at most
\(-c t^2(1-t^2)\). To prove the latter, divide the derivative by
\(\arcsin s\). The result is the difference of the expectations of
\(t^{2j}\) with probabilities proportional to \(j\eta_j s^{2j}\) and to
\(\eta_j\). At \(s=1\) all upper tails from index \(l\ge2\) of the first
distribution strictly dominate those of the second. For \(s<1\) the
differences of the two probability masses have signs \(-,+,-\) in
successive blocks for \(s\) close to one (use unimodality of
\(j s^{2j}\) and continuity at indices 1 and 2, or a fixed larger
index). Thus differences of upper tails start positive and can change
sign only once, to negative. Their sum weighted by \(t^{2(l-2)}\) need
not stay positive as \(t\uparrow1\) by this sign argument alone. For a
uniform bound, at \(t=1\) this sum equals the difference of the means of
\(j\), positive and tending to infinity as \(s\uparrow1\) by
\(J''(s)=(1-s^2)^{-1/2}\) and the kernel series. Remove half the
positive difference at \(l=2\). The remaining sum at \(t=1\) is still
positive, hence also for every \(t<1\) by the one sign change. Summation
by parts gives the asserted bound.

The mixed part is increasing on moving away from \(z=0\) at fixed
direction. It also has nonnegative derivative on moving away from a pole
through a sufficiently small angle \(r\). Here are details for the
latter fact. Put \(z_i=\cos r\) at the distinguished axis,
\(z_{-i}=\sin r\,v'\) with \(|v'|\le1\). Condition on the other signs
and put \(a=|v_i|\cos r\), \(d_1=|\sum_{j\ne i}\pm v'_j v_j|\sin r\).
The terms involving only the other axes have increasing mixed part. The
remaining mixed part is \[
 [J(a+d_1)+J(a-d_1)]/2-J(a)-J(d_1).
\] For \(|v_i|\le .9\) its derivative is nonnegative for small \(r\) by
the series, since the terms are positive multiples of
\(a^{2l}d_1^{2m}\), \(l,m\ge1\). The adverse derivative is at most
\(C\tan r\,a^2d_1^2\) by absolute convergence with \(a+d_1\le .95\), and
the pair \(l=m=1\) supplies \(c\cot r\,a^2d_1^2\) in the positive
derivative. The same proof works up to any fixed \(|v_i|<1\). For
\(|v_i|\) sufficiently close to one let \(D=1-a\),
\(P=\arcsin(a+d_1)-\arcsin(a-d_1)\) and
\(N=\arcsin(a+d_1)+\arcsin(a-d_1)-2\arcsin a\). Then \[
 0\le N/P\le(\sqrt2-1)d_1/D,\qquad
 2\arcsin(d_1)\le .05 P
\] when \(d_1>0\). Indeed in the ratio of upper to lower half integrals
of \((1-t^2)^{-1/2}\) about \(a\), dropping the decreasing factor
\((1+t)^{-1/2}\) can only increase the ratio. For the remaining factor
the ratio of difference to sum is
\((2-\sqrt{1+v}-\sqrt{1-v})/(\sqrt{1+v}-\sqrt{1-v})\),
\(v=d_1/D\in(0,1]\). Dividing by \(v\) gives
\(2/[(2+\sqrt{1+v}+\sqrt{1-v})(\sqrt{1+v}+\sqrt{1-v})]\) by
rationalization, at most \(\sqrt2-1\). The second inequality follows by
taking \(D\) small. Since \(a\tan^2 r/D\le (1+\cos r)/\cos r\), the
derivative \([d_1\cot r(P-2\arcsin d_1)-a\tan r\,N]/2\) is nonnegative.
Zero and endpoint cases follow by continuity.

It follows from (S.77), (S.91) that outside all pole caps
\(h\ge-C(g+|c_0|)\), absorbing \(Cw^{1/3}D_j z_j^2\) by the pure terms.
In the \(i\)-cap the same bound holds with an extra \(-Cw^{1/3}D_i\).
Moreover \(h_i\le C(g+|c_0|)\) since in that cap
\(h\ge h_i J_i/b-C(g+|c_0|)\) by absorption on the other axes, and the
cap has mass bounded below for small \(w\) by the tensor estimates.
Average there. Hence the outward radial derivative in the cap is at
least \(c r D_i-Cr(g+|c_0|)\) by the derivative bounds, absorbing the
negative contributions of the other axes with their own pure terms. At
\(z=0\) use \(z=\sin r\,v'\) with \(|v'|=1\) to get the same estimate
without \(c r D_i\). The field \(\lambda F\) costs \(C|\lambda|\) in
value and \(C|\lambda|r\) in radial derivative there and in the caps.
Differentiate the truncated distance squared times mass using (S.4). The
adverse \(Cw^{1/3}D_i r^2\) from the mass rate is absorbed by the
restoring derivative. The truncation boundary permits either derivative
a.e. This proves (S.90) for \(Q_*\). \(\square\)

The radial derivative estimates also apply with zero mean in the centred
projected problem, by the identical expansion with \(c_0=0\).

\subsection{A plateau with a mass discrepancy}

\textbf{Proposition 4.} Let \(p=k-O(H^{101})\), \(1\le\tau\le H^{102}\).
Use the projected problem with mean, learned weights
\(1\le a_i\le R_0\), and constant target \(\tau\). Suppose the
reflection symmetries of Lemma 2 hold, \(S_f\le Ck\), and errors in the
field and angular velocity on the moving labels are exponentially small
in \(x\), allowing also an exponentially small mass with bounded rates.
For every fixed \(V\) there is \(L\) such that if initially \[
  e+Q\le H^{-L},\qquad c_*\le U\le H^{104}
\tag{S.92}
\] where \(e\) is the residual norm and \(c_*>0\) is fixed, then by time
\(kH^{10}\) there is a point with \(e\le H^{-V}/\sqrt k\). The constant
\(c_*\) can be any fixed positive number along a subsequence, affecting
the onset only. The bounds in the proof apply on prefixes. The endpoint
requires the stated duration.

\emph{Proof.} The following decomposition removes the slow scalar mode.
Put \[
 \lambda=b(U-\tau)/(p+b),\qquad
 a_i'=a_i-\lambda/b,\qquad T_0=U .
\] Use \(w,h,c_0,g\) of Lemma 2 with these modified data. The true field
is \(h+\lambda F\). The feature representing \(F\) is the constant one
minus the sum of the centred pole features divided by \(b\). Its squared
norm is \(1+p/b\). Orthogonal projection gives \[
 e^2=w^2+(1+p/b)\lambda^2,\quad
 \sum_{i\in I} h(e_i)=(p+b)c_0,\quad
 |c_0|\le Cg/\sqrt k+C w^{1/3}Q/k .
\tag{S.93}
\] For the last bound sum the cap proof of (S.77) with the local \(L^2\)
field norm on each disjoint cap. Here \(|\lambda|\le C H^{104}/k\) on
the tests below, so \(a_i^\prime\in[1/2,2R]\). The adjusted target has
mean \(\sum a_i+\tau+\lambda\) and \(h(e_i)\) agrees with the original
pole field. Indeed \(U-\tau=(1+p/b)\lambda\) and \(F(e_i)=0\). The
gradient of \(w^2/2\) is the one given by \(h\), since the removed
component is orthogonal. Write \(v\) for this gradient and \(v_F\) for
the gradient of \(U\). We have \[
 \|v_F\|^2=4U+O(Q),\qquad
 |\langle v,v_F\rangle|\le
 C(\sqrt Q\,g+w^2+U|c_0|).
\tag{S.94}
\] Indeed \(F(1-F)+|\nabla_s F|^2\le C\sum z_i^2(1-z_i^2)\) by Taylor at
the poles and at zero and the bounded field derivatives of the pole sum
by (S.6) and the covariance bound. Outside \(|z|\le\sigma\),
\(\int F^2\le C_\sigma Q\) on that region. Inside replace \(F\) by 1 for
the radial pairing at cost \(C\sqrt Qg\). The centred radial integral
there is bounded by \(C\sqrt Qg+Cw^2\) by the angular replacement in
Lemma 2. Its mean term costs \(C U |c_0|\) since \(F\ge1-\sigma^2\)
there. This proves (S.94).

We give powers to clarify the bootstrap. Increase \(V\) to at least 200.
Test \(Q_*\le H^{-M}\) with \(M>10V+5000\), \(c_*/2\le U\le 2H^{104}\)
(decrease \(c_*\) to at most \(1/2\)), and \(w\le H^{-M}\), taking
\(L>3M\). All exponentially small errors in derivatives of scalar
functionals below are denoted by \(\zeta\), bounded by \(e^{-c x}\) with
a possibly decreased \(c>0\). This follows by Cauchy-Schwarz in rows and
bounded fields, with polynomial factors in \(k\). Put
\(w_0=H^{-2V-500}/\sqrt k\). When \(w\ge w_0\), (S.76), (S.93),
\(Q\le C H^{-M}\) yield \[
 w^2\le C H^{-M/2}g .
\tag{S.95}
\] In fact the mean error in (S.76) is bounded by
\(C(|c_0|+Q)(g/\sqrt k+Q/k)\) with \(|c_0|\le w\). The \(1/k\) term is
\(o(w_0^2)\). On the entire test interval, by (S.93), (S.94) and
\(|\lambda|\le C H^{104}/k\), \[
 (w^2/2)' \le -g^2+C H^{104}k^{-1}
 (H^{-M/2}g+w^2+H^{104}(g/\sqrt k+H^{-M}/k))+\zeta .
\] Thus for \(w\ge w_0\) it is at most \(-g^2/2\) by (S.95), since
\(g\ge c H^{M/2}w_0^2\). Below \(w_0\) this gives
\((w^2/2)'\le-g^2/2+C H^{210}(H^{-M}/k^2+w_0^2/k)+
C H^{420}/k^3+\zeta\). In particular \(w\) cannot cross \(w_0\) upwards.
Above it the path integral of \(g\) costs at most
\(C H^{-M/2}\log(2/w_0)\) by (S.95) and the energy derivative, and the
time to reach it is at most \(C H^{-M}w_0^{-2}\) if available. Below it
integrate the last bound over at most \(kH^{10}\) and use
Cauchy-Schwarz. This gives on every prefix \[
 \int g\le C H^{1-M/2}+O(H^{-2V-300}),\qquad
 \int |c_0|=o(1).
\tag{S.96}
\] The second assertion follows from (S.93). More explicitly, on the
part below \(w_0\) the four polynomial contributions after taking square
roots are \(O(H^{-2V-495}+H^{115-M/2}+H^{-2V-385}+H^{220}/\sqrt k)\).
The equation \(U'=-\lambda\|v_F\|^2-\langle v_F,v\rangle+O(\zeta)\) has
integrated absolute forcing off the first term \(\le H^{-2V-150}\) by
(S.94), (S.96) and Cauchy-Schwarz in rows. The first term points to
\(\tau\), giving strict improvement of the \(U\) test. Indeed
\(\sup\|v_F\|\le CH^{52}\), so the integrated absolute perturbation is
at most \(CH^{52}\int g+O(kH^{10}e^{-cx})\). Divide by \(U\) and
differentiate \(|\log(U/\tau)|\) to get \(\int|\lambda|\le C_1\log H\)
by \(\|v_F\|^2/U\ge3\). Here \(C_1\) is absolute for sufficiently large
\(H\) even if \(c_*\) is small. Indeed the initial absolute logarithm is
at most \(104\log H+|\log c_*|\) and dividing the integrated
perturbation by \(c_*/2\) still gives \(o(1)\) for each fixed \(c_*>0\).
Hence (S.90) improves the defect test for \(L>3M+C C_1+10\). The \(w\)
test improves by the derivative bounds. This closes by continuity. At
time \(kH^{10}\) the scalar equation with damping \(\ge c c_*/k\) gives
\(|U-\tau|\le H^{-2V-140}\), and \(w\le w_0\). Use (S.93). This proves
Proposition 4. \(\square\)

We justify the projection in the application \(kH^{C_*}\le x\le k^B\)
when a further group remains. Take \(I\) all learned lines through the
current date. On the first \(kH^{10}\) units after a transition we are a
fixed fraction of \(x\) before the next date, choosing \(C_*>12\).
(S.10) on the Gaussian cut bounds later ratios by \(e^{-c x}\). Off span
the covariance norm is at most \(S_f/(d-k)\) by rotation. Thus omitting
the outside dot product costs \(e^{-c'x}\) in values uniformly by
Cauchy-Schwarz, and in spherical gradients by first differences using
bounded second derivatives. The lost squared norm is bounded by the
difference of the two student double integrals, also exponentially
small. Add back the later centred teachers on the good labels with
exponentially small value and gradient. The product cuts used below have
exponentially small bad mass even after evolution. On such plateaus the
bounded field and \(S_f=O(k)\) follow independently from (S.7),
monotonicity, the quadratic tensor and the covariance estimate above,
because the entry reduced loss is small. The lifted flow is evaluated on
actual labels, without projecting their dynamics.

\subsection{\texorpdfstring{Repeated small transitions when
\(kH^{C_*}\le x\le k^B\)}{Repeated small transitions when kH\^{}\{C\_*\}\textbackslash le x\textbackslash le k\^{}B}}

\paragraph{From reduced accuracy to a start}

Use \(t_a=x/(2a)\).

The following preparation uses the full mean-replaced residual, with no
conditional projection in measuring its norm. Write \(N=na+\tau\) for
the remaining weight at a small date (\(n\) lines of weight \(a\),
\(\tau\) later weight). All remaining groups are small, so
\(1\le N\le H^{102}\). Fix an input exponent \(D\) as large as required,
and take \(t_s=t_a-F_0 H/a\) with \(F_0\) large depending on \(B\) and
the desired errors. Suppose at some earlier time on this plateau the
residual norm was \(\le H^{-V}/\sqrt k\), with \(V>10D+100\). We need
the following data at \(t_s\).

\begin{itemize}
\tightlist
\item
  On the original labels separate old signed classes, a principal class
  and a bad class. Old classes have total absolute pole mass error,
  integrated squared chord to their respective poles, and maximum chord
  all at most \(H^{-D}\). The principal class has mass \(N+O(H^{-D})\)
  and old projection at most \(H^{-D}\) in length. The bad class has
  mass at most \(H^{-D}\).
\item
  For every class the mass law in the arriving Gaussian marks \(q\) is a
  constant times standard normal law up to relative \(O(k^{-10})\) on
  the cut. For every label on it, with \(y\) true complementary length,
  \[
   u_j/y=k^{-F_0}q_j(1+O(k^{-10}))\quad(j\text{ arriving}).
  \tag{S.97}
  \] In particular \(y=1+O(H^{-2D})\) on the principal class and
  \(y\le1\) everywhere. One can cut further to \(|q|\le H^J\) for any
  fixed \(J>110\), discarding mass \(\le e^{-cH^{2J}}\), including
  across the old classes. This further discard is used only through the
  polylogarithmic transition, choosing \(2J\) larger than its duration
  exponent. At the next plateau use all the labels again.
\end{itemize}

Use the independent product cut described for long gaps with each group
norm at most \(x\) and the complementary tolerance of (S.8). Since
\(k=o(x)\), (S.4) and (S.9) give discarded mass \(O(e^{-c x^2})\) up to
any fixed multiple of \(x\) (the integrated log cost is \(O(kx+x)\)).
This cut is for the comparison, independent of the earlier membership
cuts.

At every \(0\le t\le t_s\) the waiting trace is at most
\(C S_f(t)x^2 e^{-2a(t_a-t)}+O(e^{-c x^2})\). From time one this is
\(\le C k x^2 k^{-2F_0}+O(e^{-c x^2})\). Apply (S.7) from the accuracy
time to any subsequent endpoint through \(t_s\). For (S.97) integrate
(S.8) from zero using the first bound, \(\int S_f\le C(kx+x)\),
nonlinear excess \(\le C x^3 k^{-2F_0}\) and student and complement cost
\(\le C(kx+x)x k^{-F_0}+O(e^{-c x})\). At earlier times replace
\(k^{-F_0}\) in the leading ratio by \(e^{-a(t_a-t)}\).

Compare with all remaining marks zeroed in the same actual field, using
the comparison for (S.61). On the last plateau after the stated
accuracy, the restricted Hessian is \(\le1/8\) by the local second
difference proof, with the centred waiting teachers removed (their
restriction is constant). After a small transition this already holds
from its small-loss exit through that plateau. On earlier large-group
intervals the following accounting suffices. Put strips of width
\(C_B H+C\sqrt k\) on both sides of each earlier date through the last
large hit, large enough to contain activation and hit by (S.58) and the
waiting bound in the ordinary transition. Up to that hit the full field
has bounded spherical derivatives through order two from reset by the
ordinary transition. Before reset use the initial interval and the
covariance bound in Lemma 1, with empty learned set. Off the strips the
integral of the learned restricted Hessian from reset through that hit
is \(O_B(H)+o(1)\). Indeed the pole discrepancy is bounded in Hessian by
\(C\max_{\rm learned}|p_i-a_i|\), and the background by
\(C\max_{\rm learned} b_i+C S_f/(d-k)\) on that restriction, by the
covariance bound in Lemma 1 applied to the restricted second moments.
The assigned chord and tail errors cost \(o(1)\) in integral by the
ordinary transition with sufficiently large assignment exponent. For
each learned group integrate from hit by (S.24), (S.30) as used in the
ordinary transition, summing over the bounded number of groups. Inactive
teacher terms vanish identically on the restriction. On the extension
from the last large hit the same conclusion is (S.64) and (S.60). For
the convolution to the first small start we require a pointwise small
Hessian on the last fixed fraction of the gap. This follows by the
extraction in the next paragraph and (S.7). Strips about earlier small
dates cost \(H^{O(1)}\) in total by the bounded field proved below.
These estimates are used inductively only after completed transitions.

For the first small start use the full-start preparation through (S.64)
with \(F=F_0\). In the middle third of the date gap, at some point the
integrand of (S.64) is \(\le C_B H/x\). The residual norm there is
\(\le C_B\sqrt k H/x+O(k^{-10})\). Centred pole errors use
orthogonality, and the squared centred norm of the background is bounded
by \(b\) times its squared covariance Frobenius norm by the kernel
series, with each learned entry \(\le C_B H/x\), negligible waiting
entries and off-span entries \(\le S_f/(d-k)\). The chord and tail
errors cost \(O(k^{-10})\) by choice of powers. This supplies the
accuracy above if \(C_*>V+3\) and explains the use of a power of \(H\)
multiplying \(k\) in (S.1).

For precision in the comparison use \(\sigma=k^{-C_2}\) in the weighted
comparison as for (S.61). Choose \(C_2\) so \(Ck\sqrt\sigma<1/8\), and
enlarge the strip margins for (S.10) on both paths. Off strips the
coefficient for \(d_{\mathcal I}+\sqrt\sigma l_{\mathcal J}\) in the
weighted comparison is at most the restricted Hessian bound plus
\(1/8\). Inside strips use the distance on all earlier coordinates and
complement and keep the still needed log differences \textbf{weighted by
\(\sqrt\sigma\)}. The distance has coefficient \(O(1)\) there and the
log derivatives cost at most \(Ck\sqrt\sigma\) times distance plus
forcing, by the quotient proof following the full distance comparison.
Thus the extra integrated coefficient through earlier dates is \(o(x)\),
with only polynomial losses at changes of variables. Before reset the
empty restriction has zero Hessian and the constants for \(t\ge1\) in
the quotient argument are \(\le Ck\) by (S.9). Use the unit-interval
proof of (S.61) for the initial error. With \(G\) the norm of the
remaining marks the forcing is \(\le CkG e^{-a(t_a-t)}\). The
convolution in the weighted comparison therefore gives exponentially
small error up to the start of the final fixed fraction of the gap
(integrate the kernel \(e^{(t-s)/4+o(x)}e^{-a(t_a-s)}\)). On this last
fraction the full distance comparison has coefficient \(\le1/8\).
Integrating also the log mass difference gives at \(t_s\) \[
 d_{\rm old}+|\log(r/\bar r)|\le k^{C_3}Gk^{-F_0}+e^{-c x}
 \le k^{-30}
\] by increasing \(F_0\). Here \(C_3\) depends on \(B\) and the fixed
data. All distance estimates use the normalized old plus complement
projection as in the full distance comparison. This proves the required
analogue of (S.61).

For assignment use the reference direction just obtained. The second and
fourth tensor bounds give \(\sum D_i\le C H^{-V}\) on learned axes and
\(\sum|B_i-a_i|\le C H^{-V}\). As in the proof of (S.61), the classes
given by a square \(>1/2\) have summed absolute mass errors and total
squared chord error \(\le C H^{-V}\), and the rest have integrated old
square \(\le C H^{-V}\). These estimates transfer to the reference
measure by the comparison, including the omitted waiting norm by (S.97),
with \(O(k^{-9})\) loss (apply the moment estimates before making the
cut). Retain as assigned only chords below \(H^{-D}/2\), as principal
only old lengths below \(H^{-D}/2\), and put the rest in the bad class.
Markov\textquotesingle s inequality proves the stated errors. The class
decisions and reference masses are independent of all remaining marks on
the product cut, giving the relative law and the last Gaussian discard
by its exponential moment. All classes respect the symmetries.

More explicitly, transfer moments before making class decisions. The
integrated error from normalizing and comparing projections is at most
\(O(k^{-9})\) even summing over axes. On the reference apply
\(|{\bf1}_{t>1/2}-t|\le2t(1-t)\), with squared chord at most \(2(1-t)\)
on the cap. The extra thresholds then discard
\(O(H^{2D-V}+k^{-9}H^{2D})\). The last mark cut costs
\(O(k\,2^{n/2}e^{-H^{2J}/4})\). All labels participate again after this
transition.

\paragraph{Small transition to logarithmic precision}

\textbf{Proposition 5.} Under the preceding start, including the mean
and later ratio estimates, for each fixed \(L\) one can choose \(D\) so
that within \(H^{O_L(1)}\) of the date the reduced norm and \(Q\) for
the enlarged learned set sum to at most \(H^{-L}\). Moreover
\(c_*\le U\le H^{104}\) there for some fixed \(c_*>0\) on a further
subsequence. The field through spherical order two is bounded uniformly.
Only the small norm is needed at the last date.

\paragraph{Reduction and old classes}

\textbf{Proof.} Use \(s=t-t_a\), \(\nu\) all good labels outside the
assigned old classes (including the bad class), \(R_\nu=\int d\nu\),
\(z\) the arriving coordinates, \(y_*=\sqrt{1-|z|^2}\). Use the centred
projected field \(h_n\) of (S.70) on \(\nu\), with norm \(w\) and
gradient norm \(g\) of Lemma 2, \(p=n\). We give the perturbation
estimates since replacing old chords with maximum error times \(k\)
would invalidate the estimate.

Take horizon \(H^T\) from the start, \(T\) sufficiently large after
\(L\), and \(J>T+110\) in the preceding preparation. Use the extra mark
cut throughout this window. Even at bounded log rates its discard costs
\(\le e^{-cH^{2J}}\), decreasing \(c\). Later projections on good labels
cost \(e^{-cx}\) by (S.10), even as ratios to \(y\). Let \(P_i\) be the
old assigned masses, \(\eta_i=P_i-a_i\), \(l=2(A_{\rm tot}-S_f)\),
\(\rho\) the largest assigned chord, \(Z_o\) the integral of the squared
assigned chords, and \(r_o=\int |u_{\rm old}|^2d\nu\). Test \[
 R_\nu\le H^{T+210},\quad
 \rho+Z_o+r_o\le H^{-A},\qquad
 |l|+\max|\eta_i|\le H^{-A/2}
\tag{S.98}
\] where \(A\) is large after \(J,T\) and all fixed clock powers, and
\(D\) large after \(A\). At the start the tiny mean follows from the
reduced norm in the preceding preparation. The reduced energy including
the arriving teachers is \(bna^2/2+o(1)\) by (S.7) and (S.97).
Throughout the window it is at most that plus \(o(1)\) by monotonicity
and later trace. Therefore each new \(B_j\le C\) by the quadratic tensor
bound and permutation symmetry. The other covariance entries are bounded
by (S.98) and the off-span symmetry. This gives bounded fields on the
tests. Test the discard bound simultaneously, decreasing its exponential
constant, so bounded rates strictly improve it.

The old pole star equations (S.68) and (S.69) hold with \[
                 \sum|e_i|\le C(Z_o+r_o)+e^{-cH^{2J}} .
\tag{S.99}
\] Indeed evaluation at a pole costs
\(\int J(u_i)d\nu\le b\int u_i^2d\nu\), and replacing assigned sources
at these tests costs in sum at most \(C Z_o\) by
\(b-J(u_i)\le C(1-u_i^2)\) on the own cap and the quadratic bound
elsewhere. Averaging the actual test within an assigned cap costs its
own mean squared chord times \(C\), since the pole is stationary in
angle and the Hessian is bounded. All \(P_i\) are bounded below. For
discarded mass include its derivative in the centre equation. Hence
(S.69) with this forcing and \(|R_\nu'|\le C R_\nu\) gives
\(Y=\sum|\eta_i|+|l|/2\le H^{2T+220}\), then, apart from the initial
transient detailed below, \(|l|\le k^{-1}H^{2T+230}\), and
\(\max|\eta_i|\le C H^{-A}+O(k^{-1}H^{2T+230})\) by scalar damping. For
the initial transient add \(5H^{-V}k^{-1/2}e^{-ck(t-t_s)}\) to the
centre bound and \(O(k^{-1/2})\) to the leaf bound. In particular
\(\sum\eta_i^2\le Y\max|\eta_i|\).

The error in the field from replacing old sources by their poles is
\(O(Z_o)\) in value by Taylor in the source with bounded spherical
Hessian of the individual kernel and cancellation of the transverse
first moment by reflections. The pole mass error in centred value is
\(\le b\max|\eta_i|\). Projecting \(\nu\) to the new coordinates in the
kernel costs at most \(C\sqrt{R_\nu(r_o+S_f/(d-k)+e^{-cx})}\) in value
by covariance and Cauchy-Schwarz. The difference of spherical Hessians
of the fields is Lipschitz with constant \(O(1+R_\nu)\), independently
of \(k\). For the old sources this follows from the local great circle
third derivative bound and bounded covariance (directional second
differences suffice). For projected sources use the orthogonal lift.
Thus second differences at step \(H^{-A/10}\), and first differences,
give spherical errors through order two \(\le H^{-A/20}\) for large
\(A\) relative to \(T\). By reflection as after (S.36) the angular log
errors, also for each old and off-span coordinate, are
\(\le H^{-A/25}\). Here compare after removing later centred teachers.
On good labels their contribution to old and new log rates is
exponentially small, and in the \(y_*\) average it costs
\(C|u_{\rm later}|^2/y_*^2\) by the kernel bound. Consequently the
value, log mass, angular velocity and divided angular equations of
(S.70) hold to \(\varepsilon=H^{-A/30}\), including on tests from old
classes. In particular old and true complementary moduli divided by
\(y_*\) have absolute log speeds \(\le C\varepsilon\).

The full reduced norm differs from \(w\) by at most \(H^{-A/40}\). For
the old directional error alone, the centred output difference from
collapsing the assigned classes has squared norm bounded by \(C Z_o\).
Pair its field with each actual source minus its pole, using bounded
Hessian and pole stationarity for that difference field. Use
orthogonality for \(\eta_i\), the centre estimate and the student
double-integral difference for \(\nu\) as in (S.72). These estimates
also justify all projections without an assumption on the conditional
rotation of a cut class beyond off-span permutations and reflections.
Since \(|h_n|\le C |z|^2\), \(|R_\nu'|\le C n+C\varepsilon R_\nu\),
strictly improving the mass test. The principal part of \(r_o\) is at
most \(4H^{-2D}R_\nu\) by the divided comparison.

\paragraph{Entry to the local regime}

Use the centred transition argument with \(\lambda=1\) and incoming mass
\(L_b=N\) in place of its \(L\). Put \(K=L_b+n+2\le2H^{103}\). At
\(K\to\infty\) use (S.73) at \(s_0=-F_1\log K/a\) and the diverging case
through its \(K^8\) extension. In (S.73) replace the \(H^{-8}\) error by
\(O(H^{-D})\) and \(k^{-.03}\) by \(O(H^T\varepsilon)\).

Indeed \(y/y_*=1+O(H^{-2D})\) initially on principal labels, and is at
most one on bad labels. In the log ratio to \(y_*\) the pure teacher
excess is \(\le C|z|^2\) and the paired student term is nonnegative by
the sign pairing in (S.8). Thus up to \(|q|e^{as}\le c_0\) one has
\(|z|/y_*\le C|q|e^{as}\) by first contact and thereafter bounded log
mass rates, giving the polynomial tilt \(C(1+|q|e^{as})^C\). Integrating
it against the Gaussian law gives \(\int |z|^2d\nu\le C K^2 e^{2as}\) up
to \(s_0\), by the incoming argument. For \(|z|\le1/2\) the paired term
costs \(\le C\int v_i^2d\nu\) by the sign pairing in (S.8) on the
projected ball. Integrate for the lower ratio, keeping the common
initial factor \(y/y_*\) on bad labels. This gives exactly the input of
the centred clock, including the factor \(f\) in the upper charge proof.

\begin{itemize}
\tightlist
\item
  (S.74) holds with \(C_0=1\). The cut \(|q|\le K^2\) in the centred
  clock is inside our extra cut since \(K^2\le 4H^{206}\). The relative
  mass errors of the preparation are smaller than every required inverse
  power of \(\log K\). The Gaussian level and bin estimates are
  multiplied by \(1+O(k^{-10})\) on each class, with the bad prefactor
  at most \(H^{-D}\). The exceptional mass \(e^{-cH^{2J}}\) is
  negligible even relative to bins \(e^{-K-O(\log K)}\).
\item
  Use exactly the centred clock with equal moments, cut \((\log K)^5\),
  grid \(K^{-6}\) and assignment exponent \(D_c\) chosen there for
  horizon 8, then \(F_1\). The new additive rate errors in (S.13),
  (S.14), (S.43) are \(\le C\varepsilon\) on this interval. In the
  centred clock the errors \(k^{-.04}\) are used as additive rates or
  integrated over at most \(O_{F_1}(\log K+\sqrt K)+K^8\) units,
  including in the lift, the pole comparison and the continuation tests.
  They may here be made \(\le K^{-100(D_c+F_1+100)}\) by the choice of
  \(A\). The deleted tails at \(K^2\) and at the chi-square cut are
  charged as in the centred clock up to hit, then by the integrated
  extension bound, not by constant rates through \(K^8\). Thus the
  preactivation bound \(C_{F_1}\log K/K\) on \(\int b_c/L_c\), (S.47)
  for the bins \(\lceil(\log K)^{30}\rceil,\lceil\sqrt K\rceil\), and
  the (S.57) sum with gain \((1-\kappa_A)w_{\rm level}\) apply unchanged
  by the proof in the centred clock. In particular the bad labels need
  not pass a lower comparison without their factor \(f\). Here
  \(H^{-D}\) in the artificial-floor charge can be made smaller than
  \(K^{-20D_c}\) times any required fixed inverse power of \(K\). No
  factor \(k\) is used in these clock estimates.
\item
  Two quantitative consequences at the time selected in the last half of
  that extension are \[
   w\le C K^{-6},\qquad
   \int y_*^2d\nu\ge L_b/2,\qquad R_\nu\le C K .
  \tag{S.100}
  \] Indeed the integrated estimate in the diverging case gives
  \(b_c+|p_{\rm pole}-a|\le
  C\log K/K^8\) somewhere in that half by its integral bound, and the
  norm costs \(\le Cn(b_c+|p_{\rm pole}-a|)\) plus
  \(O(K e^{-D_c\log K/3})\) by the chord and unassigned tests. The
  retained \(M_c=(1+o(1))L_b\) follows by the integrated complementary
  errors in (S.43) at scale \(K\) and the initial Gaussian
  normalization. This proves (S.100) with slack.
\end{itemize}

We give explicitly the old tests used concurrently here. The bad
contribution to \(r_o\) through this exit is at most \(H^{-D}K^{C}\).
Before \(s_0\) use the integrated polynomial tilt, and subsequently the
squared off-block row estimate at the end of the diverging case. In
detail (S.13) and (S.52) in the equal-moment representation bound the
positive half log rate of mass times \(y_*^2\) by
\(C(p_{\rm pole}-a)_++C b_c/L_c\) plus integrated-small errors through
hit, with bounded integral. After hit use (S.60) with integral
\(O(\log K)\). This applies to every good test, including assigned new
tails, with the extra \(C\varepsilon\) here. For old assigned labels
compare ratios to their own old axis. Non-new transverse components
other than later ones grow by \(\le2\) by the divided bounds. Later
components are negligible relative to \(y\). For new components before
\(s_0\) the upper rate is \(a+C|z|^2+C\varepsilon\) by the sign pairing
in (S.8). Their initial ratio is at most \(C k^{-F_0}|q_j|\) times the
initial chord. From \(s_0\) use the last pole comparison in the centred
clock, namely the upper log rate \[
 a-b_c-p_{\rm pole}+(a-p_{\rm pole})(U_{\rm W}(z_i)-1)
             +O(\varepsilon+K^{-D_c/5}),
\] where \(U_{\rm W}\) is the arcsine quotient. The first three linear
terms integrate to at most \(\frac12\log(C/b_c(s_0))+O(1)\) by (S.14),
the own correction costs \(O(H^T\rho^2)\) on the tests. Hence the chord
grows by a factor at most \(H^{J+C}\) from its own initial value. The
assigned mass multiplier is bounded by two, since \(|h_n|\le C\rho^2\)
there. This improves the maximum and integrated chord tests, taking
\(D\) large. These are prefix bounds, using the incoming-grid
continuation of the ordinary transition.

When \(K\le K_0\) on a subsequence, \(L_b=na+\tau\in[1,K_0]\) bounds the
remaining count. Pass to fixed remaining counts and converging occupied
values, so \(n\) is fixed and \(L_b\) converges. Keep the actual
\(a,L_b\) in all estimates. Choose the fixed comparison parameter below
using \(K_0\) and \(R\). Indeed \(na\in[1,RK_0]\), the incoming mass at
\(s_c\) is bounded in terms of these bounds by the Gaussian tilt, and
the error in the integrated mass identity is
\(O_r(H^{T+210}\varepsilon)=o(1)\) for fixed \(r\). Thus the prefix
slope, additive constant and bin bounds below are common on this
subsequence. Use the bounded case of the centred transition, (S.75) and
the near-pole contradiction, with an arbitrarily large \textbf{fixed}
\(r\) in place of \(H^\epsilon\). For precision, take \(r\ge n\) large
relative to the fixed upper and lower bounds on \(L_b\), with
\(\sqrt{2/r}\) below the thresholds of Lemmas 2 and 3, including
(S.103). The incoming comparison at \(-1000\log r/a\) and
\(-10\log r/a\) has the same bounds with \(\varepsilon H^T=o(1)\). The
identity (S.75) gives the prefix lower bound \(c(s-s_c)/r^2-C\) while
the centred energy exceeds \(1/r\). The bin \(r^{50}\le q_1\le2r^{50}\),
\(|q_j|\le r^{-200}\) otherwise has the required mass
\(\ge e^{-r^{120}}\) at \(s_c\) since \(L_b\ge1\). The transverse and
potential estimates following (S.75) then give gain
\(\ge\exp(c r^{398}-C)\) at \(r^{400}\) if there is no exit, impossible
since the mass grows at most linearly by the improved mass estimate.
Choose \(r\) so that \(\sqrt{2/r}\) is below all these local thresholds.
The exit and all multiplier bounds after the incoming comparison now
cost fixed constants. Before it use the incoming tilt and the old chord
comparison above. In particular (S.98) improves through this exit too.
There is positive mass with \(|z|\) as small as any prescribed fixed
constant at exit. Restrict \(|q|\) to a sufficiently small fixed ball,
use the incoming comparison and the bounded angular log and mass rates
over the remaining fixed interval. This assertion is uniform in the
location of that exit.

\paragraph{Improving the exit}

Continue the projected comparison until \(w\le w_1=H^{-L-300}\)
(increase \(L\) to at least 200). At a local entry already below this
value stop at once. In the rest of the argument write \(w_b\) for the
norm at local entry, and take \(T>2L+2000\). The lifted projected energy
satisfies \[
 (w^2/2)'\le-g^2+C\varepsilon\sqrt{R_\nu}\,g\le-g^2/2
 \qquad(w\ge w_1)
\tag{S.101}
\] by Lemma 2, increasing \(A\) sufficiently. This is just the
differential of the projected output along the actual labels of \(\nu\),
whose membership is fixed regardless of internal clock assignments. In
particular the local threshold persists. Integrate
\(g\ge c n^{-1/4}w^{3/2}\) in (S.101) to get \[
 \text{duration}\le C\sqrt n/w_1,\qquad
 \int g\le C n^{1/4}\sqrt{w_b},\qquad
 \int w^{4/3}\le C\sqrt n\, w_b^{1/3}.
\tag{S.102}
\] For the last two estimates integrate respectively
\(C n^{1/4}w^{-1/2}(-w')\) and \(C\sqrt n\,w^{-2/3}(-w')\). Both
integrals are bounded, tending to zero in the diverging case by (S.100).
Also the row path length on \(\nu\) costs at most
\(\int(g+C\varepsilon\sqrt{R_\nu})\) on the lifted sphere with lengths
included. Thus \(\sqrt{R_\nu}\) and \((\int y_*^2d\nu)^{1/2}\) change by
at most this amount. For \(K\to\infty\) this preserves a fixed lower
bound on \(\int y_*^2d\nu\) and \(R_\nu\le C K\).

To continue the old tests, use (S.91) with \(c_0=0\) on the new block.
By (S.77), \(D_i\le Cw\) and \(\sum J_i\le b\), so
\(h_n\ge-C(g+w^{4/3})\) on \textbf{all} tests. The mass multiplier is
therefore bounded by a fixed constant by (S.102).

For bounded \(K\) the bad mass at local entry is \(O_K(H^{-D})\), which
suffices. For diverging \(K\) charge each bad label at its first new
assignment or at hit if still unassigned. The preceding level estimates
with the bad prefactor bound the sum of these charges by \(H^{-D}K^C\).
Freeze at hit. Unassigned bad mass gains at most \(K^C\) through local
entry. On a label assigned to \(i\), propagate the squared row length
transverse to \(i\), namely \(r(1-z_i^2)\) where \(r\) is its squared
length. From assignment through hit each other new row coordinate has
upper log speed \[
a-b_c-p_{\rm pole}+C(1-z_i^2)+\mathcal C(u)+O(\varepsilon+K^{-D_c/5})
\] by (S.13), (S.15). For the complementary row length use just
\(\mathcal C(u)\) plus the error. The common positive part has bounded
integral by (S.52), the chord stays small, and the linear term
integrates to at most \(\frac12\log[b_c(t)/b_c(t_{\rm ass})]+O(1)=O(1)\)
as an upper bound by the active waiting floor and (S.14). Thus the
transverse square costs at most a constant times the assignment charge.
Through the extension mass and chord gain at most fixed powers of \(K\)
by (S.60).

At local entry these labels are in their new pole caps and their
integrated squared angle is \(\le H^{-D}K^C\). Thereafter use the
centred pole derivative estimate of Lemma 3. In lifted coordinates the
velocity difference on every transverse component is at most
\(C\varepsilon\) times its modulus, including \(y_*\). Differentiating
the norm of the transverse vector and taking arcsine gives
\(r_i'\le C(g+\varepsilon)r_i\) in the cap for the angle \(r_i\) to the
assigned pole.

By (S.102) this keeps the labels in the caps, with
\(r_i(t)\le C r_i({\rm entry})\). Use the bounded mass multiplier and
\(|u_{\rm old}|^2\le\sin^2 r_i\). The total bad contribution is
\(\le C H^{-D}K^C\) on every prefix.

Indeed the transverse upper bound follows by adding half the log mass
rate to the angular log rate, dropping the nonpositive divided higher
student term and using \(G(z_j)\le b z_j^2\le b(1-z_i^2)\) for
\(j\ne i\). The same bound on each component gives the bound on their
squared sum without a dimension factor. On an old assigned label the new
upper log rate relative to an old axis is at most
\(C g+C|z|^2+C\varepsilon\) by (S.77), the kernel series, (S.8) and
(S.98). Thus all earlier chord bounds lose at most a constant. This
completes the bootstrap. The times in (S.100) to (S.102) and the
incoming duration fit strictly inside the tested horizon.

For bounded \(K\) we still need the positive lower bound. On the small
fixed ball of labels described above let \(r_1=\arcsin|z|\). For \(r_1\)
sufficiently small the derivative proof of Lemma 3 at zero gives \[
 \partial_{r_1}h_n\ge -C g r_1,\qquad
 h_n\le C g+C r_1\partial_{r_1}h_n .
\tag{S.103}
\] To prove the second estimate, each mixed term of \(W_*\) grows as a
power of \(\sin r_1\) of degree at least four, and the pure difference
at \(s=|z_i|\) is \(\le C s^2 v_i^2(1-v_i^2)\) by the kernel series,
since \(b t^2-J(t)\le C t^2(1-t^2)\) by the finite endpoint derivative.
The pure derivative lower bound in Lemma 3 therefore controls the pure
value times a constant after multiplication by \(r_1\). The pole terms
in (S.91) cost \(Cg\) above in value by the upper bound in Lemma 3, and
their adverse radial derivatives cost
\(C g r_1+C w^{1/3}\sum D_i z_i^2/r_1\) by (S.77). Absorb the second
term with half the pure derivative, decreasing the local threshold once.
This proves (S.103). Since \(r_1'=-\partial_{r_1}h_n+O(\varepsilon)\),
the first estimate and (S.102) keep the selected labels inside this
small region if their fixed starting ball is sufficiently small.
Integrating the second estimate gives
\(\int h_n\le C\int g+C r_1(0)^2+C H^T\varepsilon\) with time zero at
local entry. Their mass thus stays bounded below by a positive constant,
proving the desired assertion also for bounded \(K\).

Finally \(U\) on the enlarged learned set is at least the integral of
\(1-|z|^2-|u_{\rm old}|^2\) over \(\nu\), and at most \(R_\nu+C Z_o\)
plus negligible mass by the quadratic vanishing of \(F\) at each old
pole. The old part of \(Q\) is at most \(C Z_o+r_o\) plus negligible
mass. For the new axes use \(C\sqrt n\,w_1\) on \(\nu\) and \(C Z_o\) on
old classes. Together with the norm comparison this proves (S.92) at the
requested power, including the upper bound on \(U\). This completes
Proposition 5. \(\square\)

\paragraph{Choice of intermediate powers and iteration}

At least one group is large eventually since \(q\le Q_{\max}\) and
\(Q_{\max}H^{100}=o(k)\). Include every date through the last such group
in the full start. Suppose \(s\) small groups remain. At each subsequent
date use the preceding reference classification anew. The total
remaining count is \(O(H^{100})\) and weight at most \(H^{102}\). Work
backwards for each discrete pattern defined above.

At the last small group ask for \(L\ge200\) in Proposition 5. At a
nonfinal small group take the required output \(V\) of Proposition 4
from the next start, increasing it by two for propagation and
projection. Take \(M>10V+5000\) in Proposition 4 and then \(L\) as
there. The lower bound \(c_*\) along bounded subsequences does not enter
these exponents.

In Proposition 5 fix the clock powers \(D_c,F_1\) as in the centred
transition with \(C_0=1\), then \(T>2L+2000\), \(J>T+110\), then \(A\)
sufficiently large for all the displayed power comparisons (for instance
\(A>10^7(T+J+D_c+F_1+L+1000)\) suffices for the rate errors). Take \(D\)
larger than \(10A\) and large enough to absorb the fixed powers of \(K\)
in the old estimates and clock charges using \(K\le2H^{103}\). The
powers in those estimates depend only on the clock choices and alphabet
bounds, independently of \(D\). Take \(V>10D+100\) for the preceding
plateau in the preparation.

For the large groups take the horizon and cuts through (S.64), first
horizon exponent \(>B+10\), then assignment powers, then \(F_0\) large
enough for all omissions, (S.97) and the polynomial comparison in the
preparation. Only the first small start uses the large-group extension.
The constant multiplying \(H\) in the incoming duration can be arbitrary
fixed. Take \(C_*\) larger than 12 and than the first-start \(V+3\) in
every pattern. Date gaps are at least a fixed positive multiple of
\(x\). Thus the first extraction, every transition and each \(kH^{10}\)
plateau segment fit as used above.

Starting with the preparation at the first small group, apply
Proposition 5, then if necessary Proposition 4 and the preparation
again. Between the end of Proposition 4 and the next start use the full
reduced loss and (S.7), as in the preparation. The projection errors
there are negligible at the end of Proposition 4. No cut at \(H^J\) is
propagated through a plateau. This proves the claimed continuum
conclusion. All applications on subsequences suffice by extracting from
a putative sequence of failures. In particular the constants for the
bounded-\(K\) comparison affect the onset but the bound on the field
uses only the covariance, mean and the fixed weight interval.

Here take \(D\) also above \(A\) plus twice the chord multiplier power
and \(103\) times the charge and extension powers of \(K\), with slack.
The incoming duration \(O(F_0H)\), diverging duration
\(O_{F_1}(\log K+\sqrt K)+K^8\), bounded comparison of fixed length and
improvement \(O(H^{50+L+300})\) all fit inside \(H^T\). Projection and
propagation use the two powers of slack between successive dates.

\subsection{Deterministic endpoint and width}

When \(x>k^B\) the long construction ends in reduced energy
\(\le k^{-2}\). Otherwise, if the last group is large take (S.18) with
\(V_0=2\) on the full start. If only one group follows the last large
one use the first small exit. If more follow, (S.1) in the present rank
range gives \(x\ge kH^{C_*}\) and we use the iteration. The last reduced
target is the full target. For growing rank, \(x>k^B\) already implies
the first alternative of (S.1) eventually since \(H^{C_*}=o(k^{B-1})\).

The deterministic endpoint has normalized residual norm \(o(1)\) and
time \(t_e=O(x+k^6)\le d\) eventually. All constructions through this
endpoint take \(O(x)\) including waits, except possibly the final
full-start extension. With \(G(t)=4\|\mathcal H(t)\|_{C^2}\) using the
supremum of the sum of absolute value, gradient norm and Hessian norm,
\[
 \int_0^{t_e}G(t)\,dt\le C_G x. \tag{S.104}
\] We can take \(C_G\) depending only on \(\kappa,c_1,c_2\). Up to reset
use (S.9) to (S.11) and the signed log mass estimate. The centred
student contribution integrates to \(O(d^{-1/2}(kx+x))\), the teacher
contribution to \(O_R(x)\) and the mean discrepancy to
\(O_{\kappa,c_1,c_2}(x)\). At reset the logistic bounds give
\(|l|\le C_R\), since the nonconstant forcing in \(S_f'/(4S_f)\) is
bounded by \(bR+bS_fd^{-1/2}\) and the initial transient has decayed. At
a restart the mass errors give \(|l|=o(1)\). In both cases the cuts cost
\(o(1)\) in mass. The initial bound for \(Q\) in (S.22) is \(C_R k\).
Doubling it gives \(S\asymp k\) and forcing \(O_R(k)\) in (S.23), so
\(|l|\le C_R\). The rates of positive \(b_i,p_i\) in (S.20) are negative
for \(X_i\) above a constant depending only on \(R\). Thus
\(X_i\le C_R\) including the negligible jumps. The integrated error
tests close this energy bound, also on the extension. The chord,
omission and tail estimates therefore bound the true covariance and mean
discrepancy in terms of \(R\) alone.

In each small window the squared tensor error on the new block is
\(O_R(n)\) by (S.7) and the entry estimate. Equality of its diagonal
moments gives a per-axis bound \(C_R\). The old entries and mean
discrepancy are bounded by the simultaneous tests, and off span use
\(S_f/(d-k)\). On the first long plateau use (S.63) and the mass
estimate following it. On subsequent plateaus use the small reduced
residual and its quadratic tensor, restoring the waiting teachers by
covariance norm at most \(R\). Thus after reset we can integrate a
single bound depending only on \(R\) over the elapsed time up to the
last exit, apart from a possible final full-start extension. This time
is at most \(2x\) eventually. The dates are absolute times at most
\(x/2\), the long delays at most \(2x^{3/4}\), and the shorter delays
\(O_U(H+\sqrt k)+H^{O(1)}=o(x)\). On the exceptional extension no
teachers are missing and (S.59),(S.60) cost \(O_U(H)=o(x)\) for every
fixed choice. Charge it at most \(x\) eventually.

For bounded rank pass to a subsequence of fixed rank and ordered
multiplicities with converging occupied values, relabelling the axes in
weight order. Apply Theorem 1(A) of Appendix N under (N.4) there to the
actual normalized list, with weight bound \(R\), gap \(\Delta/\kappa\)
and start bounds \(c_1/\kappa,\kappa c_2\). Section 5 there uses actual
dates before passage to limits. By (N.5),(N.6) there the residual at
\(t_0=(R+1)x\) is \(o(1)\) uniformly at this fixed rank. We take
\(t_e=t_0\).

The first unit costs \(O_R(k+x)\) by (S.9). For the first date \(t_a\),
(N.52) of Appendix N gives
\(B_{\mathcal W}\le C S_f e^{-2a(t_a-t)}+d^{-90}\) on
\(1\le t\le t_a-L_0\), where \(\mathcal W\) contains all teachers. Here
\(C,L_0\) may depend on the fixed rank, gap and other bounds. Since
\(S_f=O_R(k)\) from time one and the complementary covariance norm is at
most \(S_f/(d-k)\), increasing \(L_0\) gives covariance norm at most one
on this interval. In (N.56) there the student correction then has
magnitude at most \(b\) and the teacher correction at most \(bR\).
Differentiating \(|\log(S_f/A_{\rm tot})|\) gives \[
 4\int_1^{t_a-L_0}|S_f-A_{\rm tot}|
 \le |\log(S_f(1)/A_{\rm tot})|+4b(1+R)t_a .
\] By (S.9) the initial logarithm on the right is at most
\(x+O_{k,\kappa,c_1,c_2}(1)\).

On subsequent plateaus (N.6) there, tested on one and coordinate
squares, gives \(|S_f-A_{\rm tot}|\le1\) and covariance norm at most
\(1+R\) outside sufficiently wide fixed strips about the dates.
Otherwise a sequence of violations at distances tending to infinity
would contradict (S.6). The total plateau length is at most \((R+1)x\).
On the strips (S.9) and the covariance estimate give cost \(O_R(k)\) per
unit. Their fixed total cost and the additive constants are eventually
at most \(x\) for each extracted rank and gap. This proves (S.104) with
a common coefficient.

\paragraph{Comparison in the full output space}

Use \(Z_j=z_j/\sqrt{a_*}\), \(\xi_b=(b-b_{\rm in})/\sqrt{a_*}\),
\(\theta=(Z,\xi_b)\) and the Hilbert sum of Gaussian output and linear
coefficient. In this section \(\mathcal A(\theta)\) denotes the output
map, distinct from the alphabet \(\mathcal A\). For absolute values omit
the second component. Define

\[
 \mathcal A(\theta)=\left(\sum_j |Z_j|^2\psi_{\widehat Z_j},
 \frac{\sum_j |Z_j|Z_j+2\xi_b/\sqrt{a_*}}{\mu}\right),\qquad
 \mathcal A_*=\left(\sum_i a_i\psi_{e_i},0\right). \tag{S.105}
\] Denote a differential by \(\mathrm d\) and its adjoint by a
superscript \(*\).

By parity the physical loss is
\(\ell^2\mu^2a_*^2\|\mathcal A-\mathcal A_*\|^2/2\). By Appendix P (P.6)
the normalized equation is
\(\theta'=-\mathrm d\mathcal A(\theta)^*(\mathcal A(\theta)-\mathcal A_*)+\mathfrak e/(\ell^2\mu^2a_*^{3/2})\),
and the derivative and Taylor bounds Appendix P (P.5) hold. These are
row identities independent of rank.

Put \(S_z=\sum|z_j|^2\). Pairing the even residual with one controls
\(S_z\le C(k+\sqrt L)\), and for ReLU the odd residual controls
\(|b-b_{\rm in}|\le C(\sqrt L+S_z)\). The event \(S_z(0)\le2S_0\) fails
with probability at most \(2/(md)\) by variance. On it \(L(0)\le Cd^2\).
Since \(\dot L\le-\|\nabla L\|^2/2+\|\mathfrak e\|^2/2\), the possible
rise before an increase by one is \(O(d^{T+1-2H_{\rm err}})=o(1)\) for
\(2H_{\rm err}>T+5\). Hence \[
 S_z+|b-b_{\rm in}|\le Cd \tag{S.106}
\] on every available prefix through \(d^T\).

Prescribe the continuum residual \(R_t\) with zero odd part and let
\(Y'=-\mathrm d\mathcal A(Y)^*R_t\) from the normalized start.
Independent uniform continuum labels with multipliers
\(\sqrt{\xi_j/m}\), \(\xi_j\sim\chi_d^2/d\) independent, give exactly
this Gaussian start, using opposite pairs divided by \(\sqrt2\) for
ReLU. The multipliers persist by homogeneity and the pairs cancel in
this prescribed field. Individual continuum squared lengths are at most
\((S_0/a_*)e^{C_G x}\le d^{C_8}\) eventually with \(C_8=C_G+2\) by
(S.104). With \(N=\|\mathcal A(Y)-\mathcal A_*-R_t\|\), independence and
\(\mathbb E\xi_j^2\le3\) give \[
 \mathbb E[N(t_e)^2+\int_0^{t_e}N^2]\le C(1+t_e)d^{2C_8-P}.
\] Thus the bracket is \(\le d^{C_9-P}\) with probability \(1-o(1)\) for
fixed \(C_9>2C_8+2\). Both constants precede \(P\).

Use the distance inequality Appendix P (P.13) with (S.106) and the
reference just constructed. Stopping \(J_0=\|\theta-Y\|\) at \(d^{-4}\),
the prescribed part has Lipschitz bound \(G\) by the radial and
tangential Hessian blocks
\(2\mathcal H,\nabla_s\mathcal H,2\mathcal H I+\nabla_s^2\mathcal H\),
splitting segments through zero. The other gradient pairing with
\(v=\mathrm d\mathcal A(\theta)(\theta-Y)\) is at most \[
 -\|v\|^2+\|v\|(N+C(d^{1/4}J_0^{3/2}+J_0^2))
\] by Appendix P (P.5) on both components. Complete the square and bound
the perturbation pairing by \(C d^{-1}J_0^2+C d^{2-2H_{\rm err}}\). The
nonlinear coefficient \(C(\sqrt d J_0+J_0^2)\) integrates to \(o(1)\)
before stopping. Integration gives \[
 \sup_{\rm stopped} J_0^2\le C d^{2C_G}(d^{C_9-P}+d^{3-2H_{\rm err}}). \tag{S.107}
\] Choose \(P_0\) then \(H_{\rm err}\) making this \(<d^{-10}\). This
excludes contact and gives endpoint output error
\(\le N(t_e)+C\sqrt d\,d^{-5}=o(1)\) simultaneously for all paths. The
endpoint in physical time is \(O(x+k^6)\).

\paragraph{Local descent and exact fit}

By Appendix P (P.33) for these two models at all ranks and widths there
are fixed \(c_*,c_g>0\) depending only on the weight bounds with
\(\|\nabla L\|\ge c_g k^{-3/4}L^{3/4}\) for \(L\le c_*\). The preceding
endpoint gives \(L<c_*/2\). Take \(A'=\max(A_{\rm acc},112)\),
\(T>101+3(1+A')/2\) and \(H_{\rm err}>2+3(1+A')/4\) in addition to the
earlier bounds. On \(d^{-A'}/2\le L\le c_*\) the error norm is at most
\(Cd^{1/2-H_{\rm err}}\le\|\nabla L\|/2\). Hence \[
 \dot L\le-c k^{-3/2}L^{3/2}. \tag{S.108}
\] Integration precludes escape and gives the final-unit bound, since
time in the band is \(O(d^{3(1+A')/2})\) and no upward excursion from
its lower boundary is possible. The smaller early target
\(2^{-586}k^{-110}\) exceeds \(d^{-A'}/2\) eventually. Integrating the
derivative of \(L^{-1/2}\) to that target when necessary takes
\(O(k^{113/2})\) additional time. For exact flow while \(L>0\), \[
 (L^{-1/2})'\ge c_g^2 k^{-3/2}/2,\qquad
 -(L^{1/4})'\ge(c_g/4)k^{-3/4}\|\dot\Theta\|
\] in physical time. At zero loss uniqueness gives stationarity. Loss
tends to zero and remaining path length is finite for each problem.
Continuity and Gaussian full support give equality everywhere at the
parameter limit.

\paragraph{All sample prefixes and full batch steps}

For every finite sample the hypotheses of Lemma 10 accompanying Appendix
P (P.39) hold. It gives existence, continuation and inclusion of the
limiting gradient hull in \(\mathcal D_n\). The all-prefix estimate of
Lemma 11 at Appendix P (P.40) uses only independent standard Gaussian
inputs, with arbitrary directions and slopes. Take
\(K_s>H_{\rm err}+10\) and \(n_0=\lceil d^{2K_s+16}\rceil\).

On its common event Appendix P (P.40) holds to \(d^{-K_s}\) for every
prefix \(n\ge n_0\). The bound covers products of one unit direction
feature with a slope times a unit linear feature, including linear terms
and the choices at zero. In particular signs can be chosen after
observing the sample. In \(S_z+|b-b_{\rm in}|\le d^4\) the residual has
sum of absolute feature coefficients at most
\(S_z+2k\max\mathcal A+|b-b_{\rm in}|\le Cd^4\) with the maximum here
over the alphabet.

A radial derivative uses \(F(t)=t\sigma(t)\) including at zero and the
angular term uses a unit linear feature times the slope. Thus for every
empirical choice the row error is at most \(Cd^{4-K_s}|z_j|\) and the
coefficient error at most \(Cd^{4-K_s}\). This gives (S.3) until first
boundary contact and (S.106) excludes contact.

For steps use \(C_{\rm emp}>\max(2K_s+16,24+H_{\rm err})\).

Write \(g=\nabla L\) and \(p=10\) in the following estimates.

For interpolation consider two physical configurations in the region at
distance \(J_d=\|\Theta-\widetilde\Theta\|\). Their residuals have
modulus at most \(Cd^4|X|\) and their difference at most
\(C(1+d^2)J_d|X|\). Indeed a row feature changes by at most
\((|z|+|\tilde z|)|z-\tilde z||X|\) by the activation Lipschitz bound,
and summing uses Cauchy-Schwarz. For these two fixed configurations and
almost every \(X\) under the Gaussian law, the difference of the row
derivatives in Appendix P (P.38) costs at most \[
 C|X|\left(|z-\tilde z|+\min(|z|,|\tilde z|)
 {\bf1}_{\text{different signs}}\right). \tag{S.109}
\] For the smooth factors use Appendix P (P.8), paying the smaller
radius for direction changes, and use bounded slopes for the last term.
If a row is zero, omit the last term. For nonzero rows sign disagreement
has probability angle divided by \(\pi\), at most half the chord and
independent of \(|X|\). By Appendix P (P.8) the smaller radius times the
chord is at most the row distance. Multiply (S.109) by the first
residual, and multiply the residual difference by the derivative at the
second point. Using \(\mathbb E|X|^2=d\) gives \[
 |g_j-\tilde g_j|\le C(d^5 |z_j-\tilde z_j|+d^3|\tilde z_j|J_d),
 \qquad |g_b-\tilde g_b|\le Cd^3J_d . \tag{S.110}
\] Also Appendix P (P.38) bounds the row gradient by \(Cd^5|z_j|\) and
the coefficient gradient by \(Cd^5\). By the preceding empirical
estimate these bounds hold for empirical speeds too, with full norm
\(O(d^7)\) since \(\sqrt{S_z}\le d^2\). Thus \(d^p\) bounds all the
speed coefficients, the full speed and both coefficients in (S.110)
eventually.

Linearly interpolate the full batch steps of length
\(h=d^{-C_{\rm emp}}\) through \(d^T\), using the step ending at or just
beyond it. Until first contact with the boundary, displacement from a
step start is at most \(d^p h\) in full norm and \(d^p h\) times the
starting radius on each row. Zero rows remain zero. For positive
starting radii the ratio of current to starting radius lies between
\(1-d^p h\) and \(1+d^p h\). In (S.110) take the tilded point to be the
step start. The gradient change is bounded by \(Cd^{2p}h\) times the
starting radius per row and \(Cd^{2p}h\) on the coefficient. Combining
with the preceding empirical estimate at the step start and converting
to current lengths bounds the relative row and absolute coefficient
errors by \[
 2\big(d^{-H_{\rm err}-2}+Cd^{2p-C_{\rm emp}}\big)\le d^{-H_{\rm err}} . \tag{S.111}
\] Thus (S.3) holds almost everywhere through the proposed contact, even
on a partial step. Again (S.106) excludes contact. No continuity of the
empirical gradient along the interpolant is needed.

By the choice of \(C_{\rm emp}\) the stated sample sizes are at least
\(n_0\), and \[
 0\le d^T-d^{-C_{\rm emp}}\lfloor d^{C_{\rm emp}+T}\rfloor
 <d^{-C_{\rm emp}}<1 . \tag{S.112}
\]

The final-unit estimate gives both conclusions.

\paragraph{Uniformity}

For fixed \(P,A_{\rm acc}\) a failure of uniformity gives a sequence
with failure bounded below. Extract one rank and dimension regime, fixed
rank and counts when bounded, otherwise growing rank with a fixed
discrete pattern. For fixed \(q\) pass to converging ordered occupied
values by compactness of the closed box with consecutive gaps at least
\(\Delta\). The gap preserves all strict orders and normalization is
continuous since the minimum is bounded below. All estimates before
limits use actual values. The finite pattern choices in the constants
table therefore precede any extraction of incoming sizes. At each actual
incoming law pass to a subsequence on which \(K\) stays bounded or tends
to infinity, and in the latter case separate the two size comparisons in
(S.74).

There are finitely many stages. Bounded incoming constants affect onset
or the positive lower mass, while the field bound uses only the mean and
covariance estimates. Hence the width exponent is common. The estimates
on the resulting subsequence contradict the failure bound. The same
extraction applies to the asserted continuum bounds with the selected
powers. The initialization and observation events are common to both
models, and no union over deterministic data is needed. This proves
Theorem 1. \(\square\)

\subsection{Constants in order of choice}

\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.0800}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2400}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.6800}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Order
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Constants
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Dependence and choice
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & \(R,\kappa,B_0,\epsilon,\eta\) & Alphabet and start bounds give
weight bounds, date separation and the initial interval. Take the cap
threshold in Lemma 2, the local radius in Lemma 3 and the physical
threshold Appendix P (P.33) from the weight bounds. \\
2 & Ordinary transition constants & For each required output fix the
horizon \(U\) first. Fix the reverse bound and polynomial floors, then
\(\gamma_A,\xi\), the comparison tolerances and tail level constant,
then the probability slack below half the saving. Take \(D\) above the
polynomial losses, \(A_0\) above these and \(D\), then \(F\) for
omissions and input accuracy. \\
3 & Long construction & Given \(V\) use (S.87) backwards, with ordinary
horizons above \(V_i+4\). For small groups use \(\epsilon=10^{-5}\) in
the size split, \(C_0>1/\epsilon\), \(D_c\) for \(C_0\) and horizon
power 8, then \(F_1\), then old input and ratio powers. Take a common
duration power \(U\) and \(B>4\max(U+10,\max_i V_i+6)\). Fix \(V=2\) for
the width theorem. \\
4 & First small group & For fixed \(B\) take a fresh \(U>B+10\). Choose
\(D_0>100+C_B+3B\) above all floor losses, then the full-start
assignment exponent, then \(F\). \\
5 & Repeated small groups & For each pattern set \(L_s=200\). At each
date backwards choose \(D_c,F_1\) with \(C_0=1\), \(T_i>2L_i+2000\),
\(J_i>T_i+110\), \(A_i>10^7(T_i+J_i+D_c+F_1+L_i+1000)\), \(D_i>10A_i\)
also covering the multiplier losses, \(V_i^{\rm in}>10D_i+100\). For the
preceding plateau take \(V=V_i^{\rm in}+2\), \(M>10V+5000\),
\(L_{i-1}>3M+CC_1+10\) from Proposition 4. \\
6 & \(F_0,C_*\) & Choose full-start cuts for the fresh horizon then
\(F_0\) for all omission and comparison errors. Take
\(C_*>\max(12,3+\max V_1^{\rm in})\) over the finite patterns. \\
7 & \(C_G,C_8,C_9,P_0,P\) & Use (S.104) and the log mass and variance
bounds. Take \(P_0>2C_G+C_9+12\) and at least the thresholds in Theorem
1 for Appendix P (P.1) and Corollary 1 extending Appendix L (L.1). Fix
any \(P\ge P_0\). \\
8 & \(A_{\rm acc},A',T,H_{\rm err}\) & For requested accuracy take
\(A'=\max(A_{\rm acc},112)\), \(T>101+3(1+A')/2\),
\(H_{\rm err}>\max((T+5)/2,2+3(1+A')/4,C_G+8)\). Increase in this order
for Appendix P (P.32), Appendix P (P.34), Appendix L (L.79) and Appendix
K (K.71) including the entry requirements of Corollary 1 extending
Appendix L (L.1). \\
9 & \(K_s,C_{\rm emp}\) & Take \(K_s>H_{\rm err}+10\),
\(C_{\rm emp}>\max(2K_s+16,24+H_{\rm err})\), increasing for Appendix P
(P.43), Appendix L (L.82) and Appendix K (K.77). Finally take \(d\)
sufficiently large. \\
\end{longtable}
\endgroup

\section{Separated weights for every number of teacher neurons}\label{app:T}
\subsection{Theorem 1}

Consider orthonormal teachers and the activations \(|x|\) and ReLU. Fix
\(\kappa\ge1\), \(\Delta>0\) and \(c_1,c_2>0\). Allow any nonempty
finite \(\mathcal A\subset[\kappa^{-1},\kappa]\) with distinct elements
at distance at least \(\Delta\), varying with \(d\). Call \(\mathcal A\)
the alphabet. We may take it to consist of the occupied weights. Write
\(q\) for their number. Summing consecutive gaps gives
\(q\le|\mathcal A|\le Q_{\max}=1+\lfloor(\kappa-\kappa^{-1})/\Delta\rfloor\).
The alphabet bounds are the interval, separation and this upper bound on
the number of values. There exists a finite positive \(P_0\) depending
only on \(\kappa,c_1,c_2\), uniform over these alphabets. The dimension
required for a given tolerance may depend also on \(\Delta\). For each
fixed \(P\ge P_0\) put \(m=\lceil d^P\rceil\). Take deterministic
orthonormal \(e_1,\ldots,e_k\in\mathbb R^d\), \(1\le k\le d\) integral,
deterministic \(\omega_i\in\mathcal A\), \(c_1/d\le S_0\le c_2d\) and
\(b_*\in\mathbb R^d\), with \(S_0,b_*\) deterministic. List only
occupied weights in decreasing order, with positive multiplicities
\(n_1,\ldots,n_q\) summing to \(k\). With natural logarithms put
\(x=\log d\), \(H=\log k\).

Take independent \(y_j\sim N(0,S_0 I_d/(md))\), shared by the models.
Write \(v_+=\max(v,0)\). Use

\[
\begin{array}{c|c|c}
 f_\Theta(X)&f_*(X)&\text{initial rows}\\ \hline
 \sum_{j=1}^m |z_j|\,|z_j^TX| & \sum_{i=1}^k\omega_i|e_i^TX| & z_j=y_j\\
 b^TX+\sum_{j=1}^{2m}|z_j|(z_j^TX)_+ &
 b_*^TX+\sum_{i=1}^k\omega_i(e_i^TX)_+ & z_j=-z_{m+j}=y_j/\sqrt2\quad(j\le m).
\end{array} \tag{T.1}
\] For ReLU start \(b\) at \(b_{\rm in}=b_*+\frac12\sum_i\omega_i e_i\).
Train all parameters freely in the Euclidean metric. Write
\(L=\frac12\mathbb E(f_\Theta(X)-f_*(X))^2\) for \(X\sim N(0,I_d)\).
Independently of initialization draw an infinite sequence of independent
copies of \(X\) with noiseless teacher outputs. Let \(L_n\) be half the
mean squared error on the first \(n\) observations, kept fixed during a
run. A dot denotes differentiation in physical time \(s\).

Let \(\mathcal D_n\) be the set of gradients of the empirical formula
allowing separate slope choices at zero for every observation and row,
in \([-1,1]\) for absolute values and \([0,1]\) for ReLU. A whole zero
row has derivative zero. We consider two empirical inclusions,
\(\dot\Theta\in-\mathcal D_n\) and the inclusion obtained by replacing
\(\mathcal D_n\) by the closed convex hull of limiting gradients of
\(L_n\) at differentiability points approaching \(\Theta\). An empirical
flow is a locally absolutely continuous path satisfying either inclusion
almost everywhere. A full batch step of size \(h\) subtracts \(h g_n\)
for any \(g_n\in\mathcal D_n\).

As \(d\to\infty\) the following conclusions hold.

\begin{itemize}
\tightlist
\item
  With probability \(1-o(1)\) both population flows
  \(\dot\Theta=-\nabla L\) converge in parameters to functions agreeing
  with their teachers everywhere. Within physical time \(O(x+k^{100})\)
  they reach \(L\le2^{-584}k^{-110}\) for absolute values and one
  quarter of this bound for ReLU.
\item
  For each fixed \(A_{\rm acc}>0\) there exist positive fixed
  \(T,H_{\rm err},C_{\rm emp}\) depending only on
  \(\kappa,c_1,c_2,P,A_{\rm acc}\). With probability \(1-o(1)\) over
  initialization, every absolutely continuous path from the stated start
  of either model on \([0,d^T]\) satisfying a.e. \[
   \dot\Theta=-\nabla L+\mathfrak e,\qquad
   |\mathfrak e_j|\le d^{-H_{\rm err}}|z_j|,\qquad
   |\mathfrak e_b|\le d^{-H_{\rm err}}\quad\text{when present} \tag{T.2}
  \] has \(L\le d^{-A_{\rm acc}}\) throughout \([d^T-1,d^T]\). Errors
  may separate partners. For \(k<x(\log x)^{110}\) the early entry
  bounds above apply to these paths as well. The exact flows satisfy
  \(L_{\rm ReLU}(4s)=L_{\rm abs}(s)/4\).
\item
  With joint probability \(1-o(1)\), simultaneously for both models and
  every prefix \(n\ge\lceil d^{C_{\rm emp}}\rceil\), all empirical flows
  have population loss \(L\le d^{-A_{\rm acc}}\) at \(d^T\), and every
  full batch run with \(h=d^{-C_{\rm emp}}\) has this accuracy at index
  \(\lfloor d^{C_{\rm emp}+T}\rfloor\) starting at zero. Both inclusions
  admit global solutions and continuation at finite endpoints for every
  positive finite sample size. A prescribed slope flow is covered
  whenever it exists. These empirical assertions concern finite time.
\end{itemize}

For fixed \(\kappa,c_1,c_2,\Delta,P,A_{\rm acc}\) the supremum of
failure probabilities over the indicated deterministic data tends to
zero. The constant in the early time bound may depend on
\(\kappa,c_1,c_2,\Delta,P\). Events may depend on the data. In
particular \(P_0\) is independent of rank and accuracy. Choose \(P_0\)
first, then \(P\), then \(A_{\rm acc}\), then the time, error and sample
exponents.

\subsection*{Overview}
\addcontentsline{toc}{subsection}{Overview}

Rows with an unusually large initial projection on a teacher direction
can grow fast enough to limit the time the other rows have to move
towards it. We first follow a continuous distribution of rows. The
larger weights act earlier. By the time the last few small groups
arrive, much of the mass is already near earlier teacher lines.

The difficulty is to know how much of each remaining row is available to
learn the next group. We track the ratios of its earlier coordinates to
its length outside the teacher span. During an arrival we compare with a
problem on just the arriving coordinates. Between arrivals we follow the
adjustment of the masses on the earlier lines and show that the ratios
keep the required form. Some exceptional rows can gain substantial mass
near a new line. We keep their output and bound their mass times the
squared distance to a learned line.

Finally we sample the continuous distribution. A comparison in the space
of outputs gives a small population loss at finite width. Local descent
then gives convergence and tolerates the errors from using a fixed
sample and discrete steps.

\subsection{How the ranges fit together}

Take \(C_x=C_*\) from Appendix S Theorem 1. By Appendix S (S.1) the
earlier theorem covers the union \[
 x\ge kH^{C_x},\qquad\text{or}\qquad
 \max_{\max(1,q-1)\le j\le q}n_j\ge H^{100},\qquad\text{or}\qquad
 k\ge x(\log x)^{110}.
\] The models, starts, sample convention and error bounds are exactly
those of Appendix S (S.2) and Appendix S (S.3). This includes bounded
ranks eventually. We need only the remaining sequences in \[
 k\to\infty,\qquad k<x(\log x)^{110},\qquad x\le kH^{C_x}.
 \tag{T.3}
\] Call a group large if its size is at least \(H^{100}\). Since
eventually \(k>qH^{100}\), there is a last large group. In the uncovered
case at least two small groups follow it. The argument below works for
any nonempty final string following the last large group in (T.3). In
particular \(x\gg k^{.99}\), \(x\le k^2\) eventually and
\(\log x\sim H\).

\subsection{Population dynamics in the remaining range}

Put \(a_{\min}=\min_i\omega_i\), \(a_i=\omega_i/a_{\min}\in[1,R_0]\)
with \(R_0=\kappa^2\), \(A_{\rm tot}=\sum_i a_i\). Write
\(\mu_0=\sqrt{2/\pi}\) and \(\ell_0=1\) for absolute values, \(1/2\) for
ReLU. Divide rows and linear displacement by \(\sqrt{a_{\min}}\) and use
time \(t=a_{\min}\ell_0^2\mu_0^2 s\). Exact ReLU pairs stay opposite
since the odd residual vanishes there and the even gradient is
homogeneous of degree one in a row. Splitting \(v_+=(|v|+v)/2\) shows
that the normalized pair is the corresponding absolute row times
\(\pm1/\sqrt2\). Uniqueness follows from Appendix S Lemma 1 and local
Lipschitz continuity of the gradient of the odd loss, since
\(z\mapsto |z|z\) has locally Lipschitz differential. This gives the
time and loss identity in Theorem 1.

Start the absolute continuum with squared length \(a_{\min}^{-1}S_0\)
and direction \(u=q/|q|\) for a standard Gaussian mark \(q\) in a
completed teacher frame. In the continuum estimates \(q\) denotes marks,
also restricted to a specified block. In the uniformity argument it
again denotes the number of occupied weights. Integrals use the original
probability weighted by current squared row length, without
renormalizing subsets. Write \(M_f\) for this measure, \(S_f\) for its
mass and \(l=2(A_{\rm tot}-S_f)\). Put \(\psi_u=|u^TX|/\mu_0\). With
Gaussian output inner product, let \[
 R_t=\int\psi_u\,dM_f-\sum_i a_i\psi_{e_i},\quad
 \mathcal H(u)=\langle\psi_u,R_t\rangle,\qquad E=\|R_t\|^2/2 .
\] By Appendix S Lemma 1 the motion exists uniquely,
\(u'=-\nabla_s\mathcal H\) and the log squared length rate is
\(-4\mathcal H\), with \(\nabla_s\) the spherical gradient. Thus full
energy decreases. Reflections, permutations within groups and rotations
off the span preserve the full law. A maximum of nonnegative quantities
over an empty set is zero. Component log equations are used on nonzero
components. Zero components remain zero by reflection and uniqueness,
and their multiplicative comparisons have the corresponding zero values.
A restricted class need only have coordinate reflections and
permutations off the span to have diagonal covariance with equal
complementary entries.

Use the centred kernel and constants of Appendix S (S.4) and Appendix S
(S.5), \[
\begin{gathered}
 J(t)=\sqrt{1-t^2}+t\arcsin t-1=\sum_{j\ge1}\eta_j^{\rm ker} t^{2j},
 \\
 b=J(1),\quad \alpha=\pi/2,\quad \beta=b-1/2,\\
 G_0=2b,\quad\theta=1-1/G_0,\quad G(t)=\arcsin(t)/t-1 .
\end{gathered}
\] The continuous quotient at zero gives \(G(0)=0\). Write
\(U_{\rm W}=1+G\) and \(J_4(t)=J(t)-t^2/2\). The positive series gives
\(\eta_1^{\rm ker}=1/2,\eta_2^{\rm ker}=1/24\) and
\(\sum 2j\eta_j^{\rm ker}=\alpha\). Squared centred output norm is the
sum of squared moment tensor errors weighted by \(\eta_j^{\rm ker}\) at
orders \(2j\), by expanding the double integral. Conditional expectation
on a set of axes replaces each direction by its projection in these
tensors, since independent copies of the unobserved inputs give the
projected dot product. We lift projected tests and sources with unused
lengths on mutually orthogonal extra axes.

A positive measure of covariance operator norm \(N\) contributes at most
\(CN\) to the centred field through spherical order two. For value and
gradient use \(J(t)\le bt^2\), \(|J'(t)|\le\alpha|t|\) and
Cauchy-Schwarz. For the Hessian use Appendix S (S.6) on \(|t|>1/2\), of
mass at most \(4N\), and bounded \(J''\) elsewhere. Furthermore if the
covariance norms are bounded and the residual norm tends to zero, its
field tends uniformly to zero through order two. Indeed the values tend
to zero by pairing. The second derivatives along unit great circles are
uniformly Lipschitz. For \(v\) a dot product along the circle use
\(v''=-v\) to bound the third derivative by \(C(v^2+(v')^2)\) for
\(|v|\le1/2\), and the uniform Lipschitz bound in Appendix S (S.6)
elsewhere. Integrate and use second differences.

The date of weight \(a\) is \(t_a=x/(2a)\). Distinct dates are separated
by at least \(\Delta x/(2\kappa^3)\) since
\(|t_{a_i}-t_{a_j}|/x=a_{\min}|\omega_i-\omega_j|/(2\omega_i\omega_j)\).
Use actual weights and dates throughout. Replacing waiting teachers
\(W\) by their means gives reduced energy \[
 E^r=E-\frac b2\sum_{W}a_i^2+\sum_{W}a_i\int J(u_i)dM_f
\] by Appendix S (S.7). Any increase costs at most \(C B_W\) at the
endpoint, where \(B_W=\int |u_W|^2dM_f\). Unless specified otherwise,
constants \(c,C\) may change and depend on the alphabet and start bounds
and earlier choices. In the other size range below the bounds may also
use an upper bound on \(K\) along a bounded subsequence. All estimates
up to a stated time apply on available prefixes, except conclusions
requiring the stated duration.

Let \(O\) contain all lines through the last large group, including any
earlier small groups. Thus \(p=|O|=k-O(H^{101})\). Let \(I\) contain the
lines already treated in the final string. We keep the assigned classes
on \(O\) fixed up to specified exclusions. We redefine classes near
\(I\) at each arrival.

\subsection{Centred estimates}

Use a reflected measure \(\nu\) of mass \(R_\nu\), a projection \(z\) on
\(s\ge1\) axes, and lift by \(r=(1-|z|^2)^{1/2}\) (in this proof \(r\)
in local calculations is a directional length). Use the centred kernel
\(J(z\cdot v)\) and positive target weights \(a'_i\in[1/2,2R_0]\). Write
\(w\) for residual norm, \(h\) for field and
\(g^2=\int(4h^2+|\nabla_s h|^2)d\nu\), using the spherical gradient on
the lift. Write \(B_i=\int z_i^2d\nu\), \(D_i=\int z_i^2(1-z_i^2)d\nu\),
\(Q=\sum D_i\). For sufficiently small \(w\), \[
 \|(B_i-a'_i)\|_2+\|(D_i)\|_2\le Cw,\quad
 g\ge c s^{-1/4}w^{3/2},\qquad
 |h(e_i)|\le C(g+w^{1/3}D_i),\quad a'_i-B_i\le Cg .              \tag{T.4}
\]

These are Appendix S Lemma 2 in the centred projected case and the
diagonal tensor bounds just proved. For the latter subtract the fourth
diagonal from the second. In particular \(Q\le C\sqrt{s}\,w\). Only
reflections, finite mass and the displayed weight interval are required.
Also \(h(e_i)\le b(B_i-a'_i)-D_i/24\) by the series.

We need two simple consequences. With \(J_i=J(z_i)\), \[
 h=\sum h(e_i)J_i/b+W_+,\qquad W_+\ge0 .                         \tag{T.5}
\] Indeed the mixed powers after sign averaging are nonnegative and
\(J(st)-J(s)J(t)/b\) is \(b\) times the covariance of \(s^{2j},t^{2j}\)
under probabilities \(\eta_j^{\rm ker}/b\). Thus the negative field is
at most \(C(g+w^{4/3})\). At sufficiently small \(|z|\), the derivative
of the pure difference in \(|z_i|\) is nonnegative, since
\(2j|z_i|^{2j-1}\) decreases and \(|v_i|^{2j}\) decreases. The mixed
terms increase radially. Consequently for \(\phi=\arcsin|z|\) small,
\(\partial_\phi h\ge-C(g+w^{4/3})\phi\). We give the corresponding
estimate near a pole in (T.16) below.

One more identity will be useful. For the unprojected row equation, the
contribution of this field to the log speed of a row component outside
the block is \(\mathcal C_h=z\cdot\partial h-2h\) by differentiating
squared length times the field. It satisfies \[
 \int r^2|\mathcal C_h|\,d\nu\le C(\sqrt Q\,g+w Q).              \tag{T.6}
\] Indeed \(r^2|z\cdot\partial h|\le r|z||\nabla_s h|\),
\(r^2|z|^2\le\sum z_i^2(1-z_i^2)\) and \(|h(z)|\le Cw|z|^2\) by the
feature norm \(\sqrt{J(|z|^2)}\).

\subsection{Labels and the first start}

The following notation for size bounds is local to this proof. \(P_H\)
in estimates denotes a possibly different fixed power of \(H\) at each
occurrence. Write \(E_H=\exp((\log H)^{C})\) with the exponent also
allowed to increase a finite number of times. Thus \(E_H=k^{o(1)}\). An
error called a power saving is \(O(k^{-\delta})\) for some fixed
\(\delta>0\), allowed to decrease finitely many times. A negligible
discard has mass \(O(\exp(-k^\gamma))\) for some \(\gamma>0\).

\paragraph{Preparation through the last large group}

Write \(y\) for directional length outside the teacher span. For each
group in the final string take \(t_s=t_a-FH/a\), with \(F\) chosen last
among the preparation constants. Use the full start of Appendix S (S.16)
through Appendix S (S.18) and the extension Appendix S (S.59) and
Appendix S (S.60). In detail, use the initial interval of Appendix S
(S.11) with \(x\le k^2\) and a fixed horizon exponent \(U>12+C_x\).
Include every group through \(O\) and omit only the final string from
moment, score and competitor tests from reset. Keep all weights in the
mean. The required omitted length bound through the first \(t_s\)
follows on the original good set from Appendix S (S.10) applied
coordinate by coordinate. Indeed the norm is at most
\(C\sqrt k x^{3/2}k^{-F}\), so one may use \(F-1\) for the omission
power in the full start. Each fixed omission precision is available by
increasing \(F\). The designated group has at least \(H^{100}\)
simultaneous hits, so the freeze with the additional teacher sum cut
applies. By Appendix S (S.58) and the waiting duration bound
accompanying Appendix S (S.18), activation is within \(O_U(H)\) of each
earlier date and hit follows within \(C\sqrt k\). These strips are
disjoint for large \(k\). The field through spherical order two is
bounded from reset to the first small start, and its integrated norm
through reset is \(O(x)\) by the initial interval estimate at Appendix S
(S.11).

There are between one and \(C H^{100}\) units of weight remaining, and
\(k/H^{114}\) units of time fit before \(t_s\). Thus Appendix S (S.64)
and Appendix S (S.65) apply, with \(x\le k^2\) and any required fixed
precision for pole chords and unassigned mass. Write \(M^0,b_i^0\) for
the retained complementary and old moments, and \(p_i\) for old assigned
masses. We have \[
 L_0=M^0+\sum_O b_i^0\in[c/H,H^{120}],\quad M^0\ge k^{-C_0},
 \quad \max b_i^0+|l|+\max |p_i-a_i|\le C H^{120}/k .           \tag{T.7}
\] The polynomial floor follows from the floor on \(\sqrt{M^0/L_0}\) in
Appendix S (S.65). Its exponent depends on the fixed horizon and data,
independently of the final assignment precision and \(F\).

\paragraph{Independence at each start}

For our classifications restrict further to the product set where each
teacher group norm is at most \(x\), \(||q_o|/\sqrt d-1|\le d^{-1/4}/4\)
on the complement, and \(\max_{j>k}q_j^2\le x^3\). This implies the good
conditions of Appendix S (S.11) since there are finitely many groups.
Failure costs \(O(e^{-c x^2})\) by the chi-square exponential moment at
\(1/4\), \(x^2/k\to\infty\), and a union bound. The same bound with
smaller \(c\) holds for the mass through our endpoint. Indeed the
starting mass is at most \(Ce^x\) and the integrated supremum of the
field is \(O(x)\), initially as above and subsequently on the bounds
proved below. We include the mass bound as a provisional test on each
prefix.

Let \(W\) be all lines still waiting at the start under consideration.
By Appendix S (S.10), through \(t_s\) on the product set
\(|u_W|/y\le Cx e^{-a(t_a-t)}\). Consequently \[
 B_W(t)\le C S_f(t)x^2 e^{-2a(t_a-t)}+O(e^{-c x^2}),
 \qquad u_j(t_s)/y(t_s)=k^{-F}q_j(1+O(k^{-N_0}))\quad(j\text{ arriving}).
 \tag{T.8}
\] Here \(N_0\) is any required fixed precision. Indeed by Appendix S
(S.9), \(\int_0^{Cx} S_f=O(kx+x)\) and \(S_f\le Ck\) after time one.
Integrating Appendix S (S.8) gives nonlinear cost \(O(x^3 k^{-2F})\),
student cost \(O((kx+x)xk^{-F}+e^{-cx})\) and complementary cost
\(O((kx+x)/\sqrt{d-k})\). The initial relative error is \(O(d^{-1/4})\).

For a reference trajectory set the marks in \(W\) to zero at
initialization, renormalize the initial direction, keep the same initial
squared radius and evolve in the same actual field. At \(t_s\) the
normalized projection on all earlier axes plus complement differs from
the reference direction by at most \(k^{-N_0}\), and the log squared
lengths differ by at most this much. We prove this inductively using
only completed intervals.

On the first unit the angular Hessian has bounded integral by the
initial interval at Appendix S (S.11), since the constant part has no
angular derivatives. The projection velocity is the tangential
projection divided by the projection length. The forcing due to the
missing axes is bounded by \(C(k+S_f)|u_W/y|\). Starting at equal
restricted directions, integrate the distance inequality and then the
log mass and intervening log ratio differences. All errors at time one
cost at most a polynomial in \(k,x\) times \(d^{-1/2}\). Indeed the
divided velocities have Lipschitz bound \(C(k+S_f)\) by Appendix S
(S.6), integrating the component derivative from its reflected zero on a
face and dividing directly away from the face. Use the fixed
complementary meridian by full rotations.

After time one this Lipschitz bound is \(Ck\). Away from strips about
earlier dates let \(\mathcal I\) consist of learned axes and complement,
and \(\mathcal J\) of earlier axes still to arrive. Compare by
\(d_{\mathcal I}+\sqrt{\sigma}\,l_{\mathcal J}\), where
\(d_{\mathcal I}\) is spherical distance on the normalized restriction
and \(l_{\mathcal J}\) is maximum difference of log absolute ratios to
complement. Take \(\sigma=k^{-C_2}\) with \(Ck\sqrt\sigma<1/8\). Here
the bound \(Ck\) for divided rates is a Lipschitz bound as well. In a
chart \(u=(\sin\phi,\cos\phi\,v)\) about the relevant equator, divide
the angular derivative by \(\sin\phi\) by integrating its derivative
from zero. The spherical Hessian is Lipschitz with constant \(Ck\) by
the formula in Appendix S (S.6), since the rank one term is Lipschitz in
the projected vector and arcsine is Lipschitz in angle. Off the chart
the denominator is bounded below. For \(y\) use the same complementary
meridian on both paths. The intervening ratio norms are at most
\(\sigma\) on both paths by Appendix S (S.10) outside strips with
sufficiently large \(C_F H\) margins. Their difference is at most
\(2\sigma l_{\mathcal J}\). Reconstruction adjoins the ratios times the
complementary length and normalizes. Its first two derivatives are
bounded, so the derivative of the restricted velocity differs from the
zero-ratio derivative by \(O(k\sigma)\) for these intervening
coordinates. Treat \(W\) separately as forcing. The resulting growth
coefficient is at most the restricted Hessian norm plus \(1/8\), with
forcing \(Ckx e^{-a(t_a-t)}\). In a strip include the arriving axes in
the distance and retain weighted logs of the later intervening ratios.
The Hessian there is bounded by the covariance estimates, and the
weighted logs add at most \(Ck\sqrt\sigma\). Switches cost at most
polynomial factors since the remaining ratios are small. Zero marks may
be omitted.

The total strip length is \(o(x)\), using \(O_F(H+\sqrt k)\) for each
date through the last large group. For subsequent completed dates
include the entire window and the date with the same logarithmic
margins, of total length \(O_F(H)+\sum_j O(k^{\xi_j})\). On the
intervening intervals through the large hits the restricted Hessian has
integral \(O(H)+o(x)\). Indeed before the first date the restriction to
the complementary sphere is constant. Otherwise use Appendix S (S.24)
and Appendix S (S.30) for the integrated maximum learned background
moment and pole error. Indeed \(M\) and its reciprocal have polynomial
bounds in the full start, so the logarithm in the integral bound is
\(O_U(H)\). The maximum costs at most the sum over the bounded number of
distinct weights. Combine this with the covariance estimate on the
restriction, negligible chord, tail and complementary errors and zero
contribution from waiting teachers. After the last large hit use
Appendix S (S.60) and Appendix S (S.64). After small exits the
restricted Hessian is \(o(1)\) pointwise by the reduced norm and the
second difference estimate above.

For the first small start, average Appendix S (S.64) in the middle third
of the preceding gap. At one time the pole error norm is
\(O(\sqrt k H/x)\), the centred background squared norm is
\(O((N+kH/x)H/x)+o(1)\) by trace times maximum, where \(N\) is the
remaining weight, and the mean is \(O(H/x)\). Hence the reduced norm is
\(o(1)\). By Appendix S (S.7) and the waiting trace in (T.8) this
persists through the final third. Thus on the final fraction in every
case the restricted Hessian is below \(1/8\). Up to this fraction the
growth kernel is bounded by \(\exp((t-v)/4+o(x))\) including switches.
Since \(a\ge1\), the initial and earlier forcing errors are
exponentially small even after propagation to \(t_s\). On the final
fraction \(\mathcal J\) is empty. If \(v_0\) is its left endpoint, the
distance at \(t\) is at most its initial value there times
\(e^{(t-v_0)/8}\) plus \(Ckx e^{-a(t_a-t)}\) by integration. The
contribution at \(t_s\) from times before \(v_0\) is exponentially small
since \(t_s-v_0\gtrsim x\) and the earlier forcing decays backwards at
rate \(a\). Integrate the log mass difference using \(Ck\) times the sum
of the distance and the omitted ratio norm. The cost is
\(k^{O(1)}k^{-F}\), with polynomial exponent independent of \(F\). This
proves the claimed accuracy.

Consequently any reference class measurable in past and complementary
data, including an old-mark indicator, has its new-mark mass bounded on
both sides by its reference mass times the product Gaussian measure on
the cut, times \(1+O(k^{-N_0})\). This follows by integration of the log
radius comparison. Normalizing the truncated Gaussian costs
exponentially little. Situations requiring lower bins below use bins
inside the cut. For a clock assignment selected later only the upper
bound on the initial witness set is used.

\paragraph{Fixed classes and exclusions}

On the product set take the original survivors through freeze as the
core before raw exclusions. Survival depends only on old and
complementary marks since the moments and the grid are deterministic.
The score cut \(q_i^2/2\ge H^5\) costs at most \(Ck e^{-H^5}\) in
probability. For the length tests Appendix S (S.19) and the separate
teacher cut immediately following it the exponential moment Appendix S
(S.48) and the \(H^{98}\) mass floor give failure \(O(e^{-cH^{98}})\) at
fixed tolerance for the full sum through hit. For the separate teacher
sum the test is imposed only when its expectation divided by the maximum
moment is at least \(H^{40}\). Scaling the weights by their maximum in
the same exponential moment gives failure \(O(e^{-cH^{40}})\), also at
freeze where the ratio is at least \(cH^{100}\) by simultaneous hits.
There are polynomially many tests. The retained mass is
\((1+O(H^{-8}))L_0\) by Appendix S (S.67), with individual squared
lengths \(L_0(1+O(H^{-8}))\) on the raw restrictions below. Indeed
Appendix S (S.42) and Appendix S (S.43) compare the retained lift moduli
to the marks with relative error \(O(H^{-10})\) as in Appendix S (S.66),
and squared length to \(Z^2\) with the same error. The raw group sums
below and (T.7) give \(Z^2/L_0=1+O(H^{-8})\).

On the other labels assign to signed old poles by the reference
direction within chord \(k^{-D}\), choosing \(N_0>10D+100\) and original
precision much higher than \(D\). This includes every original
assignment on the product set and adds at most the unassigned mass, by
the reference comparison and the chord and tail bounds of the extension
at Appendix S (S.60). The core is left unchanged. Only eligibility
outside the core and the reference direction are used for the new
assignments, irrespective of how an original assignment was selected.
Actual chords are at most \(2k^{-D}\). The leftover class \(\mathcal B\)
has mass at most \(k^{-D}\). These assignments and the two other classes
remain fixed subject to the following exclusions.

Impose two raw restrictions only on the core and \(\mathcal B\). Require
\(\max_O q_i^2\le k^{.01}\) and, on each old group of size at least
\(k^{1/2}\), mean square within \(k^{-.05}\) of one. Failure has
probability at most \(e^{-k^{c_r}}\) for any sufficiently small
\(0<c_r<.01\) by Appendix S (S.48). This is negligible in mass too. For
survivors use the polynomial length bound from Appendix S (S.42) and the
retained comparison. On unassigned tails the gain estimate at Appendix S
(S.57) has exponent \((1-\kappa_A)w\) at score level \(w\), of
probability at most \(\exp(-(1-\zeta)w)\) up to polynomial factors with
\(\zeta<\kappa_A/2\). Below \(k^{c_r}/2\) use raw failure probability,
above it sum with this strict saving. The initial interval costs only
polynomial mass on the good set by the reset comparison at Appendix S
(S.11), and the extension costs a polynomial by Appendix S (S.64) and
Appendix S (S.60).

At each start remove \(|q_N|>k^\epsilon\) for the arriving block \(N\)
from every still represented class, including the fixed old assignments.
The reference law gives mass cost
\(Ck\,2^{|N|/2}e^{-k^{2\epsilon}/4}\le e^{-c k^{2\epsilon}}\). All prior
decisions defining the fixed classes on the product set concern only
past and complementary marks. Recalculate masses after removal, leaving
the ratio weights below unchanged. The resulting jumps are exponentially
small. Keep the actual contribution of every excluded class, including
its mean, in the field. Only these mark failures, the raw failures and
the original product failure are set aside. A label leaving a retained
background during an arrival stays in the represented measure. Write
\(\nu\) for the measure on the core and \(\mathcal B\) together.

\subsection{Quantities passed between windows}

On \(\nu\) put \(z=u_I\), \(r^2=1-|z|^2\), \(L=\int r^2d\nu\),
\(m_i=\int u_i^2d\nu\) for \(i\in O\), \(B=\sum_O m_i\). The unlearned
coordinates on a plateau through the next start are as small as any
prescribed fixed power by (T.8), Appendix S (S.10). On a transition
include its arriving coordinates in \(z\) when measuring the outgoing
\(r\). Write \(\eta_i=p_i-a_i\) for the fixed old classes and
\(d_i=m_i+\eta_i\). Keep deterministic numbers \(v_i\) initially
\(b_i^0/M^0\), evolving by \[
 (\log v_i)'=-2d_i,\quad f_0=(1+\sum v_i)^{-1}=\lambda^2,
 \quad f_i=f_0 v_i .                                             \tag{T.9}
\] They are constant within equal old groups. We will maintain \[
 \begin{split}
 &\max f_i\le E_H/k,\qquad \lambda\ge k^{-C_3},\\
 &|u_i|/y=\sqrt{v_i}|q_i|\exp(O(H^{-8}))\quad\text{on the core},\\
 &|u_i|/y\ge\sqrt{v_i}|q_i|\exp(-O(H^{-8})-w_i)
     \quad\text{on }\mathcal B,\qquad w_i\ge0,\quad\sum w_i\le C H .
 \end{split}                                                     \tag{T.10}
\] Initially the retained log comparison follows from Appendix S (S.42)
and Appendix S (S.43) as used at Appendix S (S.66). For other labels the
complementary modulus still has relative error \(O(H^{-10})\). In the
old modulus equation only the term \(-(p_i-a_i)_+G(u_i)\) can cause
additional loss, bounded in integral by \(w_i=C\int (p_i-a_i)_+u_i^2\).
Its sum is \(O(H)\) by Appendix S (S.30) and Appendix S (S.64), using
the common learned maximum bound from the damped equation Appendix S
(S.31) on learned intervals (or summing the maxima for the finitely many
groups). For the first line at initialization \(f_i=b_i^0/L_0\) and
\(f_0=M^0/L_0\) by (T.7). At later times we use the following
implication under (T.10). By the raw cuts,
\(\sum f_i q_i^2=\sum f_i+O(k^{-.04})\) uniformly for all such weights.
In fact groups of size at least \(k^{1/2}\) contribute at most
\(k^{-.05}\sum f_i\) to the sum of absolute group errors. The other
groups contribute at most
\(Q_{\max}k^{1/2}(1+k^{.01})E_H/k=o(k^{-.4})\). The loss from the
\(w_i\) is at most \(2\max f_i\,k^{.01}\sum w_i\). Thus with
\(r_0^2=y^2+|u_O|^2\), \[
 y/r_0=(1+O(H^{-8}))\lambda,\quad
 \max_O u_i^2/r_0^2\le k^{-.98}\quad\text{on the core},\qquad
 y/r_0\le(1+O(H^{-8}))\lambda\quad\text{on }\mathcal B.            \tag{T.11}
\] This holds even in a small-pole cap. At a start
\(r_0/r=1+O(k^{-N_0})\) by the ratio estimate. When a stronger bound on
the maximum is needed under a bootstrap we will use \(k^{-.98}\), so no
little-oh precision in the raw comparison beyond (T.10) is needed.

For a set of small lines \(I\) define
\(T_I=\min(1,\min_{i\in I}(1-u_i^2))\) (one for the empty set). We
maintain \[
 \int_{\mathcal B} T_I\,d\nu\le k^{-D'},\qquad
 \rho_O\le k^{-D'},                                              \tag{T.12}
\] where \(\rho_O\) is the maximum old assigned chord and \(D'\) is a
large precision allowed to decrease. In particular
\(\int_{\mathcal B} r^2d\nu\le k^{-D'}\). This weighted quantity remains
useful after some of \(\mathcal B\) has joined a new pole. At a start
and a transition exit require \[
 E_H^{-1}\le L\le P_H,\quad R_\nu\le P_H,\quad
 |l|+\max|\eta_i|\le k^{-1}E_H,\quad
 w_I\le k^{-\delta},                                           \tag{T.13}
\] where \(w_I\) is the centred norm of (T.4) on \(\nu\) with the true
weights on \(I\) (zero on the empty set). At the first start take
\(D'=D-1\) and \(\delta=.01\). These estimates follow from (T.7) and the
tail precision. For \(I=\varnothing\) put \(Q=w_I=0\) and omit
assertions about poles and gradient for the empty problem.

We carry also the fixed core and \(\mathcal B\) membership,
\(q_i^2\le2H^5\) on the core, the two old raw restrictions on both
classes, and the symmetries and past-mark measurability on the product
set. For every \(i\in O\) require \[
 L^{-1}\int_{\rm core}{\bf1}_{1/2\le |q_i|\le2}\,r^2d\nu\ge E_H^{-1}.
\] Initially this holds by the probability and individual length
estimates above. At exit use the outgoing \(r\). Keep the prior field
and strip estimates for the next reference comparison and the separate
exclusion bounds. All positive \(v_i\) continue through each window by
(T.9).

\subsection{One small arrival}

Assume these inputs with \(\delta\le .01\). Denote the arriving block by
\(N\), of size \(n\) and weight \(a\). Choose \(\epsilon\) small
compared with \(\delta\) and make the mark cut above. Use a window of
length at most \(k^\xi\), \(\xi\) small compared with \(\epsilon\) and
every earlier discard exponent. In this window \(E_H\) can absorb fixed
products of earlier \(E_H\) and \(P_H\) factors.

Use the reference classification above on \(\nu\). Assign to previous
small poles at chord \(\le k^{-\delta/8}\) and take as principal the
core with previous small length \(\le k^{-\delta/8}\). All others are
ordinary tails for this transition. By (T.4), the square \(>1/2\) cut
costs \(O(\sqrt{|I|}\,w_I)\) in summed mass error and squared chord, and
the remaining integrated small square is at most \(2Q\). These
inequalities follow by bounding
\(|{\bf1}_{u_i^2>1/2}-u_i^2|\le2u_i^2(1-u_i^2)\) and summing. Apply them
before the reference cuts, transferring moments by (T.8) and the
reference accuracy. Markov\textquotesingle s inequality at half the
cutoff and (T.12) give summed assigned mass errors, integrated squared
chords, ordinary tail mass and discrepancy of principal mass from \(L\)
all \(\le k^{-\delta/2}\) for large \(k\). The ordinary tails from
\(\mathcal B\) alone have mass \(\le k^{-D'+1}\), by the threshold and
(T.12). Since these are reference classes, the corresponding Gaussian
upper bounds hold with the same prefactors up to a factor two by
reference independence. All start cuts are on the product set, so lower
bin bounds use the actual Gaussian law there. On principal labels
\(y/\lambda=
1+O(H^{-8})\) and on all of \(\nu\), \(y\le(1+O(H^{-8}))\lambda r_0\).
In particular on a previous small assignment the new ratios to its axis
start at most \(Ck^{-F}|q|\lambda\) times its actual chord. On fixed old
assignments use the same estimate without \(\lambda\).

\paragraph{Comparison estimates}

Write \(\mu\) for \(\nu\) outside the previous small assignments. Use
\(z_N=u_N\), \(r_N=\sqrt{1-|z_N|^2}\) and set \[
 R_\mu=\int d\mu,\qquad h_N(z)=\int J(z\cdot v_N)d\mu(v)-a\sum_{j\in N} J(z_j).
\] Write \(w_N\) for its centred residual norm. Use \(r_N\) as the
complementary coordinate in this projected problem. The previous small
assignments are temporary, with maximum chord \(\rho_I\). At the end of
the window we use all of \(\nu\) again.

Put \(\sigma=\delta/100\), take \(\epsilon<\sigma/100\) and
\(\xi<\epsilon/1000\). Test previous small chords, their individual mass
errors and \(\int |u_I|^2d\mu\) at \(k^{-\sigma}\), old chords at
\(k^{-D'+C_3+5}\), (T.12)\textquotesingle s integral with \(I\cup N\) at
\(k^{-D'+4}\), \(R_\nu\le k^{2\xi}\), and
\(|l|+\max|\eta_i|\le k^{-.8}\). Also test the change in each log ratio
\(|u_i|/y\) on \(\nu\) for \(i\in O\) at \(k^{-.2}\). These tests start
strictly since \(T_{I\cup N}\le T_I\). Use the incoming weights in
(T.11) with the log change test, and \(u_i^2\le T_{I\cup N}\) on
\(\mathcal B\). Thus \(m_i\le k^{-.98}R_\nu+k^{-D'+4}\) by (T.11) with
slack. Old pole averaging gives \[
 p_i'=2p_i(l-G_0\eta_i-m_i+e_i),\qquad
 |e_i|\le C\int u_i^4d\nu+O(k^2\rho_O)+\text{negligible}.         \tag{T.14}
\] Indeed \(2J(t)=t^2+O(t^4)\) and pole tests are stationary by
reflection. All new second moments are bounded by a fixed constant by
Appendix S (S.7), permutation within \(N\) and the quadratic tensor
bound, since at entry the reduced energy including \(N\) is
\(bna^2/2+o(1)\). In fact the degree two estimate gives
\(\sum_{j\in N}(B_j-a)^2\le Cn\) for full moments \(B_j\), which are
equal by symmetry. The energy can subsequently rise by at most the
negligible later trace times a constant. For the entry estimate use
(T.13), the pole \(\ell^2\) errors, and the projection bound below.
Later ratios are exponentially small by Appendix S (S.10). The other
covariance entries are bounded by the tests, giving fixed field bounds
by the covariance estimate. On \(O\) the log ratio change improves by
Appendix S (S.8), since the extra term costs \(C\sqrt{R_\nu m_i}\) plus
\(O(k^2\rho_O)\) after collapsing old poles. This proves (T.10) with
additional log errors of order \(O(k^{-.2})\) also from (T.9). For
(T.14) one may bound the fourth moment by \(m_i\). For the pole
equations centre \(l\) at \(T_0/(p/G_0+1/2)\) and \(\eta_i\) at that
value divided by \(G_0\), where
\(T_0=l/2+\sum\eta_i=A_{\rm tot}-\sum_O a_i-R_\nu\) up to discards. We
have \(|R_\nu'|\le CR_\nu\) and the summed forcing is
\(O(R_\nu+k^3\rho_O)\) since \(\sum m_i\le R_\nu\). The centred system
has positive transport between the centre and the leaves, with zero sum.
The unit contraction proved below for (T.20) gives sum norm
\(O(E_H+k^{2\xi})\). The centre has damping \(ck\) and each leaf
constant damping, so scalar integration with the bound on \(m_i\) gives
\(|l|+\max|\eta_i|\le k^{-.95}\). The same proof gives \(k^{-1}E_H\)
when \(R_\nu\le P_H\) and (T.12) holds with the enlarged set, since by
(T.10) and the original score cut \(q_i^2\le 2H^5\) on the core,
\(m_i\le E_H R_\nu/k+k^{-D'+4}\). We use this sharper core bound below
too.

On the tests, projected value, angular velocity, log mass and divided
spherical rates have error \(\le k^{-\sigma/10}\) in the comparison with
\(h_N\), after removing later centred teachers. Indeed collapse previous
assignments at cost \(C P_H k^{-\sigma}\) in value, old assignments at
cost \(Ck\rho_O\), and use orthogonality or \(\sum J(u_i)\le b\) on pole
errors. For \(\mu\) the omission costs
\(C\sqrt{R_\nu(\max m_i+k^{-\sigma}+S_f/(d-k))}\) plus exponentially
small terms by covariance and Cauchy-Schwarz. The Lipschitz bound on
spherical second derivatives on great circles is \(O(1+R_\nu)\) by
Appendix S (S.6) on the lift, interpolating only the omitted student
part. Taking second and first differences at step \(k^{-\sigma/7}\), and
integrating from the equators by reflection, gives the claimed bound.
The two costs in the second difference are
\(O(k^{-\sigma/2+\xi+2\sigma/7}+k^{2\xi-\sigma/7})=o(k^{-\sigma/10})\).
The collapsed pole terms already satisfy the required estimate through
order two by the kernel Hessian and the covariance bound. On good labels
the later terms cost exponentially little even in the \(r_N\) average
since \(|u_{\rm later}|^2/r_N^2\le |u_{\rm later}|^2/y^2\) and we can
use Appendix S (S.10). For a reflected error field of spherical \(C^2\)
norm \(b_e\), the spherical gradient component divided by the
corresponding coordinate is \(O(b_e)\) by integration along a meridian
from its equator. For \(r_N\) average these log rates with weights
\(u_j^2/r_N^2\) outside \(N\). The omitted teacher terms in this average
and in the common angular subtraction are negligible by the ratio bound.
These divided estimates concern spherical rates or their differences. In
particular all previous components and \(y\) divided by \(r_N\) have
absolute log speed at most \(C k^{-\sigma/10}\). For mass,
\(|(\int d\mu)'|\le Cn+Ck^{-\sigma/10}R_\nu\) since
\(|h_N|\le C|z_N|^2\) by the new covariance bound. Previous small pole
mass errors improve by their individual damped equations as in (T.14),
with forcing bounded by \(C(|l|+\int |u_I|^2d\mu+
P_H\rho_I^2+k^2\rho_O)\), using Taylor at the poles for both tests and
sources. Here \(\rho_I\) is their maximum chord. Use the improved
projection and chord bounds below for this forcing. For clarity, the
full norm comparison used at entry and exit with (T.13) follows by first
collapsing the old assignments (norm cost \(Ck\rho_O\) by the feature
derivative), then charging their mass errors by \(C\sqrt k\max|\eta_i|\)
and the mean by \(|l|/2\). For the remaining \(\nu\), conditioning on
the small axes loses squared norm at most
\(C R_\nu^{3/2}\sqrt{\max m_i+S_f/(d-k)+B_W}\), where \(B_W\) is the
trace on still omitted lines. This follows by subtracting the student
kernel double integrals, applying the Lipschitz bound for \(J\) and then
Cauchy-Schwarz with the omitted covariance. At entry include the
arriving lines in the omitted set for this estimate, then use Appendix S
(S.7) to restore them. At exit omit only future lines. The norm
comparison for the enlarged small block follows by orthogonal
projection. Indeed the squared conditional projection error on \(\mu\)
costs at most \(C R_\nu^{3/2}(\int |u_I|^2d\mu)^{1/2}\), and previous
assignments cost \(C P_H\) times chord plus summed mass error. All
estimates are on prefixes.

\paragraph{Incoming estimates}

Freeze \(L,\lambda\) at entry for the window scales \(K=L+n+2\) and
\(s=t-t_a+a^{-1}\log\lambda\). In particular
\(e^{as(t_s)}=\lambda k^{-F}\). Write \(q\) now for the arriving marks.
By sign pairing as in Appendix S (S.8), relative to \(r_N\) each new
angular log rate is \(a U_{\rm W}(u_i)\) minus the projected student
quotient up to \(O(k^{-\sigma/10})\). The quotient is nonnegative. A
trial bound \(C|q|e^{as}\) on \(|z_N|/r_N\) gives integrated excess over
\(a\) at most \(C(|q|^2e^{2as}+k^{-\sigma/11})\) until \(|q|e^{as}=c_0\)
for small fixed \(c_0\). This improves the trial bound. The same bound
controls absolute log mass change. After crossing, the remaining time to
an incoming endpoint is \(O(1+\log_+(|q|e^{as}))\) at bounded rates.
Thus the mass multiplier is at most \(C(1+|q|e^{as})^C\). Integrating
against the initial Gaussian marginal gives trace
\(\int |z_N|^2d\mu\le CK^2 e^{2as}\) when \(ne^{2as}\ll1\), since all
fixed moments of \(|q|/\sqrt n\) are bounded. At small ratio the
projected arcsine arguments stay away from the endpoints and the
quotient is at most \(C\int v_i^2d\mu\). For \(|q|e^{as_0}\le c_0\)
integration to \(s_0\) gives \[
 \frac{u_i(s_0)}{r_N(s_0)}= f q_i e^{as_0}\exp O((|q|^2+K^2)e^{2as_0}+k^{-\sigma/11}),
 \qquad f=y(t_s)/(\lambda r_N(t_s)) .                            \tag{T.15}
\] Here \(f=1+O(H^{-8})\) on the principal class and \(f\le1+O(H^{-8})\)
elsewhere in \(\mu\). The same factor occurs in every coordinate, even
when it is arbitrarily small. A zero factor stays zero.

\paragraph{Arrival with a diverging effective size}

Pass to subsequences at each start. If \(K\to\infty\) and \(L\ge1\) put
\(h=\log K\). For \(L<1\) put \(h=\log K+\log(1/L)+\log\log H\) and use
this argument if \(K\ge h^{1000}\). In both cases
\(\log K\le h\le(\log H)^C\), \(K\ge h^{1000}\) eventually and
\(e^{-h}\le L\le K\). We give the clock argument for these scales. The
clock measures the accumulated growth of a lifted coordinate while the
new poles have little mass. A bin of large marks gives an upper bound on
the time still available once the clock passes a specified value. This
bound will control the mass of all large marks together.

Start at \(s_0=-F_1h/a\). Set \(J_c=D_c h\) and use grid spacing
\(K^{-6}\). Keep as background the principal rows with \(|q|\le K^2\),
\(|\sum q_i^2-n|\le h^{-12}\max(n,K{\bf1}_{n<K/4})\) and every score
\(s_i=q_i^2/2<h^5\). All other rows of \(\mu\) are tails. Only failure
of \(|q|\le K^2\) or of the displayed sum test makes a tail ineligible
for insertion. A score at least \(h^5\) excludes a principal row from
the background and still permits insertion if these two tests pass. Each
other tail may be inserted once, into a class near a new signed pole.
Write \(M_c,b_c\) for the background moments of \(r_N\) and each new
coordinate respectively, \(L_c=M_c+nb_c\), and \(p_{\rm new}\) for the
inserted mass per axis. All axes have equal moments and inserted masses
by symmetry. Activate at \(b_c=1/4\) and stop inserting at the first hit
\(p_{\rm new}\ge .1\), including a jump to this level.

Use the lift \[
 u_i=\sqrt{b_c}\,y_i/Z,\quad r_N=\sqrt{M_c}\,y_o/Z,\qquad
 Z^2=M_c y_o^2+b_c\sum_i y_i^2,\quad Z(s_0)=\sqrt{M_c(s_0)}.
\] Write \(V=\int_{\rm background}J_4(z_N\cdot v_N)d\mu(v)\),
\(d_c=b_c+p_{\rm new}-a\) and \[
 \mathcal C=(a-p_{\rm new})\sum_i(2J_4(u_i)-u_iJ_4'(u_i))-2V+z_N\cdot\partial V .
\] Represent inserted rows by poles for estimates only. The resulting
field is \(d_c|z_N|^2/2-(a-p_{\rm new})\sum J_4(u_i)+V\). Thus each
physical new component has log rate \[
 -d_c+(a-p_{\rm new})G(u_i)-\partial_i V/u_i+\mathcal C
\] and each complementary component has common rate \(\mathcal C\), up
to representation and outer errors for the lifted motion. For actual
future coordinates use only their negligible contribution to the
complementary average. This follows by adding \(-2h_N\) to the spherical
component log rate. Choose \(Z'/Z\) to cancel the common angular
subtraction, so that \[
\begin{gathered}
 (\log|y_i|)'=(a-p_{\rm new})G(u_i)+\epsilon_i,\\
 (\log y_o)'=\epsilon_o,\\
 (\log(\text{row length}/Z))'=\mathcal C+\text{representation and outer errors}.
\end{gathered}
\] Here \(\epsilon_i\) includes \(-\partial_iV/u_i\) and the subtracted
half log moment error. At each active grid insert eligible unassigned
tails for which \[
 |y_i|\ge e^{J_c}\max(1,\max_{j\ne i}|y_j|).
\] Use the incoming values. We prove strict improvements on a
provisional horizon \(C_{F_1}h+C'\sqrt K\) through hit. The charge is
the mass of each tail at first insertion or current truncation, summed
once per label.

\textbf{Initial bounds.} At \(s_0=-F_1h/a\) the large-mark and
sum-failure costs, including tilt and pre-hit gain, are
\(O(e^{-cK/h^{24}})\) times the initial prefactor. Indeed for
\(n\ge K/4\) use tolerance \(nh^{-12}\), otherwise \(Kh^{-12}\), by the
exponential moment Appendix S (S.48), and for \(|q|>K^2\) use
\(e^{-c K^4}\) against the polynomial tilt. Cauchy-Schwarz can halve
either exponent. The gain \(e^{C(F_1h+\sqrt K)}\) is absorbed. Initial
score deletion costs \(O(K(1+h^5)e^{-h^5})\) in relative moments up to a
constant by direct integration. The retained squared radius multiplier
from the incoming part is \(1+o(h^{-20})\), and (T.15) has relative
error \(o(h^{-20})\) there including \(H^{-8}\). This yields
\(M_c=(1+o(h^{-20}))L\), \(b_c=(1+o(h^{-20}))Le^{-2F_1 h}\). Use
\(Z(s_0)=\sqrt{M_c(s_0)}\) in the lift. The initial complementary
modulus is \(1+o(h^{-20})\), and the absolute values of the other moduli
on eligible labels are \(|q_i|(1+o(h^{-20}))\) on principal labels and
\(f|q_i|(1+o(h^{-20}))\) on ordinary tails. The incoming mass comparison
is relative to each label\textquotesingle s initial mass. The small
prefactors need no lower bound.

\textbf{Moment bounds.} Test the projected moment and retained
individual rate errors in supremum and absolute integral at \(h^{-10}\),
the integral \(\int b_c/L_c\) at \(h^{-25}\), assignment charge at
\(e^{-10J_c}\), chords at \(e^{-J_c/2}\). All further assignments use
incoming grid values, with no background deletions after the one sum
cut. The projected field has no mean or complementary ambient
derivative. Let the individual errors on retained rows be the deviations
of the component log rates from \(-d_c\) and zero respectively. By
averaging squared components, and at inserted poles by evaluating
\(-2h_N(e_i)\), the half log rates of \(M_c,b_c,p_{\rm new}\) have main
parts \(0,a-p_{\rm new}-b_c,G_0(a-p_{\rm new})-b_c\) between insertions.
Denote the last error by \(f^p\) on positive pole mass. Before hit,
collapsing the inserted rows and omitting unassigned tails costs
\(O(K e^{-J_c/2}+e^{-10J_c})\) through order two on these tests, since
\(p_{\rm new}\le .1\) before the hitting jump. By reflection this also
bounds the divided errors. Then \(M_c\asymp L\), \(b_c,p_{\rm new}\) are
bounded above by negative drift, activation takes \(O_{F_1}(h)\) with
\(\int_{\rm pre} b_c\le C\), and \(b_c\ge c\) from activation to hit by
the positive drift below \(.25\). Below \(.1\) the log pole/background
ratio gains at least a constant, so
\(\int_{\rm waiting}p_{\rm new}\le C\). After hit the sum floor and this
ratio on excursions give a pole floor. Indeed while waiting the half log
rate of \(b_c\) is positive below \(.25\) and bounded away from zero. On
positive pole mass the half log ratio rate is \((G_0-1)(a-p_{\rm new})\)
up to the rate errors and insertions only increase the ratio. Integrate
backwards from the last waiting value using \(b_c\asymp1\) on the active
interval. The hit jump is at most the charge. After hit, on excursions
of \(p_{\rm new}\) below \(.1\) the background stays above a constant if
it started there, or the sum \(b_c+p_{\rm new}\) has positive drift
below \(.25\). Thus the sum has a constant floor, and the increasing
ratio on each such excursion gives a constant pole floor.

Either \(n\ge K/4\) or \(M_c\gtrsim K\). Hence \(b_c/L_c\le C/K\) and
\(L_c\asymp K\) while active through hit. The integral of \(b_c/L_c\) is
\(O((F_1h+C'\sqrt K)/K)=o(h^{-25})\) on the proposed prefix, without
assuming the deadline. The sum cut controls \(M_c+b_c\sum q_j^2\) to
\(O(h^{-12}L_c)\) throughout. Log subtraction then gives retained mass
multiplier comparable to \(L_c/L\), and square \(\le Ch^5 b_c/L_c\). The
mixed moment costs \(Cb_c^2/L_c\) by integrating \(q_i^2q_j^2\) with the
starting factor \(L\) cancelling. In the sign estimate Appendix S (S.15)
on the projected coordinates the sign tail is at most
\(CK e^{-cK/h^5}\). In detail, for retained rows the tested individual
errors give physical squared components comparable to \(b_c q_i^2/L\)
and \(M_c/L\) times starting mass. Summing and using the sum cut proves
the length comparison on the same prefix. The series gives
\(|\mathcal C|\le C\sum u_i^4+C|z_N\cdot\partial V|+2V\). Sign pairing
as in Appendix S (S.15) gives \(0\le \partial_iV/u_i\le C b_c^2/L_c\)
plus the sign tail, using the mixed moment for each transverse square,
also with equal indices. Indeed the paired bound averages
\(Cv_i^2\sum u_j^2v_j^2\) where both signed arguments are within
\(1/2\), and the exceptional probability follows by the sign exponential
moment with maximum square \(Ch^5/K\). These bounds apply to arbitrary
eligible tests for the divided student term. For retained rows use
\(nb_c^2/L_c^2\le b_c/L_c\). The common, own and paired costs are
\(O(h^{10-25}),O(h^{5-25}),O(h^{-25})\), respectively, with pointwise
improvement too. Pole averaging costs the paired bound and chord and
charge errors. The outer comparison error integrated even over
\(e^{8h}\) is smaller than every \(e^{-C'h}\). This verifies the rate
tests on their own prefixes.

\textbf{Insertion.} In the lift \(Z^2\gtrsim M_c\gtrsim e^{-h}\) on
eligible labels. Up to \(b_c=e^{-C_{\rm pre}h}\) the cubic test for
twice the initial modulus costs at most
\(Ce^{(5-C_{\rm pre})h}(F_1h+C'\sqrt K)\) using \(|q|\le K^2\). From
there activation takes \(O(h)\) with constant independent of \(F_1\).
Choose \(C_{\rm pre}>15\), later \(2F_1>C_{\rm pre}+2\). Thus the
preactivation bounds cost \(e^{Ch}\) independently of \(F_1\). At
insertion all other modulus ratios and the reciprocal start at most
\(e^{-J_c}\). The witness retains at least \(1-o(1)\) times its
insertion modulus by the lift equation. Test each competing modulus
divided by the witness modulus at \(e^{-.9J_c}\). Its directional square
is at most \(e^{-1.8J_c}\), so its positive log gain is \(o(1)\) on the
proposed horizon by the lift equation. This improves the ratios. The
complementary modulus stays bounded, and \(M_c/b_c\le CK\) from
activation through hit. This gives chord \(\le e^{-.8J_c}\) for large
\(D_c\).

\textbf{Deadline.} Put
\(\mathcal T(v)=\int_{s_{\rm act}}^v (a-p_{\rm new})b_c/L_c\,ds\),
integrating from activation up to \(v\) while waiting. The bin for axis
\(i\) uses \(q_i^2/2\in[j,j+1]\), \(h^5\le j\le K/h^{14}\), other scores
\(\le10h\) and the sum cut on the other \(n-1\) squares about \(n-1\)
with half the original tolerance. The remaining Gaussian failure is
\(o(1)\) conditional on the bin by the same exponential moment and
\(Ke^{-10h}=o(1)\). Even the designated square fits the whole-sum
tolerance. Integrating the density \(e^{-s}/\sqrt{\pi s}\) and using
\(L\ge e^{-h}\) gives mass \(\ge e^{-j-O(h)}\). The incoming and product
errors are relative here. Let \(Z_{-i}^2=Z^2-b_c y_i^2\). While
\(Z_{-i}^2\ge L_c/2\) and the other moduli are at most twice their
initial sizes, their log changes cost \(O(h\int b_c/L_c+h^{-10})=o(1)\).
The omitted mean fraction is \(O(1/K)\). Thus \(Z_{-i}^2=(1+o(1))L_c\),
improving both tests. For any eligible coordinate the errors
\(\epsilon_i,\epsilon_o\) in the lift have absolute integral
\(O(h^{-10})\) by the divided estimate for \(V\), the subtracted moment
errors and the chord and charge bounds. The exact reciprocal equation is
\[
 (3/y_i^2)'=-\frac{6G(u_i)}{u_i^2}\frac{(a-p_{\rm new})b_c}{Z^2}-2\epsilon_i(3/y_i^2).
\] The integrating factor for the last term is \(1+O(h^{-10})\). Up to
square \(\rho\), the decrement of \(3/y_i^2\) from the lift equation
after the integrating factor is at least
\((1-o(1))(1-\rho)(a-p_{\rm new})b_c/L_c\). For fixed slack \(\zeta>0\)
choose \(\rho\) small. A clock value above \((1+\zeta)3/(2j)\) at \(v\)
forces this crossing by \(v\) or at activation if already above. If the
crossing preceded activation, the same reciprocal identity from \(s_0\)
gives a decrement at most \(O_{F_1}(h/K)\) before activation, using
\(Z_{-i}^2\asymp L_c\) and bounded \(G(u_i)/u_i^2\). The initial
reciprocal is \(\gtrsim h^{14}/K\), whereas at crossing it is
\(O(b_c/L_c)=O(1/K)\). Hence the crossing is in the active interval.
Then \(y_i^2\gtrsim K\), and the same reciprocal inequality with
\(b_c\gtrsim1\), \(Z_{-i}^2\le CK\) gives square \(\ge1/2\) in bounded
additional time if available. The lift equation then gives a positive
log growth rate up to integrably small errors, and hence assignment
within \(O(J_c+h)\). No transverse competitor can assign earlier.

Until assignment the previous failed grid test, or the preactivation
bound, bounds \(\log|y_i|\) above by \(O(J_c+h)\). Hence
\(\int u_i^2\le C(J_c+h)\) by \(G(u_i)\ge u_i^2/6\). The other fourth
powers integrate to \(O(h^2\int nb_c^2/L_c^2)\). With
\(\mathcal C\ge-C\sum u_i^4\), \(Z^2\gtrsim e^{-h}\),
\(Z(s_0)^2\le CK\), this loses at most \(O(J_c+h)\) in log mass. After
assignment subtract the log \(b_c\) equation from the individual log
mass equation. The gain is \(4\beta(a-p_{\rm new})\) up to integrable
errors, \(\beta=b-1/2>0\). The waiting pole integral and endpoint
\(b_c\) logs are bounded. Comparing with the bounded pole mass proves
\(4\beta a(t-v)\le j+O_\zeta(h^4)\) through waiting, also if the delay
alone uses the available time. For \(j=\lceil\sqrt K\rceil\) the clock
grows at least \(c/K\) while active. This forces hit on the proposed
horizon for large fixed \(C'\).

\textbf{Upper charge.} For the upper charge use level
\(w=\max(\lceil h^5/2\rceil,\sum_{s_i\ge h^5}\lfloor s_i\rfloor)\). For
any small \(\zeta'>0\) the exponential moment of the sum of counted
floors at \(1-\zeta'/4\) is bounded by
\((1+C_{\zeta'}e^{-\zeta'h^5/4})^n=1+o(1)\). Hence a counted level \(w\)
costs \(\le e^{-(1-\zeta')w}\) up to its prefactor. For
\(w\ge K/(3h^{14})\) bounded pre-hit rates cost \(o(w)\) in log gain.
Otherwise use \(f=1\) for principal rows and divide all new ordinary
moduli by \(f\) for the lower comparison. They lose \(1+o(1)\) at most
by positivity of \(a-p_{\rm new}\), and \(M_c y_o^2/f^2\ge(1-o(1))M_c\).
Thus \(Z^2/f^2\ge(1-o(1))L_c\). Small scores stay within twice their
initial upper bound by the cubic test. For a counted coordinate take as
threshold the first of \(u_i^2=\rho_A\) and \(|y_i|=e^{J_c/2}\), with
\(\rho_A\) sufficiently small in terms of \(\zeta\). It cannot occur
before activation since the adjusted reciprocal \(3f^2/y_i^2\) has
decrement \(O_{F_1}(h/K)=o(1/w)\) and terminal value
\(O(1/K+e^{-J_c})\). Up to threshold \(6G(u_i)/u_i^2\le1+C\rho_A\).
Integration of the adjusted reciprocal therefore gives clock
\(\ge(1-\zeta)3/(2s_i)\), \(s_i=q_i^2/2\), for the counted coordinate.
For levels below \(K/(3h^{14})\) the bin \(\lceil(1+4\zeta)s_i\rceil\)
is eligible and gives the deadline from this threshold since
\((1-\zeta)(1+4\zeta)>1+\zeta\).

Before the first cutoff \(\max|y_i|=e^{J_c}\), the log gain is
\(O(J_c+h)\) by \(Z\le C\sqrt K e^{J_c}\), the lower initial bound, and
the upper bound \(\mathcal C\le C b_c^2/L_c\) plus negligible errors
from sign pairing, costing \(C\int b_c/L_c+o(1)\). After cutoff only
counted indices can matter since the witness retains at least \(1-o(1)\)
times its cutoff modulus and the uncounted moduli stay \(O(h^{5/2})\).
Their squared directions are then \(O(h^5e^{-2J_c})\). The adverse
quadratic part of the log mass rate integrates to \(O(1)\). Indeed
\(d_c'/2=-(b_c+G_0p_{\rm new})d_c+(G_0-1)p_{\rm new} b_c\) up to
integrably small errors and positive jumps, with \(b_c\gtrsim1\). The
remaining cost per counted index is at most \(4\beta a\int u_i^4\).
Before the threshold this costs \(o(1)\) per index after cutoff because
\(Z^2\gtrsim e^{2J_c}\) and \(|y_i|\le e^{J_c/2}\). From threshold to
first entry into square at least \(1-\gamma_A\), apply the deadline and
save the factor \((1-\gamma_A)^2\). At first entry into this cap after
cutoff every competitor has actual modulus ratio \(O(\sqrt{\gamma_A})\),
and the lift gives log ratio derivative
\(\le(C\gamma_A-.9/6)u_i^2+|\epsilon_i|+|\epsilon_j|\). This remains
strictly contracting in integrated square even on cap exits for small
\(\gamma_A\). The cutoff witness supplies \(|y_i|\gtrsim e^{J_c}\) at
that cap. Indeed while competitor ratios are at most twice this initial
bound, \(G(u_j)\le C\gamma_A u_i^2\) and \(G(u_i)\ge u_i^2/6\).
Integration improves the ratio bound, and the modulus \(|y_i|\) of the
cap coordinate itself grows at log rate at least \(.9u_i^2/6\) up to the
lift error. Within another \(C(J_c+h)\) integrated square, assignment is
forced at the next grid if still available. The final partial step costs
at most \(K^{-6}\) in integrated square. Hence the total log gain is at
most \[
 (1-\gamma_A)^2(1+4\zeta)\sum_{\rm counted}s_i+
 O_\zeta((h^4+J_c)\#\mathrm{counted}+J_c+h).
\] Choose \(\gamma_A\) then \(\zeta\) so the coefficient is below one.
Since \(\#\mathrm{counted}\le w/(h^5-1)\) and
\(\sum s_i\le w+\#\mathrm{counted}\), the gain is \(\le(1-\kappa_A)w\).
Take \(\zeta'<\kappa_A/2\). At the artificial floor with no counted
score the cubic estimate precludes cutoff. The upper bound before cutoff
then costs \(e^{Ch}\) in mass. For the principal class the counted
levels cost at most \(CL e^{O(h)}\sum_{w\ge h^5/2} e^{-\kappa_A w/2}\).
The only other principal failures are the large-mark and sum failures.
For the two ordinary tails retain their separate initial Gaussian upper
prefactors \(k^{-\delta/2}\) and \(k^{-D'+1}\) up to fixed factors, even
at the no-score floor and for the ineligible failures. The principal
cost is \(o(e^{-10J_c})\) and each ordinary cost is at most its own
prefactor times \(e^{Ch}\), also \(o(e^{-10J_c})\). These estimates
cover both the sum of incoming insertion masses and the unassigned mass
at any truncation. They use Gaussian bounds before the assignment
choice.

\textbf{Extension.} At every grid include the proposed charges on the
incoming side. The chord bound controls the new pole error on the
outgoing side, and the injected mass is within the charge bound. The
other moments of the retained class do not jump. The strict rate
improvements above apply on both sides. There are finitely many grids
and the bounds are uniform up to contact. Freeze at hit, with no further
insertion. In the extension the common mean term in the projected
problem is zero. The row dependent term \(\mathcal C\) remains in the
rate errors, so eliminating the pole deviation between the two moment
equations gives \[
 (\log (b_c/p_{\rm new}^{1/G_0}))'/2=-\theta b_c+\text{integrably small error}.
\] By the pole bounds, integrating the reciprocal gives
\(b_c\asymp(1+t)^{-1}\) from hit. The pole deviation solves a damped
equation with input \(O(b_c+|f^p|)\), hence
\(\int (b_c+|p_{\rm new}-a|)=O(h)\) through \(e^{8h}\). The sum cut and
log subtraction still bound the retained squares by \(Ch^5/K\). In
absolute integral the common maximum error on the extension tests costs
\(O(h^6/K)\) plus exponentially small errors. In fact the own and common
teacher corrections are bounded by \(C|a-p_{\rm new}|h^5/K\) using the
retained maximum square, and the student corrections by \(C b_c h^5/K\)
plus the sign tail. Thus the time factor for these bounds is supplied by
\(\int (|a-p_{\rm new}|+b_c)\), even if \(e^{8h}\) exceeds every fixed
power of \(K\). Here test the retained and moment errors at \(h^{-5}\)
in supremum and absolute integral, chords and unassigned mass at
\(e^{-J_c/3}\). Indeed the retained coordinate bound gives
\(\sum u_i^4\le Ch^5/K\), and the paired term costs \(C h^5 b_c/K\) plus
the sign tail. Pole replacement and unassigned errors cost
\(O(K e^{-J_c/3})\) per unit through spherical order two by Appendix S
(S.6). The covariance estimate for the background and the remaining pole
errors gives integrated field \(O(h)\), so unassigned gain and chord
gain are \(\le e^{Ch}\) with coefficient independent of \(D_c,F_1\).
This improves the \(h^{-5},e^{-J_c/3}\) tests for large \(D_c\). In the
last half select \(b_c+|p_{\rm new}-a|\le Ch e^{-8h}\). Summing pole
discrepancies and using \(\sqrt b\, n b_c\) as an upper bound on the
centred background norm gives \(w_N\le C e^{-6h}\) including chord and
unassigned errors. The mass is \(O(K)\), and integrating the relative
\(M_c\) error gives \(M_c\ge L/2\). This extension need not be
polynomial in \(K\). Its logarithm is \(8h\), exactly the quantity used
in the estimates.

Choose \(D_c\) above the fixed preactivation, chord and extension
losses, then \(F_1\) sufficiently large. Constants multiplying \(h\) in
the preactivation modulus and extension growth bounds are independent of
\(F_1\). All comparisons on the grid and extension thus close by first
contact.

\paragraph{The other size range}

In the remaining case take a bounded-\(K\) subsequence or \(L<1\),
\(K<h^{1000}\). Then \(L\le C\) and \(n,\log_+(1/L)\le(\log H)^C\).
Choose \(R=r_{\rm test}=(\log H)^{C'}\to\infty\) so large that \[
 n^4+\log_+(1/L)+1\le R .
\] At \(s_b=-1000\log R/a\) the bin \(R^{50}\le q_1\le2R^{50}\),
\(|q_j|\le R^{-200}\) otherwise, costs
\(O(R^{100}+n\log R+\log_+(1/L))\) in negative log mass. Its marks are
inside the cut. At \(s_c=-10\log R/a\) the integrated trace from \(s_b\)
is \(O(K^2R^{-20})=O(R^{-18})\), the mass is bounded, and the paired
quotient in Appendix S (S.8) bounds the integrated student quotient by
\(O(\sqrt{\log R}\,R^{-9})\). Thus the first ratio reaches \(R^{40}/2\)
by (T.15) and \(U_{\rm W}\ge1\). Apply (T.15) first at \(s_b\) and
integrate the lower log rate from there, losing \(o(1)\) in the
logarithm to the student quotient. Each other ratio is \(O(R^{-260})\)
at \(-60\log R/a\), then grows by at most \(C R^{50\pi/2}\). The mass at
\(s_c\) with \(v=r_N+\sum_{j>1}|u_j|\le R^{-20}\) is at least
\(e^{-R^{120}}\) after bounded rates over \(O(\log R)\).

Put \(E_N=w_N^2/2\) for the centred projected energy on \(\mu\), and
write \(D_p=-h_N(e_1)\), \(F_p=a-\int z_1^2\),
\(H_p=\alpha a-\int z_1\arcsin z_1\), \(\alpha=\pi/2\). The kernel
series gives \(F_p\le D_p/b\le H_p/\alpha\) since \(J(t)\le bt^2\) and
\(tJ'(t)/J(t)\le\alpha/b\) by monotonicity of the tilted mean degree.
Here integrals of features are against \(\mu\). The identity
\(2E_N=\int h_N d\mu+naD_p\) uses equal new moments by symmetry. Take
local entry at the first \(s\ge s_c\) with \(E_N\le1/R\), including
\(s_c\) if appropriate. Before this entry, on every available prefix, \[
 \int_{s_c}^s D_p
 =\frac{2\int E_N}{na}+\frac{R_\mu(s)-R_\mu(s_c)}{4na}+o(1)
 \ge c(s-s_c)/R^2-C .
\] The perturbation costs \(O(k^{2\xi-\sigma/10}R^{400})=o(1)\). Both
\(H_p\) and \(H_p-F_p\) have positive prefix slopes of this order,
without pointwise positivity. The angular subtraction differs from its
pole value by \(O(nv)\) using angle Lipschitz continuity on sources of
length at least \(1/2\) with mass \(O(n)\), and a quadratic bound on
shorter sources. The paired quotient in Appendix S (S.8) bounds
transverse growth by \(F_p+O(v^2)\) before subtraction. More explicitly
the log rates of \(r_N\) and \(|u_j|\) for \(j>1\) are at most \(-H_p\)
and \(F_p-H_p\) respectively, plus \(Cnv+O(k^{-\sigma/10})\). Since
\(H_p-F_p\ge(1-1/\alpha)H_p\) and \(H_p\ge\alpha D_p/b\), both main
parts have negative integrated upper bounds of the required order. On
\(v\le R^{-10}\) the \(O(R^{-9})\) rate error is smaller than the slope.
Integrating gives \(v\le C R^{-20}e^{-c(s-s_c)/R^2}\). The value differs
from \(-D_p\) by \(O(nv)\) plus the outer error. Hence at \(R^{400}\)
the gain would be at least \(\exp(cR^{398}-C)\), contradicting the
linear mass bound. All this works with no transverse indices for
\(n=1\). On earlier truncated intervals one uses only the bounded rates.
Hence \(w_N\le\sqrt{2/R}\) at entry. All bounded-rate multipliers after
\(s_b\) up to this entry are at most \(E_H\).

\paragraph{Local continuation and the simultaneous tests}

We record the pole estimate corresponding to (T.5) used for weighted
tails. For a small fixed angular cap about any signed pole of the
projected block, with outward angle \(\phi\), \[
 \partial_\phi h\ge -C(g+w^{4/3})\phi .                           \tag{T.16}
\] The pole terms in (T.5) have derivative bounded in absolute value by
\(C\phi\max_i |h(e_i)|\), using \(|J'(t)|\le\alpha |t|\) on the
transverse coordinates and \(|(\cos\phi)'|\le\phi\) on the pole
coordinate. Apply (T.4). The pure difference has nonnegative derivative
in small coordinates as above, and nonpositive derivative in a
coordinate \(t\) sufficiently close to one. Indeed after division by
\(\arcsin t\) the latter derivative is the difference of expectations of
\(v^{2j}\) under probabilities proportional to
\(j\eta_j^{\rm ker} t^{2j}\) and \(\eta_j^{\rm ker}\). Their mass
differences have successive signs \(-,+,-\) by unimodality and the
strict signs at indices 1 and 2 for \(t\) near one
(\(\sum j\eta_j^{\rm ker}/b=\pi/(4b)\in(1,2)\)). Thus differences of
upper tails starting at 2 go from positive to negative at most once.
Their sum is positive since the first mean tends to infinity by
\(J''(t)\) and the second is finite. Weighting by \(v^{2(j-2)}\)
preserves nonnegativity, proving the claim by summation by parts.

For the mixed part, condition on transverse signs and write
\(A_1=|v_i|\cos\phi\), \(d_1=|v_{\rm tr}\cdot u'|\sin\phi\) with
\(|u'|\le1\). The mixed part on the transverse coordinates alone is
increasing. For the remaining
\([J(A_1+d_1)+J(A_1-d_1)]/2-J(A_1)-J(d_1)\), away from \(|v_i|=1\) the
series gives a positive derivative term \(\ge c\cot\phi\,A_1^2d_1^2\)
and total adverse term \(\le C\tan\phi\,A_1^2d_1^2\) by absolute
convergence. Near one put \(P=\arcsin(A_1+d_1)-\arcsin(A_1-d_1)\) and
\(N=\arcsin(A_1+d_1)+\arcsin(A_1-d_1)-2\arcsin A_1\). Then
\(2\arcsin d_1\le .05P\) by the large derivative there, and
\(N/P\le(\sqrt2-1)d_1/(1-A_1)\) for \(d_1>0\). Indeed dropping
\((1+t)^{-1/2}\) in the two half integrals increases the upper to lower
ratio, and the resulting difference-to-sum ratio divided by
\(v=d_1/(1-A_1)\) equals \(2/[(2+S)S]\),
\(S=\sqrt{1+v}+\sqrt{1-v}\ge\sqrt2\). Since
\(A_1\tan^2\phi/(1-A_1)\le(1+\cos\phi)/\cos\phi\), the derivative
\([d_1\cot\phi(P-2\arcsin d_1)-A_1\tan\phi\,N]/2\) is nonnegative.
Continuity handles zero. This proves (T.16).

Continue the centred new comparison until \(w_N\le k^{-\xi/3}\),
stopping immediately if already there. By (T.4) and the rate error the
derivative of \(w_N^2/2\) is at most \(-g^2/2\) above this level. Indeed
the projected row velocity error is
\(O(k^{-\sigma/10}\sqrt{R_\mu})=o(g)\) there. Integrating \(2w_N/g^2\),
\(2w_N/g\) and \(2w_N^{7/3}/g^2\) against decreasing norm from the entry
norm \(w_b\) gives \[
 \text{duration}\le C\sqrt n\,k^{\xi/3},\quad
 \int g\le C n^{1/4}\sqrt{w_b},\qquad
 \int w_N^{4/3}\le C\sqrt n\,w_b^{1/3}.                          \tag{T.17}
\] These fit the window and both integrals are bounded. In the clock
they cost \(O(K^{1/4} e^{-3h})\) and \(O(\sqrt K e^{-2h})\), and
otherwise \(O((n/R)^{1/4})\) and \(O(\sqrt n R^{-1/6})\) by the choice
\(R\ge n^4\). In the clock case the row path length on \(\mu\) is
\(\le C K^{1/4} e^{-3h}+o(e^{-2h})\) by the rate comparison, so the
square root of the \(r_N^2\) moment stays \(\gtrsim\sqrt L\). In the
other case restrict the principal marks to a ball of radius
\(\exp(-C r_{\rm test}^{401})\). By (T.15) and bounded log speeds to
entry this leaves arbitrarily small new length and mass at least
\(E_H^{-1}\) since an inscribed cube gives probability at least
\(\exp(-C n(R^{401}+\log(n+1)))\) and the incoming log mass and later
rates give the same lower scale. The small-angle estimate after (T.5)
and the bounds (T.17) keep the new length small. For the mass lower
bound use \(h\le C(g+w_N^{4/3})+C\phi\partial_\phi h\) at small
\(\phi\). Indeed in (T.5) the mixed terms grow as powers of \(\sin\phi\)
of degree at least four, and the pure difference at small \(t\) is
\(\le C t^2 v^2(1-v^2)\) by the kernel series and the finite endpoint
derivative, with derivative \(\ge c t v^2(1-v^2)\) by the pair 1,2 in
the covariance. The pole terms satisfy the bound in (T.4). Integrate
using \(\phi'=-\partial_\phi h+O(k^{-\sigma/10})\), which gives
\(\int\phi\partial_\phi h\le\phi_{\rm in}^2/2+O(k^{\xi-\sigma/10})\).
Thus this mass stays \(\gtrsim E_H^{-1}\). The integral of the previous
small squared projection on \(\mu\) is bounded by a negative power of
\(k\) as proved next, so both lower bounds give
\(L_{\rm out}\ge E_H^{-1}\). The mass upper bound is polynomial in \(H\)
by the clock exit or the linear bound to \(r_{\rm test}^{400}\) and the
row length estimate (T.17).

\paragraph{Closing the window estimates}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For the previous small and fixed old assignments compare transverse
  components to the assigned axis. Components outside \(N\) other than
  future coordinates have ratio changes by at most a factor two by the
  divided comparison, and future coordinates are negligible relative to
  \(y\). For new coordinates up to the incoming comparison endpoint use
  upper log rate \(a+C|z_N|^2+O(k^{-\sigma/10})\) by Appendix S (S.8).
  Thus the factor on the initial chord is at most \(C k^\epsilon\) on
  previous small assignments and \(C k^\epsilon/\lambda\) on fixed old
  ones, using (T.8),(T.11) and the shift. After this, in the clock case
  the upper rate is
  \(a-p_{\rm new}-b_c+(a-p_{\rm new})(U_{\rm W}(u_j)-1)\) plus
  \(O(e^{-J_c/5}+k^{-\sigma/10})\). The linear part integrates from the
  incoming point to at most \(\tfrac12\log(C/b_c(s_0))+O(1)=O_{F_1}(h)\)
  by integrating the background equation. The own term costs \(o(1)\) on
  the chord tests. In the other case bounded rates cost \(E_H\) in
  multiplier. In the local continuation the upper rate is
  \(Cg+C|z_N|^2+O(k^{-\sigma/10})\) by (T.4), Appendix S (S.8). Thus the
  two initial factors above lose at most \(E_H\) and the chord tests
  strictly improve. Assigned mass multipliers are at most two by the
  value comparison and \(|h_N|\le C|z_N|^2\).
\item
  On principal labels the contribution to \(\int |u_I|^2d\mu\) is at
  most \(C k^{-\delta/4}R_\nu\) by the divided comparison. For ordinary
  tails use the integrated incoming tilt, then the positive half log
  speed of mass times \(r_N^2\) costs \(O(h)\) through the clock
  extension by the upper bound on \(\mathcal C\) and the integrated
  extension field, even after insertion. In the other case use bounded
  rates over \(O(r_{\rm test}^{400}+\log r_{\rm test})\). This bounds
  the previous small square through entry. During (T.17) mass growth is
  bounded by (T.5), (T.17) and the integrated outer error. For an
  inserted label let \(\phi\) be its angle to the assigned signed new
  pole and put \(U=\min(\phi,\phi_0)^2\) for the fixed cap radius
  \(\phi_0\). Both \(|u_I|^2\) and \(T_{I\cup N}\) are at most \(C U\).
  Inside the cap, \(\sin^2\phi\) is the sum of all transverse squares,
  so the error in its log rate is \(O(k^{-\sigma/10})\) by the divided
  equations, with the future teacher contribution bounded using
  \(y\le\sin\phi\). Thus the positive log rate of mass times \(U\) is at
  most \(C(g+w_N^{4/3}+k^{-\sigma/10})\) there and outside, almost
  everywhere. At entry this truncated cost is bounded by the insertion
  mass times \(E_H\) by the next paragraph. Uninserted tails use their
  entry mass. These estimates give strict improvement of the previous
  square test, and hence also of the previous pole equations.
\item
  For an inserted tail in the clock, the squared physical transverse
  components, summed, cost at most \(e^{Ch}\) times its insertion mass
  up to local entry. Indeed until hit the off-block components use item
  2. On the other new coordinates add
  \(a-p_{\rm new}-b_c+(a-p_{\rm new})G(u_j)\) as an upper rate to the
  common correction by the component equation and sign pairing. The
  first part integrates to \(O(h)\) on any suffix from insertion by the
  active floor and the background equation, the own term is negligible
  by the assignment chord bound. On extension use the integrated field
  bound. This proves the claimed cost. For (T.12) the previous
  assignments from \(\mathcal B\) use item 1 on their actual squared
  chords, losing at most \(k^{2\epsilon} E_H\). The other \(\mathcal B\)
  labels use the charge with prefactor \(k^{-D'+1}\) up to insertion or
  truncation, then this transverse estimate and the local argument of
  item 2. The nonclock case uses only the incoming tilt and \(E_H\)
  multipliers before (T.17). Thus (T.12)\textquotesingle s test strictly
  improves. No Gaussian estimate on the total mass after insertion is
  used.
\end{enumerate}

For first contact, before \(s_0\) or \(s_b\) use (T.15) and its
preceding upper bounds, including the integrated Gaussian tilt. In the
clock argument up to hit use the charge at the current truncation and
the transverse estimates from insertion up to that truncation. During
extension use the same estimates with the integral of the field only up
to the current time. In the other case use bounded rates after \(s_b\)
up to the earlier of entry and \(R^{400}\). Neither the selected late
extension point nor the contradiction at \(R^{400}\) is needed to
improve the outer tests on these prefixes. The linear mass estimate up
to hit or in the other case, the clock moment bounds on extension and
(T.17) on local prefixes give \(R_\nu\le P_H\) in succession. All
comparisons therefore close by first contact and the incoming tests on
the clock grid. They yield (T.10) to (T.13) with enlarged \(I\),
decreased precision in (T.12), and a new power saving, for example
\(\delta_{\rm out}=\xi/10\) by the norm comparison and (T.17). For
(T.13)\textquotesingle s sharper old star estimate use the
polynomial-in-\(H\) mass bound on prefixes through entry (linear before
hit, then the clock moments and pole bounds on extension), and (T.17)
after entry. The full reduced norm is bounded by a negative power of
\(k\) as well by (T.13) and the covariance projection bound. For the
last arrival it is the full norm.

\subsection{Estimates on a gap}

The gap begins at the exit in the window argument and ends at the next
\(t_s\). Its length is \(\asymp x\le C kH^{C_x}\). Now \(\tau\ge1\) is
the weight still waiting, \(A_I=\sum_I a_i\). We prove (T.10) to (T.13)
at the end. All polynomially small input errors are with fixed
exponents. Throughout, errors of size \(k^{-10}\) in rates are harmless.
Choose the precision of omitted waiting coordinates and old chords much
higher, say \(k^{-40}\) after summation. The gap proof is on the
following provisional bounds, with strict improvements given below.

\begin{itemize}
\tightlist
\item
  Use \(E_H^{-1}\le L\le P_H\), \(R_\nu\le P_H\), \(\max f_i\le E_H/k\),
  (T.10) with enlarged constants, and (T.12) with a decreased large
  exponent. Test the polynomial floor for \(\lambda\) with slack. Test
  also \(\int(|l|+\max m_i+\max|\eta_i|)\le C_4 H\) and
  \(|l|+\max|\eta_i|\le k^{-1} E_H\).
\item
  Use a centred norm bounded by a negative power of \(k\) on \(I\), for
  example \(k^{-\delta_{\rm out}/2}\), allowing the weight change below.
  At entry the full reduced norm is bounded by a negative power of
  \(k\), and Appendix S (S.7) and Appendix S (S.10) also preserve this
  latter conclusion directly. Thus the whole covariance and field are
  bounded independently of all test powers, by the quadratic tensor and
  the covariance estimate. On negligible discards without a waiting cut
  use the original \(e^{-c x^2}\) estimate. On the other negligible
  discards we prove polynomial mass multipliers below.
\end{itemize}

By (T.10),(T.11), the score cut and (T.12), on the core the old squares
are at most \(E_H r^2/k\) and \(\max m_i\le E_H/k\). In estimates below
let \(a_*=k^{-1}E_H\) denote an upper error scale with powers increased
to absorb any fixed products of \(E_H,P_H\). Put \[
 \ell={\tau+A_I-R_\nu+B/G_0\over p/G_0+1/2},\qquad c_*=-\ell/2 .
                                                                    \tag{T.18}
\] In (T.4) to (T.6) use the shifted weights \(a'_i=a_i-c_*/b\) on
\(I\). Thus the true mean and projected small centred field together are
\(h+c_* F+(\ell-l)/2\), where \(F=1-\sum_I J(z_i)/b\). The shift is
\(O(a_*)\), so the weights stay in \([1/2,2R_0]\) and the norm shift
costs \(C\sqrt{|I|}a_*\) by orthogonality. Here \(Q\) uses \(I\) only.

\paragraph{Mixed terms}

The following estimates are uniform in the test direction. The off-span
dot product can be omitted at value cost \(O(k/\sqrt{d-k})\) by
covariance. Interpolate with the \(O(k)\) Lipschitz Hessian from
Appendix S (S.6) by second differences at \((d-k)^{-1/8}\) to obtain
\(O(k(d-k)^{-1/8})\) through order two. Moving waiting source components
to an orthogonal extra direction costs \(C\int |u_W|dM_f\) through order
two. Use (T.8) and Appendix S (S.10). For divided rates integrate from
the reflected zero or use Appendix S (S.8) for the actual complement. On
good tests waiting teachers cost \(O(|u_W|^2)\) in value, \(O(|u_W|)\)
in gradient and \(O(|u_W|^2/r^2)\) in the off-block log average. These
and the old chord errors fit \(k^{-20}\). We keep the waiting teachers
separately on unrestricted tests. Replace old assignments by poles. The
remaining student term from \(\nu\) differs from its small projection by
the sign average of \(J(s+t)-J(s)\), \(s=z\cdot v_I\),
\(t=u_O\cdot v_O\). Put \(r_v^2=1-|v_I|^2\). With additive errors at
most \(k^{-10}\) we obtain \[
 \begin{array}{ll}
 \text{value difference} &\le C a_* r^2,\\
 \text{gradient difference on the lifted }(z,r)\text{ sphere}
                  &\le C a_* r |z|,\\
 0\le \displaystyle\int_\nu {\partial_{u_i}J(s+t)\over u_i}\,d\nu
             -m_i &\displaystyle\le C a_*(\sqrt Q+a_*)\quad(i\in O).
 \end{array}                                                       \tag{T.19}
\] In the last line the integral notation includes sign averaging. In
the second line fix the direction of the off-block part when varying its
length. The same value and gradient bounds hold for
\(\sum_O\eta_i J(u_i)\) by the maximum error bound, differentiating on
this lift.

Here are details. On \(\mathcal B\) removal of \(v_O\) costs
\(C\int_{\mathcal B} r_v\,d\nu\) through two spherical derivatives by
Appendix S (S.6) on an orthogonal lift, negligible by (T.12), and
Appendix S (S.8) bounds its old quotient by the same quantity. For core
sources write \(\omega=E_H/k\), so \(v_i^2\le\omega r_v^2\). Conditional
on the small signs, \(t\) has variance \(\le\omega r^2 r_v^2\) and
subgaussian tails with that parameter by multiplying the sign
exponential moments. \(D_1=1-|s|\ge (r^2+r_v^2)/2\). The event
\(|t|>D_1/2\) has probability \(\le 2e^{-c/\omega}\), also when testing
both signs of one old coordinate with a changed absolute constant. Bound
value and gradient there directly, using Appendix S (S.8) for paired
quotients. On the rest Taylor expansion through the linear term gives
value cost \(C\omega r^2 r_v^2/\sqrt{D_1}\). In the gradient the
coefficient of \(\nabla s\) costs \(C\omega r^2 r_v^2/D_1^{3/2}\) and
\(|\nabla s|\le\sqrt{2D_1}\). The term with \(\nabla t\) costs
\(C\omega r r_v^2 |z|/\sqrt{D_1}\) since \(t=r t_0\) and
\(|\nabla r|=|z|\). For \(|z|\le1/2\) the first coefficient gains
\(C|z|\) by oddness of the averaged arcsine difference in \(s\) and
Taylor for its derivative on \(|t|\le1/4\), the rest having exponential
tails. This proves the first two bounds. For the last line use the
paired formula Appendix S (S.8). On the good event the excess over
\(v_i^2\) is bounded by \(C v_i^2(s^2+t_+^2+t_-^2)/\sqrt{D_1}\), with
the two signed arguments\textquotesingle{} old parts \(t_\pm\). Average
and use \(\int r_v |v_I|^2d\nu\le \sqrt{Q\int |v_I|^2d\nu}\). Polynomial
factors in \(H\) have been absorbed into \(a_*\). For example, the
\(s^2\) part in the last line costs at most
\(C\omega\int r_v |v_I|^2d\nu\), since \(r_v^2/\sqrt{D_1}\le C r_v\).
The two old squares cost at most \(C\omega^2 R_\nu\) by the sign second
moment, averaging the two signs together. This proves (T.19), also at
faces by continuity. The full angular velocity on \(\nu\) differs from
the velocity of \(h\) lifted with off-block orientation held fixed by at
most \(C a_*\). In particular the additional rotation of the off-block
direction contributes at most \(C a_*\) in full spherical norm. To see
this, use the last quotient in (T.19) and the old pole terms. Below we
use the sharper second line for the motion seen in the small projection.

\paragraph{The star and the small energy}

Equation (T.14) holds with \(\sum|e_i|\le k^{-1}E_H\) by the fourth
moments and (T.12). The total equation gives
\(l/2+\sum\eta_i=\tau+A_I-R_\nu\) up to negligible errors. Centre the
star at \(\ell/2\) and \((\ell-m_i)/G_0\). With \(t\) now elapsed from
exit, we claim \[
 |l-\ell|+\max_i|\eta_i-(\ell-m_i)/G_0|
 \le a_* e^{-c t}+k^{-1-\delta_2},\qquad
 |\ell'|\le a_* (g+a_*)                                          \tag{T.20}
\] for some \(\delta_2>0\). Indeed \(|R_\nu'|+\sum|m_i'|\le E_H(g+a_*)\)
by Cauchy-Schwarz in rows, (T.19) and the actual velocity bound,
including the radial part. This gives the derivative estimate. On the
norm test \(g\) is bounded by a negative power of \(k\) since value and
first spherical derivatives cost \(Cw\) by pairing with the feature and
its first derivative, both bounded by the finite first moment of the
kernel series. The centring forcing in sum norm is therefore bounded by
a negative power of \(k\), including the pole errors, and initial sum
norm \(\le E_H\). For clarity put \(x_0=(l-\ell)/2\),
\(x_i=\eta_i-(\ell-m_i)/G_0\). Then up to negligible discards the sum is
zero and \[
 x_i'=4p_i x_0-2G_0p_i x_i+2p_i e_i-(\ell'-m_i')/G_0,\qquad x_0'=-\sum x_i' .
\] The homogeneous transport is positive and preserves the sum. Starting
with any unit column, the central mass satisfies
\(z_0'\ge c(1-z_0)-Ckz_0\). Thus \(z_0\gtrsim1/k\) in the second half of
a unit interval, and every leaf receives at least \(c'/k\) at its end
since \(p_i\asymp1\). Subtract this common lower column. On zero-sum
data the remaining operator contracts the sum norm by a fixed factor.
Between unit times it is nonexpanding. Integrate the forcing with this
contraction to get sum norm \(\le E_H e^{-ct}+k^{-2\delta_2}\) with
\(\delta_2\) small enough. The centre has damping \(ck\) and input
bounded by this expression plus the polynomially small forcing. Each
individual leaf has constant damping, centring derivative
\(\le |\ell'|+C|m_i'|\) up to constants. For the individual bound use
\(|m_i'|\le (E_H/k)(g+a_*)+O(k^{-10})\) as follows. On the core use
\(u_i^2\le E_H/k\) for radial and small-block angular subtraction in the
following form. The small-block contribution to \((u_i^2)'\) is
\(2(u_i/r)^2 r r'\) with \(|r'|\le|\nabla_s h|+Ca_*\), and
\(u_i^2/r^2\le E_H/k\). The extra rotation has component rate \(O(a_*)\)
by (T.19), with the same bound after subtracting the weighted off-block
average (waiting ratios are negligible). On \(\mathcal B\) use (T.12)
and bounded velocities. Also \(\max|e_i|\le k^{-2}E_H\) by the core
bound. Scalar integration proves (T.20), reducing \(\delta_2\) if
necessary. Negligible total errors in the star can equivalently be
included in the centring with their negligible derivatives.

We next show \[
 \int g+\int w^{4/3}\le k^{-\delta_3},\qquad
 w\le 2k^{-.9}\quad\text{on the last half of the gap}             \tag{T.21}
\] for some \(\delta_3>0\). Differentiate the projected energy along the
actual rows of \(\nu\). Forcing by \(c_*F\) and the old terms in (T.19)
costs \(C a_*(\sqrt Q\,g+w Q)\). For the angular terms use
\(\int r^2|z|^2\le Q\) and
\(|\nabla F|\le C r|z|+C\sqrt{\sum z_i^2(1-z_i^2)}\) by Taylor at poles
and at zero, with bounded derivatives elsewhere. For the radial term
\(F\le C(r^2+\sum z_i^2(1-z_i^2))\) by splitting at maximum square
\(1/2\), and \(|h|\le Cw|z|^2\). The mean remainder costs
\(E_H |l-\ell|g\). For sufficient decay below the initial transient one
needs the convolution bound corresponding to (T.20). From the same unit
contraction and central damping, with forcing \(E_H(g+a_*)\) in sum
norm, \[
 |l-\ell|\le a_* e^{-ct}+a_* (K_c*g)+a_*^2 ,
 \qquad K_c(t)=e^{-ct}+k e^{-ckt}\quad(t\ge0),                   \tag{T.22}
\] with constants absorbed, taking a smaller \(c\). Here and below
convolutions are causal. The moving target costs \(E_H w|\ell'|\) by
orthogonality. Consequently, with \(a_*\) enlarged, \[
 (w^2/2)'\le -g^2+
 C a_* (\sqrt Q\,g+w^2+w g+a_* w)
 +C(a_*e^{-ct}+a_* K_c*g+a_*^2)g+k^{-9}.                        \tag{T.23}
\] No smallness of total old background beyond its individual
covariances was used.

For precision, absorb the convolution by adding to \(w^2/2\) a memory
term \(M\) using a constant upper choice of \(a_*\) on the gap. To avoid
a factor \(k\) at zero use the primitive tail kernel
\(J_c(t)=\int_t^\infty K_c(v)dv\), i.e. \(M=C_5 a_*^2 J_c*g^2\). Then
\(M'=O(C_5a_*^2)g^2-
C_5a_*^2 K_c*g^2\) and \(J_c\le C K_c\). Young\textquotesingle s
inequality and \((K_c*g)^2\le C K_c*g^2\) give, with \(W^2=w^2+2M\) and
\(C_5\) sufficiently large, \[
 (W^2/2)'\le -c(g^2+M)+E_H(k^{-1}w^2+k^{-2}w+
                         k^{-2}e^{-ct}+k^{-4}).                  \tag{T.24}
\] For \(t\le H^2\) this gives polynomially small \(W\) and polynomially
small integrals in (T.21) by integration and Cauchy-Schwarz. Afterwards
while \(W\ge k^{-.9}\) the positive terms are absorbed by (T.4), since
\(\sqrt{g^2+M}\ge c |I|^{-1/4} W^{3/2}\) for \(W\le1\). Use
(T.17)\textquotesingle s integration with \(W,\sqrt{g^2+M}\) in place of
\(w_N,g\). This takes at most \(P_H k^{.9}\) time and both integrals are
bounded by a negative power of \(k\). Below the threshold there is no
return, and integrating (T.24) over \(k P_H\) gives
\(\int g\le \sqrt{k P_H}\,O(k^{-.9+o(1)})\) there, while
\(\int w^{4/3}\le P_H k^{-.2}\). This proves (T.21) and improves the
norm test on every prefix. At \(t\le H^2\) the improvement also follows
from (T.24) with the actual smaller entry norm. The last half is
available by (T.3).

\subsection{The distributed old coordinates on the gap}

It remains to close the scalar and label tests. We give the argument
since even a residual of order \(P_H/\sqrt k\) would allow an
uncontrolled distribution of \(y\) without these steps.

By (T.19) and the quotient calculation Appendix S (S.8), on every
retained nonassigned label \[
 (\log(|u_i|/y))'=-d_i-\eta_i G(u_i)+O(a_*(\sqrt Q+a_*)+k^{-10})
                       \qquad(i\in O),                            \tag{T.25}
\] where \(G=U_{\rm W}-1\). By the polynomially small norm test and
(T.4) the integrated error is bounded by a negative power of \(k\),
since the duration is \(k P_H\). On the core the own term also has
polynomially small integral. On \(\mathcal B\) the sum of adverse log
losses is \(\le C\int\max|\eta_i|\) (only the own term is summed). This
continues (T.10) subject to the integral bound.

We need the averaged equation \[
 \frac{L'}{2L}=l-\sum_{i\in O}d_i m_i/L+e_L,\qquad
                   \int |e_L|\le k^{-\delta_4}.                  \tag{T.26}
\] To verify it differentiate \(r^2\) times mass on the lifted sphere.
The actual mean gives \(l\) in the half rate. The centred small
contribution of \(h\) costs (T.6). The adjustment \(-c_*\sum J_i/b\)
costs \(C a_* Q\) in the integral by \(|r'|\le C a_* r|z|^2\) for this
adjustment (differentiate \(r\) on the lift). The extra terms of (T.19)
and the old pole terms cost at most \(C a_* Q\) in the angular part by
\(|\nabla_s r|=|z|\). In the radial part their value is
\(\sum d_i u_i^2/2\) up to integrated error \(\le C a_*(Q+a_*)\) after
multiplication by \(r^2\). Indeed old pole fourth powers use the core
maximum and (T.12). For the student term subtract \(\mathbb E t^2/2\) in
(T.19). For \(|z|\le1/2\) Taylor on \(|t|\le1/4\) gives remainder
\(C\mathbb E(t^2 s^2+t^4)\) using sign symmetry, with exponential tails
on core sources. For \(|z|>1/2\) the first bound of (T.19) suffices
after multiplication by \(r^2\). The bad-source term is negligible as
there. Replacing \(r^2\) by one in the quadratic costs \(C a_* Q\). In
particular, before division by \(L\) the integral over labels of the
absolute error is bounded at each time by \[
 C(\sqrt Q\,g+wQ+a_*Q+a_*^2)+O(k^{-9}).
\] Here the fourth moment of \(t\) under signs is at most
\(3\omega^2 r^4r_v^4\) by expanding the fourth power. Use
\(Q\le C\sqrt{|I|}w\) and \(wQ\le P_H w^{4/3}\) in (T.21). The integral
of \(a_*Q\) is polynomially small by the norm test and the duration
bound. Division by \(L\ge E_H^{-1}\) still gives (T.26).

Use proxies \[
 M=L f_0,\qquad b_i=L f_i,\qquad B_*=\sum b_i .
\] They need not be moments of an independently reweighted Gaussian. By
(T.10),(T.11), equal-group symmetry, and the raw group cuts, \[
 \sum_O |m_i/L-f_i|\le C H^{-8}.                                 \tag{T.27}
\] In fact sum first within each group on each core label with weight
\(r^2\), using the common factor in (T.11) and the raw sum estimate with
absolute errors summed over the groups. Small old groups cost
\(O(k^{-.4})\). Then integrate, using (T.12) and
\(r_0/r=1+O(k^{-N_0})\). The group sums give the absolute sum because
both lists are constant within a group. For the individual upper bound
we also have \(m_i\le C H^5 b_i+k^{-D'}\) by the score cut. For groups
of size \(\ge k^{1/2}\) the same proof gives \(m_i\asymp b_i\) up to an
additive \(k^{-D'}\). For the smaller groups we will need a separate
observation below.

From (T.9),(T.25) to (T.27) and (T.20), \[
 \begin{split}
 (\log M)'/2&=l+e,\qquad
 (\log b_i)'/2=\theta(l-m_i)+e+e_i',\\
 l&=\frac{\tau-M-\theta B_*}{p/G_0+1/2}+e_0,\qquad
 \int(|e|+\max |e_i'|+|e_0|)=o(1).
 \end{split} \tag{T.28}
\] Here \(e_i'\) is a new error symbol. Indeed
\((\log f_0)'/2=\sum f_i d_i\) by (T.9), giving the first equation upon
substitution of (T.26). Subtracting \(d_i\) and using (T.20) gives the
second. The common error in (T.26) after substitution costs
\(O(H^{-8}\int\max|d_i|)=o(1)\). For the last line use
\(|R_\nu-L-A_I|\le C\sqrt{|I|}w+O(P_H a_*)\) by (T.4), and (T.27) with
\(L\) replaced by \(B_*+M\). More precisely
\(|B-B_*|\le C H^{-8}B_*+O(k^{-.35})\) by the same raw comparison, since
the only absolute errors come from small groups, waiting and (T.12). Its
cost after division by \(p\) is \(o(1)\) because
\(B_*\le 2B+O(k^{-.35})\), \(B/k\le\max m_i\). The star transient costs
\(o(1)\) by (T.20). All the errors are controlled in absolute integral
on prefixes.

\textbf{Individual comparison, including singleton old groups.} The
score cut alone would put a factor \(H^5\) in the exponent when
integrating the differential inequality. Put \[
 c_i(t)=L^{-1}\int_{\rm core}q_i^2 r^2d\nu .
\] We claim that \(c_i\) starts each gap at least \(E_H^{-1}\) and on
that gap \[
 c_i(t)=(1+o(1))c_i(0),\qquad
 m_i=(1+o(1))c_i(0)b_i+O(k^{-D'}).                               \tag{T.29}
\] In the second formula use (T.10),(T.11) after proving the first. For
a fixed core weight \(0\le \chi\le 2H^5\), redo (T.26) with
\(L_\chi=\int_{\rm core}\chi r^2d\nu\) and correspondingly weighted
\(m_i\). Before division the absolute integrated errors are still
bounded by a negative power of \(k\), since the proof used absolute
integrals. Pointwise on core labels \[
 \left|\sum d_i(u_i^2/r^2-f_i)\right|
                    \le C H^{-8}\max |d_i|
\] by the group cuts since \(d_i\) is constant within groups. Take the
group sums before absolute values even if \(\chi\) breaks symmetry. In
the weighted equation replace \(\sum d_i u_i^2\) by \(r^2\sum d_i f_i\)
using this bound. In the unweighted equation the same replacement on
\(\mathcal B\) costs at most \(2\max|d_i|\int_{\mathcal B} r^2d\nu\).
The mass of this class without the factor \(r^2\) need not be small.
Thus \((L_\chi/L)'\) is bounded in absolute value by
\(C H^{-8}\max |d_i|\,(L_\chi/L)\) plus an error of polynomially small
absolute integral. This proves relative preservation on prefixes
whenever the starting fraction is \(\ge E_H^{-1}\).

We verify the starting bound inductively for the indicator
\(1/2\le |q_i|\le2\), which suffices for \(q_i^2\). At the first start
it has a fixed positive fraction by the survival probability and the
uniform mass comparison after the raw cut. Suppose it has fraction at
least \(E_H^{-1}\) before a transition. On the principal class it has
mass \(\ge E_H^{-1}\) by the polynomially small losses in the window
argument (the previous small caps contribute only \(O(Q)\) in \(r^2\)).
Its mark law is the same relative Gaussian comparison, since the
indicator uses only old data. In the nonclock case apply the small ball
argument following (T.17) to this subclass. In the clock case use the
retained mark cut, of Gaussian probability \(1-o(1)\). At the selected
extension point on each such principal survivor the new length is
\(o(1)\) and the mass multiplier is bounded below by a constant. Indeed
the lift comparison on the clock extension gives mass multiplier
comparable to \(L_c/L\) and new square at most \(C b_c\sum q_j^2/L_c\)
using the arriving marks, with \(L_c\gtrsim L\ge e^{-h}\),
\(b_c\le C h e^{-8h}\). The incoming comparison here is on
\(|q|\le K^2\). Thus the small-angle and mass lower argument after
(T.17) applies to these survivors as well, regardless of the initial
fraction. The old small square on \(\mu\) costs a power saving. The
outgoing fraction is therefore at least \(E_H^{-1}\) in both cases
(increase the fixed exponent). This proves the claim without any
assertion that these old marks are independent of later survival.

\paragraph{Closing the bounds}

Use \(b_i^\dagger=c_i(0)b_i\), \(D(t)=\exp(2\int_0^t l)\). By
(T.28),(T.29), variation of the reciprocal gives \[
 M(t)\asymp M(0)D(t),\qquad
 b_i^\dagger(t)\asymp
 \frac{D(t)^\theta}{1/b_i^\dagger(0)+\int_0^t D(v)^\theta dv}.
                                                                    \tag{T.30}
\] Indeed write \(m_i=\alpha_i b_i^\dagger+O(k^{-D'})\) with
\(1/2\le\alpha_i\le2\). Absorb the additive remainder in the log error.
For \(F_i=D^\theta\exp(2\int_0^t(e+e_i'+O(k^{-D'})))\) the identity is
\[
 F_i(t)/b_i^\dagger(t)=1/b_i^\dagger(0)+2\theta\int_0^t\alpha_i(v)F_i(v)\,dv .
\] The constants are uniform since the nonlinear coefficient multiplying
\(b_i^\dagger\) lies between \(1/2\) and two, and all additive log
errors have integral \(o(1)\). The same estimates hold on subintervals
with multiplier reset and the same \(c_i(0)\) throughout the gap. The
maximum in (T.30) is bounded by the same expression with maximum initial
value. Its time integral is bounded by a constant times
\(\log(1+\max_i b_i^\dagger(0)\int D^\theta)\) by differentiating the
logarithm of the denominator. Since \(M(0)\ge k^{-C}\) by the incoming
(T.10),(T.13) and \(M\le P_H\) provisionally, the multiplier is at most
\(k^{C+1}\). Integrating that common upper formula gives
\(\int\max m_i\le C' H\), with \(C'\) depending only on the incoming
polynomial floor and fixed data. On \(M\le\tau\),
\(l_-\le C B_*/k+|e_0|\) by (T.28), of integral \(\le C H\) by (T.27)
and this bound. On \(M>\tau\), \(l_+\le |e_0|\), and integrating the
derivative of \((\log(M/\tau))_+\) gives the same negative-part bound.
Thus \(\int |l|\le C H\) by the signed upper bound on \(\int l\).
Equation (T.20) gives \(\int\max|\eta_i|\le C H\) as well. This improves
the integral test independently of its provisional constant and supplies
\(M\ge k^{-C}\) and the new polynomial floor for \(\lambda\).

For the sizes, \(l\le C\tau/k+e_0\) gives \(\max b_i^\dagger\le E_H/k\)
by scalar comparison in (T.28),(T.29) (remove integrated log errors
first), since the initial bound is of this order. Hence
\(\max b_i\le E_H/k\). By (T.28) \(L=M+B_*\) has negative main
derivative whenever \(L>2\tau/\theta\), since then the main part of
\(l\) is negative. The absolute integral of the remaining relative
errors is \(o(1)\). Thus \(L\le C(L(0)+\tau)\), and
\(R_\nu\le L+A_I+o(1)\) by (T.4). For the lower bound use a terminal
interval with \(L\le1/2\), starting at the last crossing or the gap
start. On this interval \(l\ge e_0\). Thus \(M\) cannot decrease by more
than a constant factor. In (T.30) all earlier multipliers are bounded by
a constant times the terminal one, and the terminal one is bounded below
by a constant. Each \(b_i\) is therefore at least its initial value on
the interval divided by
\(C(1+kH^{C_x}\max b_i^\dagger(\text{interval start}))\le E_H\). This
proves \(L\ge E_H^{-1}\) and \(\max f_i\le E_H/k\). All the size bounds
here depend on incoming powers only. In particular (T.20) now improves
the individual star tests, by (T.18) and the improved \(m_i\) bounds.
For the initial transient in (T.20), its coefficient from the
homogeneous star uses only the initial sum and centre bounds. The
polynomially small forcing there is smaller than \(1/k\) after central
damping, as proved above. The enlarged constants in (T.10) suffice by
(T.25).

Finally we justify transport of (T.12) and the negligible mass estimates
over the entire gap. Apply the decomposition (T.5) and the derivative
argument of (T.16) to the projected field on \(O\cup I\), now keeping
the mean separately. That proof bounds the adverse radial derivative in
every fixed small pole cap by \(C\phi\) times the maximum absolute
centred pole value, and the adverse field everywhere by the same maximum
without \(\phi\). The centred pole values on \(O\) cost
\(C(\max|\eta_i|+\max m_i)\) plus negligible errors by (T.14), and on
\(I\) cost \(C(g+w^{4/3}+|\ell|)\) by (T.4),(T.18). Their integral and
that of the mean are \(O(H)\) by (T.20),(T.21),(T.28),(T.30). The
omitted waiting teachers cost negligible value on good labels and
negligible relative angular speed for the chord in a cap, since their
length is negligible relative to \(y\), which is at most the sine of the
cap angle. Student omission errors are small in spherical second
derivatives by the omission estimate above and vanish in angular
gradient at poles. Thus all these labels have mass multiplier at most
\(k^C\). Old assigned chords grow by at most \(k^C\) by
(T.16)\textquotesingle s proof. For (T.12) differentiate the squared
angle to the nearest small pole truncated at the fixed cap radius, times
mass, using (T.16)\textquotesingle s proof inside and the mass bound
outside. This quantity is comparable to \(T_I\) times mass and grows by
at most \(k^C\), also at a truncation by absolute continuity. This
proves the needed estimates, including the polynomial multiplier on the
previously negligible classes having waiting control. The constants in
these losses depend on the incoming polynomial floor alone for the fixed
data.

All bounds used on the gap therefore improve on every prefix. One may
choose provisional upper powers in order by first using (T.30) and the
signed bound for the integral constants, then the size bounds for
\(L,R_\nu,\max b_i,\max f_i\), then the individual star bounds, and
taking the log and discard budgets with slack. More explicitly, any
provisional \(E_H\) powers in (T.19) to (T.26) occur only in terms with
a strict power saving after integration or in the homogeneous transient
of (T.20), whose coefficient is an input. In (T.27) to (T.30) the
absolute errors \(O(k^{-.35})\) absorb those powers. The lower bound for
\(c_i(0)\) is an input. Thus the improved bounds determine finite
choices without dependence on the provisional powers. First contact
proves the gap assertion. At the end remove the weight shift by (T.18)
and orthogonality to obtain (T.13) for the next start.

\subsection{End of the continuum argument}

The indicator bound is renewed at each exit by the subclass argument for
(T.29) and preserved on gaps by the weighted estimate obtained from
(T.26). On a window (T.9) changes log weights by \(O(k^{-.8+\xi})\).
Hence each \(f_i\) and \(\lambda\) changes by a factor
\(1+O(k^{-.8+\xi})\). For (T.12) one may take the outgoing exponent
\(D'-C_3-5\) and subtract the gap multiplier exponent and one further
unit on the gap. A start cut changes all the bounded integrals by at
most a polynomial times its exponentially small mass. In particular the
indicator fractions retain their lower bounds with an enlarged \(E_H\),
and the positive proxies are never reset. On the gap the bounds just
proved supply the next input, including a power saving for the true
centred norm by (T.21) and the norm shift. The initial start has
\(\delta=.01\). Use \(\delta=\min(.01,\xi/20)\) at the next start. There
are only finitely many stages and the total duration of their windows is
\(o(x)\).

For explicit control of the polynomial losses, given
\(\lambda\ge k^{-C_3}\) at a window start, \(M\) begins the gap above
\(k^{-2C_3-1}\). In (T.30) we can use \(D(t)\le k^{2C_3+2}\) since
\(\log E_H=o(H)\). The coefficient of \(H\) in the integral bound
depends only on this exponent, \(x\le k^2\) and the fixed data. If
\(C_4\) bounds the resulting coefficient for
\(\int(|l|+\max m_i+\max|\eta_i|)\), then \(M\ge k^{-2C_3-2-2C_4}\)
suffices and we may use \(C_3'=C_3+C_4+3\) next. The gap multiplier
exponent for chords and weighted mass depends only on this integral
coefficient and the fixed derivative constants. Therefore all losses can
be reserved before choosing \(D\) and \(F\).

For a discard of mass \(\le e^{-c k^\gamma}\) with waiting control, take
all window exponents \(\xi_j\) from its exclusion onwards smaller than
\(\gamma\). Its subsequent mass through the endpoint is bounded by \[
 \exp(-c k^\gamma+C\sum_j k^{\xi_j}+O(H))\le e^{-c' k^\gamma}
\] by bounded rates in windows and polynomial multipliers on gaps. The
original product failure has its separate \(e^{-c x^2}\) bound. This
closes the exclusion tests on prefixes. No small total mass assumption
on \(\mathcal B\) enters after the first arrival.

At the final exit the reduced target is the full target. Denote the exit
by \(t_e\) and set \(G_b(t)=4\|\mathcal H(t)\|_{C^2}\), using the
supremum of the sum of absolute value, gradient norm and Hessian norm.
We have \[
 \|R_{t_e}\|=o(1),\qquad t_e=O(x),\qquad \int_0^{t_e}G_b(t)\,dt\le C_G x .
 \tag{T.31}
\] Take \(C_G\) depending only on \(\kappa,c_1,c_2\). Use the integrated
estimate up to reset and the pointwise field bound from reset through
the large hit and extension proved at Appendix S (S.104). During each
window the estimate after (T.14) gives
\(\sum_{j\in N}(B_j-a)^2\le C_{R_0} n\) with equal entries, so each new
moment is bounded in terms of \(R_0\) alone. The tests bound the mean
error by one, and the old and previous small moments by \(R_0+1\)
eventually, using the chord and projection bounds. Use (T.8) on future
lines and \(S_f/(d-k)\) off span. On gaps the small reduced norm gives
the same covariance and mean bounds by the quadratic tensor estimate.
Restoring waiting teachers costs at most \(C R_0\) through spherical
order two by covariance. Integrate this common field bound over the
total elapsed time after reset, at most \(2x\) eventually since the last
date is \(x/2\) and the window lengths sum to \(o(x)\). For the other
lower ranks Appendix S (S.104) allows time \(O(x+k^6)\) and still bounds
the integrated field by \(C_G x\).

\subsection{Finite width and samples in the new range}

Return to physical loss \(L\) and the notation of Theorem 1. In this
section abbreviate \(a_{\min},\ell_0,\mu_0\) by \(a_*,\ell,\mu\)
respectively.

\paragraph{Comparison in the full output space}

Use \(Z_j=z_j/\sqrt{a_*}\), \(\xi_b=(b-b_{\rm in})/\sqrt{a_*}\),
\(\theta=(Z,\xi_b)\) and the Hilbert sum of Gaussian output and linear
coefficient. In this section \(\mathcal A(\theta)\) denotes the output
map, distinct from the alphabet \(\mathcal A\). For absolute values omit
the second component. Define

\[
 \mathcal A(\theta)=\left(\sum_j |Z_j|^2\psi_{\widehat Z_j},
 \frac{\sum_j |Z_j|Z_j+2\xi_b/\sqrt{a_*}}{\mu}\right),\qquad
 \mathcal A_*=\left(\sum_i a_i\psi_{e_i},0\right). \tag{T.32}
\] Denote a differential by \(\mathrm d\) and its adjoint by a
superscript \(*\).

By parity the physical loss is
\(\ell^2\mu^2a_*^2\|\mathcal A-\mathcal A_*\|^2/2\). By Appendix P (P.6)
the normalized equation is
\(\theta'=-\mathrm d\mathcal A(\theta)^*(\mathcal A(\theta)-\mathcal A_*)+\mathfrak e/(\ell^2\mu^2a_*^{3/2})\),
and the derivative and Taylor bounds Appendix P (P.5) hold. These are
row identities independent of rank.

Put \(S_z=\sum|z_j|^2\). Pairing the even residual with one controls
\(S_z\le C(k+\sqrt L)\), and for ReLU the odd residual controls
\(|b-b_{\rm in}|\le C(\sqrt L+S_z)\). The event \(S_z(0)\le2S_0\) fails
with probability at most \(2/(md)\) by variance. On it \(L(0)\le Cd^2\).
Since \(\dot L\le-\|\nabla L\|^2/2+\|\mathfrak e\|^2/2\), the possible
rise before an increase by one is \(O(d^{T+1-2H_{\rm err}})=o(1)\) for
\(2H_{\rm err}>T+5\). Hence \[
 S_z+|b-b_{\rm in}|\le Cd \tag{T.33}
\] on every available prefix through \(d^T\). This estimate is
conditional only on the stated initial mass event.

Prescribe the continuum residual \(R_t\) with zero odd part and let
\(Y'=-\mathrm d\mathcal A(Y)^*R_t\) from the normalized start.
Independent uniform continuum labels with multipliers
\(\sqrt{\xi_j/m}\), \(\xi_j\sim\chi_d^2/d\) independent, give exactly
this Gaussian start, using opposite pairs divided by \(\sqrt2\) for
ReLU. The multipliers persist by homogeneity and the pairs cancel in
this prescribed field. Individual continuum squared lengths are at most
\((S_0/a_*)e^{C_G x}\le d^{C_8}\) eventually with \(C_8=C_G+2\) by
(T.31). With \(N=\|\mathcal A(Y)-\mathcal A_*-R_t\|\), independence and
\(\mathbb E\xi_j^2\le3\) give \[
 \mathbb E[N(t_e)^2+\int_0^{t_e}N^2]\le C(1+t_e)d^{2C_8-P}.
\] Thus the bracket is \(\le d^{C_9-P}\) with probability \(1-o(1)\) for
fixed \(C_9>2C_8+2\). Both constants precede \(P\).

The comparison time satisfies \(t_e\le d\) and its physical time is
below \(d^T\). We derive the distance bound directly for this reference
and (T.33). Stopping \(J_0=\|\theta-Y\|\) at \(d^{-4}\), the prescribed
part has Lipschitz bound \(G_b\) by the radial and tangential Hessian
blocks
\(2\mathcal H,\nabla_s\mathcal H,2\mathcal H I+\nabla_s^2\mathcal H\),
splitting segments through zero. The other gradient pairing with
\(v=\mathrm d\mathcal A(\theta)(\theta-Y)\) is at most \[
 -\|v\|^2+\|v\|(N+C(d^{1/4}J_0^{3/2}+J_0^2))
\] by Appendix P (P.5) on both components. Complete the square and bound
the perturbation pairing by \(C d^{-1}J_0^2+C d^{2-2H_{\rm err}}\). The
nonlinear coefficient \(C(\sqrt d J_0+J_0^2)\) integrates to \(o(1)\)
before stopping. Integration gives \[
 \sup_{\rm stopped} J_0^2\le C d^{2C_G}(d^{C_9-P}+d^{3-2H_{\rm err}}). \tag{T.34}
\] Choose \(P_0\) then \(H_{\rm err}\) making this \(<d^{-10}\). This
excludes contact and gives endpoint output error
\(\le N(t_e)+C\sqrt d\,d^{-5}=o(1)\) simultaneously for all paths. The
endpoint in physical time is \(O(x)\).

\paragraph{Local descent and exact fit}

By Appendix P (P.33) for these two models at all ranks and widths there
are fixed \(c_*,c_g>0\) depending only on the weight bounds with
\(\|\nabla L\|\ge c_g k^{-3/4}L^{3/4}\) for \(L\le c_*\). The preceding
endpoint gives \(L<c_*/2\). Take \(A'=\max(A_{\rm acc},112)\),
\(T>101+3(1+A')/2\) and \(H_{\rm err}>2+3(1+A')/4\) in addition to the
earlier bounds. On \(d^{-A'}/2\le L\le c_*\) the error norm is at most
\(Cd^{1/2-H_{\rm err}}\le\|\nabla L\|/2\). Hence \[
 \dot L\le-c k^{-3/2}L^{3/2}. \tag{T.35}
\] Integration precludes escape and gives the final-unit bound, since
time in the band is \(O(d^{3(1+A')/2})\) and no upward excursion from
its lower boundary is possible. The common early target
\(2^{-586}k^{-110}\) exceeds \(d^{-A'}/2\) eventually. Integrating the
derivative of \(L^{-1/2}\) to that target when necessary takes
\(O(k^{113/2})\) additional time. For exact flow while \(L>0\), \[
 (L^{-1/2})'\ge c_g^2 k^{-3/2}/2,\qquad
 -(L^{1/4})'\ge(c_g/4)k^{-3/4}\|\dot\Theta\|
\] in physical time. At zero loss uniqueness gives stationarity. Loss
tends to zero and remaining path length is finite for each problem.
Continuity and Gaussian full support give equality everywhere at the
parameter limit.

\paragraph{All sample prefixes and full batch steps}

For every finite sample of positive size Appendix P Lemma 10 gives
existence, continuation and inclusion of the limiting gradient hull in
\(\mathcal D_n\). The all-prefix estimate of Appendix P Lemma 11 uses
only independent standard Gaussian inputs, with arbitrary directions and
slopes. Take \(K_s>H_{\rm err}+10\) and
\(n_0=\lceil d^{2K_s+16}\rceil\).

On the common observation event Appendix P (P.40) holds to \(d^{-K_s}\)
for every prefix \(n\ge n_0\). The bound covers products of one unit
direction feature with a slope times a unit linear feature, including
linear terms and the choices at zero. In particular signs can be chosen
after observing the sample. In \(S_z+|b-b_{\rm in}|\le d^4\) the
residual has sum of absolute feature coefficients at most
\(S_z+2k\max\mathcal A+|b-b_{\rm in}|\le Cd^4\) with the maximum here
over the alphabet.

A radial derivative uses \(F(t)=t\sigma(t)\) including at zero and the
angular term uses a unit linear feature times the slope. Thus for every
empirical choice the row error is at most \(Cd^{4-K_s}|z_j|\) and the
coefficient error at most \(Cd^{4-K_s}\). This gives (T.2) until first
boundary contact and (T.33) excludes contact.

For steps use \(C_{\rm emp}>\max(2K_s+16,24+H_{\rm err})\).

Write \(g=\nabla L\) and \(p=10\) in the following estimates.

For interpolation consider two physical configurations in the region at
distance \(J_d=\|\Theta-\widetilde\Theta\|\). Their residuals have
modulus at most \(Cd^4|X|\) and their difference at most
\(C(1+d^2)J_d|X|\). Indeed a row feature changes by at most
\((|z|+|\tilde z|)|z-\tilde z||X|\) by the activation Lipschitz bound,
and summing uses Cauchy-Schwarz. For these two fixed configurations and
almost every \(X\) under the Gaussian law, the difference of the row
derivatives in Appendix P (P.38) costs at most \[
 C|X|\left(|z-\tilde z|+\min(|z|,|\tilde z|)
 {\bf1}_{\text{different signs}}\right). \tag{T.36}
\] For the smooth factors use Appendix P (P.8), paying the smaller
radius for direction changes, and use bounded slopes for the last term.
If a row is zero, omit the last term. For nonzero rows sign disagreement
has probability angle divided by \(\pi\), at most half the chord and
independent of \(|X|\). By Appendix P (P.8) the smaller radius times the
chord is at most the row distance. Multiply (T.36) by the first
residual, and multiply the residual difference by the derivative at the
second point. Using \(\mathbb E|X|^2=d\) gives \[
 |g_j-\tilde g_j|\le C(d^5 |z_j-\tilde z_j|+d^3|\tilde z_j|J_d),
 \qquad |g_b-\tilde g_b|\le Cd^3J_d . \tag{T.37}
\] Also Appendix P (P.38) bounds the row gradient by \(Cd^5|z_j|\) and
the coefficient gradient by \(Cd^5\). By the preceding empirical
estimate these bounds hold for empirical speeds too, with full norm
\(O(d^7)\) since \(\sqrt{S_z}\le d^2\). Thus \(d^p\) bounds all the
speed coefficients, the full speed and both coefficients in (T.37)
eventually.

Linearly interpolate the full batch steps of length
\(h=d^{-C_{\rm emp}}\) through \(d^T\), using the step ending at or just
beyond it. Until first contact with the boundary, displacement from a
step start is at most \(d^p h\) in full norm and \(d^p h\) times the
starting radius on each row. Zero rows remain zero. For positive
starting radii the ratio of current to starting radius lies between
\(1-d^p h\) and \(1+d^p h\). In (T.37) take the tilded point to be the
step start. The gradient change is bounded by \(Cd^{2p}h\) times the
starting radius per row and \(Cd^{2p}h\) on the coefficient. Combining
with the preceding empirical estimate at the step start and converting
to current lengths bounds the relative row and absolute coefficient
errors by \[
 2\big(d^{-H_{\rm err}-2}+Cd^{2p-C_{\rm emp}}\big)\le d^{-H_{\rm err}} . \tag{T.38}
\] Thus (T.2) holds almost everywhere through the proposed contact, even
on a partial step. Again (T.33) excludes contact. No continuity of the
empirical gradient along the interpolant is needed.

By the choice of \(C_{\rm emp}\) the stated sample sizes are at least
\(n_0\), and \[
 0\le d^T-d^{-C_{\rm emp}}\lfloor d^{C_{\rm emp}+T}\rfloor
 <d^{-C_{\rm emp}}<1 . \tag{T.39}
\]

The bound on the final unit of time gives both empirical conclusions.

\subsection{Uniformity}

Use common exponents for the two ranges. To see the freedom in this
choice, take the constants in Appendix S Theorem 1 for the chosen width
and accuracy. We can increase \(T\) for the conclusion on the final unit
of time by applying the perturbed path assertion of Appendix S Theorem 1
first with accuracy \(A'=\max(A_{\rm acc},112)\) and using the local
band argument above for the extra time. Indeed restrict a longer path to
the original time interval. At its endpoint \(L\le d^{-A'}\), and the
descent estimate on \([d^{-A'}/2,c_*]\) prevents any later rise above
\(d^{-A'}\). The mass argument applies with the increased \(T\) and
\(H_{\rm err}\). A larger error exponent restricts the allowed paths.
The observation and interpolation arguments use only this path assertion
and the common mass bound, so they apply with any sufficiently large
common sample exponent. In the earlier ranges Appendix S Theorem 1 gives
early entry for the exact flows and, when \(k<x(\log x)^{110}\), also
for paths with the smaller perturbations.

For fixed \(P,A_{\rm acc}\) any failure of uniformity gives a sequence
with failure bounded below. Restrict to one range. In the new range fix
\(q\) and the ordered large-group flags by extraction, and pass to
converging occupied values in the compact ordered box with consecutive
gaps at least \(\Delta\). The limit preserves strict order. At each
actual start extract a subsequence with bounded or diverging \(K\) and
the indicated size alternative. For the other size range choose
\(C\ge1\) from the incoming bounds so that \(\log_+(1/L)\le(\log H)^C\)
and, when \(L<1\), \(h\le(\log H)^C\). On a bounded subsequence
\(K\le\log H\) eventually, and in the remaining case here
\(K<h^{1000}\). Thus \(C'>4000C+1\) suffices for \(R=(\log H)^{C'}\) in
both cases. The number of extractions is bounded in terms of
\(Q_{\max}\). A subsequence bound on \(K\) may affect constants in the
comparison and the dimension required. The constants \(C_G,C_8,C_9\) in
the estimates leading to (T.34) use only \(\kappa,c_1,c_2\). The proved
probabilities contradict the lower bound. The same initialization and
observation events work for both models. This proves Theorem 1.
\(\square\)

\subsection{Constants in order of choice}

\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.0800}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2400}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.6800}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Order
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Constants
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Choice
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & Data, \(C_x,U\) & Fix the interval, separation, count and start
bounds. Take \(C_x=C_*\) from Appendix S Theorem 1 and \(U>12+C_x\). Use
the corresponding full-start polynomial floor and the fixed radii for
(T.4) and (T.16). \\
2 & \(C_0,C_3,C_4\) & Begin with (T.7), \(\lambda^2=M^0/L_0\). Propagate
the polynomial floors and integral coefficients by (T.30) as above for
at most \(Q_{\max}\) stages. Reserve the resulting gap multipliers. \\
3 & \(P_H,E_H\), arrival constants & Start with (T.7) and the initial
indicator fraction. For each stage choose \(\gamma_A\), then \(\zeta\)
for a strict saving \(\kappa_A\), then \(\zeta'<\kappa_A/2\). Take
\(C_{\rm pre}>15\), \(D_c\) above the fixed losses, then \(F_1\) with
\(2F_1>C_{\rm pre}+2\). In the other branch choose \(C'\) for
\(R\ge n^4+\log_+(1/L)+1\) from the incoming bounds. Enlarge the powers
after each window and gap by (T.17), (T.29), (T.30). \\
4 & \(D,N_0,F\) & Take \(D\) above 101 plus all chord and weighted
losses, including \(C_3+5\) and 4 per window, and above the initial
length losses. Take \(N_0>10D+100\) above all omission powers. Choose
the full-start assignment precision for this horizon and these errors,
then \(F\) for omissions, (T.8) and reference accuracy. \\
5 & \(\delta,\sigma,\epsilon,\xi\) & Start with \(.01\), take
\(\sigma=\delta/100\), \(\epsilon<\sigma/100\) and below one tenth of
all prior discard exponents, \(\xi<\epsilon/1000\). Repeat with
\(\delta=\min(.01,\xi/20)\). \\
6 & \(C_G,C_8,C_9,P_0,P\) & Use (T.31) and the length bound, then
\(C_9>2C_8+2\). Choose \(P_0>2C_G+C_9+12\) at least the threshold in
Appendix S Theorem 1. Fix any \(P\ge P_0\). \\
7 & \(A_{\rm acc},A',T,H_{\rm err}\) & Fix accuracy, take
\(A'=\max(A_{\rm acc},112)\), \(T>101+3(1+A')/2\),
\(H_{\rm err}>\max((T+5)/2,2+3(1+A')/4,C_G+8)\), increasing in this
order for Appendix S Theorem 1 at \(A'\). \\
8 & \(K_s,C_{\rm emp}\) & Take \(K_s>H_{\rm err}+10\), then
\(C_{\rm emp}>\max(2K_s+16,24+H_{\rm err})\). Finally take \(d\)
sufficiently large. \\
\end{longtable}
\endgroup

\section{Many teacher neurons learned late, nearly logarithmic \texorpdfstring{$k$}{k}}\label{app:U}
\subsection{Theorem 1}

Consider orthonormal teachers and the activations \(|x|\) and ReLU. Fix
\(\kappa\ge1\) and \(c_1,c_2>0\). Positive constants \(B_*,P_0\) can be
chosen in terms of these bounds alone. Fix \(P\ge P_0\) and put
\(m=\lceil d^P\rceil\). Use deterministic data consisting of orthonormal
\(e_1,\ldots,e_k\in\mathbb R^d\), weights
\(\omega_i\in[\kappa^{-1},\kappa]\), \(b_*\in\mathbb R^d\) and
\(c_1/d\le S_0\le c_2d\). Take \(d,k\to\infty\) with \(1\le k\le d\) and
\(k<x(\log x)^{110}\), where \(x=\log d\) and all logarithms are
natural.

Take independent \(y_j\sim N(0,S_0 I_d/(md))\), shared by the models.
Write \(v_+=\max(v,0)\). Use

\[
\begin{array}{c|c|c}
 f_\Theta(X)&f_*(X)&\text{initial rows}\\ \hline
 \sum_{j=1}^m |z_j|\,|z_j^TX| & \sum_{i=1}^k\omega_i|e_i^TX| & z_j=y_j\\
 b^TX+\sum_{j=1}^{2m}|z_j|(z_j^TX)_+ &
 b_*^TX+\sum_{i=1}^k\omega_i(e_i^TX)_+ & z_j=-z_{m+j}=y_j/\sqrt2\quad(j\le m).
\end{array} \tag{U.1}
\] For ReLU start \(b\) at \(b_{\rm in}=b_*+\frac12\sum_i\omega_i e_i\).
Train all parameters freely in the Euclidean metric. Write
\(L=\frac12\mathbb E(f_\Theta(X)-f_*(X))^2\) for \(X\sim N(0,I_d)\).
Independently of initialization draw an infinite sequence of independent
copies of \(X\) with noiseless teacher outputs. Let \(L_n\) be half the
mean squared error on the first \(n\) observations, kept fixed during a
run. A dot denotes differentiation in physical time \(s\).

Let \(\mathcal D_n\) be the set of gradients of the empirical formula
allowing separate slope choices at zero for every observation and row,
in \([-1,1]\) for absolute values and \([0,1]\) for ReLU. A whole zero
row has derivative zero. We consider two empirical inclusions,
\(\dot\Theta\in-\mathcal D_n\) and the inclusion obtained by replacing
\(\mathcal D_n\) by the closed convex hull of limiting gradients of
\(L_n\) at differentiability points approaching \(\Theta\). An empirical
flow is a locally absolutely continuous path satisfying either inclusion
almost everywhere. A full-batch gradient descent step of size \(h\)
subtracts \(h g_n\) for any \(g_n\in\mathcal D_n\).

Write \(a_*=\min_i\omega_i\), \(a_i=\omega_i/a_*\) and order the dates
\(t_i=x/(2a_i)\) increasingly, counting multiplicities. Thus
\(t_*=t_k=x/2\). Suppose the dates admit a partition into consecutive
nonempty blocks \(J_1,\ldots,J_r\), possibly just one. Let \(T_j\) and
\(w_j\) be the first date and span of \(J_j\), \(K_j=\max(k,w_j)\) and
\(H_j=\log K_j\). Require \[
 \begin{aligned}
 T_{j+1}-T_j-w_j&\ge\max(K_j,K_{j+1})^{B_*},&
 \sum_{i>j}|J_i|&\ge H_j^{110} &&(j<r),\\
 \sum_{i\in J_r}\frac1{H_r^{101}+t_*-t_i}&\ge H_r^{100}.
 \end{aligned}\tag{U.2}
\]

Under these conditions the following conclusions hold.

\begin{itemize}
\tightlist
\item
  With probability \(1-o(1)\) both population flows
  \(\dot\Theta=-\nabla L\) converge in parameters to functions agreeing
  with their teachers everywhere. Within physical time \(O(x+k^{100})\)
  they reach \(L\le2^{-584}k^{-110}\) for absolute values and one
  quarter of this bound for ReLU.
\item
  For each fixed \(A_{\rm acc}>0\) one can choose fixed positive
  \(T,H_{\rm err},C_{\rm emp}\) depending only on
  \(\kappa,c_1,c_2,P,A_{\rm acc}\). With probability \(1-o(1)\) over
  initialization, every absolutely continuous path from the stated start
  of either model on \([0,d^T]\) satisfying almost everywhere \[
   \dot\Theta=-\nabla L+\mathfrak e,\qquad
   |\mathfrak e_j|\le d^{-H_{\rm err}}|z_j|,\qquad
   |\mathfrak e_b|\le d^{-H_{\rm err}}\quad\text{when present} \tag{U.3}
  \] has \(L\le d^{-A_{\rm acc}}\) throughout \([d^T-1,d^T]\). Errors
  may separate partners. The early entry bounds above apply to these
  paths as well. For the shared starts the exact flows satisfy
  \(L_{\rm ReLU}(4s)=L_{\rm abs}(s)/4\).
\item
  With joint probability \(1-o(1)\), simultaneously for both models and
  every prefix \(n\ge\lceil d^{C_{\rm emp}}\rceil\), all empirical flows
  have population loss \(L\le d^{-A_{\rm acc}}\) at \(d^T\), and every
  full-batch run with \(h=d^{-C_{\rm emp}}\) has this accuracy at index
  \(\lfloor d^{C_{\rm emp}+T}\rfloor\) starting at zero. Both inclusions
  admit global solutions and continuation at finite endpoints for every
  positive finite sample size. A prescribed slope flow is covered
  whenever it exists. These empirical assertions concern finite time.
\end{itemize}

Choose \(B_*,P_0\) first, then \(P\), then \(A_{\rm acc}\), then the
time, error and sample exponents. The early time constant depends only
on the data bounds and \(P\). For fixed choices the supremum of the
failure probabilities over admissible deterministic problems tends to
zero in the joint limit. The events may depend on the problem. Neither
the number of blocks nor the number of distinct weights needs to be
bounded.

\subsection{Corollary 2}

Take one block, with arbitrary earlier dates, and write
\(H=\log\max(k,t_*-t_1)\). The conclusions hold if a terminal window
\([t_*-W,t_*]\) contains at least \(H^{100}(H^{101}+W)\) dates. In
particular any one of the following suffices, with fixed positive
constants \(C,C'\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  At least \((\log\log d)^{202}\) dates lie within \(C'\log\log d\) of
  the last date. This holds in particular if at least
  \((\log\log d)^{202}\) of the weights are at most
  \((1+C'(\log\log d)/(\log d))a_*\), since then
  \(t_*-t_i=\frac x2(1-1/a_i)\le\frac{C'}2\log\log d\) for them.
\item
  The span is at most \(k^C\) and at least \((\log k)^{202}\) dates lie
  within \(C'\log k\) of the last date.
\item
  The span is at most \(k^C\), \(\log d\le k^{C'}\) and at least
  \((\log k)^{202}\) dates lie within a fixed multiple of \(\log\log d\)
  of the last date.
\end{enumerate}

\textbf{Proof.} Each date in the window contributes at least
\(1/(H^{101}+W)\). In the first case \(H\le2\log x\) eventually. In the
second \(H\le\max(1,C)\log k\), and the third reduces to the second
since \(\log x\le C'\log k\). In each case the count exceeds the
required bound eventually. The fixed constants affect only how far out
in the limit this holds. \(\square\)

\textbf{Scope.} Theorem 1 gives a sufficient condition. It excludes
bounded ranks, ranks at or above the stated upper bound and lists for
which every partition fails (U.2). In particular a polynomial bound on
the span alone does not permit replacing \(\log k\) by \(\log\log d\) in
case 2. To see the distinction take
\(d=\lceil\exp(\exp(\sqrt k))\rceil\), \(q=\lceil(\log k)^{202}\rceil\),
and take lags \(t_*-t_i\) equally spaced from zero to \(\sqrt k\) on
\(q\) lines and equal to \(k\) on the rest. Realize lag \(u\) by
\(\omega=(1-2u/x)^{-1}\in[1,2]\). Even the sum over all dates is at most
\[
 (\log k)^{-101}+(q-1)(1+\log q)/\sqrt k+k/k=O(1).
\] Every terminal block has \(H_r\ge\log k\). This example concerns only
the implication between the hypotheses.

\subsection*{Overview}
\addcontentsline{toc}{subsection}{Overview}

Follow a continuous distribution of rows. Most rows start with small
projections on every teacher. A few have large projections and grow
quickly near a teacher line. Their growth limits how long the line can
wait before it carries appreciable mass. The other rows still contribute
to the output. We track their second moments, including the part outside
the teacher span.

A learned line keeps a share of this remaining mass. Close to a possible
shortage its share has a lower bound inversely proportional to the time
since learning. Summing these bounds explains the last test in (U.2). We
also need the mass on the teachers to be spread over many lines. This
can take extra time after the last line is learned.

In a long gap, dissipation gives enough accuracy for a fresh start.
Comparing rows in the same field shows that the marks on future axes
still have nearly their original distribution when weighted by row mass.
Finally we sample the continuous solution, compare outputs at finite
width and use descent at small loss.

\subsection{Proof of Theorem 1}

\paragraph{Units, field and notation}

Put \(\mu=\sqrt{2/\pi}\), \(\ell=1\) for absolute values and
\(\ell=1/2\) for ReLU. Divide rows and linear displacement from
\(b_{\rm in}\) by \(\sqrt{a_*}\). Use normalized time
\(t=a_*\ell^2\mu^2 s\) for physical time \(s\). In the exact paired
evolution the odd residual vanishes and each pair is the corresponding
absolute row multiplied by \(\pm1/\sqrt2\) in these units. Indeed
splitting \(v_+=(|v|+v)/2\) cancels the odd terms, the gradient in a
fixed even residual is homogeneous of degree one and uniqueness
preserves the pairing. Thus \(L=a_*^2\ell^2\mu^2 E\) with \(E\) half
squared normalized even residual. We return to freely moving parameters
at the end.

Complete the teacher frame and draw a standard Gaussian vector \(q\) in
it. Start the continuum with squared length \(S_0/a_*\) in direction
\(q/|q|\). Denote squared length by \(r\) or \(r_z\), direction by
\(u\), the full measure weighted by \(r\) by \(M_f\) and its total by
\(S_f\). Integrals over label subsets always use original probability
without renormalization. Put \(\psi_u=|u^TX|/\mu\). The potential
\(\mathcal H(u)\) is the Gaussian inner product of \(\psi_u\) with
\(\int\psi_v\,dM_f(v)-\sum_i a_i\psi_{e_i}\). We use Euclidean lengths,
the Frobenius norm on arrays, and Gaussian \(L^2\) on outputs. Unless
specified otherwise, bounds \(C,c>0\) may change and depend on the
weight and start bounds and earlier choices. Empty nonnegative maxima
and sums are zero. Write \(A_{\rm tot}=\sum_i a_i\), \(R_t\) for this
normalized residual, \(B_i=\int u_i^2dM_f\), \(u_o\) for the component
off the teacher span and \(R=\kappa^2\). The symbol \(r\) in a row
formula always means squared length. We write \(z=\sqrt r\,u\) for a
continuum row. The components \(u_i\) refer to the teacher frame. For
\(v\in\mathbb R\) write \(v_-=\max(-v,0)\).

For clarity we derive the field identities for the whole interval of
weights. \[
\begin{gathered}
 \langle\psi_u,\psi_w\rangle=1+J_{\rm ker}(u\cdot w),\\
 J_{\rm ker}(v)=\sqrt{1-v^2}+v\arcsin v-1,\\
 u'=-\nabla_s\mathcal H,\quad (\log r_z)'=-4\mathcal H.
\end{gathered}\tag{U.4}
\] Here and below \(J(v)=J_{\rm ker}(v)\). Put \[
\begin{gathered}
 J_4(v)=J_{\rm ker}(v)-v^2/2,\quad G(v)=J_4'(v)/v,\\
 b_0=\pi/2-1,\quad
 \beta=\pi/2-3/2,\quad\delta=2\beta,\quad g=1+\delta,\quad\theta=\delta/g,\\
 0\le J_4(v)\le\beta v^4,\quad vJ_4'(v)\ge4J_4(v),\\
 v^2/6\le G(v)\le b_0v^2,\qquad 6G(v)/v^2=1+O(v^2).
 \end{gathered}\tag{U.5}
\] The kernel follows by integrating in the plane of the directions, at
angle \(\varphi\), using radial second moment two and angular integral
\(2(\sin\varphi+(\pi/2-\varphi)\cos\varphi)\) for the product of
absolute cosines. Expanding \(J'=\arcsin\) in its power series with
positive coefficients gives (U.5) with continuous limits.
Differentiating \(r\mathcal H(u)\) gives the two velocities. At
\(v=u\cdot w\) the spherical kernel Hessian is \[
 (w-vu)(w-vu)^T/|w-vu|-v\arcsin(v)I_{\rm tan}. \tag{U.6}
\] The first term extends by zero and is Lipschitz by bounded
derivatives away from zero and splitting segments at zero. The second
uses \(\arcsin v=\pi/2-\varphi\). Thus values and spherical derivatives
through order two are bounded and Lipschitz in the source direction
uniformly in dimension. The same Lipschitz bound holds in the test
direction using parallel transport. The row gradient multiplies angular
factors by the length, so is locally Lipschitz through zero by
\(|\widehat z-\widehat y|\le2|z-y|/|y|\) for nonzero vectors.

Sources carry squared lengths, giving the same local argument in
supremum norm for bounded label functions. The differential of the loss
along the solution is minus the sum or integral of squared gradient
lengths. The mean residual bounds the difference of total student mass
and \(A_{\rm tot}\), so descent bounds the mass. Equation (U.4) then
gives continuation and persistence of nonzero lengths. In particular the
continuum solution exists uniquely for all finite forward times.

Write \(b=b_0\), \(\alpha=\pi/2\), and \(U_{\rm W}(v)=\arcsin(v)/v\)
with value one at zero. In clock estimates \(J\) without argument
denotes an assignment threshold. The covariance of a measure here means
its uncentred second moment matrix. A positive measure of covariance
norm \(N\) contributes at most \(CN\) to the centred potential through
spherical order two. Indeed the value and gradient use \(J(v)\le bv^2\)
and \(|J'(v)|\le\alpha|v|\).

In (U.6) test on a unit tangent, using bounded \(J''\) for \(|v|\le1/2\)
and mass at most \(4N\) elsewhere. The same proof holds on a restriction
with the covariance restricted to the test subspace. By uniqueness the
full measure has coordinate reflections and rotations off the teacher
span. Thus off span each covariance eigenvalue is the complementary
trace divided by \(d-k\) when \(d>k\).

For a set \(W\) of later teachers, replace their features by their means
to define reduced energy \(E^r\). Let \(E_W=b\sum_{i\in W}a_i^2/2\) and
\(B_W=\int\sum_{i\in W}u_i^2dM_f\). Orthogonality of the centred teacher
features gives \[
 E^r=E-E_W+\sum_{i\in W}a_i\int J(u_i)dM_f . \tag{U.7}
\] Thus \(E^r\) can rise by at most \(C B_W\) evaluated at the endpoint.
The series \(J(v)=\sum_{j\ge1}\eta_j v^{2j}\) has positive coefficients
with \(\eta_1=1/2,\eta_2=1/24\), \(\sum\eta_j=b\),
\(\sum2j\eta_j=\alpha\). By expanding the double integral, squared norm
equals squared mean plus the sum of \(\eta_j\) times squared Frobenius
errors of order \(2j\) moment tensors. This holds also for conditional
expectation on a set of axes, using projected vectors in the tensors. In
fact independent copies of unobserved inputs in the two features give
kernel \(1+J(z\cdot v)\) on their projections. In spherical
differentiation put unused source and test lengths on mutually
orthogonal extra axes.

Let \(y=|u_o|\) denote length off span. For a block of weights at most
\(a\), date \(t_a=x/(2a)\), write \(G\) for its Gaussian mark norm. On
the complementary length cut \(||q_o|/\sqrt d-1|\le d^{-1/4}\), \[
 (\log|u_i/y|)'=a_i U_{\rm W}(u_i)-D_i^{\rm st}+D_o^{\rm st},
 \qquad B_i\le D_i^{\rm st}\le\alpha\sqrt{S_f B_i},\quad
 0\le D_o^{\rm st}\le\alpha S_f/\sqrt{d-k}, \tag{U.8}
\] where \(B_i=\int u_i^2dM_f\) and \(D^{\rm st}\) denotes the divided
ambient student derivative. The angular subtraction cancels. For a
positive test component \(t\) and source modulus \(v\), write \(z\) for
the remaining dot product. Pairing signs gives \[
 v[\arcsin(z+tv)-\arcsin(z-tv)]/(2t)\in[v^2,\alpha v].
\] Indeed arcsine has derivative at least one and equals a constant
minus spherical distance on dot products. The reflected tests are at
distance \(2\arcsin t\le 2\alpha t\). Integration and Cauchy-Schwarz
give (U.8). Zero components follow the multiplicative equation and
nonzero ones cannot reach zero in finite time by uniqueness. Apply this
also in the complementary direction using rotations. From
\(1\le1+J\le\pi/2\), \[
 4S_f(A_{\rm tot}-\alpha S_f)\le S_f'\le4S_f(A_{\rm tot}+bR-S_f). \tag{U.9}
\] Hence \(S_f\le Ck\) from time one and \(\int_0^{Cx} S_f=O(kx+x)\).
Since \(U_{\rm W}(v)-1\le b v^2\), integrating (U.8) under the trial
bound \(4G e^{-a(t_a-t)}\) improves it whenever the right side is
sufficiently small. Indeed the excess integral is
\(O(G^2e^{-2a(t_a-t)})+o(1)\) and the initial ratio norm is
\((1+O(d^{-1/4}))G/\sqrt d\). Thus \[
 |u_{\rm block}|/y\le 4G e^{-a(t_a-t)}\quad (G e^{-a(t_a-t)}\le c_{\rm small}). \tag{U.10}
\] We use (U.10) for \(0\le t\le2x\), also for one coordinate alone and
for trajectories in the same prescribed field. On this interval the
integrated complementary term in (U.8) is \(O((kx+x)/\sqrt{d-k})=o(1)\).
The cut fails with probability \(O(e^{-c\sqrt d})\) by the chi-square
exponential moment. By (U.4) and (U.9) the integral of the supremum of
squared lengths on its failure set through \(2x\) is
\(O(e^{-c'\sqrt d})\). Here \(\sqrt k=o(x)\) and every fixed power of
\(\max(k,x)\) is \(d^{o(1)}\).

For the initial interval write \(S=S_f\), \(l=2(A_{\rm tot}-S)\) and
\(N_{\rm full}\) for the operator norm of the student covariance. Take
\(t_b=\eta x\), with \(\eta>0\) fixed sufficiently small depending on
\(R\). The logistic comparison (U.9) gives \(S\asymp k\) by
\(O((1+x)/k)=o(x)\), \(\int_0^{t_b}S=O(kx+x)\) and
\(S\gtrsim\min(k,S_0)\). Up to \(t_b\) test
\(N_{\rm full}\le S d^{-1/2}\). The student errors in angular log rates
and nonconstant radial rates integrate to \(O((kx+x)d^{-1/4})\) by (U.8)
and the covariance bound. Teacher contributions are bounded by \(C_R\)
per unit.

Thus every directional coordinate grows by at most \(C e^{C_R\eta x}\)
relative to its start and each squared length relative to \(S\) by at
most the same bound, increasing \(C_R\) by an absolute factor. Choose
\(3C_R\eta<1/8\) and \(\eta<1/(8R)\). The uniform-sphere moments improve
the test to \(N_{\rm full}\le CS d^{-7/8}\). Integrating the signed log
mass equation gives \(\int_0^{t_b}|l|\le Cx\) (differentiate
\(|\log(S/A_{\rm tot})|\), with error \(O_R(1+S d^{-1/2})\)). The rate
equation \(S'=4S(A_{\rm tot}-S+O_R(1))\) after entry in the band gives
\(|l(t_b)|\le C\). In particular
\(\int_0^{t_b}\|\mathcal H\|_{C^2}\le Cx\) and the angular Hessian
integrates to \(O(1)\) on the first unit. The \(C^2\) norm sums the
suprema of value, spherical gradient and operator norm of the spherical
Hessian.

\paragraph{Starting a block}

For block \(J_j\) suppress the subscript on \(K,H,T\). Start at \[
 s_j=T-F_0 H,\qquad v_i=\exp(a_i(s_j-t_i))\quad (i\text{ in this block}).       \tag{U.11}
\] Here \(F_0\) is a large fixed constant. We have \(K\le\max(k,x)\),
\(H=O(\log x)\), \(k\ge H^{110}\) (in the final block even
\(k\ge H^{201}\)). These lower bounds on \(k\) follow from the later
count and the maximum summand \(H^{-101}\) in (U.2). In particular
\(s_1\) is a positive fixed fraction of \(x\) or larger. Set \(U=40\).
All local calculations fit in \(K^U\) units. The part through the last
hit will take at most \(w_j+C\sqrt k+O(F_0H)\) from the start.

We first prove a local implication. Given the starting bounds below,
every arriving line acquires assigned mass at least \(.1\) within
\(CH+C\sqrt k\) of its date. After an additional interval we obtain
reduced residual norm at most \(K^{-10}\) in a nonfinal block and
\(o(1)\) in the final block. We then establish the starting bounds by
induction. Use elapsed time from \(s_j\) locally except when comparing
with the absolute dates. Old lines are those of earlier blocks. Let
\(N\) be the total normalized weight in this and later blocks and
\(\tau\) that of later blocks. On the complementary length cut restrict
the current and strictly later Gaussian vectors separately to balls of
radius \(K^{50}\), with a possible further restriction on earlier marks.
Assume the following bounds.

\begin{itemize}
\tightlist
\item
  Old assignments have masses \(a_i+O(K^{-A_0})\) within chord
  \(K^{-A_0}\) of their signed axes. Principal rows have projection
  length on the old axes \(\le K^{-A_0}\) and mass \(N+O(K^{-A_0})\).
  The remaining class on the restricted labels, called the bad class,
  has mass \(\le K^{-A_0}\) and arbitrary old projection. For these last
  two classes separately the initial mass law of the arriving marks on
  their ball is a constant times Gaussian law to relative
  \(O(K^{-A_0})\). Every restricted label, including each old
  assignment, satisfies \(u_i/|u_o|=v_i q_i(1+O(K^{-A_0}))\). These
  ratios are required on the coordinates in \(J_j\), with \(o\) denoting
  the true complement.
\item
  Later ratios have norm smaller than every inverse power of \(K\) on
  these labels throughout the calculation. The total starting mass of
  all other labels is \(\le \exp(-cK^{100})\) plus
  \(O(\exp(-c\sqrt d))\). They stay in the flow unassigned. This cost
  survives even the crude absolute log gain \(O(kK^U)\) by (U.4),(U.9).
  All classes respect coordinate reflections and complement rotations.
  We need no permutation symmetry on the teachers.
\end{itemize}

\paragraph{Moments, assignments and continuation tests}

In the block argument \(L\) denotes background mass in the represented
coordinates. We call lines of \(J_j\) arriving and those of subsequent
blocks later. Start the background with the principal rows whose scores
\(\chi_i=q_i^2/2\) on all arriving lines are below \(s=H^5\). Use
\(J=DH\) without argument as a threshold and a grid of spacing
\(\Delta=K^{-6}\) from zero. The remaining principal rows and the bad
class are tails. Background rows deleted later also become tails. Only
tails can be newly assigned. Membership changes only affect the
estimates. Use actual masses everywhere, with \(p_i\) the mass assigned
permanently to each line, initially zero except on old lines. A pole
represents that mass on the signed axis, and chord means Euclidean
distance of unit directions.

Write \(\nu\) for background mass measure, \(b_i=\int u_i^2d\nu\) on
arriving axes and zero on old and later axes. Put \(A=A_{\rm tot}\) and
\[
\begin{gathered}
 M=\int |u_o|^2d\nu,\qquad B=\sum b_i,\quad L=B+M,\\
 X_i=b_i+p_i,\quad d_i=X_i-a_i,\quad S=L+\sum_i p_i,\\
 l=2(A-S),\quad Z_i=b_i+g(p_i-a_i),\quad \alpha_i=(a_i-p_i)b_i .
 \end{gathered}\tag{U.12}
\] When computing the approximate field retain only arriving dot
products for the background, using orthogonal extra coordinates for
unused lengths. Keep all teachers and poles. Set \(d_o=0\),
\(U_i=u_i^2\), \(U_o=|u_o|^2\) and
\(V(u)=\int J_4(\sum_{\rm arriving}u_i w_i)d\nu(w)\) with ambient
derivatives \(V_i\). Then the represented field and corresponding rates
are \[
 \begin{aligned}
 \mathcal H_{\rm rep}(u)&=-l/2+\tfrac12\sum_{\rm all} d_j U_j-\sum_i(a_i-p_i)J_4(u_i)+V(u),\\
 \mathcal C(u)&=\sum_i(a_i-p_i)(2J_4(u_i)-u_iJ_4'(u_i))-2V+u\cdot\nabla V,\\
 B_j^{\rm ang}&=-d_j+(a_j-p_j)G(u_j)-V_j/u_j,\qquad
 R_j=B_j^{\rm ang}+d_j+\mathcal C(u),\\
 (\log |z_j|)'&=l-d_j+R_j,\qquad
 (\log |u_j|)'=B_j^{\rm ang}-\sum_{\rm all}U_h B_h^{\rm ang}.
 \end{aligned} \tag{U.13}
\] Use index \(o\) as a single coordinate with length \(|u_o|\). Here
\(z_j\) is a coordinate of the test row. Omit the teacher term off span.
Indeed its coordinate rate is
\(-2\mathcal H-\partial_j\mathcal H/u_j+u\cdot\nabla\mathcal H\),
cancelling the quadratic mean. At zero use the continuous multiplicative
equation.

Define errors from the actual motion between cuts by \[
 b_i'=2b_i(l-d_i+f_i),\quad M'=2M(l+f_o),\quad
 p_i'=2p_i(l-Z_i+f_i^p). \tag{U.14}
\] For motion in the represented field average \(R_j\) with weights
\(w_j^2d\nu/b_j\), using \(f_o\) off span. In the represented field at a
pole \(-2\mathcal H_{\rm rep}(e_i)=l-Z_i-2V(e_i)\), so
\(f_i^p=-2V(e_i)\). When actual rows are represented by a pole, average
their actual half log mass rates with their mass fractions, using the
exact pole rate until insertion. Include actual field differences in the
errors whenever appropriate. A line waits until its first hit
\(\sigma_i\), the first \(p_i\ge .1\), and is learned for ever
afterwards. A missing hit has time infinity. Waiting estimates include
the incoming limit at a hit. For jumps we use both sides. A deadline
bounds the available waiting duration, also on a truncated interval. Old
lines start active and learned. Later lines stay inactive in the
calculation. An arriving line becomes active permanently at first
\(b_i\ge .25\). Only active lines may receive assignments.

For projected background squares bounded by \(Q_b\), reflection gives on
any test \[
 0\le V_i/u_i\le C\max_{j\text{ arriving}}\int w_i^2w_j^2\,d\nu+C\nu(1)e^{-c/Q_b}
 \le C Q_b b_i+C\nu(1)e^{-c/Q_b},\qquad u\cdot\nabla V\ge4V\ge0. \tag{U.15}
\] Here \(\nu(1)\) denotes total mass. Condition on moduli and average
independent signs. Pairing sign \(i\) gives the difference of \(J_4'\)
at the remaining sum plus and minus \(|u_iw_i|\), times
\(|w_i|/(2|u_i|)\). If both arguments lie in \([-1/2,1/2]\), use
\(J_4''(v)=O(v^2)\). Averaging gives at most
\(C w_i^2\sum_{j\text{ arriving}} u_j^2 w_j^2\). Otherwise the divided
expression is bounded since reflection of \(u\) moves it through angle
\(2\arcsin|u_i|\) and \(\arcsin(u\cdot w)\) is a constant minus
spherical distance. Write the two arguments in random order as
\(s+\epsilon t,s-\epsilon t\), where \(s\) is the remaining signed sum,
\(t=|u_iw_i|\) and \(\epsilon\) is an independent uniform sign. This
leaves the exceptional event unchanged. Each argument has exponential
moment at most \(\exp(\lambda^2 Q_b/2)\) at parameter \(\lambda\) by
\(\cosh x\le e^{x^2/2}\) and
\(\sum_{j\text{ arriving}} u_j^2 w_j^2\le Q_b\). A union bound gives the
exceptional term. The quotient at zero uses the continuous limit by
spherical differentiation. Convexity gives the lower sign in the divided
estimate. Integrate (U.5) for the radial inequality. This applies to
projected vectors since their squared coordinates sum to at most one.

Before the first grid test, on arriving axes we have \[
 M(0)=N(1+O(K^{-A_0/2})),\qquad
 b_i(0)=Nv_i^2(1+O(K^{-A_0/2})).                              \tag{U.16}
\] The Gaussian second moment lost at the score cut is
\(O(k(1+H^5)e^{-H^5})\) by integration of the score density, and the
ball restriction costs exponentially little. For large \(F_0\) the
missing complementary fraction on principal labels is
\(O(K^{-2A_0}+K^{100-2F_0})\) plus the later error. Integrate the
squared coordinate ratios before making any approximation, so that the
error remains relative even for tiny \(v_i\).

At each grid including zero take all continuous contacts on the incoming
side, including activations. Test the assignments specified below on
incoming tails and make them together. Delete background rows failing
either incoming test \[
 .8L\le M+\sum b_i q_i^2\le1.2L,\qquad
 \sum b_i q_i^2\ge .8B\quad\text{if }B\ge H^{40}\max b_i. \tag{U.17}
\] An injection causing a hit starts the learned interval with the
outgoing pole mass. A deletion cannot activate a line. Test through all
arriving hits and in the final block also during the possible additional
wait defined below.

We impose the following tests up to first contact, including incoming
limits. To continue the estimates past a grid time we will also bound
every proposed change of membership.

\begin{itemize}
\tightlist
\item
  The sum of past incoming assignment masses plus present unassigned
  tail mass is at most \(e^{-10J}\). Assigned chords to signed poles are
  at most \(e^{-J/2}\). Total background deleted mass and cumulative
  absolute log loss per background moment \textbf{at grid cuts} are at
  most \(e^{-20J}\) (start the counters after the initial score
  restriction).
\item
  \(L\ge H^{98}\). The absolute errors in (U.14) and in individual
  background half log-square coordinate rates relative to \(l-d_i\) or
  \(l\) are \(\le H^{-10}\) and have integral at most \(H^{-10}\)
  \textbf{separately} for each coordinate, using the supremum over
  current background labels for that coordinate. For individual rates
  use the log of the coordinate modulus, or of complementary length for
  a projected complement. All tests on background coordinates refer only
  to represented components.
\item
  On every arriving line up to hit, \[
                  \int b_i/L\le H^{-25}.                         \tag{U.18}
  \]
\end{itemize}

The charge excludes initial old assignments. Require also that retained
old projections and initial old chords stay below \(K^{-A_0/2}\). All
estimates below hold on available prefixes, with polynomial losses
independent of \(D,A_0,F_0\).

In these formulas complementary terms can be evaluated on the lifted
meridian using just teacher dot products. The value error is
\(O(k/\sqrt{d-k})\) and the gradient error \(O(k(d-k)^{-1/4})\) by the
following estimate. The omitted complementary dot product has mean
absolute value at most \(1/\sqrt{d-k}\) by uniform orientation. Use the
Lipschitz bound on \(J\), the square root modulus of arcsine and the
zero average of the omitted direction when its dot product is dropped.

For divided teacher derivatives the same negligible conclusion follows,
for example by interpolation. The spherical gradient difference is
uniformly \(O(k(d-k)^{-1/4})\) and has Lipschitz first derivative
\(O(k)\) by (U.6) using orthogonal extra directions. Taking geodesic
differences at step \((d-k)^{-1/8}\) bounds its derivative by
\(O(k(d-k)^{-1/8})\). Divide by a small coordinate by integrating the
spherical derivative difference from its zero on the corresponding
equator.

For the radial term use that \(v\arcsin v\) is Lipschitz in angle. The
complementary divided ambient derivative is \(O(k/\sqrt{d-k})\) by the
sign pairing in (U.8). Thus in the projected bookkeeping we use zero
complementary covariance in rates, retaining \(M\) in total mass. Moving
omitted small background components to orthogonal extra directions
changes the spherical field and divided rates by \(O(kK^{-A_0/2})\) by
the same reflection argument and (U.6).

These changes, the small omitted background mass in \(S\), the assigned
chord errors, the unassigned tail mass and the mass of permanently
excluded labels together cost at most \(K^{-D/3}\) in rates if \(A_0\)
is sufficiently large. On old poles use the actual assigned average as
in (U.14). In (U.15) for projected sources use the signs of the new
components only, lifting the source and test with orthogonal extra
coordinates. The proof by conditioning on signs is identical since
\(\sum u_i^2\le1\). For the retained individual rates of the
complementary length use (U.13) with no own nonlinear term. The radial
derivative difference for assigned chords uses Lipschitz continuity of
\(v\arcsin v\) in angle. Evaluating a rate on its pole costs at most
\(Ck e^{-J/2}\). In particular \(f_i^p=-2V(e_i)+O(K^{-D/4})\). Later
centred teachers have negligible value and angular effect on the
restricted labels, but are included in global field bounds.

\paragraph{Mass bounds and the inactive count}

Put \[
 Q=l^2/2+\sum_i[d_i^2+(g-1)(p_i-a_i)^2],\qquad
 W_0=\sum_i[b_i(l-d_i)^2+p_i(l-Z_i)^2]+Ml^2. \tag{U.19}
\] The partials of \(Q\) in \(b_i,p_i,M\) are \(2(d_i-l),2(Z_i-l),-2l\).
In the estimate \(Q'\le-2W_0+2\sum v f_v^2\) sum over the pairs
\((v,f_v)=(b_i,f_i), (p_i,f_i^p), (M,f_o)\), counting the last once. By
(U.16) we have \(Q=O(k)\) and \(|l|=O(1)\) initially. First stop at
\(Q\le C_{\rm en} k\) with twice an initial upper bound. Then
\(S=A+O(\sqrt k)\), \(\sum X_i^2\le Ck\) and \[
 l'/4=-Sl+\sum (b_i d_i+p_i Z_i)-\sum v f_v . \tag{U.20}
\] The forcing is \(O(k)\) already by the pointwise tests, so damping
and the total jumps give \(|l|\le C\). Both rates are negative for large
\(X_i\), proving \(X_i\le C\) even allowing the total injections. Now
\(\int\sum v f_v^2\le CkH^{-20}\) by the separate bounds, counting \(M\)
once with \(M\le Ck\). A jump of mass variation \(j\) costs
\(C\sqrt k\,j+Cj^2\) in \(Q\). This improves the stop and gives
\(\int W_0\le Ck\).

For any fixed \(h>0\), on \(l\le-h\), \(W_0/k\) has a uniform positive
lower bound. Otherwise take a sequence tending to zero, extracting a
limit of \(l\) and a weak limit of the empirical laws of
\((a_i,b_i,p_i)\) on their compact box. The complementary term forces
\(M/k\to0\), hence \(\mathbb E(X_i-a_i)\to0\) in empirical mean by mass
balance. The limiting nonnegative teacher integrand vanishes on the
support. With only background present \(X_i=a_i+l\), with only pole
present \(X_i=a_i+l/g\), and both positive would require \(b_i=l<0\).
Even at zero mass the deficit is at least one. Thus the mean deficit is
at least \(\min(1,h/g)\), a contradiction. Thus \(|\{l<-h\}|\le C_h\).

Off bounded bad time use \(l\ge-1/8\). Before activation the log speed
of \(b_i\) exceeds one on this set. Bounded rates elsewhere and the
deletion budget give \(b_i(u)\le Cb_i(v)e^{-(v-u)}\) for preactivation
\(u\le v\). Thus \(\int_{\rm preactivation} b_i\le C\) and positive
components activate within \(O(1+|\log b_i(0)|)\) if time permits. Below
\(.25\) on active waiting excursions subtract at most another \(.1\) in
the half rate. Both component rates have a positive margin when
\(X_i\le .25\). Thus bounded bad time and log jumps give both active
floors \(X_i\ge c\) on active lines and \(b_i\ge c\) while actively
waiting. For \(0<p_i\le .1\),
\((\log(p_i/b_i))'=2\delta(a_i-p_i)+2(f_i^p-f_i)\ge c\) and jumps help.
Integrate backwards using the waiting floor at the terminal point and
the upper bound earlier. On learned excursions below \(.1\) the initial
ratio is bounded below, giving the pole floor \(p_i\ge c\) from \(X_i\).
In particular \(\int_{\rm waiting}p_i\le C\) and \(b_i\ge c\) on active
waiting intervals. Initial old poles use \(p_i=X_i\) directly.

For learned lines with positive background set \(w_i=b_i p_i^{-1/g}\).
Subtract (U.14) to get \((\log w_i)'=2\theta(l-b_i)+2(f_i-f_i^p/g)\). On
any learned interval \([v,t]\) put
\(\mathfrak r(u)=(M(u)/M(v))^\theta\). Then \[
 b_i(t)\asymp{\mathfrak r(t)\over 1/b_i(v)+\int_v^t \mathfrak r},\qquad
 \int_v^t b_i\le C\log(1+C b_i(v)\int_v^t \mathfrak r).
 \tag{U.21}
\]

Indeed take \(F_i(v)=1\) and
\(d\log F_i=2(\theta l+f_i-f_i^p/g)\,dt+d_{\rm jump}\log w_i\). Equation
(U.14) gives \(F_i\asymp \mathfrak r\) since the separate error
integrals are small and pole log jumps cost at most injections divided
by the floor. The ratio \(F_i/w_i\) is continuous at jumps and satisfies
\[
 F_i(t)/w_i(t)=1/w_i(v)+2\theta\int_v^t F_i p_i^{1/g}. \tag{U.22}
\] Use \(p_i^{1/g}\asymp1\) and integrate the resulting upper bound to
obtain (U.21).

For \(n_{\rm in}\) the number of inactive lines we claim \[
 n_{\rm in}(t)\le C_U H L(t). \tag{U.23}
\]

Work backwards while \(M(u)\le K_{\rm rev} M(t)\) on \([v,t]\),
\(K_{\rm rev}\) a large fixed constant. For a positive background on a
line learned by \(t\), start (U.21) at \(v\) or the hit, whichever is
later, calling this point \(v_i^\circ\). Divide (U.22) by the terminal
multiplier, comparing each earlier multiplier directly with that one.
This gives
\(b_i(v_i^\circ)/b_i(t)\le C K_{\rm rev}^\theta[1+(t-v)b_i(v_i^\circ)]\).
If \(C K_{\rm rev}^\theta(t-v)b_i(t)\le1/2\), the reciprocal formula,
multiplied out, gives \(b_i(v_i^\circ)\le C K_{\rm rev}^\theta b_i(t)\)
by absorption. Otherwise the ratio is at most
\(C K_{\rm rev}^\theta(1+t)\) by the same formula and the upper bound on
\(b_i(v_i^\circ)\). At intervening hits \(b_i(v)\le C b_i(v_i^\circ)\)
by the hit floor. Active waiting lines at \(t\) have ratio \(\le C\).
Consequently summing over active positive backgrounds at \(t\), \[
 \sum \log (b_i(v)/b_i(t))
 \le Ck+\theta k\log K_{\rm rev}+C_{\rm rev}(t-v)L(t)H .                            \tag{U.24}
\] Indeed the second case has at most \(C K_{\rm rev}^\theta(t-v)L(t)\)
indices by summing \(b_i(t)\), and each costs at most an additional
\(\log(1+t)\). The constant in \(Ck\) is independent of \(K_{\rm rev}\).
Here \(\log(1+t)\le C_U H\). On initial old lines replace the log ratio
by \[
 \int_v^t2(d_i-l)=-2\theta\int_v^t l+g^{-1}\log(p_i(v)/p_i(t))+O(1)
 \le\theta\log(M(v)/M(t))+C
\] by (U.14). Thus these lines use only their own share of the first two
terms in (U.24). Zero inactive lines have the same negative integrated
bound as positive inactive ones.

For inactive lines at \(t\), \(\int_v^t(d_i-l)\le-c(t-v)+C\) by the bad
time estimate. For positive active backgrounds use (U.14) and (U.24). In
fact their integrals of \(2(d_i-l)\) equal \(\log(b_i(v)/b_i(t))\) up to
twice the integrated errors and the log jumps. Summing and using
\(2\sum(d_i-l)=-2M-(2k+1)l\), put
\(R_M=2\int_v^t(f_o)+\sum\Delta\log M\). Then \[
 (k+1/2)\log(M(v)/M(t))
 =2\int_v^t M+\sum_i\int_v^t2(d_i-l)-(k+1/2)R_M . \tag{U.25}
\] Consequently \[
 (k+1/2)\log(M(v)/M(t))
 \le Ck+\theta k\log K_{\rm rev}+(C_{\rm rev} H L(t)-c n_{\rm in}(t))(t-v).                  \tag{U.26}
\] Here \(C_{\rm rev}\) may depend on \(K_{\rm rev}\). We used
\(2\int M\le 2K_{\rm rev} M(t)(t-v)\), and errors in the log of \(M\)
cost \(O(k)\). Choose \(K_{\rm rev}\) so
\((1-\theta)\log K_{\rm rev}>C+3\).

Failure of (U.23) makes the time term nonpositive. This precludes
backward contact even at a reverse jump of log size \(o(1)\). Then
\(M(0)\le K_{\rm rev} M(t)\), impossible since failure implies
\(L(t)\ll N\) and \(n_{\rm in}\le N\).

For horizon \(T_{\max}=K^{40}\) use the same identity and the old pole
formula above. Below \(k/(1+T_{\max})\) start at its last downward
crossing \(v\), which exists by (U.16). Then
\(M(v)\ge e^{-o(1)}k/(1+T_{\max})\) and \(\int_v^t M\le k\). From hit in
(U.21), using \(M\le Ck\) throughout, every positive active background
at \(t\) satisfies \(b_i(t)\ge c(M(t)/(Ck))^\theta/(1+T_{\max})\), also
true while waiting by the floor. Each active log ratio is thus at most
\(C+\log(1+T_{\max})+\theta\log(Ck/M(t))\). Use (U.25) with these bounds
and the inactive estimate. Since \(\log(1+T_{\max})=O(H)\) this gives
\((1-\theta)\log(k/M(t))\le CH\). Hence \(M\ge K^{-C}\). In particular
all positive active \(b_i\) are polynomially bounded below, and (U.21)
gives \(\int_{\rm learned} b_i\le CH\). For any set learned by \(v\),
\(\int_v^{T_{\max}}\max_{\rm set} b_i\le CH\) on available time, since
the same upper formula in (U.21) with initial value \(C\) bounds all of
them at once.

\paragraph{Integrated deviations and dates}

For any subinterval \([v,t]\) let \(I_v\) be the set already active at
\(v\). We prove, with the first three integrals over that interval, \[
 \int |l|+\int\max_{i\in I_v}(d_i)_-
 +\int\max_i(p_i-a_i)_+\le CH,\qquad
 \int_{\rm learned}|a_i-p_i|\le CH.                             \tag{U.27}
\]

Adding (U.14) gives the signed equation \[
 d_i'/2=X_i l-(b_i+gp_i)d_i+\delta p_i b_i+b_i f_i+p_i f_i^p . \tag{U.28}
\] On active lines write \(h_i=1\) before hit, \(g\) thereafter. Then \[
 d_i'=2X_i(l-h_i d_i)+\mathfrak e_i,\qquad \sum_i\int |\mathfrak e_i|\le CkH.          \tag{U.29}
\] Apart from the rate errors with their masses, \(\mathfrak e_i/2\)
equals \(\delta p_i(a_i-p_i)\) before hit and \(\delta b_i(d_i+p_i)\)
afterwards, since \(gX_i-(b_i+gp_i)=\delta b_i\). Its modulus after hit
is at most \(Cb_i\). This proves (U.29) by the preceding integral
bounds. Inactive \(b_i\) have total variation \(O(k)\) in sum by their
preactivation integrals. First, \(\int M|l|\le CkH\). Differentiate
\(\sum_{\rm active}(d_i)_++l_+/2\). When \(l\le0\) the derivative is
bounded above by the absolute errors. When \(l>0\) rewrite it as
\(\sum_{\rm active}(d_i)_-+\sum_{\rm inactive}(a_i-b_i)-M\). The
negative parts have nonpositive main derivative, giving the additional
\(-2Ml\) up to the errors of (U.14) for \(M\) and inactive variation.
Activation adds no positive part and ordinary jumps cost bounded total
variation. More explicitly, writing \(Y_+\) for the differentiated
quantity, \[
 Y_+'\le\sum_{\rm active}|\mathfrak e_i|+\sum_{\rm inactive}|b_i'|
             +2M|f_o|-2M l_+ . \tag{U.30}
\] This holds almost everywhere, including level sets. Hence
\(\int M l_+\le CkH\). Integrating the signed \(M\) equation gives
\(|\int Ml|\le Ck\), and so \(\int M|l|+\operatorname{Var}M\le CkH\).

Until the number of active lines reaches \(c_{\rm act} k\) for small
fixed \(c_{\rm act}\), \(M\ge ck\) by the mass bound, \(S=A+O(1)\) and
the inactive upper bound. On the remaining interval we show \[
 \int |l-\lambda_{\rm bal}|\le CH,\qquad
 \lambda_{\rm bal}={\sum_{\rm inactive}(a_i-b_i)-M\over
                       1/2+\sum_{\rm active}1/h_i}.               \tag{U.31}
\] Here \(|\lambda_{\rm bal}|\le C\) and its total variation is \(O(H)\)
by the numerator variation \(O(kH)\) and denominator variation \(O(k)\),
counting tied changes separately. Put \(x_0=(l-\lambda_{\rm bal})/2\)
and \(x_i=d_i-\lambda_{\rm bal}/h_i\) on active leaves and zero
elsewhere. The deviations sum to zero. On each open interval between
changes, \[
 x_i'=4X_i x_0-2X_i h_i x_i+\mathfrak e_i-(\lambda_{\rm bal}/h_i)',\qquad x_0'=-\sum_i x_i'. \tag{U.32}
\] The homogeneous equations transport signed mass on a star, from the
centre to leaf \(i\) at rate \(4X_i\) and back at rate \(2X_i h_i\). The
forcing has zero sum and total variation in sum norm \(O(kH)\) by
(U.29), counting \(O(k\operatorname{Var}\lambda_{\rm bal}+k)\) for
centring. Insert each new leaf with zero homogeneous mass, charging its
initial deviation and the compensating central change together, and
include all jumps. The homogeneous transport is positive and preserves
sums, by the scalar integrating factor equations. On any unit interval
its transition matrix on existing starting states contracts zero-sum
vectors in sum norm by a fixed factor \(<1\). Indeed from a unit
starting mass the centre mass \(x_0\) satisfies
\(x_0'\ge c(1-x_0)-Ckx_0\), hence \(x_0\ge c'/k\) on the second half.
Each of the at least \(c_{\rm act} k\) original leaves then receives and
retains \(\ge c''/k\) at the endpoint. Subtract this common
subprobability from every column to obtain the contraction. It applies
also with new zero leaves added in the interval. For the inhomogeneous
evolution the norms at successive units satisfy
\(r_{j+1}\le(1-c)r_j+\nu_j\) where \(\nu_j\) is the forcing variation on
that unit. On partial units use norm at most one. Summing from initial
norm \(O(k)\) gives \(\int\|x\|_1\le CkH\). For the centre alone its
absolute deviation has damping at least \(ck\), input at most \(C\)
times the leaf sum norm plus the charged forcing, giving (U.31) upon
integration.

Let \(N_{\rm in}=\sum_{\rm inactive} a_i\), a decreasing step function.
On \(M\ge N_{\rm in}\), \(\lambda_{\rm bal}\le0\), and on
\(M<N_{\rm in}\),
\((\lambda_{\rm bal})_-\le C\sum_{\rm inactive}b_i/k\). Before the first
\(c_{\rm act}k\) activations use the bound for \(M|l|\) with
\(M\ge ck\). Thus \(\int_{M\ge N_{\rm in}} l_+\le CH\). On
\(M<N_{\rm in}\), the integral of \(l_-\) is at most \(CH\) by (U.31)
and the inactive integrals, including the early part handled with
\(M\ge ck\). On this latter set the signed integral of \(l\) is bounded
above by \(CH\) using (U.14) and
\(\log\min(M,\max(N_{\rm in},K^{-C'}))\) with the floor below
\(\inf M\). Indeed its variation from the moving threshold at jumps
costs at most the total log decrease of the floored threshold, \(O(H)\),
and \(M\) jumps have negligible log cost. Equality intervals have zero
derivative. This gives \(\int l_+\le CH\), and the signed log \(M\)
equation gives \(\int |l|\le CH\). Here off jumps the truncated log
derivative equals \(\mathbf1_{M<N_{\rm in}}(\log M)'\) almost
everywhere, and both endpoints have modulus \(O(H)\).

In absolute normalized time, before activation on an arriving line, \[
 \log b_i(t)=\log N+2a_i(s_j-t_i)+2a_i(t-s_j)+O(H)
             =2a_i(t-t_i)+O(H). \tag{U.33}
\] This follows from (U.14), (U.16), \(p_i=0\), the preactivation
integral and the bound on \(\int|l|\). Thus activation lies within
\(CH\) of the date if time permits, and an inactive line has
\(t\le t_i+CH\).

\paragraph{Individual rates}

Assume for now the tested floor \(L\ge H^{98}\). On principal survivors
log subtraction using (U.14), (U.16) and the separate tests gives \[
 \frac{r u_i^2}{r(0)}=(1+O(H^{-10}))\frac{b_i q_i^2}{N},\qquad
 \frac{r |u_o|^2}{r(0)}=(1+O(H^{-10}))\frac M N .
\] Thus \(r/r(0)\asymp L/N\) between cuts too, by bounded log speeds and
(U.17). The initial law contributes \(O(N)\) times Gaussian measure. For
arriving indices \(i,j\) the mixed moment \(\int u_i^2u_j^2d\nu\) is
bounded by \(Cb_i b_j/L\) using \(\mathbb E q_i^2q_j^2\le3\). Indeed
\(U_i\le CH^5 b_i/L\) by the score restriction. The largest arriving
square on a surviving background row is \(O(H^5/L)\) so the reflection
remainder in (U.15) is \(O(k e^{-cH^{93}})\). This gives the divided
derivative \(Cb_i\max b_j/L+O(K^{-D/4})\), and the common term is
bounded by \(CH^{10}\sum b_i^2/L^2+O(K^{-D/4})\). The coordinate term
costs \(CH^5 b_i/L\), or \(Cb_i/L\) in average.

Split at the hit and use (U.18) and (U.21) to get
\(\int b_i/L\le H^{-25}+CH/H^{98}\le2H^{-25}\) for each arriving line.
In a dyadic range \(W\le L\le2W\) fix the learned set at \textbf{first
entry}. Its contribution to \(\int\sum b_i^2/L^2\) is at most \(CH/W\)
by (U.21). All other axes number \(O(HW)\) by (U.23) and the waiting
floor. Their contribution is \(O(HW H^{-25}/W)\). Sum over \(O(H)\)
ranges to get \(O(H^{-23})\), even with arbitrarily many returns. Common
and own errors therefore cost \(O(H^{-13})\) and \(O(H^{-20})\) in
integral, with pointwise bound \(O(H^{-88})\). These bounds strictly
improve the pointwise and integral rate tests. In detail, (U.15) and
\(u\cdot\nabla V\ge4V\) give \[
 0\le V_i/u_i\le C b_i b_{\rm peak}/L+K^{-D/4},\qquad
 |V|+|u\cdot\nabla V|\le C\sum_{\rm all} U_i b_i/L+K^{-D/4}.       \tag{U.34}
\] Here \(b_{\rm peak}=\max b_i\). On retained rows
\(\sum_{i\ {\rm arriving}}U_i^2\le CH^{10}\sum_i b_i^2/L^2\). The old
and later teacher terms cost \(O(K^{-D/4})\) by the projection bounds.
This gives the bound on the common term in (U.13). In particular \[
              \int\sum_i b_i^2/L^2=O(H^{-23}).            \tag{U.35}
\]

For the negative deviation estimate fix the set already active at an
interval start. The maximum over that set of \(b_i/L\) need not
integrate to a small quantity by separate bounds alone. While any of
those lines still waits, use the \textbf{last} one to hit (or a
survivor), with \(b_i\ge c\), to bound \(\int 1/L\le C H^{-25}\) up to
that time. Thereafter use (U.21) for the entire set. For this fixed set
the individual estimates and (U.35) therefore control the integral of
the maximum error, including the own terms. In (U.28) discard the
nonnegative source to bound the negative part by an exponential
convolution with \(C(|l|+\max_{\rm set}|f|)\) and deletions, since
\(2(b_i+gp_i)\ge c\). Take the maximum under this common majorant. For
\((p_i-a_i)_+\) the damping on its positive set is at least \(2g\) and
\(-b_i-2V(e_i)\le0\), leaving \(Cl_+\), negligible errors and
injections. The initial maxima cost \(O(1)\). Finally integrate
\(|a_i-p_i|\le b_i+(d_i)_-+(p_i-a_i)_+\) from each hit. This proves
(U.27). The restriction to \(I_v\) matters since each new activation can
bring an order-one negative deviation.

We also need forward bounds from a time \(v\) with \(L(v)\le W\). On
every available suffix the same proof gives

\[
 \int_v^u l\le C+ C H W(u-v)/k.                                  \tag{U.36}
\]

Use the mass identity. On each already active line integrate
\(d_i=l-(\log b_i)'/2+f_i\) until hit and
\(d_i=l/g+\theta b_i-(\log p_i)'/(2g)+f_i^p/g\) after hit. The endpoint
log costs on the respective intervals are bounded by the floors.
Inactive-at-start lines cost at most \(C H W(u-v)\) in the mass balance.
With \(I_v\) the initially active set and
\(D_I=1/2+\sum_{i\in I_v}1/h_i\), this gives on every later subinterval
\([z,u]\) with the original set \[
 \int_z^u D_I l\le Ck+CHW(u-z)-\int_z^u M, \tag{U.37}
\] dropping \(-\theta\int\sum_{i\in I_v,\ \sigma_i\le t} b_i\). If
\(HW\) is sufficiently small compared with \(k\), \(1/D_I\) is
nondecreasing and \(O(1/k)\). Multiply the full interval estimate by
\(1/D_I(v)\) and integrate the suffix estimates against \(d(1/D_I)\).
This gives (U.36), also on later subintervals. Otherwise use bounded
\(l\). By (U.21), moments of lines already learned at \(v\) then stay
\(\le C b_i(v)\) for duration \(k/(HW)\). Other lines number \(\le CHW\)
and \(M\) grows by at most a constant factor. In particular \[
 L(u)\le C H W\quad(0\le u-v\le k/(H W)).
 \tag{U.38}
\]

In fact \(L\le CHW\) at all later times. For \(HW\ll k\) keep the
negative integral in (U.37) on excursions above \(M=C_{\rm high}HW\)
with a sufficiently large constant. The same suffix argument gives
\(\int l\le C\) on each such excursion, bounding \(M\) by \(CHW\). After
the first \(k/(HW)\) units apply (U.21) over the last interval of that
length to lines learned by \(v\). All suffix integrals of \(l\) are
bounded above, so the denominator gives \(b_i\le CHW/k\). Sum and use
the count of other lines. For \(HW\) comparable to or larger than \(k\)
use \(S\le Ck\).

For retained old projections at restart, (U.13) on an old coordinate has
angular coefficient bounded in modulus by \(C|p_i-a_i|+O(K^{-D/4})\)
since the projected background has no such coordinate. Its difference
from the complementary coefficient has integral in absolute value
\(\le C_U H\) by the pole equation, the floor, and \(\int |l|\le C_U H\)
(use the exponentially damped equation for \(p_i-a_i\)). The ratio to
complementary length thus grows by at most \(K^{C_U}\). On an initial
old assignment this argument bounds the ratios of all other old
coordinates and the complement to the dominant one as well.

For each arriving component of an old assignment, the linear log growth
relative to its pole is at most \(\tfrac12\log(b_i(t)/b_i(0))+C_UH\) by
the log equations above. Its own nonlinear cost is \(O(K^{40-A_0})\)
under the chord test. Indeed the incoming coefficient is \(-d_i\) up to
the nonlinear term and the divided background derivative, whose integral
is small by (U.34). Subtract the old coefficient and use (U.14) and the
integral of \(|l|\). The initial bound \(2v_i|q_i|K^{-A_0}\) times that
growth factor is at most \(K^{C_U+51-A_0}\) by (U.16). Even summing over
\(k\) indices improves the geometry tests.

\paragraph{Lifting directions and bounding the wait}

For every principal or bad row, even after deletion or assignment, set
\(h_0=|u_o(0)|\) and \[
\begin{gathered}
 Z(0)=\sqrt{M(0)},\\
 u_i=\sqrt{b_i} y_i/Z,\quad |u_o|=\sqrt M y_o/Z,\\
 Z^2=M y_o^2+\sum_{\rm arriving} b_i y_i^2+|Zu_{\rm old}|^2+|Zu_{\rm later}|^2.
\end{gathered}\tag{U.39}
\] Keep \(Z\) continuous at cuts, rescaling the \(y\) variables by the
square root of the incoming to outgoing moment ratio. Choose
\(Z'/Z=l+\sum U_j B_j^{\rm true}\) with the true negative divided
ambient derivatives in (U.13), including omitted coordinates. Subtract
the half log moment rates and use the radial cancellation in (U.13).
This gives \[
 (\log|y_i|)'=(a_i-p_i)G(u_i)+\epsilon_i,\qquad
 (\log y_o)'=\epsilon_o,\qquad
 (\log(|z|/Z))'=\mathcal C(u)+O(K^{-D/4}).                                \tag{U.40}
\] Here \(\epsilon_i=-V_i/u_i-f_i+O(K^{-D/4})\), with no own derivative
on the complement. Each error has absolute integral \(O(H^{-10})\) by
(U.34), (U.35) and the separate tests, including log rescalings. At zero
use the multiplicative solution. The initial values follow from (U.11)
and (U.16). Together with the denominator bound proved next they give \[
 |y_i(0)|=(1+O(K^{-A_0/3}))h_0|q_i|,\quad y_o=(1+O(H^{-10}))h_0,\qquad
 Z\ge K^{-C_U}. \tag{U.41}
\] For the last inequality use \(M\) if \(h_0\ge1/2\). Otherwise
\(|Zu_{\rm old}|\) starts bounded below and changes by polynomial
factors since the old angular coefficients and \(l\) have absolute
integrals \(O(H)\). Later terms are negligible relative to \(Z\).
Enlarge \(C_U\) here so that \(Z^{-2}\le K^{C_U}\) before choosing
\(C_{\rm pre}\) and \(C'\).

Before \(b_i\) reaches \(K^{-C_{\rm pre}}\), testing
\(|y_i|\le2|y_i(0)|\) in (U.40) costs \(O(K^{40+C_U+100-C_{\rm pre}})\)
in nonlinear log increase. Choose \(C_{\rm pre}\) so this is \(o(1)\).
The remaining inactive interval has length \(O(C_{\rm pre}H+1)\) by the
excursion estimate, even on a prefix. Thus preactivation moduli are
polynomially bounded independently of \(F_0\). Learned changes are
polynomial by (U.27), and losses at all times use the positive pole
excess. Hence an arriving coordinate reaching \(e^J\) in modulus is
active and keeps \(Z^2\ge K^{-C_U}e^{2J}\). The coordinate reaching the
threshold stays active with \(b_i\ge K^{-C_U}\) and loses at most a
polynomial factor in modulus by (U.27). Let \(v\) be the first time a
modulus reaches or exceeds \(e^J\). For a competitor \(h\) with
\(|y_h(v)|<e^{J/2}\) test \(|y_h(t)|\le2|y_h(v)|\) for \(t\ge v\). Then
\(U_h(t)\le K^{C_U}e^{-J}\), making its nonlinear log increase
negligible over \(K^{40}\) units. Equation (U.40), including rescalings,
improves the test for nonzero moduli. Zero moduli stay zero.

At each grid time assign an unassigned tail in the principal or bad
class on an active line \(i\) if \[
 |y_i|\ge e^J,\qquad |y_i|\ge e^J\max(1,\max_{j\ne i}|y_j|).
 \tag{U.42}
\] Use only arriving indices in the maximum. Test all assignments on
incoming values, then rescale the lift at the cut. Such an assignment
stays within chord \(e^{-.8J}\). Indeed the dominant coordinate loses at
most a polynomial factor, and every initially smaller ratio stays below
\(e^{-.9J}\) by a first-contact argument. While below this level its
teacher square is at most \(K^C e^{-1.8J}\) by the active floor, so its
lifted modulus grows by at most \(1+o(1)\) by (U.40). The complement
satisfies (U.41). This proves the chord improvement. These inequalities
remain valid for assignments on learned lines.

Extra old components cost at most \(K^{C_U}e^{-J}\) in chord. Later
ratios are negligible. Take \(D\) more than a hundred times the
polynomial loss exponents. The comparison uses only
\(K^{U+C_U}e^{-1.8J}=o(1)\).

\textbf{Deadline.} Fix a small \(\xi>0\). Define \[
 \mathcal T_i(v)=\int_{\text{active waiting up to }v}
                       (a_i-p_i)b_i/L . \tag{U.43}
\] For each integer \(H^5\le j\le k\) and any line still waiting up to
\(t\ge v\), we have \[
 \mathcal T_i(v)>(1+\xi)3/(2j)
 \quad\Longrightarrow\quad
 4\beta a_i(t-v)\le j+O_\xi(H^4).                                 \tag{U.44}
\]

Use incoming values at a hit. For the proof take principal rows in the
bin \(\chi_i\in[j,j+1]\) with other scores \(\le10H\) and
\(Z_{\rm raw}=M+\sum_{h\ne i}b_hq_h^2=(1\pm\epsilon)L\) throughout the
available prefix, for small fixed \(\epsilon\). This bin lies inside the
mark ball since its squared norm is \(O(kH)\). For small signed
\(\tau\), \[
 \log\mathbb E\exp\{\tau\sum_{h\ne i} b_h(q_h^2-1)\}
 \le C\tau^2\sum_{h\ne i} b_h^2\le C'\tau^2 L \tag{U.45}
\] by expanding \(-\tau b_h-\tfrac12\log(1-2\tau b_h)\). Thus the
failure probability at half tolerance is \(\le2e^{-c_\epsilon L}\),
since the omitted mean is bounded. Use both sides of \(O(K^{U+7})\) grid
points and interpolate positive sums by \(e^{O(\Delta)}\). Conditional
on the bin the other score restrictions fail with probability at most
\(Ck e^{-10H}\). The times and weights are deterministic. Integrating
the score density \(e^{-\chi_i}/\sqrt{\pi \chi_i}\) and using the
relative mass law gives initial mass at least \(e^{-j-O(H)}\), without
any survival restriction. On these rows \(h_0=1+O(K^{-A_0})\) and the
extra old lift is \(O(K^{C_U-A_0})\).

The transverse lift sum \(Z_{-i}^2=Z^2-b_i y_i^2\) is
\((1\pm 2\epsilon)L\). In fact as long as it exceeds \(L/2\), the
integrated nonlinear log changes on each transverse coordinate are
\(O(H\int b_h/L)=o(1)\) by testing twice the initial modulus and using
(U.18), (U.21), (U.23). This closes the lower test. For the designated
coordinate put \(U_i=u_i^2\). Directly from (U.40), \[
 (3/y_i^2)'=-(a_i-p_i){b_i\over Z^2}{6G(u_i)\over U_i}
                          -2\epsilon_i(3/y_i^2).                 \tag{U.46}
\] The formula follows by differentiating \(3/y_i^2\) and using
\(U_i=b_i y_i^2/Z^2\). The linear integrating factor including jumps
differs from one by \(O(H^{-10})\). By (U.5), \(6G/U_i\ge1\) and equals
\(1+O(U_i)\). Start at activation if already at or above the small fixed
square \(\rho\). Otherwise up to the first subsequent crossing,
\(Z^2\le (1+2\epsilon)L/(1-\rho)\), so after removing the linear term
the decrement is at least \((1-o(1))(1-\rho)/(1+2\epsilon)\) times the
clock increment. Choose this coefficient above \(1/(1+\xi)\). During
inactivity the adjusted reciprocal can only decrease from its initial
value at most \((1+o(1))3/(2j)\). Thus crossing is forced by \(v\).

At that crossing let \(W=L\). Then \(y_i^2\ge c_\rho W\) and
subsequently \(Z_{-i}^2\le C H^4 W\) for the next \(C_\rho H^4\) units
if \(W\ge k/H^4\), by the global bound. If \(W<k/H^4\) use instead
\(C H W\) for the next \(C_\rho H^2\) units by (U.38). Until \(y_i^2\)
exceeds a sufficiently large constant times the respective upper bound,
(U.46) has decrement at least a constant divided by that upper bound by
the active floor. Thus it exceeds this level in \(O_\rho(H^4)\) or
\(O_\rho(H)\) respectively, with constants chosen to leave another
\(C J\) units in the same interval. It then has \(U_i\ge1/2\) and grows
in modulus at a fixed positive log speed up to the integrable error, so
(U.42) holds at a grid time in this extra duration. The small transverse
moduli prevent earlier assignment to another line. These labels were
tails from the start. The transverse estimates also apply when the
designated coordinate dominates, since the total denominator only
increases with its contribution.

At assignment each row in the bin has gained a factor at least
\(e^{-C(J+H)}\) in mass relative to its start. At the preceding eligible
grid point the assignment test must have failed, and transverse moduli
are \(O(\sqrt H)\). For a recent activation use the polynomial
preactivation bound instead. Bounded speeds and log jumps therefore give
\(\log|y_i|\le C(J+H)\) up to assignment, so \(\int U_i\le C(J+H)\) by
(U.40) and \(G(u_i)\ge U_i/6\). By (U.15),
\(u\cdot\nabla V-2V\ge2V\ge0\). Hence \(\mathcal C(u)\ge-C\sum_i U_i^2\)
by (U.5) and (U.13). The transverse fourth powers integrate to
\(O(H^2 H^{-23})\) by (U.35). Use continuity and (U.41) for the lower
bound on \(Z/Z(0)\) and integrate (U.40), including the negligible old
and later fourth powers. After assignment the mass gains \(4\beta a_i\)
per unit in logarithm up to integrated \(O(1)\) on active waiting
intervals. Subtract the \(b_i\) log equation from the rate of this
individual assigned row. The difference of log mass rates is
\(2(d_i-Z_i)-4V(e_i)-2f_i+O(K^{-D/4})=4\beta(a_i-p_i)-4V(e_i)-2f_i+O(K^{-D/4})\)
by chord accuracy. Use the active waiting floor, \(\int p_i\le C\)
before hit, (U.34) and (U.18). The endpoint log change of \(b_i\) is
bounded, the jumps cost \(o(1)\) and
\(\int V(e_i)\le C\int b_i/L+o(1)\). Thus the bin supplies at least
\(\exp(-j+4\beta a_i(t-v)-O_\xi(H^4+J+H))\) when the travel time is
available. Comparing with \(S_f\le Ck\) gives (U.44). If the time is
unavailable the delay alone suffices.

Taking \(j=\lceil H^{30}\rceil\) gives (U.18) strictly. The inactive
part costs \(O(H^{-98})\), the active part up to clock \(3/j\) costs
\(O(1/j)\), and the rest costs \(O(j/H^{98})\) by (U.44). Taking
\(j=\lceil\sqrt k\rceil\) forces every active waiting line to hit within
\(C\sqrt k\) after activation by \(L\le Ck\).

A further consequence used for exceptional projections is the following.
At any time with \(L\le W\), all lines \textbf{then active} hit within
\(o(W)\) if \(W\ge H^{98}\), in the sense that their remaining waiting
durations on the available interval have this bound. For \(W\ge k^{.6}\)
use the global \(\sqrt k\) bound. Otherwise use (U.38) with
\(j=\lceil\sqrt{H W}\rceil\) and the lower clock speed \(c/(HW)\), then
(U.44). The total duration \(O(\sqrt{HW}+H^4)\) fits inside \(k/(HW)\)
since \(H^{3/2}W^{3/2}=o(k)\).

\paragraph{Mass at first assignment or truncation}

For a tail, charge its mass at assignment or at the end of the available
prefix if still unassigned. Include proposed deletions at their incoming
mass. For the following estimates the level \(w\) depends on the entire
deterministic prefix, including all proposed tests at its end. Put
\(\mathcal I=\{i:\chi_i\ge s\}\),
\(N_q=\sum_{\mathcal I}\lfloor \chi_i\rfloor\). Choose small fixed
\(\epsilon>0\) and large \(R_0\). Declare a bad level \(v\) at an
integer \(v\ge\lceil s/2\rceil\) if somewhere \(L\ge R_0 v\) and \[
     |M+\sum b_i q_i^2-L|>\epsilon L . \tag{U.47}
\] Let \(w\) be the maximum of \(\lceil s/2\rceil,N_q\) and one plus the
largest bad level (ignore a missing level).

By direct integration of \(e^{-\chi_i}/\sqrt{\pi \chi_i}\) the
exponential moment at \(1-\zeta/4\) of the sum of counted integer scores
is at most \((1+C_\zeta e^{-\zeta s/4})^k\). Here \(\zeta>0\) is small
and fixed. For a bad level \(v\) use (U.45) at half tolerance and half
threshold and interpolate by bounded log rates. The two-sided grid bound
is \(K^{O_U(1)}e^{-c_\epsilon R_0 v}\). Choose \(R_0\) so
\(c_\epsilon R_0>3\). Using the union of \(N_q\ge w\) and a bad level at
\(w-1\), these give starting mass at most \(Ck e^{-(1-\zeta)w}\) above
the artificial floor. At that floor a principal tail must have a high
score, a failed full test or a failed teacher-only test. Full test
failure has probability at most \(2e^{-cH^{98}}\) per grid time by
(U.45). The teacher test has failure probability
\(K^{O_U(1)}e^{-c H^{40}}\) after scaling weights by their maximum, also
for the extra freeze family. For any proposed deletion the relative loss
in a moment is bounded by
\(C\mathbb E[q_i^2{\bf1}_{\rm fail}]\le C\sqrt{3\Pr(\rm fail)}\), with
an easier complement bound. Multiplying by the moment weights and
summing over the grid improves the deletion budgets, including the log
losses. The same initial mass bound holds at the artificial floor for
principal tails and for bad rows with a high score or a bad level. In
estimating the cuts at freeze we include all the deterministic teacher
tests specified below, only \(O(H)\) in number.

It suffices to bound the log mass gain by \((1-\kappa_A)w\) for some
fixed \(\kappa_A>0\) before choosing \(\zeta<\kappa_A/2\).

Put \(W_q=R_0 H^2 w\). The factor \(H^2\) allows an \(O(H)\) integral of
pole excess in the projection estimate below. Call the interval before
the first \(L\le W_q\) regular and the rest the final interval, allowing
either to be empty. Use both sides at jumps. On the regular part the raw
weighted sum is within \(\epsilon L\), and every score is \(\le 2w\)
since \(s\le2w\). For \(i\in\mathcal I\) we have the sharper
\(\chi_i\le w+1\) by the definition of \(N_q\). Define the cutoff as the
first \(\max_i|y_i|\ge e^J\). Before it, including its incoming
endpoint, \(Z\le K^C e^J\). A row still retained cannot reach cutoff,
since \(U_i\le Cs b_i/L\) and (U.40) give log modulus increase
\(O(sH^{-25}+H^{-10})\). After cutoff the comparison following (U.41)
bounds the direction square \(U_i\) of each arriving coordinate with
\(|y_i|<e^{J/2}\) at cutoff by \(K^{C_U}e^{-J}\). This includes every
then inactive arriving coordinate by the preactivation bound. The old
lift has \(|Zu_{\rm old}|\le K^{C_U}\), so its contribution to the
direction is also negligible.

\textbf{Before cutoff.} At every endpoint \(v\) up to cutoff or earlier
charge, we claim \[
 \left(\log\frac{|z(v)|^2}{|z(0)|^2}\right)_+=o(w). \tag{U.48}
\] Indeed \(2\log(Z(v)/Z(0))\le C(J+H)=o(w)\), including a possible
crossing jump. In (U.40) the positive part of \(\mathcal C(u)\) is
bounded by \[
 C\max_i(p_i-a_i)_++C\sum_{\rm all} U_i b_i/L+O(K^{-D/4}) \tag{U.49}
\] since \(2J_4(v)-vJ_4'(v)\le0\). The first term integrates to
\(O(H)\). On the regular part \(Z^2/h_0^2\ge(1-2\epsilon)L\). For this
lower bound divide the lift by \(h_0\), dropping a null set at zero and
keeping the extra squares nonnegative. Indeed on a lower excursion with
\(|y_i|\le |y_i(0)|\) the relative loss in modulus is
\(O(H^{-10}+H(w+1)/L_{\min})\) where \(L_{\min}\) is the running regular
minimum. Use (U.40), (U.27) for the pole excess, and
\(U_i\le C(w+1)/L_{\min}\) under the test \(Z^2/h_0^2\ge L/2\). This
improves that test for sufficiently large \(R_0\) and gives the stated
precision by the raw sum. For \(i\notin\mathcal I\), (U.40) and
\(\int b_i/L\le2H^{-25}\) then give \(|y_i|\le2h_0|q_i|\) by the cubic
estimate. Their part of the second term integrates to \(o(1)\) by
(U.35).

For each counted waiting coordinate use \(U_i\le CK^{C_U-2C'}\) until
the undivided modulus first reaches \(K^{-C'}\). Choose
\(2C'>40+C_U+2\). From first passage, or from the start if larger,
integrate (U.40) with \((a_i-p_i)G\ge .9 U_i/6\) up to hit, cutoff or
truncation. The endpoint log is at most \(J+o(1)\), so
\(\int U_i\le C(J+C'H+1)\) on this interval. This uses no lower bound on
\(h_0\). Learned terms use \(\int b_i/L\le2H^{-25}\). Since
\(|\mathcal I|\le w/(s-1)\) these costs are \(o(w)\). On the final
interval after \(L\le W_q\), the learned maximum costs \(CH/H^{98}\) and
the other \(O(HW_q)\) terms cost \(O(HW_q H^{-25})=o(w)\). Hence the
pre-cutoff log gain is \(o(w)\). At the bad artificial floor with no
counted score or bad level the whole interval is regular, all moduli
stay small, \(Z\) is polynomial independently of \(D\), and the gain
factor is at most \(K^{C_U}\). Initial mass \(K^{-A_0}\) pays this.

\textbf{After cutoff.} For the fixed set active at cutoff, (U.27) and
(U.13) bound the log gain on any subsequent interval by \[
 CH+4\int\sum_{i\ {\rm active\ at\ cutoff}}
                        (a_i-p_i)_+ J_4(u_i).                    \tag{U.50}
\] Here we integrated \(-4\mathcal H\), discarding \(-4V\) and
favourable quadratic terms. The fixed set remains active at every later
left endpoint. All other squares are negligible. On the final interval
\(w\gtrsim H^{96}\) by the tested floor. Start at the later of cutoff
and the first small crossing \(L\le W_q\), so \(L\le W'=CHW_q\) by the
bound after (U.38). For \(W'\ge k^{.6}\) use \(O(\sqrt k)=o(w)\) since
\(w\gtrsim k^{.6}/H^3\). Otherwise use \(O(\sqrt{H W'}+H^4)=o(w)\). In
both orders, after \(o(w)\) additional time all relevant lines have hit
if time is available. Pay bounded rates until then and subsequently use
\((a_i-p_i)_+\le b_i+(d_i)_-\), (U.21) for the learned maximum and
(U.27) in (U.50). Thus the final interval costs \(o(w)\).

It remains to charge the regular part after cutoff. Only \(\mathcal I\)
need be counted by the small-score bound at cutoff. Learned intervals
cost \(O(H)\) per counted index by (U.27). For an index still waiting at
cutoff discard the contribution if \(|y_i|<e^{J/2}\) there. Its
direction square \(U_i\) is at most \(e^{-.8J}\) thereafter, negligible
even summed over \(k\) indices and \(K^{40}\) time. For each remaining
waiting index let \(z_{\rm th}\) be the first time from the block start
when \(U_i\ge\rho_A\) or \(|y_i|\ge e^{J/2}\), with \(\rho_A\) a
sufficiently small fixed constant. This time is at or before cutoff,
hence on the regular part when the regular part after cutoff is
nonempty.

Such a first threshold on the regular part while waiting, at time
\(z_{\rm th}\), satisfies \[
                 \mathcal T_i(z_{\rm th})\ge(1-\xi)3/(2\chi_i).                       \tag{U.51}
\] Integrate (U.46) for \(3h_0^2/y_i^2\) to this threshold. Up to it
\(6G/U_i\le1+C\rho_A\) and \(Z^2/h_0^2\ge(1-2\epsilon)L\). The total
adjusted decrement is at most \[
 \frac{(1+o(1))(1+C\rho_A)}{1-2\epsilon}
 \left(\mathcal T_i(z_{\rm th})+\frac{C}{R_0H^2w}\right) . \tag{U.52}
\] Use the preactivation integral for the second summand. The initial
divided reciprocal is \((1+o(1))3/(2\chi_i)\) and the terminal value at
most \(C/(\rho_A R_0 H^2w)+3e^{-J}\) by the threshold, the divided lower
bound and bounded \(b_i\). Jumps are included in the factor. These
errors fit (U.51) for small \(\rho_A,\epsilon\) and then large \(R_0\)
since \(\chi_i\le w+1\). In particular the line is already active. Using
\(j=\lceil(1+4\xi)\chi_i\rceil\) in (U.44) (take \(\xi\) small) shows
the waiting duration from threshold costs at most
\((1+4\xi)\chi_i+O_\xi(H^4)\) at rate \(4\beta a_i\). Indeed on the
regular part \(R_0H^2w<L\le Ck\), hence \(\chi_i\ge s\), \(w=o(k)\) and
\((1-\xi)(1+4\xi)>1+\xi\) for \(0<\xi<1/2\).

We justify a strict saving on this rate even when several large
coordinates compete. Fix small \(\gamma_A>0\). While
\(U_i\le1-\gamma_A\), (U.5) saves the factor \((1-\gamma_A)^2\). From
first \(U_i\ge1-\gamma_A\) at or after cutoff until hit, assignment or
truncation, the integral of \(U_i\) is \(O(J+H)\). Here it suffices to
consider the still waiting line \(i\), active at cutoff, and other lines
active at cutoff. At first such cap all other moduli of lines active at
cutoff and still waiting, divided by \(|y_i|\) are
\(\le C\sqrt{\gamma_A}\) by the active waiting floors. While both wait
these ratios remain \(\le 2C\sqrt{\gamma_A}\). Indeed
\(U_j/U_i\le C'(y_j/y_i)^2\), so under this test (U.40) gives \[
 (\log|y_j/y_i|)'\le(4R b_0 C'C^2\gamma_A-.9/6)U_i+|\epsilon_i|+|\epsilon_j|. \tag{U.53}
\] Choose \(\gamma_A\) to make the coefficient strictly negative. The
integrated errors and jumps are \(o(1)\), closing the test even through
exits and returns to the cap. This also gives exponential decrease in
\(\int U_i\). If a competitor hits, its further modulus increase is at
most polynomial by (U.27). Competitors already learned at first cap have
at most polynomial initial ratio by the active moment lower bounds, then
the same upper estimate. Inactive at cutoff have negligible direction
square and polynomial modulus at cutoff, remaining within twice that
bound up to the small integrated errors by the cutoff argument. At the
first cap the comparison following (U.41) gives \(Z^2\ge K^{-C}e^{2J}\)
from the coordinate that reached cutoff. Since \(U_i\ge1-\gamma_A\) and
\(b_i\le C\), (U.39) gives \(|y_i|\ge K^{-C}e^J\). Consequently all
ratios, including \(1/|y_i|\), are at most \(K^C e^{-c\int U_i}\) from
first cap, using (U.40) also for \(i\) itself. As soon as the integral
exceeds a sufficiently large multiple of \(J+H\), (U.42) holds at the
next grid point if still waiting, with slack for the intervening bounded
speeds. This proves the assertion, including a possible final partial
grid step. It implies the claimed cost bound also for \(U_i^2\).

Thus the regular contribution in (U.50) is at most \[
 (1-\gamma_A)^2(1+4\xi)\sum_{\mathcal I}\chi_i+
                     O_\xi((H^4+J)|\mathcal I|+H). \tag{U.54}
\] Choose \(\gamma_A\) first and \(\xi\) so the coefficient is strictly
below one. The score sum is at most \(w+|\mathcal I|\) and \(H^4=o(s)\).
Combining all intervals leaves a fixed saving \(\kappa_A>0\). The charge
integral is at most \(Ck\sum_{w\ge s/2} e^{-\kappa_A w/2}\) plus the
negligible exceptional term, apart from the bad floor. The exceptional
term includes the permanently excluded mass. Bad rows at the artificial
floor without a counted score or bad level cost at most \(K^{C_U-A_0}\).
Thus the total charge is \(o(e^{-10J})\) for \(A_0\) sufficiently large.
All bounds apply also to a proposed last deletion, using its incoming
trajectory.

\paragraph{The floor and the time to freeze membership}

Return to absolute time. For a nonfinal block (U.23) gives
\(L\gtrsim H^{109}\) throughout, since later lines are inactive. Freeze
at the last arriving hit. For the last block reuse the symbol \(W_0\)
for the floor, putting \(W_0=H^{98}\). The following consequence of
(U.26) is useful. If \(L(t)\le C_0 W_0\) for any fixed \(C_0\), then \[
 M(v)\le C M(t),\qquad L(v)\le C(1+t-v)L(t)
 \quad\big(0\le t-v\le 6k/H^{100}\big) .                         \tag{U.55}
\] Only available times are used. Indeed in the backward contact
argument the positive time term is \(O_{C_0}((k/H^{100})H^{99})=o(k)\)
by \(k\ge H^{201}\). Choose \(K_{\rm rev}\) as after (U.26). This
excludes contact including reverse jumps. For an arriving line learned
at \(t\), divide (U.22) by the terminal multiplier, starting at \(v\) or
the hit, whichever is later. The bound just proved on \(M\) gives \[
 b_i(v)\le C(1+t-v)b_i(t),\qquad
 b_i(t)\ge c/(1+t-\sigma_i)\quad\text{if the hit }\sigma_i
 \text{ lies in this interval}.                               \tag{U.56}
\] Use bounded \(b_i\) and its hit floor if \(v\) precedes the hit.
Active waiting lines at \(t\) have a floor, and inactive ones satisfy
\(b_i(v)\le C b_i(t)\) by the preactivation estimate. Summation gives
(U.55).

Suppose \(L(t)\le C_0W_0\) while some arriving line still waits,
including the incoming last hit. No such line can have waited actively
for \(h=H^{101}\) units. Otherwise on \([t-h,t-h/2]\) its clock gains at
least \(c h/((1+h)L(t))\ge c_{C_0} H^{-98}\) by (U.55). Use (U.44) at
\(t-h/2\) with \(j'=\lceil H^{99}\rceil\) to contradict the remaining
\(h/2\). Consequently (U.33), also for a still inactive line, implies \[
                        t\le t_*+h+C_U H.                       \tag{U.57}
\] Discard summands of (U.2) with lag greater than \(2k/H^{100}\). Their
sum is at most \(H^{100}/2\), and \(h\le k/H^{100}\). For each remaining
line already learned, its age since hit is at most \(t_*-t_i+h+2C_U H\)
by (U.33), so (U.56) applies and its summand is \(\le C b_i(t)\). The
same bound holds on active waiting lines. Inactive lines contribute at
most \(C_U H L(t)/h\) by (U.23). Thus (U.2) would give
\(H^{100}/2\le C L(t)\), a contradiction. This proves \(L/W_0\to\infty\)
up to and including the last hit, also on the outgoing side by
negligible cuts.

In the final block let \(t_h\) be the last hit, counting all qualifying
assignments at a grid time together. Starting at \(t_h\), stop on the
first side on which \(B/\max b_i\ge H^{80}\), testing incoming limits as
well as provisional ordinary outgoing values. If stopping at a grid
time, include the freeze tests using the incoming moments in the same
union of deletions, after testing assignments on incoming values. If
stopping between grids, impose the freeze tests at that time. All tests
are deterministic continuum tests. Both the incoming and final outgoing
ratios at this stop are at least \((1-o(1))H^{80}\) by the relative jump
bounds. Allow at most \(k/H^{100}\) additional time. If not stopped
immediately, \(B(t_h)\le CH^{80}\), so \(M(t_h)/W_0\to\infty\). A first
floor failure during this wait would give \(M(t_h)\le C W_0\) by (U.55),
impossible. Before stopping, \(M\ge H^{98}-CH^{80}\ge1\). Write
\(D_t=k/H^{100}\), \(m(t)=M(t)^\theta\) locally and use \(u_i=t_*-t_i\)
just in this paragraph. If no stop occurs, at \(t=t_h+D_t\) put
\(I=\int_{t_h}^t M^\theta\ge D_t\). By (U.21) from \(t_h\),
\(\max b_i(t)\le Cm(t)/I\). From each hit, (U.21) gives \[
 b_i(t)\ge c m(t)/(I+C k^\theta(u_i+\sqrt k)).
\] Indeed \(t_h\le t_*+CH+C\sqrt k\), the hit floor controls the initial
denominator, and \(M\le Ck\). Divide the two estimates. Since
\(\theta<.13\) and \(k\ge H^{201}\), \(H^{100}k^{\theta-1}\le1\) and
\(H^{100}k^{\theta-1/2}\le H^{101}\). Thus the ratio for each line is at
least \(c/(h+u_i)\), now even for the old dates \textbf{within this
block} omitted from the earlier short-interval argument. (U.2) forces a
sum at least \(cH^{100}>H^{80}\).

Freeze means that after the last assignments and deletions we keep
membership fixed. In either kind of block, if freeze falls on the grid,
use incoming moments for all tests and make a single union of deletions.
At freeze \(t_f\) apply the teacher test in (U.17) and also apply it
with weights \(b_i^0/(1+z b_i^0)\) for
\(z=0,1,2,4,\ldots,2^{\lceil C_U'H\rceil}\), where \(b_i^0\) are the
incoming moments. For each vector require the raw sum to be at least
\(.8\) times its weight sum if the sum is at least \(H^{40}\) times the
maximum. These are simultaneous deletions. The polynomial lower bound
for \(M\) and the horizon determine \(C_U'\) as explained below.

At the start the moment and coordinate estimates, score cost and
Gaussian grid estimates initialize the construction. Only initial old
assignments start active. On each tested prefix, (U.19) to (U.35) and
the floor argument improve the mass floor and rate tests, (U.40) to
(U.46) improve chords and clocks, and the charge estimate improves the
tail test. All arguments used only available times, also when a clock
deadline is beyond the endpoint. At a grid time include all proposed
assignments at their incoming charge, and include background labels
failing proposed cuts at their incoming mass. They obey the same
trajectory estimates even while retained. Apply assignments before cuts,
testing (U.42) on the incoming values. The new pole errors are bounded
by the improved chords, and the jumps in the moments and the lift are
covered by the improved budgets. The field and coordinate bounds follow
on the outgoing side from (U.34) to (U.35) with the new moments. No
newly cut diffuse row requires immediate assignment since the background
coordinate comparison and (U.40) keep its lift small (use (U.17), (U.18)
and the cubic bound throughout retention). Between grids the estimates
extend by continuity, or by the uniform bounds on the closure of the
retained label set for suprema. Finiteness of the grid closes all tests
up to freeze. At any prefix the argument uses only deterministic times
of the continuum. In particular at a grid the provisional outgoing test
uses the ordinary deletions alone, so the extra tests cannot change the
decision that called for them. The estimates on both sides preserve the
floor. By (U.33) and (U.44) the last hit occurs by
\(T+w_j+CH+C\sqrt k\). Thus the stated wait and the extension below fit
inside \(K^{40}\) from \(s_j\).

\paragraph{From the last hit to a small reduced residual}

The following estimate holds on any additional wait after the last hit
and on the subsequent extension with membership fixed. \[
 \int \left(|l|+\max_{\rm learned} b_i+
  \max_{\rm learned}|d_i|+\max_{\rm learned}|p_i-a_i|
                 + |M-\tau|/k\right)\le C_U H .                 \tag{U.58}
\] On the wait this follows from (U.27), (U.21) for all learned lines,
and (U.28). Indeed the maximum own error integrates to \(O(H^6/H^{98})\)
by (U.21), and the common error to \(O(H^{-13})\) by (U.35). Use a
common exponential majorant in (U.28) with forcing
\(C(|l|+\max b_i+\max|f|)\) and include the small jumps. Finally
\(M-\tau=-l/2-\sum_{\rm learned}d_i\).

Extend for \(K^{24}\) units in a nonfinal block and \(k^{20}\) in the
last. Continue the old geometric tests and test assigned chords and
unassigned tail mass at \(e^{-J/3}\). On the extension alone test the
common maximum of all rate errors at \(H^{-5}\) both pointwise and in
integral, without the \(L\) floor or (U.18). The proofs of (U.19) to
(U.32) through the bound for \(\int|l|\) still apply on the combined
interval. They use small separate error integrals, giving
\(O(kH^{-10})\) in the energy estimate, and no \(L\) floor. In
particular (U.23) still gives \(L\gtrsim H^{109}\) in a nonfinal block.
The common error test and the same damping argument give (U.58) on the
extension.

Log subtraction as in the individual rate calculation still gives the
coordinate comparisons with relative error \(O(H^{-5})\). Set
\(\mathfrak r=(M/M(t_f))^\theta\), \(z=\int_{t_f}^t\mathfrak r\). By
(U.21) each arriving moment is comparable to \[
 \mathfrak r(t)\,\frac{b_i^0}{1+zb_i^0}.
\] The relative jump in each moment at freeze is negligible. The
polynomial floor and upper bound on \(M\) give \(z\le K^{C_U}\), covered
by the chosen grid. For the large ratio
\(B(t_f)/\max b_i^0\gtrsim H^{80}\), bound each numerator in the row
square using the maximum initial moment and the sum below using the
common denominator \(1+z\max b_i^0\) and the teacher test. This gives
\(U_i\le CH^5/H^{80}\). Otherwise the block is nonfinal. Whenever
\(B\le H^{90}\) use \(M\gtrsim H^{109}\) for the denominator. Whenever
\(B>H^{90}\) the current ratio is \(\gtrsim H^{90}\) by bounded moments,
so the matching dyadic weights also have ratio \(\gtrsim H^{90}\) by
comparability, including \(z\in[0,1]\) since \(b_i^0\le C\). Their lower
test gives a raw teacher sum \(\gtrsim B\) at the current weights. This
works at every return to either range.

Thus each represented teacher square is \(O(H^{-70})\). By (U.13),
(U.15) and \(\sum U_i^2\le\max U_i\) on these axes, all errors are
bounded by \[
 CH^{-65}(\max b_i+\max_{\rm learned}|a_i-p_i|)+O(K^{-D/5}).
\] This strictly improves both tests by (U.58). The covariance bound and
(U.6) give the following bound on the reduced field through order two,
both on the wait and during the extension, \[
 C(|l|+\max_{\rm learned}|p_i-a_i|+\max b_i+k e^{-J/3}+K^{-D/5}). \tag{U.59}
\] Use the maximum pole discrepancy on orthogonal axes and the diagonal
background covariance, including \(M/(d-k)\) off span. Thus the integral
is \(O(H)\). By reflection each pole is stationary in angle, so chords
grow by at most polynomial factors by (U.59). The value bound gives the
same growth estimate for the unassigned tail mass. Thus the bounds at
freeze of \(e^{-J/2}\) for assigned chords and \(e^{-10J}\) for
unassigned tail mass improve the extension tests for large \(D\).
Restoring later centred teachers costs \(O(|u_{\rm later}|^2)\) in value
and \(O(|u_{\rm later}|)\) in gradient on good rows. Permanently
excluded rows satisfy the separate crude mass bound. The old geometry
comparison continues using (U.58), proving the extension tests. Through
the hits the full field is bounded through order two by the same
covariance argument with all teacher coefficients bounded. This also
applies on nonfinal extensions after restoring the centred later
teachers.

In the last half of the extension of duration \(D_e\) select a point
where the (U.58) integrand is at most \(CH/D_e\). Summing pole and mean
errors and bounding the centred background norm by \(\sqrt b\) times the
covariance Frobenius norm (\(J(v)\le bv^2\)) gives reduced norm
\(O(kH/D_e)+O(K^{-D/6})\) including complement and chords. Thus
\(D_e=K^{24}\) gives \(\le K^{-10}\), and \(D_e=k^{20}\) gives \(o(1)\)
in the last block. Call the selected time \(t^{\rm end}_j\). Only the
interval up to this point is used in passing to the next start.

\paragraph{A gradient estimate between blocks}

Take a nonempty set \(I\) of completed lines and a nonempty remaining
set \(W\) of weight \(\tau\ge1\). Work with the full law, with all
coordinate reflections. Denote the reduced residual norm by
\(e=\sqrt{2E^r}\) and the squared row gradient norms of reduced and
actual energies by \(D_r\) and \(D_{\rm true}=-E'\). For a field \(h\)
the squared gradient norm is \(\int(4h^2+|\nabla_s h|^2)dM_f\). Suppose
\(e\le2k^{-10}\) and \(B_W\le1\).

Condition the reduced residual on the Gaussian coordinates in \(I\),
keeping the mean. Write \(w\le e,c_0,g_p\) for the projected norm, mean
and corresponding row gradient norm. With \(z\) the projection of \(u\)
on \(I\), put \[
 Q=\int\sum_{i\in I}z_i^2(1-z_i^2)dM_f,\qquad
 U_c=\int\left(1-\sum_{i\in I}J(z_i)/b\right)dM_f.
\] The diagonal second and fourth tensor errors have Euclidean norms at
most \(Cw\), so \(Q\le C\sqrt k\,w\). Positive series and
\(\sum 2j\eta_j<\infty\) give \(0\le bz_i^2-J(z_i)\le C z_i^2(1-z_i^2)\)
by factoring the difference of powers. Thus
\(U_c=S_f-\sum_I B_i+O(Q)=\tau+O(\sqrt k\,w)\). Off
\(A=\{|z|^2\le1/2\}\), if \(\max z_i^2\le1/2\) the defect sum is at
least \(1/4\). Otherwise the largest coordinate alone controls
\(1-\sum J(z_i)/b\) by the bounded derivative. Hence
\(M_f(A)\ge U_c-CQ\ge1/2\) and \(\int_A |z|^2dM_f\le2Q\). Pair the
centred residual with the projected feature of norm
\(\sqrt{J(|z|^2)}\le C|z|^2\). The full projected field has squared
integral at most \(g_p^2/4\), so averaging on \(A\) gives
\(|c_0|\le Cg_p+Cw Q\). We use the mean-retaining inequality of Appendix
S (S.76) for a finite reflection invariant measure with weights in
\([1,R]\), constant \(\tau\), projected kernel \(1+J(z\cdot v)\) and
sufficiently small \(w\). It gives \[
 .2w^2\le C\sqrt{Q+w^2}\,g_p+|c_0|(|c_0|+|\tau-U_c|+C Q).
\] Use \(|c_0|\le w\) inside the parentheses and the averaged estimate
outside. Absorbing \(Ckw^3\) gives \[
 w^2\le C\sqrt k\,g_p. \tag{U.60}
\]

Delete complement dot products first. By rotation their absolute
expectation is at most \((d-k)^{-1/2}\) and after deletion the unused
vector averages to zero. Value and gradient errors are bounded by
\(Ck(d-k)^{-1/4}\) through spherical order one. Deleting the waiting
projections then costs \(C\int|v_W|dM_f\le C\sqrt{k B_W}\) in value and
in the removed gradient component. The change in arcsine in the other
components costs \(C\int |v_W|^{1/2}dM_f\le C k^{3/4}B_W^{1/4}\).
Tangential projection does not increase these norms. For the row
gradient norm multiply by \(C\sqrt k\). The squared residual difference
is nonnegative by conditional expectation and at most
\(Ck^2/\sqrt{d-k}+C(\int|v_W|dM_f)^2\) by the double integral. Adding
back the centred waiting teachers costs at most \(C\sqrt{B_W}\) in
gradient norm since their value and angular gradient are bounded by
\(C|u_W|^2\) and \(C|u_W|\). Thus
\(\sqrt{D_r}\le\sqrt{D_{\rm true}}+C\sqrt{B_W}\) and (U.60) yields \[
 e^2\le C\sqrt k\sqrt{D_{\rm true}}
             +C k^3(B_W^{1/4}+(d-k)^{-1/4}) .                 \tag{U.61}
\]

\paragraph{Induction on the starts}

All mark integrals below exclude failure of the complementary length
cut. We resume the notation \(j\) for the block index. Set
\(W_j=\bigcup_{i\ge j}J_i\), \(G_j=|q_{W_j}|\), \(\lambda=T_j-t\),
\(c_0=10^{-3}\) and \(c_j=2c_0-c_0j/k\). At each start we prove \[
 \int_{G_j\ge z}r(t)\,d\Pr\le e^{-c_j z^2}\qquad(z\ge k^2). \tag{U.62}
\] This will hold for every \(t\) in the second half of the approach up
to \(s_j\) as defined below, or from time one to \(s_1\) for the first
block. At \(s_j\) we also establish all the local inputs. We can then
run the block through \(t^{\rm end}_j\) and proceed to the next start.

For \(j>1\) let \(L_i=T_j-T_i\) for \(i<j\), and \(L_*=L_{j-1}\). Call
\(T_j-L_*/2\) the midpoint. The second half runs from this point to
\(s_j\). On \([s_{j-1},T_j-L_*/2]\) the preceding (U.62) and (U.10) give
\[
 B_{W_j}(t)\le C k e^{-\lambda}+O(e^{-c\sqrt d}).                         \tag{U.63}
\] Indeed cut \(G_{j-1}\) at \(e^{\lambda/2}\). Above the cut even log
gain \(Ck(t-s_{j-1})=O(k\lambda)\) is harmless. Below it use (U.10) with
the largest remaining weight, whose date is \(T_j\). This includes the
preceding exit \(t^{\rm end}_{j-1}\) and supplies the same estimate
throughout that block without assuming any future accuracy. In
particular on the two retained balls at \(s_{j-1}\), the later ratios
are exponentially small throughout its calculation by (U.10). We use
separate ball cuts on the arriving and strictly later vectors, so their
joint norm is at most twice \(K_{j-1}^{50}\). Here
\(t^{\rm end}_{j-1}-T_{j-1}\le K_{j-1}^{40}=o(L_*)\) by the break
condition. In particular to start block \(j<r\) we can use (U.10)
directly on its two mark balls. Throughout the next \(K_j^{40}\) units
the distance to \(T_{j+1}\) is at least \(K_j^{B_*}/2\), so the later
ratios meet the local hypothesis independently of the exit estimate.

For \(j>1\), (U.7) gives
\(e(t)^2\le e(t^{\rm end}_{j-1})^2+CB_{W_j}(t)\) for the reduced norm
with \(W=W_j\). By (U.63) this keeps \(e\le 2k^{-10}\) from the previous
exit to the midpoint. On the second half test \(B_{W_j}\le k^{-30}\),
which gives the same norm bound. The second and fourth moment defects
give cap mass error \(O(k^{-10})\) per learned line and integrated
squared chord or residual learned projection \(O(k^{-9})\). Indeed
\(|{\bf1}_{u_i^2>1/2}-u_i^2|\le2u_i^2(1-u_i^2)\). Cauchy-Schwarz and
(U.6) give a vanishing assigned \(C^2\) error. For unassigned covariance
include also the waiting trace \(B_{W_j}\) and \(Ck/(d-k)\). This proves
the restricted Hessian bound \(1/8\) on the completed axes plus
complement. The centred waiting sum vanishes on the restriction and has
bounded full \(C^2\) norm. For the first approach the restriction is
constant. These bounds apply on all preceding gaps with the
corresponding sets of completed lines. For the first approach the
comparison below uses no preceding exits or trace test.

Fix \(z\ge k^2\). For the comparison through a time \(t\) in the second
half (or \(1\le t\le s_1\) for \(j=1\)), restrict earlier block marks by
\[
                 |q_{\text{block }i}|\le 4z\exp(L_i/k^5),\qquad i<j .    \tag{U.64}
\] The excluded mass at \(t\) is at most
\(\sum_{i<j}\exp(-16c_0 z^2 e^{2L_i/k^5}+Ck(t-s_i))\le e^{-4c_0z^2}\) by
the earlier (U.62), since \(L_i\ge k^{B_*}\) and \(t-s_i\le 2L_i\). This
estimate is for the original rows. The restriction itself is independent
of \(q_{W_j}\).

\paragraph{Comparison with future marks set to zero}

Set \(q_{W_j}=0\) at initialization, normalize the direction and keep
the original squared length. Evolve this reference row
\((\bar r,\bar u)\) in the same prescribed continuum field. Its waiting
coordinates stay zero by reflection. On \(G_j\le 2z\) use the comparison
when \(ze^{-\lambda}\) is sufficiently small and \(z\le e^{x/8}\).
Larger shells \(z>e^{x/8}\) satisfy (U.62) directly by the Gaussian
exponential moment and the global log cost \(O(kx+x)\).

By (U.10) the forcing from the future ratios at time \(u\ge1\) is at
most \(Ckz e^{-(T_j-u)}\) in the earlier projected velocity, log ratios
and log mass. Indeed the velocity of the normalized projection is the
tangential projection divided by the projection length, which is bounded
below. For each log ratio use the Lipschitz bound below. On the first
unit the ratio bound is \(Cz e^{-x/2}\) by (U.10) with the actual
largest future weight. The normalized earlier directions and earlier
ratios initially agree. The angular Hessian integrates to \(O(1)\) and
\(\int_0^1(k+S_f)=O(k+x)\). Integrating first the distance inequality
and then the log differences, with coefficients \(C(k+S_f)\), gives
time-one errors \(O(z(1+k+x)^3e^{-x/2})\).

Enclose \([s_i,t^{\rm end}_i]\), \(i<j\), in strips extended to the left
by \[
                 C\big(\log(2z)+\log k+ L_i/k^5\big).
\] Outside the strips the intervening axes (earlier than \(j\) but not
yet completed) have ratios to complement of joint norm
\(\le\sigma=k^{-12}\) on both trajectories by (U.10),(U.64), increasing
\(C\) if needed. Measure spherical distance on the normalized
completed-plus-complement projection, adding \(\sqrt\sigma\) times the
maximum log-ratio difference on intervening axes. Inside the union of
strips use full earlier projected distance and keep the weighted log
differences on still needed axes. A switch costs at most a polynomial in
\(k\) by reconstruction where the small ratios hold. When a block is
completed its log differences can be dropped. Null coordinate faces can
be omitted almost surely.

More explicitly, reconstruction appends the intervening ratios times the
projected complementary length and normalizes. The difference of the
ratios is at most \(2\sigma\) times their maximum log difference in
Euclidean norm. The derivative of the restricted velocity differs from
its zero-ratio derivative by \(O(k\sigma)\) by (U.6). Each log-ratio
rate is \(Ck\)-Lipschitz by integrating the normal derivative from its
reflecting face, including along the fixed complement direction. Thus
outside strips the upper differential coefficient is
\(\le1/8+Ck\sqrt\sigma\le1/4\), inside it is \(Ck\), and the additive
forcing is bounded as above. The log mass difference is obtained by
integration with coefficient \(Ck\) times reconstructed distance plus
forcing, without feedback. Inside strips the earlier projection is
normalized after removing only \(W_j\), which has small ratios in the
comparison. Here the complement is included along its fixed direction.
For the Lipschitz bound on a divided velocity integrate its normal
derivative from zero on the reflecting face, using the Lipschitz Hessian
(U.6), and divide directly away from the face. In particular with
\(d_I\) the projected distance and \(l_J\) the maximum log difference,
outside strips their upper derivatives, apart from the stated forcing,
satisfy \[
 d_I'\le(1/8+Ck\sigma)d_I+Ck\sigma l_J,\qquad
 l_J'\le Ck(d_I+\sigma l_J).
\] Overlapping strips use one pair of switches at the ends of the
connected component.

For any \(u\ge1\) preceding the last exit \(t^{\rm end}_{j-1}\), every
strip intersecting \([u,t]\) has \(L_i\le 2(T_j-u)\) since
\(t^{\rm end}_i-T_i\le K_i^U\le L_i^{U/B_*}\). Its length is at most \[
 C\left(L_i^{U/B_*}+\log(2z)+\log k+L_i/k^5\right).
\] With at most \(k\) strips, the log amplification above \((t-u)/4\),
including switches, is at most \[
                 (T_j-u)/8+C'k^2\log(2z).                        \tag{U.65}
\] Indeed \(D_u=T_j-u\ge L_*/2\), and the cost is bounded by \[
 Ck^2(D_u^{40/B_*}+\log k+D_u/k^5)+C'k^2\log(2z).
\] The first term fits \(D_u/8\) since \(B_*>4U+100\). The factor
\(F_0H_i\) in the length of an earlier block fits inside \(K_i^{40}\)
eventually for each fixed \(F_0\). After the last exit no strip is
needed. For \(z\le e^{k^2}\) absorb the second term by a further
\(D_u/8\) before the last exit. Convolving with the forcing gives an
integrand at most \(Ckz e^{-D_u/2}\) on this earlier part. On the last
gap integrate at coefficient \(1/4\) to get \(O(kz e^{-\lambda})\). For
the log mass, keep the dependence on the intermediate endpoint \(v\).
With \(1\le u\le v\le t\), a distance forcing at \(u\) is amplified by
at most \[
 C\exp((v-u)/4+D_u/4)
\] once the second term of (U.65) is absorbed. The same bound holds
after the last exit since no strip is then needed. The contributions of
the forcing after time one to the terminal distance and to the integral
of the distance in \(v\) are therefore bounded by \[
 Ckz\int_1^t \exp(-D_u+(t-u)/4+D_u/4)\,du
 \le Ckz e^{-3\lambda/4}.
\] Indeed \(t-u=D_u-\lambda\). Multiply the integral of the distance by
\(Ck\) and add \(Ckz e^{-\lambda}\) for the direct log mass forcing. The
time-one error, even with this integration, costs at most
\(Cz(1+k+x)^5 e^{-x/2+x/4}=O(e^{-c x})\) since \(T_j\le x/2\) and
\(z\le e^{x/8}\). For \(j=1\) the projected distance vanishes and only
log mass needs integration. Hence on (U.64), for these \(z\), \[
 \operatorname{dist}(u_{W_j^c}^{\rm norm},\bar u)+|\log(r/\bar r)|
 \le k^{C_1} z e^{-\lambda/2}+e^{-c x}\qquad(G_j\le2z). \tag{U.66}
\] Here the normalized projection includes the true complement.

To prove (U.62) use dyadic shells \(z\le G_j\le2z\). Stop the comparison
at the earlier of \(t\) and \(T_j-C_3\log(2z)\) for \(z\le e^{k^2}\).
The preceding convolution gives log mass error at most one for large
fixed \(C_3\) (the last-plateau prefactor is polynomial in \(k\) times
\(z\) and \(z\ge k^2\)). For larger shells use \(T_j-C_2 k^3\log(2z)\)
instead. Until that endpoint \(D_u\ge C_2 k^3\log(2z)\) absorbs the
extra term in (U.65) and the same argument applies. At a valid
comparison endpoint the reference integral over the past restrictions is
\(\le Ck\) by integrating over the independent event \(G_j\le k^2\) of
probability tending to one. After the comparison endpoint charge log
gain \(O(k)\) per unit by (U.4) and (U.9). Using
\(\Pr(G_j\ge z)\le2^{k/2}e^{-z^2/4}\), the shell mass at \(t\) therefore
costs \[
 Ck\,2^{k/2}\exp(-z^2/4+C k^p\log(2z)),\qquad p=1\ \text{or}\ 4
\] respectively. Both log costs are \(o(z^2)\) in their own ranges. If
the endpoint falls before time one for \(j=1\), the same cost follows
from \(T_1\gtrsim x\) and the global bound. If it falls before the
midpoint for \(j>1\), necessarily \(z>e^{k^2}\) and
\(kL_*=O(k^4\log(2z))=o(z^2/k)\). Use \(G_{j-1}\ge G_j\) and the
preceding \(c_{j-1}\) tail directly. The resulting exponent is at least
\(c_j+c_0/(2k)\). The exclusion estimate above and dyadic summation fit
this slack since \(z^2/k\ge k^3\). This proves (U.62) at each required
time, uniformly in the number of blocks. The smaller exponent \(p=1\) is
needed at \(z=k^2\). For shells above \(e^{x/8}\) the direct estimate
already given has exponent at least \(1/8\) for large \(d\). In all
these estimates the restrictions on earlier marks are charged on actual
rows.

Consequently on the second half up to \(s_j\) (from time one for the
first block) \[
             B_{W_j}\le Ck^6 e^{-2\lambda}+O(e^{-c\sqrt d}) .           \tag{U.67}
\] In fact the integral of \(G_j^2\) against row mass on the length cut
is at most \(k^4S_f\) plus the integrated tail of (U.62), hence
\(O(k^5)\). Apply (U.10), or use one as the directional bound when its
hypothesis fails. Since \(\lambda\ge F_0H_j\), this strictly improves
the absolute trace test on the second half. Thus (U.63) gives entry and
(U.67) gives continuation, independently of any improved precision at
the next start.

\paragraph{Mass at the first start and accuracy after each gap}

(U.9) gives \(S_f\asymp k\) from \(t_b\) to \(s_1\) since
\((1+x)/k=o(x)\). The error in
\(S_f'/(4S_f)=A_{\rm tot}-S_f+\varepsilon\) satisfies \[
|\varepsilon|\le C B_{W_1}/S_f+C\|\operatorname{Cov}(M_f)\|_{\rm op}
\le C(k^6 K_1^{-2F_0}+k/(d-k)+e^{-c\sqrt d})
\] on this interval by (U.67) and rotations. Compare with the two
constant capacities \(A_{\rm tot}\pm\sup|\varepsilon|\). For either
capacity \(A'\) the reciprocal solution is
\(1/A'+(1/S_f(t_b)-1/A')e^{-4A'(t-t_b)}\). Since \(s_1-t_b\gtrsim x\),
this gives \(S_f(s_1)=A_{\rm tot}+O(k^6 K_1^{-2F_0}+d^{-c})\). Here
\(J(u_i)\le b u_i^2\) controls the teacher average after division by
total mass. From \(t_b\) to \(s_1\) \(|S_f-A_{\rm tot}|=O(1)\) by the
same comparison and the bound at \(t_b\), and the covariance estimate
gives bounded field.

Fix a precision exponent \(V>40(A_0+10)\). For \(j>1\) the first half
after exit has length \(\gtrsim L_*\). True energy on this interval
starts at most \(Ck\) by (U.7), so some point has
\(D_{\rm true}\le Ck/L_*\). By (U.61) and (U.63),
\(e^2\le C k/\sqrt{L_*}+O(k^4 e^{-cL_*}+k^3(d-k)^{-1/4})=o(K_j^{-V})\)
for \(B_*>4V+100\). (U.7) transports this bound to \(s_j\) paying only
\(CB_{W_j}(s_j)=o(K_j^{-V})\) by (U.67). Thus each gap recovers the
required accuracy using only the preceding exit bound \(K_{j-1}^{-10}\).

At \(s_j\) take \(z=2K_j^{50}\) in (U.64) and use separate current and
later mark balls. (U.62) and (U.64) give discarded mass
\(O(e^{-c K_j^{100}})\) on the length cut. (U.66) gives error
\(K_j^{C_4-F_0/2}+e^{-cx}\). The full direction differs from the earlier
normalized projection by at most \(C K_j^{50-F_0}\) by (U.10).
Integrating (U.8) on each arriving coordinate gives nonlinear teacher
error \(O(K_j^{100-2F_0})\) and student cost bounded by \[
 C\int_0^{s_j}\sqrt{S_f B_{W_j}}+C\int_0^{s_j} S_f/\sqrt{d-k}.
\] On the first unit use the cut \(|q_{W_1}|\le x^2\), whose complement
has probability \(O(e^{-c x^4})\) and log gain \(O(k+x)\). This gives
\(B_{W_j}\le C S_f x^4e^{-cx}\) plus negligible discard, and
\(\int_0^1 S_f=O(k+x)\). On earlier first halves beginning at \(s_i\)
cut \(G_i\) at \(e^{(T_j-t)/2}\) as in (U.63), valid since
\(t-s_i\le C(T_j-t)\) on those intervals. This gives an integrand
\(O(k e^{-(T_j-t)/2})\) plus negligible terms. These intervals all have
\(T_j-t\ge L_*/2\). On previous second halves and the first approach use
the weighted second moment for the larger future mark vector and (U.10)
at the current distance. The resulting bound is
\(Ck^{7/2} e^{-(T_j-t)}\) plus negligible errors, also on the current
second half. Integrate over disjoint subsets of the time axis to get
\(K_j^{C_5-F_0}+O(e^{-c x})\). Together with the length tolerance this
proves the required relative ratios, including on old assignments. Here
\(2K_j^{50}\le\min(e^{k^2},e^{x/8})\) by the count bounds. The mark
comparison and the errors in the coordinate ratios are
\(o(K_j^{-2A_0})\) by the choice of \(F_0\).

For \(j>1\), assign on the reference direction to a signed old pole if
within \(K_j^{-A_0}/4\), to the principal class if the projection length
on the old axes is \(\le K_j^{-A_0}/4\), and otherwise to the bad class.
At the first start take all good labels principal. The second and fourth
moment argument used for the restricted Hessian gives true pole masses
\(a_i+O(K_j^{-V/2})\) on the caps \(u_i^2>1/2\) and integrated squared
distance to these poles or squared old projection off them
\(O(k K_j^{-V/2})\). The comparison and (U.10) transfer the
classification with exceptional mass \(O(k K_j^{2A_0-V/2})\) by the
second moment bound. The mean test controls total mass, giving principal
mass \(N+O(K_j^{-A_0})\). At the first start use the mass estimate at
\(s_1\) instead. Hence all input tolerances hold for \(V>40(A_0+10)\)
and sufficiently large \(F_0\). On each reference class the reference
mass is independent of the two new Gaussian vectors under the product
restrictions. The pointwise log mass comparison transfers its constant
density relative to Gaussian measure to the claimed relative error even
on tiny classes, with zero classes remaining null. This completes the
induction. In particular (U.62) at a start, followed by (U.10) on
retained marks, supplies the discards and later-coordinate bounds used
in that block without invoking its own exit.

\paragraph{Finite width and unrestricted training}

The field through order two has integral \(O(x)\) before \(s_1\).
Between \(s_1\) and the last hit the true field through order two is
uniformly bounded, including on nonfinal extensions after restoring the
centred waiting sum by its covariance norm. The blocks and plateaus
partition elapsed time with no extra charge per block. The last hit is
by \(t_*+O(H_r+\sqrt k)=O(x)\). The additional wait and final extension
have integrated cost \(O(H_r)\). Thus for the actual continuum endpoint
\(t_e=t^{\rm end}_r\) \[
 \|R_{t_e}\|=o(1),\qquad t_e=O(x+k^{20})\le d,\qquad
 \int_0^{t_e}4\|\mathcal H\|_{C^2}\le C_G x . \tag{U.68}
\] In this estimate the upper bound \(k/H_r^{100}\) for the additional
wait may exceed \(x\), so we used (U.58) and (U.59) on that interval.

Return to physical loss \(L\). Use \(Z_j=z_j/\sqrt{a_*}\),
\(\xi_b=(b-b_{\rm in})/\sqrt{a_*}\), \(\theta=(Z,\xi_b)\) and the
Hilbert sum of Gaussian output and linear coefficient. In this section
\(\mathcal A(\theta)\) denotes the output map. For absolute values omit
the second component. Define

\[
 \mathcal A(\theta)=\left(\sum_j |Z_j|^2\psi_{\widehat Z_j},
 \frac{\sum_j |Z_j|Z_j+2\xi_b/\sqrt{a_*}}{\mu}\right),\qquad
 \mathcal A_*=\left(\sum_i a_i\psi_{e_i},0\right). \tag{U.69}
\] Denote a differential by \(\mathrm d\) and its adjoint by a
superscript \(*\).

By parity the physical loss is
\(\ell^2\mu^2a_*^2\|\mathcal A-\mathcal A_*\|^2/2\). By Appendix P (P.6)
the normalized equation is
\(\theta'=-\mathrm d\mathcal A(\theta)^*(\mathcal A(\theta)-\mathcal A_*)+\mathfrak e/(\ell^2\mu^2a_*^{3/2})\),
and the derivative and Taylor bounds Appendix P (P.5) hold. These are
row identities independent of rank. In particular the operator norm of
the differential is at most \(C(1+\|Z\|)\) and the remainder for
displacement of norm \(q\) from this point is at most
\(C(\|Z\|^{1/2}q^{3/2}+q^2)\). The row bounds hold at any rank. For the
shared starts, uniqueness and the pairing assertion of Appendix P Lemma
2 apply. At equal normalized times the ReLU rows are the absolute rows
times \(\pm1/\sqrt2\) and \(\xi_b=0\). This proves the claimed identity
in physical time.

Choose \(C_8=C_G+2\), \(C_9>2C_8+2\), \(P_0>2C_G+C_9+12\) and, after
\(P\) and \(A_{\rm acc}\), set \(A'=\max(A_{\rm acc},112)\) and choose
\[
 T>101+3(1+A')/2,\qquad
 H_{\rm err}>\max((T+5)/2,2+3(1+A')/4,C_G+8).
\]

Put \(S_z=\sum|z_j|^2\). Pairing the even residual with one controls
\(S_z\le C(k+\sqrt L)\), and for ReLU the odd residual controls
\(|b-b_{\rm in}|\le C(\sqrt L+S_z)\). The event \(S_z(0)\le2S_0\) fails
with probability at most \(2/(md)\) by variance. On it \(L(0)\le Cd^2\).
Since \(\dot L\le-\|\nabla L\|^2/2+\|\mathfrak e\|^2/2\), the possible
rise before an increase by one is \(O(d^{T+1-2H_{\rm err}})=o(1)\) for
\(2H_{\rm err}>T+5\). Hence \[
 S_z+|b-b_{\rm in}|\le Cd \tag{U.70}
\] on every available prefix through \(d^T\). This estimate is
conditional only on the stated initial mass event.

Prescribe the continuum residual \(R_t\) with zero odd part and let
\(Y'=-\mathrm d\mathcal A(Y)^*R_t\) from the normalized start.
Independent uniform continuum labels with multipliers
\(\sqrt{\xi_j/m}\), \(\xi_j\sim\chi_d^2/d\) independent, give exactly
this Gaussian start, using opposite pairs divided by \(\sqrt2\) for
ReLU. The multipliers persist by homogeneity and the pairs cancel in
this prescribed field. Individual continuum squared lengths are at most
\((S_0/a_*)e^{C_G x}\le d^{C_8}\) eventually with \(C_8=C_G+2\) by
(U.68) and (U.4). With \(N=\|\mathcal A(Y)-\mathcal A_*-R_t\|\),
independence and \(\mathbb E\xi_j^2\le3\) give \[
 \mathbb E[N(t_e)^2+\int_0^{t_e}N^2]\le C(1+t_e)d^{2C_8-P}.
\] Thus the bracket is \(\le d^{C_9-P}\) with probability \(1-o(1)\) for
fixed \(C_9>2C_8+2\). Both constants precede \(P\).

The comparison time satisfies \(t_e\le d\) and its physical time is
below \(d^T\). We derive the distance bound directly for this reference
and (U.70). Stopping \(J_0=\|\theta-Y\|\) at \(d^{-4}\), the prescribed
part has Lipschitz bound \(4\|\mathcal H\|_{C^2}\) by the radial and
tangential Hessian blocks
\(2\mathcal H,\nabla_s\mathcal H,2\mathcal H I+\nabla_s^2\mathcal H\),
splitting segments through zero. The other gradient pairing with
\(v=\mathrm d\mathcal A(\theta)(\theta-Y)\) is at most \[
 -\|v\|^2+\|v\|(N+C(d^{1/4}J_0^{3/2}+J_0^2))
\] by Appendix P (P.5) on both components. Complete the square and bound
the perturbation pairing by \(C d^{-1}J_0^2+C d^{2-2H_{\rm err}}\). The
nonlinear coefficient \(C(\sqrt d J_0+J_0^2)\) integrates to \(o(1)\)
before stopping. Integration gives \[
 \sup_{\rm stopped} J_0^2\le C d^{2C_G}(d^{C_9-P}+d^{3-2H_{\rm err}}). \tag{U.71}
\] The choices above make this \(<d^{-10}\). This excludes contact and
gives endpoint output error \(\le N(t_e)+C\sqrt d\,d^{-5}=o(1)\)
simultaneously for all paths. The endpoint in physical time is
\(O(x+k^{20})\).

\paragraph{Local descent and exact fit}

By Appendix P (P.33) for these two models at all ranks and widths one
has fixed \(c_*,c_g>0\) depending only on the weight bounds with
\(\|\nabla L\|\ge c_g k^{-3/4}L^{3/4}\) for \(L\le c_*\). The preceding
endpoint gives \(L<c_*/2\). On \(d^{-A'}/2\le L\le c_*\) the error norm
is at most \(Cd^{1/2-H_{\rm err}}\le\|\nabla L\|/2\). Hence \[
 \dot L\le-c k^{-3/2}L^{3/2}. \tag{U.72}
\] Integration precludes escape and gives the final-unit bound for all
paths satisfying (U.3), since time in the band is \(O(d^{3(1+A')/2})\)
and no upward excursion from its lower boundary is possible. The common
early target \(2^{-586}k^{-110}\) exceeds \(d^{-A'}/2\) eventually.
Integrating the derivative of \(L^{-1/2}\) to that target when necessary
takes \(O(k^{113/2})\) additional time. For exact flow while \(L>0\), \[
 (L^{-1/2})'\ge c_g^2 k^{-3/2}/2,\qquad
 -(L^{1/4})'\ge(c_g/4)k^{-3/4}\|\dot\Theta\|
\] in physical time. At zero loss uniqueness gives stationarity. Loss
tends to zero and remaining path length is finite for each problem.
Continuity and Gaussian full support give equality everywhere at the
parameter limit.

\paragraph{All sample prefixes and full-batch steps}

For every finite sample of positive size Appendix P Lemma 10 gives
existence and continuation for both inclusions. The limiting gradient
hull is contained in \(\mathcal D_n\) since each incident gradient uses
permitted slopes and the formula is affine in the slopes. The all-prefix
estimate of Appendix P Lemma 11 uses only independent standard Gaussian
inputs, with arbitrary directions and slopes. Take
\(K_s>H_{\rm err}+10\) and \(n_0=\lceil d^{2K_s+16}\rceil\).

On the common observation event Appendix P (P.40) holds to \(d^{-K_s}\)
for every prefix \(n\ge n_0\). The bound covers products of one unit
direction feature with a slope times a unit linear feature, including
linear terms and the choices at zero. In particular signs can be chosen
after observing the sample. In \(S_z+|b-b_{\rm in}|\le d^4\) the
residual has sum of absolute feature coefficients at most
\(S_z+2k\kappa+|b-b_{\rm in}|\le Cd^4\).

For activation \(F\) and slope \(\sigma\), the radial derivative uses
\(F(t)=t\sigma(t)\) including at zero. The angular term uses a unit
linear feature times the slope. Thus for every empirical choice the row
error is at most \(Cd^{4-K_s}|z_j|\) and the coefficient error at most
\(Cd^{4-K_s}\). This gives (U.3) until first boundary contact and (U.70)
excludes contact.

For steps use \(C_{\rm emp}>\max(2K_s+16,24+H_{\rm err})\).

Write \(g=\nabla L\) and \(p=10\) in the following estimates.

For interpolation consider two physical configurations in the region at
distance \(J_d=\|\Theta-\widetilde\Theta\|\). Their residuals have
modulus at most \(Cd^4|X|\) and their difference at most
\(C(1+d^2)J_d|X|\). Indeed a row feature changes by at most
\((|z|+|\tilde z|)|z-\tilde z||X|\) by the activation Lipschitz bound,
and summing uses Cauchy-Schwarz. For these two fixed configurations and
almost every \(X\) under the Gaussian law, the difference of the row
derivatives in Appendix P (P.38) costs at most \[
 C|X|\left(|z-\tilde z|+\min(|z|,|\tilde z|)
 {\bf1}_{\text{different signs}}\right). \tag{U.73}
\] For the smooth factors use Appendix P (P.8), paying the smaller
radius for direction changes, and use bounded slopes for the last term.
If a row is zero, omit the last term. For nonzero rows sign disagreement
has probability angle divided by \(\pi\), at most half the chord and
independent of \(|X|\). By Appendix P (P.8) the smaller radius times the
chord is at most the row distance. Multiply (U.73) by the first
residual, and multiply the residual difference by the derivative at the
second point. Using \(\mathbb E|X|^2=d\) gives \[
 |g_j-\tilde g_j|\le C(d^5 |z_j-\tilde z_j|+d^3|\tilde z_j|J_d),
 \qquad |g_b-\tilde g_b|\le Cd^3J_d . \tag{U.74}
\] Also Appendix P (P.38) bounds the row gradient by \(Cd^5|z_j|\) and
the coefficient gradient by \(Cd^5\). By the preceding empirical
estimate these bounds hold for empirical speeds too, with full norm
\(O(d^7)\) since \(\sqrt{S_z}\le d^2\). Thus \(d^p\) bounds all the
speed coefficients, the full speed and both coefficients in (U.74)
eventually.

Linearly interpolate the full-batch steps of length
\(h=d^{-C_{\rm emp}}\) through \(d^T\), using the step ending at or just
beyond it. Until first contact with the boundary, displacement from a
step start is at most \(d^p h\) in full norm and \(d^p h\) times the
starting radius on each row. Zero rows remain zero. For positive
starting radii the ratio of current to starting radius lies between
\(1-d^p h\) and \(1+d^p h\). In (U.74) take the tilded point to be the
step start. The gradient change is bounded by \(Cd^{2p}h\) times the
starting radius per row and \(Cd^{2p}h\) on the coefficient. Combining
with the preceding empirical estimate at the step start and converting
to current lengths bounds the relative row and absolute coefficient
errors by \[
 2\big(d^{-H_{\rm err}-2}+Cd^{2p-C_{\rm emp}}\big)\le d^{-H_{\rm err}} . \tag{U.75}
\] Thus (U.3) holds almost everywhere through the proposed contact, even
on a partial step. Again (U.70) excludes contact. No continuity of the
empirical gradient along the interpolant is needed.

By the choice of \(C_{\rm emp}\) the stated sample sizes are at least
\(n_0\), and \[
 0\le d^T-d^{-C_{\rm emp}}\lfloor d^{C_{\rm emp}+T}\rfloor
 <d^{-C_{\rm emp}}<1 . \tag{U.76}
\] The stated iterate is in the final unit of time. This gives
population loss at most \(d^{-A_{\rm acc}}\) simultaneously for the
stated sample sizes and choices. The empirical choices need no pairing
restriction. The observation event is common to all directions, and the
initialization and comparison events concern just the fixed data. Their
failure bounds tend to zero uniformly, since all deterministic estimates
use only the displayed bounds and fixed choices. This proves Theorem 1.
\(\square\)

\subsection{Constants in order of choice}

\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.0800}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2400}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.6800}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Order
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Choices
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Use
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & \(\kappa,c_1,c_2\), then \(\eta\), \(U=40\), mark power 50,
extension powers 24 and 20, and the displayed grid and test powers &
Initial field, horizon and exclusions \\
2 & Energy and excursion constants, \(K_{\rm rev}\) after (U.26), then
the polynomial floors, damping and integrated bounds & Mass estimates on
prefixes, with \(K_{\rm rev}\) fixed before each use of the small
endpoint argument \\
3 & Exponents for the lower bound on \(Z\), then \(C_{\rm pre},C'\)
making \(40+C_U+100-C_{\rm pre}<0\) and \(40+C_U-2C'<-2\), then the lift
and geometry losses and \(C_U'\) for the freeze grid & Uniform
polynomial factors, including amplification during the extension \\
4 & Small \(\gamma_A\) in (U.53), then \(\xi\) with
\((1-\gamma_A)^2(1+4\xi)<1\), small \(\rho,\rho_A,\epsilon\), large
\(R_0\), a fixed saving \(\kappa_A\) and \(0<\zeta<\kappa_A/2\) &
Assignment and charge estimates \\
5 & \(D\) larger than a hundred times the preceding polynomial loss
exponents, horizon and exit powers, then \(A_0\) sufficiently large
compared with these and \(D\) & Chords, omissions, bad mass and relative
precision \\
6 & \(V>40(A_0+10)\), \(B_*>\max(4U+100,4V+100)\), then the comparison
constants and \(F_0>V+20\) large enough for
\(C_4-F_0/2,C_5-F_0,50-F_0<-2A_0-1\) & One set of choices for all
starts \\
7 & \(C_G\), \(C_8=C_G+2\), \(C_9>2C_8+2\), \(P_0>2C_G+C_9+12\), then
fixed \(P\ge P_0\) & Sampling and width \\
8 & Fixed \(A_{\rm acc}>0\), then \(T,H_{\rm err}\) as above,
\(K_s>H_{\rm err}+10\), \(C_{\rm emp}>\max(2K_s+16,24+H_{\rm err})\) &
Accuracy, perturbations, samples and steps \\
\end{longtable}
\endgroup

\section{Groups of three to six close weights}\label{app:V}
We consider orthonormal teachers and the activations \(|x|\) and ReLU.
When several lines arrive together, the mass on lines learned earlier
controls the time integral of the excess mass. We use this control to
follow a set of incoming rows near each new pole. The mass required of
these rows depends on the largest previous excesses of one running
maximum over a multiple of another. Comparing these maxima on every
initial interval gives convergence for up to six new lines when
sufficiently many lines have been learned earlier.

We use results of Appendix Q and Appendix R.

\subsection{Finite networks}

Let \(e_1,\ldots,e_k\) be orthonormal in \(\mathbb R^D\) and let \(X\)
be standard Gaussian there. With \(v_+=\max(v,0)\) use \[
\begin{array}{c|c|c}
 & f_\Theta(X)& f_*(X)\\ \hline
 |x|&\sum_l |z_l|\,|z_l^TX|&\sum_i a_i|e_i^TX|\\
 \mathrm{ReLU}&\mathbf b^TX+\sum_l |z_l|(z_l^TX)_+
 &\mathbf b_*^TX+\sum_i a_i(e_i^TX)_+
\end{array}\tag{V.1}
\] where \(\mathbf b_*\) is arbitrary. Train all parameters in the
Euclidean metric, summing squared lengths over the rows. Draw
independent \(Y_l\sim N(0,S_0 I_D/(mD))\), \(1\le l\le m\). Start with
the \(m\) rows \(Y_l\) for absolute values and the \(2m\) rows
\(\pm Y_l/\sqrt2\) and
\(\mathbf b_0=\mathbf b_*+\tfrac12\sum_i a_i e_i\) for ReLU. There are
no subsequent constraints. In the uniform continuum integrate over
uniform spherical probability with the corresponding \(L^2\) metric and
initial row \(\sqrt{S_0}\,\omega\) for label \(\omega\).

For an independent sequence of independent copies \(X_j\) of \(X\) put
\[
 \mathcal L=\tfrac12\mathbb E(f_\Theta-f_*)^2,\qquad
 \mathcal L_N=\tfrac1{2N}\sum_{j=1}^N(f_\Theta(X_j)-f_*(X_j))^2 .
 \tag{V.2}
\] Use negative gradient flow in physical time \(s_{\rm phys}\). For
empirical flow allow any absolutely continuous solution with negative
formal gradient almost everywhere, taking slopes independently at each
kink for each row and observation in \([-1,1]\) for absolute values and
\([0,1]\) for ReLU. The differential at a zero row is zero. Also allow
the smaller inclusion using the closed convex hull of limits of ordinary
gradients at nearby differentiability points. Full batch descent
subtracts the step size times any formal gradient at each step.

Let \(\mu=\sqrt{2/\pi}\) and let \(\ell=1,1/2\) respectively. For
\(\kappa\ge1\) use natural logarithms and set \[
 \alpha=\pi/2,\qquad \beta=\alpha-1,\qquad
 t=\ell^2\mu^2s_{\rm phys},\qquad t_i=\frac{\log D}{2a_i},\qquad
 t_0=(\kappa+1)\log D .
 \tag{V.3}
\] In the continuum let \(M\) integrate \(|z|^2\delta_u\) for
\(u=z/|z|\), omitting zero rows. Write \(u_i=e_i^Tu\), denote the
projection to the teacher coordinates by \(M_{\rm proj}\) and let
\(\pi_i\) give equal shares of unit mass to the two poles of line \(i\).

\textbf{Theorem 1.} Consider orthonormal teachers and either of the
activations \(|x|\) and ReLU in (V.1). Fix the constants \(K(n,h)\ge1\)
of Theorem 2 for \(3\le n\le6\) and integers \(h\ge0\), increasing them
if necessary to be nondecreasing in \(h\). For each fixed integer
\(k\ge1\) and \(\kappa\ge1\) there are \(0<\rho<G<\infty\) and
\(0<P<\infty\) depending only on \(k,\kappa\) with the following
property. Fix \(c_1,c_2>0\). Allow deterministic data varying with \(D\)
such that \[
 1/\kappa\le a_i\le\kappa,\qquad c_1/D\le S_0\le c_2D .
 \tag{V.4}
\] Order the lines by increasing date \(t_i\). Require a partition of
the whole list into consecutive nonempty pieces with adjacent gaps
between pieces at least \(G\). Each piece must satisfy at least one of
the following conditions.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  It has at most two members.
\item
  Its last date minus its first is at most \(\rho\).
\item
  It has \(n\in\{3,4,5,6\}\) members. With \(a_+,a_-\) its largest and
  smallest weights, \(r\) the number of lines before the piece and \(h\)
  the number after it, require \[
   s_D=a_+(t_{\rm last}-t_{\rm first})
    =\frac{(a_+-a_-)\log D}{2a_-},\qquad
   r\ge K(n,h)(1+s_D)^2 .
   \tag{V.5}
  \]
\end{enumerate}

Then as \(D\to\infty\) the following assertions hold.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Population flow.} For every \(m\ge\lceil D^P\rceil\) the loss
  at normalized time \(t_0\) is \(o(1)\) in probability. With
  probability \(1-o(1)\) the parameters converge to an exact fit. In the
  uniform continuum the loss at \(t_0\) is \(o(1)\) and for each
  sufficiently large \(D\) it tends to zero as time tends to infinity.
\item
  \textbf{Finite samples and full batch descent.} Take
  \(m=\lceil D^P\rceil\). For fixed \(A>0\) there are \(T,C_{\rm s}>0\)
  depending only on \(k,\kappa,A\) such that with joint probability
  \(1-o(1)\), simultaneously for both models and every prefix
  \(N\ge\lceil D^{C_{\rm s}}\rceil\), all empirical flows have
  \textbf{population loss} at most \(D^{-A}\) at physical time \(D^T\).
  Both inclusions admit global solutions. Every full batch descent with
  step \(D^{-C_{\rm s}}\) has this accuracy at index
  \(\lfloor D^{C_{\rm s}+T}\rfloor\).
\item
  \textbf{Learning times.} In the uniform continuum, for fixed
  \(1/2<q<1\) and \(0<\theta<1\), the first normalized time with
  \(M\{u_i^2\ge q\}\ge\theta a_i\) is \(t_i+O(1)\). The same estimate
  holds for first simultaneous attainment within an exact tie. For a cut
  after a distinct date let \(I\) contain all lines through it. At times
  with diverging delay after that date and diverging time remaining to
  the next distinct date, requiring only the delay for the final cut, \[
   M_{\rm proj}=\sum_{i\in I}a_i\pi_i+\sum_{j\notin I}a_j\delta_0+o(1),
   \qquad \frac{\mathcal L}{\ell^2\mu^2}=\frac\beta2\sum_{j\notin I}a_j^2+o(1).
   \tag{V.6}
  \] The measure error is weak.
\end{enumerate}

The asymptotics are uniform over the indicated deterministic data and
population widths. Events may depend on the data. Dimension thresholds
may depend on \(c_1,c_2\) and time offsets also on \(q,\theta\). The
empirical assertions concern the specified finite times.

In particular one may split at every gap strictly greater than \(G\) if
the pieces qualify. Ties are allowed and cannot be split. Several pieces
may use (V.5). For weight diameter at most \(C/\log D\) it suffices in
(V.5) to have \(r\ge K(n,h)(1+C/(2a_-))^2\), hence also to have
\(r\ge K(n,h)(1+\kappa C/2)^2\). A radius bound about a common centre
gives twice that bound on the diameter. The last piece uses \(K(n,0)\).
Replacing \(h\) by \(k\) throughout is sufficient but can make (V.5)
vacuous.

The constant \(K\) is not explicit. There is no guarantee that a given
small \(k\) permits (V.5). We may enlarge \(G\) so that
\(G>\kappa\sqrt{k}\). Then a piece satisfying (V.5) has date spread at
most \(\kappa\sqrt{k}<G\). Split at every adjacent gap at least \(G\).
No piece of size at least three in any admissible partition can cross
such a gap, and splitting a pair leaves two admissible singletons. Thus
this split decides admissibility. Among the resulting pieces of spread
above \(\rho\), those of size three to six must satisfy (V.5), and those
of size at least seven are outside the criterion. Only lines in earlier
pieces count towards \(r\).

\subsection{Incoming blocks}

We use Appendix R Definition 4 in units with common new weight one. For
common weight \(a>0\), divide weights, masses and potentials by \(a\),
energy by \(a^2\) and multiply translated time by \(a\). The incoming
factors are unchanged.

Let \(d\ge0\) denote the number of old lines with weights \(a_l\ge1\).
There are \(n\) new lines and a reserve \(b\ge0\). All lines are
mutually orthogonal. Write \(\pi_l^{\rm o}\) for the old pole pairs and
identify the new closed unit ball with the hemisphere \(u=(x,y)\),
\(y=\sqrt{1-|x|^2}\). The origin denotes zero projection. With \(\nu\) a
positive measure on this ball invariant under each coordinate
reflection, put \[
\begin{aligned}
 N&=n+b,\qquad M_*=\sum_l a_l\pi_l^{\rm o}+\sum_i\pi_i+b\delta_0,
 &M&=\sum_l m_l\pi_l^{\rm o}+\nu,\\
 R&=\nu(1),\qquad \delta_l=m_l-a_l,
 &c&=R-N+\sum_l\delta_l .
\end{aligned}\tag{V.7}
\] Use projected dot products in the orthogonal sum, even for self
interaction. Set \[
\begin{aligned}
 J(z)&=\sqrt{1-z^2}+z\arcsin z-1,\qquad U(z)=\arcsin(z)/z,\quad U(0)=1,\\
 E&=\tfrac12\iint(1+J(X\cdot V))\,d(M-M_*)(X)\,d(M-M_*)(V),\\
 Q(x)&=\int J(x\cdot v)d\nu(v),\qquad f(x)=\sum_iJ(x_i)-Q(x),\\
 h(x)&=c-f(x),\qquad h_l^{\rm o}=c+\beta\delta_l,\\
 B_i&=\int v_i^2d\nu,\qquad F_i=1-B_i,\qquad
 D_i=f(e_i),\qquad H_i=\alpha-\int v_i\arcsin v_i\,d\nu .
\end{aligned}\tag{V.8}
\] Here \(h\) and \(h_l^{\rm o}\) are the potential on the new ball and
the old poles. Use the spherical gradient \(\nabla_s\) on the lift,
extending evenly across \(y=0\). Derivatives in \(x\) use the continuous
first derivatives up to the boundary.

Take independent standard normal labels \(g_i\) with joint law
\(\mathbb P\). An incoming block is an entire solution with bounded
total mass, positive differentiable \(m_l\) and measurable labelled
paths \(u(t,g),w(t,g)\) with
\(\nu_t=x(t,\cdot)_\#(w(t,\cdot)d\mathbb P)\). On a common set of full
probability the paths are differentiable with \(y,w>0\) at every finite
time. With \(p=x/y\) the equations are \[
\begin{gathered}
 \dot u=\nabla_s f,\qquad \dot x=(I-xx^T)\nabla f,\qquad
 \dot y=-y\,x\cdot\nabla f,\\
 (\log w)'=4(f(x)-c),\qquad (\log m_l)'=-4h_l^{\rm o}.
\end{gathered}\tag{V.9}
\] Dots and primes refer to normalized time. For \(\tau_i\ge0\) with
\(\min_i\tau_i=0\) put \(\lambda_i=e^{-\tau_i}\) and \(s=\max_i\tau_i\).
Require for some \(\gamma>0\) at \(-\infty\) and on the same set of
labels \[
\begin{gathered}
 m_l\to a_l,\qquad \nu\rightharpoonup N\delta_0,\qquad
 |c|+\max_i B_i=O(e^{\gamma t}),\qquad e^{-t}p_i(t,g)\to\lambda_i g_i,\\
 w(t,g)=N\exp\left(4\int_{-\infty}^t[f(v,x(v,g))-c(v)]\,dv\right).
\end{gathered}\tag{V.10}
\] The weight identity holds at every time. Weak convergence uses
continuous tests.

\textbf{Theorem 2.} For \(n\in\{3,4,5,6\}\) and \(0\le b_{\max}<\infty\)
there is a finite \(K=K(n,b_{\max})\ge1\) such that every incoming block
with \[
 0\le b\le b_{\max},\qquad d\ge K(1+s)^2
 \tag{V.11}
\] is successful. More precisely, as \(t\to+\infty\), \[
\begin{gathered}
 E(t)\to0,\qquad m_l(t)\to a_l,\qquad
 \nu(t)\rightharpoonup\sum_i\pi_i+b\delta_0,\qquad M(t)\rightharpoonup M_*,\\
 \|h(t)\|_{C^2}+\|f(t)\|_{C^2}\to0,\qquad
 h_l^{\rm o}(t)\to0,\qquad c(t)-D_i(t)\to0,\qquad D_i(t)\to0 .
\end{gathered}\tag{V.12}
\] The norms use the spherical lift. No upper bound on the old weights
or separation of the dates is required.

\textbf{Theorem 3.} For \(n\in\{3,4,5,6\}\) and arbitrary fixed block
data, put \(C(t)=\int_0^t c(v)\,dv\). Then (V.12) holds if \[
 \limsup_{T\to\infty}\left(\min_{0\le t\le T} C(t)+\tfrac\beta2\log T\right)=+\infty .
 \tag{V.13}
\] In particular a lower bound on \(C\) suffices.

\subsection{Energy and coordinate bounds}

Write \(\mathcal D=-E'\) and \(e=E(+\infty)\). We use the proofs of
Appendix Q Lemmas 2 to 4 in any fixed finite number of new coordinates.
For Appendix Q Lemma 2 the two extra axes in (Q.11) and the tensor
expansion in (Q.12) and (Q.13) work unchanged. The compactness argument
of Appendix Q Lemma 3 is unchanged, and Appendix R Lemma 6 gives
stationarity and survival directly. For Appendix Q Lemma 4 the sign
average in \(\partial_i Q/x_i\) leaves only nonnegative even monomials,
including the pure terms \(\int v_i^2U(x_iv_i)d\nu\), in every such
dimension. The scalar inequalities in (Q.17) are independent of
dimension. In particular with \(\Delta=\nu-\sum_i\pi_i\), \[
\begin{aligned}
 2E&=c^2+\beta\sum_l\delta_l^2+
 \sum_{m\ge1}\eta_m\left\|\int x^{\otimes 2m}d\Delta\right\|^2\\
 &=\int h\,d\nu+\sum_l\delta_l h_l^{\rm o}+\sum_i(D_i-c)-bc,\\
 \mathcal D&=\int(4h^2+|\nabla_s f|^2)d\nu+4\sum_l m_l(h_l^{\rm o})^2,\\
 J(z)&=\sum_{m\ge1}\eta_m z^{2m},\qquad
 \eta_m=\frac{\binom{2m-2}{m-1}}{4^{m-1}(2m-1)2m}.
\end{aligned}\tag{V.14}
\] The incoming energy is \(n\beta/2\). Consequently \(e\) exists and
the integral of \(\mathcal D\) over the whole line is at most
\(n\beta/2\). If \(e=0\), at every weak limit at \(+\infty\) the second
and fourth moments of each new coordinate are both one. Thus
\(x_i^2(1-x_i^2)=0\) almost everywhere for each \(i\). The ball
constraint, reflections and second moments give the unit pole pairs, and
\(c=\delta_l=0\) leaves mass \(b\) at zero. Compactness and lifted
continuity from Appendix Q Lemmas 2 and 3 give (V.12).

Use \(K_0\) for a bound which can increase. In uniform estimates the
constants depend only on \(n,b_{\max}\) and any indicated test
parameters. For fixed data we indicate where dependence on the solution
is allowed. Set \(k_0=\alpha/\beta\). By (V.14), including its degree
two term, and Appendix Q Lemma 4, \[
 c^2+\beta\sum_l\delta_l^2\le n\beta,\qquad
 \tfrac12\sum_i(B_i-1)^2\le n\beta,\qquad
 F_i\le D_i/\beta\le H_i/\alpha .
 \tag{V.15}
\] Thus \(\sum_i B_i\le K_0\). Since \(0\le J(z)\le\beta z^2\), we have
\(|f(x)|\le K_0|x|^2\) and \(\int |f|d\nu\le K_0\). The lifted
\(C^{2,1}\) norm of \(f\) is bounded uniformly. Indeed for \(|v|\le1/2\)
the kernel \(J(x\cdot v)\) through three lifted derivatives costs
\(O(|v|^2)\) by its series. For \(|v|>1/2\) the mass is at most
\(4\sum_i B_i\) and the lifted kernel bound of Appendix Q Lemma 2
applies.

For a nonzero component Appendix Q Lemma 4 gives \[
 (\log|p_j|)'=\partial_j f/x_j\le F_j+\beta x_j^2,\qquad
 |(\log|p_j|)'|\le K_0 .
 \tag{V.16}
\] For the absolute bound write the rate as \(\dot x_j/x_j-\dot y/y\).
Each numerator vanishes on the corresponding face by reflection and is
uniformly \(C^{1,1}\) on the full sphere. In charts using the vanishing
coordinate, the quotient is the average of a first derivative along the
segment from the face. This gives a uniform Lipschitz bound for the
extended rate by a finite cover, including near intersections of faces.
Signs and zero components are preserved by uniqueness for the spherical
velocity.

For fixed data the state approaches its compact set of subsequential
limits at \(+\infty\). At each such limit Appendix Q Lemma 3 gives
\(f=c\) and \(\nabla_s f=0\) on the support, with \[
 m_l=a_l-c/\beta,\qquad R=N+(1+d/\beta)c,\qquad
 \sum_i D_i=Nc+2e,\qquad c\le\beta^2/2 .
 \tag{V.17}
\] Indeed
\(Rc=\int f\,d\nu\le\beta\sum_i B_i-\tfrac12\sum_i B_i^2\le n\beta^2/2\)
by the quadratic term of \(Q\), and \(R\ge n\) if \(c\ge0\). For \(a>0\)
define \[
\begin{gathered}
 G_i(t)=\int_0^t(D_i-c),\qquad r_i(t)=\max_{0\le v\le t}G_i(v),\\
 M_t=\max_i r_i(t),\qquad b_{ij}^{a}(t)=\max_{0\le v\le t}(r_j(v)-a r_i(v)).
\end{gathered}\tag{V.18}
\] The leads \(b_{ij}^{a}\) are nonnegative by the value at zero and
nonincreasing in \(a\) since \(r_i\ge0\). Here and below integrals of
time dependent quantities without a differential use time as variable.
By (V.17) and continuity, \(\sum_i(D_i-c)-bc\to2e\), so for fixed data
\[
 \sum_iG_i(t)=2et+bC(t)+o(t).
 \tag{V.19}
\]

\subsection{A comparison at stationary points}

\textbf{Lemma 4.} At every limit in (V.17), \[
 H_i\ge k_0c .
 \tag{V.20}
\] Equality requires mass \(1-c/\beta\) on pair \(i\) and all remaining
mass on \(v_i=0\).

\textbf{Proof.} Put \(L(u)=k_0J(u)-u\arcsin u\) and
\(l_0=k_0/2-1>1/(2\sqrt2)\), using \(\pi<22/7\). Both this bound and
\(\pi>157/50\) used below follow by bounding each arctangent in
\(\pi/4=\arctan(1/2)+\arctan(1/3)\) between the first four and first
five terms of its alternating series. We first show \[
 l_0 u^2\sqrt{1-u^2}\le L(u)\le l_0u^2 .
 \tag{V.21}
\] In \(L(u)/u^2=l_0-\sum_{m\ge1}a'_m u^{2m}\) the coefficients
\(a'_m=(2m+2-k_0)\eta_{m+1}\) are positive and sum to \(l_0\) since
\(L(1)=0\). Their ratios to the coefficients of \(1-\sqrt{1-z}\) at
\(z^m\) are \((1-k_0/(2m+2))(2m-1)/(2m+1)\), increasing in \(m\). After
normalization this decreases the mean of \(z^m\) for \(0\le z\le1\).
Indeed the covariance of the ratios and \(z^m\) under the latter
coefficients is nonpositive by pairing the differences at two
independent indices. This proves (V.21).

For \(u,w\ge0\) with \(u+w\le1\) let bars denote averages at \(u\pm w\).
We claim \[
 k_0(\overline J-J(u))\ge \tfrac w2(\arcsin(u+w)-\arcsin(u-w)).
 \tag{V.22}
\] For \(w>0\) divide by \(w^2\) and integrate \(J''\) twice on the left
and once on the right. The respective weights are \(k_0(1-z)\) and \(1\)
on \([0,1]\) against the density \[
 A(z)=\tfrac12\sum_{\pm}(1-(u\pm wz)^2)^{-1/2}.
 \tag{V.23}
\] The normalized mean of \(z\) increases weakly with \(w\). Indeed the
binomial series gives a sum of nonnegative multiples of \((wz)^{2m}\),
with individual means \((2m+1)/(2m+2)\) increasing in \(m\). Increasing
\(w\) reweights these terms by increasing factors, giving the assertion
by the same covariance identity. At \(w=1-u\) the ratio to
\((1-z^2)^{-1/2}\) is proportional to \[
 \sqrt{\frac{1+z}{1+qz}}+\sqrt{\frac{1-z}{1-qz}},\qquad q=\frac{1-u}{1+u}.
 \tag{V.24}
\] The derivative of the displayed sum in (V.24) is \((1-q)/2\) times
the difference of \((1+z)^{-1/2}(1+qz)^{-3/2}\) and
\((1-z)^{-1/2}(1-qz)^{-3/2}\), hence nonpositive. Thus the mean is at
most \(1/\alpha=1-1/k_0\), the mean for \((1-z^2)^{-1/2}\). The endpoint
singularities are integrable and the series passes to the endpoint by
monotone convergence. This proves (V.22), trivially also for \(w=0\).

If coordinate \(i\) is absent then \(H_i=\alpha>k_0c\) by (V.17).
Otherwise choose a support point maximizing \(x_i=r>0\) and put
\(t=r^2\). For a source with \(v=|v_i|\le r\) take \(u=rv\) and \(w\)
the absolute value of the remaining dot product. Cauchy-Schwarz gives
\(u+w\le1\). Average over the sign of coordinate \(i\), using evenness
of \(L\) and oddness of arcsine. With \(A_\pm=\arcsin(u\pm w)\) and
\(\bar A=(A_++A_-)/2\), the source contribution satisfies \[
\begin{aligned}
 (v/r)\bar A+\overline L
 &=(1-t)(v/r)\bar A+k_0\overline J-w(A_+-A_-)/2\\
 &\ge(1-t)(v/r)\arcsin(rv)+k_0J(rv)\ge v\arcsin v .
\end{aligned}\tag{V.25}
\] The first inequality uses (V.22) and \(\bar A\ge\arcsin u\) by the
odd power series. For the second, the difference is
\(L(rv)-v^2[U(v)-U(rv)]\). The bracket increases with \(v\) by the
series. At \(v=r\) we have \[
 U(\sqrt t)-U(t)
 \le\log\frac{1+\sqrt{1-t^2}}{1+\sqrt{1-t}}
 \le\frac{\sqrt{1-t^2}-\sqrt{1-t}}{1+\sqrt{1-t}}
 \le\frac{t\sqrt{1-t^2}}{2\sqrt2}.
 \tag{V.26}
\] Indeed \((U(\sqrt z))'=[(1-z)^{-1/2}-U(\sqrt z)]/(2z)\) is at most
\(1/[2\sqrt{1-z}(1+\sqrt{1-z})]\). Integrate from \(t^2\) to \(t\). For
the last inequality rationalize and use
\((1+\sqrt{1+t})\sqrt{1+t}(1+\sqrt{1-t})\ge2\sqrt2\), since
\((1+t)(1+\sqrt{1-t})^2\ge(1+t)(2-t)\ge2\). Now (V.21) gives (V.25),
including the endpoints by continuity.

On support \(\chi=x\cdot\nabla f=\partial_i f/r\) by (V.9) and
stationarity, also in the interior where both vanish. In
\(k_0c=\chi+\sum_j L(x_j)-\int L(x\cdot v)d\nu\) use (V.25) on the
subtracted terms from \(\chi\) and the integral, and (V.21) on the other
teacher coordinates. This gives \[
 k_0c+\int v_i\arcsin v_i\,d\nu
 \le (1-t)U(\sqrt t)+k_0J(\sqrt t)+l_0(1-t).
 \tag{V.27}
\] The right side increases strictly to \(\alpha\), its derivative on
\((0,1)\) being \((1-t)(U(\sqrt t))'+l_0(U(\sqrt t)-1)\). Thus equality
requires \(r=1\). Then \(D_i=c\) and \(H_i-k_0c=\int L(v_i)d\nu\). By
(V.21) only \(|v_i|=0,1\) are possible at equality and \(D_i=c\) fixes
the pair mass. \(\square\)

\textbf{Lemma 5.} Let \(0\le\psi(v_i^2)\le1\) be continuous, zero near
\(v_i=0\) and one near \(|v_i|=1\). If \(\int\psi\,d\nu\le1/2\), then
\(H_i-k_0c\) has a uniform positive lower bound for all sufficiently
large \(d\) and sufficiently small \(\mathcal D\), with
\(b\le b_{\max}\). For fixed data the same conclusion holds on a
sufficiently late tail with constants allowed to depend on the solution.

\textbf{Proof.} For fixed data use (V.17), Lemma 4 and compactness,
since \(1-c/\beta\ge1-\beta/2>1/2\) at a limit. For the uniform
assertion at most \(4n\) old masses can be below \(1/2\) by (V.15). Sum
\(c^2\le2(h_l^{\rm o})^2+2\beta^2\delta_l^2\) over the others to obtain
\[
 d c^2\le K_0(1+\mathcal D)\qquad(d\ge8n+1).
 \tag{V.28}
\] On any sequence with \(d\to\infty\) and \(\mathcal D\to0\), we
therefore have \(c\to0\).

Pass to a weak limit \(\sigma\) of \(|v|^2d\nu\) in polar coordinates
\((r,\theta)\in[0,1]\times\mathbb S^{n-1}\), using (V.15). The kernel
\(J(rx\cdot\theta)/r^2\) extends at zero as \((x\cdot\theta)^2/2\)
through two lifted test derivatives by (V.14). Away from zero use
Appendix Q Lemma 2. Thus the fields converge in lifted \(C^2\) by
compactness, and the Euclidean first derivatives converge as well by the
continuous divided kernel derivative. At positive radius let \(\nu_+\)
be the image of \(r^{-2}d\sigma\) there. It has finite second moment. By
(V.14) with cutoffs away from zero its nonzero support consists of
critical zeros of the limiting \(f\).

By reflections the part at zero adds \(\tfrac12\sum_j b'_j x_j^2\) to
\(Q\), where \(b'_j=\int_{r=0}\theta_j^2d\sigma\). It adds \(b'_j\) to
both \(B_j\) and \(\alpha-H_j\) by continuity of the divided integrands.
Near the origin \(\partial_j f=F_j x_j+O(|x|^3)\) uniformly by the
series and reflections. Thus \[
 \frac{|\nabla_s f(r\theta)|^2}{r^2}
 =\frac{|\nabla f|^2-(x\cdot\nabla f)^2}{r^2}
 =\sum_j F_j^2\theta_j^2+O(r^2).
 \tag{V.29}
\] These quotients extended to zero converge uniformly, by the expansion
and convergence away from zero. Their integrals against the weighted
measures tend to zero by (V.14), so \(b'_j F_j^2=0\) in the limit. If
\(b'_i>0\), then \(F_i=0\) and \(H_i-\alpha F_i\ge(\alpha-1)b'_i>0\)
since \(U\le\alpha\).

It remains to consider \(b'_i=0\). If the coordinate is absent from
\(\nu_+\) then \(H_i=\alpha\). Otherwise its positive maximum on the
support is attained away from zero. The proof of Lemma 4 applies with
\(c=0\) and \(\nu_+\), since all source integrands in the comparison are
\(O(|v|^2)\) for fixed positive maximum. The extra quadratic source
contributes zero to \(\partial_i Q\) and adds \(l_0\sum_j b'_j x_j^2\)
to the subtracted source term in (V.27). Thus \(H_i\ge0\) with equality
requiring a unit pair. This is impossible since \(\psi/r^2\) extends by
zero and the cutoff mass is at most \(1/2\). A sequence with \(d\ge j\),
\(\mathcal D\le1/j\) and \(H_i-k_0c\le1/j\) would contradict this strict
inequality. \(\square\)

\subsection{Mass near a pole}

Put \[
 \varphi_i(z)=1-\int v_i^2\frac{U(zv_i)}{U(z)}d\nu,\qquad
 V_i=\int v_i^2(1-v_i^2)d\nu .
 \tag{V.30}
\] In particular \(\varphi_i(1)=H_i/\alpha\) and \(\varphi_i(z)\ge F_i\)
on \([0,1]\).

\textbf{Lemma 6.} There exist \(z_0<1\), \(K_1<\infty\) and a bounded
differentiable function \(A_i\) along the flow such that for
\(z_0\le z\le1\), \[
 \varphi_i(z)\ge D_i/\beta,\qquad
 \varphi_i(z)\ge c/\beta+A_i'-K_1\mathcal D .
 \tag{V.31}
\] The bounds are uniform at all times for sufficiently large \(d\) and
\(b\le b_{\max}\). For arbitrary fixed data they hold on a sufficiently
late tail with constants allowed to depend on the solution.

\textbf{Proof.} Choose a smooth cutoff \(\psi(v_i^2)\) as in Lemma 5
supported in a cap \(v_i^2>1-\delta\) with \(0<\delta<1/2\). Write
\(m=\int\psi\,d\nu\) and \(A_i=A(m)\), where \(A'(m)=1/(4\beta m)\) for
\(m\ge1/2\) and the derivative is cut off smoothly to zero for
\(m\le1/4\). The cap mass is at most \(2B_i\), so \(A_i\) is bounded. By
(V.9), \[
 m'=4\int\psi(f-c)d\nu+\int\nabla_s\psi\cdot\nabla_s f\,d\nu,
 \qquad |m'|\le K_\psi\sqrt{\mathcal D}.
 \tag{V.32}
\] If \(m\ge1/2\), then \[
 |A_i'-(D_i-c)/\beta|
 \le K_2\int_{\rm cap}(1-v_i^2)d\nu+K_\psi\sqrt{V_i\mathcal D}.
 \tag{V.33}
\] Indeed the lifted gradient vanishes at the poles by reflections, so
\(|f(v)-D_i|\le K_0(1-v_i^2)\) by the lifted Hessian bound. Thus \(K_2\)
is independent of cap size. The support of \(\nabla_s\psi\) has mass at
most \(K_\psi V_i\) since \(v_i^2(1-v_i^2)\) is bounded below there.
This gives the other term by Cauchy-Schwarz.

For \(0\le v\le1\) put \(B_z(v)=J(v)/(\beta v^2)-U(zv)/U(z)\) by
continuity at zero. At \(z=1\) it is positive for \(v<1\) by (V.21) and
\(B_1(0)=1/(2\beta)-1/\alpha>0\). Also \(B_z(1)=0\) and
\(-\partial_v B_z(v)\to+\infty\) as \(v,z\to1\) from below, since the
first term has bounded derivative there and \(U'(zv)\to+\infty\).
Integrating back from one, choose the cap small enough and \(z_0\) close
enough to one that \(v^2B_z(v)\ge(2K_2+1)(1-v^2)\) on the cap for
\(z\ge z_0\). On the remaining closed interval \(B_z\) has a positive
lower bound after increasing \(z_0\). Hence for some \(\eta>0\), \[
 \varphi_i(z)-D_i/\beta=\int v_i^2 B_z(|v_i|)d\nu
 \ge 2K_2\int_{\rm cap}(1-v_i^2)d\nu+\eta V_i .
 \tag{V.34}
\] This gives the first assertion everywhere. For \(m\ge1/2\) absorb the
last term of (V.33) by \(\eta V_i+K_1\mathcal D\) to obtain the second.

For \(m\le1/2\) use Lemma 5. As \(z\to1\),
\(\varphi_i(z)\to H_i/\alpha\) uniformly by (V.15) and uniform
continuity of \(U\). Thus for \(z_0\) sufficiently near one,
\(\varphi_i(z)-c/\beta\) has positive slack at sufficiently small
dissipation in the stated regimes. By (V.32) this covers \(A_i'\) on
decreasing the dissipation threshold. Above the threshold enlarge
\(K_1\) using boundedness of \(\varphi_i,c\) and (V.32). \(\square\)

The integral of \(A_i'-K_1\mathcal D\) over any interval is bounded
below by a constant independent of its length. For fixed data the part
of \([0,\infty)\) before the tail costs at most another constant in the
integrated second inequality, by (V.15), (V.30) and boundedness of
\(A_i\). These bounds apply also to varying \(z\ge z_0\).

\subsection{Running maxima on initial intervals}

\textbf{Lemma 7.} Put \(a=157/100\) and \(\xi=57/25\), so \(1<a<\alpha\)
and \(\xi<4\beta\) by \(\pi>157/50\). Let \(r_i\) be at most six
continuous nondecreasing functions on \([0,T]\) starting at zero, with
\(M_t,b_{ij}^a(t)\) as in (V.18). If for a common \(B\ge0\) \[
 \xi r_i(t)\le\sum_{j\ne i} b_{ij}^a(t)+B
 \qquad(0\le t\le T,\ \text{all }i),
 \tag{V.35}
\] then \(M_T\le K_3 B\) for an absolute constant \(K_3\).

\textbf{Proof.} Add zero functions to make six. Their rows are automatic
and the extra leads in the other rows vanish. At any \(t\le T\) order
the values \(x_i=r_i(t)\) so that \(M=x_1\ge\cdots\ge x_6=h\), permuting
the whole histories. Put \(A_k=\sum_{i\le k}x_i\). Bounds on ordered
values proved for arbitrary \(t\) apply at each earlier time with the
order taken there. All constants in \(O(B)\) below are absolute, since
we use only a fixed finite number of steps.

For the first \(m\) indices put \(E_0=A_6-A_m\). Suppose that for all
distinct \(i,j\le m\) and \(0\le v\le t\), \[
 r_j(v)-a r_i(v)\le q r_j(v)+u E_0+O(B),
 \qquad 0<q\le1,\quad u\ge0 .
 \tag{V.36}
\] We can always take \(q=1,u=0\). For \(i<j\le m\) we claim \[
 b_{ij}^a(t)+b_{ji}^a(t)\le c_q x_i+2u E_0+O(B),
 \qquad c_q=q+(1-q)q/a .
 \tag{V.37}
\] Call the earlier maximum \(P\) and the later \(Q\), breaking ties
arbitrarily. If \(y\) is the value of the leading coordinate at the
earlier maximum, then \(P\le qy+u E_0+O(B)\). This coordinate is
subtracted with factor \(a\) at the later maximum and has value at least
\(y\) there. Either coordinate ends at most at \(x_i\), so
\(Q\le x_i-a y\) and by (V.36) also \(Q\le q x_i+u E_0+O(B)\). Thus
\(P+Q\le(q/a)x_i+(1-q/a)Q+u E_0+O(B)\). Since \(0\le1-q/a\le1\),
substitution gives (V.37) in either order.

Sum (V.35) over the first \(k\le m\) rows. The internal pairs in (V.37)
use \(\sum_{i<j\le k}x_i=\sum_{l<k} A_l\) and cost \(k(k-1)u E_0\)
besides this term and the error. The next \(m-k\) indices contribute at
most \(kq(A_m-A_k)+k(m-k)u E_0+O(B)\) by (V.36) and monotonicity, and
the rest at most \(k E_0\). Hence \[
\begin{aligned}
 (\xi+kq) A_k&\le c_q\sum_{l<k}A_l+kZ+O(B),
 &Z&=q A_m+[1+(m-1)u]E_0,\\
 d_k&=\frac{k+c_q\sum_{l<k}d_l}{\xi+kq},
 &P_k&=(1-qd_k)(\xi+q).
\end{aligned}\tag{V.38}
\] Induction gives \(A_k\le d_k Z+O(B)\) and the first row gives
\(Z\ge(\xi+q)M-O(B)\). Whenever \(P_k>0\) we therefore have
\(q(A_m-A_k)+[1+(m-1)u]E_0=Z-q A_k\ge P_k M-O(B)\).

Here are rational bounds for (V.38). Decimals denote rationals. The
entries \(U_j\) bound \(10^5 d_j\) from above and the last column bounds
\(P_k/D\) strictly from below, with \(k\) the last index filled.

\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.0600}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1300}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1300}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1300}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1300}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1300}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1400}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\(q\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(U_1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(U_2\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(U_3\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(U_4\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(U_5\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(D\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(P_k/D>\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(1\) & 30488 & 53853 & 72792 & 88716 & & \(1\) & 0.37 \\*
\(1-0.37a\) & 37050 & 70962 & 102343 & 131630 & 159150 & \(1+4a\) &
0.12 \\*
\(1-0.12a\) & 32346 & 58773 & 81197 & 100723 & 118049 & \(q\) & 0.15 \\*
\(1-0.15a\) & 32847 & 60089 & 83461 & 103988 & 122329 & \(q\) & 0.25 \\*
\(1-0.25a\) & 34633 & 64750 & 91522 & 115705 & 137816 & \(q\) & 0.50 \\
\end{longtable}
\endgroup

Indeed in each row \((\xi+jq)U_j\ge10^5 j+c_q\sum_{l<j}U_l\) and
\((10^5-qU_k)(\xi+q)>10^5 D\) times the last entry. In particular every
\(P_k\) used is positive.

Take \(m=6,q=1,u=0,k=4\). The first bound gives
\(x_5+x_6\ge0.37M-O(B)\). Thus at every \(v\le t\) the sum of any two
records is at least \(0.37 M_v-O(B)\). Now take \(m=5\) and pair each
\(i\le5\) with the index sixth at \(t\). Since \(r_6(v)\le h\), we have
\(r_i(v)\ge0.37 r_j(v)-h-O(B)\) for every \(j\le5\). This proves (V.36)
with \(q=1-0.37a,u=a,E_0=h\). Taking \(k=5\) gives
\((1+4a)h\ge P_5 M-O(B)\), hence \(h\ge0.12M-O(B)\).

Whenever \(h\ge pM-O(B)\) holds on all initial intervals,
\(r_i(v)\ge p M_v-O(B)\) for every \(i,v\). Thus (V.36) holds with
\(m=6,q=1-ap,u=0\) when \(q>0\). Taking \(k=5\) gives
\(qh\ge P_5 M-O(B)\). The last three rows successively give
\(p=0.15,0.25,0.50\) on all initial intervals. Finally apply (V.36) with
\(p=1/2\) at the maximizing times in the first row of (V.35). This gives
\(\xi M\le5(1-a/2)M+O(B)\). Since \(5(1-a/2)=43/40<\xi\), the assertion
follows at \(t=T\). \(\square\)

\subsection{Rows near a pole on a prescribed interval}

For \(p>0\) define \(W\) by \[
 \frac{dW}{d\log p}=\frac1{U(z)},\qquad z=\frac p{\sqrt{1+p^2}},
 \qquad W(p)-\log p\to0\quad(p\downarrow0).
 \tag{V.39}
\] This exists since \(U(z)-1=O(p^2)\) at zero. The derivative lies in
\([1/\alpha,1]\), so \(W\le\log p\) and \(W\) increases to infinity. For
\(p\ge1\) we have \(\log p=\alpha W(p)+O(1)\). Indeed
\(\arcsin z=\arctan p\) gives \(U(z)=\alpha+O(1/p)\), so
\(1-\alpha/U(z)\) is integrable against \(dp/p\) there.

For \(p_i>0\) put \(q=|p_{-i}|/\sqrt{1+p_i^2}\), where \(p_{-i}\) omits
coordinate \(i\). Deleting the other components before normalizing
\((p,1)\) changes the unit vector by at most \(2q\). On the positive
\(i\)-axis put \(z=p_i/\sqrt{1+p_i^2}\). Differentiating (V.8) gives
\(\partial_i f(ze_i)/z=U(z)-\int v_i^2 U(zv_i)d\nu=U(z)\varphi_i(z)\) by
(V.30), which is the rate in (V.16). The Lipschitz bound after (V.16)
therefore gives \[
 (W(p_i))'=\varphi_i(z)+O(q).
 \tag{V.40}
\]

Work in either regime of Lemma 6. Fix \(0<\epsilon\le1\). By the lifted
Hessian bound and criticality at the pole,
\(|f(x)-D_i|\le C_*(1-x_i^2)\le C_*(p_i^{-2}+q^2)\) with a constant
uniform in the large-\(d\) regime. Choose \(W_0=W_0(\epsilon)>0\)
independently of \(T\) so that \(W(p_i)\ge W_0\) implies \(z\ge z_0\)
and \(C_*p_i^{-2}\le\epsilon/2\). Then take \(T\) sufficiently large
that \(C_*T^{-4}\le\epsilon/2\). Thus \(q\le T^{-2}\) suffices for the
remaining error.

\textbf{Lemma 8.} Choose \(u_i\in[0,T]\) and \(L_i\) satisfying \[
 L_i\ge\max_{u_i\le v\le T}[-(C(v)-C(u_i))/\beta].
 \tag{V.41}
\] There are positive constants \(K_4,K_5,K_6\) independent of
\(T,\epsilon,u_i,L_i\) and the endpoint \(t\), uniform in the
large-\(d\) regime and allowed to depend on the solution for fixed data,
such that for every sufficiently large \(T\) (depending on \(\epsilon\))
the following holds for every \(u_i\le t\le T\). Consider any measurable
subset of the common full-probability set in (V.9) and (V.10) whose
labels have \(p_i(u_i)>0\) and satisfy \[
 W(p_i(u_i))\ge W_0+K_4+L_i,\qquad
 |p_j(u_i)|\le\Delta_j(t):=T^{-4}
       \exp\{-b_{ij}^{\alpha}(t)/\beta-K_5(1+u_i)\}\quad(j\ne i).
 \tag{V.42}
\] Throughout \([u_i,t]\) these labels have \(W(p_i)\ge W_0\) and
\(q\le T^{-2}\). If their weighted mass at \(u_i\) is at least
\(\exp(-\sum_{j\ne i}b_{ij}^{\alpha}(t)/\beta-B_0)\) with \(B_0\ge0\),
then \[
 4\beta r_i(t)\le\sum_{j\ne i}b_{ij}^{\alpha}(t)
 +\beta\left(B_0+4\epsilon t+\log^+\sup_{[0,T]}R\right)+K_6(1+u_i).
 \tag{V.43}
\] Here \(\log^+v=\max(0,\log v)\). The same inequality holds for
\(0\le t<u_i\) without a mass assumption.

\textbf{Proof.} Fix the field and the endpoint \(t\). Work on the common
set of labels in (V.10). Since \(L_i\ge0\) and all leads are
nonnegative, the two bounds start strict for \(K_4,K_5>0\) and \(T\)
sufficiently large. Up to and including first contact with either
boundary, \(\int_{u_i}^v q\le1/T\) for \(v\le t\). By (V.40) and the
integrated second bound in (V.31), \[
 W(p_i(v))\ge W(p_i(u_i))+(C(v)-C(u_i))/\beta-O(1).
 \tag{V.44}
\] Choose \(K_4\) larger than this loss by one. Then (V.41) keeps
\(W(p_i(v))>W_0>0\), so \(p_i(v)>1\).

For each such \(v\) choose \(w\) maximizing \(G_i\) on \([u_i,v]\).
Integrate the first bound of (V.31) to \(w\) and the second from \(w\)
to \(v\) along the same path. Since \(G_i(w)\ge G_i(u_i)\) and the
records before \(u_i\) cost \(O(u_i)\) by (V.15),
\(G_i(w)-G_i(u_i)\ge r_i(v)-O(u_i)\). Thus \[
\begin{aligned}
 W(p_i(v))&\ge W(p_i(u_i))+
 [C(v)-C(u_i)+G_i(w)-G_i(u_i)]/\beta-O(1),\\
 \log p_i(v)&\ge \alpha L_i+
 \alpha[C(v)-C(u_i)+r_i(v)]/\beta-K_7(1+u_i).
\end{aligned}\tag{V.45}
\] The second line uses (V.42) and the estimate after (V.39) only where
\(p_i(v)>1\). For \(j\ne i\), use \(|x_j|\le q\) and (V.15), (V.16) to
get \[
 \log\frac{|p_j(v)|}{|p_j(u_i)|}
 \le [G_j(v)+C(v)-C(u_i)]/\beta+K_7(1+u_i)+\beta T^{-3}
 \tag{V.46}
\] when nonzero, absorbing \(-G_j(u_i)/\beta\) in the error. A zero
stays zero. Subtract the second line of (V.45) and use (V.42). The log
of \(|p_j(v)|/\sqrt{1+p_i(v)^2}\) is at most \[
\begin{aligned}
 &-4\log T-(K_5-2K_7)(1+u_i)+\beta T^{-3}\\
 &\quad+[G_j(v)-\alpha r_i(v)-b_{ij}^{\alpha}(t)]/\beta
 -(\alpha-1)[C(v)-C(u_i)]/\beta-\alpha L_i .
\end{aligned}\tag{V.47}
\] The first bracket in the second line is nonpositive since
\(G_j(v)\le r_j(v)\) and \(v\le t\). The remaining two terms sum to at
most \(-L_i\) by (V.41). Taking \(K_5>2K_7\) and then \(T\) large gives
\(q<T^{-2}\) even after taking the Euclidean norm. By continuity neither
boundary is reached.

For this same set with initial weighted mass \(m_Q\) at \(u_i\), (V.9)
gives \[
 R(v)\ge m_Q\exp\{4[G_i(v)-G_i(u_i)]-4\epsilon(v-u_i)\}
 \qquad(u_i\le v\le t).
 \tag{V.48}
\] Take logarithms, use the mass lower bound and maximize over
\(u_i\le v\le t\), using \(v-u_i\le t\). The initial value \(G_i(u_i)\)
and every record before \(u_i\) cost \(O(u_i)\) by (V.15). This proves
(V.43), including the early endpoints on enlarging \(K_6\). \(\square\)

In (V.42) the factor \(T^{-4}\) is common to all endpoints. The leads
\(b_{ij}^{\alpha}(t)\) use only the interval ending at \(t\). We may
choose a new set of labels for each such interval since the field always
uses the entire law.

\subsection{Gaussian labels and the cumulative excess}

We give the estimates needed to use Lemma 8 with a common error. First,
for \(z_j(t)=\lambda_j|g_j|e^t\), \[
 |p_j(t)|\le2z_j(t)\quad(z_j(t)\le1/2),\qquad
 |x_j(t)|\le2z_j(t)\quad\text{at all times}.
 \tag{V.49}
\] Indeed for a nonzero component, up to first contact with \(2z_j\) the
incoming limit and (V.16) give
\(\log(|p_j|/z_j)\le4\beta\int_{-\infty}^t z_j^2=2\beta z_j(t)^2\). This
excludes contact while \(z_j\le1/2\). Afterwards use \(|x_j|\le1\). We
may omit the null set of labels with a zero coordinate.

\textbf{Lemma 9.} Uniformly over the incoming blocks with
\(b\le b_{\max}\), \[
 \int_{-\infty}^0 |c|\le K_8,\qquad
 R(t)\le K_8,\qquad B_i(t)\le K_8 e^{2(t-\tau_i)}\quad(t\le0).
 \tag{V.50}
\] For sufficiently large \(d\) and \(0\le u\le t\le d\), \[
 \int_0^d c^2\le K_9,\qquad m_l(t)\ge m_*>0,\qquad
 C(t)-C(u)\ge-K_9,\qquad R(t)\le K_9(1+t).
 \tag{V.51}
\] If \(s\le d\) and \(u_i=\tau_i-\log(1+\tau_i)\), then \[
 0\le u_i\le\tau_i,\qquad \int_{-\infty}^{u_i} B_i\le K_{10}.
 \tag{V.52}
\]

\textbf{Proof.} By (V.49) and the quadratic bound for \(f\), the
integral of \(|f(x(t,g))|\) up to \(-\log(2+|g|)-1\) is bounded
uniformly. From there to zero use bounded \(f\). Thus for \(t\le0\), \[
 |\log(w(t,g)/N)|\le K_0(1+\log(2+|g|))+4\int_{-\infty}^t |c|.
 \tag{V.53}
\] Up to a first time on this half-line with \(\int_{-\infty}^t|c|=1\),
this bounds \(w\) by a fixed polynomial in \(2+|g|\). The argument
starts for each solution by (V.10). Gaussian integration and (V.49) give
the bounds on \(R,B_i\) in (V.50) up to this time and
\(|\int f\,d\nu|\le K_0 e^{2t}\). Put \(Y^2=c^2+\beta\sum_l\delta_l^2\).
From \(c'=R'+\sum_l m_l'\) and (V.9), \[
 (Y^2)'=8c\int f\,d\nu-8Rc^2-8\sum_l m_l(h_l^{\rm o})^2 .
 \tag{V.54}
\] Differentiate \(\sqrt{Y^2+\eta^2}\), integrate from \(-\infty\) and
let \(\eta\downarrow0\). This gives
\(Y(t)\le4\int_{-\infty}^t|\int f\,d\nu|\le K_0 e^{2t}\). Hence
\(\int_{-\infty}^t |c|\le K_0e^{2t}\) up to the first contact, excluding
it before a common fixed negative time. On the remaining bounded
interval use (V.15). Reapplying (V.53) with the resulting integral bound
proves (V.50).

Integrate (V.28) through \(d\) and use (V.14) to obtain the first bound
of (V.51). Whenever \(m_l<1/2\), (V.9) gives
\((\log m_l)'\ge2\beta-4c\). Start at the last crossing of \(1/2\),
which exists if needed by (V.10). The possible loss before zero is at
most \(4K_8\). On any positive time portion of length \(v\) through
\(d\) the loss is at most \(4\sqrt{K_9v}-2\beta v\), bounded above
independently of \(v\). This proves the uniform lower bound. Thus by
(V.15) and the mean value theorem
\(\sum_l|\log(m_l/a_l)|\le\sqrt{dn}/\min(1,m_*)\). Summing the log
equations using (V.7) gives \[
 (d+\beta)(C(t)-C(u))=\beta\int_u^t(R-N)
          -\tfrac14\sum_l\log(m_l(t)/m_l(u)).
 \tag{V.55}
\] As \(R\ge0\) and \(t-u\le d\), this proves the asserted lower bound
on every subinterval. Variation of constants in \(R'+4cR=4\int f\,d\nu\)
now uses multipliers at most \(e^{4K_9}\). The bound on \(\int|f|d\nu\)
and (V.50) give the last assertion of (V.51), enlarging \(K_9\).
Independently (V.7), (V.15) give \(R\le N+K_0(1+\sqrt d)\) at all times.

For \(0\le t\le u_i\), (V.53), (V.50) and the bounded log weight rate
give \(w(t,g)\le K_0(2+|g|)^{K_0} e^{K_0t}\). Outside
\(|g|\le K_{11}\sqrt{1+t}\) take \(K_{11}\) large enough that
\(e^{K_0t}\le e^{|g|^2/4}\). The integral of \(|g|^2w\) there against
\(\mathbb P\) is bounded uniformly. Inside it is at most
\(K_{11}^2(1+t)R(t)\). For the bounded values of \(d\) outside (V.51),
the estimate \(R\le N+K_0(1+\sqrt d)\) above also gives
\(R(t)\le K_0(1+t)\) after increasing \(K_0\). Thus by (V.49) and the
mass bound in either case, \[
 B_i(t)\le K_0(1+t)^2e^{2(t-\tau_i)} .
 \tag{V.56}
\] Its integral through \(u_i\) from zero is at most
\(K_0(1+u_i)^2e^{2(u_i-\tau_i)}/2\le K_0/2\). Add (V.50) to obtain
(V.52). \(\square\)

\textbf{Lemma 10.} For each fixed \(\epsilon\in(0,1]\) and all
sufficiently large \(T\), (V.35) holds at every \(t\in[0,T]\) with the
following common errors.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For fixed data let \(L_T=-\min_{0\le v\le T} C(v)/\beta\). One may
  take \[
   B=4\beta\epsilon T+K_\epsilon(1+e^{2L_T}+\log T).
   \tag{V.57}
  \]
\item
  Uniformly for \(b\le b_{\max}\), \(T=d\) and \(s\le d\), one may take
  \[
   B=4\beta\epsilon T+K_\epsilon((1+s)^2+\log T).
   \tag{V.58}
  \]
\end{enumerate}

\textbf{Proof.} For fixed data take \(u_i=0\), \(L_i=L_T\) in (V.41). In
the second case take \(u_i\) from (V.52) and \(L_i=K_9/\beta\) by
(V.51). In both cases \(\int_{-\infty}^{u_i}B_i\) is bounded by (V.50)
or (V.52). For each \(t\ge u_i\) choose the label set \[
 g_i\in[Z,Z+1],\qquad |g_j|\le e^{-u_i}\Delta_j(t)/4\quad(j\ne i).
 \tag{V.59}
\] Since \(b_{ij}^{\alpha}(t)\ge0\), each
\(\Delta_j(t)\le T^{-4}\exp\{-K_5(1+u_i)\}\). For \(v\le u_i\), (V.49)
gives \(|p_j(v)|\le\Delta_j(t)e^{v-u_i}/2\), so the transverse bound in
(V.42) holds and \(\int_{-\infty}^{u_i}q=O(1)\). Integrate (V.40) using
\(\varphi_i\ge1-B_i\) and \(W(p_i(v))-v\to\log(\lambda_i g_i)\) as
\(v\to-\infty\). This gives \[
 W(p_i(u_i))\ge\log g_i-\tau_i+u_i-K_{12}.
 \tag{V.60}
\] Thus the first bound of (V.42) follows on taking \[
 Z=K'_\epsilon e^{L_T}\quad\text{for fixed data},\qquad
 Z=K'_\epsilon(1+\tau_i)\quad\text{in the uniform case}.
 \tag{V.61}
\] In the first case \(K'_\epsilon\) may absorb all the fixed
\(\tau_i\). In the second, \(\tau_i-u_i=\log(1+\tau_i)\) and \(L_i\) is
bounded uniformly. In particular the coefficient of \(L_T\) in
\(\log Z\) in the first case is one.

By (V.53), (V.50) and bounded log weight rates after zero, the log
weight loss relative to \(N\) on (V.59) through \(u_i\) is at most
\(K_0(1+\log(2+Z)+u_i)\). The axial label probability is at least
\((2\pi)^{-1/2}e^{-(Z+1)^2/2}\) and each transverse probability is
bounded below by a fixed positive multiple of its width. Independence
and (V.42) therefore give the mass bound of Lemma 8 with \[
 B_0\le (Z+1)^2/2+K_0(1+\log(2+Z)+u_i)
       +(n-1)[4\log T+K_5(1+u_i)+u_i].
 \tag{V.62}
\] The factor \(\exp(-\sum_{j\ne i} b_{ij}^{\alpha}(t)/\beta)\) has been
taken out exactly. In (V.43) the supremum of \(R\) is bounded for fixed
data and is \(O(1+\sqrt d)\) in the second case. Substitution of (V.61),
(V.62), using \(u_i\le s\) in the second case, gives (V.35) with (V.57),
(V.58), since \(b_{ij}^{\alpha}(t)\le b_{ij}^a(t)\) for \(a=157/100\),
\(\xi<4\beta\) and \(t\le T\). For \(t<u_i\) the last assertion of Lemma
8 suffices. Thus the same error works on all initial intervals,
including those too short to use their length in place of \(T\) in
(V.42). \(\square\)

\subsection{Convergence of the blocks}

\textbf{Proof of Theorem 2.} Suppose there are unsuccessful blocks with
\(d/(1+s)^2\to\infty\) and \(b\le b_{\max}\). Then \(s\le d\)
eventually. Appendix R Proposition 8 applies to any number \(n\ge1\) of
new lines in Appendix R Definition 4. In our units it gives
\(E(t)\ge e\ge\varepsilon_{\rm gap}(n)>0\) for every such block. We need
an estimate uniform at time \(d\). By (V.14), \[
 \sum_iG_i(d)=2\int_0^d E+bC(d)
 -\int_0^d\left(\int h\,d\nu+\sum_l\delta_l h_l^{\rm o}\right)dt .
 \tag{V.63}
\] The first error integral in absolute value is at most
\(\tfrac12(\int_0^d R)^{1/2}(\int_0^d\mathcal D)^{1/2}=O(d^{3/4})\)
since \(R=O(1+\sqrt d)\). The second is \(O(\sqrt d)\) by (V.15),
\(m_l\ge m_*\) in (V.51) and (V.14), applying Cauchy-Schwarz in the
indices and time. Also \(bC(d)\ge-b_{\max}K_9\). Thus \[
 \liminf M_d/d\ge 2\varepsilon_{\rm gap}(n)/n .
 \tag{V.64}
\] On the same sequence Lemmas 7 and 10 give for every fixed
\(\epsilon>0\) sufficiently small \[
 M_d/d\le4\beta K_3\epsilon+
 O_\epsilon\left(\frac{(1+s)^2+\log d}{d}\right).
 \tag{V.65}
\] Choosing \(\epsilon\) so the first term is smaller than the right
side of (V.64) contradicts (V.64). Hence a finite \(K\) exists. The
argument after (V.14) gives (V.12). \(\square\)

\textbf{Proof of Theorem 3.} With \(L_T\) as in Lemma 10, by (R.13)
there is a sequence \(T\to\infty\) with
\(L_T-\tfrac12\log T\to-\infty\). Then \(e^{2L_T}=o(T)\) and
\(C(T)\ge-\beta L_T\ge-(\beta/2)\log T\) eventually. By (V.19),
\(nM_T\ge2eT-o(T)\). But Lemmas 7 and 10 give
\(\limsup M_T/T\le4\beta K_3\epsilon\) on this sequence for each fixed
\(\epsilon\in(0,1]\). Thus \(e=0\) and (V.12) follows. \(\square\)

\subsection{Passage to the finite networks}

Return to common new weight \(a\) before the normalization in Section 2.
For an integer \(k'\ge1\) consider the ranges of Appendix R Lemma 12,
writing \(o\) for the number of old lines and \(m'\) for the number of
new ones, \[
 o,m'\le k',\qquad 1/\kappa\le a\le a_l\le\kappa,\qquad
 b\in\{0\}\cup[1/\kappa,k'\kappa],\qquad
 u_i^{\rm date}=-a^{-1}\log\lambda_i .
 \tag{V.66}
\] The bounds on \(a\) apply also when \(o=0\). Order the offsets
\(u_i^{\rm date}\) increasingly, starting at zero. For a piece \(J\)
write \(\Delta_J\) for its last offset minus its first.

\textbf{Lemma 11.} Choose \(\rho\) by Appendix R Lemma 13, assertion 1,
for blocks in (V.66) with \(k'=2k\). There is \(G>\rho\) such that a
block in (V.66) with \(k'=k\) is successful if its ordered offsets admit
a partition into consecutive nonempty pieces with intervening gaps at
least \(G\) as follows. Each piece has at most two members, has spread
at most \(\rho\), or has \(n\in\{3,4,5,6\}\) members and an integer
\(0\le h\le k\) satisfying \[
 b/a+l\le h,\qquad o+p\ge K(n,h)(1+a\Delta_J)^2 ,
 \tag{V.67}
\] where \(p,l\) count the new lines before and after that piece.

\textbf{Proof.} Otherwise take unsuccessful blocks with intervening gaps
tending to infinity. Pass to fixed counts, partition, types and integers
\(h\), converging weights and reserve in a fixed reserve regime, and
extended limits of all offset differences. By Appendix R Lemma 12 at
least one class of finite limiting differences must be unsuccessful with
the induced data. Each such class lies in one piece. A pair may split,
but both singletons and pairs succeed by Appendix Q Theorem 1. A piece
of spread at most \(\rho\) stays together and succeeds by the choice of
\(\rho\). Indeed the induced old and new counts total at most
\(o+m'\le2k\) and the old weights are at least the new weight. The
induced reserve adds at most \(k\) weights in \([1/\kappa,\kappa]\) to
the limiting reserve, so is zero or in \([1/\kappa,2k\kappa]\).

A piece using (V.67) stays together since \(o+p\le2k\), \(K\ge1\) and
\(a\ge1/\kappa\) bound its spread. By Appendix R Lemma 12 its induced
old count is \(o+p\). After normalization its reserve is
\(\lim(b/a)+l\le h\). Its factors use offsets relative to the first in
this piece, so \(s=\lim a\Delta_J\). Both weak inequalities in (V.67)
pass to the limit. The old weights after normalization are at least one.
Theorem 2 gives success also for this class. This contradicts Appendix R
Lemma 12. \(\square\)

\textbf{Proof of Theorem 1.} Take any sequence of the indicated data
with \(D\to\infty\). Extract a fixed ordering, tie pattern, partition
and types, limits of the weights and extended limits of all date
differences. Group dates with finite limiting differences into classes.
Each class has a common limiting weight \(a\) since
\(|a_i-a_j|=2a_i a_j|t_i-t_j|/\log D\). Successive classes have
diverging gaps, even if their limiting weights coincide.

Starting with no old lines, apply Appendix R Proposition 9 inductively.
Given success of the preceding classes, translating by the first date
\(t_*\) of the current class gives subsequential incoming blocks with
all earlier lines old, reserve \(b\) equal to the sum of all later
limiting weights and \[
 \lambda_i=\exp\{-a\lim(t_i-t_*)\}.
 \tag{V.68}
\] These data satisfy (V.66) for \(k'=k\). A class can contain several
pieces. Intersect the partition with it. A piece of spread at most
\(\rho\) stays together. So does one using (V.5), since
\(s_D\le\sqrt k\) and \(a_+\ge1/\kappa\). A truncated pair gives a
singleton. The gaps between consecutive intersections are at least \(G\)
in the limit.

For each piece using (V.5), its actual trailing count \(h\) includes the
\(l\) later lines in the class. Every weight after the class has limit
at most \(a\), so \(b/a+l\le h\). Its earlier count is \(r=o+p\). By
(V.68) the spread for the piece satisfies \[
 a\Delta_J=a\lim(t_{\rm last}-t_{\rm first})=\lim s_D .
 \tag{V.69}
\] Thus (V.67) holds, including equality. Lemma 11 gives success of the
whole class. This completes the induction. In particular for fixed
intervening gaps the argument requires no assertion of an exact fit at
the next finite offset.

Appendix R Proposition 14 is stated for the cut in Appendix R Theorem 1.
We now repeat the remainder of its proof using the class success just
established for the present partition. A cut with the indicated
diverging delays cannot split a class. Between classes Appendix R
Proposition 9 gives (V.6), using \(\mathcal L=\ell^2\mu^2 E\) for the
continuum by Appendix R Lemma 3. After the last class compare energy at
any diverging delay with its value at a fixed positive shift from the
first date of that class. By monotonicity and Proposition 9, letting the
fixed shift tend to infinity gives zero limiting energy. The single time
projection in Appendix R Lemma 3 then gives the final projected law by
the second and fourth moments. In particular \(t_i\le(\kappa/2)\log D\)
gives vanishing continuum loss at \(t_0\).

For the lower bound on first attainment use the proof of Appendix R
Proposition 9. Through the end of the earlier waiting intervals use
(R.47). Throughout this argument use the product set \(\mathcal T\) of
(R.43) alone, without the extra cuts of (R.48). The estimate following
(R.43) gives omitted mass \(o(1)\) uniformly through the class centre.
On the last waiting interval integrate (R.45) over \(\mathcal T\) using
(R.44), which bounds the weighted second moment of the waiting labels by
integration of its tail. Thus from time one up to a sufficiently large
fixed time before the class centre the cap mass is at most
\(q^{-1}\int u_i^2dM<\theta a_i\). Through time one the ratio bound in
(R.45) tends uniformly to zero on \(\mathcal T\), since the waiting
label norm is \(O_k(\log D)\) there and
\(e^{-a(t_*-t)}=O_\kappa(D^{-1/2})\) for the current maximum waiting
weight \(a\). Conversely, if attainment were missing or delayed by a
diverging amount, take a smaller diverging delay from the class centre,
at most half the gap to the next centre if present. By (V.6) the masses
then exceed the required levels simultaneously, since the cap boundaries
have zero limiting mass. This also applies to an exact tie. Weak
continuity makes the mass of each closed cap upper semicontinuous in
time, so first attainment exists. Offsets within the class are bounded
on this subsequence. Any failure of uniformity would give a sequence
preserving the violation on every subsequence, taking unbounded offsets
for the time bounds. The extraction rules this out.

Finally Appendix R Lemma 15 uses only the basic bounds (V.4) for the
comparison at \(t_0\). In Appendix R Propositions 16 and 17 the date
condition enters through the continuum loss at that time, now proved to
be \(o(1)\). In Proposition 16 the comparison puts finite population
flow in the fixed small loss sublevel with probability tending to one.
The gradient bound there gives finite remaining length and decay to
zero, and the decay estimate passes to the continuum at fixed
sufficiently large \(D\) by taking the width to infinity. In Proposition
17 the same comparison puts the perturbed flows used for empirical
training and descent in this sublevel. Its bounds on the perturbations,
simultaneous sampling event, existence for the two inclusions and
descent estimates are unchanged. Thus the powers \(P,T,C_{\rm s}\) of
those results give exactly assertions 1 and 2, completing the proof.
\(\square\)

\section{A large group followed by a few late neurons, nearly logarithmic \texorpdfstring{$k$}{k}}\label{app:W}
\subsection{Theorem 1}

Consider orthonormal teachers and the activations \(|x|\) and ReLU. Fix
\(\kappa\ge1\) and \(c_1,c_2>0\). A positive constant \(P_0\) can be
chosen in terms of these bounds alone. Fix \(P\ge P_0\) and put
\(m=\lceil d^P\rceil\). Use deterministic data consisting of orthonormal
\(e_1,\ldots,e_k\in\mathbb R^d\), weights
\(\omega_i\in[\kappa^{-1},\kappa]\), \(b_*\in\mathbb R^d\) and
\(c_1/d\le S_0\le c_2d\). Take \(d,k\to\infty\) with \(1\le k\le d\) and
\(k<x(\log x)^{110}\), where \(x=\log d\) and all logarithms are
natural.

Take independent \(y_j\sim N(0,S_0 I_d/(md))\), shared by the models.
Write \(v_+=\max(v,0)\). Use

\[
\begin{array}{c|c|c}
 f_\Theta(X)&f_*(X)&\text{initial rows}\\ \hline
 \sum_{j=1}^m |z_j|\,|z_j^TX| & \sum_{i=1}^k\omega_i|e_i^TX| & z_j=y_j\\
 b^TX+\sum_{j=1}^{2m}|z_j|(z_j^TX)_+ &
 b_*^TX+\sum_{i=1}^k\omega_i(e_i^TX)_+ & z_j=-z_{m+j}=y_j/\sqrt2\quad(j\le m).
\end{array} \tag{W.1}
\] For ReLU start \(b\) at \(b_{\rm in}=b_*+\frac12\sum_i\omega_i e_i\).
Train all parameters freely in the Euclidean metric. Write
\(L=\frac12\mathbb E(f_\Theta(X)-f_*(X))^2\) for \(X\sim N(0,I_d)\).
Independently of initialization draw an infinite sequence of independent
copies of \(X\) with noiseless teacher outputs. Let \(L_n\) be half the
mean squared error on the first \(n\) observations, kept fixed during a
run. A dot denotes differentiation in physical time \(s\).

Let \(\mathcal D_n\) be the set of gradients of the empirical formula
allowing separate slope choices at zero for every observation and row,
in \([-1,1]\) for absolute values and \([0,1]\) for ReLU. A whole zero
row has derivative zero. We consider two empirical inclusions,
\(\dot\Theta\in-\mathcal D_n\) and the inclusion obtained by replacing
\(\mathcal D_n\) by the closed convex hull of limiting gradients of
\(L_n\) at differentiability points approaching \(\Theta\). An empirical
flow is a locally absolutely continuous path satisfying either inclusion
almost everywhere. A full-batch gradient descent step of size \(h\)
subtracts \(h g_n\) for any \(g_n\in\mathcal D_n\).

Write \(a_*=\min_i\omega_i\), \(a_i=\omega_i/a_*\) and order the dates
\(t_i=x/(2a_i)\) increasingly, counting multiplicities. Thus
\(t_*=t_k=x/2\). Fix \(0\le W<\infty\). There are positive integers
\(N,B\) and a constant \(\epsilon>0\), depending only on the data bounds
and \(W\), for which the following conditions suffice for some choice of
scale, prefix and partition of the remaining dates. In the first
condition one may replace the count near \(T\) by the weaker sum
condition (W.2) below.

\begin{itemize}
\tightlist
\item
  Choose \(\log k\le Z\le k^\epsilon\) with \(t_k-t_1\le e^Z\). A
  nonempty prefix \(O\) ends at a date \(T\) and contains at least
  \(Z^{1210}\) dates in \([T-Z^{606},T]\).
\item
  At most \(Z\) lines follow. If there are any, the first is at least
  \(k/Z\) after \(T\). They form consecutive nonempty pieces of spread
  at most \(W\), with gaps of at least \(Z^B\) from last date to next
  first date.
\item
  At the beginning of each piece count all lines in that piece and all
  later pieces. If this count is at most \(N\), the piece has at most
  six members. A piece beginning above the threshold may cross it in one
  step.
\end{itemize}

With probability \(1-o(1)\) both population gradient flows converge in
parameters to functions agreeing with their teachers everywhere. For
every fixed \(A_{\rm acc}>0\) there are fixed \(T_s,C_{\rm emp}>0\) such
that with joint probability \(1-o(1)\), simultaneously for both models
and every sample prefix of size \(n\ge\lceil d^{C_{\rm emp}}\rceil\),
all empirical flows at physical time \(d^{T_s}\) and all full-batch runs
with step \(d^{-C_{\rm emp}}\) at index
\(\lfloor d^{C_{\rm emp}+T_s}\rfloor\) have population loss at most
\(d^{-A_{\rm acc}}\). Both inclusions admit global solutions. The time
and sample exponents may be chosen using only the data bounds, \(P\) and
\(A_{\rm acc}\).

The count near \(T\) may be replaced by \[
 \sum_{i\in O}\frac1{Z^{606}+T-t_i}\ge Z^{600}. \tag{W.2}
\] Indeed the stated count gives at least \(Z^{604}/2\) for large \(k\).
The width threshold is independent of the list constants. For fixed
choices the failure probabilities tend to zero uniformly over the
deterministic problems satisfying the hypotheses. The events may depend
on the problem.

\textbf{Corollary.} For any fixed \(a\ge1\) take \(Z=(\log k)^a\). Thus
span at most \(\exp((\log k)^a)\), at least \((\log k)^{1210a}\) prefix
dates within \((\log k)^{606a}\) of \(T\), at most \((\log k)^a\) late
lines, first gap at least \(k/(\log k)^a\) and piece gaps at least
\((\log k)^{aB}\) suffice with the same spread and terminal size
conditions. This follows since \((\log k)^a\le k^\epsilon\) eventually.

The dates are nominal learning dates and ties are allowed. Earlier
spacings are unrestricted within the span bound. The latter forces
\(1-1/a_1\le2e^Z/x\), which can be restrictive for slowly growing \(k\).
No upper bound on \(\log\log d\) in terms of \(\log k\) is required. The
conditions do not cover general sparse prefixes, arbitrary short first
gaps, unbounded spreads within inseparable pieces or unrestricted
terminal sizes. The empirical assertion is at finite time.

\subsection{Proof}

We use results of Appendix S, Appendix T, Appendix U and Appendix V.

\paragraph{Dynamics and plan}

Use (U.4) to (U.10). In normalized time \(t=a_*(2/\pi)s\) for the
absolute model, divide rows by \(\sqrt{a_*}\). The continuum starts at
squared length \(S_0/a_*\) in the direction of a standard Gaussian mark
\(q\). Write \(M_f\) for the law weighted by squared lengths, \(S_f\)
for its mass and \(y\) for directional length outside the teacher span.
Thus with \(u\) a unit direction, \(r_z\) its squared row length,
\(\mathcal H\) the potential and \(\nabla_s\) the spherical gradient, \[
\begin{gathered}
 J(v)=\sqrt{1-v^2}+v\arcsin v-1,\qquad
 b=J(1),\quad G_0=2b,\quad \theta=1-1/G_0,\quad\beta=b-1/2,\\
 l=2(\sum a_i-S_f),\qquad
 \mathcal H=-l/2+\int J(u\cdot v)dM_f(v)-\sum_i a_iJ(u_i),\\
 u'=-\nabla_s\mathcal H,\qquad (\log r_z)'=-4\mathcal H .
\end{gathered} \tag{W.3}
\] In the group argument Appendix V\textquotesingle s \(\beta\) equals
our \(b\). A centred problem uses only \(J\), a reduced problem replaces
waiting teachers by their means. All motion uses the full field.
Reflections, complementary rotations, tensor norms and the increase
bound for reduced energy are as in (U.6),(U.7). We use (T.4) to (T.6)
for the centred kernel on a ball lifted by its remaining length. On
\(s'\) axes with norm of the residual \(w\), potential \(h\),
\(g^2=\int(4h^2+|\nabla_s h|^2)\) against row mass and
\(Q=\sum\int z_i^2(1-z_i^2)\) for projected direction \(z\), these give
for small \(w\) \[
 Q\le C\sqrt{s'}w,\quad g\ge c(s')^{-1/4}w^{3/2},\quad
 \max|h(e_i)|\le C(g+w^{4/3}),\qquad a_i-\int z_i^2\le Cg . \tag{W.4}
\]

First work along an arbitrary sequence with \(Z\ge\log k\) and
\(Z=k^{o(1)}\), using (W.2). In particular \(Z^C=o(k^\alpha)\) for every
fixed \(C,\alpha>0\), and \(x\ge k^{1-o(1)}\). We choose \(N,B\)
independently of the sequence. We pass to a fixed \(\epsilon\) at
deterministic continuum entry.

Use \(B_i=\int u_i^2dM_f\) for full axial second moments. Write \(O\)
for the prefix, \(p=|O|=k-O(Z)\), \(I\) for the already completed late
axes. From now to the finite width argument \(m\) denotes the total
waiting weight. A window for a piece begins at
\(s_*=t_{\rm first}-Y^4/a_{\rm first}\), where \(Y=Z^6\). On gaps \(m\)
is constant. The prefix creates a distributed mass \(L\) outside \(I\),
with \(L\gtrsim m\). When \(m\) is large we show that a window of \(n\)
lines costs at most \(O(n L^{-1/3})\) of this mass. A comparison of the
old coordinates keeps \(L\) above a fixed multiple of \(m\) on gaps.
Only boundedly many final pieces can require a separate
finite-dimensional argument.

\paragraph{The prefix}

If the suffix is empty apply (U.2) with one block. Its logarithm is at
most \(Z\), so (W.2) implies the final sum condition there. Use the
continuum conclusion (U.68). Assume henceforth that a suffix is present.
Put \(K=e^Z\), \(h_0=\log K=Z\). Use a local time origin at
\(t_1-F_0 Z\) for the prefix grid. The interval from this point through
the last exit has length at most \(K+F_0 Z+Z^{O(1)}<K^{40}\) for fixed
approach constant \(F_0\). Its endpoint will be at most
\(x/2+Z^{O(1)}<2x\). We never count grid points back to time zero of the
full flow.

Use the first start (U.11),(U.62),(U.64),(U.66),(U.67) with all marks,
no earlier axes and no intervening strips. Here
\(2K^{50}\le\min(e^{k^2},e^{x/8})\) and \(t_1-F_0 Z-\eta x\gtrsim x\)
for sufficiently small fixed \(\eta\). (U.62) on the first approach is a
shell bound for all radii \(\ge k^2\) with no spacing hypothesis. Its
log costs \(O(k\log(2z))\) up to \(z=e^{k^2}\) and \(O(k^4\log(2z))\)
above this are \(o(z^2)\) in the respective ranges. Above \(e^{x/8}\)
the global \(O(kx+x)\) suffices. Impose the complementary cut of (U.8),
prefix norm at most \(K^{50}\) and separately \(|q_i|\le K^{49}\) for
each later coordinate. Their joint later norm is at most \(K^{50}\). The
first-start shell estimate (U.62) gives discarded mass
\(O(e^{-cK^{98}}+e^{-c\sqrt d})\), sufficient even with log cost
\(O(kK^{40})\). For clarity, (U.9) puts \(S_f\asymp k\) from \(\eta x\)
onwards for small fixed \(\eta\). By (U.67) the capacity error in
\(S_f'/(4S_f)\) is \(O(k^6K^{-2F_0}+k/(d-k)+e^{-c\sqrt d})\) from then
to the start, using the teacher trace divided by \(S_f\). Logistic
comparison gives \(S_f=\sum a_i+O(K^{-100})\) there for large \(F_0\).
In the proof of (U.66) take \(z=2K^{50}\) and increase \(F_0\) so the
log mass difference is \(O(K^{-101})\) on the boxes. The reference
deleting all teacher marks is independent of them. Integrating over the
complementary cut therefore gives a constant times Gaussian density to
this relative error. Integrating again over the boxes, of probability
\(1-O(e^{-cK^{98}})\), and using the discarded mass and the estimate for
\(S_f\) identifies the constant as \(\sum a_i\) to relative
\(O(K^{-100})\). For an individual date the trace bound (U.67) holds
with that date by (U.10) and the \(O(k^5)\) integrated squared mark
bound in (U.67). Integrating (U.8) gives
\(u_i/y=q_i e^{a_i(t-t_i)}(1+O(K^{-100}))\) at the start, even for the
smallest seeds. On the first unit use the \(x^2\) Gaussian cut and
\(\int_0^1 S_f=O(k+x)\), giving exponentially small error. On the rest
the integrated student term is \(O(k^{7/2}K^{-F_0}+(kx+x)/\sqrt{d-k})\)
and the nonlinear term \(O(K^{100-2F_0})\). Through the first late start
the omitted later ratios are \(O(e^{-cY^4})\) by (U.10), since even
\(K^{C}e^{-c'Y^4}\le e^{-cY^4}\) for \(c<c'\). The first-unit cut
estimates the source trace. The tested labels themselves can use the
full boxes since \(K^C=e^{o(x)}\).

Use (U.12) to (U.59) for the first block with the prefix as arriving set
and weight \(m\) inactive. Here \(M,b_i,L=M+\sum b_i\) are actual
background moments as in (U.12), \(p_i\) are assigned masses and \(l\)
in (U.12) omits negligible terms. We detail the scales, since the
assignment accuracy must survive many later intervals. In Appendix
U\textquotesingle s lift formulas the letter \(Z\) denotes a separate
normalizing length, denoted here by \(\mathcal Z\). We use the
calculations in D with explicit changes of scale, without assuming its
count condition on the later blocks.

\begin{itemize}
\tightlist
\item
  Retain the grid \(K^{-6}\) and the activation, hit and lift rules
  (U.14),(U.39) to (U.42). In the test powers of (U.17),(U.18) and the
  proof through (U.59) use \(Y\) for the test parameter, so the score
  cut is \(Y^5\), the mass floor \(Y^{98}\), the teacher test ratio
  \(Y^{40}\), the waiting integral \(Y^{-25}\) and the separate errors
  \(Y^{-10}\). Set the assignment logarithm \(J_0=Y^3\). Use
  \(e^{-J_0/4}\) for rate remainders from omitted quantities. Indeed
  there are no earlier axes, complementary errors are
  \(O(k(d-k)^{-1/8})\) by the differencing in (U.15) to (U.18), later
  errors cost \(O(e^{-cY^4})\) and chord and charge tests allow
  \(e^{-J_0/2},e^{-10J_0}\). All these field remainders remain
  negligible after any fixed losses in \(K\), since \(J_0/Z\to\infty\)
  and \(J_0=o(x)\). The fixed accuracy at the start enters only relative
  initial values as in (U.16),(U.41).
\item
  Keep actual logarithms in (U.19) to (U.33). These estimates use
  separate integrated errors and log jumps, bounded rates and
  \(\log(1+K^{40})=O(Z)\). Thus \(M\ge K^{-C}\), and the learned
  backgrounds are at least \(K^{-C}\) by (U.21) from hit. In the
  argument following (U.32) the moving threshold may thus be cut off
  below \(\inf M\) at log cost \(O(Z)\). Consequently the bounds of
  (U.27) cost \(O(Z)\) and activation is within \(O(Z)\) of the date.
  Pointwise bounds for the axial moments and \(l\) depend only on the
  data box by (U.19),(U.20). In (U.34),(U.35) the maximum square is
  \(O(Y^{-93})\), the sign remainder \(O(k e^{-cY^{93}})\) and the
  learned addition to each waiting integral \(O(Z/Y^{98})\). The dyadic
  sum is \(O(Y^{-23})\), hence the common and own costs are
  \(O(Y^{-13}),O(Y^{-20})\). For a fixed active set use the last waiting
  member to control \(\int 1/L\) until it finishes, then (U.21). In
  particular the maximum positive pole excess has integral \(O(Z)\),
  using the common exponential majorant from (U.28) with input \(Cl_+\)
  and the sum of injections.
\item
  Losses by fixed powers of \(K\) in (U.39) to (U.46) are
  \(e^{o(J_0)}\). Indeed \(\mathcal Z^{-2}\le K^C\) from the complement,
  so the preactivation threshold \(K^{-C_{\rm pre}}\) in (U.41) works by
  taking \(C_{\rm pre}>C+150\). The grid in (U.45) has at most
  \(O(K^{47})\) sides. For a designated bin with \(Y^5\le j\le k\),
  restrict the other scores to \(10Y\). The conditional failure costs
  \(O(k e^{-10Y}+K^{47}e^{-cY^{98}})=o(1)\) and the bin fits in the ball
  since \(kY=o(K^{100})\). Its initial mass is at least \(e^{-j-O(Z)}\).
  The transverse fourth powers in the bin cost \(O(Y^2Y^{-23})\). From a
  small square crossing at \(L=W'\) the subsequent bound \(L\le CZW'\)
  follows on the whole suffix by (U.37),(U.38), keeping the negative
  \(M\) term on high excursions and applying (U.21) on the last
  \(k/(ZW')\) units to lines already learned. Thus the reciprocal
  reaches dominance within \(O(Y^4)\) and there is room for the further
  \(CJ_0\) travel, or the remaining interval is already shorter. (U.44)
  has error \(O(Y^4)\). Its bins
  \(j=\lceil Y^{30}\rceil,\lceil\sqrt k\rceil\) give respectively
  \(O(Y^{-98}+Y^{-30}+Y^{30-98})\) in (U.18) and the \(C\sqrt k\)
  deadline.
\item
  In (U.47) to (U.54) full and teacher deletion probabilities have
  exponents at least \(cY^{98},cY^{40}\), paying \(20J_0\) even after
  square roots and grid summation. The counted-score moment costs at
  most \((1+C_\zeta e^{-\zeta Y^5/4})^k=1+o(1)\), and the factor
  \(K^{O(1)}\) for bad levels costs \(O(Z)=o(w)\) in logs even at the
  artificial floor. Use \(W_q=R_0Y^2w\) in (U.47) to (U.54). The counted
  indices at level \(w\) number at most \(w/(Y^5-1)\). Uncounted
  doubling costs \(O(Y^5Y^{-23})\), and \(O((J_0+Y^4)w/(Y^5-1))=o(w)\)
  for counted errors. A final interval requires \(w\gtrsim Y^{96}\) and
  costs \(O(Y^2\sqrt w+Y^4)=o(w)\) by the local deadline, or
  \(O(\sqrt k)=o(w)\) if \(CY^3 w\gtrsim k^{.6}\). The local deadline
  uses \(j=\lceil\sqrt{Y W'}\rceil\) for \(W'<k^{.6}\), with
  \(Y^{3/2}(W')^{3/2}=o(k)\). On the regular part \(R_0Y^2w<L\le Ck\)
  keeps the bin used after (U.52) below \(k\). The fixed cap saving of
  (U.51) to (U.54) therefore persists. With probability slack smaller
  than half that saving the charge is \(O(e^{-cY^5})\). To retain the
  strict coefficient in (U.54) use the cap saving first and then choose
  the reciprocal slack \(\xi\) with \((1-\gamma_A)^2(1+4\xi)<1\). The
  charge bound times \(\Pr(E)\) holds for any event \(E\) in later
  marks, since the upper level witnesses use only prefix marks and the
  initial marginal bound is relative. This applies up to assignment or
  truncation. All grid assignments and proposed deletions use incoming
  values, with one union of tests. Newly deleted rows still have small
  lifts by (U.40). These strict improvements apply on both sides.
\item
  For (U.55) to (U.57) use reverse length \(6k/Y^{100}\), wait
  \(Y^{101}\) and bin \(\lceil Y^{99}\rceil\). At a low floor the
  positive duration term of (U.26) is \(O(k/Y)\) on that length. The sum
  of \((Y^{101}+T-t_i)^{-1}\) over the prefix is at least \(Y^{100}\) by
  (W.2). Here \(Y^{101}\le k/Y^{100}\) and \(Y^{99}<k\). Lags above
  \(2k/Y^{100}\) cost at most \(Y^{100}/2\), the remainder at a low
  floor is \(O(L+ZL/Y^{101})\) by (U.23),(U.56),(U.57). Indeed if a line
  is actively waiting throughout \([t-Y^{101},t]\) at a low-floor
  endpoint \(t\), (U.55) bounds \(L(s)\) by \(C(1+t-s)L(t)\) there. Its
  clock gains \(\gtrsim Y^{-98}\) in the first half, contradicting
  (U.44) with \(j=\lceil Y^{99}\rceil\) in the second half. Hence at low
  mass while a prefix line waits, \(t\le T+Y^{101}+O(Z)\), so recent
  learned ages fit (U.56). Inactive contributions use (U.23), and the
  later lines are simply omitted from the sum. The contradiction for
  every fixed multiple of the floor excludes contact through the last
  hit \(t_h\). Freeze at ratio \(\sum b_i/\max b_i\ge Y^{80}\) within
  \(k/Y^{100}\) after \(t_h\). Indeed if the ratio is initially smaller,
  \(M(t_h)/Y^{98}\to\infty\), excluding a first floor failure by (U.55).
  Until freeze \(M\ge1\). With \(U=\int_{t_h}^t M^\theta\ge k/Y^{100}\)
  at the proposed endpoint, (U.21) bounds the maximum by
  \(CM(t)^\theta/U\) and each moment below by
  \(cM(t)^\theta/(U+Ck^\theta(T-t_i+\sqrt k))\). Since
  \(Y^{100} k^{\theta-1}(u+\sqrt k)\le Y^{101}+u\) for \(u\ge0\), the
  same sum forces the ratio. Freeze tests use the incoming moments.
\item
  Continue with membership fixed to the first late start. (U.58),(U.59)
  apply over the available interval of length at most \(K^{40}\). The
  parameter \(\int_{t_f}^t(M/M(t_f))^\theta\) from freeze is at most
  \(K^C\), so \(O(Z)\) simultaneous dyadic tests as in the proof
  following (U.57) suffice. In fact the common denominator in (U.21)
  from freeze and the teacher test give maximum square \(O(Y^{-75})\).
  Thus the errors are at most \(CY^{-65}(\max b_i+\max|p_i-a_i|)\) plus
  negligible terms, improving even the separate \(Y^{-10}\) tolerance by
  (U.58). The integrated field bound (U.59) for the reduced field costs
  \(O(Z)\), leaving chords and unassigned tails below \(e^{-J_0/3}\),
  the latter also with the future event factor. Restoring waiting
  teachers on retained labels uses (U.10). Thus as in D, up to freeze
  the separate tests improve on every available prefix and on the
  proposed outgoing side, with the extra freeze tests in the same union.
  With membership fixed we use the common maximum test after (U.58), now
  at \(Y^{-5}\), improved by the displayed error bounds. Neither step
  uses the mass estimate below.
\end{itemize}

\paragraph{A lower bound independent of the number of late pieces}

Put \(q_*=\lceil k/Z^{1000}\rceil\). Count all inactive lines, including
the suffix. This count starts at \(k\) and falls below \(q_*\) by
\(T+O(Z)\) since the suffix has at most \(Z\) members. Let \(v\) be the
time of this crossing and \(\mathcal P\subset O\) the lines active just
afterwards, including all ties. At most \(q_*\) lines lie outside
\(\mathcal P\). We use incoming values for the inactive count at \(v\)
and may then use outgoing moments since all relative cuts are
negligible.

Write \(d_i=b_i+p_i-a_i\) in the prefix calculation. On any subinterval
\([a,t]\) the log increment of \(M\) is \(2\int_a^t l+o(1)\). We use
(U.25) in the form
\((k+1/2)\log(M(a)/M(t))=2\int_a^t M+\sum_i\int_a^t 2(d_i-l)+o(k)\),
with the sum over all \(k\) axes. The error is uniform on subintervals
by the absolute integral and jump bounds. On a learned interval
(U.14),(U.21) give \[
 \begin{aligned}
 b_i(t)&\asymp\frac{M(t)^\theta}{M(a)^\theta/b_i(a)+\int_a^t M^\theta},\\
 \int_a^t 2(d_i-l)&=-2\theta\int_a^t l+2\theta\int_a^t b_i+O(1).
 \end{aligned} \tag{W.5}
\] Indeed \(d_i=l/G_0+\theta b_i-(\log p_i)'/(2G_0)\) up to the rate
error between cuts, with bounded pole logs and negligible log jumps
after hit. On an active waiting interval the second left side is bounded
by the endpoint background logs, and before activation it is at most
\(C-c(t-a)\) by the estimate after (U.20). Thus on any interval a single
line costs at most \(CZ\) in this upper estimate by (U.21),(U.27), even
if it changes status. A line still inactive may have a much larger
negative integral.

We first show \[
 M(v)\ge k/Z^C . \tag{W.6}
\] Go backwards to \(a\) while \(M\le R M(v)\) with \(R=Z^{C_1}\). In
(U.25) each already active line at the incoming endpoint \(v\) costs at
most \(C+\theta\log R+\log(1+v-a)\). Indeed divide the reciprocal in
(W.5) by the terminal multiplier, using the bounded initial background,
starting at hit if later than \(a\). Pre-hit parts have bounded upper
cost. There are at least \(q_*\) inactive lines, each costing at most
\(C-c(v-a)\). In particular the lines activating at \(v\) give this
saving on the incoming interval. If \(M(v)<c q_* /(4R)\), the integral
of \(2M\) uses at most half the inactive saving. The remaining time cost
per line is at most
\(\sup_{h\ge0}(\log(1+h)-cq_*h/(2k))\le C+\log(k/q_*)\). A reverse
contact would therefore imply
\((1-\theta)\log R\le C+\log(k/q_*)+o(1)\), impossible for sufficiently
large fixed \(C_1\). A reverse jump changes the log by \(o(1)\) and fits
the same slack. Without contact the initial \(M\asymp k\) contradicts
the assumed smallness. This proves (W.6).

Put \(D_0=k^{.96}\) and \(u=v+D_0\). Both \(u\) and freeze precede the
first late start by the first gap, since \(t_h\le T+O(Z+\sqrt k)\) and
\(k/Y^{100}+D_0+Y^4=o(k/Z)\). Throughout \([v,u]\), \[
 M(t)\ge c k/(1+D_0)^{1+G_0}. \tag{W.7}
\] Set \(D'=1+D_0\). Below \(k/D'\) start at the last downward crossing,
available by (W.6). Then \(\int M\le k\) and \(M\le k/D'\) after the
crossing. With \(X=\log(k/(D'M(t)))\), each learned log ratio in (U.25)
costs at most \(C+\log D'+\theta X\) by (W.5) from the crossing or hit.
Inactive and waiting upper costs are bounded. Hence
\(X\le C+\log D'+\theta X\), up to negligible crossing errors. Since
\(1/(1-\theta)=G_0\), this gives (W.7).

For \(s\ge v\) put \(D(s)=k^\theta+\int_v^s M^\theta\),
\(E=M^\theta/D\), \(B_{\mathcal P}=\sum_{\mathcal P} b_i\) and
\(R_{\mathcal P}=M+B_{\mathcal P}\). By (W.7), \[
 D(u)/k^\theta\gtrsim D_0^{1-(1+G_0)\theta}\gg k^{.65}, \tag{W.8}
\] since \(.96(1-(1+G_0)\theta)>.70\). We claim until the first late
start that \[
 \max_{\mathcal P} b_i\le C R_{\mathcal P}/k\qquad(s\ge u). \tag{W.9}
\] Take \(w\) with \(D(w)=k^\theta k^{.55}\). All of \(\mathcal P\) have
hit by \(w\), since \(D(v+C\sqrt k)\le C'k^\theta(1+\sqrt k)\) and
(U.44) gives the waiting deadline. For \(i\in\mathcal P\) put
\(a_i^\circ=\max(v,\sigma_i)\) with hit time \(\sigma_i\), and
\(h_i=M(a_i^\circ)^\theta/b_i(a_i^\circ)\). For \(s\ge w\), (W.5) gives
\[
 b_i(s)/E(s)\asymp D(s)/(h_i+D(s)). \tag{W.10}
\] The omitted part of \(D\) is \(O(k^\theta(1+\sqrt k))\).

Fix a small constant \(\delta>0\). If \(B_{\mathcal P}\ge\delta k E\)
anywhere from \(w\) on, monotonicity of the right side of (W.10) gives
\(B_{\mathcal P}\gtrsim\delta k E\) there and forever after. This proves
(W.9) on that part. Work now before any such event, so in particular
\(B_{\mathcal P}(w)<\delta k E(w)\). At most \(C\delta k\) indices have
\(h_i\le D(w)\), including all still waiting at \(v\) by the hit floor.
For the others (W.5) gives \(\int_v^w b_i\le C D(w)/h_i\). For the
exceptional indices integrate only after \(a_i^\circ\), using
\(C\log(1+D(w)/h_i)=O(\log k)\) by (W.7) and \(b_i\le C\). Thus \[
 \sum_{i\in\mathcal P}\int_{a_i^\circ}^w b_i\le C k+C\delta k\log k . \tag{W.11}
\] In (U.25) on any \([a,b]\subset[v,w]\), the lines outside
\(\mathcal P\) cost at most \(Cq_* Z=o(k)\) in total. On \(\mathcal P\)
use (W.5) after hit and the bounded upper cost before hit. Extending the
signed term \(-2\theta\int l\) to the parts before hit costs at most
\(C\delta k\log k\) in total, since (W.7) bounds every signed integral
of \(l\) here by \(O(\log k)\). Moving this term to the left gives
coefficient \(k+1/2-\theta|\mathcal P|\asymp k\) on \(-2\int l\).
Consequently \[
 -\frac{2}{G_0}\int_a^b l\le C+C\delta\log k+\frac Ck\int_a^b M . \tag{W.12}
\] On intervals after \(w\) before the event the same inequality holds
with \(C\delta\int_a^b E\) in place of \(C\delta\log k\). Constants here
are independent of \(\delta\).

Set \(F=kE/M\). Its log increment is \(-(2/G_0)\int l-\int E+o(1)\). On
excursions \(F\ge C_2\) with \(C_2\) sufficiently large,
\(CM/k\le E/4\). Since \(F(v)=(k/M(v))^{1/G_0}\), (W.6) and (W.12) give
\(\log_+ F(w)\le O(\log Z)+C\delta\log k+C\). On the later excursions
the log gain is at most \(C-\frac12\int E\) for small \(\delta\). If
there is no event by \(u\), then
\(\int_w^u E=\log(D(u)/D(w))\ge .09\log k\). Choose \(\delta\) small
enough to absorb the earlier cost, using \(\log Z=o(\log k)\). Either
this saving applies throughout \([w,u]\) or the last high excursion
starts at bounded height. Thus \(F(u)\) and all later values before the
event are bounded. Together with (W.10) this proves (W.9), with the same
argument on either side of a cut.

Next \(R_{\mathcal P}(u)>k^{.01}\). Otherwise every \(b_i(u)\) in
\(\mathcal P\) is at most \(Ck^{-.99}\) by (W.9). Work backwards towards
\(v\) while \(M\le R M(u)\), now for fixed large \(R\). From any learned
start \(a\) back to \(a_i^\circ\) we get
\(b_i(a)\le C R^\theta b_i(u)(1+D_0 b_i(a))\) by (W.5). Absorb the last
term since \(D_0 k^{-.99}=o(1)\). The upper cost in (U.25) per such line
is at most \(C+\theta\log R\), including any waiting part. The other
lines cost at most \(Cq_* Z\), and \(2\int M\le2R D_0 k^{.01}=o(k)\).
This excludes contact for large \(R\) as in (W.6), contradicting (W.6)
at \(v\).

On every subinterval between \(u\) and the first start the suffix
contributes exactly \(-2m\,\mathrm{duration}-2(k-p)\int l\) in (U.25).
Use (W.5) for \(\mathcal P\) and the upper cost \(Cq_*Z\) for
\(O\setminus\mathcal P\). Thus \[
 (p+1/2-\theta|\mathcal P|)\int l\ge\int(m-M-\theta B_{\mathcal P})-Ck . \tag{W.13}
\] On a terminal excursion \(R_{\mathcal P}\le c' m\) this gives
\(\int l\ge c m\,\mathrm{duration}/k-C\) for sufficiently small \(c'\).
The half log change of \(M\) is bounded below by a negative constant, as
is that of each \(b_i\) in \(\mathcal P\) by
\(\theta\int(l-b_i)+(2G_0)^{-1}\Delta\log p_i+o(1)\) and (W.9),
decreasing \(c'\) if necessary. Sum the resulting lower bounds from the
crossing, using \(m\le\kappa^2 Z=o(k^{.01})\). Hence
\(R_{\mathcal P}\ge c_* m\) at the first start.

To obtain the other first-start bounds, use the last \(k/(3Z^3)\) units,
available since \(t_h\le T+O(Z+\sqrt k)\) and the first gap is at least
\(k/Z\). By (U.58) somewhere in their first half \[
 |M-m|+k(\max b_i+\max|p_i-a_i|+|l|)\le C Z^4. \tag{W.14}
\] On every subinterval from that point to the start (U.37) with only
the waiting weight \(m\) omitted gives
\(\int l\le C+Cm\,\mathrm{duration}/k\le C\). Thus \(L\le CZ^4\),
\(\max b_i\le CZ^4/k\) by (U.14),(U.21). The old pole equation is
(T.14), with nonpole mass \(R_\nu\), moments \(m_i\) on old axes and
\(\eta_i=p_i-a_i\). The centre \(l/2\) and leaves \(\eta_i\) sum to
\(m-R_\nu\) up to negligible error. Subtract the equilibrium with centre
\(\ell/2\), leaves \(\ell/G_0\), \(\ell=(m-R_\nu)/(p/G_0+1/2)\). The
total forcing in sum norm is \(Z^{O(1)}\) since \(|R_\nu'|\le CR_\nu\)
and \(\sum m_i\le R_\nu\). The homogeneous transport has rates
\(4p_i,2G_0p_i\) out of and into the centre for each leaf. It contracts
zero sums in one unit by a fixed factor as in (T.20), since the centre
retains at least \(c/k\) in the second half from every unit column and
each leaf then receives at least \(c'/k\). Hence sum norm stays
\(Z^{O(1)}\). Centre damping \(ck\) and individual leaf damping \(c\)
with input \(O(\max m_i)\) give \(k(|l|+\max|\eta_i|)\le Z^{O(1)}\).
Thus at this start \(k\max_O b_i/L\le Z^5\),
\(k\max_{\mathcal P} b_i/L\le C\) and \(M\ge e^{-CZ}\).

\paragraph{Fixed classes and Gaussian marks}

Keep the old assignments. The remaining law \(\nu\) of mass \(R_\nu\)
consists of the retained prefix background (the core) and its unassigned
remainder \(\mathcal B\), subject to the exclusions below. All
memberships ignore temporary assignments in later windows. The core is
defined by the prefix box, initial score cut, survival of the
deterministic prefix tests and the raw prefix tests below, followed only
by cuts on marks at their own starts. In particular its membership never
tests a current trajectory against an actual temporary cap. The
remaining unassigned prefix tails form \(\mathcal B\) before the
additional exclusions. All tests preserve reflections and complementary
rotations. Use \(T_\varnothing=1\). At a start record incoming values
before the new mark cut, then use the restricted law for that window. In
gap and window comparisons include this cut as a jump. If its removed
mass is \(D\), the changes of \(R_\nu,L,L_\chi\) are at most \(D\),
those of the weighted numerators with weight \(q_i^2\) at most \(2Y^5D\)
on the core, and \(v_i\) is continuous since its equation uses the full
law. A centred projected norm changes by at most \(\sqrt b D\). Thus
even after all fixed size losses these jumps fit any prescribed inverse
power of \(Z\) by the exclusion bounds below. Use slack of a factor two
in the input norm at a cut. The first raw exclusions are covered in the
same way. We use (T.9) to (T.13), with the following precise
conventions. On gaps and at starts and exits write \[
\begin{gathered}
 r^2=1-|u_I|^2,\quad L=\int r^2d\nu,\quad m_i=\int u_i^2d\nu\ (i\in O),\quad B_o=\sum_O m_i,\\
 v_i(0)=b_i^0/M^0,\quad (\log v_i)'=-2d_i,\quad
 d_i=\int u_i^2dM_f-a_i,\quad
 f_0=\lambda^2=(1+\sum_O v_i)^{-1},\quad f_i=f_0v_i,\\
 M=Lf_0,\qquad b_i=Lf_i,\qquad B_*=\sum_O b_i,\qquad
 L_\chi=\int_{\rm core}\chi r^2d\nu .
\end{gathered} \tag{W.15}
\] Zero here denotes the first late start and superscript zero uses the
actual prefix moments. Thereafter \(M,b_i\) are proxies. Use the same
definitions of \(B_{\mathcal P},R_{\mathcal P}\) with the proxies. At
the first start \(L\) agrees with the prefix mass up to negligible
absolute errors, since the added tails and the omitted waiting trace are
negligible. Thus the proxies inherit the bounds after (W.14) with slack,
by their common scaling. Continue \(v_i\) even in windows. The full
deterministic \(d_i\) differs from \(m_i+\eta_i\) by negligible chord
and discard errors. For the indicators
\(\chi_i={\bf1}_{1/2\le |q_i|\le2}\) the fractions \(L_{\chi_i}/L\)
start above a common constant. Indeed write \(N_0=\sum a_i\). On a
survivor, log subtraction in (U.14),(U.40) gives squared length
multiplier comparable to \((M+\sum b_jq_j^2)/N_0\) up to negligible
later shares. This is at most \(CY^5L/N_0\) by the score cut. For the
lower bound write \(b_j\asymp \mathfrak r b_j^0/(1+zb_j^0)\) as after
(U.58), now with superscript zero denoting freeze values in this
argument only. For the rational weights \(w_j=b_j^0/(1+zb_j^0)\) the
ratio \(\sum w_j/\max w_j\) is at least its freeze value, since each
\(w_j/\max w_j\) is nondecreasing. The actual ratio is comparable to
this one. It is therefore \(\gtrsim Y^{80}\). Use the matching dyadic
freeze test (zero for \(z<1\), using \(b_j^0\le C\)) to obtain
\(\sum b_jq_j^2\gtrsim\sum b_j\). Thus the multiplier is at least
\(cL/N_0\). The initial Gaussian probability of each indicator is a
fixed positive number and the union of score, grid, freeze and raw
failures has probability \(o(1)\) uniformly in the indicator.
Integrating the lower bound proves the assertion. The upper bound with
\(Y^5\) suffices for all density estimates. The marginal of
\(\mathcal B\) on future marks is initially bounded by \(e^{-J_0/3}\)
times their uncut Gaussian law.

Call a bound of the form \(Z^C\) a size bound. At starts and exits and
on gaps we require size bounds on \[
 L,\ L^{-1},\ R_\nu,\ k\max f_i,\ k(|l|+\max|\eta_i|),\quad
 \max_i L/L_{\chi_i},
 \qquad \lambda\ge e^{-CZ}. \tag{W.16}
\] In particular test \(k\max_O f_i\le Z^{30}\) and
\(k\max_{\mathcal P} f_i\le C\) with slack in the latter constant. Test
also the following estimates, writing
\(T_I=\min(1,\min_{i\in I}(1-u_i^2))\) and \(\rho_O\) for the largest
old chord. \[
\begin{aligned}
 |u_i|/y&=\sqrt{v_i}|q_i|\exp(O(Y^{-8})) &&\text{on the core},\\
 |u_i|/y&\ge\sqrt{v_i}|q_i|\exp(-O(Y^{-8})-w_i),\quad
 w_i\ge0,\quad\sum w_i=O(Z^2) &&\text{on }\mathcal B,\\
 \rho_O+\int_{\mathcal B}T_I\,d\nu&\le e^{-J_0/6}.
\end{aligned} \tag{W.17}
\] The integral bound holds also with an extra event on still unused
marks and its Gaussian probability on the right. During a window this
statement uses the axes following the current piece and
\(T_{I\cup N_a}\). The core ratio test is continued with the actual log
changes during the window. We test the lower comparison on
\(\mathcal B\) in the same way, with \(w_i\) allowed to depend on the
label and the bound on their sum uniform in the label. We require (W.16)
only at the stated endpoints and on gaps, not for a changing outside
mass in the middle of a window. We allow a loss \(CZ\) in the
exponential budget per step. Initial log errors are \(O(Y^{-10})\) by
(U.40),(U.41), since on \(\mathcal B\) the additional adverse own terms
are bounded in sum by \(C\int\max(p_i-a_i)_+=O(Z)\). For the late
intervals we add errors to these comparisons.

On both classes impose the following raw tests using only prefix marks.
Require \(\max_O q_i^2\le k^{.01}\) and \(\sum_{j\in O}q_j^2\le2p\). On
a mesh of width \(k^{-40}\) covering the remaining interval of length at
most \(K^{40}\) require the following bounds at half tolerance \[
 \left|\sum_O \min(f_i,k^{-.95})c_i(q_i^2-1)\right|\le k^{-.12},
 \qquad c_i=1\ \text{or}\ d_i/\max(k^{-4},\max_O |d_i|). \tag{W.18}
\] Indeed the coefficients have squared sum at most \(k^{-.95}\). (U.45)
with either sign and parameter \(k^{.4}\) gives probability at most
\(2\exp(-k^{.28}/2+O(k^{-.15}))\). The mesh has \(\exp(O(Z))\) points,
absorbed by this bound. The other failures are also \(O(e^{-k^c})\).
Derivatives of full moments are \(O(k^2)\), normalized coefficients are
\(O(k^6)\) Lipschitz and \(|(\log f_i)'|\le Ck\), so the tests hold
throughout. The core density costs at most a polynomial in \(Z\) at the
first start. On \(\mathcal B\) split the prefix charge at level
\(k^{c/2}\), using the probability below and the saved exponential
above. Thus raw exclusions cost \(O(e^{-k^{c'}})\) with the future event
factor as well. On the size tests clipping is inactive. Multiplying
\((y^2+|u_O|^2)/y^2\) by \(f_0\), the lower sum loss is at most
\(2k^{.01}\max f_i\sum w_i\). This is \(O(k^{.01}Z^{32}/k)=o(Y^{-12})\),
also allowing a factor two on the size tests during a window by the log
change estimates below. Hence, with \(r_0^2=y^2+|u_O|^2\), \[
 y/r_0=(1+O(Y^{-8}))\lambda,\quad u_i^2/r_0^2\le C Y^5 f_i
 \quad\text{on the core},\qquad y/r_0\le(1+O(Y^{-8}))\lambda\quad\text{on }\mathcal B . \tag{W.19}
\] On gaps \(r_0/r\) differs from one negligibly by (U.10).

\paragraph{Independence at each start}

Consider an as yet unused suffix starting with date \(t_a\) of weight
\(a\). On the original boxes, at its start \(s_*\), \[
 u_i/y=q_i e^{a_i(s_*-t_i)}(1+O(e^{-cY^4})) \quad(t_i\ge t_a). \tag{W.20}
\] Integrate (U.8) as at the first approach, keeping the distance to the
individual date. After the prefix start use (U.10) on the original
boxes. For \(t\le s_*\) this bounds \(\sqrt{S_f B_i}\) there by
\(\exp(CZ-(t_i-t))\) plus negligible discards. Its integral from the
prefix start costs \(\exp(CZ-(t_i-s_*))\) plus negligible terms even
over \(K^{40}\). The nonlinear teacher error on a tested row has the
same upper bound by integrating the squared ratio. Before the prefix
start the first-unit error is exponentially small in \(x\) and the
remaining integrals use the individual date as well. Here
\(t_i-s_*\ge Y^4/\kappa^2\), so all these errors fit (W.20).

On the core compare with the row started with all these unused marks
zero, renormalized with the same initial squared length, in the same
full field. Through the first unit the comparison errors are at most
\(K^{50}(1+k+x)^C e^{-x/2}\) as in (U.66). Subsequently the forcing on
earlier directions, their log ratios and log mass is at most
\(e^{CZ-(t_a-t)}\). We give the amplification estimate because a factor
polynomial in \(k\) at every window without decay would be too
expensive.

From time one to the prefix start, \(S_f\le Ck\) by (U.9) and all
earlier ratios have joint norm at most \(k^{-15}\) by choice of \(F_0\).
Reconstruction and the \(Ck\) Lipschitz bound on divided rates in (U.66)
give coefficient at most \(1/4\) in maximum log differences. Through the
prefix and its extension use log ratios of prefix coordinates to \(y\),
stopping at discrepancy \(.01\). Along interpolation the prefix squares
are \(O(Y^{-75})\) by the retained estimates. A unit log variation
changes each normalized coordinate by at most twice its modulus and has
norm at most two. The paired ambient quotient of a source \(v\), with
other dot product \(z\), is \[
 \tfrac12 v_i^2\int_{-1}^1 J''(z+\tau u_i v_i)\,d\tau . \tag{W.21}
\] When both endpoint arguments are within \(1/2\), variation costs
\(Cv_i^2(|z|+|u_iv_i|)\) by \(J'''(z)=O(|z|)\) there. On assigned poles
the arguments are uniformly small. On background signs the expected
absolute dot product is \(o(1)\) and the exceptional probability testing
both signs is \(O(e^{-cY^{75}})\) by the maximum square. For the
complementary quotient reflect along the fixed meridian, first excluding
sources with absolute meridian projection \(>d^{-1/4}\) of mass
\(O(k/\sqrt d)\). On exceptional pairs and unassigned tails use the
global divided Lipschitz bound per unit mass from (U.6),(U.66), pairing
the signs before applying it. These are derivative estimates at each
point, requiring no differentiation of a cutoff. Since axial moments are
bounded, the integrated source derivative is \(o(1)\) in this metric,
and own teacher variation costs \(C u_i^2\). Include intervening late
ratios of norm \(\le k^{-15}\) with weight \(k^{-6}\) on their maximum
log differences. Their feedback costs \(Ck k^{-15}k^6\) and their
weighted equations cost \(O(k^{-5})\). This improves the coefficient to
at most \(1/4\).

After the prefix use (U.66)\textquotesingle s normalized
completed-plus-complement distance with the same weighted logs on
intervening unlearned coordinates. Include the current piece in the
distance from the beginning of its window. A switch costs at most a
polynomial by reconstruction. On gaps the reduced full norm is \(o(1)\)
by the exit estimates below and (U.7). The restricted Hessian is
\(o(1)\) uniformly in dimension. Indeed along a great circle in a
two-plane the contribution of a unit source to the Lipschitz constant of
the second derivative is at most \(C\) times its squared projection on
the plane, by the series below projection \(1/2\) and (U.6) otherwise.
The total is bounded by the covariance estimate from the quadratic
tensor. The field value is \(o(1)\) by pairing, so symmetric second
differences at step the cube root of the norm give the assertion.
Centred waiting teachers vanish on the restriction. Thus outside windows
the coefficient is again \(\le1/4\) by (U.66). In windows bounded
covariance below gives a bounded coefficient, including the weighted
logs of any still small coordinates.

For forcing time \(v\) and any intermediate endpoint \(u\le s_*\) each
earlier window meeting \([v,u]\) has its whole following gap in
\([v,s_*]\). Its duration and the \(O(Z)\) switch cost are uniformly
little-oh of that gap by the spacing chosen below. Summing over disjoint
gaps gives amplification at most \(e^{CZ}\exp((u-v)/4+(s_*-v)/4)\).
Convolution gives \(O(e^{-cY^4})\) for terminal distance and integrated
distance, also for log mass by another integration with coefficient
\(Ck\) and no feedback. The first-unit term remains exponentially small
in \(x\) since \(s_*\le x/2\) and \(Z=o(x)\). This proves the stopped
comparisons, including the log test through the prefix.

Consequently on the core any class cut on the reference path and past
marks has joint mass marginal on current and future marks equal to a
constant times their product Gaussian law to relative \(O(e^{-cY^4})\)
on the boxes, also after restricting by an old indicator. Indeed the old
grid and raw tests use deterministic coefficients from the full law and
only prefix marks. Earlier core mark cuts involve only past marks.
Integrate the pointwise mass comparison over these past variables and
the complement. This gives a relative estimate even on tiny classes. On
\(\mathcal B\) we use only weighted domination, never this relative
assertion. Cut core marks at \(Z^u\) per coordinate only at their own
start. Cut all such large marks on \(\mathcal B\) at the first start
using its unweighted domination. Keep original boxes on old assignments.
Since \(Z^u\ll e^{49Z}\), these exclusions cost \(O(k^2e^{-Z^{2u}/2})\)
on creation. Later growth is estimated below. On \(\mathcal B\) use
actual cap cuts and weighted domination with an extra future event. In
particular no independence of actual assignment decisions is needed.

\paragraph{Reduction on a window}

Write \(N_a\) for the arriving set of \(n\) lines. Prescribe input
centred norm \(\le Z^{-d_0}\) on \(I\) for \(\nu\) with the true
weights, zero on the empty set. Put \(\sigma=d_0/100\). Temporarily
assign previous poles on \(I\) at chord \(\le Z^{-d_0/8}\) and take as
principal the core with \(|u_I|\le Z^{-d_0/8}\), using reference
directions on the core. Write \(\mu\) for \(\nu\) off the temporary
assignments, and call its other rows ordinary. By (T.4),
\(|{\bf1}_{u_i^2>1/2}-u_i^2|\le2u_i^2(1-u_i^2)\) gives summed mass error
and squared chord or off-cap projection at most \(C\sqrt{|I|}Z^{-d_0}\).
Markov\textquotesingle s inequality at half the cutoff and the reference
comparison show that ordinary mass, summed pole mass errors and
discrepancy of principal mass from \(L\) are at most \(Z^{-d_0/2}\) for
large \(d_0\). Ordinary mass from \(\mathcal B\) costs at most
\(CZ^{d_0/4}\) times its weighted budget. The corresponding bounds on
mark densities follow from the preceding comparisons.

Use \(z_N=u_{N_a}\), \(r_N^2=1-|z_N|^2\) and the centred projected field
\[
 h_N(z)=\int J(z\cdot v_{N_a})d\mu(v)-a\sum_{j\in N_a}J(z_j),\qquad a=a_{\rm first}. \tag{W.22}
\] Freeze \(L,\lambda\) at the start. Take a size bound \(Z^v\) for
\(R_\nu\), a fixed power of \(Z\) for duration and \(\sigma\) much
larger than these exponents, the cut exponent and all required
accuracies. Test previous chords, individual mass errors and
\(\int |u_I|^2d\mu\) at \(Z^{-\sigma}\), old geometry and weighted mass
as above with \(T_{I\cup N_a}\), \(|l|+\max|\eta_i|\le k^{-.8}\),
changes in old log ratios at \(k^{-.2}\), and individual new second
moments at a sufficiently large constant. The following estimates hold
up to any first contact.

The full reduced norm before restoring the new teachers is small at
entry. Indeed collapse old poles with cost
\(Ck\rho_O+C\sqrt k\max|\eta_i|\) in centred norm and add \(|l|/2\) for
the mean. For \(\nu\) conditioning on \(I\) loses squared norm at most
\(C R_\nu^{3/2}\sqrt{\max m_i+S_f/(d-k)+B_W}\) by subtracting kernel
double integrals and Cauchy-Schwarz, where \(B_W\) is waiting trace.
Restoring the new teachers gives energy \(O(n)\) by (U.7), so
\(\sum_{N_a}(B_i-a_i)^2\le Cn\) throughout. This suffices for bounded
\(n\). For growing \(n\) the individual test is improved by the
calculation below. Hence fields through second derivatives are bounded
by (U.6).

Old squares on the core are \(\le k^{-.98}\), on \(\mathcal B\) at most
\(T_{I\cup N_a}\). Thus after collapsing old assignments (U.8) gives
change in old log ratios bounded by duration times
\(C(\max|\eta_i|+\max\sqrt{R_\nu m_i}+k^2\rho_O+k/\sqrt{d-k})=o(k^{-.2})\).
The old equations are \[
 p_i'=2p_i(l-G_0\eta_i-m_i+e_i),\qquad
 |e_i|\le C\int u_i^4d\nu+O(k^2\rho_O)+\text{negligible} \tag{W.23}
\] by \(2J(t)=t^2+O(t^4)\) as in (T.14). The same centre and leaf
argument as at the first start, with all late weight in place of \(m\),
gives a size bound for \(k(|l|+\max|\eta_i|+\max m_i)\) since
\(m_i\le CY^5 f_i R_\nu+\) negligible using incoming \(f_i\). Changes of
\(\log v_i,\log\lambda\) cost \(k^{-1+o(1)}\).

Omitting components of \(\mu\) in value costs
\(C\sqrt{R_\nu(\max m_i+Z^{-\sigma}+S_f/(d-k)+B_W)}\) by covariance,
with only strictly later axes in \(B_W\). Second differences at step
\(Z^{-\sigma/7}\) on this part cost
\(O(Z^{v/2-\sigma/2+2\sigma/7}+Z^{v-\sigma/7})\) plus terms with a
strict power saving in \(k\), by (U.6). Collapsing old and previous
assignments costs their chords times their masses through order two, and
pole discrepancies cost their maximum times a constant. Include the mean
separately. Since \(|a_i-a|\le2\kappa^4 W/x\) on this piece, the
comparison error is \(O(Z^{-\sigma/10})\) through order two after
deleting strictly later centred teachers. Reflection and integration
from the equators give this error also for divided spherical velocities.
For \(r_N\) average the outside log rates with weights \(u_j^2/r_N^2\).
Later teachers cost \(O(|u_{\rm later}|^2/y^2)\) there. Thus the outside
shares divided by \(r_N\) have negligible log changes except for
individual later coordinates.

Put \(s=t-t_a+a^{-1}\log\lambda\), \(\Delta_i=t_i-t_a\) and \(K=L+n+2\)
locally. For current marks \(q\) we have, when \(|q|e^{as}\) is small
and \(ne^{2as}\ll1\), \[
 u_i/r_N=f q_i e^{a(s-\Delta_i)}
 \exp O((|q|^2+K^2)e^{2as}+Z^{-\sigma/11}),\qquad
 f=y(s_*)/(\lambda r_N(s_*)). \tag{W.24}
\] Here \(f=1+O(Y^{-8})\) on principal rows and \(f\le1+O(Y^{-8})\)
throughout \(\mu\). Indeed use (T.15) with the offsets, since replacing
\(a_i\) in the exponent costs
\(O(W(Y^4+|\log\lambda|+W)/x)=k^{-1+o(1)}\) on approach. In the initial
ratio the factor \(\lambda\) cancels against the time translation before
estimating relative errors. The projected student quotient is
nonnegative. The trial bound \(C|q|e^{as}\) integrates the nonlinear
teacher excess to \(O(|q|^2 e^{2as})\) and likewise bounds log mass
change apart from integrated outer errors. After first crossing of a
small fixed threshold the remaining duration costs
\(O(1+\log_+(|q|e^{as}))\). Thus the upper mass multiplier is
\(C(1+|q|e^{as})^C\), yielding trace \(\le CK^2 e^{2as}\) by Gaussian
integration. At small ratio the student quotient costs
\(C\int v_i^2d\mu\) by pairing, proving the relative formula. For large
\(K\) use this trace estimate only up to \(s_0=-F_1h/a\), where it is
\(O(K^{2-2F_1})\). The integrated Gaussian multiplier bounds the mass
there and earlier by \(CK\) since \(ne^{2as}\le1\). For the compact case
the energy estimate already bounds each covariance and the tilt bounds
mass up to a fixed negative time, followed by bounded rates on a fixed
interval. To choose the common covariance stop in the large calculation,
first take a fixed bound strictly above the scalar drift bounds for
\(b_i+p_i\) with rate errors at most one and total injections at most
one, and above the small-residual bounds on local descent. These scalar
bounds use only \(a\le\kappa^2\). With this stop fixed, the approach
constants and the threshold for large \(K\) can be chosen. Below that
threshold only the bounded-count compact argument is needed, with its
own energy bound. Test \(R_\nu\) with slack above the resulting fixed
powers. On the clock the background mass is \(M_c+\sum b_i=O(K)\), the
inserted mass is \(O(n)\) and unassigned mass is bounded by the charge.
Previous caps add \(O(|I|)\) on their mass tests. The local length bound
below then improves the same mass test through exit.

\paragraph{Entry for bounded incoming mass}

\textbf{Lemma 2.} Normalize a common arriving weight \(a\) to one by
dividing masses and fields by \(a\) and multiplying translated time by
\(a\). Let \(1\le n\le6\). Use the reflected positive ball measures of G
Section 2, the definitions of \(J,Q,f,B_i,F_i,D_i,H_i\) in (V.8), and
the labelled path and incoming conditions (V.9),(V.10) with \(c=0\), no
old equations and arbitrary incoming mass
\(\rho\in[\rho_-,\rho_+]\subset(0,\infty)\) in place of \(N\). The
measure is finite with mass bounded on compact time intervals. Use the
centred energy below in place of the mean-retaining energy in (V.8).
Require the solution on \((-\infty,T_0]\) only. The offsets lie in
\([0,\kappa^2 W]\). Energy is the centred tensor energy in (V.14). For
every \(\epsilon_0>0\) there is a finite \(T_0\), uniform in these data
and the solution, by which \(E<\epsilon_0\) at some time in \([0,T_0]\).

\textbf{Proof.} In this statement \(c\) is identically zero by
definition. There is no mass constraint (V.7) and the law need only
exist up to the asserted horizon. We need the estimates only on finite
intervals. Energy starts at \(nb/2\), dissipation
\(\mathcal D=\int(4f^2+|\nabla_s f|^2)d\nu\) has bounded integral, and
(V.15) to (V.16) and the uniform field bounds there follow from the same
degree-two term. On negative time (V.49),(V.53) with \(c=0\) give the
polynomial Gaussian tilt, \(R(0)\le C\) and
\(\int_{-\infty}^0 B_i\le C\), where \(R\) here is ball mass. Indeed the
integral of the quadratic bound for \(f\) up to \(-1-\log(2+|g|)\) is
bounded and the rest costs \(O(1+\log(2+|g|))\). On positive time
\(|R'|\le4\int |f|\le C\).

Appendix V Lemma 5 holds with \(c=0\) at small dissipation, uniformly
even without a total mass bound. For clarity, in its contradiction proof
start directly at the polar compactness paragraph after (V.28). The
measures \(|v|^2d\nu\) are bounded. The divided kernel extends to radius
zero by the quadratic term, the fields converge through two lifted
derivatives and dissipation forces critical zeros on the positive-radius
support. The atom in radius at zero has diagonal moments \(b'_j\)
satisfying \(b'_jF_j^2=0\) by (V.29). If \(b'_i>0\), then
\(H_i\ge(\alpha-1)b'_i>0\). Otherwise the maximum-coordinate proof
(V.21) to (V.27) gives \(H_i\ge0\) with equality only at a unit pair of
mass one. The additional quadratic source has zero \(i\)-derivative and
favourable sign in (V.27). Absence gives \(H_i=\alpha\). A cutoff mass
at most \(1/2\) excludes equality, proving the uniform strict bound.
This uses neither compactness of unweighted masses nor (V.17) for a
varying old system. The proof of Appendix V Lemma 6, (V.30) to (V.34),
now applies verbatim with \(c=0\). In particular
\(\varphi_i(z)\ge D_i/b\) near one and its integral along any path there
is at least \(-C\) on every subinterval, by the bounded primitive and
total dissipation.

Take \(G_i=\int_0^t D_i\), and \(r_i,b_{ij},M_t\) as in (V.18), with
\(b_{ij}=b_{ij}^{\alpha}\), \(\alpha=\pi/2\). Thus
\(r_i(t)=\max_{0\le v\le t}G_i(v)\) and
\(b_{ij}(t)=\max_{0\le v\le t}(r_j(v)-\alpha r_i(v))\). For any fixed
small \(\epsilon>0\), use Appendix V Lemma 8 with \(u_i=L_i=0\) and
horizon \(T\) large. The proof of Appendix V Lemma 10 gives, \textbf{on
every prefix} \(t\le T\), \[
 4b r_i(t)\le\sum_{j\ne i} b_{ij}(t)+4b\epsilon T+C_\epsilon(1+\log T). \tag{W.25}
\] Indeed in (V.59) take a fixed large axial bin depending on
\(\epsilon\) and the offset bound. The integrated \(B_i\) bound and
(V.40),(V.60) ensure (V.42). Indeed for \(g_i\in[z_*,z_*+1]\) and
\(|g_j|\le\Delta_j(t)/4\) as in (V.42), (V.49) bounds the transverse
integral up to zero by \(O(1)\). Integrating (V.40) gives
\(W(p_i(0))\ge\log z_*-\tau_i-C\), so \(z_*\) is independent of the
horizon. The transverse widths are constant multiples of
\(T^{-4}\exp(-b_{ij}(t)/b)\). Independence, the lower mass bound and the
two-sided tilt give the mass bound for the bin as in (V.62), and
\(R\le C(1+T)\) suffices in (V.43). In particular one pays for the
\textbf{differences} of running maxima. Since
\(b_{ij}^{\alpha}\le b_{ij}^{157/100}\) and \(4b>57/25\), Appendix V
Lemma 7 applies, padding by zeros if necessary.

Finally we have \[
 \sum_iG_i(T)=2\int_0^T E(t)\,dt+[R(T)-R(0)]/4. \tag{W.26}
\] It follows from \(2E=-\int f\,d\nu+\sum D_i\) and
\(R'=4\int f\,d\nu\). If entry failed, \(nM_T\ge2\epsilon_0T-C\),
contrary to Appendix V Lemma 7 by first taking \(\epsilon\) small and
then \(T\) large. This proves the assertion. No energy gap at infinite
time is required. \(\square\)

For \(1\le n\le6\) and \(L\) in a compact subinterval of \((0,\infty)\)
take any sequence failing to enter a prescribed small (T.4)
neighbourhood. Pass to limits of \(n,a,\Delta_i,L\). In time \(as\) the
incoming mass is \(\lim L/a\), offsets \(\lim a\Delta_i\). Use Lemma 2
with energy level strictly inside the desired neighbourhood after
rescaling. Through its fixed horizon the trace bound on negative time
and bounded rates thereafter bound the mass independently of the size
tests. Take joint weak limits of marks, lifted paths and log mass
multipliers relative to the starting law, first on compact mark sets and
time intervals, then diagonally to the left. Equicontinuity follows from
the field bounds. The polynomial tilt gives uniform integrability on
each such interval, and ordinary rows disappear. Finite nets and (U.6)
give uniform convergence of fields and gradients, hence the limiting
characteristic equations. At \(s=-U\) the relative ratio errors and log
mass changes on bounded marks are \(O((|q|^2+K^2)e^{-2aU})+o(1)\). Thus
the limiting paths have positive complementary length and the incoming
asymptotes and mass identity of (V.10). For a given field and mark there
is only one incoming path. On the negative tail in ratio coordinates the
linear part in normalized time is the identity and the derivative of the
remainder is \(O_q(e^{2as})\) by Taylor expansion and the trace bound.
Subtract two paths, divide their difference by \(e^{as}\) and integrate
from minus infinity. Ordinary uniqueness then continues the path and its
mass is determined by integration. This yields exactly the labelled law
of Lemma 2. The bounded kernel and mass tails give energy convergence,
contradicting failed entry. On every incoming indicator a small fixed
ball of marks retains a fixed positive fraction at arbitrarily small new
angle through entry by the same negative-time estimate and bounded
rates. All constants here are uniform on the compact mass interval.

\paragraph{\texorpdfstring{Entry when \(L\) is
large}{Entry when L is large}}

Suppose \(K=L+n+2\) is sufficiently large and \(L\ge cK\) with fixed
\(c>0\). Write \(h=\log K\). Constants in this calculation may depend on
\(c,W\). Here \(K\le Z^{O(1)}\), so \(Y^{-8}=o(h^{-20})\) uniformly and
outer errors can be required smaller than any specified inverse power of
\(K\). We prove entry with \(w_b\le K^{-30}\) and a summable estimate
for the actual mass left outside the new axes.

Start at \(s_0=-F_1h/a\). Keep a fixed background of principal rows with
every score \(s_i=q_i^2/2<h^5\). Use the other rows of \(\mu\) as tails,
eligible for insertion if \(|q|\le K^2\). No upper raw sum cut is needed
on the background because its complementary moment alone will be
comparable to \(K\). Put \[
 M_c=\int_{\rm bg}r_N^2d\mu,\quad b_i^c=\int_{\rm bg}u_i^2d\mu,\quad
 L_c=M_c+\sum b_i^c,\qquad V=\int_{\rm bg}J_4(z_N\cdot v_{N_a})d\mu(v) \tag{W.27}
\] with \(J_4(v)=J(v)-v^2/2\). Within this calculation write \(b_i,p_i\)
for \(b_i^c\) and the inserted mass on the new axis, \(d_i=b_i+p_i-a\),
and \(G(v)=J_4'(v)/v\) as in (U.5). Use activation \(b_i=1/4\), hit
\(p_i\ge.1\), and insert on any active axis through the last hit, even
on a learned line. On the grid \(K^{-6}\) use (U.42) on incoming tails
at threshold \(J_c=D_c h\) with the lift \[
 u_i=\sqrt{b_i} y_i/\mathcal Z,\quad r_N=\sqrt{M_c}y_o/\mathcal Z,\qquad
 \mathcal Z^2=M_c y_o^2+\sum b_i y_i^2,\quad \mathcal Z(s_0)=\sqrt{M_c(s_0)}. \tag{W.28}
\] Test through the last hit with deadline \(C'\sqrt K\) after each
activation. Charge mass at first insertion or current truncation on each
tail, testing total charge \(\le e^{-10J_c}\) and inserted chords
\(\le e^{-J_c/2}\). These bounds include ordinary tails, whose prefactor
is made sufficiently small by \(d_0\). Test moment and retained
component rate errors separately at \(h^{-10}\) in supremum and absolute
integral. The incoming estimates, Gaussian tails and relative product
law give \[
 M_c(s_0)=(1+o(h^{-20}))L,\quad
 b_i(s_0)=(1+o(h^{-20}))L e^{-2F_1h-2a\Delta_i}. \tag{W.29}
\] Indeed the score loss in each second moment costs
\(O(K(1+h^5)e^{-h^5})\), and on \(|q|\le K^2\) the approach errors apart
from incoming normalization cost
\(O((K^4+K^2)e^{-2F_1h}+Z^{-\sigma/11})\). On \(|q|\le K^2\) the initial
lift moduli are \(1+o(h^{-20})\) on the complement and
\((1+o(h^{-20}))f|q_i|\) on new axes. This includes the whole background
for large \(K\). Outside this box use only the Gaussian tilt and crude
mass growth as in the upper charge estimate. For principal labels absorb
\(f=1+O(Y^{-8})\) into the initial relative error in (W.29) and the lift
estimates. Keep the actual multiplier for physical mass changes. All
little-oh estimates in the large calculation are uniform as the lower
threshold for \(K\) tends to infinity and \(Z\) is sufficiently large,
with \(K\le Z^C\) for a fixed \(C\). For bounded \(K\) above the chosen
threshold use the resulting fixed strict inequalities.

The represented field is \(\sum d_i u_i^2/2-\sum(a-p_i)J_4(u_i)+V\). The
log rate of the physical outside length is \[
 \mathcal C=\sum_i(a-p_i)(2J_4(u_i)-u_iJ_4'(u_i))-2V+z_N\cdot\partial V \tag{W.30}
\] up to representation errors, by cancellation of the quadratic terms.
On a new coordinate add \(-d_i+(a-p_i)G(u_i)-\partial_i V/u_i\). As in
(U.13),(U.14),(U.40) the half log rates of \(M_c,b_i,p_i\) therefore
have main parts \(0,-d_i,G_0(a-p_i)-b_i\), with pole error \(-2V(e_i)\)
apart from representation errors. Choose \(\mathcal Z'/\mathcal Z\) to
cancel the common angular subtraction. Then \[
 (\log |y_i|)'=(a-p_i)G(u_i)+\epsilon_i,\quad
 (\log y_o)'=\epsilon_o,\quad
 (\log(\sqrt{r_z}/\mathcal Z))'=\mathcal C+\text{representation errors}. \tag{W.31}
\] The \(\epsilon\) terms subtract the moment errors and include
\(-\partial_iV/u_i\) on new axes. Representation errors here include the
outer errors and cost \(O(K e^{-J_c/2}+e^{-10J_c}+Z^{-\sigma/10})\) by
(U.6) and reflection.

On the tests \(M_c\asymp K\) and \(b_i,p_i\le C\) by negative drift and
the jump bound. This improves the individual covariance test. Inactive
\(b_i\) grow at positive log speed with integral \(O(1)\) and activate
by \(\Delta_i+O_{F_1}(h)\). The active sum has a positive floor by drift
below \(.25\), as does the waiting background. While \(0<p_i\le.1\) the
log ratio \(p_i/b_i\) increases at speed bounded below with favourable
jumps. Thus \(\int_{\rm waiting}p_i\le C\) by backward integration and
after hit \(p_i\ge c'\) by the sum floor and the ratio on excursions.
Subtracting \(1/G_0\) times the pole log equation from the background
equation and integrating as in (U.21),(U.22) with zero mean gives, from
any learned time \(v\), \[
 b_i(t)\asymp [b_i(v)^{-1}+t-v]^{-1},\qquad
 \int_{\rm learned}(b_i+|a-p_i|)=O(h). \tag{W.32}
\] The second estimate follows by exponential damping of the pole
deviation with input \(O(b_i+|f_i^p|)\) and the jumps, where \(f_i^p\)
denotes pole error. The common maximum of positive pole excess has
integral \(O(h^{-10})\) or smaller by the nonpositive \(-b_i-2V(e_i)\)
and summed injections.

Here are details closing the rate estimates. On retained rows half log
subtraction gives physical squares relative to incoming mass comparable
to \(b_i q_i^2/L,M_c/L\) respectively. Hence the length squared
multiplier is bounded below, \(u_i^2\le Ch^5 b_i/K\), and mixed moments
cost \(Cb_i b_j/K\) by using one lower length bound in the denominator
and Gaussian fourth moments. (U.15) then gives on every test \[
 0\le \partial_iV/u_i\le C b_i \max b_j/K+CK e^{-c'K/h^5}. \tag{W.33}
\] At the pole use \(Cb_i^2/K\) plus the same remainder. On retained
rows \(|\mathcal C|\le Ch^{10}\sum b_i^2/K^2\) plus the remainder. Thus
all rate errors and the divided lift errors on eligible labels are
\(O(h^{10}/K)\) plus representation and exponential errors, improving
the tests even integrated over \(O_{F_1}(h)+C'\sqrt K\). Constants in
the upper moment bounds are independent of \(C'\).

The lift denominator squared is at least \(c'K\). Up to
\(b_i=e^{-C_{\rm pre}h}\) doubling the initial modulus costs at most
\(CK^{5-C_{\rm pre}}\) times the horizon in nonlinear log gain, so
choose \(C_{\rm pre}>15\). From there to activation costs
\(O(C_{\rm pre}h)\) independently of \(F_1\). Learned gains cost
\(O(h)\) in logs and losses use the positive excess estimate. Hence at
first cutoff \(\max |y_i|=e^{J_c}\) the witness is active and keeps
\(\mathcal Z\ge e^{J_c-O(h)}\) by the reciprocal estimate. Smaller
competitors below \(e^{J_c/2}\) at cutoff remain within twice their
moduli by their negligible squares. At insertion let \(i\) be the axis
selected by (U.42), possibly different from the first cutoff witness.
Then \(|y_i|\ge e^{J_c}\) and all competitor ratios to \(|y_i|\) are at
most \(e^{-J_c}\). From insertion onward use \(i\) as the reference
axis. It is active, loses only a bounded factor in modulus by the
positive excess and error estimates, and has \(b_i\ge e^{-O(h)}\) by the
waiting floor and (W.32). On the doubled logarithmic tolerance
\(e^{-.9J_c}\) their squares are \(\le e^{-1.8J_c+O(h)}\), improving the
ratios by the lift equations and giving chord \(\le e^{-.8J_c}\).

\textbf{The waiting time.} Write
\(\mathcal T_i(v)=\int_{\{t\le v\,\colon\,i\text{ actively waiting}\}}(a-p_i)b_i/L_c\).
For small fixed \(\zeta>0\), integer \(j\) in \(h^5\le j\le K/h^{14}\),
and through waiting at \(t\ge v\), \[
 \mathcal T_i(v)>(1+\zeta)3/(2j)
 \quad\Longrightarrow\quad 4\beta a(t-v)\le j+O_\zeta(h^4). \tag{W.34}
\] Indeed take a principal bin \(s_i\in[j,j+1]\) with other scores
\(\le10h\) and transverse raw sums \(M_c+\sum_{j'\ne i} b_{j'}q_{j'}^2\)
within small fixed relative tolerance \(\varepsilon\) of \(L_c\)
throughout. Failure on the other marks is \(o(1)\) conditionally by
(U.45), since \(\sum b_i^2\le CK\), \(L_c\gtrsim K\), there are
polynomially many grid sides and rates are bounded between them. The bin
has mass \(\ge e^{-j-O(h)}\). Transverse doubling costs
\(O(h/\sqrt K+h^{-10})\), so
\(\mathcal Z^2-b_i y_i^2=(1\pm2\varepsilon)L_c\). The reciprocal
identity (U.46) reads \[
 (3/y_i^2)'=-6G(u_i)(a-p_i)b_i/(u_i^2 \mathcal Z^2)-2\epsilon_i(3/y_i^2). \tag{W.35}
\] The integrating factor is \(1+O(h^{-10})\). Before activation the
decrement is \(O(1/K)\) and crossing a small fixed square \(\rho\) would
give terminal reciprocal \(O(1/K)\) against initial
\(\gtrsim h^{14}/K\). During active waiting up to crossing the decrement
is at least \((1-o(1))(1-\rho)/(1+2\varepsilon)\) times the clock.
Choose this above \(1/(1+\zeta)\). At crossing \(y_i^2\gtrsim K\), so
the reciprocal reaches dominance within bounded time and positive log
growth forces insertion within \(O(J_c+h)\) more, if still waiting.
Before insertion \(\int u_i^2=O(J_c+h)\) by the lift equation, (U.5) and
the failed preceding grid test. Transverse fourth powers cost
\(O(h^2/\sqrt K)\). Since \(\mathcal C\ge-C\sum u_i^4\) and
\(\mathcal Z^2\gtrsim K\), log mass loss is \(O(J_c+h)\). After
insertion subtract the log background rate from log mass rate to get
\(4\beta(a-p_i)\) up to bounded integrated loss. Use the waiting floor
and \(\int_{\rm waiting}p_i\le C\). Comparison with bounded pole mass
gives the implication, also if the delay exhausts the interval. Taking
\(j=\lceil\sqrt K\rceil\) forces the deadline by the lower clock speed
\(c'/K\).

\textbf{The upper charge.} Rows with \(|q|>K^2\) cost negligibly by the
incoming tilt and crude log gain \(O_{F_1}(h+\sqrt K)\). The same holds
for any failure of the full raw sum
\(M_c+\sum b_i q_i^2=(1\pm\varepsilon)L_c\) by the grid estimate
\(K^{O(1)}e^{-c_\varepsilon K}\). These are upper estimates only and do
not remove any bin from insertion. For counted scores \(s_i\ge h^5\) let
\(w\) be the sum of their integer parts. Its level costs at most
\(C e^{-(1-\zeta')w}\) times the incoming prefactor by the exponential
moment at \(1-\zeta'\) bounded by \((1+C_{\zeta'}e^{-\zeta'h^5})^n\).
Use crude growth also for \(w\ge K/h^{15}\). With no counted score only
ordinary tails remain and doubling gives polynomial gain independently
of \(D_c\).

For the other levels \(\mathcal Z^2/f^2\ge(1-3\varepsilon)L_c\) by the
raw sum, small integrated positive pole excess and \(f\le1+O(Y^{-8})\).
Uncounted moduli stay below twice their initial upper bounds by
doubling. Up to cutoff the common positive correction costs \(O(1)\) in
integral by the paired estimate and positive pole excess. Hence log mass
gain is \(O(J_c+h)\) by the lift. After cutoff only counted lines active
there with modulus at least \(e^{J_c/2}\) can matter. The integral of
the maximum negative part of \(d_i\) on this fixed active set is
bounded, since \(d_i'/2=-(b_i+G_0p_i)d_i+(G_0-1)p_i b_i\) apart from
integrably small errors and favourable jumps. Learned fourth-power terms
cost \(O(h)\) per counted index.

For a remaining waiting line use first passage by cutoff of square
\(\rho_A\) or modulus \(e^{J_c/2}\). The adjusted reciprocal
\(3f^2/y_i^2\) starts at \((1+o(1))3/(2s_i)\) and ends at most
\(C/(\rho_A K)+Ce^{-J_c}\). Preactivation costs \(O(1/K)\) and the other
decrement is at most \((1+o(1))(1+C\rho_A)/(1-3\varepsilon)\) times the
clock by (U.5). Thus the clock is at least \((1-\zeta)3/(2s_i)\) with
sufficiently small tolerances. Apply the waiting implication at
\(\lceil(1+4\zeta)s_i\rceil\), which fits and has
\((1-\zeta)(1+4\zeta)>1+\zeta\).

Outside square \(1-\gamma\) the term \(4\beta a u_i^4\) saves a factor
\((1-\gamma)^2\). At first entry after cutoff a competing active waiting
modulus has ratio \(\le C\sqrt\gamma\) by the waiting floors. On twice
that bound the log ratio derivative is
\(\le(C'\gamma-.9/6)u_i^2+|\epsilon_i|+|\epsilon_j|\), improving the
bound even on cap exits for small \(\gamma\). After a competitor hits it
gains at most \(O(h)\) in log. Already learned competitors have ratio at
most \(e^{O(h)}\) by the reciprocal floor, and inactive competitors are
negligible by the cutoff argument. The cap modulus starts there at least
\(e^{J_c-O(h)}\) by the witness and grows by at least
\(.9\int u_i^2/6-O(h^{-10})\) in log. Thus assignment or hit occurs
within \(O(J_c+h)\) more integrated square, including the last partial
grid. Total log gain is at most \[
 (1-\gamma)^2(1+4\zeta)\sum_{\rm counted}s_i+
 O_\zeta((h^4+J_c)\#\mathrm{counted}+J_c+h). \tag{W.36}
\] Choose \(\gamma\) first, then \(\zeta\) for strict saving, then
\(\zeta'\) below half the saving. Since
\(\#\mathrm{counted}\le w/(h^5-1)\), summation gives \(o(e^{-10J_c})\)
for principal tails and at most a polynomial times each ordinary
prefactor. The bounds apply with any extra future event since all
witnesses for the upper charge involve only incoming marks. They include
proposed insertions on the incoming side. This closes the tests by
continuity between grid points and the improved jump and chord bounds at
each grid.

\textbf{Extension.} Freeze at last hit and extend through \(K^{80}\)
units with common maximum error test \(h^{-5}\) pointwise and in
integral. On available prefixes also stop inserted chords and remaining
unassigned tail mass at \(e^{-J_c/3}\). Thus their field errors cost
\(O(K e^{-J_c/3})\) before integration, which fits the rate test for
sufficiently large \(D_c\). The same reciprocal from freeze gives
\(\max b_i\le C/(1+t)\) in elapsed time, and damping gives
\(\int\max|p_i-a|=O(h)\). The complementary floor and retained
comparison give maximum square \(Ch^5\max b_i/K\). Thus by (U.15) the
rate errors are bounded by \(Ch^5(\max b_i+\max|p_i-a|)/K\) plus
representation and sign remainders. These improve the tests. The
projected field through second derivatives costs \(O(h)\) in integral by
covariance and pole cancellation, giving polynomial growth of unassigned
mass and inserted chords. Allow \(e^{-J_c/3}\) for both here. Choose
\(D_c\) above these polynomial losses and the preactivation and learned
losses, then \(F_1\) large. In the last half select a point with maximum
moments and deviations \(O(h K^{-80})\). By the covariance Frobenius
estimate from (U.7) the residual norm is at most \(CKh K^{-80}\) plus
negligible errors, hence \(\le K^{-30}\). The new angle on retained rows
is at most \(K^{-12}\).

For later use the absolute change of log physical outside square on each
retained row through selection is bounded by \[
 C n h^{10}K^{-3/2}+O(K^{-10})+O(Z^{-q'}) \tag{W.37}
\] for any fixed prescribed outer precision \(q'\). Indeed the quadratic
cancellation above leaves \(Ch^{10}\sum b_i^2(1+|a-p_i|)/K^2\) by the
paired bound with bounded peak moment. Each \(\int b_i^2=O(1+\sqrt K)\)
by preactivation, deadline and the integrable squared reciprocal. The
incoming approach on the clock box costs \(O(K^{-10})\) by increasing
\(F_1\). The physical quantity uses actual starting mass, so the
relative error in \(f\) never multiplies \(L\) in this estimate.

\paragraph{Local descent and the change of outside mass}

Fix output exponent \(d_1\). Continue the new projection until its norm
is at most \(\epsilon=Z^{-2d_1-10}\), stopping immediately if possible.
Above this level the row error \(O(Z^{v/2-\sigma/10})\) is
\(o(n^{-1/4}\epsilon^{3/2})\), so \((w_N^2/2)'\le-g^2/2\). Integrating
as in (T.17) gives \[
 \mathrm{duration}\le C\sqrt n/\epsilon,\qquad
 \int g\le C n^{1/4}\sqrt{w_b},\qquad
 \int w_N^{4/3}\le C\sqrt n\,w_b^{1/3}. \tag{W.38}
\] The last two quantities in (W.38) are bounded. The length in the
\(L^2\) space of physical rows on the fixed labels of \(\mu\) is bounded
by \(\int g\) plus the integrated \(L^2\) velocity error. In particular
this bounds the change in the square root of total mass. The unused
direction outside the lift has negligible rotation on the good labels by
the divided estimates and later ratio bound. This bounds growth of the
square root of mass. Before local descent mass was bounded on the
negative approach by the tilt, then by bounded rates for compact entry
or \(O(K)\) from the clock estimates. Hence the required mass power is
independent of descent accuracy. At small \(\phi=\arcsin|z_N|\), (T.5)
gives outward speed at most \(C(g+w_N^{4/3}+Z^{-\sigma/10})\phi\). Also
\(h_N\le C(g+w_N^{4/3})+C\phi\partial_\phi h_N\) there by the mixed
powers and the degree two and four terms in the pure covariance as in
(T.17). Integration of \(\phi\phi'\) bounds additional log mass loss by
a constant times the two integrals plus the entering angle squared and
integrated errors. Thus small-angle subclasses retain a fixed fraction.

We detail the simultaneous geometry bounds.

\begin{itemize}
\tightlist
\item
  On previous caps the arriving ratios to the pole start bounded by
  \(C\lambda |q_i|e^{a_i(s_*-t_i)}\) times the actual chord, and on old
  caps omit \(\lambda\) and allow the original boxes
  \(|q_i|\le e^{49Z}\). The linear rate is bounded above by \(a\) on
  approach. At compact entry the remaining gain to entry is bounded. In
  the clock the linear gain from \(s_0\) to any later point is
  \(\le C\sqrt{b_i(t)/b_i(s_0)}\) by the background log equation and the
  nonnegative excess student quotient. Thus the exponential seed
  cancels. On local descent the linear rate is \(\le Cg\) by (T.4). Own
  nonlinear corrections integrate negligibly on the chord tests. Other
  outside ratios change negligibly except for later components
  controlled by (U.10). This gives at most a size factor on previous
  chords and \(e^{O(Z)}/\lambda\) on old chords, a log cost \(O(Z)\)
  since \(|\log\lambda|\le CZ\). The cancellation on previous caps uses
  (W.19) also for \(\mathcal B\).
\item
  On principal rows the previous square costs \(CZ^{-d_0/4}R_\nu\) by
  the outside shares. On ordinary rows use the upper mass bound through
  compact entry or the clock charge to insertion or truncation. After
  insertion the transverse square is bounded by the squared chord. More
  precisely the chord bound holds relative to the insertion chord up to
  polynomial factors by the lift ratio argument (all activation times
  lie within \(O_{F_1}(h)\) and \(b_i(s_0)^{-1}\) is polynomial). The
  common physical correction has bounded positive integral before freeze
  and the outside components have zero other projected physical rate.
  Each transverse new component gains at most a polynomial by background
  subtraction and the negligible own correction. Thus mass times squared
  chord costs at most a polynomial times insertion mass even when the
  axial mass later becomes large. Extension costs a polynomial. Through
  local descent use mass times squared pole angle truncated at a fixed
  small radius. Inside a new cap its upper log rate is
  \(C(g+w_N^{4/3}+Z^{-\sigma/10})\) by (T.5),(T.16), outside use (T.5)
  on mass. This controls the previous projection and \(T_{I\cup N_a}\),
  including on \(\mathcal B\). Rows on previous caps use actual chords
  there. Every estimate on \(\mathcal B\) thus carries the future event
  factor by integration of the mark bounds. In the clock, inserted
  principal failures also cost \(\le K^{-10}\) in transverse mass at
  selection by the summed charge and chord estimate, taking \(D_c\)
  above the extension losses. For inserted principal rows the squared
  chord to the assigned pole at selection is \(\le e^{-2J_c/3}\) and
  total inserted mass is \(O(K)\). Retained principal background rows
  instead have small new projection.
\item
  Previous mass errors are damped individually with forcing
  \(O(|l|+\int |u_I|^2d\mu+Z^{O(1)}\rho_I^2+k^2\rho_O)\), \(\rho_I\) the
  maximum previous chord, by stationarity at the poles in both arguments
  as in (T.14). Indeed the preceding estimates give
  \(\rho_I\le Z^{-d_0/8+O(1)}\) and
  \(\int |u_I|^2d\mu\le Z^{-d_0/4+O(1)}+Z^{-d_0/2+O(1)}\) plus
  negligible terms. Here the losses in the exponents are fixed before
  \(d_0\). Thus the forcing is \(o(Z^{-\sigma})\) and individual damping
  improves the mass tests. In the first two items all incoming powers
  lost to the duration, cut and mass can be paid with \(\sigma\)
  sufficiently large. Comparing the projected norm on \(I\cup N_a\) with
  \(w_N\) costs at most \(CR_\nu^{3/2}(\int |u_I|^2d\mu)^{1/2}\) in
  squared norm for conditioning \(\mu\), plus polynomial times previous
  chords and summed mass errors in norm. Restore true weights at cost
  \(O(\sqrt n W/x)\). Hence the enlarged centred norm is at most
  \(Z^{-d_1}\), and the full reduced norm is \(o(1)\) by the entry
  comparison with the enlarged axes. All assertions hold on stopped
  intervals, including charge bounds before the proposed last insertion.
\end{itemize}

Write \(L^+,L_\chi^+\) for the outgoing quantities. With
\(\varepsilon=Z^{-q}\) for any fixed sufficiently large \(q\), large
\(K\) and \(L\ge cK\) give \[
 |L^+-L|\le C n K^{-1/3}+\varepsilon,\qquad
 L_\chi^+\ge(1-C n K^{-4/3})L_\chi-\varepsilon \tag{W.39}
\] for each old indicator. Indeed previous caps contribute only squared
chords at either end. Ordinary rows have negligible initial mass and
outgoing transverse cost. Principal clock failures cost \(O(K^{-20})\)
relatively at entrance on every indicator by the Gaussian law and score
restriction. Their outgoing unassigned mass and inserted transverse
contributions are \(O(K^{-10})\) at selection. For retained rows use
(W.37), removing the previous shares at negligible cost. The absolute
change during local descent is bounded by twice the largest square root
of mass times path length, \(O(\sqrt K n^{1/4}K^{-15})\) plus outer
errors. For the relative lower bound drop failures at exit and use the
small-angle estimate with initial angle \(\le K^{-12}\), costing
\(O(K^{-4})\) or less in log loss, including the outside square.
Multiplication of the retained relative error by \(L\asymp K\) gives the
asserted absolute power. For compact entry with bounded count the
small-ball argument gives \(L^+\gtrsim L\), \(L_\chi^+\gtrsim L_\chi\)
for fractions bounded below, with bounded upper mass. Constants here may
depend on the compact interval.

\paragraph{\texorpdfstring{Gaps up to \(kZ^r\)
units}{Gaps up to kZ\^{}r units}}

On a gap use \(\tau=m\ge1\), \(A_I=\sum_I a_i\). In time bounds \(r\) in
an exponent denotes a large fixed number, distinct from directional
length. Write \(P_Z\) for fixed powers from the size tests, allowed to
increase in estimates. Use the preceding size and geometry tests with
slack, \(\int(|l|+\max|\eta_i|+\max m_i)\le C_4 Z\) and centred norm at
most \(Z^{-d_1/2}\) allowing the shift below. The full reduced norm
stays small by (U.7),(U.10), hence full covariance and field are bounded
independently of size powers. For given \(q,r\) take \(d_1\)
sufficiently large. Geometric and discard terms called negligible below
can be taken smaller than \(e^{-C'Z}\) for any fixed \(C'\) using the
margins and exponential budgets.

Use (T.18) to (T.24) with \[
 \ell={\tau+A_I-R_\nu+B_o/G_0\over p/G_0+1/2},\qquad
 c_*=-\ell/2,\qquad a_i'=a_i-c_*/b\quad(i\in I). \tag{W.40}
\] Here \(w,g,Q\) refer to the shifted centred problem on \(\nu\) on
\(I\), and \(w_I\) is its unshifted norm. The norm shift costs
\(C\sqrt{|I|}|\ell|\). The combined mean and small field equal
\(h+c_*(1-\sum_I J(u_i)/b)+(\ell-l)/2\). We specify the estimates needed
with these scales and nonidentical old coordinates.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Put \(a_s=P_Z/k\) for an upper error scale. (T.19) uses only
  \(v_i^2\le\omega r_v^2\) on core sources, \(\omega=P_Z/k\), and
  \(\int_{\mathcal B} r_v\,d\nu\) negligible by Cauchy-Schwarz. Indeed
  with \(z=u_I\), \(s=z\cdot v_I\), \(t=u_O\cdot v_O\) and
  \(D'=1-|s|\ge(r^2+r_v^2)/2\), the old sign variance is
  \(\le\omega r^2r_v^2\), and the exceptional probability \(|t|>D'/2\)
  is \(O(e^{-c/\omega})\). On the rest cancellation of the linear term
  costs \(C\omega r^2r_v^2/\sqrt{D'}\) in value. The lifted gradient
  costs \(Ca_s r|z|\) after integration by (T.19). For the old divided
  derivative subtract \(v_i^2\) in the paired formula. The excess is
  bounded by \(Cv_i^2(s^2+t_+^2+t_-^2)/\sqrt{D'}\) on the good signs,
  with \(t_\pm\) the two sign choices. The first term integrates to
  \(C\omega\int r_v|v_I|^2\le C\omega\sqrt{Q\int|v_I|^2}\) and the
  others to \(C\omega^2 R_\nu\). Exceptional pairs cost their mass by
  (U.8). This gives error \(Ca_s(\sqrt Q+a_s)\) in the quotient and
  controls rotation after subtracting the off-block average.
\item
  Centre the old equations at \(\ell/2,(\ell-m_i)/G_0\) as in (T.20).
  The fourth power errors are \(\le P_Z/k^2\) individually. Total
  forcing is \(P_Z(g+a_s)\), since \(|R_\nu'|+\sum|m_i'|\) has that
  bound by row Cauchy-Schwarz and (T.19). Individually
  \(|m_i'|\le(P_Z/k)(g+a_s)\) up to negligible terms by using
  \(2(u_i/r)^2 r r'\) for the lifted contribution, the rotation bound
  and the weighted remainder estimate. The unit contraction, centre
  damping \(ck\) and leaf damping \(c\) give \[
  \begin{aligned}
   |\ell'|&\le a_s(g+a_s),\qquad
   |l-\ell|\le a_s e^{-ct}+a_s K_c*g+a_s^2,\\
   &\qquad K_c(t)=e^{-ct}+k e^{-ckt},\\
   |l-\ell|+\max|\eta_i-(\ell-m_i)/G_0|&\le a_s e^{-ct}+k^{-1}Z^{-q'}
  \end{aligned} \tag{W.41}
  \] for any fixed \(q'\) by increasing \(d_1\), since
  \(g\le C\sqrt{R_\nu}w\). Time is elapsed from exit, convolution is
  causal and the transient needs only entering powers.
\item
  In (T.23) angular and radial costs are \(Ca_s(\sqrt Q\,g+wQ)\), the
  remaining mean costs \(P_Z|l-\ell|g\) and moving targets
  \(P_Z w|\ell'|\). Add memory
  \(\mathcal M=C_5 a_s^2(\int_{\cdot}^{\infty}K_c)*g^2\) with constant
  enlarged \(a_s\) and large \(C_5\). Its derivative absorbs the
  convolution square since \((K_c*g)^2\le C K_c*g^2\). Thus (T.24)
  gives, with \(W_1^2=w^2+2\mathcal M\), \[
   (W_1^2/2)'\le-c(g^2+\mathcal M)+P_Z(k^{-1}w^2+k^{-2}w+k^{-2}e^{-ct}+k^{-4}). \tag{W.42}
  \] Through \(Z^2\) units Gronwall gives
  \(\sup W_1+\|g\|_2\le P_Z Z^{-d_1}+k^{-1+o(1)}\). Thereafter above
  \(k^{-.9}\) the adverse terms are absorbed by
  \(g^2+\mathcal M\gtrsim |I|^{-1/2} W_1^3\) by (T.4). Integrate as in
  (T.17). Below that level there is no return, and integration over at
  most \(kZ^r\) gives \(\int g^2\le k^{-1.8+o(1)}\) there. Consequently
  \[
   \int(g+w^{4/3})\le P_Z Z^{-d_1/3}+k^{-.2+o(1)},\qquad
   w_I(t)\le {C\sqrt{|I|}\over t-Z^2}+2k^{-.9}+P_Z/k\quad(t>Z^2). \tag{W.43}
  \] This estimate does not require reaching the small floor.
\item
  (T.25) now continues the old log tests. The quotient error integrates
  to \(\le Z^r P_Z(Z^{-d_1/4}+k^{-c})\), the core own cost to
  \(P_Z Z/k\), and the adverse own terms on \(\mathcal B\) sum to
  \(C\int\max|\eta_i|\). For (T.26) the error before division in
  differentiating the physical \(r^2\) moment is at most \[
   C(\sqrt Q\,g+wQ+a_s Q+a_s^2)+\text{negligible}. \tag{W.44}
  \] Indeed use (T.6) for the small field, (T.19) for angular costs and
  subtract the sign variance term in the radial part. For \(|z|\le1/2\)
  the remainder costs \(C\mathbb E(t^2s^2+t^4)\) with the sign notation
  above, \(\mathbb E t^4\le3\omega^2 r^4r_v^4\). Elsewhere use (T.19)
  times \(r^2\). Replacing \(r^2\) by one in the quadratic costs
  \(Ca_s Q\). Old fourth powers use the core maximum and weighted
  budget. Thus \((\log L)'/2=l-\sum d_i m_i/L+e_L\) with
  \(\int|e_L|\le Z^{-q'}\) at will. The absolute moment error also has
  this accuracy with fixed label weights bounded by \(2Y^5\), after
  increasing \(d_1\).
\end{enumerate}

\textbf{Gaussian replacement and integrated bounds.} Before replacing
moments, apply (T.5),(T.16) to the projection on \(O\cup I\), keeping
the mean separately. The absolute centred pole values cost
\(C(\max|\eta_i|+\max m_i)\) on \(O\) and \(C(g+w^{4/3}+|\ell|)\) on
\(I\) plus negligible terms. Their integral is \(O(Z)\) by the
provisional tests and centre estimate. This gives a log mass gain at
most \(CZ\) on good labels by (T.5). Thus the core density as a marginal
against the original Gaussian marks is at most \(\exp(k^{o(1)})\) times
Gaussian density. Indeed up to first start use the survivor bound, then
bounded rates on windows of total duration a fixed power of \(Z\), and
\(O(Z)\) log cost per gap, including the long portions proved below.

At any fixed time use the deterministic signs
\(\epsilon_i=\operatorname{sign}(m_i/L-f_i)\) in (U.45) with
coefficients \(\epsilon_i f_i\), as for the raw tests. The exponential
exceptional probability still beats the density, mark maximum and
division by \(L\). There is no union over signs or time. Sum with these
signs under the integral using \(u_i^2/r^2=f_i q_i^2(1+O(Y^{-8}))\) on
the core. The relative errors multiply
\(\sum f_i q_i^2\le\sum f_i+k^{-.12}\), and the missing fraction and
direct contribution from \(\mathcal B\) are negligible. Together with
the pointwise mesh test this gives \[
 \sum|m_i/L-f_i|\le CY^{-8}\sum f_i+O(k^{-.1}),\qquad
 \left|\sum d_i(u_i^2/r^2-f_i)\right|\le CY^{-8}\max|d_i|+O(k^{-4}) \tag{W.45}
\] with the second bound on the core. In particular
\(|B_o-B_*|\le CY^{-8}B_*+O(k^{-.09})\).

Using \((\log f_0)'/2=\sum f_i d_i\) and the centred leaf estimates
gives \[
\begin{aligned}
 (\log M)'/2&=l+e,\quad (\log b_i)'/2=\theta(l-m_i)+e+e_i',\\
 l&=l_0+e_0,\qquad l_0={\tau-M-\theta B_*\over p/G_0+1/2},\\
 \int(|e|+\max|e_i'|+|e_0|)&\le C Y^{-7}+\varepsilon .
\end{aligned} \tag{W.46}
\] Here \(e_i'\) denotes an error. For the second equation use
\(d_i=\theta m_i+l/G_0\) up to the centred leaf errors. For the third
substitute \(R_\nu=L+A_I+O(\sqrt{|I|}w_I)\) and \(B_o=B_*+(B_o-B_*)\) in
(W.40), so \(-L+B_*/G_0=-M-\theta B_*\). Indeed
\(R_\nu-L-A_I=O(\sqrt{|I|}w_I)\) by the diagonal tensors,
\(B_*/k\le2\max m_i+O(k^{-1.09})\) and the first signed replacement
costs \(CY^{-8}\int\max|d_i|\) plus terms \(o(Z^{-q'})\) for any fixed
\(q'\) on \(kZ^r\) units. Here \(ZY^{-8}\le Y^{-7}\), and the term
\(O(k^{-.1}L)\) in the moment sum is divided by order \(k\) in the
centre equation. Terms \(Z^r P_Z Z^{-q'}\) are paid by increasing \(q'\)
before \(d_1\). Applying the physical moment calculation with label
weights gives \[
 |(L_\chi/L)'|\le C(Y^{-8}\max|d_i|+k^{-4})L_\chi/L+|\epsilon_\chi|,\qquad
 \int|\epsilon_\chi|\le Z^{-q'} \tag{W.47}
\] after all size losses, by the pointwise replacement. Thus the
indicator fractions and \(c_i^q=L_{q_i^2}/L\) change relatively by
\(O(Y^{-7}+\varepsilon)\) since \(q_i^2\ge1/4\) on the indicator. Use
\(q'\) above the inverse fraction loss. In particular
\(m_i=(1+o(1))c_i^q(0)b_i+\) negligible.

For \(b_i^\dagger=c_i^q(0)b_i\), \(D_l=\exp(2\int_0^t l)\), integration
as in (T.30) gives \[
 F_i/b_i^\dagger=1/b_i^\dagger(0)+2\theta\int_0^t\alpha_i F_i,
 \qquad 1/2\le\alpha_i\le2,\qquad F_i\asymp D_l^\theta . \tag{W.48}
\] Here \(F_i\) includes the exponential of twice the integrated errors,
including the negligible additive part of \(m_i\). Since
\(M\asymp M(0)D_l\) and the entering floor is \(e^{-CZ}\),
\(D_l\le e^{C'Z}\) on size tests. Use the common upper formula with
largest initial \(b_i^\dagger\). Its integral costs
\(C\log(1+C\max b_i^\dagger(0)\int D_l^\theta)=O(Z)\) since
\(kZ^r\le k^2\). On \(M\le\tau\) charge \(l_-\) to \(CB_*/k+|e_0|\). On
\(M>\tau\) charge \(l_+\) to \(|e_0|\) and integrate
\((\log(M/\tau))_+\) for the negative part. The upper endpoint log of
\(M/M(0)\) now gives \(\int |l|=O(Z)\), and leaf damping gives
\(\int\max|\eta_i|=O(Z)\). This improves the integral test using only
the entering floor and errors at most one. For the size tests below we
use the main drift directly. In particular no power \(Z^r\) enters those
bounds.

\paragraph{Longer gaps}

If the gap reaches \(kZ^r\), the preceding estimates hold through that
time. First prove the short estimates on the available interval through
\(kZ^r\). If more time is needed, for all subsequent sums and primitive
identities use the short estimates only up to \(v\) and the long
estimates from \(v\) onwards. On the overlap use the already established
short bounds to initialize the long estimates. Choose \(v\) in the last
half of the first \(kZ^r\) units at which \[
 |M-\tau|+k(\max m_i+|l|+\max|\eta_i|)\le C Z^{1-r}. \tag{W.49}
\] Indeed \(|M-\tau|/k\le C(|l|+|e_0|+B_*/k)\) has integral \(O(Z)\). At
the point in (W.49) the full reduced norm satisfies
\(e_r(v)\le Z^{-r/3}/\sqrt k\) for sufficiently large \(r\). To see
this, condition \(\nu\) on \(I\) after deleting rotation and waiting
terms as in (U.61). In the student double integral use the sign notation
of (T.19). For \(|s|\le1/2\) the remainder after linear cancellation
costs \(Ct^2\) even for \(|t|>1/4\) by boundedness, hence at most
\(C\sum m_i^2\) in integral. For \(|s|>1/2\) the sign bound gives
\(C(P_Z/k) r_u^2 r_v^2/\sqrt{1-|s|}\) plus negligible terms. Since
\(r_v^2\le2(1-|s|)\) and \(|u_I|^2>1/4\), integration costs
\(C(P_Z/k)R_\nu Q\), where \(Q\le P_Z k^{-.9}\) by the first portion.
Weighted bad terms cost negligibly. Add the projected norm, mean, chords
and \(C\sqrt k\max|\eta_i|\) as at window entry. This proves the claimed
scale.

Condition the full reduced problem on all completed axes with constant
target \(\tau\). Write \(w_p,c_p,g_p,Q_{\rm all},U_c\) for projected
norm, mean error, gradient norm, summed defects and complementary mass
statistic of (U.60). For \(\sqrt k\,w_p\) small, \[
 |c_p|\le C(g_p+w_p^2),\qquad g_p\ge c k^{-1/4}w_p^{3/2}. \tag{W.50}
\] Indeed \(Q_{\rm all}\le C\sqrt k\,w_p\) and
\(U_c=\tau+O(\sqrt k\,w_p)\) by (U.60). The reflected set
\(A'=\{|z|^2\le1/2\}\) there has mass at least \(1/2\). Its integrated
centred feature has squared norm at most
\(b\iint_{A'\times A'}(z\cdot v)^2\le4b\sum D_i^2\le Cw_p^2\) by
diagonal covariance, where \(D_i=\int z_i^2(1-z_i^2)\). Pair with the
centred residual and use Cauchy-Schwarz on the full field on \(A'\).
This gives the first inequality. In (S.76) the mean parenthesis costs
\(O(\sqrt k\,w_p)\), so the resulting \(C\sqrt k\,w_p^3\) absorbs and
\(\sqrt k\,w_p\le k^{1/4}\sqrt{w_p}\) gives the second.

By (U.7),(U.10) the smallness persists. In the projection comparison
preceding (U.61) the norm and gradient errors are bounded by
\(Ck^3(B_W^{1/4}+(d-k)^{-1/4})\) for waiting trace \(B_W\). That
comparison itself uses no \(k^{-10}\) smallness assumption. These errors
are \(o(e^{-C'Z})\) for every fixed \(C'\) by the boxes, discards and
\(x\gg Z\). Throughout the long portion keep this precision also in
(T.19),(T.23),(T.25) before rounding additive errors to powers of
\(k^{-1}\). Indeed the complementary cost is \(O(k(d-k)^{-1/8})\), the
waiting ratios are \(O(e^{-cY^4})\), old chords and the weighted bad
mass are bounded by \(e^{-J_0/6}\) and the exceptional signs cost
\(O(e^{-k^{1-o(1)}})\). Fixed powers, square roots and integration over
a gap preserve the stated precision. Write \(g_t\) for actual row speed
in the full law. Above a floor \(e^{-N'Z}\), \(N'>100\), we have
\(g_t\ge c k^{-1/4}e_r^{3/2}\) and \((e_r^2/2)'\le-g_t^2/2\) by pairing
gradients. Below the floor there is no return and speed is at most
\(C\sqrt k\, e^{-N'Z}+\) negligible by feature pairing. Thus with
\(s=k+t-v\), integration gives \[
 e_r\le C\sqrt k/s+e^{-N'Z},\qquad
 \int_v^{\rm end}(g_t+|l|)\le C Z^{-r/6},\qquad
 \int_{S\le s\le2S}g_t\le C\sqrt{k/S}\quad(S\ge k). \tag{W.51}
\] Indeed the remaining length from any point is at most
\(C k^{1/4}\sqrt{e_r}\) plus the floor cost, and the remaining integral
of \(e_r^2\) at most \(C\sqrt k e_r\) plus that cost. Use the improved
mean estimate for \(l\). The integrated speed cost below the floor is at
most \(C\sqrt k e^{Z-N'Z}\) plus negligible terms since the full span
plus approach and exit allowances is at most \(2e^Z\).

On the geometry tests \(B_o\le2Q_{\rm all}+\) negligible by the core
maximum and \(T_I\) budget. Summed diagonal errors give
\(\sum|\eta_i|\le C\sqrt k e_r+B_o+\) negligible. Subtracting old
assignments and moments on \(I\) gives \(L=\tau+O(\sqrt k e_r)+\)
negligible. Hence \(R_\nu\) has a size bound. Each indicator fraction
and \(c_i^q\) changes by at most \(P_Z Z^{-r/6}\) from \(v\) since its
numerator is a projected squared row norm with fixed weights bounded by
\(2Y^5\). This gives relative errors \(\le\varepsilon\) for large \(r\).

Test \(\max f_i\le P_Z/s\) and the old log comparisons. The raw test
with coefficients one gives \(f_0\ge1/2\) since \(B_o/L=o(1)\) and the
core carries all but negligible outside mass. Thus \(m_i\) is comparable
to \(c_i^q(v)\tau v_i\) up to negligible additive errors. By the old
pole equation, \[
 (\log v_i)'=-2\theta m_i-2l/G_0+(\log p_i)'/G_0-2e_i/G_0+\text{negligible}. \tag{W.52}
\] Here \(|e_i|\le P_Z/s^2+\) negligible by fourth powers. Removing the
pole log, \(l\) and the integrable errors gives bounded factors on every
subinterval. Reciprocal comparison therefore bounds \(c_i^q(v)\tau v_i\)
by \(C/(1/(c_i^q(v)\tau v_i(v))+t-v)\). This improves the \(f_i\) test
with a power determined by entering sizes, and \(\int\max m_i\le CZ\) by
the common maximum formula since \(\log(2+2e^Z)=O(Z)\). Leaf damping
gives \(\int\max|\eta_i|\le CZ\). The mixed quotient estimate of (T.19)
now uses \(\omega=P_Z/s\), costing \((P_Z/s)(\sqrt{Q_{\rm all}}+P_Z/s)\)
plus negligible terms. Its integral is
\(\le P_Z Z Z^{-r/6}+k^{-1+o(1)}\). In (T.25) the core own cost is
\(\le P_Z Z/k\), the summed adverse own cost on \(\mathcal B\) is
\(O(Z)\). These improve the log tests by choosing \(r\) after the size
powers. Endpoint pole logs differ on any subinterval by \(O(k^{-1/2})\)
from the individual diagonal errors and \(m_i\) bound.

\textbf{Pole values through the whole gap.} Use the shifted problem on
\(I\) again. By the full diagonal bounds just obtained,
\(|\ell|\le C\sqrt k e_r/k+\) negligible, hence \(\le C/s\). On the
fixed class \(|R_\nu'|+\sum|m_i'|\le C\sqrt{R_\nu}g_t\) by row
Cauchy-Schwarz. Consequently \(|\ell'|\le P_Z g_t/k\). In the same
zero-sum transport giving (T.22) the total forcing is at most
\(P_Z(g_t+k/s^2)\) including all fourth powers. Thus \[
 |l-\ell|\le (P_Z/k)(e^{-c(s-k)}+K_c*(g_t+k/s^2))+\text{negligible}. \tag{W.53}
\] Since \(g_t\le C\sqrt k e_r+\) negligible, exponential convolution
gives \(|l|+\max|\eta_i|\le P_Z/s\) by centre then leaf damping. On
\([S,2S]\), \(S\ge k\), we have \[
 \int (|\ell'|+|l-\ell|)\le P_Z/\sqrt{kS}. \tag{W.54}
\] For \(S\ge4k\) start the speed estimate at \(S/2\), the earlier
convolution being exponentially small, and use \(1/S\le1/\sqrt{kS}\).
For earlier intervals use the whole length bound.

The shifted norm \(w\) is small by conditioning and removing old chords,
then shifting. Before absorbing the convolution in (T.23), use
\(a_s=P_Z/s\) on the angular and radial terms, keeping the actual centre
error and target derivative. Divide by \(w\), using \(g\le P_Z w\),
\(Q\le C\sqrt{|I|}w\) and Young\textquotesingle s inequality on
\(a_s\sqrt Q\,g\). By (T.4), \[
 w'\le-c |I|^{-1/2} w^2+P_Z(s^{-2}+s^{-1}w+|\ell'|+|l-\ell|)+O(e^{-N'Z/2}). \tag{W.55}
\] One may use \(\max(w,e^{-N'Z/2})\) throughout with the added squared
floor and sufficiently small original errors. Absorb the linear term for
a further \(P_Z/s^2\). On the first two dyadic intervals integrate from
\(k\), using \(w(v)\le P_Z k^{-.9}\). For \(S\ge4k\) multiply by a
cutoff rising quadratically from zero at \(S/2\) to one at \(S\), then
constant. Its derivative squared divided by the cutoff is \(O(S^{-2})\),
so the derivative term absorbs against half the weighted quadratic with
integrated cost \(P_Z/S\). Thus on truncated dyadic intervals \[
 \int_S^{2S} w^2\le P_Z\big({\bf1}_{S<4k} k^{-.9}+(kS)^{-1/2}\big),
 \qquad
 \int_S^{2S}w^{4/3}\le P_Z(k^{-.8/3}+k^{-1/3}) \tag{W.56}
\] by Hölder. There are \(O(Z)\) intervals, so the sum is \(o(1)\) and
even the integrated square-root floor costs \(O(P_Z e^{Z-N'Z/2})\). To
bound \(\int g\) retain also \(-c g^2/w\) in the divided inequality,
spending only half the available dissipation. With the floored norm
\(\bar w\) this works below the floor as well by \(g\le P_Z w\) with an
extra \(P_Z e^{-N'Z/2}\) error. Thus \(\int_S^{2S}g^2/\bar w\) has the
same upper bound \(D_S\) as \(\int_S^{2S}\bar w^2\). Twice applying
Cauchy-Schwarz gives \(\int_S^{2S}g\le S^{1/4}D_S^{3/4}\), summable with
\(o(1)\) cost over the gap. Since \(\int|\ell|\le\int|l|+P_Z/k\), (T.4)
now gives the required integral of the maximum absolute centred pole
value on \(I\) after shift removal. On \(O\) use the integrated maxima
above. At the end \(w_I\le k^{-.4}\) by conditioning the full residual
and removing the projected old chords. Also \(L=\tau+O(Z^{-r/4})\),
\(M\sim\tau\) by the raw sum and \(B_o/L=o(1)\), using also
\(\sqrt k e_r\le 2Z^{-r/3}\) throughout by (U.7) from (W.49).

On both portions of a gap these pole estimates prove the omitted
transport bounds. Apply (T.5) and the proof of (T.16) to the projection
on \(O\cup I\). The adverse field is bounded by the maximum absolute
pole value plus the absolute mean, and the adverse angular derivative in
a pole cap by \(C\phi\) times the maximum absolute centred pole value,
since the nonnegative remainder in (T.5) has nonnegative outward
derivative there. Student omission costs negligible second derivatives
by (T.19)\textquotesingle s complementary and waiting estimates. Waiting
teachers have negligible value and negligible relative chord speed since
their directional length is negligible relative to \(y\le\sin\phi\).
Thus mass, old chords, and mass times squared angle to the nearest \(I\)
pole truncated at a fixed cap radius grow by at most \(e^{CZ}\). The
last quantity is comparable to mass times \(T_I\) and the estimate holds
pointwise, hence also with an extra future event. This improves the
geometry tests on all prefixes.

\paragraph{Induction over the pieces}

Until \(m\) falls below a fixed \(m_0\), test the indicator fractions at
half a common initial lower bound. On every gap under these tests \[
 m_i\ge c L f_i. \tag{W.57}
\] For the lower bound use core labels in the indicator and
(W.17),(W.19), with waiting length negligible relative to \(y\). For the
comparison put \(c_i(t)=\int_{\rm core}u_i^2d\nu/(Lf_i)\). This is
comparable to the integral of \(r^2 q_i^2\) divided by \(L\),
\(r^2=1-|u_I|^2\). In particular \[
 c_i\ge c,\qquad \sum_{j\in O} c_j\le C k. \tag{W.58}
\] The upper bound follows from the raw test \(\sum_O q_j^2\le2p\). Use
only the core contribution in \(c_i\), moving the additive
\(O(e^{-J_0/6})\) in \(m_i\) from \(\mathcal B\) into the log errors.
Thus no division by a tiny \(f_i\) is needed.

On the union of gap intervals the proxy equations on first portions and
the pole log identity on long portions give \[
 (\log v_i)'=a(t)-2\theta c_i(t)L f_0 v_i+E_i,\qquad a=-2l/G_0. \tag{W.59}
\] Use zero main coefficients on windows and include the actual log
changes there in the errors. Over any interval the primitive of each
error is \(o(1)\) by summation over at most \(Z\) pieces. Indeed each
first portion costs \(O(Y^{-7}+\varepsilon)\), each long portion costs
\(O(k^{-1/2}+P_Z/k)\) by the endpoint pole logs and fourth powers, and
windows cost \(k^{-1+o(1)}\) each. With \(D=\exp(\int a)\) reset at any
gap point or window endpoint \(s\), the integrating factor formula
therefore gives \[
 D(t)/v_i(t)\asymp 1/v_i(s)+2\theta\int_{[s,t]\cap\{\rm gaps\}} c_i L f_0D . \tag{W.60}
\] Indeed with \(U_i\) the error primitive from \(s\), the derivative of
\(D e^{U_i}/v_i\) is \(2\theta c_i M D e^{U_i}\) on gaps and zero on
windows. Since \(e^{U_i}=1+o(1)\) uniformly, integration gives (W.60).
All \(v_i\) are positive. Treat windows as jumps between their
endpoints.

Fix \(A=O\) or \(\mathcal P\). If \(\sum_A f_i(s)\ge c\) and
\(\max_A f_i(s)\le D_*/k\), \(D_*\ge1\), there are at least
\(ck/(2D_*)\) indices in \(A\) with \(f_j(s)\ge c/(2k)\). Average the
right side of (W.60) over these indices. The initial term is at most
\(2D_*/c\) times that for any \(i\in A\). By (W.58) the averaged
integral costs at most \(C D_*\) times that for the same \(i\). The
harmonic-arithmetic mean inequality therefore gives
\(\sum_A v_j(t)\ge c' k v_i(t)/D_*^2\), hence
\(\max_A f_i(t)\le C D_*^2/k\) thereafter. Likewise if
\(\max_A v_i(s)\le C V\) and \(\sum_A v_i(s)\ge c k V\), use at least
\(c'k\) entries of size at least \(c'V\) to get
\(\max_A f_i(t)\le C'/k\) thereafter.

Suppose instead that \(f_0\ge1/2\) at the first start. Initialize
\(V=\max_A v_i\) there and evolve it on gaps by \[
 (\log V)'=a-2\theta c_{\min} M V , \tag{W.61}
\] where \(c_{\min}>0\) is a common lower bound in (W.58). Keep \(V\)
constant across windows. By (W.60), \(\max_A v_i\le C V\). Stop when
\(\sum_A v_i\ge\delta' kV\) for small fixed \(\delta'>0\). From then on
the second comparison applies, also if the first such point is an
outgoing endpoint. Until then suppose \(L\le2(M+\sum_A b_i)\), automatic
for \(A=O\). On first portions (W.46) gives \[
 (\log V)'\le C M/k+C\delta' M V-2\theta c_{\min}M V+C|e_0|. \tag{W.62}
\] Thus for small \(\delta'\) excursions above \(C'/k\) gain at most the
integrated error in logs on these portions. Long portions cost at most
\(C\int|l|=O(Z^{-r/6})\) each in positive log gain by (W.51). The costs
are summable over at most \(Z\) gaps, giving \(V\le C(V(0)+1/k)\) until
the stop.

Apply this first to \(O\). If initially \(f_0<1/2\) use the first
comparison with \(D_*=Z^5\). Otherwise \(V(0)\le2Z^5/k\). Thus
throughout \(\max_O f_i\le Z^{12}/k\) for large \(k\). Consequently \[
 \sum_{O\setminus\mathcal P} f_i\le 2Z^{-988},\qquad
 \max_{\mathcal P} f_i\le C/k . \tag{W.63}
\] For the second assertion repeat the argument for \(\mathcal P\),
using (W.9) at entry. If initially \(f_0<1/2\), the first bound gives
\(\sum_{\mathcal P} f_i\ge .4\) there. Otherwise \(V(0)\le C/k\) and the
first bound supplies \(L\le2R_{\mathcal P}\). These comparisons improve
the provisional bounds on first portions. On long portions the weaker
preliminary bound from (W.52) suffices to obtain (W.60), then the
comparisons apply.

On first portions use (W.46) to obtain \[
 R_{\mathcal P}'/2=(M+\theta B_{\mathcal P})l_0-\theta\sum_{\mathcal P} b_i m_i+\text{error},\quad
 \sum_{\mathcal P} b_i m_i\le C L^2/k \tag{W.64}
\] by (W.63) and \(B_o\le L\). Indeed
\(\sum_{\mathcal P} b_i m_i\le (\max_{\mathcal P} b_i) B_o\). The error
divided by \(R_{\mathcal P}\) costs \(O(Y^{-7}+\varepsilon)\) in
absolute integral. Since \(R_{\mathcal P}\ge(1-2Z^{-988})L\), the main
drift is nonnegative for \(L\le5c_0m\) with sufficiently small fixed
\(c_0\). In this range \(l_0\gtrsim m/k\) and
\(M+\theta B_{\mathcal P}\ge\theta R_{\mathcal P}\). On a terminal
excursion below this level integrate the log bound for
\(R_{\mathcal P}\) and convert back to \(L\) once. With \(L(0)\) here
denoting entry to the gap, we obtain \[
 L(t)\ge e^{-C(Y^{-7}+\varepsilon+Z^{-988})}\min(L(0),4c_0m). \tag{W.65}
\] Summing (W.46) over all of \(O\) gives the same drift formula for
\(L\) with \(B_*\) and the full sum. Its main part is nonpositive when
\(L\ge2m/\theta\), giving the corresponding upper barrier with the
integrable errors. Include negligible cuts in these estimates. On a long
portion use \(L=m+o(1)\). Choose \(4c_0\) smaller also than the
first-start lower coefficient.

For a window \(n\le m-m'\le\kappa^2 n\), with \(m'\) the exact remaining
weight. For \(m\ge m_0\) use \(L\ge2c_0m\) at starts, so
\(L\ge c(L+n+2)\) for fixed \(c>0\). Take \(m_0\) so large that (W.39)
applies and costs at most \(c_0(m-m')/2\) in \(L\). Induct with lower
coefficient \(3c_0\exp(-Cj(Y^{-7}+\varepsilon+Z^{-988}))\) after \(j\)
gaps. This gives at least \(2c_0m\) at starts and a fixed positive mass
at a crossing to bounded nonzero \(m'\). The upper bound is polynomial
in \(Z\) by the upper barrier and \(\sum n\le Z\). In fact the
first-start bound is \(CZ^4\), the product of gap error factors is
\(1+o(1)\) and the large-window increases sum to \(O(Z)\). Both the
absolute log changes of \(L\) on windows and the relative losses in
fractions there cost in sum at most \[
 C_{c_0}\sum_{m\ge m_0} n m^{-4/3}+o(1)\le C'_{c_0}m_0^{-1/3}+o(1). \tag{W.66}
\] Integrate \(s^{-4/3}\) over the disjoint weight intervals above
\(m_0\) and bound the single crossing term separately. Increasing
\(m_0\) now improves the half-fraction test. The order was fraction
test, comparison constant, \(c_0\), then \(m_0\).

For completeness the lower bound \(e^{-CZ}\) for \(\lambda\) cannot be
iterated with a new exponent at each gap. Use the last excursion
\(M\le1/4\) treating windows by jumps at exit. Long portions have
\(M\sim m\). On first portions with \(L\ge2m/(3\theta)\) in this
excursion, \(B_*\ge(1-3\theta/8)L\), \(l_0\le G_0\theta L/(2p)\).
Equation (W.45) and (W.63) give \(\sum b_i m_i\ge B_*^2/p-o(L^2/k)\). In
fact the main part of \(L'/2\) there is at most \[
 \frac{\theta L^2}{p}
 \left[\frac{11G_0\theta}{16}-(1-3\theta/8)^2+o(1)\right].
\] The bracket is strictly negative. Thus \((\log L)'\le-c L/k\) up to
errors whose absolute integrals sum to \(o(1)\) over the large-count
gaps. Below the threshold \(l_0\ge0\). Integrate
\((\log(3\theta L/(2m)))_+\), charging the window jumps by the preceding
sum and the telescoping log decrease of \(m\) while positive. This
bounds the high-range integral of \(L/k\) by \(O(1+\log Z)\), including
the initial positive part by the size bound. Since \((l_0)_-\le CL/k\)
there and vanishes elsewhere on the excursion, \(\int l_-=O(1+\log Z)\).
The log equation for \(M\), the initial exponential floor, and the
bounded total window log changes of \(M\) give the fixed floor. As usual
the proof runs with a provisional weaker floor. All constants in the
improved exponent use the initial one and the size bounds, since the
total integrated errors are \(o(1)\) for any fixed provisional exponent.
Individual star bounds reset after the transient by the centre and leaf
estimates, using \(m_i\le CY^5 L f_i+\text{negligible}\),
\(R_\nu=L+\sum_I a_i+O(\sqrt{|I|}w_I)\) at exits and the damped pole
equations. This closes the tests without a size exponent increasing with
the number of pieces.

Indeed
\(\sum b_i m_i\ge\sum_{\mathcal P} b_i^2-\max_{\mathcal P} b_i\sum|m_i-b_i|\),
where \(\sum_{\mathcal P} b_i^2\ge(B_*-2Z^{-988}L)_+^2/p\) by (W.63),
and (W.45) bounds the subtracted term by \(o(L^2/k)\). For the negative
drift just used, \(M+\theta B_*\le(\theta+3\theta/8)L\) in that range
and \(G_0(11\theta/8)/2<(1-3\theta/8)^2\). Below the threshold
\(M+\theta B_*\le1/4+2m/3<m\). Here and in the floor argument stop the
excursion at the last start if the next remaining weight is zero. No
threshold involving division by \(m\) is used after that exit. Across
every window, including the last, the changes of \(\log M\) differ from
those of \(\log L\) by \(k^{-1+o(1)}\) since \(f_0\) is determined by
the \(v_i\). The last exit thus inherits the floor directly from (W.39)
or compact retention. These observations include a crossing by a jump,
charging the whole jump. Long portions cannot occur within that
excursion. This proves a single floor exponent independently of
provisional constants.

Set \(N=\lceil m_0\rceil\). Once \(0<m<m_0\) there are at most \(N\)
remaining steps and each piece has at most six members. At the first
such start both \(L\) and the fractions have fixed positive lower
bounds. With bounded \(n\) use the large calculation above a
sufficiently large absolute mass threshold (\(L\ge K/2\) there), and
Lemma 2 with the compact transfer below it. In either case positive
lower bounds persist at exit, possibly smaller by a fixed factor. For
the next gap test half the new fraction bound. Applying both comparisons
from (W.60) over the whole past with the smaller lower bound still gives
(W.63) with a new fixed constant. The same drift proof therefore gives a
fixed positive lower bound throughout the gap, decreasing \(c_0\) if
needed. The upper bound and the exponential floor persist by the same
arguments or the single-gap integrals. Iterate only \(N\) times. Thus no
zero incoming mass limit is needed. The compact bounds are chosen
successively on fixed positive intervals, independently of outer
accuracies.

\paragraph{Order of constants and end of the continuum argument}

All the estimates were on available prefixes. We spell out their use
together.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Choose prefix tests and the geometric constants in the clock first,
  including the cap saving before the reciprocal slack and the
  probability slack. Fix the fraction test, reciprocal constant, lower
  barrier, then large threshold \(m_0\) as above. The forward bounds
  include the finite terminal losses. The upper barrier and summed
  window costs give a fixed power for \(L\) independent of gap lengths.
  On gaps the diagonal estimate gives \(R_\nu=L+A_I+O(\sqrt{|I|}w_I)\).
  The centre after the transient uses only these powers and \(B_o\)
  divided by order \(k\), and individual leaf bounds use
  \(\max m_i\le CY^5 L\max f_i+\) negligible. Thus the start bounds have
  fixed powers, since every gap contains more than \(Z^2\) units. Inside
  windows use the entering powers and the mass bound, then inside the
  following transient use the exit powers. They are never multiplied
  recursively over the growing number of gaps. Fix the provisional floor
  weaker than the single improved floor and choose the integrated
  maximum test with slack using that entering floor. The long estimates
  need only the already obtained size powers. More explicitly, on the
  overlap (W.43) and (W.49) give the small reduced norm at \(v\) and
  hence the long estimates from that point. Restart the test
  \(\max f_i\le P_Z/s\) at \(v\), where \(s=k\), including the overlap
  up to \(kZ^r\). Use the already closed short estimates there to
  initialize the long argument. The reciprocal comparison from (W.52)
  improves this test on each available prefix from \(v\), so it also
  supplies the bound at the end of the overlap with a power independent
  of \(r\). The entering \(v_i(v)\) are \(O(Z^{12}/k)\) by (W.63) and
  the all-axis bound since \(f_0(v)\ge1/2\). The lower bounds for
  \(c_i^q(v)\) are fixed, so the common reciprocal bound uses no power
  depending on \(r\). In (W.53) use \(g_t\le Ck/s+\) negligible from
  (W.51). This gives \(P_Z/s\) for the centre and leaves by exponential
  damping. Only the entering sizes determine their powers. Use (W.60) to
  recover the two bounds leading to (W.63). In the short estimates use
  one integral stop above the sum of the short and long improvements,
  with the provisional entering floor fixed. The improved floor uses
  only that the accumulated errors tend to zero for each such fixed
  stop.
\item
  Choose \(q\) above fixed division and summation losses and \(82\),
  then \(r\) large for the long portion, then \(d_1\) large for first
  portions including duration factors \(Z^r\) and the requested window
  precision. Take all added core log errors at most \(Y^{-12}\) per
  step. Their sum fits \(Y^{-8}\) and the signed relative cost
  \(O(Y^{-7})\) per gap is summable. The adverse budget on
  \(\mathcal B\) and the charges to old chords and weighted mass total
  \(O(Z^2)=o(J_0)\) in logs, including losses of \(1/\lambda\). Even
  after multiplication by \(k^{.01}\max f_i\) the adverse budget is
  negligible.
\item
  Choose a duration power covering the approach
  \(Y^4/a+|\log\lambda|/a\), the clock including \(K^{80}\), compact
  entry and local continuation \(C\sqrt n Z^{2d_1+10}\). Fix the mass
  power with slack and take \(u\) covering the clock boxes and so large
  that \(Z^{2u}\) dominates \(Y^4\) and the total duration of all
  windows plus \(Z^2\). On additional discarded rows charge bounded
  rates in windows and \(CZ\) in logs per gap by the pole transport,
  since original boxes are retained. The resulting mass remains
  \(o(e^{-Y^4})\), also for the old raw exclusions. Original
  complementary and large ball failures use the separate crude bound.
  These estimates apply through any provisional stopping time.
\item
  Choose \(d_0\) last among accuracy powers so \(\sigma=d_0/100\) pays
  every duration, mass, mark and projection loss. The previous-cap and
  ordinary bounds use \(Z^{-d_0/8}\) and \(Z^{-d_0/2}\) before those
  losses. Choose \(B\) above all duration powers plus ten and above
  \(d_0+11\). At least half the designated spacing remains for the
  actual gap. The decay in (W.43) or the long-portion conclusion yields
  \(w_I\le Z^{-d_0}\) there. The first input has empty \(I\). Fix
  \(F_0\) for the prefix approach. This order requires no backward
  choice repeated along the list.
\end{enumerate}

Thus a first failure of any provisional bound is excluded by the strict
improvements, with the incoming grid convention at jumps. The large
calculation is uniform above a fixed threshold since all its
improvements use fixed powers of \(\log K\) against positive powers of
\(K\), the strict cap saving and the stated uniform outer errors. The
compact argument is used only a bounded number of times.

At the last exit there are no waiting teachers. Write \(R_t\) for the
full normalized continuum residual. For a nonempty suffix we have \[
 \|R_{t_e}\|=o(1),\qquad t_e\le x/2+Z^{O(1)},\qquad
 \int_0^{t_e}4\|\mathcal H\|_{C^2}\le C_G x . \tag{W.67}
\] Here \(C_G\) depends only on the data box. Up to the prefix start use
the initial estimates of (U.8) to (U.11),(U.67),(U.68). Through the
prefix the pointwise field bound after the approach follows from
(U.19),(U.20) and bounded background and pole moments. On gaps the
reduced norm is small, so the quadratic tensor controls covariance and
the mean is bounded. Restoring waiting teachers adds bounded covariance
norm and zero mean. All window costs together are at most a fixed power
of \(Z\), hence \(o(x)\) even with constants depending on the fixed list
bounds. In the empty case (U.68) allows the longer endpoint
\(O(x+k^{20})\) with the same type of integral bound.

\paragraph{Uniform choice of the scale exponent}

Fix \(B,N\) as above. Fix \(C_G\) with slack for both cases and choose a
positive \(\rho\) depending only on the data box so that normalized
residual norm \(2\rho\) gives physical loss strictly below half the
local descent threshold of (U.72) in both models. Seek an endpoint
\(t_e\le d\) with the integral bound in (W.67) and
\(\|R_{t_e}\|\le\rho\). If no fixed \(\epsilon>0\) gave this conclusion
eventually, for each \(j\) there would be a failure with \(k,d\ge j\)
and a witnessing scale \(\log k\le Z\le k^{1/j}\) satisfying all the
other conditions, using (W.2). This sequence has \(Z=k^{o(1)}\),
contradicting (W.67) or (U.68). Thus some fixed \(\epsilon>0\) works. We
may decrease it. This argument uses only deterministic continuum
estimates. It requires neither a rate for the little-oh in (W.67) nor a
choice of accuracy or width.

\paragraph{Finite width and empirical training}

Return to \(m=\lceil d^P\rceil\) and physical loss \(L\). Use the
endpoint just obtained in the comparison of (U.69) to (U.76). We give
the details of the implication to make the uniformity clear. Take \[
\begin{gathered}
 C_8=C_G+2,\qquad C_9>2C_8+2,\qquad P_0>2C_G+C_9+12,\\
 A'=\max(A_{\rm acc},112),\qquad T_s>101+3(1+A')/2,\\
 H_{\rm err}>\max((T_s+5)/2,2+3(1+A')/4,C_G+8).
\end{gathered} \tag{W.68}
\] These choices allow \(P_0\) to be fixed before \(W,N,B,\epsilon\)
since the field constant with slack is data dependent only. Consider any
path with additive velocity errors bounded by \(d^{-H_{\rm err}}|z_j|\)
per row and \(d^{-H_{\rm err}}\) on the linear coefficient. With
probability \(1-o(1)\) initial mass is at most \(2S_0\) by variance.
Then (U.70) gives \(\sum|z_j|^2+|b-b_{\rm in}|\le Cd\) on available
prefixes through \(d^{T_s}\), omitting the coefficient when absent.
Indeed pairing the residual with one controls mass, the odd residual
controls coefficient displacement, and
\(\dot L\le-\|\nabla L\|^2/2+\|\mathfrak e\|^2/2\) bounds the rise
before an increase by one by \(O(d^{T_s+1-2H_{\rm err}})\).

Use (U.69) on the full output space with \(\ell=1,1/2\) respectively and
normalized time \(t=a_*\ell^2(2/\pi)s\). In the prescribed continuum
residual take independent uniform directions and multiply the continuum
rows by \(\sqrt{\xi_j/m}\) with independent \(\xi_j\sim\chi_d^2/d\). Use
opposite pairs divided by \(\sqrt2\) for ReLU. These are exactly the
normalized Gaussian starts, and the factors persist by homogeneity. Each
continuum squared length is at most \(d^{C_8}\) by the field integral.
Since \(\mathbb E\xi_j^2\le3\), the expected integrated plus endpoint
squared sampling error is \(\le C(1+t_e)d^{2C_8-P}\), so with
probability \(1-o(1)\) it is \(\le d^{C_9-P}\) since \(t_e\le d\). The
failure bound \(C(1+d)d^{2C_8-C_9}\) is uniform and uses only the
deterministic endpoint, with no union over scales or lists.

Stop normalized parameter distance \(J_d\) from this prescribed path at
\(d^{-4}\). The prescribed field costs \(4\|\mathcal H\|_{C^2}\) in the
Lipschitz bound. Pairing the remaining output gradient with the
displacement as in (U.71) gives
\(-\|v\|^2+\|v\|(N_t+C(d^{1/4}J_d^{3/2}+J_d^2))\), where \(v\) is the
output differential applied to the displacement and \(N_t\) is the
sampling error norm. Completing the square, the nonlinear coefficient
integrates to \(o(1)\) before stopping. The perturbation costs
\(Cd^{-1}J_d^2+Cd^{2-2H_{\rm err}}\). Hence \[
 \sup J_d^2\le C d^{2C_G}(d^{C_9-P}+d^{3-2H_{\rm err}})<d^{-10}. \tag{W.69}
\] This excludes contact and transfers the endpoint norm with total
additional error at most \(N_{t_e}+C\sqrt d\,d^{-5}=o(1)\). Thus the
normalized norm is at most \(2\rho\) for large \(d\). The argument
allows separation of partners. In exact population flow parity and
uniqueness as in (U.69) preserve pairing with
\(L_{\rm ReLU}(4s)=L_{\rm abs}(s)/4\).

The local gradient inequality used in (T.35), (U.72) is
\(\|\nabla L\|\ge c k^{-3/4}L^{3/4}\) below a fixed threshold. The
endpoint is inside half this level. While positive, exact descent gives
\((L^{-1/2})'\ge c' k^{-3/2}\) and
\(-(L^{1/4})'\ge c' k^{-3/4}\|\dot\Theta\|\) in physical time. Thus loss
tends to zero with finite remaining length for each problem, and at zero
the path is stationary. Continuity and Gaussian full support give
equality everywhere. For perturbed paths the error is at most half the
gradient norm down to \(d^{-A'}/2\). (U.72) precludes escape and gives
loss at most \(d^{-A_{\rm acc}}\) throughout the final unit before
\(d^{T_s}\).

Finally apply the all-prefix bounds in (U.73) to (U.76) with
\(K_s>H_{\rm err}+10\) and \(C_{\rm emp}>\max(2K_s+16,24+H_{\rm err})\).
The observation estimate there is uniform in directions and permissible
slopes. In the region \(\sum|z_j|^2+|b-b_{\rm in}|\le d^4\) the residual
has sum of absolute feature coefficients \(O(d^4)\), so every empirical
gradient error costs \(Cd^{4-K_s}\) relatively on rows and absolutely on
the coefficient. Both empirical inclusions are covered, with existence
and continuation as in the argument of (U.73) to (U.76). For linear
interpolation (U.74) bounds changes of the population gradient over a
step by \(Cd^{20-C_{\rm emp}}\) in the same units at the step start,
since full speed and relative row speeds are at most \(d^{10}\). Radii
change by a factor \(1+O(d^{10-C_{\rm emp}})\) and zero rows stay zero.
Thus (U.75) gives the required path error up to first boundary contact,
which (U.70) excludes. (U.76) places the indicated iterate within the
final unit. The observation event is common to all these prefixes and
choices, and the comparison event concerns only initialization. Both
failure bounds tend to zero uniformly over the stated data, for each
fixed \(P\) and accuracy exponent. This proves Theorem 1. \(\square\)

\section{Close weights with one exception, and three close weights}\label{app:X}
We consider orthonormal teachers and the activations \(|x|\) and ReLU.
We prove two convergence results for incoming blocks with sufficiently
small reserve. When all but one of the offsets agree, we compare the
trace of the second moments with a directional derivative at the largest
value of the exceptional coordinate. For three arbitrary offsets and
sufficiently many old lines, we use a comparison on the circle left by a
pure coordinate. Both arguments use sets of incoming rows chosen
separately for each initial time interval.

We use results of Appendix Q, Appendix R and Appendix V.

\subsection{Finite networks}

Let \(e_1,\ldots,e_k\) be orthonormal in \(\mathbb R^D\) and let \(X\)
be standard Gaussian there. With \(v_+=\max(v,0)\) use \[
\begin{array}{c|c|c}
 & f_\Theta(X)& f_*(X)\\ \hline
 |x|&\sum_l |z_l|\,|z_l^TX|&\sum_i a_i|e_i^TX|\\
 \mathrm{ReLU}&\mathbf b^TX+\sum_l |z_l|(z_l^TX)_+
 &\mathbf b_*^TX+\sum_i a_i(e_i^TX)_+
\end{array}\tag{X.1}
\] where \(\mathbf b_*\) is arbitrary. Train all parameters in the
Euclidean metric, summing squared lengths over the rows. Draw
independent \(Y_l\sim N(0,S_0 I_D/(mD))\), \(1\le l\le m\). Start with
the \(m\) rows \(Y_l\) for absolute values and the \(2m\) rows
\(\pm Y_l/\sqrt2\) and
\(\mathbf b_0=\mathbf b_*+\tfrac12\sum_i a_i e_i\) for ReLU. There are
no subsequent constraints. In the uniform continuum integrate over
uniform spherical probability with the corresponding \(L^2\) metric and
initial row \(\sqrt{S_0}\,\omega\) for label \(\omega\).

For independent copies \(X_j\) of \(X\), independent also of the
initialization, put \[
 \mathcal L=\tfrac12\mathbb E(f_\Theta-f_*)^2,\qquad
 \mathcal L_N=\tfrac1{2N}\sum_{j=1}^N(f_\Theta(X_j)-f_*(X_j))^2 .
 \tag{X.2}
\] Use negative gradient flow in physical time \(s_{\rm phys}\). For
empirical flow allow any absolutely continuous solution with negative
formal gradient almost everywhere, taking slopes independently at each
kink for each row and observation in \([-1,1]\) for absolute values and
\([0,1]\) for ReLU. The differential at a zero row is zero. Also allow
the smaller inclusion using the closed convex hull of limits of ordinary
gradients at nearby differentiability points. Full batch descent
subtracts the step size times any formal gradient at each step.

Let \(\mu=\sqrt{2/\pi}\) and let \(\ell=1,1/2\) respectively. For
\(\kappa\ge1\) use natural logarithms and set \[
 \alpha=\pi/2,\qquad \beta=\alpha-1,\qquad
 t=\ell^2\mu^2s_{\rm phys},\qquad t_i=\frac{\log D}{2a_i},\qquad
 t_0=(\kappa+1)\log D .
 \tag{X.3}
\] In the continuum let \(M\) integrate \(|z|^2\delta_u\) for
\(u=z/|z|\), omitting zero rows. Write \(u_i=e_i^Tu\), denote the
projection to the teacher coordinates by \(M_{\rm proj}\) and let
\(\pi_i\) give equal shares of unit mass to the two poles of line \(i\).

\textbf{Theorem 1.} Consider orthonormal teachers and either of the
activations \(|x|\) and ReLU in (X.1). Fix the constants \(K(n,h)\ge1\)
of (V.11) for \(3\le n\le6\) and integers \(h\ge0\), increasing them if
necessary to be nondecreasing in \(h\). There is an absolute positive
integer \(r_*\) and for each fixed integer \(k\ge1\) there is
\(b_*=b_*(k)>0\) such that for every \(\kappa\ge1\) there are
\(0<\eta\le\rho<G<\infty\) and \(0<P<\infty\) depending only on
\(k,\kappa\) with the following property. Fix \(c_1,c_2>0\). Allow
deterministic data varying with \(D\) such that \[
 1/\kappa\le a_i\le\kappa,\qquad c_1/D\le S_0\le c_2D .
 \tag{X.4}
\] Order the lines by increasing date \(t_i\). Require a partition of
the whole list into consecutive nonempty pieces with adjacent gaps
between pieces at least \(G\). Each piece must satisfy at least one of
the following conditions.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  It has at most two members.
\item
  Its last date minus its first is at most \(\rho\).
\item
  It has \(n\in\{3,4,5,6\}\) members. With \(a_+,a_-\) its largest and
  smallest weights, \(r\) the number of lines before the piece and \(h\)
  the number after it, require \[
   s_D=a_+(t_{\rm last}-t_{\rm first})
    =\frac{(a_+-a_-)\log D}{2a_-},\qquad
   r\ge K(n,h)(1+s_D)^2 .
   \tag{X.5}
  \]
\item
  It has \(n\ge3\) members, some \(n-1\) of its dates have diameter at
  most \(\eta\), and the total weight of all lines after the piece is at
  most \(b_*a_-\), where \(a_-\) is the smallest weight in the piece.
\item
  It has three members, at least \(r_*\) lines before it and total
  weight after it at most \(b_*a_-\).
\end{enumerate}

Here conditions 1 to 3 are those of Appendix V Theorem 1. Counts and
trailing sums refer to the whole ordered list. There is no spread
restriction in condition 5 or on the exceptional date in condition 4.

Then as \(D\to\infty\) the following assertions hold.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Population flow.} For every \(m\ge\lceil D^P\rceil\) the loss
  at normalized time \(t_0\) is \(o(1)\) in probability. With
  probability \(1-o(1)\) the parameters converge to an exact fit. In the
  uniform continuum the loss at \(t_0\) is \(o(1)\) and for each
  sufficiently large \(D\) it tends to zero as time tends to infinity.
\item
  \textbf{Finite samples and full batch descent.} Take
  \(m=\lceil D^P\rceil\). For fixed \(A>0\) there are \(T,C_{\rm s}>0\)
  depending only on \(k,\kappa,A\) such that with joint probability
  \(1-o(1)\), simultaneously for both models and every prefix
  \(N\ge\lceil D^{C_{\rm s}}\rceil\), all empirical flows have
  \textbf{population loss} at most \(D^{-A}\) at physical time \(D^T\).
  Both inclusions admit global solutions. Every full batch descent with
  step \(D^{-C_{\rm s}}\) has this accuracy at index
  \(\lfloor D^{C_{\rm s}+T}\rfloor\).
\item
  \textbf{Learning times.} In the uniform continuum, for fixed
  \(1/2<q<1\) and \(0<\theta<1\), the first normalized time with
  \(M\{u_i^2\ge q\}\ge\theta a_i\) is \(t_i+O(1)\). The same estimate
  holds for first simultaneous attainment within an exact tie. For a cut
  after a distinct date let \(I\) contain all lines through it. At times
  with diverging delay after that date and diverging time remaining to
  the next distinct date, requiring only the delay for the final cut, \[
   M_{\rm proj}=\sum_{i\in I}a_i\pi_i+\sum_{j\notin I}a_j\delta_0+o(1),
   \qquad \frac{\mathcal L}{\ell^2\mu^2}=\frac\beta2\sum_{j\notin I}a_j^2+o(1).
   \tag{X.6}
  \] The measure error is weak.
\end{enumerate}

The asymptotics are uniform over the indicated deterministic data and
population widths. Events may depend on the data. Dimension thresholds
may depend on \(c_1,c_2\) and time offsets also on \(q,\theta\). The
empirical assertions concern the specified finite times.

\textbf{Corollary.} For \(k\le2\) all the conclusions of Theorem 1 hold
under (X.4) alone. For fixed \(k\ge3\) and \(\kappa\ge1\) there is
\(\eta_{\rm w}>0\) such that the same conclusions hold under (X.4) if
some \(k-1\) weights have diameter at most \(\eta_{\rm w}/\log D\). The
remaining weight is arbitrary in (X.4).

\textbf{Proof.} For \(k\le2\) use condition 1. Otherwise take
\(\eta_{\rm w}=2\eta/\kappa^2\). By (X.3) the corresponding \(k-1\)
dates have diameter at most \(\eta\). Take the entire list as one piece
in condition 4. The trailing sum is zero even when the exceptional line
comes last. In particular a bounded date distance needs no split. If the
exceptional line follows the group by a gap at least \(G\), one may also
split there, using condition 2 for the group and condition 1 for the
last line. This second partition permits the full weight of that line as
reserve in the earlier group. The same split works in the reverse order.
\(\square\)

\subsection{Incoming blocks}

We use Appendix R Definition 4 in units with common new weight one. For
common weight \(a>0\), divide weights, masses and potentials by \(a\),
energy by \(a^2\) and multiply translated time by \(a\). The incoming
factors are unchanged.

Let \(d\ge0\) denote the number of old lines with weights \(a_l\ge1\).
There are \(n\) new lines and a reserve \(b\ge0\). All lines are
mutually orthogonal. Write \(\pi_l^{\rm o}\) for the old pole pairs and
identify the new closed unit ball with the hemisphere \(u=(x,y)\),
\(y=\sqrt{1-|x|^2}\). The origin denotes zero projection. With \(\nu\) a
positive measure on this ball invariant under each coordinate
reflection, put \[
\begin{aligned}
 N&=n+b,\qquad M_*=\sum_l a_l\pi_l^{\rm o}+\sum_i\pi_i+b\delta_0,
 &M&=\sum_l m_l\pi_l^{\rm o}+\nu,\\
 R&=\nu(1),\qquad \delta_l=m_l-a_l,
 &c&=R-N+\sum_l\delta_l .
\end{aligned}\tag{X.7}
\] Use projected dot products in the orthogonal sum, even for self
interaction. Set \[
\begin{aligned}
 J(z)&=\sqrt{1-z^2}+z\arcsin z-1,\qquad U(z)=\arcsin(z)/z,\quad U(0)=1,\\
 E&=\tfrac12\iint(1+J(X\cdot V))\,d(M-M_*)(X)\,d(M-M_*)(V),\\
 Q(x)&=\int J(x\cdot v)d\nu(v),\qquad f(x)=\sum_iJ(x_i)-Q(x),\\
 h(x)&=c-f(x),\qquad h_l^{\rm o}=c+\beta\delta_l,\\
 B_i&=\int v_i^2d\nu,\qquad F_i=1-B_i,\qquad
 D_i=f(e_i),\qquad H_i=\alpha-\int v_i\arcsin v_i\,d\nu .
\end{aligned}\tag{X.8}
\] Here \(h\) and \(h_l^{\rm o}\) are the potential on the new ball and
the old poles. Use the spherical gradient \(\nabla_s\) on the lift,
extending evenly across \(y=0\). Derivatives in \(x\) use the continuous
first derivatives up to the boundary.

Take independent standard normal labels \(g_i\) with joint law
\(\mathbb P\). An incoming block is an entire solution with bounded
total mass, positive differentiable \(m_l\) and measurable labelled
paths \(u(t,g),w(t,g)\) with
\(\nu_t=x(t,\cdot)_\#(w(t,\cdot)d\mathbb P)\). On a common set of full
probability the paths are differentiable with \(y,w>0\) at every finite
time. With \(p=x/y\) the equations are \[
\begin{gathered}
 \dot u=\nabla_s f,\qquad \dot x=(I-xx^T)\nabla f,\\
 \dot y=-y\,x\cdot\nabla f,\qquad
 (\log w)'=4(f(x)-c),\\
 (\log m_l)'=-4h_l^{\rm o}.
\end{gathered}\tag{X.9}
\] Dots and primes refer to normalized time. For \(\tau_i\ge0\) with
\(\min_i\tau_i=0\) put \(\lambda_i=e^{-\tau_i}\). Require for some
\(\gamma>0\) at \(-\infty\) and on the same set of labels \[
\begin{gathered}
 m_l\to a_l,\qquad \nu\rightharpoonup N\delta_0,\\
 |c|+\max_i B_i=O(e^{\gamma t}),\\
 e^{-t}p_i(t,g)\to\lambda_i g_i,\\
 w(t,g)=N\exp\left(4\int_{-\infty}^t[f(v,x(v,g))-c(v)]\,dv\right).
\end{gathered}\tag{X.10}
\] The weight identity holds at every time. Weak convergence uses
continuous tests.

Call a block successful if, as \(t\to+\infty\), \[
\begin{gathered}
 E(t)\to0,\qquad m_l(t)\to a_l,\qquad
 \nu(t)\rightharpoonup\sum_i\pi_i+b\delta_0,\qquad M(t)\rightharpoonup M_*,\\
 \|h(t)\|_{C^2}+\|f(t)\|_{C^2}\to0,\qquad
 h_l^{\rm o}(t)\to0,\qquad c(t)-D_i(t)\to0,\qquad D_i(t)\to0 .
\end{gathered}\tag{X.11}
\] The norms use the spherical lift.

\textbf{Theorem 2.} For each \(n\ge3\) there exists \(b_n>0\) such that
every incoming block with \(n-1\) equal offsets and \(0\le b\le b_n\) is
successful, for every \(d\ge0\).

\textbf{Theorem 3.} There are absolute constants \(b_{\rm tr}>0\) and
\(r_*<\infty\) such that every incoming block with \(n=3\),
\(0\le b\le b_{\rm tr}\) and \(d\ge r_*\) is successful.

In both theorems the finite offsets may have arbitrarily large spread
and the old weights have no upper bound. These results leave open
general triples with few old lines, even three distinct offsets with
\(d=b=0\). They give no general conclusion for large reserve or for
arbitrary larger groups.

\subsection{Limits and integrals}

By (V.14) the energy decreases from \(n\beta/2\) to a limit \(e\ge0\).
If \(e=0\), the second and fourth moments of each new coordinate are one
at every limit. The ball constraint confines the law to poles and zero,
and (X.7), the constant and old terms of (V.14) and reflections give the
masses in (X.11). Compactness and the lifted kernel continuity proved in
Appendix Q Lemma 2 give all of (X.11). As observed in Appendix V §3
before (X.14), the proof with separate lift axes for test and source
works in every fixed finite dimension. Hence suppose throughout the
block proofs that \[
 e\ge e_0=\varepsilon_{\rm gap}(n)>0 ,
 \tag{X.12}
\] as we may under failure by (R.35).

For fixed data the set \(\mathcal K\) of limits at positive infinity is
compact and connected. Indeed it is the intersection of the nested
compact connected closures of the continuous trajectory on successive
tails, using weak convergence on the compact ball and bounded masses.
The trajectory approaches this set. By Appendix R Lemma 6 and (V.15),
(V.17), at every such limit \[
\begin{gathered}
 f=c,\quad \nabla_s f=0\quad\text{on }\operatorname{supp}\nu,\qquad
 m_l=a_l-c/\beta,\quad R=N+Lc,\quad L=1+d/\beta,\\
 c\le\beta^2/2,\qquad \sum_i D_i=Nc+2e,\qquad d c^2\le n\beta^2 .
\end{gathered}\tag{X.13}
\]

\textbf{Lemma 4.} At every state in \(\mathcal K\) and for every \(i\),
\[
 B_i>0,\qquad R B_i\ge (3/(16\alpha))^2 .
 \tag{X.14}
\]

\textbf{Proof.} The coordinate bounds of (Q.16) apply in every finite
dimension. Indeed in \(\partial_i Q/x_i\) the sign average of the
arcsine series retains nonnegative terms including
\(\int v_i^2 U(x_i v_i)d\nu\). For the upper bound reflect the test in
coordinate \(i\). The change in arcsine is at most the spherical
distance \(2\arcsin|x_i|\) between the lifted tests, using a separate
lift axis for the source. Half the difference times \(v_i\) integrates
to \(\partial_i Q\). Thus with \(\chi=x\cdot\nabla f\), at a support
point with \(x_i\ne0\), \[
 1-\alpha\sqrt{RB_i}\le\partial_i f/x_i=\chi
 \le 2c+\alpha-2\beta\le1-\beta(1-\beta)<13/16 .
 \tag{X.15}
\] Here stationarity gives the equality even on the boundary. In
\(\chi-2f\) the subtracted source integrand is nonnegative by the series
of (V.14), and the teacher sum is at most \((\alpha-2\beta)|x|^2\) by
the same series. Hence (X.14) holds whenever \(B_i>0\). Bounded \(R\)
for the given block and connectedness show that absence anywhere would
mean absence throughout \(\mathcal K\).

In that case \(D_i=\beta\) at every limit. At \(e_i\) the lifted Hessian
of \(h\) has eigenvalue \(\alpha\) in the lift direction and
\(\alpha-1+B_j\) in each direction \(j\ne i\), by direct differentiation
at \(v_i=0\) as in Appendix Q Lemma 4. Reflections cancel the cross
terms and keep the pole critical at all times. By compactness and lifted
continuity a fixed cap about it has Hessian at least \(\xi I\) for some
\(\xi>0\) at all sufficiently late times. Integrating on geodesics from
the pole shows that distance to it decreases at rate at least \(\xi\)
times the distance under (X.9). Shrink the cap so \(f-c\) is uniformly
positive there by (X.13).

This cap has positive mass at any fixed late time. For clarity, take
\(p_i>0\) and use (V.39), (V.40), writing \[
 z(p)=p/\sqrt{1+p^2},\quad
 \frac{dW}{d\log p}=\frac1{U(z(p))},\quad W(p)-\log p\to0\ (p\downarrow0),
 \quad q=\frac{|p_{-i}|}{\sqrt{1+p_i^2}} .
 \tag{X.16}
\] Here \(p_{-i}\) omits coordinate \(i\), \(W\le\log p\) and \(W\)
increases to infinity. With
\(\varphi_i(z)=1-\int v_i^2 U(zv_i)/U(z)d\nu\) we have \[
 (W(p_i))'=\varphi_i(z(p_i))+O(q),\qquad f(x)=f(z(p_i)e_i)+O(q).
 \tag{X.17}
\] These estimates hold down to arbitrarily small positive \(p_i\) by
the Lipschitz bound for the extended rate following (V.16), since
deleting the other components before normalization moves the lift by at
most \(2q\). Signs are preserved by reflection and uniqueness of the
lifted flow, and the incoming limit fixes the sign for nonzero labels.
For any fixed time \(T\), choose \(|g_j|\) sufficiently small for
\(j\ne i\) so that (V.49) gives \(|p_j(v)|\le 2|g_j|e^v\) through \(T\).
Since \(\varphi_i\ge1-B_i\), integration from the incoming end gives
\(W(p_i(T))\ge\log g_i-\tau_i+T-\int_{-\infty}^T B_i-O(1)\) for
\(g_i>0\). The integral is finite by (X.10). Thus an interval of
sufficiently large positive \(g_i\), together with the transverse
restrictions, gives a set of positive Gaussian measure in the cap, with
positive weights. These rows stay there and grow exponentially by (X.9),
contradicting bounded mass. \(\square\)

Put \(A=\int(1-|v|^2)d\nu\) and \(V_i=\int v_i^2(1-v_i^2)d\nu\). We call
a present coordinate pure if \(V_i=0\). Its nonzero part is then a pole
pair, of mass \(1-c/\beta\) by \(f(e_i)=c\) at a stationary limit.

For \(t\ge0\) use bars for time integrals from zero and set \[
\begin{gathered}
 C=\bar c,\quad X=-C,\quad Q_*=\max_{[0,t]} C,\quad
 P_i=\bar F_i,\quad P_i^*=\max_{[0,t]}P_i,\quad P^*=\max_i P_i^*,\\
 G_i=\overline{D_i-c},\qquad r_i=\max_{[0,t]}G_i,\qquad M_t=\max_i r_i .
\end{gathered}\tag{X.18}
\] All errors in time estimates may depend on the fixed solution. By
(X.13) and positivity the old log masses are bounded on \([0,\infty)\).
Summing (X.9) gives the identity (V.55) on every interval, without the
restrictions on \(d\) and time in (V.51). In particular
\(\beta\overline{R-N}=(d+\beta)C+\tfrac14\sum_l\log(m_l(t)/m_l(0))\), so
\(\overline{R-N}=LC+O(1)\). Using \(\sum B_i=R-A\), (V.19) and
\(D_i\ge\beta F_i\) from (V.15) gives \[
\begin{aligned}
 \sum_i P_i&=\bar A-bt+LX+O(1),\\
 \sum_i G_i&=2et-bX+o(t)\ge(n+\beta+d)X+\beta(\bar A-bt)-O(1).
\end{aligned}\tag{X.19}
\] For \(b\sqrt{n\beta}\le e_0/2\) and \(b\le e_0/(2n)\) we have
eventually \[
 M_t\ge et/n,\qquad M_t-X(t)\ge\delta_n t
 \tag{X.20}
\] for some \(\delta_n>0\) depending only on \(n\). Indeed
\(|X|\le\sqrt{n\beta}\,t\) by (V.15), and \(nM_t\ge\sum G_i\). Subtract
the upper bound on \(X\) in (X.19) from \(M_t\) to get at least
\((\beta+d)M_t/(n+\beta+d)-\beta bt/(n+\beta+d)-O(1)\), with linear
coefficient at least \(\beta e_0/(2n(n+\beta))\) before the bounded
error.

Choose \(z_0<1\) sufficiently close to one for Appendix V Lemma 6 and
\(U(z_0)\ge3/2\). We may increase it. Write
\(I_i=\overline{\varphi_i(z_0)}\). Then \[
\begin{aligned}
 P_i(t)&\le I_i(t)-\bar V_i(t)/3,\\
 I_i(t)-I_i(u)&\ge [C(t)-C(u)]/\beta-O(1)\qquad(0\le u\le t),\\
 \beta I_i(t)&\ge r_i(t)+C(t)-O(1),\\
 P_i^*(t)&\le I_i(t)+(X(t)+Q_*(t))/\beta+O(1).
\end{aligned}\tag{X.21}
\] Indeed \(U(zv)-1\le v^2(U(z)-1)\) by the series. In (V.31) the
auxiliary function is bounded and the dissipation integrable by (V.14).
Any initial time interval before those estimates hold costs a bounded
error. Integrate \(\varphi_i(z_0)\ge D_i/\beta\) up to a maximizer of
\(G_i\), then apply the second line for the remaining time. This gives
the third line. Apply the first two lines at a maximizer of \(P_i\) for
the last.

\subsection{Tests on initial intervals}

For \(K>0\) fixed, \(h_0\ge0\) and \(0<\Delta_j\le1/4\) for \(j\ne i\),
we can select rows at time zero with \(p_i>0\), \(W(p_i)\ge K+h_0\),
\(|p_j|\le\Delta_j\) and total weight \(m_0\) satisfying \[
 \log m_0\ge\sum_{j\ne i}\log\Delta_j-O_K(1+e^{2h_0}).
 \tag{X.22}
\] Take \(g_i\in[Ze^{h_0},Ze^{h_0}+1]\), \(|g_j|\le\Delta_j/4\). The
proof of Lemma 4 at \(T=0\) gives the height for sufficiently large
fixed \(Z\), since the integrated transverse error is bounded
independently of \(g_i\). Each transverse interval has probability at
least a constant times \(\Delta_j\). The interval for \(g_i\) has
probability at least \((2\pi)^{-1/2}\exp(-(Ze^{h_0}+1)^2/2)\). The log
weight per label is bounded below by \(-O_K(1+h_0)\) by (V.50), (V.53).
Independence proves (X.22).

\textbf{Lemma 5.} For \(t\ge2\), \[
 4\beta P_i(t)+4X(t)\le\sum_{j\ne i}P_j^*(t)+O(1+\log t).
 \tag{X.23}
\] In particular for \(n=3\), \[
 (4\beta-2)P^*(t)\le4Q_*(t)+O(1+\log t).
 \tag{X.24}
\]

\textbf{Proof.} Take \(h_0=0\) and \(\Delta_j=t^{-4}\exp(-P_j^*(t))\).
Up to first contact with any \(|p_j|=t^{-2}\), (V.16) gives
\(|p_j(v)|\le\Delta_j\exp(P_j(v)+\beta t^{-3})\) for \(0\le v\le t\),
excluding contact for large \(t\). Thus \(q=O(t^{-2})\).

At each fixed time \(\varphi_i\) is nondecreasing by the scalar argument
of Appendix Q Lemma 4. The derivative of \(zU'(z)/U(z)\) with respect to
\(\log z\) is the variance of the degrees under the normalized series
terms. Thus \(U(zv)/U(z)\) is nonincreasing for \(|v|\le1\). By the axis
identity (Q.18), \[
 \frac d{dz}\{f(ze_i)+(\beta-J(z))\varphi_i(z)\}
   =(\beta-J(z))\varphi_i'(z)\ge0\qquad(0<z<1).
 \tag{X.25}
\] The value at zero is \(\beta F_i\). Put \[
 T(p)=-\int_p^\infty\frac{\beta-J(z(a))}{U(z(a))}\frac{da}{a}.
 \tag{X.26}
\] The integrand before \(da/a\) is \(O(a^{-2})\) at infinity since
\(J'\) is bounded. Thus \(T\le0\) and \(T(p_i(0))\) is bounded below. By
(X.17), (X.25), \(f(x)+(T(p_i))'\ge\beta F_i-O(q)\). Integration gives
\(\int_0^t f(x)\ge\beta P_i(t)-O(1)\) even if the final height is small.
Combine (X.9), (X.22) and bounded mass to obtain (X.23), absorbing
bounded times. For \(t\ge2\) we may use (X.23) at any \(v\in[0,t]\) with
error \(O(1+\log t)\), since all its terms are bounded on \([0,2]\). For
\(n=3\) choose \(i,v\) with \(P_i(v)=P^*(t)\). Both terms on the right
at \(v\) are at most \(P^*(t)\) and \(-X(v)\le Q_*(t)\), giving (X.24).
\(\square\)

\textbf{Lemma 6.} If \(I_i\) is bounded below on \([0,\infty)\), then \[
 4\beta r_i(t)\le\sum_{j\ne i} b_{ij}(t)+o(t),\qquad
 b_{ij}(t)=\max_{0\le v\le t}(r_j(v)-r_i(v)).
 \tag{X.27}
\] For general \(I_i\) the error can be taken to be \[
 4\beta\epsilon t+O_\epsilon(1+\log t+e^{2h_0}),\qquad
 h_0=-\min_{[0,t]} I_i ,
 \tag{X.28}
\] for any fixed \(\epsilon>0\).

\textbf{Proof.} Choose \(W_0\) so \(W(p_i)\ge W_0\) implies
\(z(p_i)\ge z_0\) and \(|f(x)-D_i|\le\epsilon\) if \(q\le t^{-2}\) for
sufficiently large \(t\), by (X.17) and lifted continuity. Take
\(K>W_0+1\) and \(\Delta_j=t^{-4}\exp(-b_{ij}(t)/\beta)\) in (X.22). Up
to first contact with \(W_0\) or \(q=t^{-2}\), (X.17) and monotonicity
of \(\varphi_i\) give \[
 W(p_i(v))\ge K+h_0+I_i(v)-O(1/t)>W_0 .
 \tag{X.29}
\] Also \(|x_j|\le q\) for \(j\ne i\). By (V.16), (V.15) and (V.21), \[
\begin{aligned}
 \log |p_j(v)|&\le\log\Delta_j+P_j(v)+\beta t^{-3}
 \le\log\Delta_j+(C(v)+G_j(v))/\beta+\beta t^{-3},\\
 \log\frac{|p_j(v)|}{\sqrt{1+p_i(v)^2}}
 &\le\log\Delta_j+(r_j(v)-r_i(v))/\beta+O(1)\le-4\log t+O(1).
\end{aligned}\tag{X.30}
\] Indeed subtracting \(W(p_i(v))\le\log p_i(v)\) removes the common
\(C(v)/\beta\). Zero components need no estimate. Hence \(q=O(t^{-4})\)
and neither contact occurs. At a maximizer of \(G_i\) through \(t\) the
log weight gain is at least \(4r_i(t)-4\epsilon t\). By (X.22) and
bounded mass this proves (X.28) after multiplication by \(\beta\). For
bounded \(h_0\) divide by \(t\), take the upper limit and then let
\(\epsilon\) decrease to zero. \(\square\)

For \(n=3\) under (X.20), if \(r_i(T)=M_T\) then each lead in (X.27) is
at most \(M_T\). Since \(4\beta>2\), taking \(\epsilon\) small in (X.28)
forces \(e^{2h_0}\ge c_0T\) for some \(c_0>0\) at all large \(T\). At a
minimizing time \(u\), \[
 I_i(u)\le-\tfrac12\log T+O(1),\qquad
 C(u)+r_i(u)\le-\tfrac\beta2\log T+O(1)
 \tag{X.31}
\] by (X.21). In particular times with some \(I_i\le0\) are unbounded
under failure, since all the integrals are bounded on compact intervals.

\subsection{One exceptional coordinate}

Let \(m=n-1\ge2\) offsets agree. Use subscript \(p\) for the common
quantities of these coordinates and \(s\) for the exceptional index. The
law is invariant under permutations of the first group by Appendix R
Lemma 5.

\textbf{Lemma 7.} Let a reflected law with this permutation symmetry
have all coordinates present and satisfy \(f=c\), \(\nabla_s f=0\) on
its support. If \(R\le n\), \(c\le0\) and \(H_p\le0\), then \(c=0\) and
\(\nu=\sum_i\pi_i\).

\textbf{Proof.} In this proof write \(\mathbf v=(v_1,\ldots,v_n)\) for a
source, \(v=|v_s|\) and \(\lambda(u)=1-U(u)/\alpha\) on \([0,1]\). It is
nonnegative, nonincreasing and vanishes only at one. For each
\(j\ne s\), \(H_j\le0\) gives \[
 B_j-1\ge\int v_j^2\lambda(|v_j|)d\nu .
 \tag{X.32}
\] We have \[
 \lambda(\sqrt{1-v^2})\ge\frac{v}{2(1+v)}
 \tag{X.33}
\] strictly for \(0<v<1\). Indeed with \(\theta=\arccos v\) and
\(0<\theta\le\alpha\) this is
\(\theta\le(\alpha/2)(\sin\theta+\tan(\theta/2))\). The right side
agrees with the left at \(0,\alpha\) and has strictly decreasing
derivative \((\alpha/2)(\cos\theta+1/(1+\cos\theta))\) in between. At
\(v=1\) use continuity of \(\lambda\).

For \(j\ne s\) we have \(|v_j|\le\sqrt{1-v^2}\). The unused squared
radius \(1-|\mathbf v|^2\) in \(A\) has coefficient one, at least
\(\lambda(\sqrt{1-v^2})\). Consequently the trace gives \[
 F_s=n-R+A+\sum_{j\ne s}(B_j-1)
 \ge\int (1-v^2)\lambda(\sqrt{1-v^2})d\nu
 \ge\tfrac12\int v(1-v)d\nu .
 \tag{X.34}
\]

Choose a support point \(x\) maximizing \(x_s=r>0\), so \(v\le r\) by
reflection. If \(r=1\), the pole belongs to the support whether or not
initially known to be an atom. Then
\(0\le F_s\le D_s/\beta=c/\beta\le0\). Thus \(c=0\), \(B_s=1\), and the
nonnegative terms \(n-R,A,B_j-1\) all vanish. By (X.32) each repeated
coordinate takes only values \(0,\pm1\) almost everywhere. Since
\(A=0\), there is no mass at zero and the remaining support is on the
exceptional pair. The moments and reflections give the stated law.

Let \(0<r<1\). At an interior point \(\chi=0\) by stationarity. On the
boundary some \(j\ne s\) has \(x_j\ne0\), so
\(\chi=\partial_j f/x_j\le U(x_j)H_j/\alpha\le0\) by the sign average in
Lemma 4 and monotonicity of \(\varphi_j\). In both cases
\(\partial_s f/r=\chi\le0\), giving a lower bound on \(\partial_s Q\).

After averaging the sign in coordinate \(s\) the integrand of
\(\partial_s Q\) is \(v a(w)\), where \[
 a(w)=\tfrac12(\arcsin(rv+w)+\arcsin(rv-w)),\quad
 w=\sum_{j\ne s}x_jv_j,\quad |w|\le w_*=\sqrt{(1-r^2)(1-v^2)} .
 \tag{X.35}
\] Since \(rv+w_*\le1\), expansion of the odd arcsine series and
cancellation of odd powers of \(w\) give a nondecreasing convex function
of \(w^2\), with the endpoint included by continuity. If \(r=\cos u\),
\(v=\cos z\) with \(0\le u\le z\le\alpha\), the endpoint arguments are
\(\cos(z-u)\) and \(\cos(z+u)\). Both angles lie in \([0,\pi]\), so
\(a(w_*)=\alpha-z=\arcsin v\).

Average over signs and permutations of the repeated source coordinates
for each fixed source. Signs kill the cross terms and every slot
receives each square equally often, so the mean of \(w^2\) is
\(|x_{-s}|^2|\mathbf v_{-s}|^2/m\le w_*^2/m\). The graph lies below the
chord from zero to \(w_*^2>0\). Its average is therefore at most
\((1-1/m)a(0)+a(w_*)/m\). Invariance of the law gives \[
\begin{aligned}
 1\le\frac{\partial_s Q(x)}{rU(r)}
 &\le\int\left[(1-1/m)v^2\frac{U(rv)}{U(r)}
       +\frac1m\frac{v^2 U(v)}{rU(r)}\right]d\nu\\
 &\le B_s+\frac1m\int v(1-v)d\nu .
\end{aligned}\tag{X.36}
\] Here \(U(rv),U(v)\le U(r)\) and \(v^2/r\le v\). Thus
\(F_s\le m^{-1}\int v(1-v)d\nu\). Presence and \(r<1\) make the last
inequality in (X.34) strict on integration. This is impossible even for
\(m=2\). \(\square\)

\textbf{Proof of Theorem 2.} For sufficiently small \(b\ge0\) depending
only on \(n\), failure implies \(H_p>0\) throughout \(\mathcal K\).
Otherwise take failing blocks with \(b\to0\) and a limit in each with
\(H_p\le0\). By Appendix V Lemma 4, \(H_p\ge\alpha c/\beta\), so
\(c\le0\) and \(R\le n+b\) by (X.13). Extract convergence of \(c\) and
weak convergence of the new measures. The symmetries persist, and (X.14)
keeps every coordinate present. The support equations pass to the limit
by uniform convergence of the fields and lifted gradients, since every
neighbourhood of a limiting support point eventually has positive mass.
Lemma 7 applies. Hence \(c\to0\) and the new law tends to the unit
pairs.

The old count need not be bounded. In (V.14) the constant and old terms
together are \(c^2+\beta\sum_l\delta_l^2=Lc^2\) at these limits. Since
\(Lc=R-N\) is bounded, this tends to zero. The new term tends to zero by
weak convergence and continuity of the kernel on the compact ball. This
contradicts (X.12).

Choose \(b_n>0\) small enough for this conclusion and (X.20). For a
fixed failing block compactness now gives \(\inf_{\mathcal K}H_p>0\),
hence a positive lower bound on a late tail. By (V.15) the \(B_i\) are
bounded, so uniform continuity of \(U\) gives
\(\varphi_p(z)\to H_p/\alpha\) uniformly in time as \(z\uparrow1\).
Increase \(z_0\) in (X.21) if needed. Then \(I_p(t)\ge\epsilon t-O(1)\)
for some \(\epsilon>0\) for this block. In (X.27) the leads from within
the repeated class vanish identically, giving \[
 4\beta r_p(t)\le r_s(t)+o(t).
 \tag{X.37}
\] Since \(4\beta>1\) and \(M_t\ge et/n\) eventually, any arbitrarily
late equality \(r_p(t)=M_t\) would give \((4\beta-1)et/n\le o(t)\) along
a sequence. Thus eventually \(r_s(t)=M_t\), and (X.20), (X.21) give
\(\beta I_s(t)\ge\delta_n t-O(1)\). Now apply (X.27) to \(s\). Every
maximum of \(r_p-r_s\) on \([0,t]\) is bounded by the maximum on a fixed
initial interval, since the difference is eventually nonpositive. Hence
\(r_s(t)=o(t)\), contradicting (X.20). \(\square\)

\subsection{Two polar integrals for three lines}

We record a further restriction on failure when \(n=3\). For distinct
indices \(i,j,k\) put \[
 S=I_j+I_k,\qquad Y=\bar A+(\bar V_j+\bar V_k)/3,\qquad D'=3+\beta+d+b .
 \tag{X.38}
\] For each fixed failing block with sufficiently small reserve there is
a constant \(\sigma>0\) such that \(S(t)\ge\sigma t\) for all
sufficiently large \(t\). Indeed \(V_i\le A+V_j+V_k\) by expanding
\(1-v_i^2\) and using \(v_i^2\le1-v_h^2\) for \(h=j,k\). The
coefficients \(\eta_l\) of \(J\) in (V.14) give \[
 0\le D_h-\beta F_h\le(\alpha/2-\beta)V_h .
 \tag{X.39}
\] Use \(v^2-v^{2l}\le(l-1)v^2(1-v^2)\) and
\(\sum(l-1)\eta_l=\alpha/2-\beta\). Thus
\(\beta A+\sum_h(D_h-\beta F_h)\le(31/24)Y'\) since both \(\alpha/2\)
and \(6(\alpha/2-\beta)\) are below \(31/24\) (use \(\pi>157/50\)). By
(X.19), \[
 D'X+(31/24)Y\ge et+\beta bt-O(1),\qquad
 Q_*\le(31/24)Y/D'+O(1).
 \tag{X.40}
\] Indeed \(\sum G_h+bX\ge et-O(1)\) and the trace gives its upper bound
\(D'X-\beta bt+(31/24)Y+O(1)\). Apply the first inequality at a
maximizer of \(C\) and use monotonicity of \(Y\) for the second.

From (X.19), (X.21), \(P_i\ge LX+Y-bt-S-O(1)\). In (X.23) bound
\(P_j^*+P_k^*\) by \(S+2(X+Q_*)/\beta+O(1)\). Substitution of (X.40)
gives \[
\begin{gathered}
 aX+gY\le(4\beta+1)S+4\beta bt+O(1+\log t),\\
 a=4(1+\beta+d)-2/\beta,\qquad g=4\beta-31/(12\beta D').
\end{gathered}\tag{X.41}
\] For \(b\le1\), \(a>D'/2\) and \(g>31/48\) by \(0.57<\beta<0.58\).
Subtract half the first bound of (X.40) from (X.41), discard the
remaining nonnegative \(Y\) term and use \(X\ge-\beta S/2-O(1)\) from
(X.21). This yields \[
 [4\beta+1+(\beta/2)(a-D'/2)]S
 \ge (e/2-7\beta b/2)t-O(1+\log t).
 \tag{X.42}
\] By (X.12) the coefficient on the right is positive for small enough
\(b\), independently of \(d\). The slope obtained after division may
depend on \(d\). At a late time when one \(I_i\) is nonpositive,
applying (X.42) to the two pairs containing it makes each of the others
at least linear at that time.

\subsection{A circle and the remaining mass}

\textbf{Lemma 8.} In two coordinates let a reflected law of mass
\(R'\ge2\) be supported on the unit circle, with both coordinates
present. Suppose \(0\le c\le R'-2\) and \(h=c-f\) has value and angular
derivative zero on the support. Then \(c=0\) and the law is the two unit
pairs.

\textbf{Proof.} With only pole support both pairs have mass
\(1-c/\beta\), giving the result. Otherwise fold to \([0,\alpha]\) by
taking absolute coordinates \((\cos\theta,\sin\theta)\), and write
\(\rho\) for the folded measure. We show \(h\le0\) everywhere on the
circle. On an open gap between support angles (Q.50) gives \[
 (\partial_\theta^2+1)^2 h=c+2-R'\le0 .
 \tag{X.43}
\] This identity only uses the circle kernel. In fact
\(1+J(\cos\theta)=\sin\theta+(\alpha-\theta)\cos\theta\) on \([0,\pi]\)
with periodic extension of period \(\pi\). The operator kills each
translate away from its source and the constant left in \(h\) is
\(c+2-R'\).

In centred coordinates \([-a,a]\), \(0<a\le\pi/4\), the solution for
unit forcing with value and slope zero at both ends is \[
 H(u)=1-\frac{(\sin a+a\cos a)\cos u+\sin a\,u\sin u}
                   {a+\sin a\cos a}.
 \tag{X.44}
\] The numerator solves the homogeneous equation, and substitution gives
the endpoint conditions. Uniqueness follows by integrating the
homogeneous equation against a clamped difference \(w\), giving
\(\int(w''+w)^2=0\), then using the zero initial data. For \(0<u<a\),
\(H'(u)\) has the sign of \(a\cot a-u\cot u<0\), so \(H\ge0\) by
evenness. Multiplication by the forcing in (X.43) gives the desired
sign.

For a gap from an absent pole \(j\) to the first support angle
\(\theta_*\) measured from it, \(0<\theta_*<\alpha\) by mixed support.
By (Q.47), (Q.48) with no interior source, \[
 \frac{h'(\theta)}{\sin\theta}=A_\circ\theta\cot\theta+H_j-\theta,\qquad
 A_\circ=\int\sin\phi\,d\rho(\phi)-1\ge2\sin\theta_*-1 .
 \tag{X.45}
\] Here the folding uses \(j\) as first coordinate. The quotient
decreases to zero at \(\theta_*\). Indeed \(\theta\cot\theta\)
decreases, so this follows for \(A_\circ\ge0\), in particular if
\(\theta_*\ge\pi/6\). Otherwise \(A_\circ\ge-1\) and
\((\theta\cot\theta)'>-1\) up to \(\pi/6\), since its second derivative
is \(2\csc^2\theta(\theta\cot\theta-1)<0\) and the first derivative at
\(\pi/6\) is \(\sqrt3-2\pi/3>-1\). Thus \(h\) increases to zero on the
gap. This applies at either absent pole. These arguments cover every
component of the complement of the closed support, including when there
are infinitely many gaps.

Rotation invariance of angular averaging gives mean
\(c+(R'-2)\langle J(\cos\theta)\rangle\ge0\), with strictly positive
kernel mean. Consequently \(c=0\), \(R'=2\) and \(h\equiv0\). Pairing
\(h\) with the difference from the two unit pairs now gives zero tensor
sum in (V.14). The second and fourth moments and reflections give the
assertion. \(\square\)

\textbf{Lemma 9.} Fix \(n\ge3\) and suppose \(m=n-2\) specified offsets
agree, with common index notation \(p\) (any one coordinate for
\(n=3\)). There are \(\eta_n>0\), \(K_n<\infty\) such that for
sufficiently small \(b\ge0\) depending only on \(n\), at every limit
under failure \[
 R\le n-\eta_n+K_n(A+V_p).
 \tag{X.46}
\]

\textbf{Proof.} Otherwise choose violations for \(0\le b\le1/j\),
\(\eta_n=1/j\), \(K_n=j\) as \(j\to\infty\). Since
\(R=A+\sum B_i\le A+O_n(1)\) by (V.15), the violations force
\((j-1)A+jV_p=O_n(1)\). Hence \(A+V_p\to0\) and \(R\) is bounded with
lower limit at least \(n\). Extract weak limits of the laws and limits
of \(c\), denoting the limiting mass and scalar by \(R,c\). By (X.13),
\(0\le c\le R-n\). Indeed the prelimit \(c\) is \((R_{\rm seq}-n-b)/L\)
with \(L\ge1\), so a negative part tends to zero and the positive part
is at most \((R_{\rm seq}-n-b)_+\).

As in Theorem 2 the equations and symmetries pass to the limit and
(X.14) preserves presence. Since \(A=0\) all mass is on the sphere. By
symmetry and \(V_p=0\) each specified coordinate is pure of mass
\(1-c/\beta\). Removing those pairs leaves a law on the orthogonal
circle of the last two coordinates, both present. The restriction of
\(h\) to the circle is exactly its two-coordinate expression since
\(J(0)=0\), with the same \(c\) and vanishing angular derivative on the
remaining support. Its mass is \[
 R'=R-m+mc/\beta\ge2+c .
 \tag{X.47}
\] Lemma 8 gives \(c=0\) and the two unit pairs. All \(n\) pairs are now
unit, and \(L c_{\rm seq}^2\to0\) by boundedness of \(L c_{\rm seq}\).
This contradicts (X.12) as in Theorem 2. \(\square\)

By continuity and compactness (X.46) holds also on a late tail of each
failing solution after halving \(\eta_n\). We use this smaller constant
below. Integrating and using (X.19) or (V.55) gives \[
 (\eta_n+b)t\le LX+K_n(\bar A+\bar V_p)+O(1).
 \tag{X.48}
\]

\subsection{Three arbitrary offsets}

\textbf{Proof of Theorem 3.} Use Lemma 9 with \(n=3\) and any \(i\) in
place of \(p\). At any \(t\ge2\) with \(I_i(t)\le0\), (X.21) gives
\(X\ge-O(1)\) and \(P_i\le-\bar V_i/3\). Thus (X.19), (X.24) give \[
 \bar A+\bar V_i/3+LX
 \le bt+2P^*+O(1)
 \le bt+K'Q_*+O(1+\log t),\qquad K'=\frac8{4\beta-2}.
 \tag{X.49}
\] Take \(K''=\max(1,3K_3)\), where \(K_3\) is the constant in (X.46).
Since \(LX\) is bounded below at such times for the fixed block, (X.48)
is bounded above on its right by \(K''\) times the left side of (X.49)
plus \(O(1)\). The additive error can depend on \(d\). Take
\(b_{\rm tr}>0\) small enough for Lemma 9, (X.20) and
\(K'' b_{\rm tr}\le\eta_3/2\). Then for all sufficiently late such times
\[
 Q_*(t)\ge \eta' t,\qquad \eta'=\eta_3/(4K''K')>0 .
 \tag{X.50}
\] All constants in \(\eta'\) are absolute. By (X.31) these times are
unbounded under failure. Maximizers \(u\le t\) of \(C\) must tend to
infinity along them, and \(C(u)/u\ge\eta'\) there. But (X.13) and
proximity to \(\mathcal K\) give for \(d>0\) \[
 \limsup_{t\to\infty} C(t)/t\le\limsup_{t\to\infty}c(t)
 \le\beta\sqrt{3/d}.
 \tag{X.51}
\] Choose an integer \(r_*>3\beta^2/(\eta')^2\). This contradicts
failure for \(d\ge r_*\). \(\square\)

\textbf{Further consequence.} For each fixed \(n\ge4\), two groups of
equal offsets of sizes \(m=n-2\) and two also suffice for small enough
reserve and sufficiently many old lines, with both thresholds depending
only on \(n\).

Indeed call the last two indices \(j,k\), initially allowing their
offsets to differ. At \(I_p(t)\le0\), (X.21) gives \(X\ge-O(1)\) and
\(P_p^*\le(X+Q_*)/\beta+O(1)\). Put \(Z=\max(P_j^*,P_k^*)\). Apply
(X.23) at a time attaining \(Z\), bounding the other single term by
\(Z\), to obtain \[
 (4\beta-1)Z\le mP_p^*+4Q_*+O(1+\log t).
 \tag{X.52}
\] The trace (X.19) and \(P_p\le-\bar V_p/3\) give \[
\begin{gathered}
 \bar A+(m/3)\bar V_p+(L-h_m)X
 \le bt+k_m Q_*+O(1+\log t),\\
 h_m=\frac{2m}{\beta(4\beta-1)},\qquad k_m=h_m+\frac8{4\beta-1}.
\end{gathered}\tag{X.53}
\] Take \(L\ge2h_m\). By the lower bound on \(X\) the right side of
(X.48) is at most \(J_m=\max(2,K_n,3K_n/m)\) times the left side of
(X.53) plus \(O(1)\). Choose \(b\) small enough for (X.20), (X.46) and
\(J_m b\le\eta_n/2\). Then \(Q_*(t)/t\ge\eta_n/(4J_m k_m)\) at
sufficiently late such times. As in (X.51),
\(\limsup Q_*(t)/t\le\beta\sqrt{n/d}\) by bounding \(C\) after a fixed
time and absorbing the earlier maximum. For sufficiently large \(d\)
this excludes arbitrarily late times with \(I_p\le0\).

Thus \(I_p\) is bounded below. When the remaining offsets agree, write
\(r_s\) for their common record. By (X.27), \(4\beta r_p\le2r_s+o(t)\).
Since \(4\beta>2\), (X.20) forces \(r_s=M_t\) eventually, so (X.21)
bounds their common integral below. In (X.27) for either of them the
lead of the other is zero and every repeated-class lead is bounded on
all prefixes by eventual dominance of \(r_s\). Hence \(r_s=o(t)\),
contradicting (X.20).

\subsection{Partitions and finite networks}

Return to weights before division by the common new weight \(a\). Use
the ranges of (R.64), (R.65) with \(o\) old and \(m'\) new lines, \[
 o,m'\le k',\quad 1/\kappa\le a\le\kappa,\quad
 a\le a_l\le\kappa,\quad b\in\{0\}\cup[1/\kappa,k'\kappa],\qquad
 u_i^{\rm date}=-a^{-1}\log\lambda_i .
 \tag{X.54}
\] The offsets are ordered starting at zero. Write \(\Delta_J\) for the
diameter of the offsets of a piece \(J\). Choose \(\rho\) by Appendix R
Lemma 13, assertion 1, for \(k'=2k\). Take \[
 b_*=\min\big(\{b_{\rm tr}\}\cup\{b_n:3\le n\le k\}\big)
 \tag{X.55}
\] and take \(r_*\) from Theorem 3.

\textbf{Lemma 10.} There is \(0<\eta\le\rho\) such that a block in
(X.54) for \(k'=2k\) with \(3\le n=m'\le k\) and \(b/a\le b_*\) succeeds
whenever \(n-1\) offsets have diameter at most \(\eta\).

\textbf{Proof.} Otherwise take failing blocks with the indicated
diameter tending to zero. Fix counts and the specified subset along a
subsequence and extract as in Appendix R Lemma 12, including a fixed
reserve regime, converging weights and reserve and all extended offset
differences. The specified offsets belong to one class of finite
limiting differences. If the remaining offset stays at bounded distance,
there is only one class. Its limiting factors coincide on the specified
subset, and its normalized reserve is at most \(b_n\). Theorem 2 gives
success after scaling by the limiting \(a\).

If the remaining offset separates, the induced classes are a singleton
and a class with all factors equal, in either order. (Q.9) and Appendix
R Lemma 6 give success. In particular if the singleton is later, its
weight is added to the earlier reserve and no smallness is needed there.
Both alternatives contradict Appendix R Lemma 12. \(\square\)

\textbf{Lemma 11.} There exists \(G>\rho\) such that every block in
(X.54) for \(k'=k\) succeeds if its offsets admit a partition into
consecutive nonempty pieces separated by gaps at least \(G\) with the
following property. For each piece \(J\) of size \(n\), let \(p,l\)
count the new lines before and after it and put \(B=b/a+l\). Require at
least one of the following conditions.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(n\le2\) or \(\Delta_J\le\rho\),
\item
  \(3\le n\le6\) and for some integer \(0\le h\le k\), \[
   B\le h,\qquad o+p\ge K(n,h)(1+a\Delta_J)^2 ,
   \tag{X.56}
  \]
\item
  \(n\ge3\), some \(n-1\) offsets in \(J\) have diameter at most
  \(\eta\), and \(B\le b_*\),
\item
  \(n=3\), \(o+p\ge r_*\) and \(B\le b_*\).
\end{enumerate}

\textbf{Proof.} If no such gap suffices, take unsuccessful blocks with
separating gaps tending to infinity. Fix counts, partition, types,
indicated subsets and integers \(h\) by extraction and take all limits
required by Appendix R Lemma 12. Every class of finite limiting
differences lies inside a single piece. The induced block belongs to
(X.54) with \(k'=2k\), since the old and new counts together are at most
\(2k\) and the induced reserve adds at most \(k\) new weights to the
original limiting reserve. For a piece remaining whole the induced old
count is \(o+p\), the normalized reserve is \(\lim B\) and the
normalized spread is \(\lim a\Delta_J\), using the first offset in that
piece as origin.

Singletons and pairs succeed by (Q.9). A piece of spread at most
\(\rho\) stays together and succeeds by Appendix R Lemma 13. A piece
using (X.56) stays together since \(K\ge1\), \(o+p\le2k\) and
\(a\ge1/\kappa\) bound its spread. The closed inequalities pass to the
limit, so (V.11), (V.12) give success. A whole piece of type 3 succeeds
by Lemma 10. If it splits, the specified \(n-1\) stay together with
diameter at most \(\eta\le\rho\), so Appendix R Lemma 13 applies to them
with the induced reserve, and the other class is a singleton. A whole
piece of type 4 succeeds by Theorem 3, while a split piece of that type
gives only singletons or pairs. Thus every induced class succeeds,
contradicting Appendix R Lemma 12. \(\square\)

\textbf{Proof of Theorem 1.} Take any sequence of the stated data as
\(D\to\infty\). Extract fixed ordering, tie pattern, partition, types
and specified subsets, limits of all weights and extended limits of all
date differences. Group dates with finite limiting differences. Each
class has a common limiting weight \(a\) since \[
 |a_i-a_j|=2a_i a_j|t_i-t_j|/\log D .
 \tag{X.57}
\] Gaps between classes diverge even if successive limiting weights
coincide.

Starting with no old lines, apply Appendix R Proposition 9 inductively.
Once all earlier classes succeed, translation by the first date \(t_*\)
of the current class gives subsequential incoming blocks with all
earlier lines old and \[
 b=\sum_{j\ \mathrm{in\ later\ classes}}\lim a_j,\qquad
 \lambda_i=\exp\{-a\lim(t_i-t_*)\}.
 \tag{X.58}
\] Here the sum runs over lines after the class. The limiting full
energy is the block energy plus \(\beta/2\) times the sum of squares of
the later limiting weights. The block satisfies (X.54) for \(k'=k\).

Intersect the original partition with this class. Nonempty intersections
have intervening gaps at least \(G\) in the limit. Small spreads remain
whole, as do pieces using (X.5) since \(s_D\le\sqrt k\). A truncated
pair or triple has size at most two. If a larger piece of condition 4 is
cut, its specified subset remains together with spread at most
\(\eta\le\rho\) and the exceptional line gives a singleton. For whole
pieces write \(o,p,l\) as in Lemma 11. The original earlier count is
\(o+p\). For (X.5) we have \(a\Delta_J=\lim s_D\) and \(b/a+l\le h\)
since later limiting weights are at most \(a\). For conditions 4 and 5,
\[
 b/a+l=\lim\frac{\sum_{j\ {\rm after}\ J}a_j}{a_-}\le b_* .
 \tag{X.59}
\] The specified diameter in condition 4 passes to the limit. Thus Lemma
11 gives success of the entire class, including when several pieces have
finite gaps between them. This proves the induction without assuming
convergence to a fit at a finite translated time.

We detail the passage to the assertions about time. A cut with the
indicated diverging delays cannot split a class. Between classes
Appendix R Proposition 9 gives (X.6) by Appendix R Lemma 3. After the
last class compare energy at a diverging delay with its value at a fixed
positive shift from the first date of that class. By monotonicity and
(X.58), letting the shift tend to infinity gives zero limiting energy.
Mass is bounded by (R.10), so (R.11) at individual times gives the final
projected law by the second and fourth moments and reflections, also for
arbitrarily late observation times. Since \(t_i\le(\kappa/2)\log D\),
the continuum loss at \(t_0\) is \(o(1)\).

For first attainment use the Gaussian labels on the product set of
(R.43). The omitted mass is \(o(1)\) uniformly through the class centre
by the Gaussian tails there and the polynomial mass multiplier bound
from (R.9), (R.10). Through time one the ratios on this set tend
uniformly to zero by (R.45), since the waiting label norm is
\(O_k(\log D)\) and \(e^{-a(t_*-t)}=O_\kappa(D^{-1/2})\) with \(a\) here
the actual largest waiting weight. Hence the cap contains no retained
label then. From time one through the earlier waiting intervals use
(R.47). On the last waiting interval integrate (R.45) on the same
product set, using (R.44) integrated against \(2u\,du\) to bound the
weighted second moment of the waiting labels. Thus for some sufficiently
large fixed \(L_0\) and all \(1\le t\le t_*-L_0\), \[
 M\{u_i^2\ge q\}\le q^{-1}\int u_i^2dM
 \le q^{-1}\big(C e^{-2a(t_*-t)}+o(1)\big)<\theta a_i
 \qquad(1\le t\le t_*-L_0).
 \tag{X.60}
\] If attainment were absent or delayed by a diverging amount, take a
smaller diverging delay from the class centre, at most half the gap to
the next centre when present. By (X.6) the required masses then exceed
their levels simultaneously since the cap boundaries have zero limiting
mass. This works also for an exact tie. Weak continuity makes each
closed cap mass upper semicontinuous in time, so first times exist. The
within-class date offsets are bounded on this extraction. Any failure of
uniformity would persist on a sequence and all its subsequences,
choosing unbounded errors for the time estimates. This contradicts the
extraction.

Finally take \(P\) from Appendix R Lemma 15, which uses only (X.4). It
gives the finite population comparison at \(t_0\) and entry with
probability tending to one into the fixed small loss sublevel of (R.72).
The proof of Appendix R Proposition 16 from that point uses (R.72),
(R.73) to give finite remaining length and convergence to an exact fit.
At fixed sufficiently large \(D\) the continuum is strictly inside that
sublevel at \(t_0\). Appendix R Lemma 15 at that and each fixed later
time passes (R.73) to the continuum as width tends to infinity, giving
its long time conclusion.

For empirical training take the powers in (R.74), (R.79). In the proof
of Appendix R Proposition 17 the date condition enters only to give loss
at most half the sublevel threshold at \(t_0\) for the perturbed paths
of (R.67). This follows here from Appendix R Lemma 15 and the continuum
bound just proved. As in the proof of Appendix R Proposition 17, (R.75)
and (R.66) first give \(S_Z+|\mathbf b-\mathbf b_0|=O(D)\) up to the
horizon, where \(S_Z=\sum_l|z_l|^2\) and the linear term is omitted for
absolute values. Put \(a_0=D^{-A}/2\). On
\(a_0\le\mathcal L\le\epsilon_*\), with \(\epsilon_*\) from (R.72),
(R.67), (R.72), (R.74) and this size bound give
\(d\mathcal L/ds_{\rm phys}\le-\gamma_*^2a_0^{3/2}/2\). Thus the loss
reaches the lower sublevel within \(O(D^{3A/2})\) additional physical
time and stays there through \(D^T\), including the last unit of time.
The existence argument of Appendix R Proposition 17 uses only finite
data and the two gradient conventions. Its estimates (R.77), (R.78)
apply on the same simultaneous event for both models and all stated
prefixes, giving (R.67) for the empirical paths and the linear
interpolations of descent, with the size bound from (R.75) preventing
exit from the comparison region. The stated floor index is in that last
unit of time. This gives assertion 2 with the indicated dependences and
completes the proof. \(\square\)

\section{Three teacher neurons with any weights}\label{app:Y}
For three orthonormal teachers with weights in a fixed compact
subinterval of \((0,\infty)\), we prove the population convergence,
finite-time empirical accuracy and continuum learning-time conclusions
of Theorem 1 for \(|x|\) and ReLU under the initialization and width
assumptions there. In a longer list satisfying the partition and gap
requirements of Theorem 1, a piece of three lines with sufficiently
small trailing weight may occur at any position and have arbitrary
internal date gaps. The main estimate is a strict inequality for each
coordinate of a reflected measure satisfying the support and mass
conditions of Proposition 3.

We use results of Appendix Q, Appendix R, Appendix V and Appendix X. All
decimal constants in inequalities are rational.

\subsection{Finite networks}

Let \(e_1,\ldots,e_k\) be orthonormal in \(\mathbb R^D\) and let \(X\)
be standard Gaussian there. With \(v_+=\max(v,0)\) use \[
\begin{array}{c|c|c}
 & f_\Theta(X)& f_*(X)\\ \hline
 |x|&\sum_l |z_l|\,|z_l^TX|&\sum_i a_i|e_i^TX|\\
 \mathrm{ReLU}&\mathbf b^TX+\sum_l |z_l|(z_l^TX)_+
 &\mathbf b_*^TX+\sum_i a_i(e_i^TX)_+
\end{array}\tag{Y.1}
\] where \(\mathbf b_*\) is arbitrary. Train all parameters in the
Euclidean metric, summing squared lengths over the rows. Draw
independent \(Y_l\sim N(0,S_0 I_D/(mD))\), \(1\le l\le m\). Start with
the \(m\) rows \(Y_l\) for absolute values and the \(2m\) rows
\(\pm Y_l/\sqrt2\) and
\(\mathbf b_0=\mathbf b_*+\tfrac12\sum_i a_i e_i\) for ReLU. There are
no subsequent constraints. In the uniform continuum integrate over
uniform spherical probability with the corresponding \(L^2\) metric and
initial row \(\sqrt{S_0}\,\omega\) for label \(\omega\).

For independent copies \(X_j\) of \(X\), independent also of the
initialization, put \[
 \mathcal L=\tfrac12\mathbb E(f_\Theta-f_*)^2,\qquad
 \mathcal L_N=\tfrac1{2N}\sum_{j=1}^N(f_\Theta(X_j)-f_*(X_j))^2 .
 \tag{Y.2}
\] Use negative gradient flow in physical time \(s_{\rm phys}\). For
empirical flow allow any absolutely continuous solution with negative
formal gradient almost everywhere, taking slopes independently at each
kink for each row and observation in \([-1,1]\) for absolute values and
\([0,1]\) for ReLU. The differential at a zero row is zero. Also allow
the smaller inclusion using the closed convex hull of limits of ordinary
gradients at nearby differentiability points. Full batch descent
subtracts the step size times any formal gradient at each step.

Let \(\mu=\sqrt{2/\pi}\) and let \(\ell=1,1/2\) respectively. For
\(\kappa\ge1\) use natural logarithms and set \[
 \alpha=\pi/2,\qquad \beta=\alpha-1,\qquad
 t=\ell^2\mu^2s_{\rm phys},\qquad t_i=\frac{\log D}{2a_i},\qquad
 t_0=(\kappa+1)\log D .
 \tag{Y.3}
\] In the continuum let \(M\) integrate \(|z|^2\delta_u\) for
\(u=z/|z|\), omitting zero rows. Write \(u_i=e_i^Tu\), denote the
projection to the teacher coordinates by \(M_{\rm proj}\) and let
\(\pi_i\) give equal shares of unit mass to the two poles of line \(i\).

\textbf{Theorem 1.} For orthonormal teachers and the activations \(|x|\)
and ReLU in (Y.1), the three conclusions below hold for \(k=3\) under
(Y.4) alone, with the powers depending only on \(\kappa\) and, for the
empirical powers, the requested accuracy exponent.

For general fixed \(k\), fix the constants \(K(n,h)\ge1\) of (V.11) for
\(3\le n\le6\) and integers \(h\ge0\), increasing them if necessary to
be nondecreasing in \(h\). For each fixed integer \(k\ge1\) there is
\(b_*=b_*(k)>0\) such that for every \(\kappa\ge1\) there are
\(0<\eta\le\rho<G<\infty\) and \(0<P<\infty\) depending only on
\(k,\kappa\) with the following property. Fix \(c_1,c_2>0\). Allow
deterministic data varying with \(D\) such that \[
 1/\kappa\le a_i\le\kappa,\qquad c_1/D\le S_0\le c_2D .
 \tag{Y.4}
\] Order the lines by increasing date \(t_i\). Require a partition of
the whole list into consecutive nonempty pieces with adjacent gaps
between pieces at least \(G\). Each piece must satisfy at least one of
the following conditions.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  It has at most two members.
\item
  Its last date minus its first is at most \(\rho\).
\item
  It has \(n\in\{3,4,5,6\}\) members. With \(a_+,a_-\) its largest and
  smallest weights, \(r\) the number of lines before the piece and \(h\)
  the number after it, require \[
   s_D=a_+(t_{\rm last}-t_{\rm first})
    =\frac{(a_+-a_-)\log D}{2a_-},\qquad
   r\ge K(n,h)(1+s_D)^2 .
   \tag{Y.5}
  \]
\item
  It has \(n\ge3\) members, some \(n-1\) of its dates have diameter at
  most \(\eta\), and the total weight of all lines after the piece is at
  most \(b_*a_-\), where \(a_-\) is the smallest weight in the piece.
\item
  It has three members and the total weight after it is at most
  \(b_*a_-\), where \(a_-\) is the smallest weight in the piece.
\end{enumerate}

Counts and trailing sums refer to the whole ordered list. Condition 5
places no restriction on the earlier lines or on the dates within the
piece. Condition 4 leaves the exceptional date unrestricted. For \(k=3\)
the single piece of size three always satisfies condition 5.

Then as \(D\to\infty\) the following assertions hold.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Population flow.} For every \(m\ge\lceil D^P\rceil\) the loss
  at normalized time \(t_0\) is \(o(1)\) in probability. With
  probability \(1-o(1)\) the parameters converge to an exact fit. In the
  uniform continuum the loss at \(t_0\) is \(o(1)\) and for each
  sufficiently large \(D\) it tends to zero as time tends to infinity.
\item
  \textbf{Finite samples and full batch descent.} Take
  \(m=\lceil D^P\rceil\). For fixed \(A>0\) there are \(T,C_{\rm s}>0\)
  depending only on \(k,\kappa,A\) such that with joint probability
  \(1-o(1)\), simultaneously for both models and every prefix
  \(N\ge\lceil D^{C_{\rm s}}\rceil\), all empirical flows have
  \textbf{population loss} at most \(D^{-A}\) at physical time \(D^T\).
  Both inclusions admit global solutions. Every full batch descent with
  step \(D^{-C_{\rm s}}\) has this accuracy at index
  \(\lfloor D^{C_{\rm s}+T}\rfloor\).
\item
  \textbf{Learning times.} In the uniform continuum, for fixed
  \(1/2<q<1\) and \(0<\theta<1\), the first normalized time with
  \(M\{u_i^2\ge q\}\ge\theta a_i\) is \(t_i+O(1)\). The same estimate
  holds for first simultaneous attainment within an exact tie. For a cut
  after a distinct date let \(I\) contain all lines through it. At times
  with diverging delay after that date and diverging time remaining to
  the next distinct date, requiring only the delay for the final cut, \[
   M_{\rm proj}=\sum_{i\in I}a_i\pi_i+\sum_{j\notin I}a_j\delta_0+o(1),
   \qquad \frac{\mathcal L}{\ell^2\mu^2}=\frac\beta2\sum_{j\notin I}a_j^2+o(1).
   \tag{Y.6}
  \] The measure error is weak.
\end{enumerate}

The asymptotics are uniform over the indicated deterministic data and
population widths. Events may depend on the data. Dimension thresholds
may depend on \(c_1,c_2\) and time offsets also on \(q,\theta\). The
empirical assertions concern the specified finite times.

\subsection{Incoming blocks}

We use (X.7) to (X.11) in units with common new weight one. For common
weight \(a>0\), divide weights, masses and potentials by \(a\), energy
by \(a^2\) and multiply translated time by \(a\). The incoming factors
are unchanged.

Let \(d\ge0\) denote the number of old lines with weights \(a_l\ge1\).
There are \(n\) new lines and a reserve \(b\ge0\). All lines are
mutually orthogonal. Write \(\pi_l^{\rm o}\) for the old pole pairs and
identify the new closed unit ball with the hemisphere \(u=(x,y)\),
\(y=\sqrt{1-|x|^2}\). The origin denotes zero projection. With \(\nu\) a
positive measure on this ball invariant under each coordinate
reflection, put \[
\begin{aligned}
 N&=n+b,\qquad M_*=\sum_l a_l\pi_l^{\rm o}+\sum_i\pi_i+b\delta_0,
 &M&=\sum_l m_l\pi_l^{\rm o}+\nu,\\
 R&=\nu(1),\qquad \delta_l=m_l-a_l,
 &c&=R-N+\sum_l\delta_l .
\end{aligned}\tag{Y.7}
\] Use projected dot products in the orthogonal sum, even for self
interaction. Set \[
\begin{aligned}
 J(z)&=\sqrt{1-z^2}+z\arcsin z-1,\qquad U(z)=\arcsin(z)/z,\quad U(0)=1,\\
 E&=\tfrac12\iint(1+J(X\cdot V))\,d(M-M_*)(X)\,d(M-M_*)(V),\\
 Q(x)&=\int J(x\cdot v)d\nu(v),\qquad f(x)=\sum_iJ(x_i)-Q(x),\\
 h(x)&=c-f(x),\qquad h_l^{\rm o}=c+\beta\delta_l,\\
 B_i&=\int v_i^2d\nu,\qquad F_i=1-B_i,\qquad
 D_i=f(e_i),\qquad H_i=\alpha-\int v_i\arcsin v_i\,d\nu .
\end{aligned}\tag{Y.8}
\] Here \(h\) and \(h_l^{\rm o}\) are the potential on the new ball and
the old poles. Use the spherical gradient \(\nabla_s\) on the lift,
extending evenly across \(y=0\). Derivatives in \(x\) use the continuous
first derivatives up to the boundary.

Take independent standard normal labels \(g_i\) with joint law
\(\mathbb P\). An incoming block is an entire solution with bounded
total mass, positive differentiable \(m_l\) and measurable labelled
paths \(u(t,g),w(t,g)\) with
\(\nu_t=x(t,\cdot)_\#(w(t,\cdot)d\mathbb P)\). On a common set of full
probability the paths are differentiable with \(y,w>0\) at every finite
time. With \(p=x/y\) the equations are \[
\begin{gathered}
 \dot u=\nabla_s f,\qquad \dot x=(I-xx^T)\nabla f,\\
 \dot y=-y\,x\cdot\nabla f,\qquad
 (\log w)'=4(f(x)-c),\\
 (\log m_l)'=-4h_l^{\rm o}.
\end{gathered}\tag{Y.9}
\] Dots and primes refer to normalized time. For \(\tau_i\ge0\) with
\(\min_i\tau_i=0\) put \(\lambda_i=e^{-\tau_i}\). Require for some
\(\gamma>0\) at \(-\infty\) and on the same set of labels \[
\begin{gathered}
 m_l\to a_l,\qquad \nu\rightharpoonup N\delta_0,\qquad
 |c|+\max_i B_i=O(e^{\gamma t}),\qquad e^{-t}p_i(t,g)\to\lambda_i g_i,\\
 w(t,g)=N\exp\left(4\int_{-\infty}^t[f(v,x(v,g))-c(v)]\,dv\right).
\end{gathered}\tag{Y.10}
\] The weight identity holds at every time. Weak convergence uses
continuous tests.

Call a block successful if, as \(t\to+\infty\), \[
\begin{gathered}
 E(t)\to0,\qquad m_l(t)\to a_l,\qquad
 \nu(t)\rightharpoonup\sum_i\pi_i+b\delta_0,\qquad M(t)\rightharpoonup M_*,\\
 \|h(t)\|_{C^2}+\|f(t)\|_{C^2}\to0,\qquad
 h_l^{\rm o}(t)\to0,\qquad c(t)-D_i(t)\to0,\qquad D_i(t)\to0 .
\end{gathered}\tag{Y.11}
\] The norms use the spherical lift.

\textbf{Theorem 2.} There is an absolute \(b_0>0\) such that for \(n=3\)
every incoming block with arbitrary finite offsets, any \(d\ge0\),
arbitrary old weights \(a_l\ge1\) and \(0\le b\le b_0\) satisfies
(Y.11).

Theorem 2 gives no general result for larger groups with several
different offsets or for large reserve.

\textbf{Proposition 3.} Let \(n=3\) and let \(\nu\) be a finite positive
measure on the closed unit ball invariant under the coordinate
reflections. Use (Y.8) and suppose that \(B_i>0\) for every \(i\),
\(R=3+Lc\) for some \(L\ge1\), \(c>0\), and \(f=c\), \(\nabla_s f=0\) on
the support. Then for each \(i\), \[
\begin{gathered}
 A=\int(1-|v|^2)d\nu(v),\qquad m_i=\beta(H_i/\alpha-F_i),\qquad
 \theta=(4\beta-1)/2,\\
 c<\theta(m_i+\beta A/2).
\end{gathered}\tag{Y.12}
\] The indices on \(m_i\) here and below refer to new coordinates,
distinct from the old indices on \(m_l\) in (Y.7).

\subsection{Selection of a support point}

\textbf{Proof of Proposition 3.} For \(0\le z\le1\) put \[
 J_z=J(\sqrt z),\quad U_z=U(\sqrt z),\quad
 l(z)=\beta z-J_z,\quad m(z)=\beta z(1-U_z/\alpha). \tag{Y.13}
\] Thus \(J_z'=U_z/2\) in the squared variable. Write
\(l_i=\int l(v_i^2)
d\nu=D_i-\beta F_i\), \(m_i=\int m(v_i^2)d\nu\) and
\(V_i=\int v_i^2(1-v_i^2)d\nu\). We use \[
\begin{gathered}
 0\le l(z)\le\min(.071z,.215z(1-z),.342m(z)),\qquad
 m(z)\ge .207z\sqrt{1-z},\\
 \sum F_i=A-Lc,\qquad \beta F_i\ge c-m_i .
\end{gathered}\tag{Y.14}
\] Indeed, in (V.14) the \(l\) series uses \(\eta_n(z-z^n)\) for
\(n\ge2\), and \(m\) uses the same terms times \(2n\beta/\alpha\).
Dropping \(1-z^{n-1}\) decreases the weighted mean of \(n\) by
monotonicity, giving \(l/m\le(\beta-1/2)/[\beta(1-1/\alpha)]<.342\) when
defined. The other upper bounds use \(1-z^{n-1}\le1\) and
\(\le(n-1)(1-z)\), with \(\sum(n-1)\eta_n=\alpha/2-\beta\). Here
\(\sum\eta_n=\beta\) and \(\sum 2n\eta_n=\alpha\) by (Q.12). The ratios
of coefficients of \(U_z-1\) to those of \(1-\sqrt{1-z}\) are
\((2n-1)/(2n+1)\) for \(n\ge1\), increasing. Normalizing at one and
pairing differences gives \(U_z-1\le\beta(1-\sqrt{1-z})\). Hence
\(m(z)\ge(\beta^2/\alpha)z\sqrt{1-z}\) with \(\beta^2/\alpha>.207\). The
trace identity follows from \(\sum B_i=R-A\). The last inequality in
(Y.14) is \(\beta F_i+m_i=\beta H_i/\alpha\ge c\) by Appendix V Lemma 4,
whose proof for present coordinates, (V.21) to (V.27), uses only these
support conditions.

Let \(\Delta=\nu-\sum\pi_i\). Since
\(\int J(x\cdot v)d\Delta(v)=-f(x)\), its integral against \(\Delta\) is
\(\sum D_i-Rc\). Hence \[
\begin{gathered}
 2e:=Lc^2+\iint J(x\cdot v)d\Delta(x)d\Delta(v)\\
 =\sum D_i-3c=\beta A+\sum l_i-(3+\beta L)c .
\end{gathered}\tag{Y.15}
\] Here \(2e>0\) for \(c>0\) and \(2e\ge\sum F_i^2/2\) by the tensor
expansion (V.14). At a limit covered by (X.13) with \(b=0\) we have
\(L=1+d/\beta\) and old mass errors \(-c/\beta\), so
\(c^2+\beta\sum_l\delta_l^2=Lc^2\) even when \(d=0\). Also
\(Rc\le\beta\sum B_i-\sum B_i^2/2\) by integrating \(f=c\) and using
\(J_z\le\beta z\) for teachers and \(J_z\ge z/2\) for sources. The
second moment matrix is diagonal by reflections.
Cauchy\textquotesingle s inequality gives \(\sum B_i\le6\beta\).

Fix \(i\) and assume (Y.12) fails. The other indices are \(j,k\). The
subtracted term \((3+\beta L)c\) is at least
\((3+\beta)\theta(m_i+\beta A/2)\) since \(A,m_i\ge0\). Use
\(l_i\le.342m_i\). Since \((3+\beta)\theta-.342>1.94\) and
\(\beta((3+\beta)\theta/2-1)>.082\), we have \[
\begin{gathered}
 2e\le \int [l(t)+l(h)-1.94m(u)-.082(1-t-h-u)]\,d\nu(x),\\
 t=x_j^2,\quad h=x_k^2,\quad u=x_i^2.
\end{gathered}\tag{Y.16}
\] Call a support point with strictly positive bracket a selected point.
There is one by strict positivity of \(2e\). Order \(t\ge h\) locally
and use reflections to take nonnegative coordinates. At \(t=0,1\) both
\(l\) terms vanish. Thus \(0<t<1\) and we put \(s=1-t\), \(y=u/s\). At
every selected point \[
 u<.178,\quad u<t,\qquad
 y\le1/2\quad\text{or}\quad (t>.95,\ y<.62).                    \tag{Y.17}
\] Indeed \(.401u\sqrt{1-u}<.071(t+h)\le.071(1-u)\), and
\(.153(t+h)>.082(1-u)\), so \(u<.071/.401<.178\) and
\(t>.082(1-.178)/.306>.178\). The function \(\mathcal L(t)=l(t)/(1-t)\)
increases by the series, with \[
 \mathcal L(.7)<.082,\quad \mathcal L(.9)<.130,\quad
 \mathcal L(.95)<.149,\quad\mathcal L(.97)<.170 .                \tag{Y.18}
\] If \(y>1/2\) then \(\mathcal L(t)+.071(1-y)>.401y\sqrt{1-u}\). First
\(t>.9\) since \(.130+.0355<.401\sqrt{.822}/2\), then \(t>.95\) since
\(.149+.0355<.401\sqrt{.9}/2\). Now use \(\mathcal L(t)\le.215t\) and
\(u\le s<.05\) to get \(y<.286/(.401\sqrt{.95}+.071)<.62\).

\subsection{Kernel estimates}

For a test \(T=1+\sum b_l x_l\partial_l\) write \(K_T(v)\) for the
average over independent source signs of \(T J(x\cdot v)\). All
coefficients are held fixed under differentiation. A pure term involves
only one coordinate, and all other terms are called mixed. The pure part
for a coordinate of squared test length \(0\le z<1\), squared source
component \(p\) and coefficient \(b\) contributes at least \[
 (J_z+bzU_z)p-\mathcal B(z,b)p(1-p),\qquad
 \mathcal B(z,b)=\sum_{n\ge2}(n-1)\eta_n z^n(1+2nb)_+.          \tag{Y.19}
\] Indeed the pure terms are \(\sum_{n\ge1}\eta_n z^np^n(1+2nb)\) by
(V.14). Subtract the value at \(p=1\) times \(p\) and use
\(p-p^n\le(n-1)p(1-p)\). For \(b\ge0\), \(z\le.5\), \[
 \mathcal B(z,b)=zU_z/2-J_z+b(z/\sqrt{1-z}-zU_z)/2
 \le .061z^2+.304bz^2 .                                         \tag{Y.20}
\] Differentiate the series for \(J_z\) and use
\(2zU_z'=(1-z)^{-1/2}-U_z\). Both coefficients divided by \(z^2\)
increase by the series, giving the bounds at \(.5\). For \(0<t<1\) and
\(d'\ge0\) use \[
 \mathcal B(t,-d')\le B_*:=\tfrac{t^2}{24}(1-4d')_+
 +(tU_t/2-J_t-t^2/24)(1-6d')_+.                                \tag{Y.21}
\]

Here \(\eta_2=1/24\) and \(1-2nd'\le1-6d'\) for \(n\ge3\).

As before, \(s=1-t\). For two nonnegative dot product contributions
\(a,w\) with \(a^2/t+w^2/s\le1\), put \[
 C=\tfrac12[J(a+w)+J(a-w)]-J(a)-J(w),\quad P=aC_a,\quad Q=wC_w. \tag{Y.22}
\] The series gives \(C\ge a^2w^2/4\), \(P,Q\ge a^2w^2/2\). We need \[
 P\le\frac{1+\sqrt s}{2s}Q,\qquad
 P-(t/s)Q\le W a^2w^2\quad(t\ge1/3),                           \tag{Y.23}
\] where \(W=0\) for \(t\ge.75\), and for \(1/3\le t<.75\), with
\(a_*=1-\sqrt s\), \[
 W=s^{-3/2}\left[\tfrac12-a_*+
 \frac{(.75-2a_*)_+^2}{4(a_*-.125)}\right]_+ . \tag{Y.24}
\] For the proof set \(A_1\pm A_2=\arcsin(a\pm w)\), \(M=\cos A_1\),
\(N=\cos A_2\). Then \(a=N\sin A_1\), \(w=M\sin A_2\), \(A_1,A_2\ge0\),
\(A_1+A_2\le\alpha\), and \(M\ge\sqrt s\). Indeed take unit tests
\((\pm\sqrt t,\sqrt s,0)\) and a unit source starting with
\((a/\sqrt t,w/\sqrt s)\). The difference of their angular distances to
the source is \(2A_1\) in absolute value, at most \(2\arcsin\sqrt t\).
Bounding the integrand in
\(A_1-\arcsin a=\int_N^1 \sin A_1/\sqrt{1-r^2\sin^2 A_1}\,dr\) from
above by \(\sin A_1/M\) and its analogue for \(A_2\) from below by
\(\sin A_2\) gives \[
 \frac{P}{a^2w^2}\le\frac1{NM^3(1+N)},\qquad
 \frac{Q}{a^2w^2}\ge\frac1{MN^2(1+M)} . \tag{Y.25}
\] Indeed \(P=a(A_1-\arcsin a)\) and \(Q=w(A_2-\arcsin w)\). The ratio
of the bounds is \(N(1+M)/(M^2(1+N))\le(1+\sqrt s)/(2s)\). This gives
the first bound of (Y.23), which also suffices for \(t\ge.75\). For the
second, put \(z=1/N\ge1\) and use \((t/s)M^2/(1+M)\ge1-\sqrt s\). The
difference divided by \(a^2w^2\) is at most
\(M^{-3}[z^2/(1+z)-a_*z^2]\). Bound the first term by its linear Taylor
polynomial at one plus \((z-1)^2/8\) using the second derivative
\(\le1/4\), then maximize the quadratic on \(z\ge1\). In powers of
\(z-1\) its coefficients are \(1/2-a_*\), \(.75-2a_*\) and
\(.125-a_*<0\). Take the positive part before replacing \(M^{-3}\) by
\(s^{-3/2}\). This gives (Y.23). Zero factors follow directly.

\subsection{\texorpdfstring{Exclusion of selected points with
\(h>0\)}{Exclusion of selected points with h\textgreater0}}

Define \(H=\min(t,s-u)\), so \(h\le H\le\min(t,1-t)\le.5\) and
\(u\le H\) when \(y\le1/2\). Here \(H\) is a squared coordinate,
unrelated to \(H_i\). In this section \(D,E\) are local scalar
parameters and \(h\) denotes \(x_k^2\). Use coefficients
\((-d',b_k,b_i)\) in order \(j,k,i\). For \(y\le1/2\) put \[
\begin{gathered}
 D=\frac{J_t-J_H}{U_t+(H/s)U_H},\quad d'=D/t,\quad
 E=D,\quad b_i=E/s,\\
 g=J_H+D(H/s)U_H=J_t-DU_t,\quad g_i=J_u+EyU_u .
\end{gathered}\tag{Y.26}
\] If \(y>1/2\) use instead \[
\begin{gathered}
 g_i=g=\frac{J_t/U_t+J_H/U_H+J_u/U_u}{1/U_t+1/U_H+1/U_u},\\
 D=(J_t-g)/U_t,\quad d'=D/t,\quad
 E=(g-J_u)/(yU_u),\quad b_i=E/s.
\end{gathered}\tag{Y.27}
\] In both cases \(b_k=(g-J_h)/(hU_h)\). Thus \(0\le g_i\le g\) and
\(D\ge0\). In (Y.26) use \(u\le H\) and monotonicity of \(J_z,zU_z\). In
(Y.27) we have \(g>J_u\) from \(t>.95\), \(u<.05\) and
\(g\ge J_t/(3\alpha)\). At \(H\) the coefficient \(b_H=(g-J_H)/(HU_H)\)
equals \(b_i\) in (Y.26), and is at least \(b_i\) in (Y.27) since
\(H\le u\). In particular \[
 b_k h\ge b_i H+(H-h)/2                                      \tag{Y.28}
\] since \((J_H-J_h)/U_h\ge(H-h)/2\) and \(U_h\le U_H\). In particular
\(b_k\ge b_i\ge0\).

On the unit sphere necessarily \(h=s-u=H\). Then \(b_k=b_H\) and
\(-D+b_k h+b_i u=0\). In (Y.26) this follows from \(h+u=s\), and in
(Y.27) the sum is \(\sum_{z=t,H,u}(g-J_z)/U_z\) with multiplicities.
Thus \((b_l x_l)_l\) is tangent and \(Tf=c\) by lifted stationarity.
Every point with \(h<H\) lies in the interior, as does \(h=H=t<s-u\).
There \((I-xx^T)\nabla f=0\) gives \(\nabla f=0\) and again \(Tf=c\).
The formulae never divide by \(u\) when \(u=0\).

Here are the numerical bounds used in this section. Put \[
 C_*=\begin{cases}
 tH/4 &t<1/3,\\
 H(t/4-DW)&1/3\le t<.95,\\
 t[H/4+(E-.612d')(1-y)/2]&t\ge.95 .
 \end{cases} \tag{Y.29}
\] Then \[
\begin{gathered}
 g\le.270,\quad B_*\le.025,\quad
 .183-.817g+.320(g-g_i)>.025,\\
 C_*>B_*+H(.304g-.075H),\qquad E\ge.612d'\quad(t\ge.95).
\end{gathered}\tag{Y.30}
\] For \(t<1/3\) we have \(s-u>1-2t>t\) by (Y.17), so \(H=t\), \(D=0\),
\(g=J_t\le.556t\) by \(U_{.5}<1.112\). Also \(B_*\le.061t^2\) by (Y.20)
at \(b=0\). These suffice since \(.183-.817(.556/3)>.025\) and
\(1/4-.061-.304\cdot.556+.075>0\). Section 6 treats the other ranges.

Write \(p=v_j^2\), \(q=v_k^2\), \(r=v_i^2\). The teacher values under
\(T\) are \(J_t-DU_t=g\), \(J_h+b_k hU_h=g\) and \(J_u+b_i uU_u=g_i\).
The total mixed part of \(K_T\) is at least \(C_*pq\). To see this first
put the coefficient \(b_i\) on \textbf{both} smaller coordinates. Group
them into \(w=|\sqrt{hq}\pm\sqrt{ur}|\), with \(a=\sqrt{tp}\). Cauchy
gives \(a^2/t+w^2/s\le1\). The mixed part within the group is
nonnegative by the series. The interaction with \(j\) is the sign
average of \(C-d'P+b_iQ\), since the common derivative scales the whole
group. For \(1/3\le t<.95\), (Y.23) gives at least \((1/4-d'W)a^2w^2\),
with positive coefficient by (Y.30) since \(g\ge H/2\) and \(B_*\ge0\).
For \(t<1/3\) use \(a^2w^2/4\). For \(t\ge.95\), (Y.23) and (Y.30) give
at least \([1/4+(E-.612d')/(2s)]a^2w^2\) since
\((1+\sqrt{.05})/2<.612\). In each case average \(w^2\) to \(hq+ur\) and
retain \(hq\).

Restoring \(b_k\) adds at least \((b_k-b_i)thpq/2\) to the mixed part by
the degree four term and nonnegativity of the derivatives of mixed terms
under coordinate scaling. In fact sign averaging retains precisely even
powers in each component and the term \(thpq/4\) has scaling derivative
\(thpq/2\) in \(k\). The series arguments extend to contact by absolute
convergence of the first derivative series, since
\(\sum 2n\eta_n=\alpha\) by (Q.12) and \(\sum_l |x_lv_l|\le1\). By
(Y.28) this addition is at least \(t(H-h)(1/4+b_i/2)pq\). The
coefficient of \(thpq\) retained above is at most \(1/4+b_i/2\) in every
range. We can therefore replace \(h\) by \(H\), giving \(C_*pq\) (in the
last case \(H/s=1-y\)).

For \(z=h,u\), both at most \(.5\) by (Y.17) and \(h\le H\), (Y.20)
gives \(\mathcal B(z,b)\le .304gz-.091z^2<.025\) since \(bz\le g-z/2\)
and \((.304\cdot.270)^2/(4\cdot.091)<.025\). At \(h\) this is at most
\(H(.304g-.075H)\). Indeed for \(x=h/H\) use
\(.304(g/H)(1-x)+.091x^2\ge.075\) by minimizing \(.152(1-x)+.091x^2\).
Thus (Y.30) absorbs the two \(pq\) terms in (Y.19). Writing
\(a_v=1-p-q-r\), the remaining pure losses cost at most
\(.025a_v(p+q+r)+.050r(p+q)\le.025a_v+.050r(1-r)\) by expanding each
\(p(1-p)\) and its analogues. We have proved the all-source bound \[
 K_T(v)\ge g(p+q)+g_i r-.025a_v-.050r(1-r).                    \tag{Y.31}
\]

By reflection invariance \(TQ(x)=\int K_T(v)d\nu(v)\) with \(Q(x)\) as
in (Y.8). Integrate (Y.31) and subtract from the sum of the teacher
values, using \(Tf=c\). With \(z=(g-g_i)/\beta\ge0\), (Y.14) gives \[
\begin{aligned}
 c&\le g(A-Lc)-(g-g_i)F_i+.025A+.050V_i\\
 &\le(g+.025)A-(g+z)c+(z+.050/.207)m_i .
\end{aligned} \tag{Y.32}
\] Here \(V_i\le m_i/.207\) and \(Lc\ge c\). But \(.183(1+g+z)>g+.025\)
by (Y.30) and \(.183/\beta>.320\), and \(.641(1+g+z)>z+.050/.207\) since
\(z\le.270/\beta\). Since \(\theta>.641\) and \(\theta\beta/2>.183\),
this contradicts \(c>0\) and \(c\ge.183 A+.641m_i\), including when both
terms vanish.

\subsection{Bounds for the coefficients in (Y.30)}

We give interval bounds on closed rectangles. The last two columns bound
\(S_1=.183-.817g+.320(g-g_i)\) and \(S_2=C_*-B_*-H(.304g-.075H)\) from
below. The first four rows use (Y.26) and the last uses (Y.27).

\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1600}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1400}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1400}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1400}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1400}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1400}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1400}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
range of \(t\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
range of \(y\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
boxes
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
upper \(g\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
upper \(B_*\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
lower \(S_1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
lower \(S_2\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(1/3\) to \(.5\) & \(0\) to \(.5\) & 2500 & .265 & .016 & .038 &
.0023 \\*
\(.5\) to \(.75\) & \(0\) to \(.5\) & 3750 & .266 & .016 & .038 &
.0034 \\*
\(.75\) to \(.95\) & \(0\) to \(.5\) & 3000 & .261 & .009 & .043 &
.0038 \\*
\(.95\) to \(1\) & \(0\) to \(.5\) & 750 & .244 & .005 & .054 & .024 \\*
\(.95\) to \(1\) & \(.5\) to \(.62\) & 180 & .153 & 0 & .057 & .0077 \\
\end{longtable}
\endgroup

The integer arithmetic for this table is given in
\texttt{sim/check\_three\_weights.py}. The script prints the grid
indices and the computed extrema of the interval bounds. It verifies the
weaker rounded bounds displayed here. Use mesh \(1/300\) in \(t\),
\(1/100\) in \(y\). Enclose each operation by rounding out to multiples
of \(10^{-15}\), using integer square root with one extra unit above,
and division via a positive reciprocal. For products use the least and
greatest of the four endpoint products, rounding down and up
respectively. Minimum and positive part act monotonically on endpoints.
Use \(s=1-t\), \(u=ys\), \(H=\min(t,s(1-y))\), \(H/s=\min(t/s,1-y)\)
below \(.5\) and \(1-y\) thereafter. This also evaluates the limiting
boxes at \(t=1\). Evaluate \(U_z,J_z,zU_z/2-J_z-z^2/24\) by their
endpoint ranges since all have nonnegative series. At an endpoint
\(z\le.5\) use 50 terms of \(U_z\) with coefficients
\(\binom{2n}n/(4^n(2n+1))\) starting at zero, plus \([0,2]z^{50}\). The
tail bound follows by comparison with the geometric series. Above \(.5\)
use \((\alpha-\sqrt{1-z}U_{1-z})/\sqrt z\). Use
\(J_z=\sqrt{1-z}+zU_z-1\). The enclosure
\(1.570796326794896\le\alpha\le1.570796326794897\) follows from 32 and
33 terms for each arctangent in \(\alpha=2(\arctan(1/2)+\arctan(1/3))\).

In (Y.26) use \((J_t-J_H)_+\) and the expression for \(g\) at \(H\). Use
(Y.21), the definition of \(W\) and (Y.30) directly. On the last two
rows the interval lower bound on \(E-.612d'\) is also nonnegative on
every box. The cuts at \(.5,.75,.95\) in \(t\) and \(.5\) in \(y\) are
mesh lines. Adjacent formulae can be evaluated on their own closed
rectangles, even if only one is required at a common endpoint. The table
covers (Y.17) for \(t\ge1/3\), allowing extra points. It gives (Y.30)
since the last two columns exceed \(.025\) and zero respectively. The
same endpoint arithmetic gives (Y.18), (Y.20) and the scalar estimates
below.

\subsection{\texorpdfstring{When every selected point has
\(h=0\)}{When every selected point has h=0}}

We allow \(jk\) mixing away from the selected points. At unselected
points the bracket in (Y.16) is nonpositive. At selected points \(h=0\)
and \(l(t)\le.215t(1-t)\le.215(1-t-u)+.215u(1-u)\). Since
\(1.94m(u)\ge.401u\sqrt{1-u}\ge.215u(1-u)\), the bracket is everywhere
at most \(.133(1-|x|^2)\) on the support. Consequently \[
 0<2e\le.133A .                                                  \tag{Y.33}
\] Fix a selected point. It satisfies \[
 \mathcal L(t)>.082(1-y)+.401ty \tag{Y.34}
\] by \(\sqrt{1-u}\ge1-u\ge t\). Since \(\mathcal L(t)\le.215t\), we
must have \(.215t>.082\) since \(.401t>.215t\). Thus \(t>.38\),
\(.401t>.082\) and \(\mathcal L(t)>.082\). By (Y.18) we have \(t>.7\)
and \[
\begin{array}{c|ccc}
 t&(.7,.9]&(.9,.97]&(.97,1)\\ \hline
 y\text{ upper bound}&.25&.32&.42
\end{array}                                                     \tag{Y.35}
\] by bounding \(y\) by \((\mathcal L(t)-.082)/(.401t-.082)\), using
(Y.18) and the left endpoint in the denominator in the first two ranges
and \(.215t\) in the numerator in place of \(\mathcal L(t)\) in the last
range, where \((.215t-.082)/(.401t-.082)\) increases. The point is
interior. Also \(u>0\). Otherwise differentiation on the axis gives
\(\frac{d}{dz}f(ze_j)=\arcsin z-\int v_j\arcsin(zv_j)d\nu=\arcsin(z)\varphi_j(z)\)
for \(0<z<1\), with \(\varphi_j\) as in (V.30). This is the identity
(Q.18), whose derivation uses only one coordinate. The factor
\(\varphi_j\) is nondecreasing by the argument preceding (X.25) and
vanishes at \(\sqrt t\) by stationarity. Integration from zero would
give \(c\le0\).

\paragraph{A sign and a stronger two-coordinate test}

Write \(r=\sqrt t\), \(\psi=\arcsin r\). Each bound in (Y.35) gives
\(y\le1-\exp(-\psi^2/3)\) by checking the left endpoint with
\(e^z\ge1+z+z^2/2+z^3/6\). For a source \(\mathbf v\) write \(v=|v_j|\).
For \(0<v<1\) and \(w=|x_i v_i|\), \[
 w^2\le y(1-t)(1-v^2)
 \le\cos^2(v\psi)\left(1-\frac{v^2r^2}{\sin^2(v\psi)}\right). \tag{Y.36}
\] Indeed \(1/z-\cot z\ge z/3\) on \((0,\alpha)\) by differentiating
\(\sin z-z\cos z-z^2\sin z/3\), whose derivative is
\(z(\sin z-z\cos z)/3\ge0\). Thus
\(\log(\sin(v\psi)/(v\sin\psi))\ge(1-v^2)\psi^2/6\). Hence
\(1-v^2r^2/\sin^2(v\psi)\ge1-e^{-(1-v^2)\psi^2/3}\ge(1-v^2)y\) by
concavity of \(1-e^{-z}\). Use also \(\cos^2(v\psi)\ge1-t\). In the
angle calculation leading to (Y.23) with \(a=rv\) we have
\(w^2=(1-X)(1-a^2/X)\) at \(X=\sin^2 A_1\le a\) since
\(A_1+A_2\le\alpha\). The expression increases up to \(X=a\). Hence
\(A_1\le v\psi\), automatically if \(\sin^2(v\psi)>a\). The endpoints
\(v=0,1\) are immediate. Averaging \(v_j\arcsin(x\cdot\mathbf v)\) over
the signs gives \(vA_1\) in this scalar notation. Integrating over
sources and using the interior derivative equation gives
\(\psi=\partial_j Q(x)\le B_j\psi\), so \(F_j\le0\). Here \(Q(x)\) is
the student field in (Y.8).

Now use \(b_j=-1/4\), \(b_i=(1+\sqrt s)/(8s)\), \(b_k=0\) at the same
point. The mixed part \(C-P/4+b_iQ\) is nonnegative by (Y.23). The large
coordinate has zero loss in (Y.19) and teacher coefficient
\(J_t-tU_t/4>0\) since \(J_t\ge t/2\) and \(\alpha<2\). On \(i\),
\(u=sy\le.075\), \(U_u<1.03\), so \[
\begin{gathered}
 J_u+b_i uU_u\le1.03y(s/2+(1+\sqrt s)/8)<.10,\\
 \mathcal B(u,b_i)\le.061s^2y^2+.038(1+\sqrt s)sy^2<.002 .
\end{gathered}\tag{Y.37}
\] Substitute \((s,y)=(.3,.25),(.1,.32),(.03,.42)\) respectively from
(Y.35). Put \(F=F_i\), \(m=m_i\). Integrate (Y.19) against the whole law
and use \(Tf=c\) at this interior point. We use \(F_j\le0\),
\(V_i\le m/.207\) and \(A>0\) from (Y.33), so
\(.10 F_+\ge.183 A+.631m>0\) and \(F=F_+\). Thus \[
 .183 A+.641m\le c\le.10 F_+ +.002V_i
 \le .10 F_+ +.010m,\qquad F\ge1.8A+6m>0.                       \tag{Y.38}
\]

\paragraph{\texorpdfstring{The maximum of coordinate
\(i\)}{The maximum of coordinate i}}

From (Y.33),(Y.38), \(F^2/2\le(.133/1.8)(F-6m)\). Hence \(F<.15\) and
\(m<.007\) by maximizing \(F-(.9/.133)F^2\). At a support point
maximizing \(x_i\) put \(z=1-x_i^2\). By (Y.14), \[
 m\ge.207(1-F)\sqrt z,\qquad z\le.23m. \tag{Y.39}
\] Indeed \(1-v_i^2\ge z\) throughout the support by reflections and
\(.007/(.207\cdot.85)^2<.23\). Both other coordinates may occur at this
new point. Set \(a=x_i|v_i|\), \(w=|x_jv_j\pm x_kv_k|\). Averaging over
the sign of \(i\) increases \(J(a)\) by at most
\((2/3)w^2/\sqrt{1-a^2}\), by integrating \(J''(a\pm rw)\) with weight
\(1-r\) on \([0,1]\) and using \(1-(a\pm rw)^2\ge(1-r)(1-a^2)\). At
\(a=1\) the increase is zero. The other sign average of \(w^2\) is at
most \(z(v_j^2+v_k^2)\). For \(b=v_j^2+v_k^2\le1-v_i^2\),
\(b/\sqrt{1-v_i^2}\le b+v_i^2\) with the zero convention. Thus, using
\(\beta-J_{1-z}\le\alpha z/2\), \(J(a)\le J(v_i)\) and dropping the two
smaller teacher terms, \[
 D_i-c\le z\big(\alpha/2+(2/3)\sum B_l\big)\le3.1z . \tag{Y.40}
\] But \(D_i-c\ge\beta F-c\ge(\beta-.10)F-.010m\) by (Y.38), strictly
larger than \(3.1\cdot.23m\) even if \(m=0\). This last contradiction
proves (Y.12). \(\square\)

\subsection{Incoming blocks with three new lines}

\textbf{Proof of Theorem 2.} For \(d\ge r_*\) use (X.11) for triples
with that old count (Appendix X Theorem 3), with \(b_0\le b_{\rm tr}\).
Henceforth \(d<r_*\). By (V.14) the energy decreases to \(e\ge0\). If
\(e=0\), at every limit the old errors and \(c\) vanish and the second
and fourth moments of each new coordinate are one. Thus
\(v_i^2(1-v_i^2)=0\) almost everywhere. The ball constraint, reflections
and mass identity give precisely \(\sum_i\pi_i+b\delta_0\). Compactness
for a fixed block and the lifted kernel continuity of Appendix Q Lemma 2
give all of (Y.11). Indeed the separate lift axes of (Q.11) work in
every fixed dimension, giving uniform convergence through two spherical
derivatives.

Suppose there is failure. By (R.35),
\(e\ge e_0=\varepsilon_{\rm gap}(3)>0\). The trajectory approaches its
compact set of limits at positive infinity, by bounded mass and weak
compactness. At every such limit (X.13), (X.14) give \[
\begin{gathered}
 f=c,\quad \nabla_s f=0\quad\text{on }\operatorname{supp}\nu,\qquad
 R=3+b+Lc,\quad L=1+d/\beta,\quad m_l=a_l-c/\beta,\\
 \sum D_i=(3+b)c+2e,\qquad c\le\beta^2/2,\qquad
 R B_i\ge(3/(16\alpha))^2 .
\end{gathered} \tag{Y.41}
\]

There exist absolute \(b_1>0\), \(0<\theta'<\theta\) and \(\delta>0\)
such that at all these limits for \(0\le b\le b_1\), \[
 c\le\theta'(m_i+\beta A/2)-3\delta\qquad\text{for every }i .
 \tag{Y.42}
\] First seek a uniform positive lower bound on
\(\theta(m_i+\beta A/2)-c\) as \(b\to0\). Otherwise take a sequence with
upper limit at most zero and fix \(d,i\) on a subsequence. The mass
formula, \(R\ge0\) and the upper bound on \(c\) together bound both
\(c\) and \(R\). Extract convergence of \(c\) and weak convergence of
the new measures. Reflections and the positive lower bounds on \(RB_i\)
persist. The fields and lifted gradients converge uniformly by Appendix
Q Lemma 2. Every neighbourhood of a limiting support point eventually
has positive mass, so the support equations pass to the limit. No upper
bound on the old weights is involved.

In the resulting state \(R=3+Lc\) and \(\sum D_i-3c\ge2e_0\). For
\(c>0\) apply Proposition 3. For \(c<0\) positivity of the difference
follows from \(m_i,A\ge0\). At \(c=0\) equality requires \(A=m_i=0\).
Thus the measure lies on the unit sphere and \(|v_i|\) is zero or one by
(Y.14). Presence and reflections give a pole pair on \(i\) and
\(f(e_i)=0\) gives it mass one. The remaining measure has mass two on
the perpendicular unit circle with both coordinates present. The removed
pair and teacher cancel, and tangential stationarity restricts to
angular stationarity there. Appendix X Lemma 8 with \(R'=2,c=0\) gives
the other two unit pairs. This contradicts the positive energy bound.
Thus there is uniform slack. The uniform bounds on \(m_i,A\) now allow a
slight decrease in \(\theta\), giving (Y.42).

\paragraph{Integrals up to a time with nonpositive axial integral}

Restrict \(b\) further by \(b\sqrt{3\beta}\le e_0/2\) and \(b\le e_0/6\)
for (X.20). Write bars for integrals from zero and use (X.18), (X.21)
with \(z_0<1\) sufficiently close to one. In particular put \[
\begin{gathered}
 C=\bar c,\quad X=-C,\quad P_j=\bar F_j,\qquad
 I_j=\overline{\varphi_j(z_0)},\qquad
 \varphi_j(z)=1-\int v_j^2 U(zv_j)/U(z)d\nu,\\
 p_j=\beta P_j,\qquad N_j=\beta(I_j-P_j),\qquad a=\beta\bar A .
\end{gathered} \tag{Y.43}
\] Here \(p_j\) denotes a rescaled integral, replacing the path notation
of (Y.9). Both \(a\) and \(N_j\) are nondecreasing by (V.30). For the
fixed block choose \(z_0\) large enough also that
\(\theta'|N_j'-m_j|\le\delta\) at all times. This follows from uniform
continuity and bounded mass since \(\beta(\varphi_j(1)-F_j)=m_j\). By
approach to the limit set, (Y.42) holds with \(2\delta\) in place of
\(3\delta\) at sufficiently late times. Hence for all \(v\ge0\), \[
 C(v)\le\theta'(N_j(v)+a(v)/2)-\delta v+O(1).
 \tag{Y.44}
\] Errors hereafter can depend on the block and \(z_0\).

By (X.31) there are arbitrarily large times \(t\) with \(I_i(t)\le0\)
for some \(i\). Fix such a time and index and call the other indices
\(j,k\). Use maxima over \([0,t]\), \[
 Z_l=\max p_l,\qquad Q=\max C,\qquad Z=\max(C-N_i). \tag{Y.45}
\] All include zero. At \(t\) we have \(p_i\le-N_i\) and \(X\ge-O(1)\)
by (X.21) since \(r_i=\max_{[0,t]}\overline{D_i-c}\ge0\). For
\(0\le v\le t\) the interval inequality of (X.21) gives \[
 p_i(v)\le\beta I_i(t)-C(t)+C(v)-N_i(v)+O(1),
 \qquad Z_i\le X(t)+Z+O(1). \tag{Y.46}
\] Put \(\lambda=4\beta\), \(\kappa_0=\beta+d\). Multiplying (X.23) by
\(\beta\) and bounding the maxima through \(v\) by those through \(t\)
gives, for each index \(l\), \[
 \lambda(p_l(v)-C(v))\le\sum_{m\ne l} Z_m+O(\log(2+t)). \tag{Y.47}
\] The bounded initial interval is absorbed in the error in (Y.47).
Apply this at the separate maximizers for \(j,k\) and add. Apply it
again at \(t\) and add, now using (X.19),
\(\sum_l p_l=a-\beta bt+\kappa_0 X+O(1)\). Suppressing the argument
\(t\) we obtain \[
\begin{aligned}
 (\lambda-1)(Z_j+Z_k)&\le2\lambda Q+2Z_i+O(\log(2+t)),\\
 \lambda[a-\beta bt+N_i+(\kappa_0+2)X]
 &\le2Z_i+Z_j+Z_k+O(\log(2+t)).
\end{aligned} \tag{Y.48}
\] Substitute the first upper bound into the second and multiply by
\((\lambda-1)/(2\lambda)\). Since \(\theta=(\lambda-1)/2\) the right
side becomes \(Q+Z_i\) up to the error. By (Y.46), \[
 \theta(a+N_i)+[\theta(\kappa_0+2)-1]X
 \le Q+Z+\theta\beta bt+O(\log(2+t)). \tag{Y.49}
\] By (Y.44) and monotonicity, \(Q\le\theta'(N_i+a/2)+O(1)\) and
\(Z\le\theta'a/2+O(1)\) since \(\theta'<1\). Put
\(\xi=\min(\theta-\theta',\theta(\beta+2)-1)>0\). Since \(X\) is bounded
below at these times and \(d<r_*\), \[
 \xi(a+N_i+X)\le\theta\beta bt+O(\log(2+t)),\qquad
 a+N_i+X\ge\delta t-O(1). \tag{Y.50}
\] The second inequality follows from (Y.44) at \(t\). Choose \(b_0>0\)
satisfying all the preceding restrictions, including \(b_0\le b_1\), and
\(\theta\beta b_0<\xi\delta/2\). This choice uses only absolute
constants fixed before the choice of \(z_0\). The inequalities exclude
the unbounded times supplied by (X.31), proving Theorem 2. \(\square\)

\subsection{Partitions and finite networks}

Return to weights before division by the common new weight \(a\). Use
the ranges of (R.64), (R.65) with \(o\) old and \(m'\) new lines, \[
 o,m'\le k',\quad 1/\kappa\le a\le\kappa,\quad
 a\le a_l\le\kappa,\quad b\in\{0\}\cup[1/\kappa,k'\kappa],\qquad
 u_i^{\rm date}=-a^{-1}\log\lambda_i .
 \tag{Y.51}
\] The offsets are ordered starting at zero. Write \(\Delta_J\) for the
diameter of the offsets of a piece \(J\). Choose \(\rho\) by Appendix R
Lemma 13, assertion 1, for \(k'=2k\). Take \[
 b_*=\min\big(\{b_0,b_{\rm tr}\}\cup\{b_n:3\le n\le k\}\big)
 \tag{Y.52}
\] where \(b_n,b_{\rm tr}\) are as in (X.55). Thus we may decrease
(X.55) and keep \(\rho\) and the \(\eta\) of Appendix X Lemma 10. We
choose the separating gap \(G\) afresh. The constants \(K(n,h)\) and all
the powers in the finite network comparisons are unchanged. There is no
old count restriction in condition 5.

\textbf{Lemma 4.} There exists \(G>\rho\) such that every block in
(Y.51) for \(k'=k\) succeeds if its offsets admit a partition into
consecutive nonempty pieces separated by gaps at least \(G\) with the
following property. For each piece \(J\) of size \(n\), let \(p,l\)
count the new lines before and after it and put \(B=b/a+l\). Require at
least one of the following conditions.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(n\le2\) or \(\Delta_J\le\rho\),
\item
  \(3\le n\le6\) and for some integer \(0\le h\le k\), \[
   B\le h,\qquad o+p\ge K(n,h)(1+a\Delta_J)^2 ,
   \tag{Y.53}
  \]
\item
  \(n\ge3\), some \(n-1\) offsets in \(J\) have diameter at most
  \(\eta\), and \(B\le b_*\),
\item
  \(n=3\) and \(B\le b_*\).
\end{enumerate}

\textbf{Proof.} If no such gap suffices, take unsuccessful blocks with
separating gaps tending to infinity. Fix counts, partition, types,
indicated subsets and integers \(h\) by extraction and take all limits
required by Appendix R Lemma 12. Every class of finite limiting
differences lies inside a single piece. The induced block belongs to
(Y.51) with \(k'=2k\), since the old and new counts together are at most
\(2k\) and the induced reserve adds at most \(k\) new weights to the
original limiting reserve. For a piece remaining whole the induced old
count is \(o+p\), the normalized reserve is \(\lim B\) and the
normalized spread is \(\lim a\Delta_J\), using the first offset in that
piece as origin.

Singletons and pairs succeed by (Q.9). A piece of spread at most
\(\rho\) stays together and succeeds by Appendix R Lemma 13. A piece
using (Y.53) stays together since \(K\ge1\), \(o+p\le2k\) and
\(a\ge1/\kappa\) bound its spread. The closed inequalities pass to the
limit, so (V.11), (V.12) give success. A whole piece of type 3 succeeds
by Appendix X Lemma 10. If it splits, the specified \(n-1\) stay
together with diameter at most \(\eta\le\rho\), so Appendix R Lemma 13
applies to them with the induced reserve, and the other class is a
singleton. A whole piece of type 4 succeeds by Theorem 2, while a split
piece of that type gives only singletons or pairs. Thus every induced
class succeeds, contradicting Appendix R Lemma 12. \(\square\)

\textbf{Proof of Theorem 1.} For \(k=3\) use the whole list as one piece
of condition 5. We prove the assertion for the general partition. Take
any sequence of the stated data as \(D\to\infty\). Extract fixed
ordering, tie pattern, partition, types and specified subsets, limits of
all weights and extended limits of all date differences. Group dates
with finite limiting differences. Each class has a common limiting
weight \(a\) since \[
 |a_i-a_j|=2a_i a_j|t_i-t_j|/\log D .
 \tag{Y.54}
\] Gaps between classes diverge even if successive limiting weights
coincide.

Starting with no old lines, apply (R.41) of Proposition 9 inductively.
Once all earlier classes succeed, translation by the first date \(t_*\)
of the current class gives subsequential incoming blocks with all
earlier lines old and \[
 b=\sum_{j\ \mathrm{in\ later\ classes}}\lim a_j,\qquad
 \lambda_i=\exp\{-a\lim(t_i-t_*)\}.
 \tag{Y.55}
\] Here the sum runs over lines after the class. The limiting full
energy is the block energy plus \(\beta/2\) times the sum of squares of
the later limiting weights. The block satisfies (Y.51) for \(k'=k\).

Intersect the original partition with this class. Nonempty intersections
have intervening gaps at least \(G\) in the limit. Small spreads remain
whole, as do pieces using (Y.5) since \(s_D\le\sqrt k\). A truncated
pair or triple has size at most two. If a larger piece of condition 4 is
cut, its specified subset remains together with spread at most
\(\eta\le\rho\) and the exceptional line gives a singleton. For whole
pieces write \(o,p,l\) as in Lemma 4. The original earlier count is
\(o+p\). For (Y.5) we have \(a\Delta_J=\lim s_D\) and \(b/a+l\le h\)
since later limiting weights are at most \(a\). For conditions 4 and 5,
\[
 b/a+l=\lim\frac{\sum_{j\ {\rm after}\ J}a_j}{a_-}\le b_* .
 \tag{Y.56}
\] The specified diameter in condition 4 passes to the limit. Thus Lemma
4 gives success of the entire class, including when several pieces have
finite gaps between them. This proves the induction without assuming
convergence to a fit at a finite translated time.

We detail the passage to the assertions about time. A cut with the
indicated diverging delays cannot split a class. Between classes
Appendix R Proposition 9 at (R.41) gives (Y.6) by Appendix R Lemma 3.
After the last class compare energy at a diverging delay with its value
at a fixed positive shift from the first date of that class. By
monotonicity and (Y.55), letting the shift tend to infinity gives zero
limiting energy. Mass is bounded by (R.10), so (R.11) at individual
times gives the final projected law by the second and fourth moments and
reflections, also for arbitrarily late observation times. Since
\(t_i\le(\kappa/2)\log D\), the continuum loss at \(t_0\) is \(o(1)\).

For first attainment use the Gaussian labels on the product set of
(R.43). The omitted mass is \(o(1)\) uniformly through the class centre
by the Gaussian tails there and the polynomial mass multiplier bound
from (R.9), (R.10). Through time one the ratios on this set tend
uniformly to zero by (R.45), since the waiting label norm is
\(O_k(\log D)\) and \(e^{-a(t_*-t)}=O_\kappa(D^{-1/2})\) with \(a\) here
the actual largest waiting weight. Hence the cap contains no retained
label then. From time one through the earlier waiting intervals use
(R.47). On the last waiting interval integrate (R.45) on the same
product set, using (R.44) integrated against \(2u\,du\) to bound the
weighted second moment of the waiting labels. Thus for some sufficiently
large fixed \(L_0\) and all \(1\le t\le t_*-L_0\), \[
 M\{u_i^2\ge q\}\le q^{-1}\int u_i^2dM
 \le q^{-1}\big(C e^{-2a(t_*-t)}+o(1)\big)<\theta a_i
 \qquad(1\le t\le t_*-L_0).
 \tag{Y.57}
\] If attainment were absent or delayed by a diverging amount, take a
smaller diverging delay from the class centre, at most half the gap to
the next centre when present. By (Y.6) the required masses then exceed
their levels simultaneously since the cap boundaries have zero limiting
mass. This works also for an exact tie. Weak continuity makes each
closed cap mass upper semicontinuous in time, so first times exist. The
within-class date offsets are bounded on this extraction. Any failure of
uniformity would persist on a sequence and all its subsequences,
choosing unbounded errors for the time estimates. This contradicts the
extraction.

Finally take \(P\) from Appendix R Lemma 15, which uses only (Y.4). It
gives the finite population comparison at \(t_0\) and entry with
probability tending to one into the fixed small loss sublevel of (R.72).
By (R.72) the loss is nonincreasing there and, while positive,
\(-\frac{d}{ds_{\rm phys}}\mathcal L^{1/4}\ge\gamma_*\|\dot\Theta\|/4\)
and \(\frac{d}{ds_{\rm phys}}\mathcal L^{-1/2}\ge\gamma_*^2/2\). This
gives finite remaining length and zero limiting loss as in (R.73).
Continuity and full Gaussian support give an exact fit at the parameter
limit. At fixed sufficiently large \(D\) the continuum is strictly
inside that sublevel at \(t_0\). Appendix R Lemma 15 at that and each
fixed later time passes (R.73) to the continuum as width tends to
infinity, giving its long time conclusion.

For empirical training take the powers in (R.74), (R.79), in particular
\(T>2+3A/2\). Appendix R Lemma 15 and the continuum estimate give loss
at most half the sublevel threshold at \(t_0\) for every perturbed path
of (R.67) reaching that time on the common event. For such perturbations
(R.75) and (R.66) give \(S_Z+|\mathbf b-\mathbf b_0|=O(D)\) up to the
horizon, where \(S_Z=\sum_l|z_l|^2\) and the linear term is omitted for
absolute values. Put \(a_0=D^{-A}/2\). On
\(a_0\le\mathcal L\le\epsilon_*\), with \(\epsilon_*\) from (R.72),
(R.67), (R.72), (R.74) and this size bound give
\(d\mathcal L/ds_{\rm phys}\le-\gamma_*^2a_0^{3/2}/2\). Thus the loss
reaches the lower sublevel within \(O(D^{3A/2})\) additional physical
time and stays there through \(D^T\), including the last unit of time.
The global existence argument for both inclusions in Appendix R
Proposition 17, preceding (R.76), uses only finite data and the two
gradient conventions. The estimates (R.77), (R.78) apply on the same
simultaneous event for both models and all stated prefixes, giving
(R.67) for the empirical paths and the linear interpolations of descent,
with the size bound from (R.75) preventing exit from the comparison
region. The stated floor index is in that last unit of time. This gives
assertion 2 with the indicated dependences and completes the proof.
\(\square\)

\section{Groups of four close weights}\label{app:Z}
Every incoming block of four new lines with arbitrary finite offsets,
any number of old lines and sufficiently small normalized reserve
converges to the prescribed measure. For networks, four consecutive
dates may be treated together under the conditions of Theorem 1. If
three dates stay within bounded distance of one another while the fourth
separates from them, the fourth weight contributes to the reserve of the
triple.

We use results of Appendix Q, Appendix R, Appendix V, Appendix X and
Appendix Y. All terminating decimals in inequalities are exact.

\subsection{Finite networks}

Let \(e_1,\ldots,e_k\) be orthonormal in \(\mathbb R^D\) and let \(X\)
be standard Gaussian there. With \(v_+=\max(v,0)\) use \[
\begin{array}{c|c|c}
 & f_\Theta(X)& f_*(X)\\ \hline
 |x|&\sum_l |z_l|\,|z_l^TX|&\sum_i a_i|e_i^TX|\\
 \mathrm{ReLU}&\mathbf b^TX+\sum_l |z_l|(z_l^TX)_+
 &\mathbf b_*^TX+\sum_i a_i(e_i^TX)_+
\end{array} \tag{Z.1}
\] where \(\mathbf b_*\) is arbitrary. Train all parameters in the
Euclidean metric, summing squared lengths over the rows. Draw
independent \(Y_l\sim N(0,S_0 I_D/(mD))\), \(1\le l\le m\). Start with
the \(m\) rows \(Y_l\) for absolute values and the \(2m\) rows
\(\pm Y_l/\sqrt2\) and
\(\mathbf b_0=\mathbf b_*+\tfrac12\sum_i a_i e_i\) for ReLU. There are
no subsequent constraints. In the uniform continuum integrate over
uniform spherical probability with the corresponding \(L^2\) metric and
initial row \(\sqrt{S_0}\,\omega\) for label \(\omega\).

For independent copies \(X_j\) of \(X\), independent also of the
initialization, put \[
 \mathcal L=\tfrac12\mathbb E(f_\Theta-f_*)^2,\qquad
 \mathcal L_N=\tfrac1{2N}\sum_{j=1}^N(f_\Theta(X_j)-f_*(X_j))^2 . \tag{Z.2}
\] Use negative gradient flow in physical time \(s_{\rm phys}\). For
empirical flow allow any absolutely continuous solution with negative
formal gradient almost everywhere, taking slopes independently at each
kink for each row and observation in \([-1,1]\) for absolute values and
\([0,1]\) for ReLU. The differential at a zero row is zero. Also allow
the smaller inclusion using the closed convex hull of limits of ordinary
gradients at nearby differentiability points. Full batch descent
subtracts the step size times any formal gradient at each step.

Let \(\mu=\sqrt{2/\pi}\) and let \(\ell=1,1/2\) respectively. For
\(\kappa\ge1\) use natural logarithms and set \[
 \alpha=\pi/2,\qquad \beta=\alpha-1,\qquad
 t=\ell^2\mu^2s_{\rm phys},\qquad t_i=\frac{\log D}{2a_i},\qquad
 t_0=(\kappa+1)\log D . \tag{Z.3}
\] In the continuum let \(M\) integrate \(|z|^2\delta_u\) for
\(u=z/|z|\), omitting zero rows. Write \(u_i=e_i^Tu\), denote the
projection to the teacher coordinates by \(M_{\rm proj}\) and let
\(\pi_i\) give equal shares of unit mass to the two poles of line \(i\).

\textbf{Theorem 1.} Fix \(\kappa\ge1\) and \(c_1,c_2>0\) in (Z.4). For
\(k=4\) the conclusions below hold for each fixed list of weights, with
powers independent of the list. There is also the following sufficient
condition on a sequence of varying lists of four. Order the dates
increasingly in each dimension and let \(b_3\) be the bound in Appendix
Y Theorem 2. On every subsequence on which \(t_3-t_1\) stays bounded and
\(t_4-t_3\to\infty\), require \(\limsup a_4/a_3\le b_3\). Then the
conclusions hold along the sequence, with the same powers. In particular
a bounded last gap suffices. Section 9 gives an equivalent block
condition for the unrestricted assertion.

For the uniform partition assertion fix an integer \(k\ge1\). Fix the
constants \(K(n,h)\ge1\) of (V.11) for \(3\le n\le6\) and integers
\(h\ge0\), increasing them if necessary to be nondecreasing in \(h\).
There exists \(b_*=b_*(k)\in(0,1)\) such that for every \(\kappa\ge1\)
there are \(0<\eta\le\rho<\infty\) and \(0<P<\infty\) with the following
property. For every fixed \(0\le C_0<\infty\) there is a finite
\(G>\max(\rho,C_0,\kappa\sqrt{k})\). Fix \(c_1,c_2>0\) and allow
deterministic data varying with \(D\) such that \[
 1/\kappa\le a_i\le\kappa,\qquad c_1/D\le S_0\le c_2D . \tag{Z.4}
\] Order the lines by increasing date \(t_i\). Require a partition of
the whole list into consecutive nonempty pieces with adjacent gaps
between pieces at least \(G\). Each piece must satisfy at least one of
the following conditions.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  It has at most two members.
\item
  Its last date minus its first is at most \(\rho\).
\item
  It has \(n\in\{3,4,5,6\}\) members. With \(a_+,a_-\) its largest and
  smallest weights, \(r\) the number of lines before the piece and \(h\)
  the number after it, require \[
   s_D=a_+(t_{\rm last}-t_{\rm first})
    =\frac{(a_+-a_-)\log D}{2a_-},\qquad
   r\ge K(n,h)(1+s_D)^2 . \tag{Z.5}
  \]
\item
  It has \(n\ge3\) members, some \(n-1\) of its dates have diameter at
  most \(\eta\), and the total weight of all lines after the piece is at
  most \(b_*a_-\), where \(a_-\) is the smallest weight in the piece.
\item
  It has three members and the total weight after it is at most
  \(b_*a_-\), where \(a_-\) is the smallest weight in the piece.
\item
  It has four members. Write \(a_{(j)},t_{(j)}\) in local date order.
  The total weight after the piece is at most \(b_*a_{(4)}\). Require
  either \(t_{(4)}-t_{(3)}\le C_0\) or that the total weight after its
  third member, including the fourth, be at most \(b_*a_{(3)}\).
\end{enumerate}

Counts and sums include the whole list. Conditions 5 and 6 have no
earlier count requirement. The uniformity over data stated below
concerns the partition assertion. In the separate sequence assertion for
four lines the dimension thresholds and the constants in the learning
time estimates may depend on the sequence.

For the partition assertion one may equivalently cut at every adjacent
gap at least \(G\) and test the resulting pieces. Indeed, extra cuts
preserve condition 1. They cannot divide a piece of condition 2 since
\(G>\rho\), or one of condition 3 since (Z.5) gives spread at most
\(\kappa\sqrt{k}\). In condition 4 the close subset stays together and
satisfies condition 2 if separated from the exceptional member. A cut in
condition 5 leaves only singletons or pairs. In condition 6 a surviving
final triple satisfies condition 5. A surviving initial triple requires
a cut at the last gap, so only the second alternative can apply and it
gives condition 5 for that triple. All smaller fragments satisfy
condition 1. Moreover, in the second alternative
\(a_{(4)}\le b_*a_{(3)}\), so the last gap is at least
\((1-b_*)\log D/(2\kappa)\). Thus for sufficiently large \(D\) only the
first alternative of condition 6 is needed after making all these cuts.

A sufficient condition for dropping both alternatives in condition 6 and
allowing all varying lists for \(k=4\) is success of arbitrary
three-line blocks with any old count and normalized reserve up to
\(1+b_*\).

Then as \(D\to\infty\) the following assertions hold.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Population flow.} For every \(m\ge\lceil D^P\rceil\) the loss
  at normalized time \(t_0\) is \(o(1)\) in probability. With
  probability \(1-o(1)\) the parameters converge to an exact fit. In the
  uniform continuum the loss at \(t_0\) is \(o(1)\) and for each
  sufficiently large \(D\) it tends to zero as time tends to infinity.
\item
  \textbf{Finite samples and full batch descent.} Take
  \(m=\lceil D^P\rceil\). For fixed \(A>0\) there are \(T,C_{\rm s}>0\)
  depending only on \(k,\kappa,A\) such that with joint probability
  \(1-o(1)\), simultaneously for both models and every prefix
  \(N\ge\lceil D^{C_{\rm s}}\rceil\), all empirical flows have
  \textbf{population loss} at most \(D^{-A}\) at physical time \(D^T\).
  Both inclusions admit global solutions. Every full batch descent with
  step \(D^{-C_{\rm s}}\) has this accuracy at index
  \(\lfloor D^{C_{\rm s}+T}\rfloor\).
\item
  \textbf{Learning times.} In the uniform continuum, for fixed
  \(1/2<q<1\) and \(0<\theta<1\), the first normalized time with
  \(M\{u_i^2\ge q\}\ge\theta a_i\) is \(t_i+O(1)\). The same estimate
  holds for first simultaneous attainment within an exact tie. For a cut
  after a distinct date let \(I\) contain all lines through it. At times
  with diverging delay after that date and diverging time remaining to
  the next distinct date, requiring only the delay for the final cut, \[
   M_{\rm proj}=\sum_{i\in I}a_i\pi_i+\sum_{j\notin I}a_j\delta_0+o(1),
   \qquad \frac{\mathcal L}{\ell^2\mu^2}=\frac\beta2\sum_{j\notin I}a_j^2+o(1). \tag{Z.6}
  \] The measure error is weak.
\end{enumerate}

For the partition assertion the asymptotics are uniform over the
indicated deterministic data and population widths at fixed \(C_0\).
Events may depend on the data. Dimension thresholds may depend on
\(c_1,c_2\) and time offsets also on \(q,\theta\). The empirical
assertions concern the specified finite times.

\subsection{Incoming blocks}

We use (X.7) to (X.11) in units with common new weight one. For common
weight \(a>0\), divide weights, masses and potentials by \(a\), energy
by \(a^2\) and multiply translated time by \(a\). The incoming factors
are unchanged.

Let \(d\ge0\) denote the number of old lines with weights \(a_l\ge1\).
There are \(n\) new lines and a reserve \(b\ge0\). All lines are
mutually orthogonal. Write \(\pi_l^{\rm o}\) for the old pole pairs and
identify the new closed unit ball with the hemisphere \(u=(x,y)\),
\(y=\sqrt{1-|x|^2}\). The origin denotes zero projection. With \(\nu\) a
positive measure on this ball invariant under each coordinate
reflection, put \[
\begin{aligned}
 N&=n+b,\qquad M_*=\sum_l a_l\pi_l^{\rm o}+\sum_i\pi_i+b\delta_0,
 &M&=\sum_l m_l\pi_l^{\rm o}+\nu,\\
 R&=\nu(1),\qquad \delta_l=m_l-a_l,
 &c&=R-N+\sum_l\delta_l .
\end{aligned} \tag{Z.7}
\] Use projected dot products in the orthogonal sum, even for self
interaction. Set \[
\begin{aligned}
 J(z)&=\sqrt{1-z^2}+z\arcsin z-1,\qquad U(z)=\arcsin(z)/z,\quad U(0)=1,\\
 E&=\tfrac12\iint(1+J(X\cdot V))\,d(M-M_*)(X)\,d(M-M_*)(V),\\
 Q(x)&=\int J(x\cdot v)d\nu(v),\qquad f(x)=\sum_iJ(x_i)-Q(x),\\
 h(x)&=c-f(x),\qquad h_l^{\rm o}=c+\beta\delta_l,\\
 B_i&=\int v_i^2d\nu,\qquad F_i=1-B_i,\qquad
 D_i=f(e_i),\qquad H_i=\alpha-\int v_i\arcsin v_i\,d\nu .
\end{aligned} \tag{Z.8}
\] Here \(h\) and \(h_l^{\rm o}\) are the potential on the new ball and
the old poles. Use the spherical gradient \(\nabla_s\) on the lift,
extending evenly across \(y=0\). Derivatives in \(x\) use the continuous
first derivatives up to the boundary.

Take independent standard normal labels \(g_i\) with joint law
\(\mathbb P\). An incoming block is an entire solution with bounded
total mass, positive differentiable \(m_l\) and measurable labelled
paths \(u(t,g),w(t,g)\) with
\(\nu_t=x(t,\cdot)_\#(w(t,\cdot)d\mathbb P)\). On a common set of full
probability the paths are differentiable with \(y,w>0\) at every finite
time. With \(p=x/y\) the equations are \[
\begin{gathered}
 \dot u=\nabla_s f,\qquad \dot x=(I-xx^T)\nabla f,\\
 \dot y=-y\,x\cdot\nabla f,\qquad
 (\log w)'=4(f(x)-c),\\
 (\log m_l)'=-4h_l^{\rm o}.
\end{gathered}\tag{Z.9}
\] Dots and primes refer to normalized time. For \(\tau_i\ge0\) with
\(\min_i\tau_i=0\) put \(\lambda_i=e^{-\tau_i}\). Require for some
\(\gamma>0\) at \(-\infty\) and on the same set of labels \[
\begin{gathered}
 m_l\to a_l,\qquad \nu\rightharpoonup N\delta_0,\qquad
 |c|+\max_i B_i=O(e^{\gamma t}),\qquad e^{-t}p_i(t,g)\to\lambda_i g_i,\\
 w(t,g)=N\exp\left(4\int_{-\infty}^t[f(v,x(v,g))-c(v)]\,dv\right).
\end{gathered} \tag{Z.10}
\] The weight identity holds at every time. Weak convergence uses
continuous tests.

Call a block successful if, as \(t\to+\infty\), \[
\begin{gathered}
 E(t)\to0,\qquad m_l(t)\to a_l,\qquad
 \nu(t)\rightharpoonup\sum_i\pi_i+b\delta_0,\qquad M(t)\rightharpoonup M_*,\\
 \|h(t)\|_{C^2}+\|f(t)\|_{C^2}\to0,\qquad
 h_l^{\rm o}(t)\to0,\qquad c(t)-D_i(t)\to0,\qquad D_i(t)\to0 .
\end{gathered} \tag{Z.11}
\] The norms use the spherical lift.

\textbf{Theorem 2.} There is an absolute \(b_0>0\) such that for
\(n=4\), every \(d\ge0\), arbitrary old weights at least one, arbitrary
finite offsets and \(0\le b\le b_0\), every incoming block satisfies
(Z.11).

This gives no general conclusion for large later weight or for blocks
with five or more different offsets. In a partition a separated class of
three preceding a fourth may have large later weight even when there is
no weight after the four.

In Sections 3 to 8 use \(L=1+d/\beta\), \(\kappa_0=\beta+d\),
\(D=4+\kappa_0\) and \(\lambda=4\beta\). Write \(J_t=J(\sqrt t)\) and
\(U_t=U(\sqrt t)\). Define \[
\begin{aligned}
 A&=\int(1-|v|^2)d\nu, &V_j&=\int v_j^2(1-v_j^2)d\nu,\\
 l(t)&=\beta t-J_t,&m(t)&=\beta t(1-U_t/\alpha),\\
 l_j&=\int l(v_j^2)d\nu=D_j-\beta F_j,&
 m_j&=\int m(v_j^2)d\nu=\beta(H_j/\alpha-F_j).
\end{aligned} \tag{Z.12}
\] The new indices on \(m_j\) are distinct from old mass indices. We use
(Y.14), in particular \[
 0\le l(t)\le\min(.071t,.342m(t)),\qquad m(t)\ge.207t\sqrt{1-t}. \tag{Z.13}
\]

\textbf{Proposition 3.} Let \(\nu\) be a finite positive measure on the
closed unit four-ball invariant under coordinate reflections. Assume
\(B_j>0\) for every \(j\), \(R=4+Lc\) and \(f=c\), \(\nabla_s f=0\) on
its support. Then for each \(i\) \[
 \beta F_i+.70m_i\ge c,\qquad c_+\le p A+.59m_i,\qquad
 \begin{array}{c|rrrr}
 d&0&1&2,3&\ge4\\\hline
 p&.160&.145&.130&.1135\\
 P&.281&.255&.228&.199\\
 z&.560&.348&.187&0\\
 w&.281&.255&.228&.199
 \end{array} \tag{Z.14}
\] Here \(p\le\beta P\). The last two rows are used in the proof.

\textbf{Proposition 4.} In three coordinates let a finite positive
measure on the unit sphere invariant under each coordinate reflection
have all three \(B_j>0\), mass at least three, and \(f=c\ge0\),
\(\nabla_{S^2}f=0\) on its support. Then \(c=0\) and the measure is the
sum of the three unit pole pairs.

\subsection{Comparison at a maximum}

We prove the first inequality of (Z.14). Choose \(t>0\) maximal among
support squares on axis \(i\). We have \[
 B_i\le \max(4.57t,U_t). \tag{Z.15}
\] For \(c\le0\) use \(R\le4\). Otherwise, if any interior support point
has nonzero \(i\) component, stationarity there and the pure terms in
the proof of (Q.16), valid in four coordinates by Appendix V §3, give
\(B_i\le\int v_i^2 U(x_i v_i)\,d\nu\le U(x_i)\le U_t\). In the remaining
case only the spherical part contributes. Its mass is at most
\(\sum B_j\le8\beta\) by \(0<Rc\le\beta\sum B_j-\sum B_j^2/2\) as in
(V.17).

Use (V.21) to (V.27), with \(k=\alpha/\beta\), \(l=k/2-1\). By
reflection take the maximizing component positive. At this maximizing
point \(x_{\rm test}\) we have
\(x_{\rm test}\cdot\nabla f=\partial_i f/\sqrt t\) by stationarity, with
both sides zero in the interior. In the lower bound for each source
contribution in (V.25) stop at \((1-t)(v/r)\arcsin(rv)+kJ(rv)\), with
\(r=\sqrt t\), \(v\) the absolute source component and \(x=v^2\). The
teacher bound (V.27) is unchanged. For (Z.14) we need the integrated
source to dominate \(\int x(.70 U_x+.30\alpha)\) up to the teacher gap
\[
 g=\alpha-(1-t)U_t-kJ_t-l(1-t)\ge0 . \tag{Z.16}
\] Indeed \(k(\beta F_i+.70m_i)=\alpha-\int x(.30\alpha+.70U_x)\). After
division by \(x>0\) the available difference is the following function,
extended to \(x=0\) by \(J_z/z\to1/2\) as \(z\downarrow0\). \[
 b(x)=(1-t)U_{tx}+kt J_{tx}/(tx)-.70U_x-.30\alpha . \tag{Z.17}
\] Its minimum on \([0,t]\) is at an endpoint. For powers \(x^n\),
\(n\ge1\), the coefficient divided by the positive coefficient of
\(U_x\) is \(t^n(1-t+kt/(2n+2))-.70\), decreasing. Thus the derivative
can only change from positive to negative (divide by the power at the
sign change), with endpoints by continuity.

For \(t\le.99\), the function \texttt{maximum\_test} in the script
bisects the interval and checks whether
\(g-\max(4.57t,U_t)\max(0,-b(0),-b(t))\ge0\), using \(J_z/z\ge1/2\) in
boxes meeting zero. Indeed the required inequality is
\(g+\int x b(x)\,d\nu\ge0\), with zero product interpreted by
continuity. Apply (Z.15). For \(.99\le t\le1\), \(b(0)=lt-.30\beta>0\).
Use \(J_{t^2}\ge\beta-\alpha(1-t^2)/2\) and
\(\alpha-U_t\ge .9\sqrt{1-t}\) (write the complementary angle and use
\(\alpha(1-\sqrt t)\le.08\sqrt{1-t}\)). Then
\(b(t)\ge .63\sqrt{1-t}-k\alpha(1-t)\ge0\). This proves the first
assertion of (Z.14).

\subsection{Stationary inequalities}

\textbf{Proof of the second assertion of Proposition 3.} Fix \(i\). In
the rest of the static argument \(p_j=v_j^2\), \(a=1-|v|^2\),
\(M_{jk}=\int p_jp_k\), \(N=m_i/.207\), \(O=A+N\),
\(T=\sum_{j\ne i}F_j=A-Lc-F_i\). A subscript \(g\) or \(b\) restricts an
integral to good or bad sources respectively. In particular \(N\) always
integrates the density \(m(p_i)/.207\). Suppose \[
 c>pA+nN,\qquad n=.59(.207)=.12213 \tag{Z.18}
\] with \(p\) from the table. By the first assertion of (Z.14), \[
 T<z A-.081N,\qquad
 (z,w)=(.560,.281),(.348,.255),(.187,.228), (0,.199) \tag{Z.19}
\] in order of increasing count, with the third pair for both two and
three old lines and the last for all larger counts. Here
\(z\ge1-p(L+1/\beta)\) and \(w\ge p/\beta\).

At a support point write \(u=x_i^2\) and sort the three outside squares
\(t\ge h\ge k\), ties by index. Put \(s=1-t\), \(v_0=1-t-h-k\),
\(r=k/h\) if \(h>0\).

\begin{itemize}
\tightlist
\item
  On the original good set \(t<1, v_0\le s/3\) draw the edge of \(t,h\).
\item
  Outside that set, if \(u\le s/3\) and \(k>0, t\ge.20\), the local test
  in Section 5 gives an immediate contradiction.
\item
  Outside the original set, if \(u\le s/3\), \(k=0<h\), \(t\ge.28\),
  draw the edge of \(t,h\) as well. These are the added good points.
\end{itemize}

Call all remaining points bad, including all poles. The first rule has
\(h\ge s/3>0\) and the third requires \(h>0\), so no edge joins a
missing coordinate. All classes are Borel with the fixed tie rule. The
edges are drawn from the support, including points of zero individual
mass. Each edge has positive integrated product by continuity. On good
sources either secondary product is at most \(rth\). On bad sources any
two outside products together cost at most \[
 .20 A_b+2N_b, \tag{Z.20}
\] and all three cost at most 1.5 times this. Indeed with \(w'=h+k\) the
sum of any two is at most \(tw'\). When \(u\ge s/3\), \(w'\le2u\) and
\(tu\le u(1-u)\). Otherwise either \(w'=0\), or
\(t<.20,w'\le2t,v_0>.40\), or \(t<.28,k=0,w'\le t,v_0>.44\). Hence
\(tw'\le.20v_0\) in these cases. To charge the \(u\) part here one can
use \(u\le1/3\) and \(.20u\le2u\sqrt{1-u}\). We use
\(m(u)/.207\ge u\sqrt{1-u}\) throughout.

Two more bad-source bounds will be useful.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For a vertex \(o\) never leading at a bad point with \(.39\le t<1\),
  its bad square mass \textbf{excluding poles} is at most
  \(.65 A_b+2.32 N_b\). When \(u\ge s/3\), a nonleader has
  \(p_o\le\min(2u,(1-u)/2)\), bounded by \(2.32u\sqrt{1-u}\) by
  splitting at \(.20\). A leader has \(t<.39\) and \(s/3\le u\le s\).
  For \(t>0\) the two endpoint ratios for \(t/(u\sqrt{1-u})\) are
  \(3t/(s\sqrt{1-s/3})\) and \(\sqrt t/s\). Both increase to less than
  \(2.32\) at \(.39\), and the denominator is concave. Zero \(t\) is
  immediate. In the other cases just listed \(p_o\le.65v_0\), including
  \(w'=0\) since a leading nonpole then has \(t<.39\). Use \(u\le1/3\).
\item
  On bad points the outside defects sum to at most \(1.20 A_b+5N_b\).
  Their density is \((t+w')v_0+2tw'+2hk\). For \(u\ge s/3\) the first
  term is at most \(a+u(1-u)\), the others at most
  \(2(t+w')w'\le4u(1-u)\). For \(w'=0\) the first bound suffices. For
  \(t<.20\) the density is at most \(.6v_0+.24\le1.2v_0\), and for
  \(k=0,t<.28\) at most \(.56v_0+2(.28)^2\le1.2v_0\). Again use
  \(u\le1/3\).
\end{enumerate}

\paragraph{A stronger energy budget}

Let \(E\) be the \(J\) energy of the signed difference from the four
unit pole pairs, without the factor \(1/2\). Integrating the support
values and evaluating at the poles gives \[
 Dc+Lc^2+E=\beta A+\sum l_j. \tag{Z.21}
\] The series \(J_t=\sum_{m\ge1}\eta_m t^m\) has
\(\eta_m=\binom{2m-2}{m-1}/(4^{m-1}(2m-1)2m)\) by integration of
arcsine. Thus \(E\) is a sum of squares of even moment differences with
these coefficients. Keep degree two, every pure higher power and the
mixed degree four terms. For \(j\ne i\) put \(b_m=\int p_j^m\). At
\(m\ge2\) the contribution to \(l_j\) less the corresponding pure
energy, in units of \(\eta_m\), is \[
 1-F_j-b_m-(1-b_m)^2=b_m-b_m^2-F_j\le1/4-F_j . \tag{Z.22}
\] Writing \(e=\beta-1/2\), using \(l_i\le.342(.207)N\) and
\(eF_i-F_i^2/2\le e^2/2\) gives \[
 (4+L/2)c-A/2-.342(.207)N+Lc^2+
 \tfrac12\sum_{j\ne i}F_j^2+\tfrac14\sum_{j<k}M_{jk}^2
 \le 3e/4+e^2/2 . \tag{Z.23}
\] Since \(6\eta_2=1/4\), substitution of our prices gives \[
 .22 A+.47 N+\tfrac12\sum_{j\ne i} F_j^2+\tfrac14\sum_{j<k}M_{jk}^2<.056 . \tag{Z.24}
\] Here \(e\) in the preceding calculation denotes only the series tail.

\paragraph{Centred tests}

Write \(Q(W)=\sum_{j\ne i}W_j(F_j-T/3)\) and \(K=\sum_{j\ne i} W_j/3\).
For a test with value multiplier \(d'\) and teacher outputs \((W,I)\),
where \(I\) is on \(i\), let the sign-averaged tested kernel less
\(\sum W_j p_j+I p_i\) integrate to at least \(C\). Then \[
 Q(W)\ge d'c+K(Lc-A)+(K-I)F_i+C. \tag{Z.25}
\] Indeed the tested support equation gives
\(\sum_{j\ne i}W_jF_j+IF_i\ge d'c+C\), and we subtract \(KT\). We will
use \(K\ge I\ge0\), sometimes only after adding rows. Substituting the
first assertion of (Z.14) and the violation, the two budgets before
\(C\) are at least \[
 pd'-zK-wI,\qquad .122d'+.081K . \tag{Z.26}
\] Indeed \(nL+(n-.70(.207))/\beta>.081\) and the remaining \(I\)
coefficient for \(N\) is positive. There is strict surplus at least
\(d'(c-pA-nN)\), also for combinations. When \(I>K\) on an auxiliary
row, (Z.26) means its contribution \textbf{after combining}. We use the
same \(p,z,w\) throughout each combination. For \(d\ge4\) both the
coefficient of \(c\) in (Z.23) and the coefficient \(K L\) in (Z.25)
increase with \(L\). Thus the last choice of prices needs only the
checks at \(d=4\).

Here are the local estimates proved in Sections 5 and 6. On an edge
\(jl\) with omitted vertex \(o\), abbreviate \(M=M_{jl}\), \(P=M_{jo}\),
\(R=M_{lo}\) and \(A_l=\int a p_l\). The letters \(P,R\) here refer to
products only.

\begin{itemize}
\tightlist
\item
  Equal weights give \[
   Q(1,1,0)>.160A+.295N+a_0M-b_0(P+R),\qquad
   b_0=\max(.001,.0594-.205r), \tag{Z.27}
  \] \[
   a_0=\max(.095,.119+.048r-.100v_0/(h+k),2r(.150+b_0)). \tag{Z.28}
  \]
\item
  Half weight on \(j\) gives \[
\begin{gathered}
 Q(1/2,1,0)>.130A-.065 A_l+.295N+
   [.021+r(.095+b_1)]M-.021P-b_1 R,\\
 b_1=\max(.004,.095-.160r).
\end{gathered}\tag{Z.29}
\]
\end{itemize}

On added points \(r=0\) and \(v_0/(h+k)>1/2\), so only \(.095\) is
required for \(a_0\). The scaled excess \(K-I\) is at least \(1/6\) in
(Z.27) and at least zero in (Z.29). The ordered check enforces this
excess also on added points. The strict surplus is uniform at fixed
violation, since the divisor of the test with unit value multiplier is
bounded above. Hence one can take suprema of ratios or of \(a_0\) as
indicated below.

\paragraph{Combining the tests}

\textbf{Triangle.} Use (Z.27) on each edge along a sequence approaching
the supremum of \(a_0\), bounding both other costs by \(.0594\). Sum to
zero on the left. Each net product coefficient is at least \(-.024\). On
a good source the combined products are bounded below by
\((.048r-.100v_0/(h+k)-.048r)th\ge-.100t v_0\), costing at most
\(.100O_g\). On bad sources (Z.20) gives at most \(.072O_b\). Indeed the
available \(.480A+.885N\) dominates these losses, and the strict surplus
persists even at \(A=N=0\).

\textbf{Two edges.} Use (Z.29) with the common vertex half-weighted on
both, at the two suprema \(r_1,r_2\), writing \(M_1,M_2\) for the
respective main products. The centred rows cancel. After cancelling the
\(.021\) charges, the remaining credits pay the coefficient
\(b_1(r_1)+b_1(r_2)\) on the missing product on all good points, since
there it integrates to at most \(r_1M_1+r_2M_2\). The bad cost is at
most \(.038A_b+.380N_b\). The two leaf charges add to at most
\(.065 A\). This contradicts the combined lower bound, which has
\(.260A+.590N\) available before the leaf charges.

\textbf{One edge.} Take the supremum \(r\) on the only edge. If a bad
point has \(o\) leading with \(.39\le t<1\), let \(j,l\) be the other
outside axes in descending order there. An auxiliary test supplies the
following contribution to a sum of rows, for some
\(\rho\in\{0,.25,.5\}\) and \(x=2\rho\), \[
 Q(\rho,0,1)>
 (-.055+.110x)A+.065xA_l+(.015+.071x)N-C_\rho , \tag{Z.30}
\] where the inequality sign applies only after addition of the rows
specified below, as in (Z.26). Here \(C_\rho\) interpolates with
fraction \(x\) from \(.095(P+R)+.010 M\) to \(-.021P+.095R+.021M\). Its
possible deficit \(I-K\) is at most \((1-x)/6\) in these units. Add
\((1-x)\) times (Z.27) and \(x\) times (Z.29). For the equal row take a
sequence with ratio tending to \(r\), replacing \(a_0\) by its lower
bound \(\max(.095,2r(.150+b_0))\) evaluated at each actual ratio before
passage to the limit. The centred expressions cancel and \(K-I\ge0\) in
total. At \(x=0\) the good costs are covered by
\(a_0\ge.010+2r(.095+b_0)\), using \(.095\) for \(r\le.1\) and the last
branch above that. At \(x=1\) the good costs cancel using \(R_g\le rM\).
Bad costs are at most \(.1544(.20A_b+2N_b)\) and \(.190(.20A_b+2N_b)\)
respectively. Available budgets at the endpoints are \(.105A+.310N\) and
\(.185A+.381N\), including cancellation on the leaf. This proves the
contradiction by interpolation.

If that auxiliary point is absent, put \(Z_o=-F_o\), \(M'=(P+R)_g\). Use
(Z.27) and \(Q(1,1,0)=T/3-F_o\). Use again the continuous lower bound
for \(a_0\) at the supremum. After covering the good charges with
\(.150M'\) left, (Z.20) gives \[
 Z_o>-.039A+.203N+.150M'. \tag{Z.31}
\] Indeed \(.160-.560/3-.20(.0594)>-.039\) and
\(.295+.081/3-2(.0594)>.203\). If the \(o\) pole occurs then
\(Z_o+c/\beta=l_o/\beta\). On good points \(p_o\le1/3\), and
\(l(p_o)/\beta\le.150p_o(1-p_o)\) since
\(l(x)/(x(1-x))=\sum_{m\ge2}\eta_m(1+\cdots+x^{m-2})\) increases and the
checker verifies the endpoint \(1/3\). This costs \(.150(M'+O_g)\). On
bad nonpoles use \(l(p_o)/\beta\le.125p_o\) and bad bound 1. This
contradicts the displayed lower bound since \(p/\beta>.198\) and
\(n/\beta>.213\). Indeed after subtracting \(.150M'\) from both sides
the upper bound on \(l_o/\beta-.150M'\) is at most \(.150A+.290N\),
whereas the lower bound is greater than \(.159A+.416N\).

Without the pole, \[
 M'\ge(1+Z_o-.65A-2.32N)/2. \tag{Z.32}
\] The total omitted square mass is \(B_o=1+Z_o\). Bad bound 1 accounts
for at most \(.65A+2.32N\) of it, since the pole is absent. Among good
points only the original ones contribute, since \(k=0\) on added points.
On the original ones \(t+h\ge1/2\) since \(t\ge1/4\) and
\(h\ge(1-t)/3\). Multiplying the remaining square mass by this lower
bound gives (Z.32). Thus \(Z_o>.081-.096 A\) by substitution. Since
\(2M\ge M'\), the three outside product squares in (Z.24) cost at least
\(3(M')^2/16\). The bounds on \(A,N\) from (Z.24) make both substituted
lower bounds positive. But \[
 .22A+.47N+(.081-.096A)^2/2+3(1.081-.746 A-2.32 N)^2/64>.056 \tag{Z.33}
\] by the tangent plane at zero, whose constant exceeds \(.056\) and
whose two slopes are positive. This contradicts (Z.24).

\textbf{No edges.} Put \(S_j=F_j+.090 V_j\) outside \(i\), and let
\(\bar S\) be their mean. By bad bound 2, \[
 3\bar S<(z+.108)A+.369N. \tag{Z.34}
\] For each vertex leading at some point with \(.39\le t<1\), Section 6
supplies another outside vertex \(l\) and \(0\le\rho\le.5\) with \[
 (S_j-\bar S)+\rho(S_l-\bar S)>0. \tag{Z.35}
\] For any other vertex without its pole, \(S_j\ge1-.65A-2.32N>\bar S\)
by (Z.24). With its pole, \[
 S_j=c/\beta-\int[l(p_j)/\beta-.090p_j(1-p_j)] . \tag{Z.36}
\] The bracket vanishes at poles and is at most \(.038p_j\) by
\(J_x\ge x/2+x^2/24+x^3/80\) and \(\beta<.5708\) (maximize the resulting
quadratic after dividing by \(p_j\)). Thus \(S_j>\bar S\) using bad
bound 1, since \(p/\beta-.038(.65)>(z+.108)/3\) in each count and
\(.213-.038(2.32)>.369/3\). This gives (Z.35) with \(\rho=0\). The
largest centred value is at most twice the absolute value of the
smallest, contradicting (Z.35) on a smallest vertex.

\subsection{Tests on edges}

All decimals in the inequalities are rational. Apply a constant
coefficient combination of value and coordinate dilations at a support
point, holding the chosen coefficients fixed. The derivative part is
tangent on the sphere and unrestricted in the interior. For a value
multiplier one write it as \(1+\sum b_j x_j\partial_j\). The output on a
teacher square \(x\) is \(J_x+b xU_x\). Subtract the teacher outputs
times the corresponding source squares from the sign-averaged tested
kernel to get the remainder used in (Z.25). Absolute convergence through
first derivatives holds since \(\sum 2m\eta_m=\alpha\) and
\(\sum |x_jv_j|\le1\).

\paragraph{Original good points}

Use integer weights \((1,1)\) for equal or \((1,2)\) for half, weight
one at the common end in the half test. Reorder the first two squares
locally as \(t,h\) with weights \(w_t,w_h\) to make the numerator below
nonnegative, retaining \(t\ge h\) for equal. Recompute \(s=1-t\),
\(H_1=h/s\), \(Y=k/s\), \(y=v_0/s\). Then \(y\le1/3\), \(t\ge1/4\). In
the switched order use \(J_t\ge(J_h+J_k)/2\ge J_{(h+k)/2}\) and
\(h+k\ge2s/3\). Set \[
 B=\frac{w_h J_t-w_t J_h+(w_t-w_h)J_k}
 {w_h U_t+w_t H_1U_h+(w_h-w_t)YU_k},\qquad d_0=B/t. \tag{Z.37}
\] The denominator is positive by \(H_1U_h\ge YU_k\). Take \(b_t=-d_0\)
and \(B/s\) elsewhere. Write \(G=J_k+BYU_k\), \(I=J_u+B(u/s)U_u\). The
two main outputs are \(J_t-BU_t\) and \(J_h+BH_1U_h\). Their excesses
over \(G\) are nonnegative in the specified ratio. Write \(Z\) for the
larger excess. Convexity of the transverse output and \(u\le(h+k)/2\)
give \(I\le G+Z/2\). Thus \(K=G+2Z/3\) or \(G+Z/2\). Centring removes
\(G\) and leaves exactly \(Z\) times the indicated centred row.

A pure term on test square \(x\) costs at most \[
 P(1-P)\sum_{m\ge2}(m-1)\eta_m x^m(1+2mb)_+ \tag{Z.38}
\] on source square \(P\), by a geometric sum. Call the coefficient on
\(t\) bounded this way \(B_t\), taking exact factors through \(m=4\) and
\((1-10d_0)_+\) thereafter. The unfactored sum is \(tU_t/2-J_t\). For
transverse \(x=sR'\) the coefficient is \[
 B_x=xU_x/2-J_x+(BR'/2)((1-x)^{-1/2}-U_x). \tag{Z.39}
\] For \(x\le.05\) use \(s(R')^2(.061s+.190B)\) by the increasing series
after dividing the two terms by \(x^2\) and \(BR'x\). Use
\(u\le sy\le h\) for the distinguished bound.

Group all transverse signed products into one sum of absolute value
\(w\), let \(a_1=\sqrt{tP}\), and write \[
 C=\tfrac12[J(a_1+w)+J(a_1-w)]-J(a_1)-J(w),\quad
 P_1=a_1 C_{a_1},\quad Q_1=w C_w . \tag{Z.40}
\] We use \(C-d_0P_1+(B/s)Q_1\ge v a_1^2w^2/s\) with \(v>0\). Here are
the bounds used by the integer checker.

Write \(A_1\pm A_2=\arcsin(a_1\pm w)\), \(m=\cos A_1\),
\(n_1=\cos A_2\), \(X=1-m^2,Y'=1-n_1^2\). Then \(a_1^2=X(1-Y')\),
\(w^2=Y'(1-X)\), \(X\le t,Y'\le s\). Indeed \(a_1^2/t+w^2/s\le1\) by
Cauchy. The distances on the sphere from a unit vector beginning with
\((a_1/\sqrt t,w/\sqrt s)\) to \((\pm\sqrt t,\sqrt s,0)\) differ by
\(2A_1\), at most \(2\arcsin\sqrt t\). Interchange the axes for \(A_2\).

For positive products divide by \(a_1^2 w^2\). The ratio for
\(P_1=a_1(A_1-\arcsin a_1)\) is the average of \((1-Xr^2)^{-1/2}\) over
\([n_1,1]\) divided by \(n_1(1+n_1)m^2\), by integration. Interchange
the angles for \(Q_1\). With \(b(x)=1/(2\sqrt{1-x}(1+\sqrt{1-x}))\), the
three ratios for \(C,P_1,Q_1\) are respectively bounded below, above,
below by \[
 c_*=b(a_1^2)+b(w^2)-1/4,\quad
 p_*=\frac{1/m+1/\sqrt{1-a_1^2}}{2n_1(1+n_1)m^2},\quad
 q_*=\frac1{\sqrt{1-Y'((1+m)/2)^2}\ m(1+m)n_1^2}. \tag{Z.41}
\] For the first keep all mixed terms quadratic in either argument,
counting the overlap once, using \(J''\). For the others use the
trapezoid and midpoint bounds for convex functions. For \(t\le.9\),
\texttt{mixed} checks \[
 ts(c_*-1/4)+B[t(q_*-1/2)-s(p_*-1/2)]\ge-.002 . \tag{Z.42}
\] At \(B=0\) the inequality follows from \(c_*\ge1/4\). For the other
endpoint use the full interval enclosure of \((J_t-s/6)_+/(U_t+1/3)\) on
each hundredth of \(t\) from \(.25\) to \(.90\), and interpolate
linearly. This bounds \(B\) since after division by \(w_h\) the
subtracted terms are at least \((J_h+J_k)/2\) and the added denominator
at least \((H_1U_h+YU_k)/2\). Bisect the longer side in the enclosing
\(X,Y'\) rectangle. This yields \(v=s/4+B(t-s)/(2t)-.002/t\).

On \([.4,.9]\) take the better of this and \[
 s/4+\min\{-sd_0\Phi(t/(2s)),
 (3/16)st m_* - d_0\Phi(1-\sqrt s)/\sqrt s\}, \tag{Z.43}
\] where \(m_*=\max(t,\min(1,s/t))\) and
\(\Phi(b)=1/2-b+(.75-2b)_+^2/(4(b-.125))\). Indeed degree six gives the
ratio for \(C\) at least \(1/4+(3/16)(a_1^2+w^2)\) and
\(a_1^2+w^2\ge m_* X\) by \(1-Y'\ge t\) and the convex combination of
\(X,1-X\), since \(1-X\ge sX/t\). Writing \(x=1/m,z=1/n_1\), the ratio
for \(P_1-(t/s)Q_1\) is at most \[
 x^3 z^2/(1+z)-(t/s)z^2 x^2/(1+x) \tag{Z.44}
\] using integrand bounds \(1/m\) and one. This is convex in \(x\) since
\((t/s)(1+z)<24\le3x(1+x)^3\). The lower bound is therefore concave in
\(x\) and we use \(1,1/\sqrt s\). After division by \(x^3\) the last
display is \(z^2/(1+z)-bz^2\) at the respective arguments of \(\Phi\).
Taylor at one with second derivative at most \(1/4\) on the first term
gives \(\Phi\) by quadratic maximization. For \(t\ge.9\) the same
integrand bounds give \(P_1/Q_1\le(1+\sqrt s)/(2s)\). Use the
degree-four lower bounds \(1/4,1/2\) on the ratios for \(C,Q_1\) to get
\(v=s/4+B(1-(1+\sqrt s)/(2t))/2\). Zero products are immediate.

After averaging \(w^2\) and expanding each \(P(1-P)\) into pair products
and slack, the main and two other pair coefficients in the local order
are bounded below by \[
 H_1tv-B_t-B_h,\qquad Ytv-B_t-B_k,\qquad
 H_1Ys(s/4+B)-B_h-B_k . \tag{Z.45}
\] The main coefficient multiplies the product on \(t,h\), the next the
product on \(t,k\), and the last the product on \(h,k\). The last uses
degree four within the transverse group, where all mixed terms are
nonnegative. \texttt{edge\_test} checks these against \(Z\) times the
corresponding product coefficients in (Z.27) to (Z.29), including both
orders. It requires the main coefficient to exceed \((a+10^{-9})Z\)
strictly, where \(a\) is the main multiplier in (Z.28) or (Z.29). This
extra margin will serve also for Proposition 4. It bounds
\(B_t,B_h,B_k\) by \(.017,.034\) for equal and half weights respectively
and checks \(G+Z\le.27,.36\) respectively. A source slack term \(ap_j\)
costs at most \(B_{x_j^2}\) and all distinguished pairs cost at most
\((\max(B_t,B_h)+B_u)N\). Indeed
\(\sum_{j\ne i}p_i p_j\le p_i(1-p_i)\le m(p_i)/.207\). Mixed terms
involving \(i\) may be discarded here since the grouped lower bound is
nonnegative, as are mixed terms entirely transverse to \(t\). Using the
minimum of the four slack budgets in (Z.26), \texttt{edge\_test} checks
the remaining amounts are at least \(.160Z\) on slack and \(.310Z\) on
\(N\) in (Z.27), and \(.130Z\) on slack except \(.065Z\) on the leaf,
\(.295Z\) on \(N\) in (Z.29). For slack, expand the pure losses with
weights \(ap_j\), using \(\sum p_j\le1\). In particular the leaf
allowance is used only on that leaf. If \(Z=0\) the centred left side is
zero and strict surplus already gives a contradiction. Otherwise divide
by \(Z\). Since \(I\le G+Z/2\), the claimed excesses hold.

The edge check covers \(t,y,R\) with \(R=k/h\) in local order,
\(H_1=(1-y)/(1+R),Y=RH_1\). The original ratio is \(\max(R,k/t)\). The
equal test never switches, so the checker uses \(y/(1-y)\) there. Use
\([.25,1]\times[0,1/3]\times[0,1]\), splitting at \(.4,.9\) in \(t\) and
\(.08\) in \(y\), then bisect by largest width with triple priority on
\(t\). Discard only boxes violating \(t\ge k\), \(t\ge h\) when
\(w_t\ge w_h\), nonnegativity of the numerator, or \(3ys\le1-\max(t,h)\)
throughout. If both orders are possible choose one satisfying these
rules. On small transverse squares the last coefficient in (Z.45) may
also be checked by factoring out \(s>0\) and proving the remaining
factor nonnegative. All expressions extend to \(s=0\) by the
small-square rule. Endpoints are integers in units \(10^{-15}\) with
four-corner products, reversed positive reciprocals and integer square
roots rounded out. The \(\alpha\) check uses 32 and 33 terms for
\(2(\arctan(1/2)+\arctan(1/3))\). Evaluate \(U\) through 50 terms at
arguments at most \(1/2\), bounding the Horner tail by \([0,2]\), and
use the complementary angle above that. The endpoint functions
\(U_t,J_t,tU_t/2-J_t-t^2/24\) increase by their series.

\paragraph{Interior extension by increasing transverse outputs}

Suppose now \(v_0>s/3\), \(u\le s/3\) and \(t<1\). These points are
interior because \(v_0>u\). Keep \(t\) leading. First let \(k=0<h\) and
\(t\ge.60\). Use the original test calculated at the \textbf{virtual}
squares \[
 (t,h_*,0,u_*)=(t,2s/3,0,s/3). \tag{Z.46}
\] All three weight choices have \(B\ge0\) without switching since
\(J_{.60}>2J_{.267}\). The virtual test is used only to calculate
coefficients. At the actual point use the same dilation on \(t\) and
\(u\). Put \(g_h=J_{h_*}+B(h_*/s)U_{h_*}\) and choose dilation on \(h\)
with numerator \(a_h=(g_h-J_h)/U_h\) (dilation \(a_h/h\)). This
preserves the two main outputs, and the distinguished output only
decreases. Here \(h\le h_*\). All product and slack estimates persist
for the following reasons.

\begin{itemize}
\tightlist
\item
  At fixed output \(g_h\) on a transverse square \(x\le h_*\) the pure
  loss \[
   xU_x/2-J_x+(g_h-J_x)xU'_x/U_x \tag{Z.47}
  \] is nondecreasing. Its derivative is \((g_h-J_x)(xU'_x/U_x)'\ge0\)
  by the variance formula for the positive series. Primes here use the
  square argument.
\item
  First apply the common transverse dilation \(B/s\). The additional
  nonnegative dilation numerator is at least \((h_*-h)(1/2+B/s)\) since
  \(J'_x=U_x/2\) and \(U_x\) increases. It earns at least \(t/2\) times
  that amount per main product by degree four, and all its other mixed
  contributions are nonnegative. This covers the lost \(tv(h_*-h)/s\)
  because the displayed choices of \(v\) above satisfy \(v\le s/4+B/2\).
  For the minimum involving \(\Phi\) use its first branch and
  \(\Phi(b)\ge1/2-b\).
\item
  The unused outside coordinate has zero test square, so the two
  off-edge losses are bounded by the same respective pure losses as in
  the virtual test. The \(u\) loss decreases at fixed dilation. Smaller
  \(I\) is allowed in (Z.26).
\end{itemize}

This proves (Z.27) to (Z.29) here. The other added points with \(k=0\)
are checked in Section 6.

For \(k>0\), \(t\ge.40\), take the same virtual \textbf{equal} test
(valid since \(t\ge h_*\)), now prescribing the common output \(g=g_h\)
on both \(h,k\). It gives \(g\) on \(t\) as well. Both pairs involving
\(t\) are covered by the preceding calculation for the main product. The
outside centred expression is zero and \(I\le g\). The slack budget
before division must now use \(K=g\). This is checked by bisection of
\([.40,1]\) in \texttt{virtual\_test} using \(I\) at \(u_*\) and the
maximum of the two virtual pure losses. The \(N\) budget is immediate
since each such loss is at most \(.017\) by \texttt{edge\_test}, and the
third and distinguished losses are no larger than the transverse one.

For the remaining pair the following elementary bound suffices. For
\(0<y\le x\le.40\) with the same output \(g\ge J_x\) write
\(a_z=(g-J_z)/U_z\). Then \(a_y\ge a_x+(x-y)/2\). Pure costs on these
two coordinates sum to at most \[
 .061(x^2+y^2)+.304(xa_x+ya_y)\le xy/4+(ya_x+xa_y)/2. \tag{Z.48}
\] The first bound uses the increasing positive series of
\((zU_z/2-J_z)/z^2\) and \(U'_z\) at \(.40\). For the second substitute
the lower bound on \(a_y\), leaving nonnegative coefficient
\(.196(x+y)\) on \(a_x\) and constant \(.189x^2-.152xy+.091y^2\). The
right side is just mixed degree four. These transverse-only terms have
positive dilations, separate from the grouped interaction with \(t\).

For \(.20\le t\le.40\) and \(k>0\), set all outside outputs to
\(g=\max(.15,J_t)\) and leave \(u\) undilated. Here \(J_u<g\). All
outside pairs are covered by the same elementary bound. The maximum
outside pure loss occurs at \(t\) by the fixed-output monotonicity. A
separate loop checks on thousandths the slack bound in (Z.26) against
that loss and the one at \(u_*=s/3\), using \(I=J_{u_*}\). For \(N\) the
two losses together are below \(.122\) even by \(.061z^2+.304zg\) on
each square (\(g<.21\)). In both cases the centred expression vanishes,
contradicting the strict surplus.

\subsection{Ordered estimates}

Keep the order \((t,h,k,u)\) and use the same family of tested teacher
outputs for the auxiliary and shifted tests, \[
 (W_t,W_h,W_k,I)=(1,g+(1-g)\rho,g,I). \tag{Z.49}
\] Choose a scale \(G'>0\). For test squares \(x_j\) (in this paragraph
\(x_j\) denotes a square) put \(a_j=(G'W_j-J_{x_j})/U_{x_j}\) with
\(W_i=I\), and dilation \(b_j=a_j/x_j\) at positive squares. In this
formula the ordered output lists for added edges stated below are also
allowed. Weights vanish on absent coordinates, where the dilation is
zero. On the sphere choose
\(G'=(\sum J_{x_j}/U_{x_j})/(\sum W_j/U_{x_j})\) so \(\sum a_j=0\).
Inside use one of the listed rational constants. Divide the whole test
by \(G'\), so \(d'=1/G'\).

Here is the bound before that division. For a test and source square
\(x,P\) define \[
 B=\frac{P J_x-J_{xP}}{P(1-P)},\qquad
 W_0=\frac{U_x-U_{xP}}{1-P}. \tag{Z.50}
\] For \(0<P<1\) the pure loss per \(P(1-P)\) is \(B+a_j W_0\). At zero
use the limits \(B=J_x-x/2\) and \(W_0=U_x-1\). Both functions increase
in both variables by their series. At \(P=1\) the endpoints are
\(xU_x/2-J_x\) and \(((1-x)^{-1/2}-U_x)/2\), the latter interpreted as
\(+\infty\) for \(x=1\). At an actual source endpoint \(P=0\) or \(P=1\)
the undivided pure loss is zero.

For another test and source square \(y,Q\) and dilation numerator
\(a_k\), the undifferentiated mixed value per \(PQ\) earns at least
\(xy[b(xP)+b(yQ)-1/4]\) with the same \(b\) as above. Sum such bounds
over pairs by keeping only monomials on exactly two axes. A positive
\(a_j\) also earns at least \(2a_j y b(yQ)\) by keeping terms quadratic
in the first coordinate. For negative \(a_j\) group the entire remaining
signed dot product into \(w\) and put \(z=\sqrt{xP}\). The function \[
 [\arcsin(z+w)+\arcsin(z-w)]/2-\arcsin z \tag{Z.51}
\] is convex in \(w^2\) by its series and vanishes at zero. At
\(w^2=(1-x)(1-P)\) the average before subtraction equals
\(\arcsin\sqrt{\min(x,P)}\) by addition of angles. Use the chord upper
bound, then average \(w^2\) to the sum of remaining products of test and
source squares. Multiplying by the negative coefficient gives a lower
bound per \(PQ\) of \[
 a_j r(W_0+E),\qquad r=y/(1-x),\qquad
 E=\frac{U_{\min(x,P)}/\sqrt{\max(x,P)}-U_x}{1-P}. \tag{Z.52}
\] This accounts also for negative derivatives of terms on three or more
axes. Thus the ordered contribution is \[
 x(y+2(a_k)_+)[b(xP)-1/8]+(a_j)_+y/4-B
 -\begin{cases}
 a_j W_0 & a_j\ge0,\\
 a_j[(1-r)W_0-rE] & a_j<0.
 \end{cases} \tag{Z.53}
\] Add the contribution with the axes exchanged. The two positive
derivative terms then have exactly the stated coefficients. Use separate
infima over source squares. Vanishing products need no estimate.

For the auxiliary test require \(I\le(1+g)/2\). The three ordinary pair
costs must be bounded by \(G'(1-g)\) times the coefficients of
\(C_\rho\) (including the negative coefficient). The middle choice
rounds the \(.0155\) cost down to \(.015\), a stronger check. When a
signed cost multiplies the scale, the lower endpoint is used for a
nonnegative cost and the upper endpoint for a negative cost. In
particular at \(\rho=.5\) the cost \(-.021\) requires the upper
endpoint.

In detail, for the auxiliary check use the minimum of \(p/G'-zK-wI\) in
the four count ranges and deduct \[
 (1-g)[-.055+.110x+.065x\,1_{j=l}] \tag{Z.54}
\] for the slack charge at slot \(j\), with \(x=2\rho\) and \(l\) the
third outside slot. For pairs with \(i\) use
\(.122/G'+.081K-(1-g)(.015+.071x)\). Require nonnegative budgets and
multiply by the lower scale endpoint before comparing to the pure or
pair costs. Divide the resulting row by \(1-g\). Then its centred
expression is \(Q(\rho,0,1)\) in the order \(j,l,o\), and
\((I-K)/(1-g)\le(1-2\rho)/6\). This proves the claimed combination rule.

For the no-edge test require \(I\le K\). Changing from \(F\) to \(S\)
adds \(.090\sum W_jV_j-.090K\sum V_j\) outside \(i\). Use bad bound 2
for the last term. Thus on each outside coordinate the pure charge is
reduced by \(.090G' W_j\), on pairs at both relevant ends. The budgets
divided by \(G'\) become \[
 \min(p/G'-zK-wI)-.108K,\qquad .122/G'+.081K-.450K. \tag{Z.55}
\] Deduct respectively the largest remaining positive slack and
distinguished-pair costs in the same units. If the three remaining
positive outside pair costs are \(c_j\) (truncate below at zero),
require the residual budgets to cover \(1/10\) times and once
\(\max(2\max c_j,\sum c_j)\) respectively. This follows from (Z.20),
since with any two products summing to at most two their vector lies in
the convex hull of zero, twice each unit vector and \((1,1,1)\), as is
also seen by subtracting the smallest coordinate times \((1,1,1)\). The
code takes the shift debit inside the parentheses before multiplying the
nonnegative budgets by the lower scale endpoint. This proves (Z.35)
after division by \(1-g\).

Finally \texttt{interior} applies the same ordered pair bounds to added
points with \(.28\le t\le.60\), \(h>0,k=0\). Its three outside weight
lists are \((1,1,0),(1,.5,0),(.5,1,0)\) and \(I\le.50\) (the equal case
uses at most \(.50\) and the others at most \(.30\)). The scale is in
thousandths. Before division use the slack budget \[
 p-G'[zK+.281I+q_j], \tag{Z.56}
\] minimized over counts, with \(q_j=.160\) in the equal case and
\(.130\) except \(.065\) on the leaf in the half cases. The leaf refund
uses the lower scale endpoint. For distinguished pairs use
\(.1219+G'(.080K-.295)\) with adverse endpoints. For outside pairs check
the coefficients in (Z.27) to (Z.29) at \(r=0\) directly, requiring
\(.095\) on the equal main product and allowing only \(.059\) on each
other product. This proves the remaining edge tests.

\paragraph{Outward rounding and reproducibility}

The ordered tests use integer arithmetic on a \(2^{-24}\) mesh with 16
equal closed bins covering \([0,1]\) for each source square. Floors give
lower bounds and negative floors of negatives give upper bounds. The
table uses the lower endpoints for \(b(xP)-1/8\), upper endpoints for
\(B\) in (Z.50) and both ends for \(W_0\). In the sphere scale formula
sum lower numerators and upper denominators for the lower bound,
reversing for the upper bound. In \((G'W_j-J_x)/U_x\) choose the
endpoint of the positive denominator according to the sign of the
numerator bound. Percent products in (Z.49) are exact for the listed
choices. For \(r\) use the upper endpoint since \(W_0+E\ge0\), with caps
\(.667,.334\) from the leader to second and third by badness. For
\(P\ge x\) one has \(E=U_x/(\sqrt P+P)\). For \(P<x\) replace \(U_P\) by
\(U_x\) and then increase \(P\) to \(x\) for the same upper bound with
\(x\) in the denominator. Strictly separated bins also use the defining
quotient with the denominator chosen by numerator sign. At test lower
endpoint zero use \(|a_j|\le x/2\) for negative \(a_j\) and pay
\(r\sqrt x U_x/2\) separately for the \(E\) term. For either sign of the
lower bound on \((1-r)W_0-rE\) choose the adverse negative coefficient
endpoint, testing also the positive case if needed. At upper endpoint
one only a strictly negative upper coefficient is accepted. These checks
do not assume a uniform bound on dilations near absent coordinates.

The endpoint routine works at internal scale \(2^{90}\). Starting from
\(\sqrt x/(1+\sqrt{1-x})\) apply \(w\mapsto w/(1+\sqrt{1+w^2})\) three
times. This gives \(\tan(\arcsin(\sqrt x)/16)<.1\). The first ratio
loses at most three internal units and the later steps at most two each
by the Lipschitz bound one and integer square roots. Evaluate arctangent
by Horner through degree 51. Allow 52 internal units in the polynomial
in \(w^2\) and tail below \(.11^{53}\). The rescaled angle error is
below 2000 internal units. Nonzero mesh arguments have
\(\sqrt x\ge2^{-12}\), so errors on \(U,J\) before final flooring are
below \(10^8\) internal units, less than one final unit. Use one below
and two above the floor, with monotonicity on rounded product arguments.

In the auxiliary and no-edge tests the four variables range over
\(t\ge.39\), \(h\le.5,k\le.25,u\le1\), clipped by the simplex, order,
sphere equality when required and \(3(h+k)\le2(1-t)\). Modes 0 to 2 have
\(k>0\), 3 to 5 have \(h=0\), 6 to 8 have \(h>0,k=0\). In each group the
residues 0,1,2 modulo three denote interior with \(u>0\), sphere and
interior with \(u=0\). On the sphere \(u>0\) at the tested bad nonpoles.
The mode applies on its stated stratum even when the enclosing box
reaches a face. In particular a nonzero prescribed output on a
coordinate approaching zero is used only while that coordinate is
positive. Each box tries the finite choices in \texttt{leading} (weights
in percent), bisecting on failure. Floating priorities choose the split
axis only. Each accepted choice works for all source bins. An unresolved
box raises an exception. For these two tests, if \(h>0\) then badness
also requires \(3u\ge1-t\), used for interior discards. For
\texttt{interior} use the stated smaller \(t\) range,
\(h\le.5,k=0,3u\le1-t\), also capping \(u/(1-t)\) by \(.334\). Its test
requires zero weight on \(i\) whenever the lower endpoint of \(u\) is
zero. Thus every required local inequality holds. This proves
Proposition 3. \(\square\)

\subsection{Rigidity}

\textbf{Proof of Proposition 4.} Write \(M_{jl}=\int v_j^2v_l^2d\nu\).
Then \(\sum F_j=3-R\le0\). Use the three vertices and the two largest
squares of each nonpolar support point, breaking ties by index. These
are precisely the original good tests of Section 5 with \(v_0=u=0\). The
linear part of the tested identity leaves \(G\sum F_j\) plus \(Z\) times
the indicated weighted sum of the \(F_j\). There is no source slack. For
an edge \(jl\) with omitted vertex \(o\), use the notation of (Z.27) to
(Z.29). The strict main coefficient and \(M>0\) exclude \(Z=0\), since
\(c\ge0\) and \(G\ge0\). Division gives \[
\begin{aligned}
 F_j+F_l&\ge (a_0+10^{-9})M-b_0(P+R'),\\
 F_j/2+F_l&\ge (.021+r(.095+b_1)+10^{-9})M-.021P-b_1 R',
\end{aligned} \tag{Z.57}
\] where \(R'=M_{lo}\) replaces the product symbol \(R\) to distinguish
mass. The margin survives taking the supremum of \(r\) on any edge.

With three edges the first inequalities sum to a strictly positive lower
bound on \(2\sum F_j\), since \(.119>2(.0594)\). With two edges use the
second inequalities with the common vertex half weighted. The missing
product is at most \(r_1M_1+r_2M_2\) by pointwise comparison on the two
classes, with \(r_j\) the respective suprema. As \(b_1\le.095\), the
\(.021\) terms cancel and the remaining credits cover the missing
product, leaving the strict margin on \(\sum F_j\).

With one edge, \(P+R'=V_o\le2r_* M\) for its supremum \(r_*\). Hence
\(F_j+F_l>.150V_o\). If the omitted pole pair is absent,
\(B_o\le\min(B_j,B_l)\) by pointwise comparison, so \(F_o>0\). If
present, \(\beta F_o+l_o=c\) and \(l_o\le.150\beta V_o\) by the endpoint
estimate at \(1/3\) in Section 4. Both cases contradict the trace. Thus
only poles occur. Presence and reflections give three pairs of mass
\(1-c/\beta\) by the support equations, forcing \(c=0\). \(\square\)

\subsection{The incoming flow}

\textbf{Proof of Theorem 2.} Suppose failures occur for \(b\to0\). First
work within one such block. Appendix X §3 gives limiting energy
\(e\ge e_0=\varepsilon_{\rm gap}(4)>0\), approach to a compact limit
set, and at every limit \[
 f=c,\quad \nabla_s f=0\quad\text{on support},\qquad
 R=4+b+Lc,\qquad R B_j\ge(3/(16\alpha))^2,\qquad c\le\beta^2/2, \tag{Z.58}
\] \[
 \sum D_j=(4+b)c+2e,\qquad
 \sum\beta F_j=\beta(A-b)-\kappa_0 c,\qquad
 (D+b)c=\beta(A-b)+\sum l_j-2e. \tag{Z.59}
\]

The old masses are their targets minus \(c/\beta\), and
\(dc^2\le4\beta^2\) by (X.13). Also \(\beta F_j+m_j\ge c\) by Appendix V
Lemma 4. In what follows \(p_j\) denotes a rescaled time integral. In
(X.16) and (X.17) write \(b_j\) for the path ratio \(x_j/y\) and
\(z(b)=b/\sqrt{1+b^2}\) for positive \(b\). Put
\(\varphi_j(z)=1-\int v_j^2U(zv_j)/U(z)\,d\nu\).

\paragraph{Scaled dips}

Use (X.18) to (X.21), (X.27) for a fixed sufficiently high \(z_0<1\),
taking \(b\) small as in (X.20). The records \(r_j\) are the running
maxima of the integrals of \(D_j-c\), and \(M=\max r_j\) grows at least
linearly. If all \(I_j=\int_0^t\varphi_j(z_0)\) are bounded below,
(X.27) gives \[
 \lambda r_j\le\sum_{k\ne j}\max_{[0,t]}(r_k-r_j)+o(t). \tag{Z.60}
\] At any horizon each of the four records is at least
\((\lambda-2)M-o(t)\) by the leading row, since a chosen other column
contributes at most its final record and the two remaining columns at
most \(M\) each. This holds on all prefixes with a common \(o(t)\) by
taking the supremum of the errors. Thus the leading row costs at most
\(3(3-\lambda)M+o(t)\), impossible since \(\lambda>2.28\).

Send \(z_0\uparrow1\) and choose times \(T\to\infty\) with some
\(I_i(T)\le0\), fixing the index on a subsequence. Divide primitives to
\(Ts\) by \(T\), \(0\le s\le1\), and take simultaneous uniform limits.
Denote the limits for \[
 \beta F_j,\ c,\ \beta A,\ m_j,\ l_j,\ c_+
 \quad\text{by}\quad p_j,\ q,\ a,\ N_j,\ L_j,\ B^+ \tag{Z.61}
\] respectively. They start at zero and are Lipschitz by bounded mass
for this block. Include other continuous observables as needed. Linear
inequalities on the limit set pass to the derivatives a.e. by
integration on each interval and approach to the set. Equivalently the
rate vector lies a.e. in the closed convex hull, by countably many
separating directions. In particular with \(u_j=p_j+N_j\),
\(y_j=p_j-q\), \[
 \sum y_j=a-\beta bs-Dq,\qquad (u_j-q)'\ge0,\qquad
 0\le L_j'\le.342N_j'. \tag{Z.62}
\] Uniform convergence of \(\beta\varphi_i(z_0)\) to
\(\beta H_i/\alpha\) in time gives a dip \(u_i(1)\le0\). With
\(X=-q(1)\) and \(z_j(s)=\max_{[0,s]}p_j\), omitting final arguments, \[
 X\ge0,\qquad p_i(1)\le-N_i(1),\qquad
 z_i\le X+\max(q-N_i). \tag{Z.63}
\] Indeed \(0\le u_i-q\le X\) throughout. This deduction does not assert
that a nonnegative scaled height permits a high start.

\paragraph{A row through returns}

There are simultaneous Lipschitz functions \(w_j\), starting at zero,
with \(p_j'\le w_j'\le u_j'\) a.e., and \(w_j'=u_j'\) on \(w_j>0\). Put
\[
 C_{jk}(s)=\max_{[0,s]}(p_k-\alpha(w_j)_+),\qquad
 J_j^+(s)=\int_0^s{\bf1}_{w_j>0}L_j'. \tag{Z.64}
\] Then on every prefix \[
 \lambda(y_j+J_j^+)\le\sum_{k\ne j} C_{jk}. \tag{Z.65}
\] In particular \(w_j\ge p_j\), so an equal-offset coordinate costs
zero by Appendix R Lemma 5.

Here are details of the comparison. In (X.16),(X.17) denote row ratios
by \(b_j\) and solve in actual time \[
 Y'=\varphi_j(z(W^{-1}(Y)))-T^{-2},\qquad Y(0)=K \tag{Z.66}
\] for fixed large \(K\). Take \(w_j\) as a uniform limit of
\(\beta Y(T\cdot)/T\). Monotonicity of \(\varphi_j\) and its uniform
endpoint values \(F_j,H_j/\alpha\) give the rate bounds and the equality
on compact subintervals of positive height. At horizon \(Ts\) take
(X.22) with zero extra height and widths \[
 T^{-6}\exp\{-\max_{0\le v\le Ts}(\int_0^v F_k-\alpha Y(v)_+)\}. \tag{Z.67}
\] The widths are at most \(T^{-6}e^{\alpha K}\) by the value at zero.
In (X.16), \(W\) has derivative \(1/U(z)\) in log ratio and is
asymptotic to the log ratio at zero. The relative transverse norm is
\(|b_{-j}|/\sqrt{1+b_j^2}\). Until first contact with relative
transverse norm \(T^{-3}\), (X.17) gives \(W(b_j)\ge Y\) by scalar
comparison, since the error is smaller than the forcing. The log
denominator \(\log\sqrt{1+b_j^2}\) is at least \(\alpha Y_+-O(1)\) by
(V.39). (V.16) gives transverse log growth at most
\(\int F_k+O(T^{-5})\) since \(|x_k|\le T^{-3}\). Thus the relative norm
stays \(O(T^{-6})\), excluding contact.

Let \(\mathcal T\) denote (X.26). By (X.17) and (X.25), along the
selected rows, \[
 f(x)+\frac{d}{dt}\mathcal T(b_j)
 =f(x)+(\beta-J(z(b_j)))(W(b_j))'\ge\beta F_j-O(T^{-3}). \tag{Z.68}
\] Since \(\mathcal T\le0\) and its initial value is bounded below, the
integrated lower bound for \(f\) loses only \(O(1)\). On compact
subintervals of positive scaled height the left side equals \(D_j+o(1)\)
uniformly, so each finite union of such intervals adds the corresponding
increments of \(L_j\) after scaling. Exhaust the open set, using
\(L_j'\ge0\). In the log weight gain (Z.9) this gives a lower bound
\(4(y_j+J_j^+)\) after division by \(T\) in the limit. The negative logs
of the widths in (X.22), multiplied by \(\beta/T\), converge to the
costs by uniform convergence of the primitives and scalar heights.
Bounded mass gives (Z.65). The selected sets may depend on the horizon,
but the four scalar comparisons are fixed on \([0,T]\). Rational
horizons and continuity therefore suffice. The scalar right hand side is
bounded and locally Lipschitz at finite heights, so returns to
arbitrarily low heights cause no loss of existence or comparison.

\paragraph{Unbounded old counts}

If \(d\to\infty\) along a subsequence, \(B^+(1)\le2\beta/\sqrt d=o(1)\)
by (X.13). Put \(Z=\max_{j\ne i}z_j(1)\). At its attainment (Z.65) gives
\[
 (\lambda-2)Z\le\lambda B^+(1)+z_i(1),\qquad z_i(1)\le X+B^+(1). \tag{Z.69}
\] At the final time sum the three rows other than \(i\). Use
\(\sum y_j=a-\beta bs-Dq\) and \(p_i(1)\le-N_i(1)\) to get \[
 \lambda[a(1)-\beta b+N_i(1)+(D-1)X]\le 6Z+3z_i(1). \tag{Z.70}
\] Thus \(a(1)+N_i(1)+DX=o(1)\), absorbing a fixed multiple of \(X\) for
large \(D\). In particular the scaled averages of \(R\) and
\(W_*=A+m_i\) are \(4+b-LX=4+o(1)\) and \(o(1)\) respectively.

There exist \(\epsilon,\eta>0\) such that for all sufficiently late
blocks of this subsequence and every stationary limit of each such
block, \(W_*\le\epsilon\) implies \(R\le4-\eta\). Otherwise take
\(W_*\to0\) and \(R\ge4-o(1)\). Since \(R=A+\sum B_j\) and (V.15) bounds
the sum, pass to a weak limit, fixing \(i\). (X.14) preserves presence.
Appendix Q Lemma 2 gives the support equations by uniform convergence
and approximation of each support point, and \(c\to0\). The law is
spherical and \(m_i=0\) forces \(v_i^2\in\{0,1\}\) almost everywhere.
The supported pole pair has mass one by its value equation. On the
perpendicular sphere the removed teacher and source cancel, and
tangential stationarity restricts to that sphere. Proposition 4 applies
to the remaining mass of at least three. The resulting fit contradicts
(Z.59) with \(e\ge e_0\). This proves the separation. On
\(W_*>\epsilon\) use \(R\le W_*+O(1)\) to obtain \(R\le4-\eta+C W_*\)
everywhere for a fixed \(C\). Averaging contradicts the preceding
limits.

\paragraph{Bounded old counts}

Pass to fixed \(d,i\) and take the scaled limits above first within each
block and then along the blocks. The rate vectors in this last limit
belong almost everywhere to the closed convex hull of the corresponding
zero-reserve stationary vectors with \(e\ge e_0\). Indeed (X.13),(X.14)
bound mass and ensure presence. Extract weak limits on the closed ball,
pass support equations by Appendix Q Lemma 2 and approximation of each
support point, and use interval integration and separation as above. Old
target sizes do not occur in these vectors. The same compactness gives
uniform Lipschitz bounds for the scaled primitives and heights. The
inequalities for \(w_j'\) pass on all intervals, and the equality passes
inside \(w_j>0\). We can drop \(J_j^+\) before this second limit.

Put \(B=B^+\), \(n=B-q\), \(H=a\), \(K=N_i\), and denote the final
\(H,K\) by \(A_*,N_*\). Thus \(n\) is nondecreasing. By (Z.14), with
\(\delta=.30\), \[
 \delta N_*\le X,\qquad
 p_i\le B-n+X-K-\delta(N_*-K). \tag{Z.71}
\] Indeed \((u_i-q)'\ge\delta K'\) and \((u_i-q)(1)\le X\). Proposition
3 gives \(B\le P H+.59 K\) by integration (trivial for nonpositive
\(c\)), so \(p_i\le X+PH-\delta N_*\). Set \(D_0=4.57+\min(d,4)\),
\(l=2.28\) in this section. On the other three axes define \[
 R_j(s)=\max_{[0,s]}(p_j+n). \tag{Z.72}
\] The function \((w_j)_++n\) is nondecreasing, by the positive-height
identity and the derivative on the zero set of the positive part. Indeed
on \(w_j>0\) its derivative is \((u_j-q)'+B'\ge0\), and elsewhere it is
\(n'\ge0\) almost everywhere. It dominates \(R_j\). Thus at an
attainment of \(C_{jk}\), setting \(v=R_k\) for another outside vertex
and \(v=B+X-K-\delta(N_*-K)\) for the dip, \[
 C_{jk}\le v-n,\qquad C_{jk}\le v-1.57R_j+.57n . \tag{Z.73}
\] These use \(\alpha\ge1.57\) before substituting the lower bound on
\((w_j)_+\). The first bound uses the nonnegative height penalty even
when \(R_j<n\). At every time we have the following bounds, using the
first only for \(d<4\). \[
\begin{aligned}
 \sum R_j &\ge H+K-X+\delta(N_*-K)-(D_0+.001-3)B+D_0n,\\
 l(R_j-B)&\le\sum_{k\ne j} C_{jk}.
\end{aligned} \tag{Z.74}
\] For \(d<4\) use \(\sum_{j\ne i}p_j=H-\kappa_0 q-p_i\) and
\(R_j\ge p_j+n\). Substitution of (Z.71) and \(q=B-n\) gives
\(\sum_{j\ne i}R_j\ge H+K-X+\delta(N_*-K)-(D-3)B+Dn\). Since
\(B,n\ge0\), use the upper bound on \(D\) in the negative term and the
lower bound in the positive one. The second uses the row at the record
time, \(p_j+n=y_j+B\) and monotonicity of \(B\) and the costs. In
lowering \(\lambda\) to \(l\) use the trivial bound if \(R_j-B\le0\). At
the end, \[
 A_*+N_*+(D_0-1)X\le \sum_{j\ne i} y_j(1)\le \sum C_{jk}(1)/l , \tag{Z.75}
\] where all nine directed costs out of the three vertices are included.

Suppose the left side of the final bound is positive and normalize it to
one. The following finite system gives a contradiction. All its
variables are nonnegative. Label the outside vertices \(0,1,2\) and the
remaining vertex \(3\). Use \(X,A_*,N_*\), nine final costs \(c_r\) and,
at one time of attainment of each final cost, the three records,
\(B,n,H,K\) and nine running costs \(f_{tr}\). Here \(t\) indexes events
and \(r\) indexes directed edges. There are 156 variables.

\begin{itemize}
\tightlist
\item
  Require \(.30N_*\le X\). At each event impose the two attainment
  bounds for its final cost, \(B\le PH+.59K\), \(H\le A_*\) and
  \(K\le N_*\). Impose the three row bounds with the running costs and,
  for \(d<4\), the trace lower bound there. The latter uses
  \(D_0\le D<D_0+.001\) with the adverse sign on each term.
\item
  Require \(f_{tr}\le c_r\). For an outside destination also require
  \(f_{tr}\) at most its record at \(t\). For destination \(3\) use
  \(f_{tr}\le X+PH(t)-.30N_*\), valid by the pointwise upper bound on
  \(p_i\) and monotonicity of \(H\).
\item
  Impose monotonicity of the seven records and primitives in known time
  orders. Order the six internal attainments, relabelling the first as
  \((0,1)\), leaving \(5!=120\) permutations. For each of the other
  three events keep a range of possible slots from 0 to 6, counting
  earlier internal events. For range \([a,b]\) compare with internal
  event \(a\) if \(a>0\) and event \(b+1\) if \(b<6\), numbering
  internal events from one. Bisect a longest range when specified by the
  certificate, taking the first in a tie. Both children are checked.
  Coincident events can be ordered arbitrarily and no comparison among
  the last three events is required.
\end{itemize}

Write each upper inequality with right side zero and append
\(A_*+N_*+(D_0-1)X\le1\). Multiply by 1000 to obtain integer matrix
\(U\) with last right side 1000. Let \(z\) have entry 1000 at each final
cost and zero elsewhere. The certificate verifies integers \(h>0\),
\(y\ge0\) satisfying \[
 y^TU\ge h z^T,\qquad 1000y_{\rm last}<2280 h . \tag{Z.76}
\] Thus the final cost sum is strictly below \(2.28\), impossible. The
script stores only branching flags and masks of rows and columns,
compressed with zlib and encoded in base 64. Each leaf uses the
indicated columns as equalities on the indicated rows to recover
rational multipliers by elimination, with unused multipliers zero.
Clearing denominators and checking all columns independently suffices
regardless of the choice of masks.

Hence \(A_*=N_*=X=0\), so \(B(1)=n(1)=0\). Nonnegativity forces
\(c_+=(-c)_+=A=m_i=0\) in every constituent of almost every limiting
rate mixture. Indeed the stationary vectors form a compact set in finite
dimensions and its convex hull is compact. Removing the unit pair on
\(i\) and applying Proposition 4 as above contradicts (Z.59). This
excludes every sequence of failures with reserve tending to zero,
proving the absolute assertion. \(\square\)

\subsection{Partitions}

\textbf{Proof of Theorem 1.} Choose \(b_*\) smaller than one and no
larger than the bounds in Theorem 2 and (Y.52). Use \(\rho,\eta\) as in
Appendix Y §9. We extend Appendix Y Lemma 4 in the ranges (Y.51),
retaining its four types, with the additional type \[
 n=4,\qquad b/a+l\le b_*,\qquad u_{(4)}^{\rm date}-u_{(3)}^{\rm date}\le C_0 . \tag{Z.77}
\] Here \(a\) is the common weight, \(b\) the unscaled reserve and \(l\)
the number of new lines after the piece. To obtain \(G\), repeat the
compactness argument of Appendix Y Lemma 4 with separating gaps tending
to infinity. Appendix R Lemma 12 gives classes of finite limiting
differences each lying in one piece. The four types in Appendix Y
succeed exactly as there. A whole additional piece succeeds by Theorem 2
after division by \(a\). If it splits, the last two stay together. The
only possible triple is the final three, with normalized reserve at most
\(b_*\), so Appendix Y Theorem 2 applies. Singletons and pairs succeed
by Appendix Q. This contradicts Appendix R Lemma 12 and gives a
sufficient gap. Increasing it preserves sufficiency, so take
\(G>\max(\rho,C_0,\kappa\sqrt{k})\).

In the network extraction of Appendix Y §9 pass also to fixed
alternatives in condition 6. Intersect each piece with the successive
classes of finite limiting date differences. The earlier types are
treated by Appendix Y. Inside a class the limiting weight \(a\) is
common by (Y.54) and the reserve is given by (Y.55). A whole four-member
piece under the first alternative meets the additional type by (Y.56). A
whole piece under the second alternative is impossible since its fourth
weight would have limiting ratio one to its third. For a split piece the
only intersections to consider beyond pairs are triples. A final triple
satisfies the small reserve condition by the trailing sum after the
whole piece. An initial triple requires the second alternative, which
bounds the trailing sum including the fourth. In both cases the limiting
normalized reserve including later members of the class is at most
\(b_*\) by the same calculation as (Y.56). Hence the extended lemma
gives success of each entire class, including when several pieces meet
one class.

For the conditional assertion omit the last gap bound in the additional
type. An initial triple in Appendix R Lemma 12 then has normalized
reserve at most \(1+b_*\). In the network extraction its fourth weight
has limiting ratio at most one to the common triple weight. Accordingly
include also triples with \(b/a+l\le1+b_*\) in the extended lemma under
the stated hypothesis. Such triples either stay whole or split into
singletons and pairs. This proves the same induction under that
hypothesis.

For a fixed list use exact ties as pieces, since distinct dates then
separate by diverging gaps. For varying lists of four under the
subsequence hypothesis use the classes directly. A whole group of four
uses Theorem 2. A triple is either initial, with reserve at most \(b_3\)
in its own units, or final, with zero reserve. Pairs and singletons use
Appendix Q. Once every class succeeds, the proof of Appendix Y Theorem 1
from the passage to the time assertions onwards applies verbatim.
Appendix R Proposition 9 and the energy comparison after the last class
give (Z.6), and the waiting estimates of (Y.57) and weak convergence at
diverging delays give the first times. Appendix R Lemma 15 and (R.72),
(R.73) give finite population convergence and the continuum assertion.
The perturbation and sample comparisons (R.74) to (R.79) yield the
stated simultaneous finite-time bounds with the same powers. The
partition enters those arguments only through class success. This proves
Theorem 1. \(\square\)

\textbf{The initial triple.} For \(k=4\) the three network assertions
for all varying lists and all fixed \(\kappa\) are equivalent to success
of every three-line block with \(d=0\) and \(0\le b\le1\). For
sufficiency apply the preceding proof with one in place of \(b_3\),
since \(a_4/a_3\le1\).

For necessity only the continuum assertion (Z.6) is needed. The case
\(b=0\) follows from Appendix Y. Given \(0<b\le1\) and fixed incoming
triple offsets \(\tau_j\), take dates \((\log D)/2+\tau_j\) for the
first three and \((\log D)/(2b)+\sqrt{\log D}\) for the fourth. Use the
corresponding weights in (Z.3) and \(S_0=1\), choosing a fixed
\(\kappa\) large enough. By Appendix R Proposition 9 and uniqueness in
Appendix R Lemma 5, at every fixed shift from the first date the
limiting energy is the prescribed block energy plus \(\beta b^2/2\). For
successive integer shifts \(m\to\infty\) choose increasing dimensions
with error below \(1/m\) and with the fourth date more than \(2m\) after
the first. At those shifts (Z.6) gives limiting energy \(\beta b^2/2\),
so the block energy tends to zero. Appendix X §3 gives success. Thus the
split with a large reserve cannot be inferred merely by applying the
four-line assertion to finite limiting offsets.

\subsection{Integer computations}

The integer certificates in \texttt{sim/check\_four\_weights.py}
establish the scalar margins, maximum comparison and virtual estimates
above. The box counts include internal subdivisions except where
indicated.

\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.4500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Test
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Counts
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Mixed interaction & 28801 \\*
Original edges, equal and the two half orders & 138814, 43698, 41580 \\*
Added edges, equal and the two half orders & 3147, 7960, 5622 \\*
Auxiliary, modes 4, 5, 3, 7, 8, 6, 1, 2, 0 & 121, 15, 49, 941, 5, 677,
3837, 5, 1026 \\*
Shifted, same modes & 57, 7, 127, 439, 5, 597, 1640, 4, 2225 \\
\end{longtable}
\endgroup

The ordered counts omit boxes discarded before attempting a test. In the
five record cases \(d=0,1,2,3,\ge4\) there are respectively
\(816,819,120,120,120\) leaves. The largest certified upper bounds on
the sum divided by \(2.28\) are below
\(.999647,.996245,.980898,.987842,.983913\) respectively. All acceptance
tests use exact integer or rational comparisons.

\end{document}